\documentclass[12pt,oneside,openany]{book}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{booktabs,longtable,array}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc,fit,backgrounds}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{imakeidx}
\usepackage{environ}
\PassOptionsToPackage{hypertexnames=false}{hyperref}

\makeatletter

\usepackage{lmodern}
\usepackage[sc]{mathpazo}
\usepackage{bm}
\usepackage{microtype}
\microtypesetup{stretch=15,shrink=15}

\usepackage{geometry}
\allowdisplaybreaks[2]

\usepackage{enumitem}
\setlist{topsep=4pt plus 2pt minus 1pt,itemsep=2pt plus 1pt,parsep=0pt}
\setlist[itemize]{leftmargin=1.5em}
\setlist[enumerate]{leftmargin=2em}

\usepackage[newparttoc]{titlesec}
\usepackage{titletoc,fancyhdr}

\newcommand{\trilogy@spacedsc}[1]{{\scshape\textls[90]{\MakeLowercase{#1}}}}
\newcommand{\trilogy@headpar}{\rightskip=0pt plus 0.5\hsize\relax
  \parfillskip=0pt plus 0.5\hsize\relax\hyphenpenalty=10000\relax\exhyphenpenalty=10000\relax}

\titleformat{\part}[display]
  {\normalfont\centering}
  {\large\trilogy@spacedsc{\partname\ \thepart}}
  {22pt}
  {\fontsize{22}{28}\selectfont}
\assignpagestyle{\part}{empty}

\titleformat{\chapter}[display]
  {\normalfont\trilogy@headpar}
  {\trilogy@spacedsc{\chaptertitlename\ \thechapter}}
  {12pt}
  {\fontsize{20}{25}\selectfont}
\titleformat{name=\chapter,numberless}[display]
  {\normalfont\trilogy@headpar}
  {}
  {0pt}
  {\fontsize{20}{25}\selectfont\trilogy@starmark}
\titlespacing*{\chapter}{0pt}{12pt}{30pt}
\newcommand{\trilogy@starmark}[1]{#1\markboth{#1}{#1}}

\titleformat{\section}
  {\normalfont\fontsize{13.5}{17}\selectfont\bfseries\trilogy@headpar}{\thesection}{0.75em}{}
\titlespacing*{\section}{0pt}{22pt plus 4pt minus 2pt}{9pt plus 2pt}
\titleformat{\subsection}
  {\normalfont\normalsize\bfseries\trilogy@headpar}{\thesubsection}{0.75em}{}
\titlespacing*{\subsection}{0pt}{15pt plus 3pt minus 2pt}{6pt plus 1pt}
\titleformat{\paragraph}[runin]
  {\normalfont\normalsize\bfseries}{}{0pt}{}
\titlespacing*{\paragraph}{0pt}{9pt plus 2pt minus 1pt}{0.6em}

\newcommand{\shorthead}[2]{\expandafter\def\csname trilogy@sh@\detokenize{#1}\endcsname{#2}}
\newcommand{\trilogy@lookup}[1]{%
  \ifcsname trilogy@sh@\detokenize{#1}\endcsname
    \expandafter\let\expandafter\trilogy@headtext\csname trilogy@sh@\detokenize{#1}\endcsname
  \else
    \def\trilogy@headtext{#1}%
  \fi}
\newcommand{\trilogy@headfont}{\normalfont\small\itshape}
\DeclareRobustCommand{\trilogy@hd}[2]{%
  \ifx\relax#1\relax\else{\upshape#1}\hspace{0.8em}\fi#2}
\newsavebox{\trilogy@chapbox}
\newsavebox{\trilogy@secbox}
\newsavebox{\trilogy@cachedchapbox}
\newsavebox{\trilogy@cachedsecbox}
\newif\iftrilogy@headtoolong
\newif\iftrilogy@cachedheadtoolong
\let\trilogy@cachedheadkey\relax
\newcommand{\trilogy@computeheads}{%
  \trilogy@headtoolongfalse
  \sbox\trilogy@chapbox{\trilogy@headfont\nouppercase{\leftmark}}%
  \sbox\trilogy@secbox{}%
  \protected@edef\trilogy@l{\leftmark}%
  \protected@edef\trilogy@r{\rightmark}%
  \ifx\trilogy@r\@empty\else\ifx\trilogy@r\trilogy@l\else
    \sbox\trilogy@secbox{\trilogy@headfont\nouppercase{\rightmark}}%
  \fi\fi
  \dimen@=\wd\trilogy@chapbox\advance\dimen@ 4em\relax
  \ifdim\dimen@>\headwidth
    \sbox\trilogy@chapbox{\trilogy@headfont\@chapapp\ \thechapter}%
    \trilogy@headtoolongtrue
  \fi
  \dimen@=\wd\trilogy@chapbox\advance\dimen@\wd\trilogy@secbox\advance\dimen@ 8em\relax
  \ifdim\dimen@>\headwidth
    \sbox\trilogy@secbox{\trilogy@headfont
      \expandafter\let\csname trilogy@hd \endcsname\trilogy@hdnum\nouppercase{\rightmark}}%
  \fi}
\newcommand{\trilogy@heads}[1]{%
  \protected@edef\trilogy@headkey{%
    {\leftmark}{\rightmark}{\the\headwidth}%
    {\fontname\font}{\the\dimexpr1em\relax}{\thechapter}{\@chapapp}}%
  \ifx\trilogy@headkey\trilogy@cachedheadkey\else
    \trilogy@computeheads
    \global\setbox\trilogy@cachedchapbox=\copy\trilogy@chapbox
    \global\setbox\trilogy@cachedsecbox=\copy\trilogy@secbox
    \global\let\trilogy@cachedheadkey\trilogy@headkey
    \iftrilogy@headtoolong
      \global\trilogy@cachedheadtoolongtrue
    \else
      \global\trilogy@cachedheadtoolongfalse
    \fi
  \fi
  \setbox\trilogy@chapbox=\copy\trilogy@cachedchapbox
  \setbox\trilogy@secbox=\copy\trilogy@cachedsecbox
  \iftrilogy@cachedheadtoolong
    \ifx\relax#1\relax\else\PackageWarningNoLine{trilogy-style}{Running head too long on
      page \thepage; give the chapter a \string\shorthead}\fi
  \fi}
\newcommand{\trilogy@hdnum}[2]{\ifx\relax#1\relax\else\S\,{\upshape#1}\fi}

\fancypagestyle{plain}{\fancyhf{}\fancyfoot[C]{\normalfont\small\thepage}%
  }
\renewcommand{\chaptermark}[1]{\trilogy@lookup{#1}%
  \markboth{\trilogy@hd{\ifnum\c@secnumdepth>\m@ne\if@mainmatter\thechapter\fi\fi}{\trilogy@headtext}}{}}
\renewcommand{\sectionmark}[1]{\trilogy@lookup{#1}%
  \markright{\trilogy@hd{\ifnum\c@secnumdepth>\z@\thesection\fi}{\trilogy@headtext}}}

\contentsmargin{2.2em}
\titlecontents{part}[0pt]
  {\addvspace{16pt plus 2pt}\normalfont}
  {\trilogy@spacedsc{\partname\ \thecontentslabel}\hspace{1em}}
  {}
  {\hfill\contentspage}
  [\addvspace{4pt}]
\titlecontents{chapter}[2.2em]
  {\addvspace{7pt plus 1pt}\normalfont}
  {\contentslabel{2.2em}}
  {\hspace*{-2.2em}}
  {\hfill\contentspage}
\titlecontents{section}[4.8em]
  {\normalfont\small}
  {\contentslabel{2.6em}}
  {\hspace*{-2.6em}}
  {\titlerule*[0.9em]{.}\contentspage}

\indexsetup{othercode={\small\raggedcolumns\maxbalancingoverflow=\z@}}
\@ifpackageloaded{natbib}{%
}{}

\newlength{\trilogyenvskip}
\newtheoremstyle{plain}{\trilogyenvskip}{\trilogyenvskip}
  {\itshape}{}{\bfseries}{.}{0.5em}{}
\newtheoremstyle{definition}{\trilogyenvskip}{\trilogyenvskip}
  {\normalfont}{}{\bfseries}{.}{0.5em}{}
\newtheoremstyle{remark}{\trilogyenvskip}{\trilogyenvskip}
  {\normalfont}{}{\itshape}{.}{0.5em}{}

\newcommand{\walkthroughname}{Technical walkthrough}

\newtheoremstyle{trilogysetoff}{\trilogyenvskip}{\trilogyenvskip}
  {\normalfont\leftskip=1.5em\rightskip=1.5em\relax}{}{\bfseries}{.}{0.5em}{}

\theoremstyle{definition}
\newtheorem{trilogywalk}{\walkthroughname}[chapter]

\theoremstyle{plain}

\newenvironment{trilogyaside}[1]
  {\par\addvspace{11pt plus 3pt minus 2pt}%
   \list{}{\leftmargin=1.5em\rightmargin=1.5em\topsep=0pt\partopsep=0pt\parsep=0pt
     \listparindent=1.5em\itemsep=0pt}%
   \item\relax{\trilogy@spacedsc{#1}}\par\nopagebreak\vspace{3pt}\noindent\ignorespaces}
  {\endlist\par\addvspace{11pt plus 3pt minus 2pt}}

\newcommand{\trilogyneedspace}[1]{\par\penalty-100\begingroup
  \setlength{\dimen@}{#1}\dimen@ii\pagegoal\advance\dimen@ii-\pagetotal
  \ifdim\dimen@>\dimen@ii\ifdim\dimen@ii>\z@\vfil\fi\break\fi\endgroup}

\usepackage[font=small,labelsep=period,skip=8pt]{caption}

\usepackage{etoolbox}
\patchcmd{\@footnotetext}{\footnotesize}{\small}{}{}

\newcommand{\trilogy@overhang}{0pt}
\newcommand{\widetablesetup}{%
  \setlength{\LTleft}{-\trilogy@overhang plus 1fill}%
  \setlength{\LTright}{-\trilogy@overhang plus 1fill}%
  \setlength{\linewidth}{\dimexpr\textwidth+2\dimexpr\trilogy@overhang\relax\relax}}

\usepackage[hidelinks,bookmarksnumbered=true]{hyperref}
\usepackage{bookmark}
\hypersetup{pdfauthor={},pdfpagemode=UseNone,pdfdisplaydoctitle=true,
  pdfstartview={FitH \hypercalcbp{\paperheight}}}

\newcommand{\trilogyseries}{Notes on Spin Glasses}
\newcommand{\trilogytitlepage}[3]{%
  \hypersetup{pageanchor=false}%
  \begin{titlepage}
  \centering\normalfont
  \vspace*{1.7in}
  {\large\trilogy@spacedsc{\trilogyseries}\par}
  \vspace{12pt}
  {\normalsize\itshape Volume #1\par}
  \vspace{1.05in}
  {\fontsize{28}{35}\selectfont #2\par}
  \vspace{24pt}
  {\Large\itshape #3\par}
  \vfill
  \end{titlepage}%
  \hypersetup{pageanchor=true}}

\makeatother
\usepackage[nameinlink,capitalize,noabbrev]{cleveref}
\usepackage{aliascnt}
\hypersetup{pdftitle={The Negative Spherical Perceptron},pdfsubject={Capacity, Isostatic Jamming, and Full Replica Symmetry Breaking},pdfauthor={P. M. Aronow and Patrick Lopatto}}
\counterwithin*{chapter}{part}
\numberwithin{equation}{chapter}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[chapter]
\newaliascnt{proposition}{theorem}
\newtheorem{proposition}[proposition]{Proposition}
\aliascntresetthe{proposition}
\newaliascnt{lemma}{theorem}
\newtheorem{lemma}[lemma]{Lemma}
\aliascntresetthe{lemma}
\newaliascnt{corollary}{theorem}
\newtheorem{corollary}[corollary]{Corollary}
\aliascntresetthe{corollary}
\theoremstyle{definition}
\newaliascnt{definition}{theorem}
\newtheorem{definition}[definition]{Definition}
\aliascntresetthe{definition}
\theoremstyle{remark}
\newaliascnt{remark}{theorem}
\newtheorem{remark}[remark]{Remark}
\aliascntresetthe{remark}
\crefname{theorem}{Theorem}{Theorems}
\crefname{proposition}{Proposition}{Propositions}
\crefname{lemma}{Lemma}{Lemmas}
\crefname{corollary}{Corollary}{Corollaries}
\crefname{definition}{Definition}{Definitions}
\crefname{remark}{Remark}{Remarks}
\crefname{part}{Part}{Parts}
\crefname{figure}{Figure}{Figures}
\crefname{chapter}{Chapter}{Chapters}
\crefname{appendix}{Appendix}{Appendices}
\crefname{section}{\S}{\S\S}
\crefname{subappendix}{\S}{\S\S}
\AtBeginDocument{%
  \crefformat{section}{\S#2#1#3}%
  \crefmultiformat{section}{\S\S#2#1#3}{ and~#2#1#3}{, #2#1#3}{, and~#2#1#3}%
  \crefrangeformat{section}{\S\S#3#1#4--#5#2#6}%
  \Crefformat{section}{\S#2#1#3}%
  \Crefmultiformat{section}{\S\S#2#1#3}{ and~#2#1#3}{, #2#1#3}{, and~#2#1#3}%
  \Crefrangeformat{section}{\S\S#3#1#4--#5#2#6}%
  \crefformat{subappendix}{\S#2#1#3}%
  \crefmultiformat{subappendix}{\S\S#2#1#3}{ and~#2#1#3}{, #2#1#3}{, and~#2#1#3}%
  \crefrangeformat{subappendix}{\S\S#3#1#4--#5#2#6}%
  \Crefformat{subappendix}{\S#2#1#3}%
  \Crefmultiformat{subappendix}{\S\S#2#1#3}{ and~#2#1#3}{, #2#1#3}{, and~#2#1#3}%
  \Crefrangeformat{subappendix}{\S\S#3#1#4--#5#2#6}%
}

\crefname{enumi}{}{}

\makeatletter
\newcommand{\npp@noteblock}[2]{%
  \ifx\relax#1\relax\else{\centering\trilogy@spacedsc{#1}\par}\vspace{6pt}\fi
  {\centering
   \begin{minipage}{0.84\textwidth}\small\normalfont\setlength{\parindent}{1.5em}%
     \noindent\ignorespaces#2\end{minipage}\par}}
\NewEnviron{partabstract}{\global\let\npp@abstract\BODY}
\let\npp@abstract\@empty
\newcommand{\npp@partabstract}{%
  \ifx\npp@abstract\@empty\else
    \par\vspace{36pt}%
    \npp@noteblock{}{\npp@abstract}%
    \global\let\npp@abstract\@empty
  \fi}
\NewEnviron{authorsnote}{%
  \clearpage\thispagestyle{empty}%
  \vspace*{\stretch{2}}%
  \npp@noteblock{Authors' note}{\BODY}%
  \vspace*{\stretch{3}}%
  \clearpage}
\titleformat{\part}[display]
  {\normalfont\centering}
  {\large\trilogy@spacedsc{\partname\ \thepart}}
  {22pt}
  {\fontsize{22}{28}\selectfont}
  [\npp@partabstract]
\titlecontents{part}[4.6em]
  {\addvspace{16pt plus 2pt}\normalfont\hyphenpenalty=10000\exhyphenpenalty=10000\relax\filright}
  {\contentslabel[\trilogy@spacedsc{\partname\ \thecontentslabel}]{4.6em}}
  {\hspace*{-4.6em}}
  {\hfill\contentspage}
  [\addvspace{4pt}]
\newcommand{\npp@runin}{\par\addvspace{7pt plus 2pt minus 1pt}\noindent}
\newcommand{\proofstep}[2]{\npp@runin{\scshape Step~#1.}\enspace{\itshape #2}\enspace\ignorespaces}
\newcommand{\proofpart}[1]{\npp@runin{\itshape #1}\enspace\ignorespaces}
\renewcommand{\chaptermark}[1]{\trilogy@lookup{#1}%
  \if@mainmatter
    \markboth{\trilogy@hd{}{\upshape\trilogy@spacedsc{\partname\ \thepart}}}{}%
  \else
    \markboth{\trilogy@hd{}{\trilogy@headtext}}{}%
  \fi}
\newcommand{\npptitlepage}[3]{%
  \hypersetup{pageanchor=false}%
  \begin{titlepage}
  \centering\normalfont
  \vspace*{1.7in}
  {\large\strut\par}
  \vspace{1.05in}
  {\fontsize{28}{35}\selectfont #1\par}
  \vspace{24pt}
  {\Large\itshape #2\par}
  \vspace{1.1in}
  {\Large\def\\{\par\vspace{10pt}}#3\par}
  \vfill
  \end{titlepage}%
  \hypersetup{pageanchor=true}}
\makeatother

\newcommand{\R}{\mathbb R}
\newcommand{\N}{\mathbb N}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\1}{\mathbf 1}
\newcommand{\e}{\mathrm e}
\newcommand{\eps}{\varepsilon}
\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\abs}[1]{\lvert#1\rvert}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\Cov}{Cov}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\Law}{Law}
\DeclareMathOperator{\Lip}{Lip}

\DeclareMathOperator{\CS}{CS}

\DeclareMathOperator*{\argmin}{argmin}
\newcommand{\cU}{\mathcal U}
\newcommand{\cP}{\mathcal P}
\newcommand{\cL}{\mathcal L}
\newcommand{\cH}{\mathcal H}
\newcommand{\cT}{\mathcal T}
\newcommand{\cF}{\mathcal F}
\newcommand{\RS}{\mathrm{RS}}
\newcommand{\PRS}{\cP^{\RS}}
\newcommand{\kc}{\kappa_{\mathrm c}}
\newcommand{\kRS}{\kappa_{\mathrm{RS}}}
\newcommand{\kd}{\kappa_{\mathrm d}}
\newcommand{\kJ}{\kappa_{\mathrm J}}
\newcommand{\Rbar}{\bar R}

\newcommand{\bG}{\mathbf G}
\newcommand{\cA}{\mathcal A}

\newcommand{\cE}{\mathcal E}
\newcommand{\cG}{\mathcal G}
\newcommand{\cI}{\mathcal I}
\newcommand{\cK}{\mathcal K}
\newcommand{\cM}{\mathcal M}
\newcommand{\cQ}{\mathcal Q}
\newcommand{\cR}{\mathcal R}
\newcommand{\cW}{\mathcal W}

\newcommand{\td}{t_{\mathrm d}}
\newcommand{\thd}{\theta_{\mathrm d}}
\newcommand{\qd}{q_{\mathrm d}}
\newcommand{\Dtop}{D_{\mathrm{top}}}
\newcommand{\ellmin}{\ell_{\min}}
\newcommand{\cN}{\mathcal N}
\newcommand{\rsF}{F_{\RS}}
\newcommand{\rsH}{H_{\RS}}
\newcommand{\rsS}{\mathcal S}

\begin{document}
\frontmatter
\npptitlepage{The Negative\\ Spherical Perceptron}{Capacity, Isostatic Jamming, and\\ Full Replica Symmetry Breaking}{P.\ M.\ Aronow\\ Patrick Lopatto}
\begin{authorsnote}
This manuscript is the result of a methodological experiment in using large
language models to develop the rigorous mathematical theory of the negative
perceptron, which has received significant attention in the physics literature
as an accessible model for studying jamming and related phenomena.

With the exception of this note, the entire document is machine written. We
have taken care to supervise this writing to ensure that the proofs meet a
minimum standard of readability and that previous literature is appropriately
cited. However, the resulting document still leaves much to be desired in terms
of exposition and overall coherence. We are nonetheless releasing this
manuscript on Hexagon to disseminate the results as quickly as possible,
because we believe they may be of interest to the mathematics and physics
communities.

We plan to take some time to write the results in this manuscript carefully for
publication. While we focus on writing, we do not intend to produce further
results for the negative perceptron. However, we invite readers to do so,
because we believe there is much more to be done. Notably, it remains to
establish the scaling solution of Franz, Parisi, Sevelev, Urbani, and Zamponi
\cite{FPSUZ2017} for the Parisi minimizers as $\kappa \uparrow \kc$ and the
predictions that follow from it. We welcome emails from anyone who obtains such
results and will update the references accordingly. We also welcome
suggestions concerning mathematical corrections, omitted citations, and
attribution of ideas.

P.L.\ was partially supported by NSF grant DMS-2450004.
\end{authorsnote}
\tableofcontents
\chapter*{Notation}
\addcontentsline{toc}{chapter}{Notation}

\noindent\textbf{Shared notation.} Both Parts use the following. $G$ is a
standard Gaussian variable, $\phi$ and $\Phi$ are its density and distribution
function, $R=\phi/\Phi$, $\Rbar(z)=z+R(z)$, $V=R\Rbar$, $m(k)=\E(k-G)_+^2$, and
$m_1(k)=\E(k-G)_+$. An order parameter is a right-continuous nondecreasing
$\gamma:[0,1]\to[0,1]$ with $\gamma=1$ near one; $\mu_\gamma$ is the measure with
distribution function $\gamma$, $Q_\gamma$ (often written $Q$) is the top of its
support, $\delta=1-Q_\gamma$, and $\lambda_\gamma(q)=\int_q^1\gamma$; $\1_{[q,1]}$ is a
replica-symmetric order parameter. $\cU$ and $\cU_r$ are the classes of order
parameters, $\cP_\kappa$ is the Parisi functional, $\cP_*(\kappa)$ its infimum (the
\emph{Parisi value} in Part~I), $\PRS_\kappa(q)=\cP_\kappa(\1_{[q,1]})$ Gardner's
replica-symmetric functional, $u$ the solution of the Parisi equation, $X$ the
Parisi diffusion, $D$, $S$, and $\cH_\gamma$ the functions of the first-order
conditions, $\cT_{m,s}$ one Gaussian step of the Parisi recursion, $m_j$ the values of a step order
parameter, $K=(1-r)^{-1}$ the constant of the class $\cU_r$, and $b=\partial_xu$. The margins
are the critical margin $\kc$, Gardner's prediction $\kRS$, and the de Almeida--Thouless
margin $\kd$; near $\alpha=2$ we write $\alpha=2+e$. The \emph{free energy} is
$N^{-1}\log Z_N(U)$ for a soft activation $U$ (Part~I) and $N^{-1}\log V_N(\kappa)$
at a hard margin $\kappa$. In Part~II the \emph{rescaled profile} of $\gamma$ is
$\zeta(s)=\gamma(1-e^2s)$.

\clearpage\noindent The table lists the letters whose meaning differs between
the two Parts. Many letters, for example $\tau$, $\vartheta$, $\rho$, $Y$,
$\varepsilon$, $\eta$, and $c_0,c_1,\dots$, also carry local meanings that are fixed
where they appear.

\begin{center}\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.10\linewidth}>{\raggedright\arraybackslash}p{0.41\linewidth}>{\raggedright\arraybackslash}p{0.41\linewidth}@{}}
\toprule
Symbol & Part~I & Part~II\\
\midrule
$\ell$ & level of the soft penalty $-\beta(\ell-x)_+^2$; width of the top layer near $\alpha=2$ & $\ell(s)$, $\ell_0$: rescaled masses $\lambda_\gamma/e^2$\\
$\beta$ & leaves of the cascade tree; strength of the soft penalty and of the source term & $\beta=\sqrt{(1-q)/q}$ for replica-symmetric order parameters; also $\delta/\lambda$\\
$J$ & $J_\ell(k)=J^k(\ell^{-1}\1_{[1-\ell,1)})$; the level at which two replicas branch & $J^k$: the zero-temperature functional; $\mathcal J$: the jamming coefficient\\
$C_0$ & $-\log\Phi(-1)$; the growth constant $2L$ of an activation & a growth constant for terminal data; the constant in the a priori bound $s_0\le C_0e^{-2/3}$\\
$U$ & the activation & $U=U_\zeta$, the solution in rescaled variables\\
$A$ & a constant bounding an activation; the pattern matrix & $A(\zeta)$, the entropy term of the flat limit; a function $A(k)$ of the margin\\
$K$, $\cK$ & $\norm{U''}_\infty$; the number of atoms of a cascade; an operator-norm constant, $C_{\mathrm{op}}$; $\cK$ a cone or convex set; $K_N$ a polyhedron & $K_e$, a constant; $K=\gamma/\lambda$; $\cK(d_1,S)$, the compact class of profiles\\
$S$, $s$ & $S(q)=\alpha\lambda_\gamma(q)^2\E\,\partial_{xx}u_\gamma(q,X_q)^2$; $s$ a sparsity level & $S_\gamma$, the same; the depth parameter $S$ in $\cK(d_1,S)$ and the bound $S_*$; $s=(1-q)/e^2$, the rescaled overlap\\
$m$ & $m_N(\sigma)$, the minimal margin of $\sigma$ & $m_*$, a bound on $\gamma$ below the top of the support\\
$\zeta$ & $\zeta_l$, conditional means of the response overlap; the limiting overlap law & the rescaled profile\\
$b$ & also the rows $b_a=g_a/\sqrt N$ and the top precision $b$ of a cascade & only $b=\partial_xu$\\
\bottomrule
\end{tabular}
\end{center}
\mainmatter
\begin{partabstract}
We study the spherical perceptron with Gaussian patterns at negative margins,
a mean-field model of jamming in which the set of solutions is not convex. We
prove the Parisi formula for its free energy for bounded-above $C^2$ activations
with bounded second derivative and either bounded first derivative or concavity,
without any monotonicity assumption on the activation. For every constraint
density $\alpha>2$, we show that the normalized logarithm of the volume of
solutions converges in probability to the Parisi value at every margin below
a critical margin $\kappa_{\mathrm c}(\alpha)<0$, that this value tends to
$-\infty$ continuously as the margin increases to $\kappa_{\mathrm c}(\alpha)$,
and that the largest achievable margin converges in probability to
$\kappa_{\mathrm c}(\alpha)$. At sufficiently negative margins, Gardner's
replica-symmetric formula for the free energy is exact. For $\alpha$ slightly
above two, the limit $\kappa_{\mathrm c}(\alpha)$ lies below Gardner's prediction by at
least a constant times $(\alpha-2)^3$; with Part~II, this order is exact. At the optimal margin, with probability
exponentially close to one, every optimal configuration has exactly $N$
contacts: the jamming point is isostatic. The empirical gap measures of optimal
configurations, normalized by $N$, converge weakly in probability to a
deterministic measure with an atom of mass exactly one at zero. At a fixed
margin below $\kappa_{\mathrm c}(\alpha)$, the gap statistics of all but an
exponentially small fraction of the feasible set are given by the Parisi
diffusion.
\end{partabstract}
\part{Parisi formula, capacity, and isostaticity for the negative spherical perceptron}

\chapter{Introduction}\label{I:sec:intro}

The perceptron is the simplest model of a neural network and a basic example
of a random constraint satisfaction problem. Given $M$ random patterns
$g_1,\dots,g_M\in\R^N$ and a margin $\kappa\in\R$, the spherical perceptron
asks for a vector $\sigma$ on the sphere of radius $\sqrt N$ such that
\[
 \frac{g_a\cdot\sigma}{\sqrt N}\ge\kappa\qquad\text{for every }a\le M .
\]
Two questions are classical: how large the set of such vectors is, and what
the largest achievable margin is when $M/N\to\alpha$. Gardner and Derrida
computed the answers with the replica method, under the assumption of replica
symmetry \cite{Gardner1988,GardnerDerrida1988}. In particular, Gardner's
formula predicts that the largest achievable margin converges to the solution
$\kRS(\alpha)$ of
\[
 \alpha\,\E(\kRS-G)_+^2=1,
\]
where $G$ is a standard Gaussian variable.

For $\kappa\ge0$ each constraint cuts out a geodesically convex spherical cap,
and replica symmetry is expected to hold throughout the satisfiable phase. In
this regime Gardner's formula for the free energy was proved by
Shcherbina and Tirozzi \cite{ShcherbinaTirozzi2003} and by Talagrand
\cite[Chapter~8]{TalagrandVolII}, and Stojnic gave another proof of the
formula for the capacity \cite{Stojnic2013Gardner}.
For $\kappa<0$, which is the relevant regime
when $\alpha>2$, each constraint removes a cap smaller than a hemisphere, and
the feasible set is a nonconvex intersection of the complements of such caps.
Franz and Parisi proposed this \emph{negative spherical perceptron} as the
simplest model of jamming \cite{FranzParisi2016}. Franz, Parisi, Sevelev,
Urbani, and Zamponi argued that its satisfiability threshold belongs to the same
universality class as the jamming transition of hard spheres in infinite
dimension \cite{FPSUZ2017}. The same model describes linear classification with
a negative margin, a basic example of an overparametrized learning problem
\cite{FranzHwangUrbani2019,MontanariZhongZhou2024}.

In the physical picture, replica symmetry is lost at negative margins before
the satisfiability threshold is reached. The stability of the
replica-symmetric solution of the perceptron was studied in
\cite{GardnerDerrida1988,Bouten1994}. Close to $\kappa=0$ replica symmetry is
lost at a de Almeida--Thouless line \cite{AlmeidaThouless1978}, through a
continuous transition to full replica symmetry breaking in the sense of Parisi
\cite{Parisi1979,Parisi1980Sequence}, and the whole jamming line lies in the
broken phase \cite{FranzParisi2016,FPSUZ2017}. The physics literature therefore
predicts that Gardner's formula for the critical margin is exact only for
$\kappa\ge0$. At the critical margin, jammed configurations are predicted to be
\emph{isostatic}: they are in contact with as many constraints as there are
degrees of freedom. Franz and Parisi predicted that jamming is hypostatic in the
convex regime $\kappa>0$ and isostatic in the nonconvex regime $\kappa<0$
\cite{FranzParisi2016}; for the isostatic counting in jammed packings see
\cite{Alexander1998,Moukarzel1998}. The gaps and contact forces of jammed
configurations are predicted to have power-law distributions with
universal exponents \cite{CKPUZ2014,CKPUZ2014JSM,FranzParisi2016,FPSUZ2017,ParisiUrbaniZamponi2020},
related to marginal stability \cite{Wyart2012,ParisiZamponi2026} and to the jamming of soft
spheres \cite{OHern2003}. Annesi, Malatesta, and Zamponi computed the
satisfiability threshold numerically from the equations of full replica
symmetry breaking, and located
the region of the phase diagram in which the overlap distribution of typical
solutions has connected support \cite{AnnesiMalatestaZamponi2025}.

Rigorous results for negative margins have so far been partial. In
\cite{Stojnic2013Gardner}, Stojnic used Gordon's comparison inequality
\cite{GordonY1985} to show that Gardner's formula gives an upper bound on the
capacity at every margin. He also proved a sharper bound by applying Gordon's
inequality to an exponential of the cost; its improvement over the
replica-symmetric bound was shown numerically \cite{Stojnic2013}. El Alaoui and
Sellke conjectured that the Parisi variational problem for the hard-margin
perceptron, in the form used below, gives the free energy and the capacity
\cite[Conjecture~1]{ElAlaouiSellke2022}; they trace this conjecture to
\cite{FPSUZ2017}. Assuming that some Parisi minimizer $\gamma$ has no overlap
gap, and given oracle access to it, their algorithm constructs vectors of norm
close to $\sqrt{Q_\gamma N}$ with a small vector of constraint violations, where
$Q_\gamma<1$ is the top of the support of $\gamma$
\cite[Theorem~1]{ElAlaouiSellke2022}; see also \cite{AlaouiMontanariSellke2021}.
Montanari, Zhong, and Zhou proved upper and lower bounds on the capacity that
agree to leading order as $\kappa\to-\infty$, and studied its algorithmic
tractability \cite{MontanariZhongZhou2024}. Their upper bound
\cite[Theorem~4.2]{MontanariZhongZhou2024} shows that
Gardner's prediction overestimates the capacity when $\alpha$ is large. Near
$\alpha=2$, where $\kRS(\alpha)$ is close to zero, the cited bounds do not
quantify this separation. Stojnic later proposed a characterization of the
capacity through fully lifted random duality theory, and computed the
resulting values numerically at finite levels of a stationarized lifting
\cite{Stojnic2023}.
Huang, Sellke, and Sun characterized the empirical distributions of the margins
that algorithms with dimension-free Lipschitz dependence on the Gaussian data
can achieve \cite{HuangSellkeSun2026}.

For the Ising perceptron, where $\sigma\in\{-1,1\}^N$, the capacity predicted
by Krauth and M\'ezard \cite{KrauthMezard1989} was studied by Ding and Sun and
by Huang, who proved lower and upper bounds matching the prediction, subject in
part to numerical conditions \cite{DingSun2025,Huang2024}. Xu proved a sharp
threshold for the Ising perceptron with Bernoulli disorder \cite{Xu2021}. At
small constraint densities, Talagrand proved that the free energy of the Ising
perceptron is given by the replica-symmetric formula, for a class of
activations that includes the one-sided threshold
\cite{Talagrand2000HalfSpaces}, \cite[Chapter~2]{TalagrandVolI},
\cite[Chapter~9]{TalagrandVolII}; his treatment of the Shcherbina--Tirozzi
model, whose spins are continuous, is in \cite[Chapter~3]{TalagrandVolI}.
Bolthausen, Nakajima, Sun, and Xu gave another proof of this replica-symmetric formula,
for a larger class of activations
\cite{BolthausenNakajimaSunXu2022}. In the Bayes-optimal
(teacher--student) setting, replica-symmetric formulas for perceptron-type
generalized linear models were established by Barbier, Krzakala, Macris,
Miolane, and Zdeborov\'a \cite{BarbierEtAl2019}.

The Parisi formula for mean-field spin glasses was predicted in
\cite{Parisi1979,Parisi1980Sequence} (see also
\cite{mezard1987spin,charbonneau2023spin}) and
proved by Guerra and Talagrand for the Sherrington--Kirkpatrick model
\cite{Guerra2003,Talagrand2006}. Talagrand and W.-K.\ Chen proved the
Crisanti--Sommers formula \cite{CrisantiSommers1992} for spherical models,
the latter through the Aizenman--Sims--Starr scheme
\cite{Talagrand2006Spherical,Chen2013,AizenmanSimsStarr2003}, and Panchenko
proved the formula for general mixed $p$-spin models, building on the
ultrametricity theorem \cite{Panchenko2013Ultrametricity,Panchenko2014Parisi,PanchenkoBook}. The
perceptron differs from these models in a basic way. Its Hamiltonian
$\sum_aU(g_a\cdot\sigma/\sqrt N)$ is a nonlinear function of Gaussian fields,
and it is not itself a Gaussian process in $\sigma$. Structurally the model is
closer to multi-species or bipartite spin glasses, with one species formed by
the coordinates and the other by the constraints. For such models Guerra's
interpolation gives an upper bound when the interaction is convex
\cite{BarraContucciMingioneTantari2015,Panchenko2015,BatesSohn2022EJP}. The
matching lower bound by the Aizenman--Sims--Starr scheme requires
synchronization of the overlaps of the species \cite{Panchenko2015,Panchenko2018Vector},
and it needs no convexity, for Ising spins \cite{Panchenko2015} and for spherical
spins \cite{BatesSohn2022EJP}; see also \cite{BatesSohn2022CMP,BatesSohn2025}. The
interaction of the bipartite model, which the perceptron resembles, is not
convex. For spherical bipartite models see
\cite{AuffingerChen2014Bipartite,Subag2023Bipartite,Kivimae2023}. Mourrat
proved that the solution of an infinite-dimensional Hamilton--Jacobi equation
bounds the free energy of bipartite models from above, and conjectured that it
is the limit \cite{Mourrat2021}; see also \cite{DominguezMourrat2024}. Our
upper bound follows the proof of the upper bound in \cite{Mourrat2021}. That
work also contains a quantitative synchronization estimate for pairs of overlap
arrays, which is an input to both bounds below. Mourrat later proved an upper
bound of the same kind for vector spin glasses whose energy is a Gaussian field
\cite{Mourrat2023Vector}; the energy $\sum_aU(g_a\cdot\sigma/\sqrt N)$ is not
of this form. For nonconvex vector models, H.-B.\ Chen and Mourrat showed that
the limit of the free energy, if it exists, is a critical value of a
Parisi-type functional \cite{ChenMourrat2025}, and H.-B.\ Chen proved the same
for nonconvex multi-species models \cite{HBChen2026}. H.-B.\ Chen, Issa, and
Mourrat identified the free energy of nonconvex multi-species models with
centered Ising spins \cite{ChenIssaMourrat2026}. H.-B.\ Chen and Mourrat then
identified the limit of the free energy of all multi-species spherical spin
glasses, with no convexity assumption \cite{ChenMourrat2026Spherical}. Ho
proved that the enriched free energy of vector spin glasses converges without
convexity, so the critical-point representation of H.-B.\ Chen and Mourrat
holds without assuming convergence \cite{Ho2026}.

Our contribution is a Parisi formula for the free energy, an identification of
the limit of the largest achievable margin, and a description of the gap
statistics and contacts of optimal configurations for the negative spherical
perceptron. We prove the Parisi formula for
smooth activations, including activations that are neither monotone nor
concave (\Cref{I:thm:parisi}). For $\alpha>2$ we identify the exponential
volume of the feasible set at every margin below the critical margin
$\kc(\alpha)$ of the Parisi functional, and we prove that the largest
achievable margin converges to $\kc(\alpha)$ (\Cref{I:thm:capacity}). For
$\alpha$ slightly above two, we show that $\kc(\alpha)$ lies below Gardner's
prediction by at least a constant times $(\alpha-2)^3$ (\Cref{I:thm:gardner}).
Combined with the matching upper bound on $\kRS-\kc$ (Part~II,
\Cref{II:thm:thresholds}), this order is exact (\Cref{I:cor:thresholds}).

Our main result on the geometry of solutions concerns the configurations of
maximal margin. With probability exponentially close to one, every optimal
configuration has exactly $N$ contacts. All
configurations whose margin is close to optimal share a deterministic limiting
distribution of gaps, and this distribution has an atom of mass exactly one at
zero (\Cref{I:thm:gaps}). Thus, in the limit, no macroscopic set of constraints
beyond the $N$ contacts accumulates near contact. This is a rigorous form of
the predicted isostaticity of the jamming point recalled above. The link between
the random model and the limiting gap law is a collapse of Parisi minimizers.
As the margin increases to $\kc(\alpha)$, the minimal value of the Parisi
functional tends to $-\infty$ continuously, and the mass of every minimizer
(defined in \Cref{I:sec:model}) tends to zero at a power rate
(\Cref{I:thm:jamming}). This is a rigorous counterpart of the physical
picture of jamming, in which the overlap of solutions tends to one and the
weight of the overlaps below any fixed level tends to zero
\cite{FranzParisi2016}.

\section{Model and the Parisi functional}\label{I:sec:model}

Fix $\alpha>0$ and integers $M=M_N$ with $M_N/N\to\alpha$. Let
$\bG=(g_{ai})_{a\le M,\,i\le N}$ have independent standard Gaussian entries,
write $g_a$ for its $a$-th row, and put $b_a=g_a/\sqrt N$. Let $\mu_N$ be the
uniform probability measure on
\[
 S_N=\{\sigma\in\R^N:\norm\sigma^2=N\}.
\]
For $\sigma\in S_N$, the number $b_a\cdot\sigma$ is the \emph{margin} of the
constraint $a$ at $\sigma$; for each fixed $\sigma\in S_N$ it is a standard
Gaussian variable. For an activation $U:\R\to[-\infty,\infty)$ that is bounded
above, define
\begin{equation}\label{I:eq-model}
 \begin{split}
 Z_N(U)&=\int_{S_N}\exp\Big\{\sum_{a=1}^MU(b_a\cdot\sigma)\Big\}\,\mu_N(\dd\sigma),\\
 f_N(U)&=\frac1N\log Z_N(U),\qquad F_N(U)=\E f_N(U).
 \end{split}
\end{equation}
For a margin $\kappa\in\R$, the feasible set, its volume, and the largest
achievable margin are
\begin{equation}\label{I:eq-hard-model}
 \begin{split}
 S_N(\kappa)&=\{\sigma\in S_N:b_a\cdot\sigma\ge\kappa\text{ for all }a\le M\},\\
 V_N(\kappa)&=\mu_N(S_N(\kappa)),
 \qquad
 \kappa_N=\max_{\sigma\in S_N}\min_{a\le M}b_a\cdot\sigma .
 \end{split}
\end{equation}
We use the convention $\log0=-\infty$. Thus $V_N(\kappa)=Z_N(H_\kappa)$ for the
hard constraint $H_\kappa(x)=\log\1_{\{x\ge\kappa\}}$. For $\sigma\in S_N$ let
$m_N(\sigma)=\min_{a\le M}b_a\cdot\sigma$, so that $\kappa_N=\max_{S_N}m_N$. The
\emph{gaps} of $\sigma$ are the numbers $b_a\cdot\sigma-m_N(\sigma)\ge0$, and the
\emph{empirical gap measure} of $\sigma$ is
\[
 \nu_{N,\sigma}=\frac1N\sum_{a=1}^M\delta_{\,b_a\cdot\sigma-m_N(\sigma)},
\]
a measure on $[0,\infty)$ of total mass $M/N$. A constraint with gap zero is
called a \emph{contact} of $\sigma$.

An \emph{order parameter} is a nondecreasing, right-continuous function
$\gamma:[0,1]\to[0,1]$ that is identically one on $[\bar q,1]$ for some
$\bar q<1$. We write $\cU$ for the set of order parameters and
\[
 Q_\gamma=\inf\{q\in[0,1]:\gamma(q)=1\}<1,
 \qquad
 \lambda_\gamma(q)=\int_q^1\gamma(t)\dd t .
\]
Thus $\gamma$ is the distribution function of a probability measure $\mu_\gamma$
on $[0,Q_\gamma]$, and $Q_\gamma$ is the top of its support. We call
$\lambda_\gamma(0)$ the \emph{mass} of $\gamma$. Given $\gamma\in\cU$ and an
activation $U$, let $u_\gamma=u_\gamma(q,x;U)$ solve the \emph{Parisi equation}
\begin{equation}\label{I:eq-pde}
 \partial_qu_\gamma+\frac12\partial_{xx}u_\gamma
 +\frac{\gamma(q)}2(\partial_xu_\gamma)^2=0,
 \qquad u_\gamma(1,x;U)=U(x).
\end{equation}
When $\gamma$ is a step function, \eqref{I:eq-pde} is solved by an explicit
backward recursion of Gaussian integrals, the Cole--Hopf transformation
\cite{Hopf1950,Cole1951} on each step; for general $\gamma$, and for the
terminal data used in this part, the solution is defined by approximation. Both are
recalled in \Cref{I:sec:functional}. For the Sherrington--Kirkpatrick model
these constructions are in \cite{Parisi1980Sequence,Duplantier1981,Guerra2001,Guerra2003} and
\cite{JagannathTobasco2016}. The \emph{Crisanti--Sommers entropy}
\cite{CrisantiSommers1992,Talagrand2006Spherical} and the \emph{Parisi
functional} are
\begin{equation}\label{I:eq-parisi}
 \begin{split}
 \CS(\gamma)&=\frac12\int_0^{\bar q}\frac{\dd q}{\lambda_\gamma(q)}
 +\frac12\log(1-\bar q),\\
 \cP_U(\gamma)&=\alpha u_\gamma(0,0;U)+\CS(\gamma),
 \qquad
 \cP_*(U)=\inf_{\gamma\in\cU}\cP_U(\gamma),
 \end{split}
\end{equation}
where $\bar q$ is any number in $[Q_\gamma,1)$. The value of $\CS(\gamma)$ does
not depend on this choice, since $\lambda_\gamma(q)=1-q$ on $[Q_\gamma,1]$.
The first term in $\cP_U(\gamma)$ accounts for the constraints and the second
for the spherical entropy.

For the hard constraint, let $\phi$ and $\Phi$ denote the standard Gaussian
density and distribution function. For $\gamma\in\cU$, $\bar q\in[Q_\gamma,1)$
and $\kappa\in\R$, let $u_\gamma(q,x;\kappa)$ solve \eqref{I:eq-pde} on
$[0,\bar q]\times\R$ with the terminal datum
\begin{equation}\label{I:eq-hard-terminal}
 u_\gamma(\bar q,x;\kappa)=\log\Prob\bigl\{x+\sqrt{1-\bar q}\,G\ge\kappa\bigr\}
 =\log\Phi\Big(\frac{x-\kappa}{\sqrt{1-\bar q}}\Big),
\end{equation}
where $G$ is a standard Gaussian variable, and set
\begin{equation}\label{I:eq-kappac}
 \begin{split}
 \cP_\kappa(\gamma)&=\alpha u_\gamma(0,0;\kappa)+\CS(\gamma),\qquad
 \cP_*(\kappa)=\inf_{\gamma\in\cU}\cP_\kappa(\gamma),\\
 \kc(\alpha)&=\sup\{\kappa\in\R:\cP_*(\kappa)>-\infty\}.
 \end{split}
\end{equation}
Again the value does not depend on $\bar q\in[Q_\gamma,1)$. The terminal
datum \eqref{I:eq-hard-terminal} is what one obtains by running the equation
with $U=H_\kappa$ from time $1$ to time $\bar q$ with $\gamma=1$, which avoids
a singular terminal problem. This variational problem appears in the physics
literature \cite{FranzParisi2016,FPSUZ2017}, and it was stated in the form
\eqref{I:eq-hard-terminal}--\eqref{I:eq-kappac} by El Alaoui and Sellke
\cite{ElAlaouiSellke2022}. For the terminal datum
\eqref{I:eq-hard-terminal}, they constructed a classical solution of
\eqref{I:eq-pde}, with bounds on its derivatives, and proved that its
derivatives depend continuously on $\gamma$
\cite[Section~4]{ElAlaouiSellke2022}. We call $\cP_*(\kappa)$ the
\emph{Parisi value} and $\kc(\alpha)$ the \emph{critical margin}.

The replica-symmetric order parameters $\1_{[q,1]}$, $q\in[0,1)$, give
Gardner's replica-symmetric functional:
\begin{equation}\label{I:eq-RS}
 \PRS_\kappa(q)=\cP_\kappa(\1_{[q,1]})
 =\alpha\E\log\Phi\Big(\frac{\sqrt q\,G-\kappa}{\sqrt{1-q}}\Big)
 +\frac q{2(1-q)}+\frac12\log(1-q).
\end{equation}
Recall that $\kRS(\alpha)$ is the unique solution of $\alpha\E(\kRS-G)_+^2=1$.
It is Gardner's prediction for the limit of $\kappa_N$ \cite{Gardner1988}, and
$\kRS(\alpha)<0$ if and only if $\alpha>2$, since $\E G_-^2=\frac12$. The value
$\alpha=2$ at $\kappa=0$ is Cover's capacity of the perceptron \cite{Cover1965}.

Finally, for $\gamma\in\cU$ and $\kappa\in\R$ we define the \emph{Parisi
diffusion} $X=X^{\gamma,\kappa}$ as follows. On $[0,Q_\gamma]$ it is the unique
strong solution of
\begin{equation}\label{I:eq-diffusion}
 \dd X_q=\gamma(q)\,\partial_xu_\gamma(q,X_q;\kappa)\dd q+\dd B_q,
 \qquad X_0=0,
\end{equation}
for a standard Brownian motion $B$. Conditionally on $(X_q)_{q\le Q_\gamma}$, the
endpoint $X_1$ has the law of $X_{Q_\gamma}+\sqrt{1-Q_\gamma}\,G$ conditioned on
the event $\{X_{Q_\gamma}+\sqrt{1-Q_\gamma}\,G\ge\kappa\}$, where $G$ is a standard
Gaussian variable independent of $B$. The equation \eqref{I:eq-diffusion} is
well posed by \Cref{I:pf:apriori,I:pf:coef-cont}. For mixed $p$-spin models this
diffusion appears in the work of Auffinger and W.-K.\ Chen
\cite[Theorem~3 and~(17)]{AuffingerChen2015Uniqueness}, and for the terminal datum
\eqref{I:eq-hard-terminal} it appears in \cite[(2.8)]{ElAlaouiSellke2022}. For step
order parameters,
$X$ observed at the breakpoints of $\gamma$ and at time $1$ is a Markov chain with
explicit tilted Gaussian transitions (\Cref{I:gap:diffusion}). The variable
$X_1-\kappa\ge0$ plays the role of the gap of a typical constraint.

\section{Main results}\label{I:sec:results}

Our first result is the Parisi formula for smooth activations. We consider two
classes of activations:
\begin{enumerate}[label=\textup{(\Alph*)}]
\item\label{I:class-A} $U\in C^2(\R)$, $\sup U<\infty$, and
 $\norm{U'}_\infty+\norm{U''}_\infty<\infty$;
\item\label{I:class-B} $U\in C^2(\R)$ is concave, $\sup U<\infty$, and
 $\norm{U''}_\infty<\infty$.
\end{enumerate}
No sign condition is imposed on $U'$ in class~\ref{I:class-A}, and the
activations in class~\ref{I:class-B} may tend to $-\infty$ quadratically.

\begin{theorem}\label{I:thm:parisi}
Let $\alpha>0$ and let $U$ belong to class~\ref{I:class-A} or
class~\ref{I:class-B}. Then
\[
 \lim_{N\to\infty}F_N(U)=\cP_*(U),
 \qquad f_N(U)\longrightarrow\cP_*(U)\quad\text{in probability}.
\]
Moreover, the infimum defining $\cP_*(U)$ is attained, and every minimizer
$\gamma$ satisfies $Q_\gamma\le r_U$, where $r_U<1$ is an explicit number
depending only on $\alpha$ and $U$, defined in \eqref{I:pp:rU}. If $U$ belongs to
class~\ref{I:class-A}, then $r_U\le\alpha\norm{U'}_\infty^2/(1+\alpha\norm{U'}_\infty^2)$.
\end{theorem}

Class~\ref{I:class-A} contains activations that are neither monotone nor
concave. This generality is used for the gaps: adding a bounded source term to
a smooth approximation of the hard wall destroys monotonicity and concavity.
Class~\ref{I:class-B} contains smooth concave penalties comparable to
$-\beta(\ell-x)_+^2$, which we use to pass to hard constraints. The bound on
$Q_\gamma$ says that the minimizers for a smooth activation stay a fixed
distance away from overlap one. For the hard wall this fails as the margin
approaches the critical margin; see \Cref{I:thm:jamming}(iv).

For $\alpha>2$ the critical margin is negative, and the feasible sets
$S_N(\kappa)$ with $\kappa<0$ are not convex. Our second result identifies
their exponential volume and the largest achievable margin.

\begin{theorem}\label{I:thm:capacity}
Let $\alpha>2$. Then $-\infty<\kc(\alpha)<0$, and the following statements
hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For every $\kappa<\kc(\alpha)$, $N^{-1}\log V_N(\kappa)\to\cP_*(\kappa)$ in
 probability.
\item $\kappa_N\to\kc(\alpha)$ in probability.
\item For every $\kappa\ge\kc(\alpha)$ and every $C<\infty$,
 $\Prob\{N^{-1}\log V_N(\kappa)>-C\}\to0$.
\end{enumerate}
\end{theorem}

Part (iii) states that the normalized log volume tends to $-\infty$ at the
critical margin itself; it does not assert that $S_N(\kc)$ is empty. The
assumption $\alpha>2$ enters only through the inequality $\kc(\alpha)<0$; for
every $\alpha>0$, part (i) holds at the margins $\kappa<\min\{\kc(\alpha),0\}$
(see the end of \Cref{I:vol:proof}). For $\alpha>2$, parts (i) and (iii) confirm the
free-energy part of a conjecture of El Alaoui and Sellke
\cite[Conjecture~1]{ElAlaouiSellke2022}, and part (ii) confirms its capacity
part in the form $\kappa_N\to\kc(\alpha)$.

The proofs of \Cref{I:thm:capacity} and of the gap theorems below rest on the
following properties of the variational problem, which hold for every
$\alpha>0$. For $\kappa\in\R$ put $C_\kappa=\frac12\bigl(\kappa+\sqrt{\kappa^2+4}\bigr)$,
and let $C_0=-\log\Phi(-1)$.

\begin{theorem}\label{I:thm:jamming}
Let $\alpha>0$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $\cP_*(\kappa)>-\infty$, then the infimum defining $\cP_*(\kappa)$ is
 attained, every minimizer $\gamma$ satisfies $1-Q_\gamma>\e^{2\cP_*(\kappa)}$, and
 the set of minimizers is compact in $L^1([0,1])$.
\item $-\infty<\kc(\alpha)\le\kRS(\alpha)<\infty$. If $\alpha>2$, then
 $\kc(\alpha)<0$.
\item $\cP_*$ is finite, nonincreasing, concave, and continuous on
 $(-\infty,\kc)$, and $\cP_*(\kappa)=-\infty$ for $\kappa\ge\kc$. More precisely,
 with $C_*=C_{\kc}$, for all sufficiently small $\eta>0$,
 \[
 \cP_*(\kc-\eta)\le\frac12\log\eta+\frac12\log(2\alpha C_*)+\frac12 .
 \]
\item If $\cP_*(\kappa)>-\infty$ and $\gamma$ is a minimizer, then
 \[
 \cP_*(\kappa)\ge\frac{1+\alpha}2\log(1-Q_\gamma)-\alpha\bigl(C_0+\log(1+C_\kappa)\bigr).
 \]
 Consequently there are $C,\eta_0>0$, depending only on $\alpha$, such that for
 $0<\eta\le\eta_0$ every minimizer $\gamma$ of $\cP_{\kc-\eta}$ satisfies
 \[
 1-Q_\gamma\le C\eta^{1/(1+\alpha)},\qquad
 \lambda_\gamma(0)\le C\eta^{1/(2+2\alpha)} .
 \]
\item There is $\kappa_0(\alpha)<\kc(\alpha)$ such that, for every
 $\kappa\le\kappa_0(\alpha)$, every minimizer of $\cP_\kappa$ equals
 $\1_{[q,1]}$ for some $q\in(0,1)$. In particular
 $\cP_*(\kappa)=\min_{q\in[0,1)}\PRS_\kappa(q)$. If $\alpha\le1$, the same holds
 for every $\kappa<\kc(\alpha)$.
\end{enumerate}
\end{theorem}

Part (iii) says that the jamming transition is continuous on the exponential
scale: the Parisi value tends to $-\infty$ as the margin increases to $\kc$,
and it does so at least logarithmically fast. Part (iv) shows that a very
negative value pins the top of the support of every minimizer close to one.
Together, (iii) and (iv) give the collapse of minimizers at the critical
margin: their tops tend to one and their masses tend to zero, at power rates.
This collapse is the input for the gap theorems. By part (v) and
\Cref{I:thm:capacity}(i), for $\alpha>2$ and $\kappa\le\kappa_0(\alpha)$,
\[
 \frac1N\log V_N(\kappa)\longrightarrow\min_{q\in[0,1)}\PRS_\kappa(q)
 \quad\text{in probability},
\]
which is Gardner's replica-symmetric formula for the free energy \cite{Gardner1988}.
Thus Gardner's formula holds at sufficiently negative margins; the
margin $\kappa_0(\alpha)$ is not explicit. \Cref{I:thm:jamming} is proved in
\Cref{I:hw:proof-jamming}, and part (v) is \Cref{I:hw:rsdeep}. Two structural facts
behind it hold for every order parameter: an exact value identity
(\Cref{I:fun:value}) and the universal slope bound
$0<\lambda_\gamma(0)\,\partial_xu_\gamma(0,0;\kappa)<C_\kappa$ (\Cref{I:fun:slope}).

Our next result concerns constraint densities slightly above two. There
$\kRS(\alpha)$ is close to zero, and Gardner's prediction is closest to being
correct. We write $\alpha=2+e$.

\begin{theorem}\label{I:thm:gardner}
There are numerical constants $e_0>0$ and $c>0$ such that, for $0<e<e_0$,
\begin{equation}\label{I:eq-gardner}
 \kc(2+e)\le\kRS(2+e)-c\,e^3 .
\end{equation}
\end{theorem}

\Cref{I:thm:gardner} is a statement about the variational problem alone, and it is
proved in \Cref{I:sec:gardner}. Combined with
\Cref{I:thm:capacity}(ii), it gives the following.

\begin{corollary}\label{I:cor:gardner}
Let $e_0$ and $c$ be as in \Cref{I:thm:gardner}, let $0<e<e_0$, and put
$\alpha=2+e$. Then $\kappa_N\to\kc(\alpha)$ in probability, and
$\kc(\alpha)\le\kRS(\alpha)-c\,e^3$. In particular,
\[
 \lim_{N\to\infty}\Prob\Bigl\{\kappa_N\ge\kRS(\alpha)-\frac c2\,e^3\Bigr\}=0 .
\]
\end{corollary}

For large $\alpha$, comparing the asymptotics as $\kappa\to-\infty$ of the
upper bound of Montanari, Zhong, and Zhou, recalled above, with the relation
$\alpha\E(\kRS-G)_+^2=1$ shows that, for all sufficiently large $\alpha$, with
probability tending to one no configuration has margin at least
$\kRS(\alpha)-1/\abs{\kRS(\alpha)}$. Together with \Cref{I:thm:capacity}(ii),
this gives $\kc(\alpha)<\kRS(\alpha)$ for all sufficiently large $\alpha$. \Cref{I:cor:gardner} shows that the failure of Gardner's formula
extends to $\alpha$ close to two, where $\kRS(2+e)=-\frac{\sqrt{2\pi}}8e+O(e^2)$
is itself close to zero (see \eqref{I:cub:krsexp}). The proof of \Cref{I:thm:gardner} evaluates the
functional at an explicit order parameter with two support points near one.

In Part~II we study the minimizers of
$\cP_\kappa$ for $\alpha$ slightly above two. We show that the replica-symmetric
solution loses its stability at a de Almeida--Thouless margin
$\kd(\alpha)<\kc(\alpha)$, and that immediately beyond $\kd(\alpha)$ every
minimizer exhibits full replica symmetry breaking: its Parisi measure is
supported on a nondegenerate interval, with a positive continuous density in the
interior and atoms at both endpoints (Part~II, \Cref{II:thm:main}). We
also determine the distances between the three margins $\kd<\kc<\kRS$
(Part~II, \Cref{II:thm:thresholds}). We now restate the results of that part
that we use.

Let $R=\phi/\Phi$ and $V(z)=R(z)\bigl(z+R(z)\bigr)$, so that $0<V<1$, and put
\[
 c_0=\int_\R V(z)\bigl(1-V(z)\bigr)\dd z,\qquad
 \theta_{\mathrm d}=\frac{(2\pi)^{3/2}}{128\,c_0^2}.
\]
By Part~II, \Cref{II:rs:lem-unique} and \Cref{II:rs:lem-formulas}(c), for $e>0$
sufficiently small and every $\kappa<\kRS(\alpha)$ the function $\PRS_\kappa$
of \eqref{I:eq-RS} has a unique minimizer $q^*(\kappa)$ on $[0,1)$, and
$q^*(\kappa)\in(0,1)$. By Part~II, \Cref{II:prop:crossing}, there is also a
numerical constant $c_2>0$ such that exactly one margin $\kappa\in(\kRS(\alpha)-c_2,\kRS(\alpha))$ satisfies
\[
 \alpha\E V(Z^*)^2=1,\qquad Z^*=\frac{\sqrt{q^*}\,G-\kappa}{\sqrt{1-q^*}},\quad q^*=q^*(\kappa).
\]
This margin is the de Almeida--Thouless margin $\kd(\alpha)$. The displayed
condition says that the replicon eigenvalue of the replica-symmetric solution
vanishes (see \cite{Bouten1994,FPSUZ2017}); on $(\kd,\kRS)$ this eigenvalue is
negative, and the
replica-symmetric solution is unstable (Part~II, \Cref{II:prop:crossing}).
The ordering of thresholds (Part~II, \Cref{II:thm:thresholds}) states that
there are numerical constants $e_0,c,C>0$ such that, for $0<e<e_0$ and $\alpha=2+e$,
\begin{equation}\label{I:eq-II-thresholds}
 \kRS(\alpha)-\kd(\alpha)=\theta_{\mathrm d}\,e^2+O\bigl(e^3\log(1/e)\bigr),
 \qquad
 c\,e^3\le\kRS(\alpha)-\kc(\alpha)\le C\,e^3 .
\end{equation}
The lower bound on $\kRS-\kc$ is \Cref{I:thm:gardner}, which Part~II proves
again through the zero-temperature functional (Part~II, \Cref{II:thm:cubic}).
The upper bound rests on a dual certificate for this zero-temperature version
of the variational problem (Part~II, \Cref{II:rs:thm-dual,II:thm:ordering}). Zero-temperature
Parisi functionals were introduced for the ground state energy of mixed
$p$-spin models by Auffinger and W.-K.\ Chen \cite{AuffingerChen2017GroundState},
and for spherical models by W.-K.\ Chen and Sen \cite{ChenSen2017Spherical} and
by Jagannath and Tobasco \cite{JagannathTobasco2017Spherical}; see also
\cite{JagannathSen2021}. Franz and Parisi described the jamming limit of the
perceptron through the boundary condition that the replica equations take as
the overlap tends to one \cite[(15)]{FranzParisi2016}. Part~II also shows that for
$\kappa\in(\kd(\alpha),\kc(\alpha))$ no minimizer of $\cP_\kappa$ is replica
symmetric (Part~II, \Cref{II:cor:nonrs}). Combining
\Cref{I:thm:capacity,I:thm:jamming} with Part~II, \Cref{II:thm:thresholds}, and
with this absence of replica-symmetric minimizers gives the following.

\begin{corollary}\label{I:cor:thresholds}
Let $e_0,c,C$ be as in \eqref{I:eq-II-thresholds}, let $0<e<e_0$, and put
$\alpha=2+e$. Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\kappa_N\to\kc(\alpha)$ in probability, $c\,e^3\le\kRS(\alpha)-\kc(\alpha)\le C\,e^3$,
 and
 \begin{equation}\label{I:eq-orders}
 \kc(\alpha)-\kd(\alpha)=\theta_{\mathrm d}\,e^2+O\bigl(e^3\log(1/e)\bigr).
 \end{equation}
\item For every $\kappa\in(\kd(\alpha),\kRS(\alpha))$, Gardner's replica-symmetric
 formula $\min_{q\in[0,1)}\PRS_\kappa(q)$ is finite, and there is $\eps>0$ such
 that
 \[
 \Prob\Bigl\{\frac1N\log V_N(\kappa)\le\min_{q\in[0,1)}\PRS_\kappa(q)-\eps\Bigr\}
 \longrightarrow1 .
 \]
\end{enumerate}
\end{corollary}

Part (i) sharpens \Cref{I:cor:gardner} to exact order: the largest achievable
margin converges to a limit that lies below Gardner's prediction by an amount
of exact order $(\alpha-2)^3$, and above the de Almeida--Thouless margin by an
amount of order $(\alpha-2)^2$. The thermodynamic limit is taken at fixed $e$,
and part (i) describes the subsequent behavior of the limit
$\kc(2+e)$ as $e\downarrow0$. Part (ii) shows that Gardner's formula for the
free energy fails on the whole interval $(\kd(\alpha),\kRS(\alpha))$. By
\Cref{I:thm:jamming}(v) it holds at sufficiently negative margins, and by
\Cref{I:thm:capacity}(i) and Part~II, \Cref{II:thm:main}(i), it holds at the
margins in $[\kd(\alpha)-c'e^2,\kd(\alpha)]$ for a numerical constant $c'>0$.
The corollary follows directly from the results
above. Part (i) is \Cref{I:thm:capacity}(ii) together with \eqref{I:eq-II-thresholds},
since $\kc-\kd=(\kRS-\kd)-(\kRS-\kc)$. For part (ii), the minimum of $\PRS_\kappa$
is attained at $q^*(\kappa)$, so it is finite. Let
$\kappa\in(\kd,\kc)$. By \Cref{I:thm:jamming}(i),(iii), minimizers of $\cP_\kappa$
exist, and by Part~II, \Cref{II:cor:nonrs}, none of them is replica symmetric. Hence
$\cP_*(\kappa)<\PRS_\kappa(q^*(\kappa))$, and \Cref{I:thm:capacity}(i) gives the claim.
For $\kappa\in[\kc,\kRS)$ the claim follows from \Cref{I:thm:capacity}(iii).

Part~II also proves a lower bound on the Parisi value that matches
\Cref{I:thm:jamming}(iii) up to the constant in front of the logarithm, through a
comparison with a zero-temperature functional (Part~II, \Cref{II:fun:rates}):
for every $\alpha>2$ there are $C,\eta_0>0$, depending only on $\alpha$, such
that
\begin{equation}\label{I:eq-II-rates}
 \alpha\log\eta-C\le\cP_*(\kc-\eta)\le\frac12\log\eta+C
 \qquad(0<\eta\le\eta_0).
\end{equation}
Together with \Cref{I:thm:capacity}(i), this logarithmic divergence gives the
following.

\begin{corollary}\label{I:cor:logvolume}
Let $\alpha>2$. There are $C,\eta_0>0$, depending only on $\alpha$, such that
for every $0<\eta\le\eta_0$,
\[
 \Prob\Bigl\{\alpha\log\eta-C\le\frac1N\log V_N(\kc-\eta)
 \le\frac12\log\eta+C\Bigr\}\longrightarrow1 .
\]
\end{corollary}

Equivalently, with probability tending to one,
$\e^{-CN}\eta^{\alpha N}\le V_N(\kc-\eta)\le\e^{CN}\eta^{N/2}$. On the
exponential scale the feasible volume thus vanishes polynomially in the
distance $\eta$ to the critical margin. The upper bound uses only
\Cref{I:thm:capacity,I:thm:jamming}, and we do not claim that either exponent is
optimal.

We next describe the configurations that nearly achieve the maximal margin,
through their empirical gap measures $\nu_{N,\sigma}$.

\begin{theorem}\label{I:thm:gaps}
Let $\alpha>2$. There is a deterministic measure $\nu_\alpha$ on $[0,\infty)$
with $\nu_\alpha([0,\infty))=\alpha$ and $\nu_\alpha(\{0\})=1$, whose positive
part satisfies
\begin{equation}\label{I:gap:small-gaps}
 \nu_\alpha((0,t])\le\frac{\alpha\log3}{\log(\sqrt{2\pi}/t)}\qquad(0<t<\sqrt{2\pi}),
\end{equation}
such that the following statements hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For every bounded Lipschitz $\psi:[0,\infty)\to\R$ and every $\eps>0$
 there is $\rho>0$ such that
 \[
 \Prob\Bigl\{\sup_{\sigma\in S_N:\ m_N(\sigma)\ge\kc-\rho}
 \Bigl|\int\psi\dd\nu_{N,\sigma}-\int\psi\dd\nu_\alpha\Bigr|\le\eps\Bigr\}
 \longrightarrow1.
 \]
\item For every $c<(\alpha-2)^2/(2\alpha)$ and all sufficiently large $N$, with
 probability at least $1-\e^{-cN}$ every maximizer $\sigma_*$ of $m_N$ has exactly
 $N$ contacts. For any choice of maximizers, $\nu_{N,\sigma_*}\to\nu_\alpha$
 weakly in probability, and
 \[
 \frac1N\#\{a\le M:0<b_a\cdot\sigma_*-\kappa_N\le t\}\longrightarrow\nu_\alpha((0,t])
 \quad\text{in probability}
 \]
 at every continuity point $t>0$ of $\nu_\alpha$.
\item For every choice of margins $k\uparrow\kc(\alpha)$ and minimizers $\gamma_k$
 of $\cP_k$, the measures $\alpha\Law(X^{\gamma_k,k}_1-k)$ converge weakly to
 $\nu_\alpha$.
\end{enumerate}
\end{theorem}

Here $\nu_{N,\sigma_*}\to\nu_\alpha$ weakly in probability means that
$\int\psi\dd\nu_{N,\sigma_*}\to\int\psi\dd\nu_\alpha$ in probability for every
bounded continuous $\psi$, uniformly over the maximizers. The count $N$ in
part (ii) is isostatic in the sense recalled above: it equals the
$N-1$ degrees of freedom on the sphere plus one for the optimized margin. The identity $\nu_\alpha(\{0\})=1$
and the bound \eqref{I:gap:small-gaps} show that, in the limit, no additional
macroscopic set of constraints has small positive gaps: the mass
$\nu_\alpha((0,t])$ of the small positive gaps tends to zero as
$t\downarrow0$, at least as fast as a constant times $1/\log(1/t)$. Nearly
optimal configurations need not have exactly $N$ contacts, but by part (i)
their gap statistics are close to $\nu_\alpha$, and by part (iii) the limiting
gap law is identified through Parisi minimizers approaching the critical
margin. The theorem does not identify the behavior of $\nu_\alpha$ near zero,
where physics predicts a power law.

The last theorem identifies the gap statistics of typical feasible
configurations at a fixed margin below the critical one.

\begin{theorem}\label{I:thm:gibbs-gaps}
Let $\alpha>2$ and $\kappa<\kc(\alpha)$, let $\gamma$ be a minimizer of
$\cP_\kappa$, and let $\psi:[0,\infty)\to\R$ be bounded and $L$-Lipschitz with
$L>0$. For every $\eps>0$, with probability tending to one, $V_N(\kappa)>0$ and
\begin{multline}\label{I:gap:gibbs-concentration}
 \mu_N\Bigl(\Bigl\{\sigma\in S_N(\kappa):\Bigl|\frac1N\sum_{a=1}^M\psi(b_a\cdot\sigma-\kappa)
 -\alpha\E\psi(X^{\gamma,\kappa}_1-\kappa)\Bigr|>\eps\Bigr\}\Bigr)\\
 \le\exp\Bigl\{-\frac{\eps^2N}{8\alpha L^2\lambda_\gamma(0)}\Bigr\}\,V_N(\kappa).
\end{multline}
Consequently, writing $\langle\cdot\rangle_{N,\kappa}$ for expectation under the
uniform probability measure on $S_N(\kappa)$,
\begin{equation}\label{I:gap:gibbs-average}
 \Bigl\langle\frac1N\sum_{a=1}^M\psi(b_a\cdot\sigma-\kappa)\Bigr\rangle_{N,\kappa}
 \longrightarrow\alpha\E\psi(X^{\gamma,\kappa}_1-\kappa)\qquad\text{in probability},
\end{equation}
and all minimizers of $\cP_\kappa$ induce the same law of $X^{\gamma,\kappa}_1$.
\end{theorem}

Applied to finitely many test functions at once, the theorem shows that all
but an exponentially small fraction of the feasible set has the gap statistics
of the Parisi diffusion. The rate in \eqref{I:gap:gibbs-concentration} depends
on the minimizer only through its mass $\lambda_\gamma(0)$, and any minimizer
may be used. We do not prove that the minimizers of $\cP_\kappa$ are
unique, and none of our arguments requires it; the last assertion of the theorem
shows that they all induce the same terminal law. For mixed $p$-spin models,
uniqueness follows from strict convexity of the Parisi functional
\cite{AuffingerChen2015Uniqueness,JagannathTobasco2016}, which is not known for
$\cP_\kappa$. For generic mixed $p$-spin models, Auffinger and Jagannath
expressed spin statistics through solutions of partial differential equations
\cite{AuffingerJagannath2019}.

Throughout, $C$ and $c$ denote positive constants. A numerical constant depends
on nothing; otherwise the dependence of a constant is indicated in the statement
where it appears, as in ``depending only on $\alpha$''. Their values may change
from one occurrence to the next. Limits in probability refer to the joint law of
the patterns and of any auxiliary randomness introduced in the proofs.

\section{Ideas of the proof}\label{I:sec:ideas}

The proof has three parts. Steps~1 and~2 below prove the Parisi formula for
smooth activations. Steps~3 and~4 analyze the deterministic variational problem
for the hard wall. Steps~5 and~6 transfer these results to the hard constraints
of the random model and to the gaps. \Cref{I:fig:map} shows how the steps depend on
one another.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[
  font=\scriptsize,
  box/.style={draw,rounded corners=2pt,align=center,execute at begin node={\hyphenpenalty=10000\exhyphenpenalty=10000},text width=0.205\linewidth,minimum height=1.55cm,inner sep=3pt},
  res/.style={box,minimum height=1.1cm},
  arr/.style={-{Latex[length=5pt]},thick},
  over/.style={preaction={draw,white,line width=4pt,-}},
  lab/.style={font=\tiny\itshape,fill=white,inner sep=1pt,align=center}]
\node[box] (S1) at (0,0) {\textsc{Step 1} \textperiodcentered{} Ch.~\ref{I:sec:upper}\\ The upper bound\\[1pt] {\itshape Guerra interpolation on a Ruelle probability cascade}};
\node[box] (S2) at (0.26\linewidth,0) {\textsc{Step 2} \textperiodcentered{} Ch.~\ref{I:sec:lower}\\ The lower bound\\[1pt] {\itshape Aizenman--Sims--Starr scheme, rotation invariance}};
\node[box] (S3) at (0.52\linewidth,0) {\textsc{Step 3} \textperiodcentered{} Ch.~\ref{I:sec:hardwall}\\ Hard margins\\[1pt] {\itshape value identity, slope bound}\\ $\Rightarrow$ Theorem~\ref{I:thm:jamming}};
\node[box] (S4) at (0.78\linewidth,0) {\textsc{Step 4} \textperiodcentered{} Ch.~\ref{I:sec:gardner}\\ Critical margin near $\alpha=2$\\[1pt] {\itshape a two-point order parameter}\\ $\Rightarrow$ Theorem~\ref{I:thm:gardner}};
\node[res] (PF) at (0.13\linewidth,-2.4) {Ch.~\ref{I:sec:parisi}: the Parisi formula\\ for smooth activations\\ $\Rightarrow$ Theorem~\ref{I:thm:parisi}};
\node[res,dashed] (P2) at (0.78\linewidth,-2.4) {with Part~II, \Cref{II:thm:thresholds}\\ and \Cref{II:cor:nonrs}\\ $\Rightarrow$ \Cref{I:cor:thresholds}:\\ the order $(\alpha-2)^3$ is exact};
\node[box] (S5) at (0.39\linewidth,-4.4) {\textsc{Step 5} \textperiodcentered{} Ch.~\ref{I:sec:hard-volume}\\ From soft to hard volume\\[1pt] {\itshape repair and Gaussian smoothing}\\ $\Rightarrow$ Theorem~\ref{I:thm:capacity}};
\node[res,dashed] (P3) at (0.78\linewidth,-4.4) {with Part~II, \Cref{II:fun:rates}\\ $\Rightarrow$ \Cref{I:cor:logvolume}:\\ logarithmic volume};
\node[box] (S6) at (0.39\linewidth,-7.0) {\textsc{Step 6} \textperiodcentered{} Ch.~\ref{I:sec:gaps}\\ Gap statistics\\[1pt] {\itshape quadratic source estimate}\\ $\Rightarrow$ Theorems~\ref{I:thm:gaps} and~\ref{I:thm:gibbs-gaps}};
\draw[arr] (S1) -- (PF);
\draw[arr] (S2) -- (PF);
\draw[arr] (S3) -- node[lab,above=2pt] {tail\\ bound} (S4);
\draw[arr] ([xshift=10pt]S3.south) -- ([xshift=-12pt]P2.north west);
\draw[arr] (PF) -- node[lab,pos=0.4,left=1pt] {concave\\ penalties} (S5);
\draw[arr] (S3) -- node[lab,pos=0.5] {finite $\kc$, divergence\\ of $\cP_*$ at $\kc$} (S5);
\draw[arr] ([xshift=-1pt]S3.south east) |- ([yshift=8pt]P3.west);
\draw[arr] ([xshift=-9pt]S3.south east) |- node[lab,pos=0.12] {collapse of\\ minimizers} (S6.east);
\draw[arr,over] (S5.north east) -- (P2.south west);
\draw[arr,over] (S5) -- (P3);
\draw[arr] (S5) -- node[lab] {Theorem~\ref{I:thm:capacity}(i)} (S6);
\draw[arr,over] ([xshift=0.045\linewidth]S1.south west) |- node[lab,pos=0.3] {hard-wall\\ upper\\ bounds} (S5.west);
\draw[arr] ([xshift=0.015\linewidth]S1.south west) |- node[lab,pos=0.62] {source\\ terms} (S6.west);
\end{tikzpicture}
\caption{Selected dependencies among the steps of the proof. Each solid box names a step or
chapter and, where there is one, the main result it proves; an arrow runs from a box
to a box that uses it. The dashed boxes are the corollaries that also use results of
Part~II. \Cref{I:cor:gardner} combines \Cref{I:thm:gardner,I:thm:capacity} and is not
drawn, and neither are the analytic properties of the Parisi functional collected in
\Cref{I:sec:functional}, which are used throughout. Among them, the lemmas of
\Cref{I:fun:finite-cutoff} are derived from Part~II,
\Crefrange{II:fun:sec:gauss}{II:fun:sec:kkt} and \Cref{II:app:functional}, which do not use
Part~I.}
\label{I:fig:map}
\end{figure}

\paragraph{Step 1: The upper bound.}
The argument follows the proof of \cite[Theorem~4.1]{Mourrat2021}, a step in
Mourrat's upper bound for bipartite models; the opening of \Cref{I:sec:upper}
compares our argument with his. We use a Guerra-type interpolation \cite{Guerra2003}
between the perceptron and a decoupled system on a Ruelle probability cascade
\cite{Ruelle1987,BolthausenSznitman1998}. Since $\cP_U$ is continuous in the
order parameter, it suffices to treat order parameters $\gamma_h$ with finitely
many atoms $h_0\le\cdots\le h_k$ of equal mass. As the interpolation time $t$
runs from $0$ to $1$, the argument of each activation moves from a Gaussian
field on the leaves of the cascade, with covariance $h_l$ between two leaves
that branch at level $l$, to $b_a\cdot\sigma$. The coordinates are coupled to a
second cascade field, whose levels $p=(p_0,\dots,p_k)$ are free
parameters. The derivative in $t$ of the interpolating free energy $u_N$ is
expressed through two overlaps: the spin overlap $R_{12}=\sigma^1\cdot\sigma^2/N$,
and the \emph{response overlap} $X_{12}=M^{-1}\sum_aU'(S^1_a)U'(S^2_a)$, where
$S^l_a$ is the interpolated field of constraint $a$ for replica $l$. Overlaps
of the derivatives of the activation enter in a similar way in Talagrand's
treatment of the perceptron \cite[Chapters~2 and~3]{TalagrandVolI},
\cite[Chapter~8]{TalagrandVolII}. Let $J$ be
the level at which the leaves of two replicas branch, $w_l$ the probability
that $J=l$, and $r_l$ and $\zeta_l$ the conditional means of $R_{12}$ and of
$\alpha_NX_{12}$ given $J=l$, where $\alpha_N=M/N$. Then
\[
 \partial_tu_N=-\frac12\sum_{l=0}^kw_l\Bigl[(r_l-h_l)\zeta_l
 +\Cov\bigl(R_{12},\alpha_NX_{12}\bigm|J=l\bigr)\Bigr].
\]
Neither term has a sign. We control the products through the choice of $p$.
At a maximizer over $p$ of $u_N+\frac12\sum_lw_lh_lp_l$, the first-order
conditions, together with the monotonicity $0\le\zeta_0\le\cdots\le\zeta_k$, make
the total contribution of the products nonpositive. This monotonicity holds for
every activation in class~\ref{I:class-A}; we derive it from an exact change of measure on a cascade
with marks. For Gaussian fields the corresponding monotonicity is
\cite[Proposition~14.3.2]{TalagrandVolII} and \cite[Lemma~2.4]{Mourrat2021}.
A maximum principle in $t$ alone then bounds the free energy by the
maximum over $p$ at $t=0$, up to the covariance terms. To control these, small
Gaussian perturbations of the Hamiltonian, of the form used in
\cite[Section~4]{Mourrat2021}, enforce approximate
Ghirlanda--Guerra identities \cite{GhirlandaGuerra1998} for the pair of overlap
arrays at the points where the maximum principle is applied. Mourrat's
quantitative synchronization \cite{Mourrat2021}, which builds on Panchenko's
synchronization mechanism \cite{Panchenko2015,Panchenko2018Vector}, then makes the
conditional variance of $R_{12}$ small, and the Cauchy--Schwarz inequality makes
the covariances small whatever the sign of $U'$. This is why no sign condition
on $U'$ is needed. At $t=0$ the system splits into the row term
$\alpha_Nu_{\gamma_h}(0,0;U)$ and a spherical term. An exact computation with
Gaussian cascades bounds the spherical term plus $\frac12\sum_lw_lh_lp_l$,
maximized over $p$, by $\CS(\gamma_h)+o(1)$; a computation of this kind for
spherical spin glasses is in \cite{Talagrand2006Spherical}. This is carried
out in \Cref{I:sec:upper}.

\paragraph{Step 2: The lower bound.}
We use the Aizenman--Sims--Starr scheme \cite{AizenmanSimsStarr2003} in the
spherical form of \cite{Chen2013}. For multi-species spherical models, Bates and
Sohn combined W.-K.\ Chen's cavity computation with Panchenko's synchronization
\cite{Panchenko2015,Panchenko2018Vector} to prove the lower bound
\cite{BatesSohn2022EJP}. We follow the same route, with the response overlap
in the role of the overlap of the second species. The scheme bounds the free
energy from below by the
increment of the expected log partition function when $n$ coordinates, and
about $\alpha n$ constraints, are added to a system with $N$ coordinates. We
write the sphere of dimension $N+n$ exactly as a product of the sphere of
dimension $N$ and a density for the $n$ new coordinates (compare
\cite{DiaconisFreedman1987}). The increment then
splits into a row term and a coordinate term. In the limit the row term is at
least $\alpha n\,u_\zeta(0,0;U)$, where $\zeta$ is the limiting overlap law.
After a Gaussian interpolation, the coordinate term becomes a Gaussian
integral over the new coordinates $\varepsilon\in\R^n$. After a perturbation
(see \cite{PanchenkoBook} and \cite[(24)--(28)]{Panchenko2015}),
the joint law of the spin overlap and the response overlap satisfies the
Ghirlanda--Guerra identities. By synchronization and the characterization of
such arrays
\cite{Panchenko2013Ultrametricity,Panchenko2015,Panchenko2018Vector,Mourrat2021,DominguezMourrat2024}, it is
a limit of
Ruelle probability cascades with paired nondecreasing levels. On such a cascade the
coordinate term is an explicit Gaussian integral, which for general paired
levels is not the entropy of any order parameter.

Two identities of the system determine the result. First, a Gaussian
integration by parts in the rows expresses the mean effective precision of the
new coordinates through the two overlaps. In the limit, this \emph{precision
identity} shows that the smallest precision is at least one, so that the
Gaussian integral is finite, and it cancels the constant terms. Second, the law
of the patterns is invariant under rotations. Under a uniformly random
rotation, the overlap $\varepsilon^1\cdot\varepsilon^2/n$ of the new
coordinates of two replicas is close to their full overlap, with mean squared
error at most $3/n$ in the limit. Further, $\E\norm\varepsilon^2/n=1$, and this
norm identity turns the coordinate term into $n\CS(\gamma)$, where $\gamma$ is the
law of the mean overlap of the new coordinates at the branching level, and the
overlap estimate makes $\gamma$ close to $\zeta$. Hence, as $N\to\infty$, the
increment per added coordinate is at least
\[
 \cP_U(\gamma)-O(n^{-1/2})\ge\cP_*(U)-O(n^{-1/2}).
\]
Rotation invariance thus forces the cavity term to equal the
Crisanti--Sommers entropy, and no minimizer or critical point of a cavity
functional has to be identified. The main technical issue is the unbounded Gaussian integral over $\varepsilon$. We compute it on balls, pass to the limit
$N\to\infty$ there, evaluate the limit on finite cascades, and remove the
cutoff on these cascades, where the precision identity gives uniform control.
This is carried out in \Cref{I:sec:lower}. \Cref{I:sec:parisi} combines the two
bounds. There a truncation argument, which moves the mass of an order parameter
above the level $r_U$ down to $r_U$ and so decreases $\cP_U$, gives the
attainment of the infimum and the bound $Q_\gamma\le r_U$ for minimizers.

\paragraph{Step 3: The variational problem at hard margins.}
For the hard wall we prove an exact \emph{value identity}, valid for every
order parameter:
\[
 \cP_\kappa(\gamma)=\frac12\log\delta+\alpha\E h(Z)-\frac\delta2D(Q)
 -\frac12\int_0^Q\gamma(q)D(q)\dd q .
\]
Here $Q=Q_\gamma$, $\delta=1-Q$, $Z=(X_Q-\kappa)/\sqrt\delta$ is the normalized top
position of the Parisi diffusion, $h(z)=\log\Phi(z)+\frac12R(z)^2<0$, and
$D(q)=\alpha\E\,\partial_xu_\gamma(q,X_q;\kappa)^2-\int_0^q\lambda_\gamma^{-2}$
is twice the density of the first variation of $\cP_\kappa$. El Alaoui and Sellke
computed this first variation at a minimizer whose support is an interval, in
directions supported on that interval \cite[Proposition~16]{ElAlaouiSellke2022}
(see the opening of \Cref{I:sec:functional}). Here it is used at every order
parameter and in every direction that keeps the top of the support below a
fixed level; \Cref{I:sec:hardwall} recalls the first-order conditions known
for mixed $p$-spin models. At a minimizer over the
order parameters whose top is at most a fixed level $r<1$, the last two terms
are nonpositive, so $\cP_\kappa(\gamma)<\frac12\log\delta$. A finite value
therefore keeps the top of every minimizer away from one, which gives
existence and compactness of minimizers. The second tool is the
\emph{universal slope bound}
\[
 0<\lambda_\gamma(0)\,\partial_xu_\gamma(0,0;\kappa)<C_\kappa ,
\]
valid for every order parameter and proved by a maximum principle for an
explicit combination of $\partial_xu_\gamma$ and $\partial_{xx}u_\gamma$. The map
$\kappa\mapsto\cP_\kappa(\gamma)$ is concave, by Pr\'ekopa's theorem
\cite[Theorem~6]{Prekopa1973}, with derivative
$-\alpha\,\partial_xu_\gamma(0,0;\kappa)$, and $\lambda_\gamma(0)\ge\delta$, so the
two tools transport values between margins. Take a constrained minimizer
$\gamma$ with a prescribed value $w$ at a margin $k>\kc$, where the unconstrained value is
$-\infty$. The value identity gives $1-Q_\gamma>\e^{2w}$, so its slope in the
margin is at most $\alpha C_k\e^{-2w}$. Concavity and the limit $k\downarrow\kc$
give $\cP_*(\kc-\eta)\le w+\alpha\eta C_{\kc}\e^{-2w}$, and the choice
$w=\frac12\log(2\alpha C_{\kc}\eta)$ gives \Cref{I:thm:jamming}(iii).

For a minimizer over all order parameters, the value identity holds without
the last two terms. Since $h(z)$ is bounded below by $-\log(1+z_-)$ up to an additive constant, and the slope
bound controls the negative part of $Z$, Jensen's inequality gives the pinning
bound of \Cref{I:thm:jamming}(iv). Combined with (iii) at the margin $\kc-\eta$, it
forces $1-Q_\gamma\le C\eta^{1/(1+\alpha)}$. Finally, weak top stability, a lower
bound on the quantity $S(Q)=\alpha\delta^2\E\,\partial_{xx}u_\gamma(Q,X_Q;\kappa)^2$
for constrained minimizers with more than one support point, gives
$\lambda_\gamma(0)\le C(1-Q_\gamma)^{1/2}$. At very negative margins the same
lower bound cannot hold, so every minimizer is replica symmetric; this gives
$\kc>-\infty$ and \Cref{I:thm:jamming}(v). No zero-temperature functional is
needed. This is carried out in \Cref{I:sec:hardwall}.

\paragraph{Step 4: The critical margin near $\alpha=2$.}
To go below Gardner's prediction we evaluate $\cP_\kappa$ at an explicit order
parameter with two support points near one,
\[
 \gamma_\delta=a\1_{[p,Q)}+\1_{[Q,1]},\qquad Q=1-\delta,\quad p=Q(1-\ell),\quad
 a=\frac\delta{Q\ell},
\]
which splits the atom of a replica-symmetric order parameter and places a thin
layer of relative width $\ell$ below the top. The homogeneity and the
monotonicity of the Cole--Hopf step and a Gaussian tail bound give
$\delta\,\cP_\kappa(\gamma_\delta)\le Q\,J_\ell(\kappa/\sqrt Q)+\frac12\delta\log\delta$
for an explicit Gaussian integral $J_\ell$, and
\[
 J_\ell(k)=\frac{1-\alpha\E(k-G)_+^2}4-\frac\ell2\Bigl(\log2-\frac12\Bigr)
 \bigl(\alpha\Phi(k)-1\bigr)+O(\ell^{3/2}).
\]
If $J_\ell(k)<0$, then $\cP_\kappa(\gamma_\delta)\to-\infty$ as $\delta\downarrow0$
for every $\kappa>k$, so that $\kc\le k$. At $k=\kRS$ the first term vanishes,
while $\alpha\Phi(\kRS)-1$ is of exact order $e=\alpha-2$. The layer therefore
gains an amount of order $e\ell$ at a cost of order $\ell^{3/2}$, and the choice
$\ell\asymp e^2$ makes $J_\ell(\kRS)$ negative, of order $e^3$. Lowering the
margin by a small multiple of $e^3$ keeps it negative. The argument uses no
minimizer and no regularity theory beyond the recursion for this single order
parameter. Unlike the bounds of Stojnic and of Montanari, Zhong, and Zhou
recalled at the beginning of this chapter, the bound comes from the Parisi functional at an
explicit order parameter, and the thin layer of width $\ell\asymp e^2$ gives
the order $e^3$ near $\alpha=2$. An explicit trial order parameter was used in
the same way by Toninelli to show that the Sherrington--Kirkpatrick model is not replica
symmetric beyond the de Almeida--Thouless line \cite{Toninelli2002}. This is
carried out in \Cref{I:sec:gardner}.

\paragraph{Step 5: From soft free energy to hard feasible volume.}
The upper bounds on the volume and on $\kappa_N$ come from Step~1, applied to
smooth approximations of the hard wall from above, together with a lemma
showing that a single feasible configuration forces an exponentially
nonnegligible feasible volume after a fixed decrease of the margin. For the
lower bound, the Parisi formula for a concave penalty comparable to
$-\beta(\ell-x)_+^2$ bounds from below the volume of the configurations whose
total squared violation $\sum_a(k_0-b_a\cdot\sigma)_+^2$, at a level $k_0$
slightly below $\ell$, is at most $tN$, for small $t>0$. Two geometric facts
turn this into feasible volume. First, a small violation can be repaired by a
small displacement. Using the smallest singular
value of the pattern matrix over sparse sets of rows (see \cite{Vershynin2012}),
a separation argument moves such a configuration by at most $4\sqrt{tN}$ to a
point that satisfies every constraint at a slightly smaller margin. The
opening of \Cref{I:sec:hard-volume} compares this repair with that of El Alaoui
and Sellke \cite[Lemma~11]{ElAlaouiSellke2022}. Second, the repair map may
collapse volume, so we do not use its image. Instead we add to the
configuration a Gaussian vector tangent to the sphere, with variance $\rho^2$ in
each direction, and project back to $S_N$. This preserves $\mu_N$. Translating
the Gaussian vector by a displacement $d$ lowers the probability of a symmetric
set by at most the factor $\e^{-\norm d^2/(2\rho^2)}$, and \v{S}id\'ak's
inequality \cite{Sidak1967} shows that, with probability at least
$\e^{-N\epsilon}$ for a small $\epsilon>0$, the Gaussian vector moves no
constraint by more than a small amount. Hence the perturbed point is feasible at
a slightly smaller margin with probability at least $\e^{-N\epsilon'}$, where
$\epsilon'$ is small when $t$ is small compared with $\rho^2$. The upper bounds
are proved in \Cref{I:up:hard-sec,I:up:cap-sec} and the lower bound in
\Cref{I:sec:hard-volume}.

\paragraph{Step 6: Gap statistics.}
Gap averages enter through the free energy of the feasible set with a source
term $\beta\sum_a\psi(b_a\cdot\sigma-k)$, for a bounded Lipschitz test function
$\psi$. Adding the source to a smooth approximation of the hard wall destroys
monotonicity, and this is where the generality of class~\ref{I:class-A} is used.
We prove a \emph{quadratic source estimate}: the Parisi functional at $\gamma$ with the source
exceeds its linearization in $\beta$, whose slope is
$\alpha\E\psi(X^{\gamma,k}_1-k)$, by at most
$\frac12\alpha\Lip(\psi)^2\beta^2\lambda_\gamma(0)$. For a step order parameter the
effect of the source is an iterated logarithmic moment along the Parisi
diffusion observed at the breakpoints of $\gamma$. The transitions of this Markov
chain are Gaussian laws tilted by log-concave weights. Like Gaussian laws, they
have sub-Gaussian linear statistics and map Lipschitz functions to Lipschitz
functions with the same constant (for log-concave tilts of Gaussian laws see
\cite{BrascampLieb1976,Caffarelli2000}), and a backward induction with a
second-order
expansion at each step gives the estimate. Combined with Jensen's inequality
and the upper bound of Step~1, it yields one deviation inequality. With
probability tending to one, simultaneously for every set $T\subseteq S_N(k)$ of
positive volume, the average over $T$ of $N^{-1}\sum_a\psi(b_a\cdot\sigma-k)$
differs from $\alpha\E\psi(X^{\gamma,k}_1-k)$ by at most
\[
 \frac{\cP_k(\gamma)-N^{-1}\log\mu_N(T)}\beta
 +\frac{\alpha\Lip(\psi)^2\beta}2\,\lambda_\gamma(0)+\eps .
\]
For \Cref{I:thm:gibbs-gaps} we apply it at a fixed margin $\kappa<\kc$ to the set
of feasible configurations whose gap average deviates by more than $\eps$, and
\Cref{I:thm:capacity}(i) shows that this set is an exponentially small fraction of
$S_N(\kappa)$. For \Cref{I:thm:gaps}, a single configuration of nearly maximal
margin is surrounded by a set of configurations that are feasible at a margin
smaller by $\eta$, have almost the same gaps, and have volume at least
$\e^{-N(\log(1/\eta)+C)}$. Optimizing over $\beta$ leaves an error of order
$\eta+\{\lambda_\gamma(0)(1+\log(1/\eta))\}^{1/2}$, which tends to zero by the
collapse of minimizers in \Cref{I:thm:jamming}(iv).

The exact count of contacts does not use the variational problem. By Wendel's
theorem \cite{Wendel1962}, $\kappa_N<0$ with probability exponentially close to
one when $\alpha>2$. The maximizers of $m_N$ then correspond to the points of the
polytope $\{y\in\R^N:g_a\cdot y\ge-1\text{ for all }a\}$ farthest from the
origin. These are vertices, and Gaussian general position gives exactly $N$
contacts. A union bound over sets of $N$ rows gives a finite-$N$ form of
\eqref{I:gap:small-gaps} (\Cref{I:gap:contacts}). This is carried out in
\Cref{I:sec:gaps}.

\medskip
\Cref{I:sec:functional} collects the analytic properties of the Parisi functional
used throughout: the Cole--Hopf recursion for step order parameters, Lipschitz
continuity in the order parameter, and, for the hard wall, a priori bounds,
signs of derivatives, and the first variation. \Cref{I:thm:parisi} is proved in
\Cref{I:sec:parisi}, \Cref{I:thm:jamming} in \Cref{I:sec:hardwall},
\Cref{I:thm:gardner} in \Cref{I:sec:gardner}, \Cref{I:thm:capacity} in
\Cref{I:sec:hard-volume}, and \Cref{I:thm:gibbs-gaps,I:thm:gaps} in
\Cref{I:sec:gaps}. The corollaries follow from these theorems and, for
\Cref{I:cor:thresholds,I:cor:logvolume}, from Part~II, as explained next to their
statements. The lemmas of \Cref{I:fun:finite-cutoff}, parts (i)--(iv) of
\Cref{I:hw:gauss}, one Gaussian bound in the proof of \Cref{I:hw:deep} and the
expansions of \Cref{I:sec:gardner} are derived from Part~II,
\Crefrange{II:fun:sec:gauss}{II:fun:sec:kkt}, \Cref{II:lem:krs} and
\Cref{II:app:functional}, which do not use Part~I. Through them,
\Cref{I:thm:capacity,I:thm:jamming,I:thm:gardner,I:thm:gaps,I:thm:gibbs-gaps}
also rest on Part~II; \Cref{I:thm:parisi} does not.

\chapter{The Parisi functional}\label{I:sec:functional}

This chapter collects the deterministic facts about the Parisi functional
that are used in the rest of this part. \Cref{I:pf:step} introduces the
Cole--Hopf step $\cT_{m,s}$ and the backward recursion that solves the
Parisi equation \eqref{I:eq-pde} when the order parameter is a step
function. It records the monotonicity of the recursion in its terminal
datum, which is used in
\Cref{I:sec:upper,I:sec:parisi,I:sec:hard-volume,I:sec:gaps}, and the
homogeneity of the Cole--Hopf step, which is used in \Cref{I:sec:gardner}.
It also shows that neither the Crisanti--Sommers entropy nor the hard-wall
value depends on the cutoff used to define it. \Cref{I:pf:smooth} proves that, for
activations in class~\ref{I:class-A} or class~\ref{I:class-B}, the value
$u_\gamma(0,0;U)$ is Lipschitz in $\gamma$ for the $L^1$ distance, with an
explicit constant (\Cref{I:pf:trial-continuity,I:lo-phi-cont}). This defines
$u_\gamma$ for general order parameters, and it lets the upper bound
(\Cref{I:sec:upper}), the lower bound (\Cref{I:sec:lower}), the truncation
argument of \Cref{I:sec:parisi} and the passage to hard constraints in
\Cref{I:sec:hard-volume} move between step order parameters and general
ones. These continuity estimates rest on one identity,
\eqref{I:pf:FKdiff} in \Cref{I:pf:diff}, which writes the difference of two
solutions with the same terminal datum as an integral along a diffusion.
Its only input is a formula for the derivatives of one Cole--Hopf step
(\Cref{I:pf:onestep}). \Cref{I:fun:finite-cutoff} treats the hard-wall
functional $\cP_\kappa$ on order parameters that equal one above a fixed
level $r<1$. There we state a priori bounds on the solution and on the
associated diffusion (\Cref{I:pf:apriori}), Lipschitz continuity in the order
parameter (\Cref{I:pf:coef-cont}), signs and a martingale
(\Cref{I:pf:analytic}), and the first variation
(\Cref{I:pf:first-variation}). These are the inputs for the analysis of the
variational problem in \Cref{I:sec:hardwall} and for the gap statistics in
\Cref{I:sec:gaps}. Most of them are derived from Part~II, as explained at the
beginning of \Cref{I:fun:finite-cutoff}.

The hard-wall functional $\cP_\kappa$ was studied by El Alaoui and Sellke in
\cite[Section~4]{ElAlaouiSellke2022}. For step order parameters they solved
the Parisi equation with the terminal datum \eqref{I:eq-hard-terminal} by
the Cole--Hopf recursion \cite[(4.16)]{ElAlaouiSellke2022} and proved a
priori bounds on the solution \cite[Proposition~12]{ElAlaouiSellke2022}. They
proved Lipschitz continuity in the order parameter
\cite[Proposition~13]{ElAlaouiSellke2022}, extended the solution to general
order parameters \cite[(4.12)]{ElAlaouiSellke2022}, and proved that it has
one-sided derivatives in time \cite[Lemma~14]{ElAlaouiSellke2022}. They also
computed the first variation of $\cP_\kappa$ in terms of the Parisi diffusion
\cite[(2.8), (4.13), and (4.15)]{ElAlaouiSellke2022}, at a minimizer whose
support is an interval, in directions supported on that interval, and
deduced the first-order conditions $D=0$ and $S=1$ on that interval
\cite[Proposition~16]{ElAlaouiSellke2022}, with $D$ and $S$ as in
\eqref{I:fun:D}. Their arguments build on work on
the Sherrington--Kirkpatrick and mixed $p$-spin models: Guerra's Lipschitz bound in the order parameter \cite{Guerra2001},
the Feynman--Kac proof of it by Jagannath and Tobasco
\cite[Lemma~14 and Remark~15]{JagannathTobasco2016}, the diffusion and the
regularity estimates of Auffinger and W.-K.\ Chen
\cite{AuffingerChen2015Uniqueness,AuffingerChenProperties}, and the
first-variation formulas of W.-K.\ Chen \cite{Chen2017Variational} and of El
Alaoui, Montanari, and Sellke \cite[Proposition~6.8]{AlaouiMontanariSellke2021}. This chapter
and Part~II, Chapter~2 follow the same route, with the following differences.
Concavity of the solution is obtained from Pr\'ekopa's theorem
(\Cref{I:pf:onestep}) rather than from an explicit computation along the
recursion, which uses that the order parameter is nondecreasing
\cite[proof of (4.6)]{ElAlaouiSellke2022}. The bound
$-\partial_{xx}u_\gamma\le(1-\bar q)^{-1}$ of \cite[(4.6)]{ElAlaouiSellke2022}
is sharpened to the strict bound $-\partial_{xx}u_\gamma<1/\lambda_\gamma$
(\Cref{I:pf:analytic}). The constants in \Cref{I:fun:finite-cutoff} are
uniform for $\kappa$ in a compact interval. The first variation is computed at
every order parameter in the class $\cU_r$ of order parameters equal to one on
$[r,1]$, in every direction that stays in $\cU_r$
(\Cref{I:pf:first-variation}), and not only at a minimizer. Finally, the
Lipschitz estimates of \Cref{I:pf:smooth} cover activations in
class~\ref{I:class-B}, which are concave and may tend to $-\infty$
quadratically.

Throughout this chapter, $G$ denotes a standard Gaussian variable and $G'$
an independent copy of it, and $\phi$ and $\Phi$ denote the standard
Gaussian density and distribution function. All functions are Borel
measurable, and $\norm{\cdot}_{L^1}$ is the norm of $L^1([0,1])$.

\section{Order parameters and the Cole--Hopf recursion}\label{I:pf:step}

Recall from \Cref{I:sec:model} that an \emph{order parameter} is a
nondecreasing, right-continuous function $\gamma:[0,1]\to[0,1]$ that is
identically one on $[\bar q,1]$ for some $\bar q<1$, and that $\cU$ is the
set of order parameters. For $\gamma\in\cU$ we write
\[
 Q_\gamma=\inf\{q\in[0,1]:\gamma(q)=1\}<1,
 \qquad
 \lambda_\gamma(q)=\int_q^1\gamma(t)\dd t .
\]
Thus $\gamma$ is the distribution function of a probability measure on
$[0,Q_\gamma]$. More generally, we identify every probability measure on
$[0,1]$ with its distribution function, a nondecreasing right-continuous
function $\gamma:[0,1]\to[0,1]$ with $\gamma(1)=1$.

\paragraph{The Cole--Hopf step.}
For $m\ge0$, $s\ge0$, and a function $f:\R\to[-\infty,\infty)$ that is
bounded above, define
\begin{equation}\label{I:pf:Top}
 \cT_{m,s}f(x)=
 \begin{cases}
  \dfrac1m\log\E\e^{mf(x+\sqrt s\,G)}, & m>0,\\[2mm]
  \E f(x+\sqrt s\,G), & m=0,
 \end{cases}
\end{equation}
with the conventions $\e^{-\infty}=0$ and $\log0=-\infty$. The expectations
exist because $f$ is bounded above, $\cT_{m,s}f$ takes values in
$[-\infty,\sup f]$, and $\cT_{m,0}f=f$. For functions $f,g$ that are
bounded above, $a\in\R$, $m\ge0$, and $s,s'\ge0$, the following hold.
\begin{enumerate}[label=\textup{(T\arabic*)}]
\item\label{I:pf:T1} If $f\le g+a$ on $\R$, then
 $\cT_{m,s}f\le\cT_{m,s}g+a$ on $\R$.
\item\label{I:pf:T2} $\cT_{m,s}\cT_{m,s'}f=\cT_{m,s+s'}f$.
\item\label{I:pf:T3} $t\,\cT_{m,s}f=\cT_{m/t,s}(tf)$ for every $t>0$.
\item\label{I:pf:T4} $\cT_{m,s}f\ge\cT_{0,s}f$.
\end{enumerate}
If $f\equiv-\infty$, then $\cT_{m,s}f\equiv-\infty$ for all $m,s$, and
\ref{I:pf:T2}--\ref{I:pf:T4} for $f$ are immediate; below we assume
$f\not\equiv-\infty$, so that $\sup f$ is finite.
Property \ref{I:pf:T1} holds because $y\mapsto\e^{my}$ is nondecreasing and
$\cT_{m,s}(g+a)=\cT_{m,s}g+a$. For \ref{I:pf:T2}, write
$x+\sqrt{s+s'}\,G$ as $x+\sqrt s\,G+\sqrt{s'}\,G'$. If $m>0$, Tonelli's
theorem applied to $\e^{mf}\ge0$ gives
\[
 \E\exp\bigl\{m\,\cT_{m,s'}f(x+\sqrt s\,G)\bigr\}
 =\E\,\e^{mf(x+\sqrt s\,G+\sqrt{s'}\,G')}
 =\E\,\e^{mf(x+\sqrt{s+s'}\,G)},
\]
and if $m=0$ the same argument applies to $\sup f-f\ge0$. Property
\ref{I:pf:T3} follows from \eqref{I:pf:Top}, and \ref{I:pf:T4} is Jensen's
inequality $\E\e^{mf}\ge\e^{m\E f}$ for $m>0$ and an equality for $m=0$.

The operator $\cT_{m,s}$ solves the Parisi equation over an interval on
which the order parameter equals a constant $m$; this is the Cole--Hopf
transformation. Indeed, if $u$ solves \eqref{I:eq-pde} with $\gamma=m>0$,
then $h=\e^{mu}$ satisfies
\[
 \partial_qh+\frac12\partial_{xx}h
 =mh\Big(\partial_qu+\frac12\partial_{xx}u+\frac m2(\partial_xu)^2\Big)=0,
\]
the backward heat equation, whose solutions are Gaussian averages of their
later values. When $m=0$ the equation is itself the backward heat
equation. The recursion below turns this computation into a definition.

\paragraph{The step recursion.}
Let $T\in[0,1]$. A \emph{step function} on $[0,T)$ is a function
$\gamma=\sum_{j=0}^nm_j\1_{[t_j,t_{j+1})}$ with
$0=t_0<t_1<\cdots<t_{n+1}=T$ and $m_j\ge0$. For such $\gamma$ and a
function $F:\R\to[-\infty,\infty)$ that is bounded above, define
$u_\gamma(\cdot,\cdot\,;F)$ on $[0,T]\times\R$ by the backward recursion
\begin{equation}\label{I:pf:recursion}
 u_\gamma(T,\cdot\,;F)=F,\qquad
 u_\gamma(q,\cdot\,;F)=\cT_{m_j,t_{j+1}-q}\,u_\gamma(t_{j+1},\cdot\,;F)
 \qquad(q\in[t_j,t_{j+1})).
\end{equation}
We call $F$ the \emph{terminal datum} and $T$ the \emph{terminal time};
the terminal time is always clear from the context. By \ref{I:pf:T2}, two
consecutive steps with the same value compose into one step, so inserting a
breakpoint does not change $u_\gamma$. Since two representations of
$\gamma$ have a common refinement, $u_\gamma(\cdot,\cdot\,;F)$ depends only
on $\gamma$ and $F$. For $T=0$ there are no steps and
$u_\gamma(0,\cdot\,;F)=F$. The recursion goes back to Parisi
\cite{Parisi1980Sequence}; see also \cite{Guerra2003},
\cite[Chapter~14]{TalagrandVolII}, and \cite[Chapter~3]{PanchenkoBook}.

A \emph{step order parameter} is an order parameter of the form
\begin{equation}\label{I:pf:stepgamma}
 \gamma(q)=m_j\quad\text{for }q\in[t_j,t_{j+1}),\ 0\le j\le n,
 \qquad 0=t_0<t_1<\cdots<t_n<t_{n+1}=1,
\end{equation}
with $0\le m_0\le\cdots\le m_n=1$ and $\gamma(1)=1$. For such $\gamma$ and
an activation $U$ that is bounded above, $u_\gamma(\cdot,\cdot\,;U)$ is
given by \eqref{I:pf:recursion} with $T=1$ and $F=U$. The same definition
applies to every step function $\gamma$ that is the distribution function
of a probability measure on $[0,1]$; its value $m_n$ on the last interval
$[t_n,1)$ need not be one.

The properties of $\cT_{m,s}$ pass to the recursion. By \ref{I:pf:T1}, for
functions $F,F'$ bounded above and $a\in\R$,
\begin{equation}\label{I:pf:monotone}
 F\le F'+a\ \text{ on }\R
 \quad\Longrightarrow\quad
 u_\gamma(q,x;F)\le u_\gamma(q,x;F')+a\quad\text{on }[0,T]\times\R .
\end{equation}
In particular $F\mapsto u_\gamma(q,x;F)$ is nondecreasing and commutes
with the addition of constants. For real-valued $F,F'$ whose recursions
are finite on $[0,T]\times\R$ (in particular, when both terminal data
are bounded below by a quadratic),
\begin{equation}\label{I:pf:supcontract}
 \sup_{x\in\R}\abs{u_\gamma(q,x;F)-u_\gamma(q,x;F')}\le\sup_{x\in\R}\abs{F-F'} .
\end{equation}
By \ref{I:pf:T4}, \ref{I:pf:T1} and the case $m=0$ of \ref{I:pf:T2},
$u_\gamma(q,x;F)\ge\E F(x+\sqrt{T-q}\,G)$. Hence, if $F(y)\ge-C(1+y^2)$
for all $y$, then
\begin{equation}\label{I:pf:quadlower}
 u_\gamma(q,x;F)\ge\E F\big(x+\sqrt{T-q}\,G\big)\ge-C(1+x^2+T-q)\ge-C(2+x^2) .
\end{equation}
If $\gamma=1$ on $[\bar q,T)$ for some $\bar q\in[0,T)$, then \ref{I:pf:T2}
gives
\begin{equation}\label{I:pf:flatstep}
 u_\gamma(\bar q,x;F)=\cT_{1,T-\bar q}F(x)
 =\log\E\e^{F(x+\sqrt{T-\bar q}\,G)} .
\end{equation}

We next record the regularity of the recursion. Suppose that $F$ is
real-valued and continuous, and that $-C(1+y^2)\le F(y)\le C$ for a
constant $C$. Then $u=u_\gamma(\cdot,\cdot\,;F)$ is real-valued and
continuous on $[0,T]\times\R$, and on each open interval $(t_j,t_{j+1})$
it is $C^\infty$ and solves
\begin{equation}\label{I:pf:pde-step}
 \partial_qu+\frac12\partial_{xx}u+\frac{m_j}2(\partial_xu)^2=0 .
\end{equation}
By \eqref{I:pf:quadlower} and induction over the steps, it suffices to prove
the following for a continuous function $f$ with
$-C'(1+y^2)\le f(y)\le C'$, a number $m\ge0$, and $g(s,x)=\cT_{m,s}f(x)$:
the function $g$ is $C^\infty$ on $(0,\infty)\times\R$ with
$\partial_sg=\frac12\partial_{xx}g+\frac m2(\partial_xg)^2$, and
$g(s,x)\to f(x_0)$ as $(s,x)\to(0,x_0)$. For $m>0$ and $s>0$,
\[
 \e^{mg(s,x)}=\int_\R\frac{\e^{-(y-x)^2/(2s)}}{\sqrt{2\pi s}}\,
 \e^{mf(y)}\dd y ,\qquad 0<\e^{mf}\le\e^{mC'} .
\]
Differentiation under the integral shows that the right side is positive,
$C^\infty$ in $(s,x)$, and solves $\partial_sh=\frac12\partial_{xx}h$;
reading the Cole--Hopf computation backwards gives the equation for $g$.
For $m=0$ the same argument applies to $g$ itself, since
$\abs{f(y)}\le C'(1+y^2)$. For the limit, fix $\rho>0$. For $m>0$,
\[
 \abs{\E\e^{mf(x+\sqrt s\,G)}-\e^{mf(x)}}
 \le\sup_{\abs{y-x}\le\rho}\abs{\e^{mf(y)}-\e^{mf(x)}}
 +2\e^{mC'}\Prob\{\sqrt s\abs G>\rho\},
\]
and for $m=0$ the last term is replaced by
$\E[\abs{f(x+\sqrt s\,G)-f(x)};\sqrt s\abs G>\rho]$, which is at most
$C''(1+x^2)\Prob\{\sqrt s\abs G>\rho\}^{1/2}$ for $s\le1$, with $C''$
depending only on $C'$, by the Cauchy--Schwarz inequality. Letting
$s\downarrow0$ and then $\rho\downarrow0$, the continuity of $f$ shows
that $\cT_{m,s}f\to f$ locally uniformly as $s\downarrow0$ (for $m>0$
because $\e^{mf}$ is continuous and positive), and hence
$g(s,x)\to f(x_0)$.

\paragraph{General order parameters.}
For $\gamma\in\cU$ choose $\bar q\in[Q_\gamma,1)$. There are step order
parameters $\gamma_n$ with $\gamma_n=1$ on $[\bar q,1]$ and
$\norm{\gamma_n-\gamma}_{L^1}\le1/n$. Indeed, let
$0=t_0<\cdots<t_\ell=\bar q$ have mesh at most $1/n$, and put
$\gamma_n(q)=\gamma(t_j)$ on $[t_j,t_{j+1})$ for $j<\ell$ and $\gamma_n=1$
on $[\bar q,1]$. Since $\gamma$ is nondecreasing,
\[
 \int_0^1\abs{\gamma-\gamma_n}\dd q
 \le\sum_{j<\ell}(t_{j+1}-t_j)\big(\gamma(t_{j+1})-\gamma(t_j)\big)
 \le\frac1n .
\]
Further breakpoints may be added to the partition without affecting this
bound. The same construction with $\bar q=1$ (and $\gamma_n(1)=1$)
approximates the distribution function of any probability measure on
$[0,1]$ by nondecreasing step functions with values in $[0,1]$. For general
$\gamma$, and for the terminal data treated below (activations in
class~\ref{I:class-A} or class~\ref{I:class-B}, and the hard wall), the
solution $u_\gamma$ is defined as the limit of $u_{\gamma_n}$. That the
limit exists and does not depend on the approximating sequence follows from
the Lipschitz estimates in $\gamma$:
\Cref{I:pf:trial-continuity} for class~\ref{I:class-A}, \Cref{I:lo-phi-cont}
for class~\ref{I:class-B}, and \Cref{I:pf:coef-cont} for the hard wall. The
properties \eqref{I:pf:monotone}, \eqref{I:pf:supcontract} and
\eqref{I:pf:quadlower} pass to these limits. For mixed $p$-spin models,
Auffinger and W.-K.\ Chen define the solution for general order parameters
in the same way \cite[Section~2]{AuffingerChenProperties}.

\paragraph{The entropy and the cutoff.}
The definitions \eqref{I:eq-parisi} and \eqref{I:eq-hard-terminal} involve a
number $\bar q\in[Q_\gamma,1)$, and neither $\CS(\gamma)$ nor
$u_\gamma(\cdot,\cdot\,;\kappa)$ depends on this choice. We prove this here
for the entropy and for step order parameters; the extension to general
$\gamma\in\cU$ is given after \Cref{I:pf:coef-cont}. For $\CS$, let
$Q_\gamma\le\bar q<\bar q'<1$. Since $\lambda_\gamma(q)=1-q$ on
$[Q_\gamma,1]$,
\[
 \frac12\int_{\bar q}^{\bar q'}\frac{\dd q}{\lambda_\gamma(q)}
 +\frac12\log(1-\bar q')
 =\frac12\log\frac{1-\bar q}{1-\bar q'}+\frac12\log(1-\bar q')
 =\frac12\log(1-\bar q).
\]
Equivalently, since the integrand below vanishes on $[Q_\gamma,1]$,
\begin{equation}\label{I:pf:CScutofffree}
 \CS(\gamma)=\frac12\int_0^1\Big(\frac1{\lambda_\gamma(q)}
 -\frac1{1-q}\Big)\dd q .
\end{equation}
For the hard wall, put
\[
 f_{\bar q}(x)=\log\Phi\Big(\frac{x-\kappa}{\sqrt{1-\bar q}}\Big)
 =\log\Prob\big\{x+\sqrt{1-\bar q}\,G\ge\kappa\big\},
\]
the terminal datum \eqref{I:eq-hard-terminal} at time $\bar q$; its
dependence on $\kappa$ is suppressed. Let $\gamma$ be a step order
parameter and $Q_\gamma\le\bar q<\bar q'<1$. Since $\gamma=1$ on
$[\bar q,\bar q']$, \eqref{I:pf:flatstep} with terminal time $\bar q'$ gives
\[
 \cT_{1,\bar q'-\bar q}f_{\bar q'}(x)
 =\log\Prob\big\{x+\sqrt{\bar q'-\bar q}\,G'+\sqrt{1-\bar q'}\,G\ge\kappa\big\}
 =f_{\bar q}(x).
\]
Thus the recursion from $f_{\bar q'}$ at time $\bar q'$ produces
$f_{\bar q}$ at time $\bar q$, and the two definitions of
$u_\gamma(q,x;\kappa)$ agree on $[0,\bar q]$. The same computation with the
hard constraint $H_\kappa=\log\1_{[\kappa,\infty)}$ of \Cref{I:sec:model} as
terminal datum at time one gives $\cT_{1,1-\bar q}H_\kappa=f_{\bar q}$, so
for every step order parameter $\gamma$ and $\bar q\in[Q_\gamma,1)$,
\begin{equation}\label{I:pf:Hkappa}
 u_\gamma(q,x;H_\kappa)=u_\gamma(q,x;\kappa)\qquad(q\in[0,\bar q]),
 \qquad\text{hence}\qquad
 \cP_\kappa(\gamma)=\alpha u_\gamma(0,0;H_\kappa)+\CS(\gamma).
\end{equation}
Taking $\bar q=q$ in the definition, we obtain for every step order
parameter
\begin{equation}\label{I:pf:hardonflat}
 u_\gamma(q,x;\kappa)=\log\Phi\Big(\frac{x-\kappa}{\sqrt{1-q}}\Big),
 \qquad Q_\gamma\le q<1 .
\end{equation}

\paragraph{Classes with a common cutoff.}
For $0\le r<1$ let
\[
 \cU_r=\{\gamma\in\cU:\gamma=1\text{ on }[r,1]\}=\{\gamma\in\cU:Q_\gamma\le r\}.
\]
The entropy is Lipschitz on each $\cU_r$. For $\gamma_1,\gamma_2\in\cU_r$
use the common cutoff $\bar q=r$. On $[0,r]$ we have
$\lambda_{\gamma_i}\ge\lambda_{\gamma_i}(r)=1-r$, and
$\abs{\lambda_{\gamma_1}(q)-\lambda_{\gamma_2}(q)}\le
\norm{\gamma_1-\gamma_2}_{L^1}$. Hence
\begin{equation}\label{I:pf:CSlip}
 \abs{\CS(\gamma_1)-\CS(\gamma_2)}
 \le\frac12\int_0^r
 \frac{\abs{\lambda_{\gamma_1}-\lambda_{\gamma_2}}}
 {\lambda_{\gamma_1}\lambda_{\gamma_2}}\dd q
 \le\frac r{2(1-r)^2}\norm{\gamma_1-\gamma_2}_{L^1}
 \qquad(\gamma_1,\gamma_2\in\cU_r).
\end{equation}
Each $\cU_r$ is a compact metric space for the $L^1$ distance. The $L^1$
distance is a metric on $\cU_r$, because two right-continuous functions
that agree almost everywhere agree on $[0,1)$. By Helly's selection
theorem, a sequence in $\cU_r$ has a subsequence converging at every point
of $[0,1]$ to a nondecreasing function $g$ with values in $[0,1]$ and $g=1$
on $[r,1]$. The right-continuous version of $g$ lies in $\cU_r$ and
differs from $g$ at countably many points only, so the subsequence
converges to it in $L^1$ by dominated convergence.

\section{Continuity in the order parameter for smooth activations}\label{I:pf:smooth}

We now show that $\gamma\mapsto u_\gamma(0,0;U)$ is Lipschitz for the
$L^1$ distance when $U$ belongs to class~\ref{I:class-A} or
class~\ref{I:class-B}. Three arguments need this. The upper bound of
\Cref{I:sec:upper} is proved for step order parameters and is transferred to
all of $\cU$ within a class $\cU_r$. The lower bound of \Cref{I:sec:lower}
compares two overlap laws in the Wasserstein distance, and these laws need
not equal one near $q=1$. The truncation argument of \Cref{I:sec:parisi}
needs an explicit Lipschitz constant. We therefore allow distribution
functions $\gamma,\nu$ of arbitrary probability measures on $[0,1]$, for
which
\[
 W_1(\gamma,\nu)=\int_0^1\abs{\gamma(q)-\nu(q)}\dd q .
\]

We use one pathwise bound for diffusions whose drift has linear growth.
Let $B$ be a standard Brownian motion on $[0,1]$ and
$B^*=\sup_{t\le1}\abs{B_t}$, so that $\E(B^*)^2\le4$ by Doob's
inequality. If $0\le q\le T\le1$ and $\dd Y_s=\beta(s,Y_s)\dd s+\dd B_s$ on
$[q,T]$ with $Y_q=x$ and $\abs{\beta(s,y)}\le a+K'\abs y$, then
$\abs{Y_s}\le\abs x+2B^*+a+K'\int_q^s\abs{Y_t}\dd t$, since $T-q\le1$, and
Gronwall's inequality gives
\begin{equation}\label{I:pf:gronwall}
 \sup_{s\in[q,T]}\abs{Y_s}\le\big(\abs x+2B^*+a\big)\e^{K'} .
\end{equation}

The next lemma computes the first two derivatives of one Cole--Hopf step.
It is the only place where the form of $\cT_{m,s}$ enters the continuity
estimates.

\begin{lemma}\label{I:pf:onestep}
Let $f\in C^2(\R)$ be bounded above with $f''$ bounded, let $m\ge0$ and
$s>0$, and put $g=\cT_{m,s}f$. For $x\in\R$ let $P_x$ be the law of
$Y=x+\sqrt s\,G$ tilted by $\e^{mf(Y)}$, that is,
$\dd P_x/\dd\Law(Y)=\e^{mf(Y)}/\E\e^{mf(Y)}$. Then $g\in C^2(\R)$,
$g\le\sup f$, and
\begin{equation}\label{I:pf:onestep-formula}
 g'(x)=\E_{P_x}f'(Y),\qquad
 g''(x)=\E_{P_x}f''(Y)+m\Var_{P_x}\big(f'(Y)\big).
\end{equation}
Consequently the following hold.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $\abs{f'}\le L$ on $\R$, then $\abs{g'}\le L$ and
 $\abs{g''}\le\sup\abs{f''}+mL^2$.
\item If $f$ is concave and $f''\ge-K$ on $\R$, then $g$ is concave and
 $g''\ge-K$.
\end{enumerate}
\end{lemma}

\begin{proof}
Since $f'$ has at most linear growth, $f''$ is bounded, and
$\e^{mf}\le\e^{m\sup f}$, the function $\e^{mf}$ and its first two
derivatives $mf'\e^{mf}$ and $(mf''+m^2f'^2)\e^{mf}$, evaluated at
$x+\sqrt s\,G$, are dominated by $C(1+\abs G)^2$ for $x$ in a compact set,
where $C$ depends on the compact set.
Hence we may differentiate $\E\e^{mf(x+\sqrt s\,G)}$ twice under the
expectation, and dividing by $\E\e^{mf(Y)}$ gives \eqref{I:pf:onestep-formula}
for $m>0$. For $m=0$ we have $P_x=\Law(Y)$, and the same argument applied
to $\E f(x+\sqrt s\,G)$ gives $g'=\E f'(Y)$ and $g''=\E f''(Y)$. Part (a)
follows from \eqref{I:pf:onestep-formula} and $\Var_{P_x}f'(Y)\le L^2$. In
part (b), $g''\ge-K$ by \eqref{I:pf:onestep-formula}. If $m=0$, then $g$ is
an average of concave functions. If $m>0$, put
$h(x,y)=\exp\{mf(y)-(y-x)^2/(2s)\}$. Its logarithm is concave in $(x,y)$,
and $\int_\R h(x,y)\dd y=\sqrt{2\pi s}\,\e^{mg(x)}$. By Pr\'ekopa's theorem
\cite[Theorem~6]{Prekopa1973}, the marginal of a log-concave function on
$\R^2$ is log-concave, so $mg$ is concave.
\end{proof}

For the hard-wall terminal datum, the formula for $g''$ in
\eqref{I:pf:onestep-formula} appears in \cite[(4.17)]{ElAlaouiSellke2022}.
Part~II, \Cref{II:appA:rec} proves the same formulas for concave
nondecreasing $f$; here part~(a) also covers data that are neither concave
nor monotone, as in class~\ref{I:class-A}. As in Part~II, \Cref{II:appA:rec},
part~(b) gives concavity one step at a time. Hence \Cref{I:pf:diff}(i) holds
for all step functions with values in $[0,1]$, whereas Part~II,
\Cref{II:appA:diff} and \cite[proof of (4.6)]{ElAlaouiSellke2022} assume the
coefficient nondecreasing.

The next lemma compares the solutions for two step coefficients with the
same terminal datum, at a general terminal time $T$. Part~II,
\Cref{II:appA:diff} proves the identity \eqref{I:pf:FKdiff} for a class of
concave nondecreasing terminal data that contains the hard-wall datum.

\begin{lemma}\label{I:pf:diff}
Let $T\in(0,1]$ and let $F\in C^2(\R)$ be bounded above with $F''$
bounded. Let $\gamma,\nu:[0,T)\to[0,1]$ be step functions, let
$u_\gamma=u_\gamma(\cdot,\cdot\,;F)$ and $u_\nu=u_\nu(\cdot,\cdot\,;F)$ be
given by \eqref{I:pf:recursion} with terminal datum $F$ at time $T$, and put
$w=u_\gamma-u_\nu$. Assume one of the following.
\begin{enumerate}[label=\textup{(\Alph*)}]
\item $\abs{F'}\le L$ on $\R$.
\item $F$ is concave and $F''\ge-K$ on $\R$ for a constant $K\ge0$. In
 this case put $A=\sup F-F(0)+\abs{F'(0)}+K$.
\end{enumerate}
Then the following hold for all $(q,x)\in[0,T]\times\R$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item In case (A), $u_\gamma(q,\cdot)\in C^2(\R)$ and
 $\abs{\partial_xu_\gamma}\le L$. In case (B), $u_\gamma(q,\cdot)\in C^2(\R)$
 and
 \begin{gather*}
 -K\le\partial_{xx}u_\gamma\le0,\qquad
 F(0)-\abs{F'(0)}\abs x-\frac K2(1+x^2)\le u_\gamma(q,x)\le\sup F,\\
 \abs{\partial_xu_\gamma(q,x)}\le A+K\abs x .
 \end{gather*}
 The same holds for $u_\nu$.
\item Let $B$ be a standard Brownian motion and let $Y$ solve
 $\dd Y_s=\beta(s,Y_s)\dd s+\dd B_s$ on $[q,T]$ with $Y_q=x$, where
 $\beta=\frac\gamma2(\partial_xu_\gamma+\partial_xu_\nu)$. This equation
 has a unique strong solution, and
 \begin{equation}\label{I:pf:FKdiff}
 w(q,x)=\frac12\int_q^T(\gamma-\nu)(s)\,
 \E\big[(\partial_xu_\nu)^2(s,Y_s)\big]\dd s .
 \end{equation}
\item In case (A),
 $\abs{w(q,x)}\le\frac{L^2}2\int_q^T\abs{\gamma-\nu}\dd s$. In case (B),
 \[
 \abs{w(q,x)}\le C_{A,K}(1+x^2)\int_q^T\abs{\gamma-\nu}\dd s,
 \qquad C_{A,K}=A^2+3K^2\e^{2K}(16+A^2).
 \]
\end{enumerate}
\end{lemma}

\begin{proof}
Refining the partitions, we may assume that $\gamma$ and $\nu$ are
constant on the intervals $[t_j,t_{j+1})$ of a common partition
$0=t_0<\cdots<t_{n+1}=T$. We divide the proof into four steps.

\proofstep{1}{Proof of (i).}
For $q\in[t_j,t_{j+1})$, $u_\gamma(q,\cdot)$ is
$\cT_{\gamma(t_j),t_{j+1}-q}$ applied to $u_\gamma(t_{j+1},\cdot)$.
Induction over the intervals, starting from the last, and
\Cref{I:pf:onestep} give the following: in case (A), $u_\gamma(q,\cdot)\in
C^2$, $\abs{\partial_xu_\gamma}\le L$, and
$\abs{\partial_{xx}u_\gamma}\le\sup\abs{F''}+(n+1)L^2$ on
$[0,T]\times\R$; in case (B), $u_\gamma(q,\cdot)\in C^2$ is concave with
$\partial_{xx}u_\gamma\ge-K$. In case (B), $u_\gamma\le\sup F$, and
\eqref{I:pf:quadlower} together with $F(y)\ge F(0)+F'(0)y-\frac K2y^2$ gives
\[
 u_\gamma(q,x)\ge\E F\big(x+\sqrt{T-q}\,G\big)
 \ge F(0)+F'(0)x-\frac K2\big(x^2+T-q\big),
\]
which is the asserted lower bound, since $T-q\le1$. For $x\in\{-1,0,1\}$
the right side is at least $F(0)-\abs{F'(0)}-K$. By concavity,
\[
 u_\gamma(q,1)-u_\gamma(q,0)\le\partial_xu_\gamma(q,0)
 \le u_\gamma(q,0)-u_\gamma(q,-1),
\]
so $\abs{\partial_xu_\gamma(q,0)}\le\sup F-F(0)+\abs{F'(0)}+K=A$, and
$\abs{\partial_{xx}u_\gamma}\le K$ gives
$\abs{\partial_xu_\gamma(q,x)}\le A+K\abs x$.

\proofstep{2}{The equation for $w$.}
By \Cref{I:pf:step}, $u_\gamma$ and $u_\nu$ are continuous on
$[0,T]\times\R$, and on each open interval $(t_j,t_{j+1})$ they are smooth
and solve \eqref{I:pf:pde-step} with the constant coefficients $\gamma$ and
$\nu$. Subtracting the two equations and using
\[
 \frac\gamma2(\partial_xu_\gamma)^2-\frac\nu2(\partial_xu_\nu)^2
 =\beta\,\partial_xw+\frac{\gamma-\nu}2(\partial_xu_\nu)^2,
\]
we obtain on each $(t_j,t_{j+1})\times\R$
\begin{equation}\label{I:pf:weq}
 \partial_qw+\frac12\partial_{xx}w+\beta\,\partial_xw
 =-\frac{\gamma-\nu}2(\partial_xu_\nu)^2,
 \qquad w(T,\cdot)=0 .
\end{equation}
By Step 1, $\beta$ is Lipschitz in $y$ uniformly in $s$, and
$\abs{\beta(s,y)}\le a+K'\abs y$ with $(a,K')=(L,0)$ in case (A) and
$(a,K')=(A,K)$ in case (B). It is Borel, since $\partial_xu_\gamma$ and
$\partial_xu_\nu$ are pointwise limits of difference quotients of
continuous functions. Hence the equation for $Y$ has a unique strong
solution \cite[Theorems~5.2.5 and~5.2.9]{KaratzasShreve1991}, and
\eqref{I:pf:gronwall} gives $\E\sup_{s\in[q,T]}Y_s^2<\infty$. Moreover
$\abs{\partial_xw(s,y)}\le2(a+K'\abs y)$ by (i), and
$\abs{w(s,y)}\le C(1+y^2)$ for a constant $C$, because $u_\gamma$ and
$u_\nu$ lie between the lower bound in \eqref{I:pf:quadlower} and $\sup F$
(in case (A), $F(y)\ge F(0)-L\abs y$).

\proofstep{3}{It\^o's formula and the passage through the
breakpoints.}
Fix $j$ with $t_{j+1}>q$, put $t_j'=\max\{q,t_j\}$, and let
$t_j'<s_1<s_2<t_{j+1}$. On $[s_1,s_2]\times\R$ the function $w$ is smooth,
so It\^o's formula applies to $w(s,Y_s)$ on $[s_1,s_2]$. The stochastic
integral $\int_{s_1}^{s_2}\partial_xw(s,Y_s)\dd B_s$ has mean zero, because
$\E\int_{s_1}^{s_2}(\partial_xw)^2(s,Y_s)\dd s\le4\E(a+K'\sup_s\abs{Y_s})^2
<\infty$. Taking expectations and using \eqref{I:pf:weq},
\[
 \E w(s_2,Y_{s_2})-\E w(s_1,Y_{s_1})
 =-\frac12\int_{s_1}^{s_2}(\gamma-\nu)(s)\,\E(\partial_xu_\nu)^2(s,Y_s)\dd s .
\]
Now let $s_1\downarrow t_j'$ and $s_2\uparrow t_{j+1}$. The function $w$
is continuous on $[0,T]\times\R$ and $Y$ has continuous paths. Since
$\abs w\le C(1+y^2)$ and $(\partial_xu_\nu)^2(s,y)\le(a+K'\abs y)^2$ are
dominated along $Y$ by $C'(1+\sup_sY_s^2)$, which is integrable, dominated
convergence gives the same identity with $s_1=t_j'$ and $s_2=t_{j+1}$.
Summing over $j$, and using $Y_q=x$ and $w(T,\cdot)=0$, gives
\eqref{I:pf:FKdiff}.

\proofstep{4}{Proof of (iii).}
In case (A), $(\partial_xu_\nu)^2\le L^2$ in \eqref{I:pf:FKdiff}. In case
(B), $(\partial_xu_\nu)^2(s,y)\le2A^2+2K^2y^2$ by (i). By
\eqref{I:pf:gronwall} with $(a,K')=(A,K)$ and $\E(B^*)^2\le4$,
\[
 \E Y_s^2\le\e^{2K}\E\big(\abs x+2B^*+A\big)^2\le3\e^{2K}\big(x^2+16+A^2\big),
\]
so
\[
 \E(\partial_xu_\nu)^2(s,Y_s)\le2A^2+6K^2\e^{2K}\big(x^2+16+A^2\big)
 \le2C_{A,K}(1+x^2),
\]
and \eqref{I:pf:FKdiff} gives the bound.
\end{proof}

The identity \eqref{I:pf:FKdiff} is the Feynman--Kac formula of Jagannath
and Tobasco \cite[Lemma~14]{JagannathTobasco2016}, and part~(iii) is the analogue of Guerra's bound (see the
beginning of this chapter). Case~(B) covers concave
terminal data whose derivative grows linearly, such as the hard-wall datum
and the activations in class~\ref{I:class-B}.

For activations in class~\ref{I:class-A}, the Lipschitz estimate holds in
the uniform norm and at every time; this is the form used in the upper
bound.

\begin{lemma}\label{I:pf:trial-continuity}
Let $U$ belong to class~\ref{I:class-A} and put $L=\norm{U'}_\infty$. Then
for all $q\in[0,1]$ and all distribution functions $\gamma_1,\gamma_2$ of
probability measures on $[0,1]$, in particular for all
$\gamma_1,\gamma_2\in\cU$,
\begin{equation}\label{I:pf:ucont}
 \sup_{x\in\R}\abs{u_{\gamma_1}(q,x;U)-u_{\gamma_2}(q,x;U)}
 \le\frac{L^2}2\int_q^1\abs{\gamma_1-\gamma_2}\dd s .
\end{equation}
If moreover $\gamma_1,\gamma_2\in\cU_{\bar q}$ for some $\bar q<1$, then
\begin{equation}\label{I:up-trialcontinuity}
 \abs{\cP_U(\gamma_1)-\cP_U(\gamma_2)}
 \le\Big(\frac{\alpha L^2}2+
 \frac{\bar q}{2(1-\bar q)^2}\Big)\norm{\gamma_1-\gamma_2}_{L^1}.
\end{equation}
\end{lemma}

\begin{proof}
For step functions, \eqref{I:pf:ucont} is \Cref{I:pf:diff}(iii) in case (A),
with $T=1$ and $F=U$. For general $\gamma_1,\gamma_2$, let
$\gamma_{i,n}$ be step approximations as in \Cref{I:pf:step}. By
\eqref{I:pf:ucont} for step functions, $(u_{\gamma_{i,n}}(q,\cdot\,;U))_n$ is
Cauchy in the uniform norm, and two approximating sequences of $\gamma_i$
have the same limit, since they can be interleaved. This proves that
$u_{\gamma_i}$ is well defined, and \eqref{I:pf:ucont} passes to the limit.
Finally, \eqref{I:up-trialcontinuity} is $\alpha$ times \eqref{I:pf:ucont} at
$(q,x)=(0,0)$ plus \eqref{I:pf:CSlip} with $r=\bar q$.
\end{proof}

The next lemma gives the Lipschitz estimate for both classes at the
origin, with an explicit constant.

\begin{lemma}\label{I:lo-phi-cont}
Let $U$ belong to class~\ref{I:class-A} or class~\ref{I:class-B}. If $U$
belongs to class~\ref{I:class-A}, put $C^{\rm A}_U=L^2/2$ with
$L=\norm{U'}_\infty$. If $U$ belongs to class~\ref{I:class-B}, put
$C^{\rm B}_U=C_{A,K}$, the constant of \Cref{I:pf:diff}(iii) with
\[
 K=\norm{U''}_\infty,\qquad A=\sup U-U(0)+\abs{U'(0)}+K .
\]
Let $C_U$ be the smallest of the numbers $C^{\rm A}_U$, $C^{\rm B}_U$ that
are defined. Then, for any two probability measures $\gamma,\nu$ on
$[0,1]$,
\begin{equation}\label{I:lo-phi-cont-eq}
 \abs{u_\gamma(0,0;U)-u_\nu(0,0;U)}\le C_U\,W_1(\gamma,\nu).
\end{equation}
Consequently, for $r\in[0,1)$ and $\gamma,\nu\in\cU_r$,
\begin{equation}\label{I:lo-phi-lip}
 \abs{\cP_U(\gamma)-\cP_U(\nu)}
 \le\Big(\alpha C_U+\frac r{2(1-r)^2}\Big)\norm{\gamma-\nu}_{L^1} .
\end{equation}
\end{lemma}

\begin{proof}
If $U$ belongs to class~\ref{I:class-A}, \eqref{I:lo-phi-cont-eq} with the
constant $C^{\rm A}_U$ is \eqref{I:pf:ucont} at $(q,x)=(0,0)$. Let $U$ belong
to class~\ref{I:class-B}. Then $F=U$ satisfies case (B) of \Cref{I:pf:diff}
with $T=1$ and the constants $K$ and $A$ above. For step functions
$\gamma,\nu$ with values in $[0,1]$, \Cref{I:pf:diff}(iii) gives
\[
 \abs{u_\gamma(q,x;U)-u_\nu(q,x;U)}\le C_{A,K}(1+x^2)\int_q^1\abs{\gamma-\nu}\dd s
 \qquad\text{for all }(q,x)\in[0,1]\times\R .
\]
For general $\gamma$, approximate it by step functions as in
\Cref{I:pf:step}. By this estimate the values at $(q,x)$ form a Cauchy
sequence, locally uniformly in $(q,x)$, and the limit does not depend on
the approximating sequence. This defines $u_\gamma(q,x;U)$ (for $U$ in both
classes it agrees with the limit in \Cref{I:pf:trial-continuity}), and the
estimate passes to the limit. At $(q,x)=(0,0)$ it gives
\eqref{I:lo-phi-cont-eq} with the constant $C^{\rm B}_U$. Finally,
\eqref{I:lo-phi-lip} follows from \eqref{I:lo-phi-cont-eq}, the identity
$W_1(\gamma,\nu)=\norm{\gamma-\nu}_{L^1}$ and \eqref{I:pf:CSlip}.
\end{proof}

\section{The hard-wall functional at a finite cutoff}\label{I:fun:finite-cutoff}

We now study $\cP_\kappa(\gamma)$ as a deterministic functional of the
order parameter. The top $Q_\gamma$ of the support is not continuous for
the $L^1$ distance, since adding a small mass near one moves it. We
therefore work on the classes $\cU_r$, $0\le r<1$, and evaluate every
$\gamma\in\cU_r$ with the common terminal time $r$. All constants below
depend on $r$ and on a compact interval $I$ containing $\kappa$, but not on
the number of steps of a step order parameter. None of the results concerns
the limit $r\to1$. Part~II, \Crefrange{II:fun:sec:gauss}{II:fun:sec:kkt}
and Appendix~A, which do not use Part~I, prove the results of this section
other than the martingale identity \eqref{I:pf:bmart}, in a stronger form
with constants that are uniform for $\abs\kappa\le K_0$, and we derive them
from there. Part~II defines the hard-wall solution for step order parameters
by the same recursion, with the terminal datum $f_r$ defined below, and for
general order parameters by the same approximation within $\cU_r$ (Part~II,
\Cref{II:def:orderparam}(iii)), so the two definitions agree.

\paragraph{Gaussian quantities.}
We use the functions
\[
 R(z)=\frac{\phi(z)}{\Phi(z)},\qquad \Rbar(z)=z+R(z),\qquad
 V(z)=R(z)\Rbar(z)\qquad(z\in\R).
\]

\begin{lemma}\label{I:pf:gauss}
The following statements hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For $t>0$,
 \[
 \frac{t\phi(t)}{1+t^2}<\Phi(-t)<\frac{\phi(t)}t,
 \qquad\text{equivalently}\qquad t<R(-t)<t+\frac1t .
 \]
\item $R'=-V$ and $\Rbar'=1-V$.
\item For $z\in\R$ let $T_z$ have the law of $z+G$ conditioned on the
 event $\{z+G\ge0\}$, that is, the law on $[0,\infty)$ with density
 proportional to $\e^{zt-t^2/2}$. Then $\E T_z=\Rbar(z)$ and
 $\Var(T_z)=1-V(z)$. Consequently $\Rbar>0$ and $0<V<1$.
\end{enumerate}
\end{lemma}

\begin{proof}
The functions $R$, $\Rbar$, $V$, and the variable $T_z$ are those of Part~II,
\Cref{II:fun:sec:gauss}. Part~(i) is Part~II, \Cref{II:fun:gauss}(b), and
parts~(ii) and~(iii) are contained in Part~II, \Cref{II:fun:gauss}(a).
\end{proof}

Part~(i) consists of Gordon's bounds for the Mills ratio \cite{Gordon1941},
and the bound $V<1$ in part~(iii) is due to Sampford \cite{Sampford1953}. El
Alaoui and Sellke collect these facts, in terms of the inverse Mills ratio,
in \cite[Lemma~17]{ElAlaouiSellke2022}.

\paragraph{The terminal datum.}
Fix $r\in[0,1)$. For $\gamma\in\cU_r$, the hard-wall solution
$u_\gamma(\cdot,\cdot\,;\kappa)$ on $[0,r]\times\R$ is given by the
recursion \eqref{I:pf:recursion} with terminal time $r$ and terminal datum
\[
 f_r(x)=\log\Phi\Big(\frac{x-\kappa}{\sqrt{1-r}}\Big),
\]
by \eqref{I:eq-hard-terminal} with $\bar q=r$; for step order parameters this
is the definition, and for general $\gamma\in\cU_r$ it is completed in
\Cref{I:pf:coef-cont}. Using the same terminal time for all of $\cU_r$
avoids the discontinuity of $\gamma\mapsto Q_\gamma$. With
$z=(x-\kappa)/\sqrt{1-r}$, \Cref{I:pf:gauss} gives
\begin{equation}\label{I:pf:terminal}
 f_r(x)\le0,\qquad
 f_r'(x)=\frac{R(z)}{\sqrt{1-r}}>0,\qquad
 0<-f_r''(x)=\frac{V(z)}{1-r}<\frac1{1-r}.
\end{equation}
Every derivative of $f_r$ has polynomial growth, uniformly for $\kappa$ in
a compact interval; this gives the case $r=0$ of \Cref{I:pf:apriori}(v).
Indeed, $R'=-zR-R^2$, so every derivative of $R$ is a polynomial in $z$ and
$R$, and $0<R(z)\le R(0)+\abs z$ because $-1<R'<0$ by
\Cref{I:pf:gauss}(ii),(iii). Throughout the rest of this section, $I$ is a
compact interval, $\kappa\in I$, $K=(1-r)^{-1}$, and constants depend only on
$r$ and $I$ unless stated otherwise.

\paragraph{Notation.}
The following abbreviations are used in this section and in
\Cref{I:sec:hardwall}. We fix $\kappa\in\R$ and $\gamma\in\cU$, and write
\begin{gather*}
 Q=Q_\gamma,\qquad \delta=1-Q,\qquad \lambda=\lambda_\gamma,\qquad
 u=u_\gamma(\cdot,\cdot\,;\kappa),\\
 b=\partial_xu,\qquad
 c=-\partial_{xx}u,\qquad v=\lambda c .
\end{gather*}
Thus $\lambda(q)\ge\lambda(Q)=\delta>0$ for $q\in[0,Q]$, and $u$ is
defined on $[0,1)\times\R$ by \eqref{I:pf:hardonflat}. We write
\[
 \cL=\partial_q+\frac12\partial_{xx}+\gamma b\,\partial_x
\]
for the generator of the diffusion
\begin{equation}\label{I:pf:X}
 \dd X_q=\gamma(q)\,b(q,X_q)\dd q+\dd B_q,\qquad X_0=0,
\end{equation}
where $B$ is a standard Brownian motion. For $\gamma\in\cU_r$ we consider
$X$ on $[0,r]$, and we write $X^{s,x}$ for the solution of the equation in
\eqref{I:pf:X} on $[s,r]$ with $X^{s,x}_s=x$; it exists and is unique by
\Cref{I:pf:apriori}(iii) for step order parameters and by
\Cref{I:pf:coef-cont} in general. On $[0,Q]$, $X$ is the Parisi diffusion
\eqref{I:eq-diffusion} of \Cref{I:sec:model}, and the processes defined with
two admissible values of $r$ agree on their common interval. It is also the
diffusion of Part~II, \eqref{II:fun:X}. When two order parameters
$\gamma,\widetilde\gamma$ are compared, we indicate the order parameter as a
subscript, as in $u_{\widetilde\gamma}$, $b_\gamma$, or $X^{\widetilde\gamma}$.
With this notation, the hard-wall functional \eqref{I:eq-kappac} with cutoff
$\bar q=Q$ reads
\begin{equation}\label{I:fun:def}
 \cP_\kappa(\gamma)=\alpha u(0,0)+\frac12\int_0^Q\frac{\dd q}{\lambda(q)}
 +\frac12\log\delta
 =\alpha u(0,0)+\frac12\int_0^1\Big(\frac1{\lambda(q)}-\frac1{1-q}\Big)\dd q,
\end{equation}
the second form by \eqref{I:pf:CScutofffree}, and
$\cP_*(\kappa)=\inf_{\gamma\in\cU}\cP_\kappa(\gamma)$.

\paragraph{A priori bounds and continuity.}
The next lemma collects the bounds on the solution and the diffusion that
justify It\^o's formula and the Feynman--Kac formula in the rest of this part.

\begin{lemma}\label{I:pf:apriori}
Fix $r\in[0,1)$ and a compact interval $I$. There is a constant $C$, and
for each $p\ge1$ and $k\ge1$ there are constants $C_p$ and $C'_k$,
depending only on $r$, $I$, and $p$ or $k$, such that for every $\kappa\in
I$ and every step order parameter $\gamma\in\cU_r$ the following hold on
$[0,r]\times\R$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $-C(1+x^2)\le u(q,x)\le0$.
\item On each open interval where $\gamma$ is constant, $u$ is smooth and
 \[
 \cL b=0,\qquad \cL c=\gamma c^2 .
 \]
\item $0\le c\le(1-r)^{-1}$ and $\abs{b(q,x)}\le C(1+\abs x)$. In
 particular the drift $\gamma b$ in \eqref{I:pf:X} is Lipschitz in $x$ with
 constant $(1-r)^{-1}$ and has linear growth, so the equation in
 \eqref{I:pf:X} has a unique strong solution $X^{s,x}$ from every starting
 point $(s,x)\in[0,r]\times\R$.
\item $\E\sup_{t\in[s,r]}\abs{X^{s,x}_t}^p\le C_p(1+\abs x)^p$; in
 particular $\E\sup_{q\le r}\abs{X_q}^p\le C_p$.
\item $\abs{\partial_x^ku(q,x)}\le C'_k(1+\abs x)^{C'_k}$, and $\partial_x^ku$
 is continuous on $[0,r]\times\R$.
\end{enumerate}
\end{lemma}

\begin{proof}
For $r=0$ the statements concern $u=f_0$ only and follow from
\eqref{I:pf:terminal} and the polynomial growth of the derivatives of $f_0$
noted after it; let $r>0$. Every statement is contained in Part~II,
Chapter~2, applied with $K_0=\max_{\kappa\in I}\abs\kappa$; the constants
there depend only on $r$, $K_0$, and $p$ or $k$. Part~(i) and the bound on $b$
in~(iii) are Part~II, \Cref{II:lem:regularity}(b). By Part~II,
\Cref{II:lem:regularity}(c), $0<c<1/\lambda\le(1-r)^{-1}$ on
$[0,r]\times\R$, since $\lambda\ge\lambda(r)=1-r$ there. Hence
$\abs{\partial_x(\gamma b)}=\gamma c\le(1-r)^{-1}$, and the drift $\gamma b$
has linear growth. Strong existence and uniqueness for \eqref{I:pf:X} are
stated in Part~II after \eqref{II:fun:X}. Part~(ii) is Part~II,
\Cref{II:lem:regularity}(a) and \Cref{II:lem:generator}(a). Part~(iv) is
Part~II, \Cref{II:fun:diffusion}(a), since $1+\abs x^p\le(1+\abs x)^p$ for
$p\ge1$. Part~(v) is Part~II, \Cref{II:lem:regularity}(a),(b): the bound
there is $C_k(1+\abs x^{p_k})\le2C_k(1+\abs x)^{p_k}$, so one may take
$C'_k=\max\{2C_k,p_k\}$.
\end{proof}

Parts~(i) and~(iii) correspond to the bounds
\cite[(4.4)--(4.6)]{ElAlaouiSellke2022}, and part~(v) is a weaker form of
\cite[(4.7)]{ElAlaouiSellke2022}, with polynomial growth in place of
boundedness.

The next lemma is the hard-wall counterpart of \Cref{I:lo-phi-cont}. It
extends the solution, its derivatives, and the diffusion to general
order parameters, and it is the source of the compactness and continuity
used in \Cref{I:sec:hardwall}. For mixed $p$-spin models, the
convergence of all spatial derivatives of the solution as the order
parameter converges is \cite[Proposition~1]{AuffingerChenProperties}.

\begin{lemma}\label{I:pf:coef-cont}
Fix $r\in[0,1)$ and a compact interval $I$. There is a constant $C$
depending only on $r$ and $I$, and for each $p\ge1$ a constant $C_p$
depending only on $r$, $I$, and $p$, such that for all $\kappa\in I$ and
all step order parameters $\gamma,\widetilde\gamma\in\cU_r$, with
$\eps=\norm{\widetilde\gamma-\gamma}_{L^1}$,
\begin{equation}\label{I:pf:wbounds}
 \abs{u_{\widetilde\gamma}(q,x)-u_\gamma(q,x)}\le C\eps(1+x^2),
 \qquad
 \abs{b_{\widetilde\gamma}(q,x)-b_\gamma(q,x)}\le C\eps(1+\abs x)
\end{equation}
on $[0,r]\times\R$. For every $k\ge2$ and $A_0>0$,
\[
 \sup\Big\{\abs{\partial_x^ku_{\widetilde\gamma}(q,x)-\partial_x^ku_\gamma(q,x)}:
 q\in[0,r],\ \abs x\le A_0\Big\}\longrightarrow0
 \qquad\text{as }\eps\to0,
\]
uniformly in $\kappa\in I$ and in the step order parameters. When
$X^{\widetilde\gamma}$ and $X^\gamma$ start from the same point
$(s,x)\in[0,r]\times\R$ and are driven by the same Brownian motion,
\begin{equation}\label{I:pf:Xbound}
 \E\sup_{t\in[s,r]}\abs{X^{\widetilde\gamma}_t-X^\gamma_t}^p
 \le C_p\eps^p(1+\abs x)^p .
\end{equation}
Consequently the solution $u$, its spatial derivatives, and the diffusion
$X$ extend from step order parameters to every $\gamma\in\cU_r$ by $L^1$
approximation within $\cU_r$, and the bounds of \Cref{I:pf:apriori}(i),
(iii)--(v) and of this lemma hold for all $\gamma,\widetilde\gamma\in\cU_r$.
If $\gamma\in\cU_r$ equals a constant $m$ on an interval $[a,a')\subset
[0,r]$, then $u(q,\cdot)=\cT_{m,a'-q}u(a',\cdot)$ for $q\in[a,a')$, and $u$ is
smooth and satisfies $\cL b=0$ and $\cL c=\gamma c^2$ on $(a,a')\times\R$.
Finally,
\begin{equation}\label{I:pf:Plip}
 \abs{\cP_\kappa(\widetilde\gamma)-\cP_\kappa(\gamma)}
 \le\Big(\alpha C+\frac r{2(1-r)^2}\Big)\norm{\widetilde\gamma-\gamma}_{L^1}
 \qquad(\gamma,\widetilde\gamma\in\cU_r,\ \kappa\in I).
\end{equation}
In particular $\cP_\kappa$ is continuous on the compact set $\cU_r$,
uniformly for $\kappa\in I$, and attains its minimum over $\cU_r$.
\end{lemma}

\begin{proof}
For $r=0$ the class $\cU_0$ has one element; let $r>0$. We apply the
results of Part~II, Chapter~2 with $K_0=\max_{\kappa\in I}\abs\kappa$; they
hold for all $\gamma,\widetilde\gamma\in\cU_r$, and their constants depend
only on $r$, $K_0$, and $p$ or $k$. The solution for general
$\gamma\in\cU_r$ is the limit of the solutions for step approximations in
$\cU_r$ (Part~II, \Cref{II:def:orderparam}(iii)). By Part~II,
\Cref{II:lem:regularity}(f), for every $k\ge0$,
\[
 \abs{\partial_x^ku_{\widetilde\gamma}(q,x)-\partial_x^ku_\gamma(q,x)}
 \le C_k\eps(1+\abs x^{p_k})\qquad\text{on }[0,r]\times\R,
\]
with $p_0=2$ and $p_1=1$. The cases $k=0,1$ give \eqref{I:pf:wbounds}, the
cases $k\ge2$ give the convergence of the higher derivatives, and the
derivatives of $u_\gamma$ are the limits of those of its step
approximations. The bound \eqref{I:pf:Xbound} is Part~II,
\Cref{II:fun:diffusion}(b); in particular the diffusions of step
approximations converge to $X^\gamma$. Part~II, \Cref{II:lem:regularity}(a)--(c)
and \Cref{II:fun:diffusion}(a) hold for general $\gamma\in\cU_r$, so the proof
of \Cref{I:pf:apriori} gives its parts~(i) and (iii)--(v) for all
$\gamma\in\cU_r$. If $\gamma=m$ on $[a,a')$, then
$u(q,\cdot)=\cT_{m,a'-q}u(a',\cdot)$ for $q\in[a,a')$ by Part~II,
\Cref{II:fun:colehopf}(a), and $u$ is smooth and satisfies $\cL b=0$ and
$\cL c=\gamma c^2$ on $(a,a')\times\R$ by Part~II,
\Cref{II:lem:regularity}(a) and \Cref{II:lem:generator}(a). Finally, the
first bound in \eqref{I:pf:wbounds} at $(0,0)$ controls the energy term of
$\cP_\kappa$, and \eqref{I:pf:CSlip} controls the entropy term; this proves
\eqref{I:pf:Plip}. Compactness of $\cU_r$ was shown in \Cref{I:pf:step}.
\end{proof}

We record a consequence of \Cref{I:pf:coef-cont}. If
$\gamma\in\cU_r\subset\cU_{r'}$ with $r<r'<1$, then the step approximations
of $\gamma$ in $\cU_r$ also lie in $\cU_{r'}$, and for them the solutions
computed with the cutoffs $r$ and $r'$ agree on $[0,r]$ by the discussion
before \eqref{I:pf:Hkappa}. Passing to the limit, $u_\gamma(\cdot,\cdot\,;\kappa)$
and $\cP_\kappa(\gamma)$ do not depend on the cutoff for any $\gamma\in\cU$,
and \eqref{I:pf:hardonflat} holds for every $\gamma\in\cU$. This is also
Part~II, \Cref{II:fun:cutoff}.

We next record the signs of $b$, $c$, and $1-v$, which sharpen
\Cref{I:pf:apriori}(iii) to strict inequalities, and the martingale structure
along the diffusion. They are the starting point of the analysis in
\Cref{I:sec:hardwall}.

\begin{lemma}\label{I:pf:analytic}
Let $r\in[0,1)$, $\kappa\in\R$, and $\gamma\in\cU_r$. Then, on
$[0,r]\times\R$,
\begin{equation}\label{I:fun:analytic}
 b>0,\qquad 0<v<1,\qquad\text{so that}\qquad 0<c<\frac1\lambda\le\frac1{1-r}.
\end{equation}
Moreover, for $q\in[0,r]$,
\begin{equation}\label{I:pf:bmart}
 b(q,X_q)=b(0,0)-\int_0^qc(s,X_s)\dd B_s ;
\end{equation}
in particular $b(q,X_q)$ is a square-integrable martingale on $[0,r]$.
\end{lemma}

\begin{proof}
The signs \eqref{I:fun:analytic} are Part~II, \Cref{II:lem:regularity}(b),(c),
applied with $K_0=\abs\kappa$; the last inequality holds because
$\lambda\ge\lambda(r)=1-r$ on $[0,r]$. It remains to prove \eqref{I:pf:bmart}.
For $r=0$ there is nothing to prove; let $r>0$ and take $I=\{\kappa\}$.

\proofpart{Step order parameters.}
Let $\gamma$ be a step order parameter and fix $(s,x)\in[0,r]\times\R$. By
It\^o's formula on each open interval of constancy and $\cL b=0$,
$\dd b(t,X^{s,x}_t)=\partial_xb(t,X^{s,x}_t)\dd B_t=-c(t,X^{s,x}_t)\dd B_t$
there. Since $b$ is continuous on $[0,r]\times\R$ with linear growth and
$0\le c\le K$ by \Cref{I:pf:apriori}(iii),(v), the identity extends to the
endpoints of the intervals as in Step 3 of the proof of \Cref{I:pf:diff}, and
\[
 b(t,X^{s,x}_t)=b(s,x)-\int_s^tc(t',X^{s,x}_{t'})\dd B_{t'}\qquad(t\in[s,r]).
\]
With $(s,x)=(0,0)$ this is \eqref{I:pf:bmart}, and since $0\le c\le K$ the
stochastic integral is a square-integrable martingale on $[0,r]$.

\proofpart{General order parameters.}
Let $\gamma\in\cU_r$, let $\gamma_n\in\cU_r$ be step approximations, and
write $X^n=X^{\gamma_n}$, $b_n=b_{\gamma_n}$, and $c_n=c_{\gamma_n}$. By
\Cref{I:pf:coef-cont}, $c_n\to c$ uniformly on compact subsets of
$[0,r]\times\R$, and $X^n\to X$ in every moment, uniformly on $[0,r]$. By
\eqref{I:pf:wbounds} and the Lipschitz bound $\abs{\partial_xb}\le K$,
\[
 \abs{b_n(q,X^n_q)-b(q,X_q)}\le C\eps_n(1+\abs{X^n_q})+K\abs{X^n_q-X_q},
\]
with $\eps_n=\norm{\gamma_n-\gamma}_{L^1}$, so $b_n(q,X^n_q)\to b(q,X_q)$ in
$L^2$. Moreover $c_n(s,X^n_s)\to c(s,X_s)$ in probability for each $s$, by
the locally uniform convergence of $c_n$, the continuity of $c$, and the
convergence of $X^n$; since $0\le c_n,c\le K$, dominated convergence and
It\^o's isometry give
$\int_0^qc_n(s,X^n_s)\dd B_s\to\int_0^qc(s,X_s)\dd B_s$ in $L^2$. The
identity \eqref{I:pf:bmart} for $\gamma_n$ therefore passes to the limit,
almost surely for each fixed $q\in[0,r]$. Both sides of \eqref{I:pf:bmart}
have continuous paths, since $b$ and $X$ are continuous and the stochastic
integral has a continuous version, so the identity holds simultaneously for
all rational $q$ on one event of probability one, and then for all
$q\in[0,r]$ by continuity.
\end{proof}

The martingale identity \eqref{I:pf:bmart} is the hard-wall form of
\cite[Lemma~2]{AuffingerChen2015Uniqueness}. Part~II,
\Cref{II:lem:generator}(b) states the martingale property of $b(q,X_q)$
without the stochastic integral.

\paragraph{The first variation.}
For $\gamma\in\cU_r$ and $q\in[0,r]$ set
\begin{equation}\label{I:fun:D}
 D(q)=\alpha\E b(q,X_q)^2-\int_0^q\lambda(t)^{-2}\dd t,
 \qquad S(q)=\alpha\lambda(q)^2\E c(q,X_q)^2 .
\end{equation}
The first term of $D$ comes from the energy term of $\cP_\kappa$ and the
second from the entropy term, as the proof of Part~II, \Cref{II:prop:kkt}(a)
shows. Since $v=\lambda c$, these are the functions $D$ and $S$ of Part~II,
\eqref{II:fun:scalars}. The function $D$ and the first variation below are
the basic tools of \Cref{I:sec:hardwall}.

\begin{lemma}\label{I:pf:first-variation}
Let $r\in[0,1)$, $\kappa\in\R$, and $\gamma,\widetilde\gamma\in\cU_r$. The
function $D$ is continuously differentiable on $[0,r]$ with
\[
 D'=\frac{S-1}{\lambda^2}.
\]
Moreover, with $\gamma_\theta=\gamma+\theta(\widetilde\gamma-\gamma)\in\cU_r$
for $\theta\in[0,1]$,
\begin{equation}\label{I:fun:variation}
 \left.\frac{\dd}{\dd\theta}\cP_\kappa(\gamma_\theta)\right|_{\theta=0+}
 =\frac12\int_0^r(\widetilde\gamma-\gamma)(q)\,D(q)\dd q .
\end{equation}
\end{lemma}

\begin{proof}
The formula for $D'$ is among the generator identities of Part~II,
\Cref{II:lem:generator}(c)(i), and
\eqref{I:fun:variation} is the first equality in Part~II,
\eqref{II:fun:variation} (\Cref{II:prop:kkt}(a)); both hold for all
$\gamma,\widetilde\gamma\in\cU_r$ and $\kappa\in\R$.
\end{proof}

Formula \eqref{I:fun:variation} is the hard-wall analogue of the directional
derivative of the Parisi functional of mixed $p$-spin models computed by
W.-K.\ Chen \cite[Theorem~2]{Chen2017Variational}; see also
\cite[Proposition~6.8]{AlaouiMontanariSellke2021}. The first variation of El Alaoui and Sellke
\cite[(4.15)]{ElAlaouiSellke2022} involves the same function $D$; the
beginning of this chapter compares the two. The formula for $D'$ is the
analogue of \cite[Proposition~3]{AuffingerChenProperties}, where Auffinger
and W.-K.\ Chen differentiate the corresponding function for mixed $p$-spin
models. Talagrand computed the derivative of the Parisi functional when the
order parameter is transported by a map close to the identity
\cite{TalagrandParisiMeasures}.

\chapter{The upper bound}\label{I:sec:upper}

This chapter proves that $\cP_U(\gamma)$ bounds the free energy from above
for every order parameter $\gamma$ and every activation $U$ in
class~\ref{I:class-A} (\Cref{I:up-soft}), and deduces upper bounds for the
feasible volume and for the maximal margin. \Cref{I:up-cascade} is a change
of measure on a Ruelle probability cascade with marks, which turns Gibbs
averages over the leaves into expectations along a Markov chain, and
\Cref{I:up-cmconsequences} deduces that conditional overlaps are
nondecreasing in the branching level.
\Cref{I:gc:finite} computes a Gaussian cascade exactly.
\Cref{I:up-derivatives} gives the derivatives of the interpolating free
energy. \Cref{I:up-concentration} proves concentration of the free energy and
computes its derivatives in the perturbation parameters, and
\Cref{I:up-contact,I:up-sync} use it to control the conditional covariance of
the two overlaps. \Cref{I:up-sphere} bounds the spherical term by the
Crisanti--Sommers entropy. \Cref{I:up-comparisonprop} combines these facts
through a maximum principle in the interpolation time.
\Cref{I:up-hardvolume} passes to the hard wall, with a bounded source term,
and \Cref{I:up-cap,I:up-margin}, with \Cref{I:up-sidak}, bound the maximal
margin.

Step~1 of \Cref{I:sec:ideas} outlines the argument and introduces the
notation used below. The proof follows that of
\cite[Theorem~4.1]{Mourrat2021}, a step in Mourrat's proof that the
Hamilton--Jacobi limit bounds the free energy of bipartite models from above
\cite[Theorem~1.1]{Mourrat2021}. As there, the atoms of the order parameter
have equal mass, the derivative in $t$ is a sum of products of conditional
overlap means and a conditional covariance (see \cite[(2.23)]{Mourrat2021}),
and Mourrat's perturbation enforces the Ghirlanda--Guerra identities only at
contact points (\Cref{I:up:interpolation,I:up:contact-sec}). Four things
differ. The row side carries a non-Gaussian activation $U$, with no sign
condition on $U'$, in place of Mourrat's bilinear Gaussian energy. Only the
spin side has free cascade levels, so the viscosity argument becomes a maximum
principle in $t$ for the maximum over $p$ (\Cref{I:up:comparison}). The
monotonicity of the response overlaps $\zeta_l$ follows from a change of
measure on a marked cascade; its Gaussian analogue is the monotonicity of the
normalized derivatives of the enriched free energy in the cascade parameters
\cite[Lemma~2.4]{Mourrat2021} (see also
\cite[Proposition~14.3.2]{TalagrandVolII}). The bound closes on the Parisi
functional $\cP_U(\gamma_h)$ instead of the solution of a Hamilton--Jacobi
equation.

Throughout this chapter, $b_a=g_a/\sqrt N$ for the rows $g_a$ of $\bG$,
$\alpha_N=M/N\to\alpha$, and $\alpha'=\sup_N\alpha_N<\infty$. For $U$ in
class~\ref{I:class-A} we write $U_{\max}=\sup U$ and $L=\norm{U'}_\infty$.

\begin{theorem}\label{I:up-soft}
Let $U$ belong to class~\ref{I:class-A}. For every $\gamma\in\cU$,
\begin{equation}\label{I:up-softbound}
 \limsup_{N\to\infty}F_N(U)\le\cP_U(\gamma).
\end{equation}
Moreover, $\Prob\{f_N(U)>\cP_U(\gamma)+\varepsilon\}\to0$ for every
$\varepsilon>0$.
\end{theorem}

\Cref{I:sec:parisi} combines \Cref{I:up-soft} with the lower bound of
\Cref{I:sec:lower}.

\section{A change of measure on a marked cascade}\label{I:up:cascade-sec}

The interpolation places Gaussian fields on the nodes of a Ruelle probability
cascade. Its free energy is an iterated logarithmic moment over the levels of
the tree,
and to differentiate it we need to express averages over the cascade weights
as expectations along a Markov chain on the marks. The following
change-of-measure identity does this. It also gives the law of the branching
level of two leaves sampled from the weights, and it shows that conditional
overlaps are nondecreasing in the level.

\paragraph{The cascade.}
Fix $k\ge0$ and $0<\theta_1<\cdots<\theta_k<1$, and set $\theta_0=0$,
$\theta_{k+1}=1$, and $w_l=\theta_{l+1}-\theta_l$ for $0\le l\le k$. The nodes
of depth $l$ are the strings $\beta\in\N_*^l$, with the empty string as the
root, and the leaves are the nodes of depth $k$. For a leaf $\beta$ we write
$\beta|l$ for its ancestor at depth $l$, and for two leaves we put
$\beta\wedge\beta'=\max\{l:\beta|l=\beta'|l\}$. At every node of depth $l-1$,
independently, place a Poisson point process on $(0,\infty)$ with intensity
measure $\theta_lx^{-1-\theta_l}\dd x$. Its points, in decreasing order, are
attached to the edges from that node to its children; $\pi_\beta$ denotes the
point attached to the edge into the node $\beta$. For a leaf $\beta$ put
\[
 \Pi_\beta=\prod_{l=1}^k\pi_{\beta|l},\qquad \Pi=\sum_\beta\Pi_\beta,\qquad
 v_\beta=\frac{\Pi_\beta}{\Pi}.
\]
The weights $(v_\beta)$ are the Ruelle probability cascade
\cite{Ruelle1987}. For $k=0$ the root is the only leaf, and $\Pi=v=1$.

Independently of the cascade, attach to each node $\beta$ of depth $l\ge1$ a
random \emph{mark} $e_\beta$ with law $P_l$ on a standard Borel space; marks at
different nodes are independent. The root mark $e_0$ is fixed for now; below it
contains the disorder shared by all leaves. For a leaf $\beta$ write
$e_{[\beta]}=(e_0,e_{\beta|1},\ldots,e_{\beta|k})$ for the marks along its path.
Let $X_k(e_0,\ldots,e_k)$ be a measurable function of a path of marks, and
define backwards, for $l=k,\ldots,1$,
\begin{equation}\label{I:up-recursion}
 X_{l-1}(e_0,\ldots,e_{l-1})=\frac1{\theta_l}\log\int \e^{\theta_lX_l}\dd P_l(e_l),
 \qquad
 \mathsf K_l(\dd e_l\mid e_0,\ldots,e_{l-1})
 =\e^{\theta_l(X_l-X_{l-1})}P_l(\dd e_l).
\end{equation}
We assume that every $X_l$ is finite on every path. Then each $\mathsf K_l$ is
a probability kernel. We write $\E_{\mathsf K}$ for expectation over the
Markov chain $(e_0,e_1,\ldots,e_k)$ started from $e_0$ with the kernels
$\mathsf K_1,\ldots,\mathsf K_k$, and, for $0\le l\le k$, $\E_{\mathsf K,l}$
for expectation over two paths $(e,e')$ that coincide up to depth $l$, follow
the chain up to depth $l$, and then continue independently with the kernels
$\mathsf K_{l+1},\ldots,\mathsf K_k$.

\begin{lemma}\label{I:up-cascade}
The quantities $\Pi$ and $W=\sum_\beta v_\beta \e^{X_k(e_{[\beta]})}$ are positive
and finite almost surely. Let $\omega_\beta=v_\beta \e^{X_k(e_{[\beta]})}/W$ be the
associated Gibbs weights on the leaves. Then, for every measurable $\varphi$
that is nonnegative, or integrable under the law on the right side,
\begin{align}
 \E\sum_\beta\omega_\beta\,\varphi(e_{[\beta]})&=\E_{\mathsf K}\varphi(e),\label{I:up-onepath}\\
 \E\sum_{\beta,\beta'}\omega_\beta\omega_{\beta'}\1_{\{\beta\wedge\beta'=l\}}
 \varphi(e_{[\beta]},e_{[\beta']})&=w_l\,\E_{\mathsf K,l}\varphi(e,e'),
 \qquad 0\le l\le k.\label{I:up-twopath}
\end{align}
Moreover, conditionally on every value of the root mark $e_0$,
\begin{equation}\label{I:up-stableidentity}
 \log W=X_0(e_0)+\log\Pi'-\log\Pi,
 \qquad \Pi'\overset d=\Pi,\qquad \E\abs{\log\Pi}^2<\infty .
\end{equation}
\end{lemma}

In words, \eqref{I:up-onepath} says that the path of marks of a leaf sampled
from the Gibbs weights is distributed as the chain with the kernels
$\mathsf K_l$, and \eqref{I:up-twopath} says that two independently sampled
leaves branch at depth $l$ with probability $w_l$, whatever the function $X_k$,
and that their paths then share the first $l$ marks and continue
independently.

These are known properties of Ruelle probability cascades, and they rest on
the invariance property of Bolthausen and Sznitman
\cite{BolthausenSznitman1998}; see \cite[Chapter~2]{PanchenkoBook}. With marks and the kernels $\mathsf K_l$,
\eqref{I:up-onepath} and \eqref{I:up-twopath} correspond to
\cite[Theorems~6 and~7]{PanchenkoTalagrand2007Cascades}, and
\eqref{I:up-stableidentity} to \cite[(3.12)--(3.13)]{PanchenkoTalagrand2007Cascades};
Panchenko and Talagrand use them to write Guerra's interpolation on a cascade.
See also \cite{Arguin2007}. Steps~1 and~3 of the proof follow
\cite[Lemmas~2 and~3]{PanchenkoTalagrand2007Cascades}, and Step~4 follows
Mourrat's derivation of the law of $\beta\wedge\beta'$ by Gaussian integration
by parts \cite{Mourrat2022CJM}, which adapts the derivation of
\cite[(2.82)]{PanchenkoBook}.

\begin{proof}
For $k=0$ we have $W=\e^{X_0(e_0)}$, $\omega=1$, and $w_0=1$, and all
assertions hold with $\Pi=\Pi'=1$. Let $k\ge1$. We divide the proof into four
steps.

\proofstep{1}{A Poisson computation.} Let $(x_n)$ be a
Poisson process with intensity $\theta x^{-1-\theta}\dd x$, let $(e_n)$ be
independent marks with law $P$, and let $f$ be measurable with
$c=\int \e^{\theta f}\dd P<\infty$. By the mapping and marking theorems for Poisson
processes \cite[Chapters~2 and~5]{Kingman1993}, the pairs
$(x_n\e^{f(e_n)},e_n)$ form a Poisson process with intensity
\[
 c\,\theta y^{-1-\theta}\dd y\otimes c^{-1}\e^{\theta f(e)}P(\dd e).
\]
Indeed, for a test function $\chi$ the substitution $y=x\e^{f(e)}$ gives
\[
 \iint\chi(x\e^{f(e)},e)\,\theta x^{-1-\theta}\dd x\,P(\dd e)
=\iint\chi(y,e)\,\theta y^{-1-\theta}\e^{\theta f(e)}\dd y\,P(\dd e).
\]
After the
first coordinate is multiplied by $c^{-1/\theta}$, the first factor becomes
$\theta y^{-1-\theta}\dd y$ again. Since the intensity is a product, after
ranking the first coordinates the marks are independent with law
$c^{-1}\e^{\theta f}P$ and independent of the ranked points. If each mark also
carries an independent subtree and $f$ depends only on the first component of
the mark, the conditional law of the subtree given the first component is
unchanged.

\proofstep{2}{The totals.} The sum $S_\theta$ of the points of
one process satisfies $\E \e^{-uS_\theta}=\exp\{-\Gamma(1-\theta)u^\theta\}$ for
$u\ge0$, so it is positive and finite almost surely. The identities
\begin{align*}
 x^{-a}&=\frac1{\Gamma(a)}\int_0^\infty u^{a-1}\e^{-ux}\dd u\quad(a>0),
 \\
 x^a&=\frac a{\Gamma(1-a)}\int_0^\infty(1-\e^{-ux})u^{-a-1}\dd u
 \quad(0<a<1),
\end{align*}
applied to $x=S_\theta$ and integrated, show that $S_\theta$ has negative
moments of all orders and positive moments of all orders $a<\theta$; the second
integral converges at $u=0$ because $1-\e^{-\Gamma(1-\theta)u^\theta}$ is of
order $u^\theta$. In particular $\E\abs{\log S_\theta}^2<\infty$. Next, $\Pi$ is
a deterministic multiple of a copy of $S_{\theta_1}$. If $S_n$ denotes the
total of the subtree below the $n$-th child of the root, then
$\Pi=\sum_nx_nS_n$, and by Step~1 with $f=\log S_n$ the points $x_nS_n$ form a
Poisson process with intensity $\E[S^{\theta_1}]\,\theta_1x^{-1-\theta_1}\dd x$.
By induction on $k$, the subtree total $S$ is a multiple of a copy of
$S_{\theta_2}$, so $\E S^{\theta_1}<\infty$ because $\theta_1<\theta_2$. This
proves the assertions about $\Pi$.

\proofstep{3}{The change of measure.} For a node $\beta$ of
depth $l\ge1$ with parent $\beta^-$, replace the edge weight by
\[
 \widetilde\pi_\beta=\pi_\beta\,\e^{X_l(e_{[\beta]})-X_{l-1}(e_{[\beta^-]})},
\]
where $e_{[\beta]}$ denotes the marks along the path from the root to $\beta$.
Given the ancestors of $\beta$, the multiplier depends only on the mark
$e_\beta$, and $\int \e^{\theta_l(X_l-X_{l-1})}\dd P_l=1$ by
\eqref{I:up-recursion}. Apply Step~1 at the root with $c=1$, carrying the
independent subtree of each child as part of its mark, and then apply it
recursively below each child. By induction on the depth, after ranking at each
node the modified weights $\widetilde\pi$ form a cascade with the same law as
the original one and independent of the marks, while the mark of a child of
depth $l$ has conditional law $\mathsf K_l$ given its ancestors. The relabeling
by ranks preserves the ancestry. The multipliers telescope along a path:
\[
 \Pi_\beta \e^{X_k(e_{[\beta]})}=\e^{X_0(e_0)}\prod_{l=1}^k\widetilde\pi_{\beta|l}.
\]
Summing over $\beta$ gives $W=\e^{X_0(e_0)}\Pi'/\Pi$ with
$\Pi'=\sum_\beta\prod_l\widetilde\pi_{\beta|l}$, which has the law of $\Pi$. This
is \eqref{I:up-stableidentity}, including the positivity and finiteness of $W$.
Moreover, $\omega_\beta=\prod_l\widetilde\pi_{\beta|l}/\Pi'$ are the weights of
the relabeled cascade, which is independent of the marks. This proves
\eqref{I:up-onepath}. It also proves \eqref{I:up-twopath} with the coefficient
$\bar w_l=\E\sum_{\beta\wedge\beta'=l}v_\beta v_{\beta'}$ in place of $w_l$,
because, given the relabeled cascade, the marks along the paths to two leaves
with $\beta\wedge\beta'=l$ share the first $l$ marks and then continue
independently.

\proofstep{4}{The branching probabilities.} The coefficient
$\bar w_l$ does not depend on the marks, so we may compute it with a convenient
choice. Fix $1\le l\le k$ and $s>0$, let the mark of each node $\nu$ of depth
$l$ be a standard Gaussian variable $G_\nu$ (the other marks play no role), and
take $X_k(e_{[\beta]})=sG_{\beta|l}$. Then $X_m=sG_{\beta|l}$ for $m\ge l$ and
$X_{l-1}=\theta_ls^2/2$, so $\mathsf K_l$ is the law $N(\theta_ls,1)$, and
\eqref{I:up-onepath} gives
\[
 \E\sum_{\abs\nu=l}\omega_\nu G_\nu=\theta_ls,
 \qquad \omega_\nu=\sum_{\beta|l=\nu}\omega_\beta .
\]
The sum over nodes is absolutely integrable, by \eqref{I:up-onepath} applied to
the path function $\abs{G_{\beta|l}}$. Conditionally on all other variables,
$\omega_\nu=A\e^{sG_\nu}/(A\e^{sG_\nu}+B)$ with $A,B$ independent of $G_\nu$, so
Gaussian integration by parts gives
$\E[G_\nu\omega_\nu]=s\,\E[\omega_\nu(1-\omega_\nu)]$. Summing over $\nu$ and
using $\sum_\nu\omega_\nu=1$ gives $\E\sum_\nu\omega_\nu^2=1-\theta_l$. By
\eqref{I:up-twopath} with the coefficients $\bar w_m$ and $\varphi=1$, the left
side equals $\sum_{m\ge l}\bar w_m$. Hence $\sum_{m\ge l}\bar w_m=1-\theta_l$ for
$1\le l\le k$, and also for $l=0$ since $\sum_m\bar w_m=1$. Taking differences
gives $\bar w_l=\theta_{l+1}-\theta_l=w_l$.
\end{proof}

We write $\langle\cdot\rangle$ for averages under the Gibbs weights and their
independent replicas, that is, leaves $\beta^1,\beta^2,\ldots$ sampled
independently from $(\omega_\beta)$. Conditional averages given
$\beta^1\wedge\beta^2=l$ are taken with respect to the probability
$\E\langle\,\cdot\,\1_{\{\beta^1\wedge\beta^2=l\}}\rangle/w_l$.

\begin{corollary}\label{I:up-cmconsequences}
Let $f$ be a bounded function of a path of marks with values in a Euclidean
space, and let $F_l=\E_{\mathsf K}[f\mid e_0,\ldots,e_l]$. Then
\[
 \E\big\langle f(e_{[\beta^1]})\cdot f(e_{[\beta^2]})\bigm|
 \beta^1\wedge\beta^2=l\big\rangle
 =\E_{\mathsf K}\norm{F_l}^2,
\]
and the right side is nonnegative and nondecreasing in $l$. Moreover,
\begin{equation}\label{I:up-rootvariance}
 \E[\log W\mid e_0]=X_0(e_0),\qquad
 \Var(\log W\mid e_0)\le4\Var(\log\Pi).
\end{equation}
\end{corollary}

\begin{proof}
In \eqref{I:up-twopath}, condition on the common part of the two paths. Their
continuations are independent, so the conditional expectation of
$f(e)\cdot f(e')$ is $\norm{F_l}^2$. The sequence $(F_l)$ is a martingale for
the chain, so $\E_{\mathsf K}\norm{F_l}^2$ is nondecreasing by conditional
Jensen. For \eqref{I:up-rootvariance}, take conditional expectations in
\eqref{I:up-stableidentity}, using $\Pi'\overset d=\Pi$ given $e_0$. For the
variance, center both logarithms at $\E\log\Pi$ and use
$(x-y)^2\le2x^2+2y^2$; independence of $\Pi$ and $\Pi'$ is not needed.
\end{proof}

In \Cref{I:up-derivatives}\textup{(iv)} we apply the monotonicity in $l$ to
the response overlap of the activation.

\section{Gaussian cascades}\label{I:up:gaussian-sec}

Both bounds on the free energy use one explicit computation: a Gaussian field
on a cascade, integrated against a Gaussian weight at each leaf. In this
chapter it bounds the spherical term (\Cref{I:up-sphere}); in \Cref{I:sec:lower}
it evaluates the cavity term. The useful observation is that the field along a
sampled path, divided by its precision, is a Gaussian martingale. Its
variances give every overlap of the added coordinates, and the normalization
of their squared norm identifies the value with a Crisanti--Sommers entropy.

Let $\mathcal K=\{p\in\R^{k+1}:0\le p_0\le\cdots\le p_k\}$, and put
$\Delta p_0=p_0$ and $\Delta p_l=p_l-p_{l-1}$ for $1\le l\le k$. For
$x\in\mathcal K$ with $x_k<1$ let
\[
 \gamma_x(q)=\sum_{l=0}^kw_l\1_{\{q\ge x_l\}},\qquad
 \lambda_{\gamma_x}(s)=\int_s^1\gamma_x(q)\dd q=1-\sum_{l=0}^kw_l\max(x_l,s);
\]
$\gamma_x\in\cU$ is the order parameter with atoms of mass $w_l$ at $x_l$.

Fix $n\ge1$ and $p\in\mathcal K$. Let $(y_\nu)$ be independent standard
Gaussian vectors in $\R^n$ indexed by all nodes $\nu$ of the tree, including
the root, independent of the cascade, and put
\[
 Y_\beta=\sum_{l=0}^k\sqrt{\Delta p_l}\,y_{\beta|l},\qquad
 Y_{\beta,l}=\sum_{j=0}^l\sqrt{\Delta p_j}\,y_{\beta|j}\qquad(0\le l\le k),
\]
for a leaf $\beta$. The coordinates of $Y$ are independent, and each has
covariance $p_{\beta\wedge\beta'}$ between the leaves $\beta$ and $\beta'$. We
call $Y$ the \emph{Gaussian cascade field with levels $p$}. Summation by parts
gives
\begin{equation}\label{I:gc:sbp}
 \sum_{l=1}^k\theta_l\Delta p_l=p_k-\sum_{l=0}^kw_lp_l .
\end{equation}
For $b>\sum_{l=1}^k\theta_l\Delta p_l$ define, for $0\le l\le k$,
\begin{equation}\label{I:gc:parameters}
 d_l=b-\sum_{j=l+1}^k\theta_j\Delta p_j,\qquad
 m_l=\frac{p_0}{d_0^2}+\sum_{j=1}^l\frac{\Delta p_j}{d_{j-1}d_j},\qquad
 \cG(b,p)=\frac{p_0}{2d_0}+\frac12\sum_{j=1}^k\frac1{\theta_j}\log\frac{d_j}{d_{j-1}},
\end{equation}
and put $\varrho=m_k+1/b$. Since $d_l-d_{l-1}=\theta_l\Delta p_l\ge0$ and
$d_0=b-p_k+\sum_lw_lp_l>0$, we have $0<d_0\le\cdots\le d_k=b$ and
$0\le m_0\le\cdots\le m_k$. We call $d_l$ the \emph{precision} at depth $l$.
The top precision $b$ is a scalar and is unrelated to the rows $b_a$.
Let $\nu_n$ be the standard Gaussian measure on $\R^n$, and let $\cM$ be the
random probability measure on pairs $(\beta,\varepsilon)$ of a leaf and a
vector of $\R^n$ given by
\[
 \cM(\beta,\dd\varepsilon)\propto v_\beta\,\nu_n(\dd\varepsilon)\,
 \exp\Big\{\varepsilon\cdot Y_\beta-\frac{b-1}2\norm\varepsilon^2\Big\}.
\]
We write $\E_\cM$ and $\Prob_\cM$ for expectation and probability over the
cascade, the field $Y$, and independent samples
$(\beta^1,\varepsilon^1),(\beta^2,\varepsilon^2),\ldots$ from $\cM$, and we put
$J=\beta^1\wedge\beta^2$. Conditional expectations given $J=l$ are taken with
respect to $\E_\cM[\,\cdot\,\1_{\{J=l\}}]/\Prob_\cM(J=l)$.

\begin{lemma}\label{I:gc:finite}
In this setting the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The normalization of $\cM$ is finite, and
 \begin{align}
 \frac1n\E\log\sum_\beta v_\beta \e^{\norm{Y_\beta}^2/(2b)}&=\cG(b,p),\label{I:up-quadraticvalue}\\
 \frac1n\E\log\sum_\beta v_\beta\int\nu_n(\dd\varepsilon)\,
 \e^{\varepsilon\cdot Y_\beta-(b-1)\norm\varepsilon^2/2}&=\cG(b,p)-\frac12\log b.\label{I:gc:value}
 \end{align}
\item Under $\Prob_\cM$, the process $M_l=Y_{\beta^1,l}/d_l$, $0\le l\le k$, is
 a centered Gaussian martingale with independent increments and
 \begin{equation}\label{I:gc:martingale}
 M_0\sim N(0,m_0I_n),\qquad M_l-M_{l-1}\sim N\big(0,(m_l-m_{l-1})I_n\big)
 \quad(1\le l\le k),
 \end{equation}
 and conditionally on $\beta^1$ and $Y$ the vector $\varepsilon^1$ has the law
 $N(M_k,b^{-1}I_n)$. In particular,
 \begin{gather}
 \Law_\cM(\varepsilon^1)=N(0,\varrho I_n),\label{I:gc:law}\\
 \Prob_\cM(J=l)=w_l,\qquad
 \E_\cM\Big[\frac{\varepsilon^1\cdot\varepsilon^2}n\Bigm|J=l\Big]=m_l
 \qquad(0\le l\le k).\label{I:gc:overlap}
 \end{gather}
\item The levels satisfy the duality identity
 \begin{equation}\label{I:gc:duality}
 \varrho\,p_k-\sum_{l=0}^kw_lm_lp_l=b\varrho-1 .
 \end{equation}
\item The order parameter $\gamma_{m/\varrho}$, with atoms of mass $w_l$ at
 $m_l/\varrho$, belongs to $\cU$, its largest atom is
 $m_k/\varrho=1-1/(\varrho b)$, and
 \begin{equation}\label{I:gc:rescaled}
 \cG(b,p)-\frac12\log b=\CS(\gamma_{m/\varrho})+\frac12\log\varrho .
 \end{equation}
 If $\varrho=1$, then moreover, for $0\le l\le k$,
 \begin{equation}\label{I:gc:entropy}
 \lambda_{\gamma_m}(m_l)=\frac1{d_l},\qquad
 p_l=\int_0^{m_l}\frac{\dd s}{\lambda_{\gamma_m}(s)^2},\qquad
 \CS(\gamma_m)=\cG(b,p)-\frac12\log b,
 \end{equation}
 \begin{equation}\label{I:up-dualityidentity}
 p_k-\sum_{l=0}^kw_lm_lp_l=b-1,
 \end{equation}
 and $d_l\ge1$, $1\le b\le1+p_k$, and $m_k\le1-(1+p_k)^{-1}$.
\item If $Y^c$ is a real Gaussian cascade field with levels $c\in\mathcal K$
 (the case $n=1$), then
 \begin{equation}\label{I:gc:linear}
 \E\log\sum_\beta v_\beta \e^{Y^c_\beta}=\frac12\Big(c_k-\sum_{l=0}^kw_lc_l\Big).
 \end{equation}
\end{enumerate}
\end{lemma}

By \eqref{I:up-twopath}, the branching probabilities $w_l$ do not depend on the
function integrated at the leaves. In particular, they remain $w_l$ when the
$\varepsilon$-integral in the definition of $\cM$ is restricted to a ball.
The restricted measure, used in \Cref{I:lo:cascades}, is defined for every
$b$, including the case $d_0\le0$ in which $\cM$ is not defined. In
\eqref{I:gc:rescaled}, $\varrho$ is the mean of $\norm{\varepsilon^1}^2/n$ under $\Prob_\cM$, by \eqref{I:gc:law}; when it equals
one, the value \eqref{I:gc:value} is exactly the Crisanti--Sommers entropy of
the law of the conditional overlaps $m_J$.

The value $\cG(b,p)$, together with the term $(b-1-\log b)/2$, is the spherical
part of the expression minimized over $b$ in the Parisi formula for spherical
models of Talagrand \cite{Talagrand2006Spherical} and W.-K.\ Chen
\cite{Chen2013}.
Parts (iii) and (iv) identify it with a Crisanti--Sommers entropy, in line with
Talagrand's theorem that the spherical Parisi formula agrees with the
Crisanti--Sommers formula \cite{CrisantiSommers1992,Talagrand2006Spherical}.
Part (v) is the linear case computed by Arguin \cite{Arguin2007}; see also
\cite[(22)]{Panchenko2015}.

\begin{proof}
We divide the proof into five steps. Steps~1, 2, and~5 apply \Cref{I:up-cascade}
to the Gaussian increments; Steps~3 and~4 are algebraic.

\proofstep{1}{The recursion.} We use the marks
$e_0=\sqrt{p_0}\,y_\emptyset$ at the root and $e_\nu=\sqrt{\Delta p_l}\,y_\nu$ at a
node $\nu$ of depth $l\ge1$, with laws $P_l=N(0,\Delta p_lI_n)$, and write
$x_l=e_0+e_1+\cdots+e_l$ for the partial sums along a path, so that
$Y_{\beta,l}=x_l$ along the path of $\beta$. Since
$\int\nu_n(\dd\varepsilon)\e^{\varepsilon\cdot x-(b-1)\norm\varepsilon^2/2}
=b^{-n/2}\e^{\norm x^2/(2b)}$ for $b>0$, the leaf function of \eqref{I:gc:value}
is $X_k=\norm{x_k}^2/(2b)-\frac n2\log b$, and that of
\eqref{I:up-quadraticvalue} is $\norm{x_k}^2/(2b)$. For one coordinate,
$\theta\in(0,1)$, $\Delta\ge0$, $d>\theta\Delta$, and a standard Gaussian
variable $G$, completing the square gives
\[
 \frac1\theta\log\E\exp\Big(\frac{\theta(x+\sqrt\Delta\,G)^2}{2d}\Big)
 =\frac{x^2}{2(d-\theta\Delta)}+\frac1{2\theta}\log\frac d{d-\theta\Delta}.
\]
Since $d_l-\theta_l\Delta p_l=d_{l-1}>0$, backward induction in
\eqref{I:up-recursion} shows that
$X_l(e_0,\ldots,e_l)=\norm{x_l}^2/(2d_l)+a_l$ with $a_{l-1}=a_l+\frac
n{2\theta_l}\log(d_l/d_{l-1})$, where $a_k=-\frac n2\log b$ for
\eqref{I:gc:value} and $a_k=0$ for \eqref{I:up-quadraticvalue}. All values are
finite, so \Cref{I:up-cascade} applies. By \eqref{I:up-stableidentity}, $n$ times
the left side of \eqref{I:gc:value} equals
$\E X_0(e_0)=np_0/(2d_0)+a_0=n[\cG(b,p)-\frac12\log b]$, and the same
computation with $a_k=0$ gives \eqref{I:up-quadraticvalue}. This proves (i).

\proofstep{2}{The law of a sampled path.} Under $\cM$ the leaf
$\beta^1$ is sampled from the Gibbs weights of \Cref{I:up-cascade} with the leaf
function $X_k$ of \eqref{I:gc:value}, and, given the leaf and $Y$, the vector
$\varepsilon^1$ has density proportional to
$\e^{\varepsilon\cdot Y_{\beta^1}-b\norm\varepsilon^2/2}$ with respect to
Lebesgue measure, that is, the law $N(Y_{\beta^1}/b,b^{-1}I_n)$. By
\eqref{I:up-recursion}, the kernel $\mathsf K_l(\dd e_l\mid e_0,\ldots,e_{l-1})$ has
density proportional to
$\exp\{\theta_l\norm{x_{l-1}+e_l}^2/(2d_l)-\norm{e_l}^2/(2\Delta p_l)\}$. The
coefficient of $-\norm{e_l}^2/2$ in the exponent is
$1/\Delta p_l-\theta_l/d_l=d_{l-1}/(d_l\Delta p_l)$, so $\mathsf K_l$ is the
Gaussian law with mean $\theta_l\Delta p_l\,x_{l-1}/d_{l-1}$ and covariance
$(\Delta p_ld_l/d_{l-1})I_n$ (the point mass at $0$ if $\Delta p_l=0$). Since
$d_{l-1}+\theta_l\Delta p_l=d_l$, under the chain
\[
 x_l=\frac{d_l}{d_{l-1}}\,x_{l-1}+\Big(\frac{\Delta p_ld_l}{d_{l-1}}\Big)^{1/2}\xi_l,
 \qquad\text{hence}\qquad
 \frac{x_l}{d_l}=\frac{x_{l-1}}{d_{l-1}}+\Big(\frac{\Delta p_l}{d_{l-1}d_l}\Big)^{1/2}\xi_l,
\]
with independent standard Gaussian vectors $\xi_l$ that are independent of the
root mark. The root mark keeps its law $N(0,p_0I_n)$, so
$x_0/d_0\sim N(0,(p_0/d_0^2)I_n)$. By \eqref{I:up-onepath}, averaged over the root
mark, the process $M_l=x_l/d_l$ along the path of $\beta^1$ has this law, which
is \eqref{I:gc:martingale} by the definition of $m_l$. Since $Y_{\beta^1}/b=M_k$,
the vector $\varepsilon^1$ is $M_k+b^{-1/2}\xi'$ with an independent standard
Gaussian vector $\xi'$, which gives \eqref{I:gc:law}. By
\eqref{I:up-twopath}, $J=l$ with probability $w_l$, and the two paths then share
$x_0,\ldots,x_l$ and continue independently with the same kernels. Given
$x_l$, the vectors $M_k^1$ and $M_k^2$ of the two paths are therefore
independent, each with conditional mean $M_l=x_l/d_l$, and
$\E_\cM[\varepsilon^1\cdot\varepsilon^2\mid J=l]=\E\norm{M_l}^2=nm_l$. All functions
involved are polynomials in Gaussian vectors, so the integrability required in
\Cref{I:up-cascade} holds. This proves (ii).

\proofstep{3}{The duality identity.} Let
$\lambda_\varrho(s)=\varrho-\sum_lw_l\max(m_l,s)$ for $s\in[0,m_k]$. This function is
nonincreasing, with $\lambda_\varrho'(s)=-\sum_{l:m_l<s}w_l$ for $s\notin\{m_l\}$; it is
constant on $[0,m_0]$ and affine with slope $-\theta_j$ on $[m_{j-1},m_j]$.
Moreover $\lambda_\varrho(m_k)=\varrho-m_k=1/b=1/d_k$, and
\[
 \lambda_\varrho(m_{j-1})-\lambda_\varrho(m_j)=\theta_j(m_j-m_{j-1})
 =\frac{\theta_j\Delta p_j}{d_{j-1}d_j}=\frac1{d_{j-1}}-\frac1{d_j},
\]
since $d_j-d_{j-1}=\theta_j\Delta p_j$. By downward induction,
$\lambda_\varrho(m_j)=1/d_j$ for all $j$; in particular $\lambda_\varrho\ge1/b>0$ on $[0,m_k]$.
On $[0,m_0]$ we have $\lambda_\varrho=1/d_0$, and on $[m_{j-1},m_j]$ we have
$(1/\lambda_\varrho)'=\theta_j/\lambda_\varrho^2$ and $(\log\lambda_\varrho)'=-\theta_j/\lambda_\varrho$. Hence
the constant piece contributes $m_0d_0^2=p_0$ and $m_0d_0=p_0/d_0$, and the
$j$-th affine piece contributes $(d_j-d_{j-1})/\theta_j=\Delta p_j$ and
$\theta_j^{-1}\log(d_j/d_{j-1})$, to the two integrals
\begin{equation}\label{I:gc:integrals}
 \int_0^{m_l}\frac{\dd s}{\lambda_\varrho(s)^2}=p_l\quad(0\le l\le k),
 \qquad
 \int_0^{m_k}\frac{\dd s}{\lambda_\varrho(s)}=2\cG(b,p).
\end{equation}
(If $m_{j-1}=m_j$, then $\Delta p_j=0$ and $d_j=d_{j-1}$, and both
contributions vanish.) Insert the first identity of
\eqref{I:gc:integrals} into the left side of \eqref{I:gc:duality} and use Fubini's
theorem:
\[
 \varrho\,p_k-\sum_lw_lm_lp_l
 =\int_0^{m_k}\frac{\varrho-\sum_{l:m_l>s}w_lm_l}{\lambda_\varrho(s)^2}\dd s .
\]
The numerator equals $\lambda_\varrho(s)+s\sum_{l:m_l\le s}w_l=\lambda_\varrho(s)-s\lambda_\varrho'(s)$
for almost every $s$, so the integrand is $(s/\lambda_\varrho(s))'$, and the integral
is $m_k/\lambda_\varrho(m_k)=bm_k=b\varrho-1$. This proves \eqref{I:gc:duality}
and (iii).

\proofstep{4}{The entropy.} Suppose first that $\varrho=1$.
Then $m_k=1-1/b<1$, $\gamma_m\in\cU$, and $\lambda_\varrho=\lambda_{\gamma_m}$ on
$[0,m_k]$. Step~3 gives the first two identities in \eqref{I:gc:entropy}, and
\eqref{I:gc:duality} becomes \eqref{I:up-dualityidentity}. By \eqref{I:gc:integrals}
and the definition of $\CS$ with the cutoff $m_k\in[Q_{\gamma_m},1)$,
\[
 \CS(\gamma_m)=\frac12\int_0^{m_k}\frac{\dd s}{\lambda_{\gamma_m}(s)}+\frac12\log(1-m_k)
 =\cG(b,p)-\frac12\log b .
\]
Moreover $1/d_l=\lambda_{\gamma_m}(m_l)\le\lambda_{\gamma_m}(0)\le1$, so
$b=d_k\ge d_l\ge1$; since $m_l,p_l\ge0$, \eqref{I:up-dualityidentity} gives
$b-1\le p_k$, and then $m_k=1-1/b\le1-(1+p_k)^{-1}$. For general $\varrho>0$,
multiply the levels and the top precision by $\varrho$. The parameters
$(\varrho b,\varrho p)$ satisfy the standing condition, and by
\eqref{I:gc:parameters} they have precisions $\varrho d_l$, conditional levels
$m_l/\varrho$, and the same value $\cG(\varrho b,\varrho p)=\cG(b,p)$, because
$p_0/d_0$ and the ratios $d_j/d_{j-1}$ do not change. Their top level satisfies
$m_k/\varrho+1/(\varrho b)=1$. The case $\varrho=1$, applied to them, shows
that $\gamma_{m/\varrho}\in\cU$ with largest atom $m_k/\varrho=1-1/(\varrho b)$,
and
\[
 \CS(\gamma_{m/\varrho})=\cG(\varrho b,\varrho p)-\frac12\log(\varrho b)
 =\cG(b,p)-\frac12\log b-\frac12\log\varrho .
\]
This proves (iv).

\proofstep{5}{The linear field.} Apply \Cref{I:up-cascade} with
the marks of Step~1 for the levels $c$ (with $n=1$) and the leaf function
$X_k=x_k$. For $\theta\in(0,1)$ and $\Delta\ge0$,
$\theta^{-1}\log\E \e^{\theta(x+\sqrt\Delta\,G)}=x+\theta\Delta/2$, so
$X_l=x_l+\frac12\sum_{j>l}\theta_j\Delta c_j$ and
$\E X_0(e_0)=\frac12\sum_{j=1}^k\theta_j\Delta c_j$. By \eqref{I:up-stableidentity}
and \eqref{I:gc:sbp} for $c$, this is \eqref{I:gc:linear}. For $k=0$ both sides of
\eqref{I:gc:linear} vanish.
\end{proof}

\section{The interpolation and its derivatives}\label{I:up:interpolation}

We now define the interpolating free energy and compute its derivatives.
Throughout this section the activation $U$ is in class~\ref{I:class-A}. From
now on we fix an integer $K\ge2$ and use the cascade of
\Cref{I:up:cascade-sec} with
\[
 k=K-1,\qquad \theta_l=\frac lK\quad(0\le l\le K),\qquad\text{so that }
 w_l=\frac1K\quad(0\le l\le k).
\]
We keep writing $w_l$, which makes the role of each factor visible. We also
fix the levels of the row field,
\[
 h=(h_0,\ldots,h_k)\in\mathcal K,\qquad h_k<1,
\]
so that $\gamma_h$ is the order parameter with atoms of mass $w_l$ at $h_l$.
The spin field has levels $p\in\mathcal K$. At every node $\beta$ of the
cascade, including the root, take independent standard Gaussian vectors
$y_\beta\in\R^N$ and $z_\beta\in\R^M$, independent of $\bG$, and set, for a leaf
$\beta$,
\[
 Y_\beta=\sum_{l=0}^k\sqrt{\Delta p_l}\,y_{\beta|l},\qquad
 \Xi_\beta=\sum_{l=0}^k\sqrt{\Delta h_l}\,z_{\beta|l},
\]
where $\Delta h_0=h_0$ and $\Delta h_l=h_l-h_{l-1}$. Thus $Y$ and $\Xi$ are the
Gaussian cascade fields with levels $p$ and $h$ in dimensions $N$ and $M$. The
remaining variance $1-h_k$ of the row field is carried by an auxiliary
standard Gaussian vector $\xi\in\R^M$ inside each leaf, so that each coordinate
of $\Xi_\beta+\sqrt{1-h_k}\,\xi$ has variance one, as does $b_a\cdot\sigma$ for
fixed $\sigma\in S_N$. This equality of variances is what makes the diagonal
terms cancel when the activation is differentiated in $t$. Without the
cascade, interpolations of this form were used for the perceptron by Talagrand
\cite[Chapter~2]{TalagrandVolI}.

\paragraph{The perturbation.}
To obtain approximate Ghirlanda--Guerra identities we add a small Gaussian
field whose covariance is a polynomial in the spin overlap and in the
branching level. Fix an enumeration $(\vartheta_n)_{n\ge1}$ of $\mathbb
Q\cap[0,1]$ and an integer $j_+\ge1$, and let $\cI=\{1,\ldots,j_+\}^3$. For
$j=(j_1,j_2,j_3)\in\cI$ put
\[
 c_j(R,q)=(\vartheta_{j_1}R+\vartheta_{j_2}q)^{j_3},
 \qquad\text{so that}\qquad \abs{c_j(R,q)}\le2^{j_3}\quad(\abs R\le1,\ 0\le q\le1).
\]
We use centered Gaussian fields $H^j(\sigma,\beta)$, $j\in\cI$, indexed by
$\sigma\in S_N$ and leaves $\beta$, independent of each other and of all
previous variables, with covariance
\begin{equation}\label{I:up-pertcov}
 \E H^j(\sigma,\beta)H^j(\sigma',\beta')=N\,c_j\big(R,J/k\big),
 \qquad R=\frac{\sigma\cdot\sigma'}N,\quad J=\beta\wedge\beta' .
\end{equation}
This perturbation, together with the prefactor $s_N=N^{-1/16}$ used below, is
the one of Mourrat \cite[(4.4)--(4.5)]{Mourrat2021}. It has the form of
Panchenko's perturbation for multi-species models
\cite[(24)--(28)]{Panchenko2015} (see \cite{PanchenkoBook} for one species),
with the branching level $J/k$ in place of the overlap of a second species.
Panchenko averages over random coefficients in the perturbation; here, as in
\cite{Mourrat2021}, the perturbation coefficients are chosen at a contact point
(\Cref{I:up:contact-sec}). Mourrat proves that such a field exists in
\cite[Lemma~A.2]{Mourrat2021}; the construction below places its Gaussian
tensors on the nodes of the cascade, so that they become part of the marks.
For integrability we use the following explicit construction. For $m\ge1$ let
$a_{m,0}=0$ and $a_{m,l}=(l/k)^m-((l-1)/k)^m$ for $1\le l\le k$, and let
$a_{0,0}=1$ and $a_{0,l}=0$ for $l\ge1$. Thus $a_{m,l}\ge0$ and
$\sum_{l\le J}a_{m,l}=(J/k)^m$ for all $m\ge0$ and $0\le J\le k$. Attach to each
node $\beta$ independent standard Gaussian tensors
$g^{j,i}_\beta\in(\R^N)^{\otimes i}$, $0\le i\le j_3$, and set
\[
 H^j(\sigma,\beta)=\sum_{i=0}^{j_3}\sum_{l=0}^k
 c_{j,i,l}\,N^{-i/2}\big\langle g^{j,i}_{\beta|l},\sigma^{\otimes i}\big\rangle,
 \qquad c_{j,i,l}^2=N\binom{j_3}{i}\vartheta_{j_1}^i
 \vartheta_{j_2}^{j_3-i}a_{j_3-i,l}.
\]
Only the nodes $\beta|l$ with $l\le\beta\wedge\beta'$ are shared by two leaves,
so the covariance is
\[
 \sum_{i=0}^{j_3}\binom{j_3}i\vartheta_{j_1}^i\vartheta_{j_2}^{j_3-i}
 N^{1-i}(\sigma\cdot\sigma')^i\sum_{l\le J}a_{j_3-i,l}
 =N\sum_{i=0}^{j_3}\binom{j_3}i(\vartheta_{j_1}R)^i(\vartheta_{j_2}J/k)^{j_3-i},
\]
which is \eqref{I:up-pertcov} by the binomial theorem. Since $a_{m,0}=0$
unless $m=0$, only the tensor of order $i=j_3$ has a root component, with $c_{j,j_3,0}^2=N\vartheta_{j_1}^{j_3}\le N$.

\paragraph{The interpolating free energy.}
Let $s_N=N^{-1/16}$ and $x=(x_j)_{j\in\cI}\in\R^\cI$. A configuration is a
triple $(\sigma,\xi,\beta)$ with $\sigma\in S_N$, $\xi\in\R^M$, and $\beta$ a
leaf, with prior $\mu_N(\dd\sigma)\,N(0,I_M)(\dd\xi)\,v_\beta$. For
$t\in[0,1]$, $p\in\mathcal K$, and $x\in\R^\cI$ the Hamiltonian is
\begin{align*}
 \mathscr H(\sigma,\xi,\beta)&=\sum_{a=1}^M U(S_a)+Y_\beta\cdot\sigma
 +s_N\sum_{j\in\cI}x_jH^j(\sigma,\beta),\\
 S_a&=\sqrt t\,b_a\cdot\sigma+\sqrt{1-t}\,\big(\Xi_{\beta,a}+\sqrt{1-h_k}\,\xi_a\big) .
\end{align*}
Let
$W=\sum_\beta v_\beta\iint \e^{\mathscr H(\sigma,\xi,\beta)}\,\mu_N(\dd\sigma)\,N(0,I_M)(\dd\xi)$
be the partition function, and put
\[
 u_N(t,p,x)=\frac1N\E\log W-\frac{p_k}2,
 \qquad
 \psi_{\sigma,N}(p)=\frac1N\E\log\sum_\beta v_\beta\int \e^{Y_\beta\cdot\sigma}\mu_N(\dd\sigma)
 -\frac{p_k}2 .
\]
The function $\psi_{\sigma,N}$ is the spherical part of $u_N$ at $t=0$ (see
\eqref{I:up-initial}), and the subtraction of $p_k/2$ normalizes it:
$\psi_{\sigma,N}(0)=0$. This is a marked cascade in the sense of
\Cref{I:up:cascade-sec}. The root mark consists of $\bG$, $y_\emptyset$,
$z_\emptyset$, and the root tensors; the mark of a node $\beta$ of depth
$l\ge1$ consists of $y_\beta$, $z_\beta$, and the tensors $g^{j,i}_\beta$; and
$X_k=\log\iint \e^{\mathscr H}\dd\mu_N\dd N(0,I_M)$ is the logarithm of the
\emph{leaf integral}. From now on $\langle\cdot\rangle$ denotes the Gibbs
measure on configurations, proportional to $v_\beta \e^{\mathscr H}$ times the
product prior, together with its independent replicas
$(\sigma^l,\xi^l,\beta^l)$. We write
\[
 R_{12}=\frac{\sigma^1\cdot\sigma^2}N,\qquad J=J_{12}=\beta^1\wedge\beta^2,\qquad
 X_{12}=\frac1M\sum_{a=1}^MU'(S_a^1)U'(S_a^2),
\]
where $S^l_a$ is $S_a$ evaluated at the $l$-th replica, and
\[
 r_l=\E\langle R_{12}\mid J=l\rangle,\qquad
 \zeta_l=\alpha_N\E\langle X_{12}\mid J=l\rangle .
\]
By \Cref{I:up-cascade}, $\E\langle\1_{\{J=l\}}\rangle=w_l$ whatever the parameters,
and conditional averages given $J=l$ are as in \Cref{I:up:cascade-sec}. For
random variables $A,B$ of two replicas we write
$\Cov(A,B\mid J=l)=\E\langle AB\mid J=l\rangle-\E\langle A\mid J=l\rangle\E\langle
B\mid J=l\rangle$.

The next lemma collects what the comparison uses: continuity, Guerra's
formula for the derivative in $t$, the right derivatives in $p$ in the
directions $\1_{\ge m}$, and the monotonicity of $\zeta_l$. For $0\le m\le k$
let $\1_{\ge m}\in\mathcal K$ be the vector with coordinates $\1_{\{l\ge m\}}$;
moving $p$ in this direction increases $\Delta p_m$ and leaves the other
increments unchanged.

\begin{lemma}\label{I:up-derivatives}
The following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The function $u_N$ is continuous on $[0,1]\times\mathcal K\times\R^\cI$,
 and so is $\E\langle f(R_{12},J_{12})\rangle$ for every bounded measurable
 function $f$ on $[-1,1]\times\{0,\ldots,k\}$.
\item For $0<t<1$, $u_N$ is differentiable in $t$, and
 \begin{equation}\label{I:up-dt}
 \partial_tu_N=-\frac{\alpha_N}2\E\big\langle X_{12}\big(R_{12}-h_J\big)\big\rangle
 =-\frac12\sum_{l=0}^kw_l\Big[(r_l-h_l)\zeta_l
 +\Cov\big(R_{12},\alpha_NX_{12}\bigm|J=l\big)\Big].
 \end{equation}
\item For every $(t,p,x)$ and $0\le m\le k$, the function
 $\epsilon\mapsto u_N(t,p+\epsilon\1_{\ge m},x)$ on $[0,\infty)$ has right
 derivative at $\epsilon=0$ equal to
 \begin{equation}\label{I:up-dp}
 -\frac12\E\big\langle R_{12}\1_{\{J\ge m\}}\big\rangle
 =-\frac12\sum_{l=m}^kw_lr_l .
 \end{equation}
\item The conditional response overlaps are ordered:
 \begin{equation}\label{I:up-monotonicity}
 0\le\zeta_0\le\zeta_1\le\cdots\le\zeta_k\le\alpha_NL^2 .
 \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
Given its leaf $\beta$, a replica $(\sigma,\xi)$ has the \emph{leaf measure},
proportional to $\e^{\mathscr H(\sigma,\xi,\beta)}$ times the prior
$\mu_N\otimes N(0,I_M)$. It depends only on the path of marks $e_{[\beta]}$,
and we write $\langle\cdot\rangle_\beta$ for averages under it. Given the
leaves, replicas are independent. We divide the proof into six steps.

\proofstep{1}{Integrability.} For a node $\beta$ of depth
$m$ let $\Theta_m(e_\beta)$ be the sum of the Euclidean norms of $y_\beta$,
$z_\beta$, and all tensors $g^{j,i}_\beta$; at the root add the Frobenius norm
$\norm{\bG}_F$. On any compact set of parameters there is $C$, depending also
on $N$, such that
\begin{equation}\label{I:up-domination}
 \abs{X_l(e_0,\ldots,e_l)}\le C\Big(1+\sum_{m=0}^l\Theta_m(e_m)\Big),
 \qquad 0\le l\le k.
\end{equation}
For $l=k$, the upper bound follows from $U\le U_{\max}$,
$\abs{Y_\beta\cdot\sigma}\le\sqrt N\abs{Y_\beta}$, and
$\abs{\langle g,\sigma^{\otimes i}\rangle}\le N^{i/2}\norm g$, which hold
uniformly in $(\sigma,\xi)$. For the lower bound, apply Jensen's inequality to
the leaf integral and use $U(y)\ge U(0)-L\abs y$,
$\int\abs{b_a\cdot\sigma}\dd\mu_N\le\abs{b_a}$ (since
$\int\sigma\sigma^{\mathsf T}\dd\mu_N=I_N$), $\int\abs{\xi_a}\dd N(0,I_M)\le1$,
$\int Y_\beta\cdot\sigma\dd\mu_N=0$, and the bound on the tensors. Backward
induction in \eqref{I:up-recursion} gives \eqref{I:up-domination} at every level:
Jensen's inequality gives the lower bound, and the upper bound uses that each
$\Theta_m$ has finite exponential moments of all orders. In particular the
hypotheses of \Cref{I:up-cascade} hold, and each kernel density
$\e^{\theta_l(X_l-X_{l-1})}$ is at most $\exp\{C(1+\sum_{m\le l}\Theta_m)\}$.

\proofstep{2}{Continuity.} Fix the marks. The leaf integral
is continuous in $(t,p,x)$ by dominated convergence, since its integrand is
continuous in the parameters and bounded, uniformly in $(\sigma,\xi)$ and on
compact parameter sets, by $\exp\{C(1+\sum_m\Theta_m)\}$. Backward induction in
\eqref{I:up-recursion}, with dominated convergence justified by
\eqref{I:up-domination}, shows that every $X_l$ and every kernel density is
continuous in the parameters. Since $\E\log W=\E X_0(e_0)$ by
\eqref{I:up-stableidentity} and $\abs{X_0}\le C(1+\Theta_0)$, $u_N$ is
continuous. For the second claim in (i), let $\varphi(e,e')$ be the average of
$f(\sigma\cdot\sigma'/N,l)$ under the product of the leaf measures of two
paths $e,e'$. It is bounded by $\sup\abs f$ and continuous in the parameters.
By \eqref{I:up-twopath}, applied for a fixed root mark,
$\E\langle f(R_{12},J)\1_{\{J=l\}}\rangle=w_l\E\,\E_{\mathsf K,l}\varphi$, and
$\E_{\mathsf K,l}$ integrates $\varphi$ against a product of kernel densities,
each continuous and bounded by $\exp\{C(1+\sum_m\Theta_m)\}$. Dominated
convergence proves (i).

\proofstep{3}{Differentiation under the recursion.} Let
$\partial$ denote the derivative in one of the parameters $t\in(0,1)$ and
$\Delta p_m$, the latter in the range $\Delta p_m>0$.
Locally uniformly in the parameters,
$\abs{\partial\mathscr H}\le C(1+\abs\xi+\sum_m\Theta_m)$. Hence
$\partial X_k=\langle\partial\mathscr H\rangle_\beta$, and,
bounding $\langle\abs\xi\rangle_\beta\le \e^{\sup\mathscr H-X_k}\int\abs\xi\dd
N(0,I_M)$ with \eqref{I:up-domination}, we get
$\abs{\partial X_k}\le\exp\{C(1+\sum_m\Theta_m)\}$. Differentiating
\eqref{I:up-recursion} gives $\partial X_{l-1}=\int\partial
X_l\dd\mathsf K_l$, and the same kind of bound propagates to every level,
which justifies each differentiation under the integral. Hence
$\partial X_0=\E_{\mathsf K}\partial X_k$, and by
\eqref{I:up-stableidentity} and \eqref{I:up-onepath}
\[
 \partial\E\log W=\E\,\E_{\mathsf K}\partial X_k
 =\E\langle\partial\mathscr H\rangle .
\]

\proofstep{4}{Gaussian integration by parts.} Each Gaussian
coordinate at a node of depth $m$ enters the leaf integrals of all leaves
below that node, and only those. Fix one such coordinate and let it vary in a
compact set. Since $\abs{U'}\le L$ and $\abs\sigma=\sqrt N$, the derivative of
each descendant Hamiltonian in this coordinate is bounded, uniformly over the
spin and auxiliary variables. Thus the perturbed descendant leaf integrals are
bounded above and below by common finite multiples of their original values,
their first derivatives satisfy the same domination, and so do their second
derivatives, by the bound on $U''$. The series over leaves defining the Gibbs
averages therefore converge locally uniformly together with their
derivatives, and by \eqref{I:up-onepath} and \eqref{I:up-domination} the sum over
nodes of the expected absolute contributions is finite. This justifies
Gaussian integration by parts node by node. Summing over nodes and coordinates
gives, for every row $a$ and every $0\le m\le k$,
\begin{align*}
 \E\langle y_{\beta|m}\cdot\sigma\rangle
 &=\sqrt{\Delta p_m}\,N\big(1-\E\langle R_{12}\1_{\{J\ge m\}}\rangle\big),\\
 \E\langle z_{\beta|m,a}U'(S_a)\rangle
 &=\sqrt{(1-t)\Delta h_m}\big(\E\langle U''(S_a)+U'(S_a)^2\rangle
 -\E\langle U'(S_a^1)U'(S_a^2)\1_{\{J\ge m\}}\rangle\big),\\
 \E\langle\xi_aU'(S_a)\rangle
 &=\sqrt{(1-t)(1-h_k)}\,\E\langle U''(S_a)+U'(S_a)^2\rangle,\\
 \sum_{i=1}^N\E\langle g_{ai}U'(S_a)\sigma_i\rangle
 &=\sqrt{tN}\big(\E\langle U''(S_a)+U'(S_a)^2\rangle
 -\E\langle U'(S_a^1)U'(S_a^2)R_{12}\rangle\big).
\end{align*}
Here $\beta$ is the leaf of the sampled configuration. In the first line, the
derivative of $\langle\sigma_i\1_{\{\beta|m=\nu\}}\rangle$ in the coordinate
$y_{\nu,i}$ produces the one-replica term
$\sqrt{\Delta p_m}\langle\sigma_i^2\1_{\{\beta|m=\nu\}}\rangle$ and the
two-replica term
$-\sqrt{\Delta p_m}\langle\sigma^1_i\sigma^2_i\1_{\{\beta^1|m=\beta^2|m=\nu\}}\rangle$;
summing over $i$ and over the nodes $\nu$ of depth $m$ gives the formula,
because $\abs{\sigma}^2=N$ and $\1_{\{\beta^1|m=\beta^2|m\}}=\1_{\{J\ge m\}}$.
The second and fourth lines are obtained in the same way; there the factor
$U''+(U')^2$ comes from differentiating $U'(S_a)\e^{U(S_a)}$. The variable $\xi$
is integrated inside the leaf measure, so in the third line only the
one-replica term appears.

\proofstep{5}{The derivative in $t$.} For $0<t<1$,
$\partial_t\mathscr H=\sum_aU'(S_a)\partial_tS_a$ with
\[
 \partial_tS_a=\frac{b_a\cdot\sigma}{2\sqrt t}
 -\frac{\Xi_{\beta,a}+\sqrt{1-h_k}\,\xi_a}{2\sqrt{1-t}},
 \qquad b_a\cdot\sigma=N^{-1/2}\sum_ig_{ai}\sigma_i,
 \quad \Xi_{\beta,a}=\sum_m\sqrt{\Delta h_m}\,z_{\beta|m,a}.
\]
The last three identities of Step~4, together with $\sum_m\Delta h_m=h_k$ and
$\sum_m\Delta h_m\1_{\{J\ge m\}}=h_J$, give for each row $a$
\begin{align*}
 \E\langle U'(S_a)\partial_tS_a\rangle
 ={}&\frac12\Big(\E\langle U''+(U')^2\rangle-\E\langle U'(S^1_a)U'(S^2_a)R_{12}\rangle\Big)\\
 &-\frac12\Big(\E\langle U''+(U')^2\rangle-\E\langle U'(S^1_a)U'(S^2_a)h_J\rangle\Big),
\end{align*}
with $U''+(U')^2$ evaluated at $S_a$. The one-replica terms cancel because
$b_a\cdot\sigma$ and $\Xi_{\beta,a}+\sqrt{1-h_k}\,\xi_a$ both have variance
one. Summing over $a$ and dividing by $N$ gives the first identity in
\eqref{I:up-dt}, by Step~3; the term $-p_k/2$ of $u_N$ does not depend on $t$. For
the second, split the average according to the value of $J$ and use
$\E\langle R_{12}\alpha_NX_{12}\mid J=l\rangle=r_l\zeta_l
+\Cov(R_{12},\alpha_NX_{12}\mid J=l)$. This proves (ii).

\proofstep{6}{The derivatives in $p$ and the monotonicity.}
Moving $p$ along $\1_{\ge m}$ increases $\Delta p_m$ and $p_k$ at unit rate and
leaves the other increments fixed. If $\Delta p_m>0$, then
$\partial_{\Delta p_m}\mathscr H=y_{\beta|m}\cdot\sigma/(2\sqrt{\Delta p_m})$,
and the first identity of Step~4 and Step~3 show that $\frac1N\E\log W$ has
derivative $\frac12(1-\E\langle R_{12}\1_{\{J\ge m\}}\rangle)$; subtracting
$\frac12$ for the term $-p_k/2$ gives \eqref{I:up-dp}. If $\Delta p_m=0$, this
formula holds at $p+\epsilon\1_{\ge m}$ for every $\epsilon>0$, and by (i),
applied with $f(R,l)=R\1_{\{l\ge m\}}$, both $u_N$ and the right side of
\eqref{I:up-dp} are continuous as $\epsilon\downarrow0$. The mean value theorem
then gives the right derivative at $\epsilon=0$. Finally,
$\E\langle R_{12}\1_{\{J\ge m\}}\rangle=\sum_{l\ge m}w_lr_l$ by the definition
of $r_l$. This proves (iii).

For (iv), fix the root mark and apply \Cref{I:up-cmconsequences} to the path
function with coordinates $\langle U'(S_a)\rangle_\beta/\sqrt M$, $a\le M$, whose
norm is at most $L$. Since replicas are independent given their leaves,
$\langle U'(S^1_a)U'(S^2_a)\rangle$ given the two leaves equals
$\langle U'(S_a)\rangle_{\beta^1}\langle U'(S_a)\rangle_{\beta^2}$, so for fixed root
mark $\E\langle X_{12}\mid J=l\rangle$ is the quantity $\E_{\mathsf
K}\norm{F_l}^2$ of that corollary. It is nonnegative, nondecreasing in $l$, and
at most $L^2$. These properties survive averaging over the root mark, because
$w_l$ does not depend on it. This proves \eqref{I:up-monotonicity}.
\end{proof}

\paragraph{The endpoints.}
At $t=1$, $p=0$, and $x=0$ the Hamiltonian is $\sum_aU(b_a\cdot\sigma)$, which
depends neither on $\xi$ nor on the leaf, so $W=Z_N(U)$. At $t=0$ and $x=0$ the
leaf integral is the product of $\int \e^{Y_\beta\cdot\sigma}\mu_N(\dd\sigma)$,
which depends only on the vectors $y$, and of
\[
 \prod_{a=1}^M\int\exp\big\{U\big(\Xi_{\beta,a}+\sqrt{1-h_k}\,\xi_a\big)\big\}\,N(0,1)(\dd\xi_a),
\]
which depends only on the vectors $z$; these are independent components of
the marks. For independent $F,F'$ we have
$\theta^{-1}\log\E \e^{\theta(F+F')}=\theta^{-1}\log\E \e^{\theta F}
+\theta^{-1}\log\E \e^{\theta F'}$, so the recursion \eqref{I:up-recursion}
factorizes into a spin part and a row part, and by \eqref{I:up-stableidentity} so
does $\E\log W$. The spin part is $N\psi_{\sigma,N}(p)+Np_k/2$. The row part
factorizes in the same way over the rows, whose coordinates $z_{\cdot,a}$ of
the node vectors are independent. For one row it is the recursion
\eqref{I:pf:recursion} for the order parameter $\gamma_h$, evaluated at $(0,0)$:
the auxiliary variable gives the step $\cT_{1,1-h_k}$ over $[h_k,1]$; the level
$l\ge1$ gives the step $\cT_{\theta_l,\Delta h_l}$ over $[h_{l-1},h_l)$, where
$\gamma_h=\theta_l$; and the root gives the heat step $\cT_{0,h_0}$ over
$[0,h_0)$, where $\gamma_h=0$. Levels with $\Delta h_l=0$ give empty intervals
and the identity step $\cT_{\theta_l,0}$, so they can be omitted. Hence
\begin{equation}\label{I:up-initial}
 u_N(0,p,0)=\psi_{\sigma,N}(p)+\alpha_N\,u_{\gamma_h}(0,0;U),\qquad
 u_N(1,0,0)=F_N(U).
\end{equation}
The identification of the row part with the recursion \eqref{I:pf:recursion} is
the representation of the Parisi functional through Ruelle probability
cascades (see \cite[Chapter~2]{PanchenkoBook} and \cite{Arguin2007}).

\section{Concentration and identities at a contact}\label{I:up:contact-sec}

The comparison argument evaluates the interpolation only at maximum points of a
deterministic function of the parameters. At such points we need the
Ghirlanda--Guerra identities for the perturbed Gibbs measure to hold
approximately. They follow from concentration of the derivatives of $\log W$ in
the perturbation parameters $x$. Since the points are deterministic,
concentration at each fixed parameter suffices.

This section follows Steps~1--3 of the proof of
\cite[Theorem~4.1]{Mourrat2021}. There a quadratic penalty around the point
$(1,\ldots,1)$ \cite[(4.18)--(4.19)]{Mourrat2021} keeps the perturbation
coefficients at the contact point close to one; the bound on the Hessian in
$x$ at a contact point and the concentration of the free energy
\cite[Proposition~4.2]{Mourrat2021} control the fluctuations of the
perturbation Hamiltonians; and Gaussian integration by parts gives
approximate Ghirlanda--Guerra identities \cite[(4.28)]{Mourrat2021}.
\Cref{I:up-concentration,I:up-contact} carry out these steps for the present
interpolation, and the penalty appears in the proof of
\Cref{I:up-comparisonprop}.

\begin{lemma}\label{I:up-concentration}
Fix $K$, $h$, and $\cI$, and a compact subset of
$[0,1]\times\mathcal K\times\R^\cI$. There is a constant $C$ such that
\[
 \Var\Big(\frac1N\log W\Big)\le\frac CN
\]
on this set. Moreover, almost surely $x\mapsto\log W$ is convex and $C^2$ on
$\R^\cI$, with
\begin{align}
 \partial_{x_j}\log W&=s_N\langle H^j\rangle,\label{I:up-xfirst}\\
 \partial_{x_j}^2\log W&=s_N^2\Var_{\langle\cdot\rangle}(H^j).\label{I:up-xsecond}
\end{align}
The function $u_N$ is convex and differentiable in $x$, with
$N\partial_{x_j}u_N=s_N\E\langle H^j\rangle$,
$\abs{\partial_{x_j}u_N}\le2^{j_++1}N^{-1/8}\abs{x_j}$, and, with
$C_{j_+}=2^{j_+}$,
\begin{equation}\label{I:up-smallpert}
 \abs{u_N(t,p,x)-u_N(t,p,0)}\le C_{j_+} N^{-1/8}\abs x^2\qquad
 ((t,p,x)\in[0,1]\times\mathcal K\times\R^\cI).
\end{equation}
\end{lemma}

\begin{proof}
We divide the proof into three steps.

\proofstep{1}{The variance.} By the law of total variance,
$\Var(\log W)=\E\Var(\log W\mid e_0)+\Var(\E[\log W\mid e_0])$. By
\eqref{I:up-rootvariance} the first term is at most $4\Var(\log\Pi)$, a constant
depending only on the cascade, and $\E[\log W\mid e_0]=X_0(e_0)$ is a function
of the root Gaussian variables $\bG$, $y_\emptyset$, $z_\emptyset$, and the root
tensors. As in Steps~2 and~3 of the proof of \Cref{I:up-derivatives}, applied to
these variables (the derivatives of $\mathscr H$ in them are bounded), $X_0$ is
continuously differentiable in them and its gradient is the
$\E_{\mathsf K}$-average of the gradient of the leaf logarithm, so by Jensen's
inequality its squared norm is at most the
$\E_{\mathsf K}$-average of the squared norm of the leaf gradient. The
derivative of the leaf logarithm in $g_{ai}$ is $\sqrt{t/N}\,\langle
U'(S_a)\sigma_i\rangle_\beta$; by Jensen's inequality and $\abs\sigma^2=N$ the sum
of its squares over $a,i$ is at most $(t/N)MNL^2=Nt\alpha_NL^2$. The derivative
in $y_\emptyset$ is $\sqrt{p_0}\langle\sigma\rangle_\beta$, with squared norm at most
$Np_0$. The derivative in $z_{\emptyset,a}$ is $\sqrt{(1-t)h_0}\,\langle
U'(S_a)\rangle_\beta$, with squared norm summed over $a$ at most
$N\alpha_Nh_0L^2$. The root tensor of $H^j$ has coefficient
$c_{j,j_3,0}^2\le N$, and the derivative of the leaf logarithm in it has squared
norm at most $s_N^2x_j^2c_{j,j_3,0}^2N^{-j_3}\abs\sigma^{2j_3}\le s_N^2Nx_j^2$.
Altogether
\[
 \abs{\nabla X_0}^2\le N\big(t\alpha_NL^2+p_0+\alpha_Nh_0L^2+N^{-1/8}\abs x^2\big),
\]
and the Gaussian Poincar\'e inequality \cite[Theorem~3.20]{BoucheronLugosiMassart2013}
gives $\Var(X_0)\le\E\abs{\nabla X_0}^2\le CN$ on the compact set. Hence
$\Var(N^{-1}\log W)\le N^{-2}(4\Var\log\Pi+CN)\le C/N$.

\proofstep{2}{The derivatives in $x$.} Let $\bar\Theta_\beta=\sum_{j\in\cI}\sum_{i,l}c_{j,i,l}
\norm{g^{j,i}_{\beta|l}}$, so that $\sum_j\sup_\sigma\abs{H^j(\sigma,\beta)}\le\bar\Theta_\beta$,
and let $A_\beta(x)$ be the leaf integral. For each $x_0\in\mathbb Q^\cI$ and
each integer $n\ge1$,
\[
 \sum_\beta v_\beta A_\beta(x_0)\big(1+\bar\Theta_\beta+\bar\Theta_\beta^2\big)
 \e^{s_Nn\bar\Theta_\beta}<\infty
 \qquad\text{almost surely}.
\]
Indeed, the sum equals $W(x_0)$ times a Gibbs average whose expectation, by
\eqref{I:up-onepath}, is an $\E_{\mathsf K}$-expectation of
$(1+\bar\Theta+\bar\Theta^2)\e^{s_Nn\bar\Theta}$, which is finite by the kernel
density bound of Step~1 in the proof of \Cref{I:up-derivatives}. On the
intersection of these countably many events, since
$A_\beta(x)\le A_\beta(x_0)\e^{s_N\abs{x-x_0}_1\bar\Theta_\beta}$, the series
defining $W(x)$ and the series of its first two derivatives converge locally
uniformly in $x$. Termwise differentiation gives \eqref{I:up-xfirst} and
\eqref{I:up-xsecond}. More generally, the Hessian of $\log W$ in $x$ is $s_N^2$
times the covariance matrix of $(H^j)_{j\in\cI}$ under $\langle\cdot\rangle$,
which is positive semidefinite, so $\log W$ is convex in $x$. For a convex
function the difference quotients
$(\log W(x)-\log W(x-\epsilon\mathbf e_j))/\epsilon$ and
$(\log W(x+\epsilon\mathbf e_j)-\log W(x))/\epsilon$, where $\mathbf e_j$ is the
$j$-th coordinate vector of $\R^\cI$, bound $\partial_{x_j}\log W$ from below and
above, are integrable, and converge monotonically as $\epsilon\downarrow0$.
Hence $\partial_{x_j}\E\log W=\E\partial_{x_j}\log W$, and $u_N$ is convex in
$x$. A convex function on $\R^\cI$ whose partial derivatives exist is
differentiable, so $u_N$ is differentiable in $x$.

\proofstep{3}{Replica integration by parts.} For a bounded measurable function $f$ of
the overlap arrays $(R_{ll'},J_{ll'})_{l,l'\le n}$ of $n$ replicas, Gaussian
integration by parts in the tensors gives
\begin{equation}\label{I:up-replicaibp}
 \E\langle fH^j(1)\rangle=s_Nx_jN
 \bigg(\sum_{l=1}^n\E\big\langle f\,c_j(R_{1l},J_{1l}/k)\big\rangle
 -n\E\big\langle f\,c_j(R_{1,n+1},J_{1,n+1}/k)\big\rangle\bigg),
\end{equation}
where $H^j(1)=H^j(\sigma^1,\beta^1)$. To justify the exchange of the sum over
nodes with the expectation, differentiate with respect to one tensor
$g^{j,i}_\nu$ at one node $\nu$ of depth $m$. Each replica $l$ contributes the
indicator that $\beta^l$ descends from $\nu$, and contracting the two tensors
gives $N^iR_{1l}^i$. Summing the indicators over the nodes of depth $m$ gives
$\1_{\{J_{1l}\ge m\}}$, and summing the squared coefficients over $i$ and $m$
gives the covariance \eqref{I:up-pertcov}. The expected absolute sum over nodes is
bounded by a constant times $\E\langle\norm{g^{j,i}_{\beta|m}}\rangle$, which is
finite by \eqref{I:up-onepath} and \eqref{I:up-domination}. Taking $n=1$ and $f=1$
in \eqref{I:up-replicaibp}, and using $\abs{c_j}\le2^{j_3}$, gives
$\abs{\E\langle H^j\rangle}\le2^{j_3+1}s_N\abs{x_j}N$, hence
$\abs{\partial_{x_j}u_N}=s_NN^{-1}\abs{\E\langle H^j\rangle}\le2^{j_3+1}N^{-1/8}\abs{x_j}$.
Integrating along the segment from $0$ to $x$ gives \eqref{I:up-smallpert},
since $j_3\le j_+$.
\end{proof}

For two families of overlap arrays $A^{ll'}$, $B^{ll'}$, a test function $f$ of
the arrays of the first $n$ replicas, and a function $c$ of two real variables,
the \emph{Ghirlanda--Guerra discrepancy} is
\[
 \mathfrak D_n(f,c)=\E\langle f\,c(A^{1,n+1},B^{1,n+1})\rangle
 -\frac1n\E\langle f\rangle\E\langle c(A^{12},B^{12})\rangle
 -\frac1n\sum_{l=2}^n\E\langle f\,c(A^{1l},B^{1l})\rangle .
\]
The Ghirlanda--Guerra identities \cite{GhirlandaGuerra1998} state that
$\mathfrak D_n(f,c)=0$. For $c=c_j$ this is the form used in
\cite[(4.28) and (5.6)]{Mourrat2021}, and it is the analogue, for two
overlap arrays, of the multi-species discrepancy in \cite[(31)]{Panchenko2015}.

\begin{lemma}\label{I:up-contact}
Fix a compact set of parameters $(t,p)\in[0,1]\times\mathcal K$. There is a
constant $C$ with the following property. Suppose that $(t,p)$ lies in this set,
that $\abs{x-\mathbf 1}\le1/2$, where $\mathbf 1\in\R^\cI$ has all coordinates
equal to one, and that for every $y\in\R^\cI$
\begin{equation}\label{I:up-quadraticcontact}
 0\le u_N(x+y)-u_N(x)-\nabla_xu_N(x)\cdot y\le\abs y^2,
\end{equation}
where $u_N(x)$ abbreviates $u_N(t,p,x)$. Then for $A=R$ and $B=J/k$, every
$j\in\cI$, every $n\ge1$, and every measurable function $f$ of the overlap
arrays of $n$ replicas with $\abs f\le1$,
\[
 \abs{\mathfrak D_n(f,c_j)}\le CN^{-1/8}.
\]
\end{lemma}

\begin{proof}
We show that $H^j$ has small fluctuations, both under the Gibbs measure and over
the disorder, at the scale relevant to \eqref{I:up-replicaibp}. We divide the proof
into three steps.

\proofstep{1}{Thermal fluctuation.} Adding \eqref{I:up-quadraticcontact} at
$y=\pm\epsilon\mathbf e_j$ gives
$u_N(x+\epsilon\mathbf e_j)+u_N(x-\epsilon\mathbf e_j)-2u_N(x)\le2\epsilon^2$,
and the expectation of the corresponding second difference of $\log W$ is $N$
times the left side. This second difference is nonnegative by convexity, and,
divided by $\epsilon^2$, it converges to $s_N^2\Var_{\langle\cdot\rangle}(H^j)$ by
\eqref{I:up-xsecond}. Fatou's lemma gives
$\E\Var_{\langle\cdot\rangle}(H^j)\le2Ns_N^{-2}=2N^{9/8}$.

\proofstep{2}{Disorder fluctuation.} Put $\widehat u_N=N^{-1}\log W-p_k/2$, so that
$u_N=\E\widehat u_N$, and fix $\epsilon\in(0,1]$. Let
$\Delta=\max\abs{\widehat u_N(z)-u_N(z)}$ over the three points
$z\in\{x,x+\epsilon\mathbf e_j,x-\epsilon\mathbf e_j\}$. By convexity of
$\widehat u_N$ in $x_j$ and the upper bound in \eqref{I:up-quadraticcontact},
\[
 \partial_j\widehat u_N(x)\le\frac{\widehat u_N(x+\epsilon\mathbf e_j)-\widehat u_N(x)}\epsilon
 \le\frac{u_N(x+\epsilon\mathbf e_j)-u_N(x)+2\Delta}\epsilon
 \le\partial_ju_N(x)+\epsilon+\frac{2\Delta}\epsilon,
\]
and in the same way, with the secant through $x-\epsilon\mathbf e_j$,
$\partial_j\widehat u_N(x)\ge\partial_ju_N(x)-\epsilon-2\Delta/\epsilon$. The three
points are deterministic and lie in a fixed compact set, so
\Cref{I:up-concentration} gives $\E\Delta^2\le C/N$. With $\epsilon=N^{-1/4}$,
\[
 \E\big(\partial_j\widehat u_N(x)-\partial_ju_N(x)\big)^2
 \le2\epsilon^2+\frac{8\E\Delta^2}{\epsilon^2}\le CN^{-1/2}.
\]
By \eqref{I:up-xfirst}, $\partial_j\widehat u_N=N^{-1}s_N\langle H^j\rangle$ and
$\partial_ju_N=N^{-1}s_N\E\langle H^j\rangle$, so
$\E(\langle H^j\rangle-\E\langle H^j\rangle)^2\le N^2s_N^{-2}CN^{-1/2}=CN^{13/8}$.
Adding the thermal fluctuation,
$\E\langle(H^j-\E\langle H^j\rangle)^2\rangle\le CN^{13/8}$.

\proofstep{3}{Conclusion.} Subtract from \eqref{I:up-replicaibp} for $n$ replicas the same
identity with $n=1$ and $f=1$, multiplied by $\E\langle f\rangle$. The terms
with $l=1$ cancel, because $c_j(R_{11},J_{11}/k)=c_j(1,1)$ is a constant, and
what remains is
\[
 \E\big\langle f\big(H^j(1)-\E\langle H^j\rangle\big)\big\rangle
 =-s_Nx_jN\,n\,\mathfrak D_n(f,c_j).
\]
By the Cauchy--Schwarz inequality the left side is at most $CN^{13/16}$.
Dividing by $ns_Nx_jN\ge\frac12N^{15/16}$, which uses $x_j\ge1/2$, gives
$\abs{\mathfrak D_n(f,c_j)}\le CN^{-1/8}$.
\end{proof}

\section{Synchronization}\label{I:up:sync-sec}

We use Panchenko's synchronization of overlaps, in the quantitative form
proved by Mourrat. Panchenko proved that, under the Ghirlanda--Guerra
identities, the overlap of each species in a multi-species model is a
nondecreasing Lipschitz function of the total overlap
\cite[Theorem~4]{Panchenko2015}. The proof rests on his theorem that the
Ghirlanda--Guerra identities imply ultrametricity \cite{Panchenko2013Ultrametricity}. He proved the
analogue for vector spins in \cite{Panchenko2018Vector}. Mourrat's synchronization
theorem \cite[Theorem~5.3]{Mourrat2021} is a variant for two overlap arrays
under approximate identities. The following form of it bounds the conditional
variance of one overlap given the other, once approximate Ghirlanda--Guerra
identities hold for a sufficiently rich finite family of test functions.
\Cref{I:sec:lower} uses the same synchronization in the lower bound.

\begin{lemma}\label{I:up-sync}
Fix an enumeration $(\vartheta_n)$ of $\mathbb Q\cap[0,1]$. For every
$\varepsilon>0$ there is an integer $n_\varepsilon\ge1$ with the following
property. Let a random probability measure be supported on the product of the
unit balls of two Hilbert spaces, and let $A^{ll'}$ and $B^{ll'}$ be the two
inner-product arrays of independent samples from it. Suppose that
\[
 \abs{\mathfrak D_n(f,c_j)}\le\frac1{n_\varepsilon}
 \qquad\text{for all }n\le n_\varepsilon\text{ and }j\in\{1,\ldots,n_\varepsilon\}^3,
\]
and every continuous test function $f$ of the arrays of $n$ samples with
$\abs f\le1$, where $c_j(u,v)=(\vartheta_{j_1}u+\vartheta_{j_2}v)^{j_3}$. If the
averaged law of $B^{12}$ is $K^{-1}\sum_{l=1}^K\delta_{q_l}$, where
$-1=q_0<q_1<\cdots<q_K\le1$, then
\begin{equation}\label{I:up-syncbound}
 \E\big\langle\big(A^{12}-\E\langle A^{12}\mid B^{12}\rangle\big)^2\big\rangle
 \le\frac{12}{K}+\varepsilon K^2
 \max_{0\le l<K}(q_{l+1}-q_l)^{-1}.
\end{equation}
\end{lemma}

\begin{proof}
This is \cite[Proposition~5.5 and (5.13)]{Mourrat2021}, stated there
with a number $\delta>0$ in place of $1/n_\varepsilon$ and with the conditions
required for $n,j_1,j_2,j_3\le\lfloor\delta^{-1}\rfloor$; its hypothesis on the
test functions and on the law of $B^{12}$ is the one above, and $\E\langle
A^{12}\mid B^{12}\rangle$ is the conditional expectation under the averaged
measure. Our form follows by taking $n_\varepsilon=\lceil\delta^{-1}\rceil$,
because then $1/n_\varepsilon\le\delta$ and
$\lfloor\delta^{-1}\rfloor\le n_\varepsilon$.
\end{proof}

We apply \Cref{I:up-sync} with the following choices. Recall that $K=k+1$ and
$w_l=1/K$ for $0\le l\le k$. The maps $\sigma\mapsto\sigma/\sqrt N$ and
$\beta\mapsto k^{-1/2}\sum_{l=1}^k\mathbf u_{\beta|l}$, where $(\mathbf u_\nu)$ is an
orthonormal family indexed by the nodes of depth at least one, represent $R$
and $J/k$ as inner products of unit vectors, since
$k^{-1}\#\{1\le l\le k:\beta|l=\beta'|l\}=(\beta\wedge\beta')/k$. Up to the
factor $k^{-1/2}$, this is the embedding of \cite[(A.7)]{Mourrat2021}. The
image of the Gibbs measure under the product of these maps is a random probability
measure on the product of two unit balls. By \Cref{I:up-cascade}, $J/k$ has
averaged law exactly uniform on $\{0,1/k,\ldots,1\}$, for every value of the
parameters, including the perturbation. In the notation of \Cref{I:up-sync} this
is $q_l=(l-1)/k$ for $1\le l\le K$, so the gaps $q_{l+1}-q_l$ are $1$ (for
$l=0$) and $1/k$, and the right side of \eqref{I:up-syncbound} is at most
$12/K+\varepsilon K^3$.

We choose the parameters in the following order. Given $K$, let
$\varepsilon=K^{-4}$, let $n_K=n_\varepsilon$ be given by \Cref{I:up-sync}, and take
$j_+=n_K$, so that the functions $c_j$, $j\in\cI$, are exactly those of
\Cref{I:up-sync}. At any point satisfying the hypotheses of \Cref{I:up-contact},
and for $N$ so large that $CN^{-1/8}\le1/n_K$, the hypotheses of
\Cref{I:up-sync} hold. The left side of \eqref{I:up-syncbound} equals
$\sum_lw_l\Var(R_{12}\mid J=l)$, since $\E\langle R_{12}\mid J\rangle=r_J$, and
$12/K+K^{-4}K^3=13/K$. Hence, with
\begin{equation}\label{I:up-defect}
 \cE_N=\frac12\sum_{l=0}^kw_l\Cov\big(R_{12},\alpha_NX_{12}\bigm|J=l\big)
 \qquad\text{and}\qquad
 \eta_N=\frac{\alpha_NL^2}2\sqrt{\frac{13}K},
\end{equation}
we have $\sum_lw_l\Var(R_{12}\mid J=l)\le13/K$ and $\abs{\cE_N}\le\eta_N$ at such
a point. The second bound follows from the first: since $\abs{X_{12}}\le L^2$, the
conditional Cauchy--Schwarz inequality gives
$\abs{\Cov(R_{12},\alpha_NX_{12}\mid J=l)}\le\alpha_NL^2\Var(R_{12}\mid J=l)^{1/2}$,
and the Cauchy--Schwarz inequality over $l$, with $\sum_lw_l=1$, gives
$\sum_lw_l\Var(R_{12}\mid J=l)^{1/2}\le(13/K)^{1/2}$. By \eqref{I:up-dt},
\begin{equation}\label{I:up-dtdefect}
 \partial_tu_N=-\frac12\sum_{l=0}^kw_l(r_l-h_l)\zeta_l-\cE_N .
\end{equation}
The tolerance $\varepsilon=K^{-4}$ and the bound $13/K$ are those of Mourrat
\cite[(4.31)]{Mourrat2021}. There the conditional variances of both overlaps
enter. Here only the spin overlap is synchronized with $J$, and the response
overlap enters through the bound $\abs{X_{12}}\le L^2$, which gives the square
root in $\eta_N$.

\section{The spherical term}\label{I:up:sphere-sec}

At $t=0$ the spins interact only with the cascade field $Y$, through the term
$\psi_{\sigma,N}(p)$ of \eqref{I:up-initial}. This is the only geometric term in
the comparison. It enters through the maximum over $p$ of
$\psi_{\sigma,N}(p)+\frac12\sum_lw_lh_lp_l$, and we show that this maximum is
at most $\CS(\gamma_h)+o_N(1)$. The idea is to replace the uniform measure on
the sphere by a Gaussian measure with a well-chosen variance $1/b$, for which
the cascade recursion is computed exactly by \Cref{I:gc:finite}. This
replacement, at the cost $(b-1-\log b)/2$, is the large deviation argument
behind the Parisi formula for spherical models \cite{Talagrand2006Spherical};
see also \cite{Chen2013,Mourrat2022CJM}. Here only an upper bound is needed,
and it holds for each $N$ with an error of order $\log N/N$.

\begin{lemma}\label{I:up-sphere}
The following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For every $N$ and every $p\in\mathcal K$,
 $\psi_{\sigma,N}(p)\le\sqrt{p_k}-\frac12\sum_lw_lp_l$.
\item For $h\in\mathcal K$ with $h_k<1$,
 \begin{equation}\label{I:up-envelope}
 \bar\psi_N:=\sup_{p\in\mathcal K}
 \Big\{\psi_{\sigma,N}(p)+\frac12\sum_{l=0}^kw_lh_lp_l\Big\}
 \le\CS(\gamma_h)+o_N(1),
 \end{equation}
 where $o_N(1)$ depends only on $K$ and $h$.
\end{enumerate}
\end{lemma}

\begin{proof}
Part (ii) rests on part (i).

\proofpart{Proof of (i).} The leaf logarithm $\log\int \e^{Y_\beta\cdot\sigma}\dd\mu_N$ is
$\sqrt{N\Delta p_l}$-Lipschitz in the Gaussian vector $y_{\beta|l}$, since its
gradient is $\sqrt{\Delta p_l}\langle\sigma\rangle_\beta$. Differentiating
\eqref{I:up-recursion} shows that each $X_{l-1}$ keeps these Lipschitz bounds in
the earlier vectors, since its gradient is a $\mathsf K_l$-average. Gaussian
concentration in the form $\E \e^{\theta(F-\E F)}\le \e^{\theta^2\ell^2/2}$ for an
$\ell$-Lipschitz function $F$ of a standard Gaussian vector
\cite[Theorem~5.5]{BoucheronLugosiMassart2013}, applied at each level
$l=k,\ldots,1$, shows that $X_{l-1}$ exceeds the plain average of $X_l$ over
$y_{\beta|l}$ by at most $N\theta_l\Delta p_l/2$. The root is averaged without a
logarithm. Therefore, by \eqref{I:up-stableidentity},
\[
 \frac1N\E\log\sum_\beta v_\beta\int \e^{Y_\beta\cdot\sigma}\dd\mu_N
 \le\frac1N\E\log\int \e^{Y\cdot\sigma}\dd\mu_N+\frac12\sum_{l=1}^k\theta_l\Delta p_l
 \le\sqrt{p_k}+\frac12\sum_{l=1}^k\theta_l\Delta p_l ,
\]
where $Y\sim N(0,p_kI_N)$, and we used $Y\cdot\sigma\le\sqrt N\abs Y$ and
$\E\abs Y\le\sqrt{Np_k}$. By \eqref{I:gc:sbp} this proves (i).

\proofpart{Proof of (ii).} We divide the proof into three steps.

\proofstep{1}{Localization.} By (i), since $h_l\le h_k$ and
$p_l\ge0$,
\[
 \psi_{\sigma,N}(p)+\tfrac12\sum_lw_lh_lp_l
 \le\sqrt{p_k}-\tfrac12\sum_lw_l(1-h_l)p_l
 \le\sqrt{p_k}-\tfrac12w_k(1-h_k)p_k .
\]
The value at $p=0$ is zero, and the right side is negative when
$p_k>\bar p:=4/[w_k(1-h_k)]^2$. So the supremum may be restricted to the set
$\{p\in\mathcal K:p_k\le\bar p\}$, and we prove the bound uniformly over this
set. Fix such a $p$.

\proofstep{2}{Choice of the variance.} In the notation of
\eqref{I:gc:parameters} with $n=N$, as $b$ increases every $d_l$ increases, so
$m_k+1/b$ decreases continuously. It tends to zero as $b\to\infty$, and to
infinity as $b\downarrow\sum_{j\ge1}\theta_j\Delta p_j$: if $p_0>0$, the term
$p_0/d_0^2$ diverges; if $p_0=0$ and $p\ne0$, then for the first index $j_*$
with $\Delta p_{j_*}>0$ we have $d_{j_*-1}=b-\sum_{j\ge1}\theta_j\Delta p_j$, and
the $j_*$-th term of $m_k$ diverges; if $p=0$, the term $1/b$ diverges. We
choose $b$ as the unique solution of $m_k+1/b=1$, so that
\Cref{I:gc:finite}\textup{(iv)} with $\varrho=1$ applies. In particular $b\ge1$.
Also $b<2(\bar p+1)$: since $d_l\ge d_0\ge b-p_k\ge b-\bar p$, we have
$m_k\le p_k/(b-\bar p)^2\le\bar p/(b-\bar p)^2$ for $b>\bar p$, and at
$b=2(\bar p+1)$ this plus $1/b$ is at most $\frac18+\frac12<1$, because
$(\bar p+2)^2\ge8\bar p$.

\proofstep{3}{Comparison with the sphere.} For fixed $Y$, the
average of $\e^{\rho Y\cdot\sigma}$ over $\sigma\in S_N$ is nondecreasing in
$\rho\ge0$: by the symmetry $\sigma\mapsto-\sigma$ it equals the average of
$\cosh(\rho Y\cdot\sigma)$, whose derivative in $\rho$ is nonnegative. If
$\varepsilon\sim N(0,b^{-1}I_N)$, then $\varepsilon=\abs\varepsilon
N^{-1/2}\sigma$ with $\sigma$ uniform on $S_N$ and independent of
$\abs\varepsilon$, and $b\abs\varepsilon^2$ has the chi-square law $\chi^2_N$
with $N$ degrees of freedom. Restricting
$\E \e^{Y\cdot\varepsilon}=\e^{\abs Y^2/(2b)}$ to $\{\abs\varepsilon^2\ge N\}$ and
using the monotonicity gives, pathwise,
\[
 \log\sum_\beta v_\beta\int \e^{Y_\beta\cdot\sigma}\dd\mu_N
 \le\log\sum_\beta v_\beta \e^{\abs{Y_\beta}^2/(2b)}-\log\Prob\{\chi_N^2\ge bN\}.
\]
For $N\ge2$ and $b\ge1$,
\begin{equation}\label{I:up-chisquare}
 -\frac1N\log\Prob\{\chi_N^2\ge bN\}
 \le\frac{b-1-\log b}{2}+\frac{\frac12\log(\pi N)+\log b+1+\frac1{6N}}N .
\end{equation}
Indeed, the chi-square density $x^{N/2-1}\e^{-x/2}/(2^{N/2}\Gamma(N/2))$ is
nonincreasing on $[N-2,\infty)$, so $\Prob\{\chi^2_N\ge bN\}$ is at least twice
its value at $bN+2$. Then \eqref{I:up-chisquare} follows from
$(bN+2)^{N/2-1}\ge(bN)^{N/2-1}$ and Stirling's bound
$\Gamma(z)\le\sqrt{2\pi}z^{z-1/2}\e^{-z+1/(12z)}$ with $z=N/2$, after collecting
terms. Take expectations, divide by $N$, and use \eqref{I:up-quadraticvalue}
(with $n=N$), \eqref{I:gc:entropy} and \eqref{I:up-dualityidentity} in the form
$\frac{b-1}2-\frac{p_k}2=-\frac12\sum_lw_lm_lp_l$. Since $1\le b<2(\bar p+1)$,
this gives
\[
 \psi_{\sigma,N}(p)+\tfrac12\sum_lw_lh_lp_l
 \le\CS(\gamma_m)+\tfrac12\sum_lw_lp_l(h_l-m_l)+C_{\bar p}\frac{\log N}N .
\]
It remains to show that
$\CS(\gamma_h)\ge\CS(\gamma_m)+\frac12\sum_lw_lp_l(h_l-m_l)$. The map
$x\mapsto\CS(\gamma_x)$ is convex on the convex set $\{x\in\mathcal K:x_k<1\}$.
Indeed, compute the entropies at two points $x,x'$ with a common cutoff
$q'\in[\max(x_k,x'_k),1)$: for each $s<q'$, $\lambda_{\gamma_x}(s)=1-\sum_lw_l\max(x_l,s)$
is positive and concave in $x$, so its reciprocal is convex. Hence
$f(\epsilon)=\CS(\gamma_{m+\epsilon(h-m)})$ is convex on $[0,1]$, and
$\CS(\gamma_h)\ge\CS(\gamma_m)+f'(0+)$; this one-sided derivative is all we
need, also when $m$ lies on the boundary of $\mathcal K$. With the common
cutoff $q'=\max(h_k,m_k)$, all the functions $\lambda$ involved are at least
$1-q'>0$ on $[0,q']$, and
$\abs{\max(m_l+\epsilon(h_l-m_l),s)-\max(m_l,s)}\le\epsilon\abs{h_l-m_l}$. For
almost every $s$, the right derivative of $\max(m_l+\epsilon(h_l-m_l),s)$ at
$\epsilon=0$ is $(h_l-m_l)\1_{\{m_l>s\}}$. Dominated convergence and
\eqref{I:gc:entropy} give
\[
 f'(0+)=\sum_l\frac{w_l}2(h_l-m_l)\int_0^{m_l}\frac{\dd s}{\lambda_{\gamma_m}(s)^2}
 =\frac12\sum_lw_lp_l(h_l-m_l).
\]
This bounds the left side of the previous display by
$\CS(\gamma_h)+C_{\bar p}\log N/N$, uniformly over $p\in\mathcal K$ with
$p_k\le\bar p$, and proves (ii).
\end{proof}

\section{The comparison}\label{I:up:comparison}

We now show that, up to the synchronization error, the free energy at $t=1$ is
at most the maximum over $p$ of the interpolation at $t=0$. The reason is the
following. At a point where $p$ maximizes
$u_N(t,\cdot\,,x)+\frac12\sum_lw_lh_lp_l$, the product term in
\eqref{I:up-dtdefect} has a sign, so $\partial_tu_N$ is at most the
synchronization error. A maximum principle in $t$ turns this into a bound on
the growth of the maximum over $p$. Maximizing also over $x$, with a quadratic
penalty, selects a perturbation at which \Cref{I:up-contact} applies.

This is a finite-$N$ form of Step~5 of the proof of
\cite[Theorem~4.1]{Mourrat2021}, where the first-order conditions
\cite[(4.39)--(4.40)]{Mourrat2021} at a contact point and the monotonicity of
\cite[Lemma~2.4]{Mourrat2021} give the sign
\cite[(4.32)]{Mourrat2021} needed for the supersolution property. Here the
maximum principle in $t$ for the maximum over $p$ takes the place of viscosity solutions and of the comparison
principle \cite[Proposition~3.2]{Mourrat2021}. The use of first-order
conditions in the levels to control the derivative in $t$ also parallels the
stationarization of Stojnic's fully lifted interpolation for bilinearly
indexed random processes
\cite{Stojnic2023FLbilinear,Stojnic2023FLstationarization}. There the levels
on both sides are chosen at stationary points along the interpolation path,
and the derivative in $t$ vanishes when the overlaps concentrate.

\begin{proposition}\label{I:up-comparisonprop}
Let $U$ belong to class~\ref{I:class-A}, let $K\ge2$ and $h\in\mathcal K$ with
$h_k<1$, let $n_K$ and $j_+=n_K$ be as in \Cref{I:up:sync-sec}, and let $\eta_N$
and $\bar\psi_N$ be given by \eqref{I:up-defect} and \eqref{I:up-envelope}. There
is $N_0$, depending only on $U$, $K$, $h$, and $\alpha'$, such that for
$N\ge N_0$
\begin{equation}\label{I:up-comparison}
 F_N(U)\le\bar\psi_N+\alpha_Nu_{\gamma_h}(0,0;U)+\eta_N+3C_{j_+}\abs\cI N^{-1/8}.
\end{equation}
Consequently,
\begin{equation}\label{I:up-stepbound}
 \limsup_{N\to\infty}F_N(U)\le\cP_U(\gamma_h)
 +\frac{\alpha L^2}2\sqrt{\frac{13}K}.
\end{equation}
\end{proposition}

\begin{proof}
Fix $t_0\in(0,1)$ and $\varsigma\in(0,1]$, and consider on
$[0,t_0]\times\mathcal K\times\R^\cI$ the function
\[
 \Psi(t,p,x)=u_N(t,p,x)+\frac12\sum_lw_lh_lp_l-\abs{x-\mathbf 1}^2-(\eta_N+\varsigma)t .
\]
We divide the proof into four steps.

\proofstep{1}{Localization.} We show that $\Psi$ attains its
maximum and that all maximum points lie in a compact set that does not depend
on $N$, $t_0$, or $\varsigma$. We take $N\ge N_0$, with $N_0$ fixed at the end of
this step; in particular
\begin{enumerate}[label=\textup{(\alph*)}]
\item $2C_{j_+} N^{-1/8}\le\min\{\frac12,\abs\cI^{-1}\}$,
\end{enumerate}
where $C_{j_+}$ is the constant of \eqref{I:up-smallpert}. Then
$C_{j_+} N^{-1/8}\abs x^2\le2C_{j_+} N^{-1/8}(\abs{x-\mathbf 1}^2+\abs\cI)
\le\frac12\abs{x-\mathbf 1}^2+1$. Since $U\le U_{\max}$, the leaf integral is at
most $\e^{MU_{\max}}\int \e^{Y_\beta\cdot\sigma}\dd\mu_N$ when $x=0$, so
$u_N(t,p,0)\le\alpha_NU_{\max}+\psi_{\sigma,N}(p)$. With \eqref{I:up-smallpert},
\Cref{I:up-sphere}\textup{(i)} and $h_l\le h_k$,
\[
 \Psi(t,p,x)\le\alpha'U_{\max}^++1+\sqrt{p_k}-\tfrac12w_k(1-h_k)p_k
 -\tfrac12\abs{x-\mathbf 1}^2 .
\]
On the other hand, by \eqref{I:up-smallpert}, \eqref{I:up-initial},
$\psi_{\sigma,N}(0)=0$, and the bound $u_{\gamma_h}(0,0;U)\ge\E U(G)\ge U(0)-L$
from \eqref{I:pf:quadlower},
\[
 \Psi(0,0,\mathbf 1)\ge u_N(0,0,0)-C_{j_+} N^{-1/8}\abs\cI\ge-\alpha'(\abs{U(0)}+L)-1 .
\]
Since $w_k(1-h_k)>0$ and $0\le p_l\le p_k$ on $\mathcal K$, we have
$\Psi<\Psi(0,0,\mathbf 1)$ outside $[0,t_0]\times\mathcal K_0$, for a compact set
$\mathcal K_0\subset\mathcal K\times\R^\cI$ that depends only on $U$, $K$, $h$,
$\cI$, and $\alpha'$. As $\Psi$ is continuous by \Cref{I:up-derivatives}\textup{(i)},
it attains its maximum, and every maximum point lies in
$[0,t_0]\times\mathcal K_0$. Let $N_0$ be the least integer such that, for all
$N\ge N_0$, condition (a) holds and also
\begin{enumerate}[label=\textup{(\alph*)},start=2]
\item $2^{j_+}N^{-1/8}\abs x\le\frac12$ for all $(p,x)\in\mathcal K_0$, and
\item $CN^{-1/8}\le1/n_K$, where $C$ is the constant of \Cref{I:up-contact} for the
 compact set $[0,1]\times\{p:(p,x)\in\mathcal K_0\text{ for some }x\}$.
\end{enumerate}
Since $\mathcal K_0$, $\cI$, and $n_K$ are determined by $U$, $K$, $h$, and
$\alpha'$, so is $N_0$; it does not depend on $t_0$ or $\varsigma$.

\proofstep{2}{Conditions at a maximum point.} Let
$(t_*,p_*,x_*)$ be a maximum point. First, $x_*$ maximizes
$x\mapsto u_N(t_*,p_*,x)-\abs{x-\mathbf 1}^2$, so $\nabla_xu_N=2(x_*-\mathbf 1)$
there. The derivative bound of \Cref{I:up-concentration} gives
$\abs{x_*-\mathbf 1}\le2^{j_+}N^{-1/8}\abs{x_*}$, so $\abs{x_*-\mathbf 1}\le\frac12$
by (b). Maximality in $x$ gives
$u_N(x_*+y)-u_N(x_*)\le\abs{x_*+y-\mathbf 1}^2-\abs{x_*-\mathbf 1}^2
=\nabla_xu_N(x_*)\cdot y+\abs y^2$ for all $y\in\R^\cI$, and convexity of $u_N$
in $x$ gives the lower bound in \eqref{I:up-quadraticcontact}. Thus
\Cref{I:up-contact} applies, and by (c) and \Cref{I:up:sync-sec},
$\abs{\cE_N}\le\eta_N$ at $(t_*,p_*,x_*)$.

Second, $p_*$ maximizes $p\mapsto u_N(t_*,p,x_*)+\frac12\sum_lw_lh_lp_l$ over
$\mathcal K$. Since $p_*+\epsilon\1_{\ge m}\in\mathcal K$ for $\epsilon\ge0$, the
right derivative in this direction is nonpositive, and by \eqref{I:up-dp}
\begin{equation}\label{I:up-foc}
 A_m:=\frac12\sum_{l=m}^kw_l(h_l-r_l)\le0\qquad(0\le m\le k).
\end{equation}

Third, $t_*$ maximizes $t\mapsto\Psi(t,p_*,x_*)$ over $[0,t_0]$.

\proofstep{3}{Every maximum point has $t_*=0$.} Suppose that
$t_*>0$. Since $t_*\le t_0<1$, $u_N$ is differentiable in $t$ at
$(t_*,p_*,x_*)$ by \Cref{I:up-derivatives}\textup{(ii)}, and maximality in $t$
gives $\partial_tu_N(t_*,p_*,x_*)\ge\eta_N+\varsigma$. We now show the opposite
inequality. Put $\zeta_{-1}=0$, so that
$\zeta_l=\sum_{m\le l}(\zeta_m-\zeta_{m-1})$. Summation by parts,
\eqref{I:up-monotonicity} and \eqref{I:up-foc} give
\[
 \sum_lw_l(r_l-h_l)\zeta_l
 =\sum_{m=0}^k(\zeta_m-\zeta_{m-1})\sum_{l=m}^kw_l(r_l-h_l)
 =-2\sum_{m=0}^k(\zeta_m-\zeta_{m-1})A_m\ge0 .
\]
By \eqref{I:up-dtdefect} and Step~2,
$\partial_tu_N=-\frac12\sum_lw_l(r_l-h_l)\zeta_l-\cE_N\le\abs{\cE_N}\le\eta_N$,
a contradiction. Hence $t_*=0$.

\proofstep{4}{Conclusion.} Compare $\Psi$ at $(t_0,0,\mathbf 1)$
with its value at a maximum point, which has $t_*=0$. By \eqref{I:up-smallpert}
and \eqref{I:up-initial},
\[
 \begin{aligned}
 u_N(t_0,0,\mathbf 1)-(\eta_N+\varsigma)t_0&\le\Psi(0,p_*,x_*)\\
 &\le\psi_{\sigma,N}(p_*)+\tfrac12\sum_lw_lh_lp_{*,l}+\alpha_Nu_{\gamma_h}(0,0;U)\\
 &\qquad+C_{j_+} N^{-1/8}\abs{x_*}^2-\abs{x_*-\mathbf 1}^2 .
 \end{aligned}
\]
By (a), the last two terms are at most $2C_{j_+} N^{-1/8}\abs\cI$, and the first
two are at most $\bar\psi_N$. Letting $t_0\uparrow1$, by continuity of $u_N$,
and then $\varsigma\downarrow0$,
\[
 u_N(1,0,\mathbf 1)\le\bar\psi_N+\alpha_Nu_{\gamma_h}(0,0;U)+\eta_N+2C_{j_+} N^{-1/8}\abs\cI .
\]
Finally, $F_N(U)=u_N(1,0,0)\le u_N(1,0,\mathbf 1)+C_{j_+} N^{-1/8}\abs\cI$ by
\eqref{I:up-initial} and \eqref{I:up-smallpert}. This proves \eqref{I:up-comparison}.
By \Cref{I:up-sphere}\textup{(ii)}, $\bar\psi_N\le\CS(\gamma_h)+o_N(1)$, and
$\alpha_N\to\alpha$, so \eqref{I:up-comparison} gives \eqref{I:up-stepbound}.
\end{proof}

\begin{proof}[Proof of \Cref{I:up-soft}]
Let $\gamma\in\cU$ and $K\ge2$. Approximate $\gamma$ by the order parameter
$\gamma_K=\lfloor K\gamma\rfloor/K$, which has $K$ atoms of mass $1/K$ at the
quantiles $h_l=\inf\{q:\gamma(q)\ge(l+1)/K\}$, $0\le l\le k=K-1$. Indeed, by
right-continuity $h_l\le q$ if and only if $\gamma(q)\ge(l+1)/K$, so
$\gamma_h(q)=K^{-1}\#\{l:h_l\le q\}=\lfloor K\gamma(q)\rfloor/K$. Thus
$h\in\mathcal K$, $h_k=Q_\gamma<1$, $\gamma-1/K<\gamma_K\le\gamma$, so that
$\norm{\gamma_K-\gamma}_{L^1}\le1/K$, and $\gamma_K=\gamma=1$ on $[Q_\gamma,1]$.
By \eqref{I:up-stepbound} for this $h$, and by \eqref{I:up-trialcontinuity} with
$\bar q=Q_\gamma$, since $\gamma,\gamma_K\in\cU_{Q_\gamma}$,
\[
 \limsup_{N\to\infty}F_N(U)\le\cP_U(\gamma)
 +\frac1K\Big(\frac{\alpha L^2}2+\frac{Q_\gamma}{2(1-Q_\gamma)^2}\Big)
 +\frac{\alpha L^2}2\sqrt{\frac{13}K}.
\]
Letting $K\to\infty$ proves \eqref{I:up-softbound}.

If $L=0$, the activation is constant and $f_N(U)=F_N(U)$, so the probability
bound follows from \eqref{I:up-softbound}. Let $L>0$. The map
$\bG\mapsto f_N(U)$ is Lipschitz: its derivative in $g_{ai}$ is
$N^{-3/2}\langle U'(b_a\cdot\sigma)\sigma_i\rangle$, where now
$\langle\cdot\rangle$ is the Gibbs measure of $Z_N(U)$, and by Jensen's
inequality and $\abs\sigma^2=N$ the sum of the squares is at most
$\alpha_NL^2/N$. Gaussian concentration
\cite[Theorem~5.6]{BoucheronLugosiMassart2013} gives
$\Prob\{f_N(U)-F_N(U)>\varepsilon/2\}\le\exp(-\varepsilon^2N/(8\alpha_NL^2))$,
and $F_N(U)\le\cP_U(\gamma)+\varepsilon/2$ for large $N$ by
\eqref{I:up-softbound}.

The parameters and limits are chosen, with $U$ and $\gamma$ fixed, in the
following order: first $K$ (and with it $h$), then the synchronization
tolerance $\varepsilon=K^{-4}$, the integer $n_K$, and the perturbation family
$\cI$; then, for each $N\ge N_0$, the auxiliary $t_0\uparrow1$ and
$\varsigma\downarrow0$ inside the proof of \Cref{I:up-comparisonprop}; then
$N\to\infty$; and finally $K\to\infty$.
\end{proof}

\section{Hard constraints}\label{I:up:hard-sec}

We now pass to the hard wall. Recall that $V_N(\kappa)=Z_N(H_\kappa)$ with
$H_\kappa=\log\1_{[\kappa,\infty)}$ and $\log0=-\infty$. \Cref{I:sec:gaps} also
needs the feasible volume weighted by a bounded function of the fields, so we
allow a source term from the start.

\paragraph{Terminal data with a hard wall.}
Let $\gamma$ be a step order parameter as in \eqref{I:pf:stepgamma}, and let
$\varphi:\R\to\R$ be bounded and measurable. The terminal datum
$H_\kappa+\varphi$ is bounded above by $\norm\varphi_\infty$, so the recursion
\eqref{I:pf:recursion} with $T=1$ defines $u_\gamma(\cdot,\cdot\,;H_\kappa+\varphi)$,
independently of the representation of $\gamma$, and we put
\[
 \cP_{H_\kappa+\varphi}(\gamma)=\alpha u_\gamma(0,0;H_\kappa+\varphi)+\CS(\gamma).
\]
The function $u_\gamma(q,x;H_\kappa)$ is finite for $q<1$: for $q\le t_n$,
the last breakpoint of $\gamma$, it equals $u_\gamma(q,x;\kappa)$ by
\eqref{I:pf:Hkappa}, and for $t_n\le q<1$ it equals
$\log\Prob\{x+\sqrt{1-q}\,G\ge\kappa\}$ by \eqref{I:pf:flatstep}. By
\eqref{I:pf:monotone}, applied in both directions, for bounded measurable
$\varphi,\varphi'$ the functions $u_\gamma(\cdot,\cdot\,;H_\kappa+\varphi)$ are
finite on $[0,1)\times\R$, and
\begin{equation}\label{I:up-sourcecompare}
 \abs{u_\gamma(q,x;H_\kappa+\varphi)-u_\gamma(q,x;H_\kappa+\varphi')}
 \le\sup_{y\in\R}\abs{\varphi(y)-\varphi'(y)},\qquad (q,x)\in[0,1)\times\R .
\end{equation}
By \eqref{I:pf:Hkappa}, $\cP_{H_\kappa}(\gamma)=\cP_\kappa(\gamma)$.

\paragraph{The wall approximation.}
We approximate the hard wall from above by activations in class~\ref{I:class-A}
that decrease to it. Let
\begin{equation}\label{I:up-wall}
 \Omega(y)=y^+-\arctan(y^+),\qquad U_\ell(y;\kappa)=-\ell\,\Omega(\kappa-y)\qquad(\ell\ge1).
\end{equation}
The function $\Omega$ vanishes on $(-\infty,0]$, is positive on $(0,\infty)$,
and is $C^2$ with $\Omega'(y)=(y^+)^2/(1+(y^+)^2)\in[0,1]$ and
$\Omega''(y)=2y^+/(1+(y^+)^2)^2\in[0,1]$. Hence $U_\ell(\cdot\,;\kappa)$ belongs
to class~\ref{I:class-A}, with $\sup U_\ell=0$ and $\abs{U_\ell'},\abs{U_\ell''}\le\ell$.
Moreover, $\e^{U_\ell}=1$ on $[\kappa,\infty)$, and $\e^{U_\ell(y)}$ decreases to zero
as $\ell\to\infty$ for $y<\kappa$. Thus $\e^{U_\ell}\downarrow\1_{[\kappa,\infty)}$
pointwise.

\begin{corollary}\label{I:up-hardvolume}
Let $\kappa\in\R$ and $\varepsilon>0$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For every $\gamma\in\cU$,
\[
 \Prob\Big\{\frac1N\log V_N(\kappa)>\cP_\kappa(\gamma)+\varepsilon\Big\}\longrightarrow0 .
\]
\item Let $\gamma$ be a step order parameter and let $\varphi:\R\to\R$ be
bounded and Lipschitz. Then
\[
 \Prob\bigg\{\frac1N\log\int_{S_N(\kappa)}
 \exp\Big\{\sum_{a=1}^M\varphi(b_a\cdot\sigma)\Big\}\,\mu_N(\dd\sigma)
 >\cP_{H_\kappa+\varphi}(\gamma)+\varepsilon\bigg\}\longrightarrow0 .
\]
\end{enumerate}
\end{corollary}

Part (ii) with $\varphi=0$ is part (i) for step order parameters.
\Cref{I:sec:gaps} uses part (ii) with $\varphi$ a real multiple of a bounded
Lipschitz test function translated by $\kappa$, and
\Cref{I:sec:hard-volume} uses part (i).

\begin{proof}
We prove (ii) first, since (i) is deduced from it.

\proofpart{Proof of (ii).} Let $\varphi$ be $L_\varphi$-Lipschitz. The activation must be
$C^2$, so we first smooth $\varphi$. Let $\chi$ be a smooth probability density
supported in $[-1,1]$, and for $\tau\in(0,1]$ let
$\varphi_\tau=\varphi*\chi_\tau$ with $\chi_\tau(y)=\tau^{-1}\chi(y/\tau)$. Then
$\varphi_\tau$ is smooth, $\norm{\varphi_\tau}_\infty\le\norm\varphi_\infty$, and
$\abs{\varphi_\tau-\varphi}\le L_\varphi\tau$. Moreover
$\varphi_\tau'=\varphi'*\chi_\tau$ and $\varphi_\tau''=\varphi'*\chi_\tau'$,
where $\varphi'$ is the almost everywhere derivative, so
$\abs{\varphi_\tau'}\le L_\varphi$ and
$\abs{\varphi_\tau''}\le L_\varphi\norm{\chi'}_{L^1}/\tau$. Hence
$\widetilde U_\ell=U_\ell(\cdot\,;\kappa)+\varphi_\tau$, with $U_\ell$ from
\eqref{I:up-wall}, belongs to
class~\ref{I:class-A} for every $\ell$.

Since $U_\ell(\cdot\,;\kappa)=0$ on $[\kappa,\infty)$ and the integrand of
$Z_N(\widetilde U_\ell)$ is positive,
\[
 \int_{S_N(\kappa)}\e^{\sum_a\varphi(b_a\cdot\sigma)}\,\mu_N(\dd\sigma)
 \le \e^{ML_\varphi\tau}\int_{S_N(\kappa)}\e^{\sum_a\varphi_\tau(b_a\cdot\sigma)}\,\mu_N(\dd\sigma)
 \le \e^{ML_\varphi\tau}Z_N(\widetilde U_\ell).
\]
So the normalized logarithm in (ii) is at most
$f_N(\widetilde U_\ell)+\alpha'L_\varphi\tau$.

We show that $u_\gamma(0,0;\widetilde U_\ell)$ decreases to
$u_\gamma(0,0;H_\kappa+\varphi_\tau)$ as $\ell\to\infty$. The terminal data
satisfy $\e^{\widetilde U_\ell}\downarrow\1_{[\kappa,\infty)}\e^{\varphi_\tau}
=\e^{H_\kappa+\varphi_\tau}$ pointwise, with values in
$(0,\e^{\norm\varphi_\infty}]$. The recursion \eqref{I:pf:recursion} applies the
same operators $\cT_{m,s}$ to both terminal data. Each is nondecreasing,
so by induction over the steps the functions obtained from $\widetilde U_\ell$
decrease in $\ell$; they are bounded above by $\norm\varphi_\infty$, and their
limits are the functions obtained from $H_\kappa+\varphi_\tau$, which are finite
by \eqref{I:up-sourcecompare}. Indeed, at a step with $m>0$ the functions
$\e^{mf_\ell}\in(0,\e^{m\norm\varphi_\infty}]$ decrease to $\e^{mf}$, and at a step
with $m=0$ the functions $\norm\varphi_\infty-f_\ell\ge0$ increase to
$\norm\varphi_\infty-f$; bounded and monotone convergence apply. Hence
$\cP_{\widetilde U_\ell}(\gamma)\downarrow\cP_{H_\kappa+\varphi_\tau}(\gamma)$, and
$\cP_{H_\kappa+\varphi_\tau}(\gamma)\le\cP_{H_\kappa+\varphi}(\gamma)+\alpha L_\varphi\tau$
by \eqref{I:up-sourcecompare}.

Now choose $\tau$ with $(\alpha'+\alpha)L_\varphi\tau\le\varepsilon/3$, and
then $\ell$ with
$\cP_{\widetilde U_\ell}(\gamma)\le\cP_{H_\kappa+\varphi_\tau}(\gamma)+\varepsilon/3$.
Then
$\cP_{\widetilde U_\ell}(\gamma)+\alpha'L_\varphi\tau\le\cP_{H_\kappa+\varphi}(\gamma)+2\varepsilon/3$,
and \Cref{I:up-soft}, applied to $\widetilde U_\ell$ and $\gamma$, gives
\[
 \Prob\bigg\{\frac1N\log\int_{S_N(\kappa)}
 \e^{\sum_a\varphi(b_a\cdot\sigma)}\,\mu_N(\dd\sigma)
 >\cP_{H_\kappa+\varphi}(\gamma)+\varepsilon\bigg\}
 \le\Prob\Big\{f_N(\widetilde U_\ell)>\cP_{\widetilde U_\ell}(\gamma)+\frac\varepsilon3\Big\}
 \longrightarrow0 .
\]

\proofpart{Proof of (i).} Let $\gamma\in\cU$ and $r=Q_\gamma<1$. The step order
parameters $\gamma_n\in\cU_r$ of \Cref{I:pf:step} converge to $\gamma$ in
$L^1([0,1])$, so $u_{\gamma_n}(0,0;\kappa)\to u_\gamma(0,0;\kappa)$ by the
definition of $u_\gamma$ through \Cref{I:pf:coef-cont}, and
$\CS(\gamma_n)\to\CS(\gamma)$ by \eqref{I:pf:CSlip}. Hence there is a step order
parameter $\gamma'\in\cU_r$ with
$\cP_\kappa(\gamma')\le\cP_\kappa(\gamma)+\varepsilon/2$. Part (ii) with
$\varphi=0$, the order parameter $\gamma'$, and $\varepsilon/2$ gives the claim,
since $\cP_{H_\kappa}(\gamma')=\cP_\kappa(\gamma')$.
\end{proof}

\section{Volume from one feasible point}\label{I:up:cap-sec}

A bound on the volume does not by itself bound the largest feasible margin,
because a feasible set may have zero spherical volume. \Cref{I:up-cap} shows that
one feasible point at margin $\kappa$ produces exponentially small, but not
superexponentially small, volume at margin $\kappa-\eta$, on a set where the
fields $b_a\cdot\sigma$ change little. The set it constructs is used again in
\Cref{I:sec:gaps}. The proof uses \v{S}id\'ak's inequality for a Gaussian vector
whose covariance may be singular; \Cref{I:sec:hard-volume} uses the same
extension.

\begin{lemma}\label{I:up-sidak}
Let $(\xi_1,\ldots,\xi_M)$ be a centered Gaussian vector with an arbitrary,
possibly singular, covariance matrix, and let $c_1,\ldots,c_M\ge0$. Then
\[
 \Prob\big\{\abs{\xi_a}\le c_a\text{ for all }a\le M\big\}
 \ge\prod_{a=1}^M\Prob\{\abs{\xi_a}\le c_a\}.
\]
\end{lemma}

\begin{proof}
For a nonsingular covariance matrix this is \v{S}id\'ak's inequality
\cite[Corollary~1]{Sidak1967}, proved independently by Khatri
\cite{Khatri1967}. If $c_a=0$ and $\Var\xi_a>0$ for some $a$, the
right side vanishes, and a coordinate with $c_a=0$ and $\xi_a=0$ contributes
the factor one to both sides and may be removed. So we may assume that all
$c_a>0$. Let $\xi'\sim N(0,I_M)$ be independent
of $\xi$, and for $\epsilon>0$ put $\xi^\epsilon=\xi+\epsilon\xi'$, whose covariance
matrix is nonsingular. Then
$\Prob\{\abs{\xi^\epsilon_a}\le c_a\ \forall a\}\ge\prod_a\Prob\{\abs{\xi^\epsilon_a}\le c_a\}$.
Let $\epsilon\downarrow0$ along a sequence. Each factor converges to
$\Prob\{\abs{\xi_a}\le c_a\}$: if $\Var\xi_a>0$, because $\xi^\epsilon_a$ and
$\xi_a$ are centered Gaussian with variances converging and a continuous
limiting law; if $\xi_a=0$, because $\Prob\{\abs{\epsilon\xi'_a}\le c_a\}\to1$.
Since $\xi^\epsilon\to\xi$ pointwise and the intervals are closed, the indicator
of $\{\abs{\xi^\epsilon_a}\le c_a\ \forall a\}$ has $\limsup$ at most the
indicator of $\{\abs{\xi_a}\le c_a\ \forall a\}$. Fatou's lemma, applied to
one minus the indicators, proves the lemma.
\end{proof}

\begin{lemma}\label{I:up-cap}
Fix $\alpha'<\infty$. There are constants $K_{\rm cap}\ge1$, $C_{\rm cap}<\infty$, and $N_0$,
depending only on $\alpha'$, with the following property. Let $N\ge N_0$,
$M\le\alpha'N$, and let $b_1,\ldots,b_M\in\R^N$ be deterministic vectors with
$\abs{b_a}^2\le2$. Let $\kappa\in\R$ and $\eta\in(0,1]$, suppose that some
$\sigma_0\in S_N$ satisfies $b_a\cdot\sigma_0\ge\kappa$ for all $a$, and put
\[
 s_0=\min\Big\{\frac\eta{2K_{\rm cap}},\sqrt{\frac\eta{2\abs\kappa+1}}\Big\}.
\]
There is a Borel set
$T\subset\{\sigma\in S_N:b_a\cdot\sigma\ge\kappa-\eta\text{ for all }a\}$ with
\begin{equation}\label{I:up:cap-set}
 \begin{gathered}
 \mu_N(T)\ge\exp\big\{-N\big(\log(2/s_0)+C_{\rm cap}\big)\big\},
 \\
 \abs{b_a\cdot\sigma-b_a\cdot\sigma_0}\le s_0^2\abs{b_a\cdot\sigma_0}+s_0K_{\rm cap}
 \quad(\sigma\in T,\ a\le M).
 \end{gathered}
\end{equation}
If $\kappa$ ranges over a compact interval $I$, then
$\log(2/s_0)\le\log(1/\eta)+C_I$ with $C_I$ depending only on $\alpha'$ and $I$.
\end{lemma}

\begin{proof}
We divide the proof into four steps.

\proofstep{1}{Constants.} Let $c_0=\frac12(\log2-\frac12)>0$.
For $X\sim\chi^2_d$ and $0<y<1$, Markov's inequality applied to $\e^{-uX}$ with
$u=(1-y)/(2y)$ gives the Chernoff bound
$\Prob\{X\le yd\}\le \e^{uyd}(1+2u)^{-d/2}=\exp\{-\frac d2(y-1-\log y)\}$; with
$y=\frac12$ this is $\Prob\{X\le d/2\}\le \e^{-c_0d}$. Let
$\pi(z)=\Prob\{\abs{\sqrt2\,G}\le z/2\}$, and choose $K_{\rm cap}\ge1$ with
$\alpha'\log(1/\pi(K_{\rm cap}))\le c_0/4$, which is possible because $\pi(z)\to1$ as
$z\to\infty$. Put $C_{\rm cap}=c_0/4+\log2$, and let $N_0\ge3$ be such that
$\e^{-c_0(N-1)}\le\frac12\e^{-c_0N/4}$ for $N\ge N_0$.

\proofstep{2}{Coordinates.} Let $P$ be the orthogonal
projection onto $\sigma_0^\perp$. Every $\sigma\in S_N$ with
$\abs{\sigma\cdot\sigma_0}<N$ can be written uniquely as
\[
 \sigma=\rho\,\sigma_0+s\sqrt N\,\upsilon,\qquad
 \rho=\frac{\sigma\cdot\sigma_0}N\in(-1,1),\quad s=\sqrt{1-\rho^2},\quad
 \upsilon\in\sigma_0^\perp,\ \abs\upsilon=1 .
\]
Under $\mu_N$, $\rho$ and $\upsilon$ are independent, $\upsilon$ is uniform on the
unit sphere of $\sigma_0^\perp$, and $\rho$ has density
$c_N'(1-\rho^2)^{(N-3)/2}$ on $(-1,1)$, with
$c_N'=\Gamma(N/2)/(\sqrt\pi\,\Gamma((N-1)/2))$. This constant is nondecreasing
in $N$ by log-convexity of $\Gamma$, and equals $1/2$ at $N=3$. Let
\[
 T=\Big\{\sigma:\ \rho\in\big[\sqrt{1-s_0^2},\sqrt{1-s_0^2/4}\,\big],\
 \sqrt N\abs{b_a\cdot\upsilon}\le K_{\rm cap}\ \text{for all }a\le M\Big\}.
\]
It is a Borel set, and on it $s\in[s_0/2,s_0]$ and $\rho\ge0$. Also
$s_0\le\eta/(2K_{\rm cap})\le1/2$.

\proofstep{3}{Fields.} For $\sigma\in T$,
$b_a\cdot\sigma-b_a\cdot\sigma_0=(\rho-1)b_a\cdot\sigma_0+s\sqrt N\,b_a\cdot\upsilon$,
and $0\le1-\rho\le s^2\le s_0^2$ because $\rho=\sqrt{1-s^2}\ge1-s^2$. This gives
the second bound in \eqref{I:up:cap-set}. For feasibility, $b_a\cdot\sigma_0\ge\kappa$
and $\rho\in[1-s^2,1]$ imply $\rho\,b_a\cdot\sigma_0\ge\kappa-s^2\abs\kappa$: if
$\kappa>0$, then $\rho\, b_a\cdot\sigma_0\ge(1-s^2)\kappa$; if
$b_a\cdot\sigma_0\ge0\ge\kappa$, the left side is nonnegative; and if
$\kappa\le b_a\cdot\sigma_0<0$, then $\rho\, b_a\cdot\sigma_0\ge b_a\cdot\sigma_0$.
Therefore
\[
 b_a\cdot\sigma\ge\kappa-s_0^2\abs\kappa-s_0K_{\rm cap}\ge\kappa-\frac\eta2-\frac\eta2,
\]
using $s_0^2\le\eta/(2\abs\kappa+1)$ and $s_0\le\eta/(2K_{\rm cap})$. Thus every
$\sigma\in T$ is feasible at margin $\kappa-\eta$.

\proofstep{4}{Volume.} On the interval of $\rho$ defining $T$
we have $1-\rho^2\ge s_0^2/4$, and the interval has length
$\frac34s_0^2/(\sqrt{1-s_0^2/4}+\sqrt{1-s_0^2})\ge\frac38s_0^2$. Hence its
probability is at least
$\frac12(s_0/2)^{N-3}\cdot\frac38s_0^2=\frac3{2s_0}(s_0/2)^N\ge(s_0/2)^N$. For
the direction, represent $\upsilon=P\xi/\abs{P\xi}$ with $\xi\sim N(0,I_N)$, so
that $b_a\cdot\upsilon=(Pb_a)\cdot\xi/\abs{P\xi}$. On the event
$\{\abs{P\xi}^2\ge N/4\}\cap\{\abs{(Pb_a)\cdot\xi}\le K_{\rm cap}/2\text{ for all }a\}$
we have $\sqrt N\abs{b_a\cdot\upsilon}\le K_{\rm cap}$ for all $a$. The variables
$(Pb_a)\cdot\xi$ are centered and jointly Gaussian with variances
$\abs{Pb_a}^2\le2$, and $\Prob\{\abs{N(0,v)}\le K_{\rm cap}/2\}$ is nonincreasing in $v$.
By \Cref{I:up-sidak}, the choice of $K_{\rm cap}$, and $M\le\alpha'N$,
\[
 \Prob\big\{\abs{(Pb_a)\cdot\xi}\le K_{\rm cap}/2\text{ for all }a\big\}
 \ge\pi(K_{\rm cap})^M\ge \e^{-c_0N/4}.
\]
Since $\abs{P\xi}^2$ has the law $\chi^2_{N-1}$ and $N/4\le(N-1)/2$, Step~1 gives
$\Prob\{\abs{P\xi}^2<N/4\}\le \e^{-c_0(N-1)}\le\frac12\e^{-c_0N/4}$. The
directional event therefore has probability at least $\frac12\e^{-c_0N/4}$. By
independence of $\rho$ and $\upsilon$,
\[
 \mu_N(T)\ge\Big(\frac{s_0}2\Big)^N\frac12\e^{-c_0N/4}
 \ge\exp\big\{-N\big(\log(2/s_0)+C_{\rm cap}\big)\big\}.
\]
Finally, for $\kappa\in I$ and $\eta\le1$ we have
$\sqrt{\eta/(2\abs\kappa+1)}\ge\eta/\sqrt{2\abs\kappa+1}$, so $s_0\ge c_I\eta$
with $c_I=\min\{1/(2K_{\rm cap}),(2\sup_{\kappa\in I}\abs\kappa+1)^{-1/2}\}$, and
$\log(2/s_0)\le\log(1/\eta)+\log(2/c_I)$.
\end{proof}

\begin{corollary}\label{I:up-margin}
Let $\alpha>0$. For every real $\kappa>\kc(\alpha)$,
$\Prob\{\kappa_N\ge\kappa\}\to0$.
\end{corollary}

\begin{proof}
Choose $\eta\in(0,1]$ with $\kappa-\eta>\kc$, and let $N_0$ and
$C_V=\log(2/s_0)+C_{\rm cap}$ be given by \Cref{I:up-cap} for $\alpha'=\sup_N\alpha_N$, the
margin $\kappa$, and this $\eta$. Since $\kappa-\eta>\kc$, the definition of $\kc$ gives
$\cP_*(\kappa-\eta)=-\infty$, so there is $\gamma\in\cU$ with
$\cP_{\kappa-\eta}(\gamma)<-C_V-1$. By \Cref{I:up-hardvolume}\textup{(i)} with
$\varepsilon=1$,
\[
 \Prob\Big\{\frac1N\log V_N(\kappa-\eta)\ge-C_V\Big\}
 \le\Prob\Big\{\frac1N\log V_N(\kappa-\eta)>\cP_{\kappa-\eta}(\gamma)+1\Big\}
 \longrightarrow0 .
\]
On the other hand, suppose that $N\ge N_0$, $\kappa_N\ge\kappa$, and
$\max_a\abs{b_a}^2\le2$. A maximizer $\sigma_0$ of $\min_ab_a\cdot\sigma$ over
the compact set $S_N$ satisfies $b_a\cdot\sigma_0\ge\kappa$ for all $a$, so
\Cref{I:up-cap} gives $V_N(\kappa-\eta)\ge\mu_N(T)\ge \e^{-NC_V}$. Finally,
$N\abs{b_a}^2$ has the law $\chi^2_N$, and the Chernoff bound
$\Prob\{\chi^2_N\ge2N\}\le \e^{-N(1-\log2)/2}$ (the upper-tail analogue of Step~1
in the proof of \Cref{I:up-cap}) gives
\[
 \Prob\Big\{\max_a\abs{b_a}^2>2\Big\}\le\alpha'N\e^{-N(1-\log2)/2}\longrightarrow0 .
\]
Hence $\Prob\{\kappa_N\ge\kappa\}\le\Prob\{N^{-1}\log V_N(\kappa-\eta)\ge-C_V\}
+\Prob\{\max_a\abs{b_a}^2>2\}\to0$.
\end{proof}

\chapter{The lower bound}\label{I:sec:lower}

In this chapter we prove the lower bound $\liminf_NF_N(U)\ge\cP_*(U)$ for
smooth activations $U$ (\Cref{I:lo-lower}). Together with the upper bound of
\Cref{I:sec:upper}, it gives the Parisi formula in \Cref{I:sec:parisi}.
The argument is outlined in Step~2 of \Cref{I:sec:ideas}.

\Cref{I:lo:coords} introduces the spherical coordinates, the Poisson row
count, and the three systems that are compared, and
\Cref{I:sec-overlap-input} proves the overlap representation theorem
(\Cref{I:thm-external-overlap}) from the external results behind it.
\Cref{I:lo:perturbations} defines the perturbation and states the
perturbation, continuity, and precision lemmas, which are proved in
\Cref{I:sec:lower-technical}. \Cref{I:lo:cavity-terms} reduces the
increment to the row term and the coordinate term. \Cref{I:lo:cascades}
evaluates them on cascades with \Cref{I:gc:finite} and removes the cutoff on
$\norm\varepsilon$ there (\Cref{I:lo-positive-cont}). \Cref{I:lo:rotation-sec}
proves the rotation estimate, and \Cref{I:lo:proof} proves
\Cref{I:lo-lower}.

The two cavity steps, adding constraints and adding coordinates, follow
the cavity method for the perceptron in the replica-symmetric regime
\cite{ShcherbinaTirozzi2003}, \cite[Chapters~2 and~3]{TalagrandVolI},
\cite[Chapter~8]{TalagrandVolII}. As in \cite{Chen2013,Panchenko2014Parisi},
the trial order parameter comes from the limiting overlap law of the
system. Compared with W.-K.\ Chen's spherical form \cite{Chen2013} of the
Aizenman--Sims--Starr scheme and with its multi-species version by Bates
and Sohn \cite{BatesSohn2022EJP}, two points differ. First, in both works
the cavity functional is identified with the spherical Parisi functional,
as the number of cavity coordinates grows, through Talagrand's computation
\cite{Talagrand2006Spherical}; here the coordinate term is an explicit
Gaussian integral on cascades, and the rotation invariance of the patterns
identifies it with the Crisanti--Sommers entropy. Second, the other species
in the Ghirlanda--Guerra identities is not a group of coordinates, as in
\cite{Panchenko2015,BatesSohn2022EJP}, but the response vector.

\paragraph{Activation class.}
Throughout this chapter, $U$ satisfies, for some $U_{\max}<\infty$ and
$L<\infty$ (enlarged, if necessary, so that $L\ge1+\abs{U(0)}$),
\begin{equation}\label{I:lo:class}
 U\in C^4(\R),\qquad U\le U_{\max},\qquad
 \abs{U'(x)}\le L(1+\abs x),\qquad
 \abs{U^{(j)}(x)}\le L\quad(2\le j\le4),
\end{equation}
and in addition either $U'$ is bounded or $U$ is concave. In the first
case $U$ belongs to class~\ref{I:class-A}, and in the second to
class~\ref{I:class-B}. The derivatives of orders three and four are used
only in the perturbation of \Cref{I:lo:perturbations}, in the error
estimates of the cavity interpolation, and in \Cref{I:lo-precision}. They
control the first and second derivatives of $xU'(x)$ and $U'(x)^2$. In
\Cref{I:sec:parisi} this extra smoothness is removed by mollification.
By~\eqref{I:lo:class} and Taylor's formula,
\begin{equation}\label{I:lo:quadratic}
 -C_0(1+x^2)\le U(x)\le U_{\max},\qquad C_0=2L .
\end{equation}

\paragraph{Conventions.}
Throughout this chapter, $C$ and $c$ denote positive constants that may
depend on $\alpha$, $U_{\max}$, and $L$, but not on $N$; their values may
change from one occurrence to the next. A dependence on the cavity
dimension $n$ or on the cutoff $\Lambda$ is indicated by a subscript, as
in $C_{n,\Lambda}$ or $O_{n,\Lambda}(\cdot)$. The cavity dimension $n$ is
fixed until the last step of the proof. We write $\nu_n$ for the standard
Gaussian measure on $\R^n$ and $G$ for a standard Gaussian variable. The
letter $a$ is a row index, and $\bG,\bG',\bG''$ denote Gaussian matrices
with rows $g_a,g'_a,g''_a$. The letter $b$, with or without subscripts,
denotes a precision parameter of a Gaussian integral, as in
\Cref{I:gc:finite}. The rows $b_a=g_a/\sqrt N$ of \Cref{I:sec:intro} and
the derivative $b=\partial_xu$ of \Cref{I:fun:finite-cutoff} are not used
in this chapter.

The goal of the chapter is the following theorem.

\begin{theorem}\label{I:lo-lower}
For every $\alpha>0$ and every activation $U$ satisfying
\eqref{I:lo:class}, with either bounded $U'$ or concave $U$,
\[
 \liminf_{N\to\infty}F_N(U)\ge\cP_*(U)
 =\inf_{\gamma\in\cU}\bigl\{\alpha u_\gamma(0,0;U)+\CS(\gamma)\bigr\}.
\]
\end{theorem}

\section{Spherical coordinates, the row count, and the three systems}
\label{I:lo:coords}

We first separate the added coordinates without changing the surface
measure. Throughout this chapter
\[
 N'=N+n .
\]
For $\sigma\in S_N$ and $\varepsilon\in\R^n$ with
$\norm\varepsilon^2<N'$, define
\[
 \chi(\varepsilon)=\sqrt{\frac{N'-\norm\varepsilon^2}{N}},\qquad
 \rho(\sigma,\varepsilon)=(\chi(\varepsilon)\sigma,\varepsilon)\in S_{N'} .
\]
The uniform probability measure $\mu_{N'}$ on $S_{N'}$ is the image of
$\mu_N(\dd\sigma)\otimes f_{N,n}(\varepsilon)\dd\varepsilon$ under
$(\sigma,\varepsilon)\mapsto\rho(\sigma,\varepsilon)$, where
\begin{equation}\label{I:lo-density}
 f_{N,n}(\varepsilon)=
 \frac{\Gamma(N'/2)}{\Gamma(N/2)(N'/2)^{n/2}}\,\frac1{(2\pi)^{n/2}}
 \Big(1-\frac{\norm\varepsilon^2}{N'}\Big)^{N/2-1}
 \1_{\{\norm\varepsilon^2<N'\}} .
\end{equation}
Indeed, write a uniform point of $S_{N'}$ as $\sqrt{N'}\,\eta/\norm\eta$
for a standard Gaussian vector $\eta=(\eta_1,\eta_2)\in\R^N\times\R^n$.
Its last $n$ coordinates are $\varepsilon=\sqrt{N'}\eta_2/\norm\eta$, and
its first $N$ coordinates are $\chi(\varepsilon)\sigma$ with
$\sigma=\sqrt N\eta_1/\norm{\eta_1}$. The vector $\sigma$ is uniform on
$S_N$ and independent of $(\norm{\eta_1},\eta_2)$, hence of $\varepsilon$.
The variable $\norm\varepsilon^2/N'=\norm{\eta_2}^2/\norm\eta^2$ has the
beta distribution with parameters $n/2$ and $N/2$, and the direction of
$\varepsilon$ is uniform and independent of its norm. Writing the beta
density in polar coordinates on $\R^n$ gives~\eqref{I:lo-density}. For
$\Lambda\ge1$ let
\[
 \mathbb B_\Lambda=\{\varepsilon\in\R^n:\norm\varepsilon^2\le\Lambda n\}.
\]
Stirling's formula, $\Gamma(N'/2)/\Gamma(N/2)=(N'/2)^{n/2}(1+O_n(N^{-1}))$,
and the expansion $(N/2-1)\log(1-\norm\varepsilon^2/N')
=-\norm\varepsilon^2/2+O_{n,\Lambda}(N^{-1})$ give, uniformly on
$\mathbb B_\Lambda$,
\begin{equation}\label{I:lo:density-expansion}
 f_{N,n}(\varepsilon)=\frac{\e^{-\norm\varepsilon^2/2}}{(2\pi)^{n/2}}
 \bigl(1+O_{n,\Lambda}(N^{-1})\bigr),\qquad
 \chi(\varepsilon)=1+\frac{n-\norm\varepsilon^2}{2N}+O_{n,\Lambda}(N^{-2}).
\end{equation}
W.-K.\ Chen \cite{Chen2013} separates the cavity coordinates of spherical
models by a decomposition of the uniform measure of the same kind. The
expansion of
$f_{N,n}$ reflects the classical fact that a fixed number of coordinates of a
uniform point on a high-dimensional sphere are asymptotically independent
standard Gaussian variables; see \cite{DiaconisFreedman1987}.

\paragraph{Gaussian matrices.}
We use the following standard bound on the operator norm of a Gaussian
matrix \cite[Corollary~5.35]{Vershynin2012}, here and in
\Cref{I:sec:parisi,I:sec:hard-volume}.

\begin{lemma}\label{I:lo:opnorm}
Let $\mathbf A$ be an $M\times N$ matrix with independent standard
Gaussian entries. For every $t\ge0$,
\[
 \Prob\bigl\{\norm{\mathbf A}_{\rm op}>\sqrt M+\sqrt N+t\bigr\}
 \le2\e^{-t^2/2}.
\]
Consequently $\E\norm{\mathbf A}_{\rm op}^2\le4(M+N)+8$, and
$\E\exp(c\norm{\mathbf A}_{\rm op}^2/N)\le3\exp(4c(M+N)/N)$ for
$0<c\le N/8$.
\end{lemma}

\begin{proof}
The tail bound is the upper half of \cite[Corollary~5.35]{Vershynin2012}.
Put $T=(\norm{\mathbf A}_{\rm op}-\sqrt M-\sqrt N)_+$, so that
$\Prob(T>t)\le2\e^{-t^2/2}$ and
$\norm{\mathbf A}_{\rm op}^2\le4(M+N)+2T^2$. Then
$\E T^2=\int_0^\infty2t\Prob(T>t)\dd t\le4$, which gives the second
bound. For $0<s\le1/4$,
\[
 \E\e^{sT^2}=1+\int_0^\infty2st\,\e^{st^2}\Prob(T>t)\dd t
 \le1+\frac{2s}{1/2-s}\le3,
\]
and the choice $s=2c/N$ gives the third bound.
\end{proof}

\paragraph{Poissonization.}
We replace the number $M_N$ of rows by a Poisson variable
$M\sim\mathrm{Poi}(\alpha N)$, and when passing to dimension $N'$ we add
independently $\pi\sim\mathrm{Poi}(\alpha n)$ rows, so that the
$N'$-dimensional system has $M+\pi\sim\mathrm{Poi}(\alpha N')$ rows; from
now on the letter $\pi$ denotes this count. This changes the free energy
by $o(1)$. To check this, let
$\mathsf h_N(j)$ be the expected log partition function in dimension $N$
with $j$ rows. Adding a fresh row $g$ changes $\mathsf h_N$ by
$\E\log\langle\e^{U(g\cdot\sigma/\sqrt N)}\rangle$, where
$\langle\cdot\rangle$ is the Gibbs measure before the row is added. By
Jensen's inequality and $U\le U_{\max}$, this lies between $\E U(G)$ and
$U_{\max}$, because $g\cdot\sigma/\sqrt N$ is standard Gaussian for every
fixed $\sigma$ and $g$ is independent of the Gibbs measure. By
\eqref{I:lo:quadratic}, $\abs{\E U(G)}<\infty$. Hence $\mathsf h_N$ is
Lipschitz with a constant independent of $N$, and
\[
 \abs{\E\mathsf h_N(M)-\mathsf h_N(M_N)}\le C\,\E\abs{M-M_N}
 \le C\bigl(\sqrt{\alpha N}+\abs{\alpha N-M_N}\bigr)=o(N).
\]
Poisson numbers of constraints are standard in the study of diluted spin
glasses \cite{FranzLeone2003,PanchenkoTalagrand2004}.

\paragraph{Conditioning on the number of rows.}
The concentration estimates below are proved at a fixed number of rows,
so we carry out the cavity computation conditionally on the value of $M$,
for values in the window
\[
 W_N=\{j\in\N:\abs{j-\alpha N}\le N^{2/3}\}.
\]
The Poisson tail bound
$\Prob(\abs{M-\alpha N}>t)\le2\exp(-t^2/(2(\alpha N+t)))$ gives
$\Prob(M\notin W_N)\le2\e^{-cN^{1/3}}$, and for large $N$ every
$j\in W_N$ satisfies $j\le2\alpha N$. Step~2 of \Cref{I:lo:proof} reduces
the proof to one value of $M$ in $W_N$. From \Cref{I:lo:perturbations} on,
$M$ denotes a fixed integer in $W_N$, expectations are conditional on
this value, and all bounds and all terms $o(1)$ are uniform in $M\in
W_N$; the exceptions are \Cref{I:lo-perturb}(i) and the quantities
$\Xi_N$ of Step~1 of \Cref{I:lo:proof}, which concern the Poissonized
systems. The number $\pi\sim\mathrm{Poi}(\alpha n)$ of rows added in
dimension $N'$ remains Poisson throughout.

\paragraph{The three systems.}
We compare three systems. Each has $M$ rows, and the $N'$-dimensional
system has $\pi$ further rows.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The \emph{$N$-dimensional system} has configuration space $S_N$,
 rows $g^{(N)}_a\in\R^N$ for $a\le M$, and Hamiltonian
 $\sum_{a\le M}U(g^{(N)}_a\cdot\sigma/\sqrt N)$.
\item The \emph{$N'$-dimensional system} has configuration space $S_{N'}$
 and rows $(g_a,g'_a)\in\R^N\times\R^n$ for $a\le M$, together with $\pi$
 further rows $\tilde g_i\in\R^{N'}$. We write $\langle\cdot\rangle_{N'}$
 for its Gibbs measure with the first $M$ rows only.
\item The \emph{reference system} has configuration space $S_N$, the rows
 $g_a\in\R^N$ for $a\le M$ (the first $N$ coordinates of the rows of the
 $N'$-dimensional system), and the fields
 \[
 S_a(\sigma)=\frac{g_a\cdot\sigma}{\sqrt{N'}} .
 \]
\end{enumerate}
All rows are independent standard Gaussian vectors. We write $\bG$,
$\bG'$ for the $M\times N$ and $M\times n$ matrices with rows $g_a$ and
$g'_a$. In the coordinates $\rho=\rho(\sigma,\varepsilon)$ the fields of
the $N'$-dimensional system are
\begin{equation}\label{I:lo:D-fields}
 \frac{(g_a,g'_a)\cdot\rho}{\sqrt{N'}}
 =\chi(\varepsilon)S_a(\sigma)+w_a(\varepsilon),\qquad
 w_a(\varepsilon)=\frac{g'_a\cdot\varepsilon}{\sqrt{N'}} .
\end{equation}
The fields of the $N$-dimensional system can be realized from the same
rows. Let $g''_a\in\R^N$ be independent standard Gaussian vectors,
forming the matrix $\bG''$, and put
\begin{equation}\label{I:lo:N-fields}
 \eta_a(\sigma)=c_N\,g''_a\cdot\sigma,\qquad
 c_N^2=\frac1N-\frac1{N'}=\frac{n}{NN'} .
\end{equation}
As processes indexed by $\sigma\in S_N$, the centered Gaussian families
$(S_a+\eta_a)_{a\le M}$ and $(g^{(N)}_a\cdot\sigma/\sqrt N)_{a\le M}$
have the same covariance $\sigma\cdot\sigma'/N$, hence the same law.
Both the $N'$-dimensional and the $N$-dimensional partition functions
are therefore integrals against the reference system with modified
fields.

\paragraph{Observables of the reference system.}
The following quantities determine the coordinate term:
\begin{equation}\label{I:lo:observables}
\begin{aligned}
 A_N(\sigma)&=\frac1N\sum_{a\le M}S_a(\sigma)U'(S_a(\sigma)),&
 B_N(\sigma)&=\frac1{N'}\sum_{a\le M}U''(S_a(\sigma)),\\
 X_N(\sigma,\sigma')&=\frac1{N'}\sum_{a\le M}U'(S_a(\sigma))U'(S_a(\sigma')),&
 R_N(\sigma,\sigma')&=\frac{\sigma\cdot\sigma'}N,\\
 b_N(\sigma)&=1+A_N(\sigma)-B_N(\sigma).
\end{aligned}
\end{equation}
The spin overlap is $R_N$. We call $X_N$ the \emph{response overlap}; it
is a Gram matrix, hence positive semidefinite, and its diagonal is
$X_N(\sigma,\sigma)=N'^{-1}\sum_aU'(S_a(\sigma))^2$. The terms $A_N$ and
$B_N$ arise below from the radial factor $\chi(\varepsilon)$ and from the
second-order term of a Gaussian integration by parts, respectively, and
$b_N-1$ will be the coefficient of $-(\norm\varepsilon^2-n)/2$ in the
exponent of the Gaussian integral over $\varepsilon$.

Let $\Omega_N$ be the event on which the operator norms of $\bG$, $\bG''$,
and $\bG'$ are at most $C_1\sqrt N$. Since $M\le2\alpha N$,
\Cref{I:lo:opnorm} with $t=\sqrt N$ shows that $\Prob(\Omega_N^c)\le6\e^{-N/2}$
for $N\ge n$, with the constant $C_1=\sqrt{2\alpha}+4$. Since
$\sum_aS_a(\sigma)^2=\norm{\bG\sigma}^2/N'\le\norm\bG_{\rm op}^2$, the growth
bounds in~\eqref{I:lo:class} give, for every $\sigma\in S_N$,
\begin{equation}\label{I:lo:observable-bounds}
 \sum_{a\le M}S_a(\sigma)^2\le\norm\bG_{\rm op}^2,\qquad
 \abs{b_N(\sigma)}+X_N(\sigma,\sigma)+\abs{B_N(\sigma)}
 \le C\Big(1+\frac{\norm\bG_{\rm op}^2}N\Big).
\end{equation}
On $\Omega_N$ the right sides are at most $CN$ and $C$. By
\Cref{I:lo:opnorm}, for every $c>0$ and $N\ge N_0(c)$,
\begin{equation}\label{I:lo:expmoments}
 \E\exp\Big(c\sup_{\sigma\in S_N}\bigl(\abs{b_N(\sigma)}
 +X_N(\sigma,\sigma)\bigr)\Big)\le C_c ,
\end{equation}
uniformly in $M\le2\alpha N$. In particular, all polynomial moments of
these quantities and of $\norm\bG_{\rm op}^2/N$ are bounded.

\section{The overlap representation theorem}\label{I:sec-overlap-input}

The cavity computation requires a description of the limiting joint law
of the spin overlap $R_N$ and the response overlap $X_N$. We use a
general result about random probability measures on Hilbert spaces,
which does not involve the perceptron Hamiltonian. In this section we
state it, recall the three external results on which it rests, and
derive it from them.

\paragraph{Setting.}
For each $N\ge1$, let $\mathfrak G_N$ be a random probability measure on
the product of the unit balls of two separable Hilbert spaces, which may
depend on $N$. For independent samples $(x_N^\ell,y_N^\ell)_{\ell\ge1}$
from $\mathfrak G_N$ put
\[
 R^{1,N}_{\ell\ell'}=x_N^\ell\cdot x_N^{\ell'},\qquad
 R^{2,N}_{\ell\ell'}=y_N^\ell\cdot y_N^{\ell'}\qquad(\ell,\ell'\ge1).
\]
We write $\E\langle\cdot\rangle_N$ for expectation over the random
measure and its samples. The arrays take values in $[-1,1]$, they are
positive semidefinite, and they are invariant in law under finite
permutations of the sample labels. Suppose that the pair of arrays
converges in finite-dimensional distribution to a pair $(R^1,R^2)$, and
write $\E\langle\cdot\rangle$ for expectations of the limiting arrays.
The limiting arrays have the same three properties. For $r\ge1$, rational
$v_1,v_2\ge0$ and an integer $m\ge1$ put $Q(x,y)=(v_1x+v_2y)^m$. For a
bounded measurable function $f$ of the arrays of the first $r$ samples,
the Ghirlanda--Guerra discrepancy of \Cref{I:up:contact-sec}, written with
$r$ replicas since $n$ is the cavity dimension here, is
\begin{equation}\label{I:lo:GG-approx-defect}
 \begin{split}
 \mathfrak D^N_r(f,Q)
 &=\E\langle fQ(R^{1,N}_{1,r+1},R^{2,N}_{1,r+1})\rangle_N
 -\frac1r\E\langle f\rangle_N
       \E\langle Q(R^{1,N}_{12},R^{2,N}_{12})\rangle_N\\
 &\quad-\frac1r\sum_{\ell=2}^r
       \E\langle fQ(R^{1,N}_{1\ell},R^{2,N}_{1\ell})\rangle_N .
 \end{split}
\end{equation}
Here $f$ may depend on the diagonal entries of the arrays. For a single
random measure $\mathfrak G$ we drop the index $N$ and write
$\mathfrak D_r(f,Q)$.

\paragraph{Ruelle probability cascade arrays with paired levels.}
We use the Ruelle probability cascade of \Cref{I:up:cascade-sec}: a depth
$k\ge0$, parameters $0=\theta_0<\theta_1<\cdots<\theta_k<\theta_{k+1}=1$, masses
$w_l=\theta_{l+1}-\theta_l$ for $0\le l\le k$, weights $(v_\beta)$ indexed
by the leaves $\beta$ of the infinitely branching tree of depth $k$, and
the depth $\beta\wedge\beta'$ of the last common ancestor of two leaves.
If $\beta^1$ and $\beta^2$ are sampled independently from the weights
$(v_\beta)$, then the averaged probability that $\beta^1\wedge\beta^2=l$
is $w_l$, by~\eqref{I:up-twopath} with the leaf function zero. Given levels
$0\le q_0\le\cdots\le q_k$ and $0\le p_0\le\cdots\le p_k$, the
\emph{Ruelle probability cascade array with paired levels $(q_l,p_l)$} is
the pair of arrays with off-diagonal entries
$(q_{\beta^\ell\wedge\beta^{\ell'}},p_{\beta^\ell\wedge\beta^{\ell'}})$,
$\ell\ne\ell'$, where $\beta^1,\beta^2,\dots$ are independent samples from
$(v_\beta)$. The law of its pair of $(1,2)$ entries is
$\sum_{l=0}^kw_l\delta_{(q_l,p_l)}$. A single sequence of levels
$0\le s_0<\cdots<s_k$ gives the \emph{Ruelle probability cascade array
with levels $(s_l)$}, whose overlap law is $\sum_lw_l\delta_{s_l}$; every
probability measure with finite support in $[0,\infty)$ is of this form.

\paragraph{External results.}
We use three results from the literature. The first is the
Dovbysh--Sudakov representation \cite{DovbyshSudakov1982} of positive
semidefinite exchangeable arrays, in the form of \cite[Proposition~1]{Panchenko2010}.
A random array $(R_{\ell\ell'})_{\ell,\ell'\ge1}$ is called a
\emph{Gram--de Finetti array} if it is symmetric, every finite principal
submatrix is positive semidefinite, and its law is invariant under finite
permutations of the indices.

\begin{lemma}\label{I:lo:ext-DS}
Let $(R_{\ell\ell'})$ be a Gram--de Finetti array with $R_{\ell\ell}\le1$
almost surely. There is a random probability measure $\mathfrak G$ on the
unit ball of a separable Hilbert space such that, for independent samples
$\sigma^1,\sigma^2,\dots$ from $\mathfrak G$, the off-diagonal array
$(R_{\ell\ell'})_{\ell\ne\ell'}$ has the law of
$(\sigma^\ell\cdot\sigma^{\ell'})_{\ell\ne\ell'}$.
\end{lemma}

\begin{proof}
By \cite[Proposition~1]{Panchenko2010}, the law of the array is a mixture over a
random parameter $\omega$ of the laws of
$(h_\ell\cdot h_{\ell'}+a_\ell\delta_{\ell\ell'})_{\ell,\ell'}$, where
$(h_\ell,a_\ell)$ are independent samples from a probability measure
$\eta_\omega$ on $\ell^2\times[0,\infty)$. Since
$\norm{h_\ell}^2\le\norm{h_\ell}^2+a_\ell=R_{\ell\ell}\le1$ almost surely,
$\eta_\omega$ is concentrated on pairs with $\norm h\le1$ for almost
every $\omega$. The law of the first coordinate under $\eta_\omega$ is the
required random measure.
\end{proof}

The second result, from \cite[Sections~5.6--5.7]{DominguezMourrat2024},
characterizes the scalar arrays that satisfy the Ghirlanda--Guerra
identities. Let $\mathfrak G$ be a random probability
measure on the unit ball of a separable Hilbert space, with overlap array
$R=(\sigma^\ell\cdot\sigma^{\ell'})_{\ell\ne\ell'}$ and overlap law
$\zeta(A)=\E\langle\1_{\{R_{12}\in A\}}\rangle$. We say that $\mathfrak G$
satisfies the \emph{Ghirlanda--Guerra identities} \cite{GhirlandaGuerra1998}
if for every $r\ge1$,
every bounded measurable function $f$ of $(R_{\ell\ell'})_{\ell\ne\ell'\le
r}$, and every bounded measurable $\psi:\R\to\R$,
\begin{equation}\label{I:lo:GG-scalar}
 \E\langle f\psi(R_{1,r+1})\rangle
 =\frac1r\E\langle f\rangle\E\langle\psi(R_{12})\rangle
 +\frac1r\sum_{\ell=2}^r\E\langle f\psi(R_{1\ell})\rangle .
\end{equation}
Part~(a) of the following lemma is Panchenko's characterization of such
measures, which rests on his proof of ultrametricity \cite{Panchenko2013Ultrametricity} (see also
\cite[Theorem~2.14]{PanchenkoBook}); the positivity of the overlap is
Talagrand's positivity principle (see \cite[Theorem~2.16]{PanchenkoBook}).
The identities for Ruelle probability cascades used in part~(b),
\cite[Theorem~5.28]{DominguezMourrat2024}, are due to Bovier and Kurkova
\cite{BovierKurkova2004}.

\begin{lemma}\label{I:lo:ext-GG}
Let $\mathfrak G$ satisfy the Ghirlanda--Guerra identities, with overlap
array $R$ and overlap law $\zeta$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The measure $\zeta$ is supported in $[0,1]$, and the law of $R$ is
 determined by $\zeta$.
\item If $\zeta_h$, $h\ge1$, are probability measures with finite support
 in $[0,1]$ that converge weakly to $\zeta$, then the Ruelle probability cascade
 arrays whose overlap laws are $\zeta_h$ converge in
 finite-dimensional distribution to $R$.
\end{enumerate}
\end{lemma}

\begin{proof}
Part~(a) is \cite[Theorem~5.29]{DominguezMourrat2024}, together with
$\abs{R_{12}}\le1$. For~(b), \cite[Corollary~5.32]{DominguezMourrat2024}
shows that the cascade arrays converge in finite-dimensional
distribution (the Poisson--Dirichlet cascades of
\cite{DominguezMourrat2024} are the Ruelle probability cascades of
\Cref{I:up:cascade-sec}). The limit has overlap law $\zeta$, and it
satisfies the identities \eqref{I:lo:GG-scalar}: each cascade array
satisfies them by \cite[Theorem~5.28]{DominguezMourrat2024}, so the limit
satisfies them for continuous $f$ and $\psi$, and hence for bounded
measurable $f$ and $\psi$, because for fixed $\psi$ (respectively $f$)
both sides are integrals against finite signed measures. The
cascade array with levels $s_0<\cdots<s_k$ in $[0,1]$ is the off-diagonal
part of the Gram array of independent samples from the random measure
$\sum_\beta v_\beta\delta_{\mathsf h_\beta}$, where
$\mathsf h_\beta=\sum_{l=0}^k(s_l-s_{l-1})^{1/2}\mathsf e_{\beta|l}$ with
$s_{-1}=0$ and an orthonormal family $(\mathsf e_\nu)$ indexed by the
nodes; its diagonal entries equal $s_k\le1$. Along a subsequence these
Gram arrays converge in finite-dimensional distribution, and the limit
is a Gram--de Finetti array with diagonal entries at most one whose
off-diagonal part is the limit of the cascade arrays. By
\Cref{I:lo:ext-DS} this off-diagonal part is the overlap array of a random
measure on a unit ball, and this measure satisfies the Ghirlanda--Guerra
identities, since these are statements about the law of the off-diagonal
array. By~(a), the limit has the law of $R$.
\end{proof}

The third result is Mourrat's quantitative synchronization theorem
\cite[Theorem~5.3]{Mourrat2021}, a finitary variant of Panchenko's
synchronization theorem; see \Cref{I:up:sync-sec}. For
a real random variable $Y$ let
$F_Y^{-1}(v)=\inf\{s\in\R:\Prob(Y\le s)\ge v\}$ for $v\in[0,1]$, and let
$V$ be uniform on $[0,1]$. The pair $(F_{Y_1}^{-1}(V),F_{Y_2}^{-1}(V))$
is the \emph{monotone coupling} of the laws of $Y_1$ and $Y_2$.

\begin{lemma}\label{I:lo:ext-sync}
Fix an enumeration $(\vartheta_i)_{i\ge1}$ of $\mathbb Q\cap[0,1]$, and put
$c_j(x,y)=(\vartheta_{j_1}x+\vartheta_{j_2}y)^{j_3}$ for $j=(j_1,j_2,j_3)$, as
in \Cref{I:up-sync}.
\begin{enumerate}[label=\textup{(\alph*)}]
\item For every $\epsilon>0$ there is $\delta>0$ with the following
 property. Let $\mathfrak G$ be a random probability measure on the
 product of the unit balls of two Hilbert spaces, with arrays $R^1,R^2$
 as above. Suppose that $\abs{\mathfrak D_r(f,c_j)}\le\delta$ for all
 $r,j_1,j_2,j_3\le\lfloor\delta^{-1}\rfloor$ and all continuous
 functions $f$ of the arrays of $r$ samples with $\norm f_\infty\le1$,
 where $\mathfrak D_r$ is~\eqref{I:lo:GG-approx-defect} for $\mathfrak G$.
 Then,
 for every $\varphi\in C^\infty(\R^2)$,
 \[
 \Bigl|\E\langle\varphi(R^1_{12},R^2_{12})\rangle
 -\E\varphi\bigl(F_1^{-1}(V),F_2^{-1}(V)\bigr)\Bigr|
 \le\epsilon\bigl(\norm\varphi_\infty+\norm{\nabla\varphi}_\infty\bigr),
 \]
 where $F_a^{-1}$ is the function $F_Y^{-1}$ for the law of $R^a_{12}$
 under $\E\langle\cdot\rangle$.
\item If $Y_{1,N}\to Y_1$ and $Y_{2,N}\to Y_2$ in law, then the monotone
 couplings converge in law:
 $(F_{Y_{1,N}}^{-1}(V),F_{Y_{2,N}}^{-1}(V))\to
 (F_{Y_1}^{-1}(V),F_{Y_2}^{-1}(V))$.
\end{enumerate}
\end{lemma}

\begin{proof}
Part~(a) is \cite[Theorem~5.3]{Mourrat2021}, whose hypothesis is
formulated with the same defects, for continuous test functions of the
arrays of $r$ samples including their diagonal entries. Part~(b) is
\cite[Lemma~5.4]{Mourrat2021}.
\end{proof}

\begin{theorem}\label{I:thm-external-overlap}
In the setting above, assume that for every $r\ge1$, every integer
$m\ge1$, and all rational $v_1,v_2\ge0$,
\begin{equation}\label{I:lo:GG-approx}
 \sup_{\norm f_\infty\le1}\abs{\mathfrak D^N_r(f,Q)}\longrightarrow0
 \qquad(N\to\infty),
\end{equation}
where the supremum is over bounded measurable functions of the arrays of
the first $r$ samples. Then the limiting pair satisfies the
Ghirlanda--Guerra identities
\begin{equation}\label{I:lo:GG}
 \E\langle fQ(R^1_{1,r+1},R^2_{1,r+1})\rangle
 =\frac1r\E\langle f\rangle\,\E\langle Q(R^1_{12},R^2_{12})\rangle
 +\frac1r\sum_{\ell=2}^r\E\langle fQ(R^1_{1\ell},R^2_{1\ell})\rangle
\end{equation}
for every bounded measurable $f$ of the arrays of its first $r$ samples.
Moreover:
\begin{enumerate}[label=\textup{(\roman*)}]
\item The off-diagonal entries of $R^1$ and $R^2$ are nonnegative
 almost surely.
\item The off-diagonal pair of arrays is a limit in finite-dimensional
 distribution of Ruelle probability cascade arrays with paired
 nondecreasing levels $(q_l,p_l)\in[0,1]^2$.
\end{enumerate}
\end{theorem}

Part~(ii) is the form, for a pair of Gram arrays, of Panchenko's
synchronization combined with his approximation by Ruelle probability
cascades \cite{Panchenko2015}. Step~1 of the proof follows the proof of
\cite[Theorem~3]{Panchenko2015} in Section~3 there, Step~2 the positivity
argument of \cite[Section~4]{Panchenko2015}, and Step~4 the approximation by
cascades in \cite[Section~5]{Panchenko2015}. In Step~3 we use Mourrat's
quantitative form, \Cref{I:lo:ext-sync}(a). It applies to the Gram pairs at
finite $N$, before passing to the limit, so no representing measure of the
limiting arrays needs to preserve their diagonal values.

\begin{proof}
We divide the proof into four steps.

\proofstep{1}{The identities in the limit.}
For continuous $f$, finite-dimensional convergence
and~\eqref{I:lo:GG-approx} give~\eqref{I:lo:GG}, since all arrays take values
in $[-1,1]$. Both sides of~\eqref{I:lo:GG} are integrals of $f$ against
finite signed measures on the arrays of $r$ samples, and they agree on
continuous functions, so they agree for bounded measurable $f$. Choosing
$(v_1,v_2)=(1,0)$, $(0,1)$ and $(1/2,1/2)$ gives~\eqref{I:lo:GG-scalar} with
$\psi(x)=x^m$, $m\ge1$, for the scalar arrays $R^1$, $R^2$, and $S/2$,
where $S=R^1+R^2$, and for test functions $f$ of their off-diagonal
entries. It also holds for constant $\psi$, since the sum of its three
coefficients is one. By Weierstrass approximation it holds for
continuous $\psi$ on $[-1,1]$, and, again by equality of finite
measures, for bounded measurable $\psi$.

\proofstep{2}{Positivity.}
Each of the arrays $R^1$, $R^2$, and $S/2$ is a Gram--de Finetti array with
diagonal entries at most one, as a limit of such arrays. By
\Cref{I:lo:ext-DS}, its off-diagonal part is the overlap array of a random
measure on a unit ball, and this measure satisfies the Ghirlanda--Guerra
identities by Step~1. \Cref{I:lo:ext-GG}(a) gives~(i), and it shows that
the law of the off-diagonal array $S/2$ is determined by the law of
$S_{12}/2$.

\proofstep{3}{Monotone coupling.}
Let $\epsilon>0$, and let $\delta>0$ be given by \Cref{I:lo:ext-sync}(a).
The hypothesis of \Cref{I:lo:ext-sync}(a) involves finitely many tuples
$(r,j_1,j_2,j_3)$, and by~\eqref{I:lo:GG-approx} it holds for $\mathfrak G_N$
for all sufficiently large $N$. Hence, for $\varphi\in C^\infty(\R^2)$,
\[
 \Bigl|\E\langle\varphi(R^{1,N}_{12},R^{2,N}_{12})\rangle_N
 -\E\varphi\bigl(F_{1,N}^{-1}(V),F_{2,N}^{-1}(V)\bigr)\Bigr|
 \le\epsilon\bigl(\norm\varphi_\infty+\norm{\nabla\varphi}_\infty\bigr),
\]
where $F_{a,N}^{-1}$ is defined from the law of $R^{a,N}_{12}$. As
$N\to\infty$, the first term converges to
$\E\langle\varphi(R^1_{12},R^2_{12})\rangle$, and by \Cref{I:lo:ext-sync}(b)
the second converges to $\E\varphi(F_1^{-1}(V),F_2^{-1}(V))$. Since
$\epsilon$ is arbitrary, the law of $(R^1_{12},R^2_{12})$ is the monotone
coupling of its marginals. The maps $F_1^{-1}$ and $F_2^{-1}$ are
nondecreasing, so the image of $(0,1)$ under
$v\mapsto(F_1^{-1}(v),F_2^{-1}(v))$ is totally ordered for the
coordinatewise order, and so is its closure. Thus the support $\mathsf C$
of the law of $(R^1_{12},R^2_{12})$, a compact subset of $[0,1]^2$ by
(i), is totally ordered. Two points $(x,y)$ and $(x',y')$ of $\mathsf C$
with $x+y\le x'+y'$ therefore satisfy
\[
 0\le x'-x\le(x'+y')-(x+y),\qquad 0\le y'-y\le(x'+y')-(x+y).
\]
In particular the sum determines both coordinates: on the compact set
$\{x+y:(x,y)\in\mathsf C\}$, which is the support of the law of $S_{12}$,
there are nondecreasing $1$-Lipschitz functions $\mathsf Q_1,\mathsf Q_2$
with $(x,y)=(\mathsf Q_1(x+y),\mathsf Q_2(x+y))$ on $\mathsf C$. We extend
them to nondecreasing $1$-Lipschitz functions on $\R$, by linear
interpolation across the gaps of this compact set and by constants
outside its hull. Almost surely $R^1_{12}=\mathsf Q_1(S_{12})$ and
$R^2_{12}=\mathsf Q_2(S_{12})$. By exchangeability and a countable
intersection, the same holds for every off-diagonal pair of indices.

\proofstep{4}{Approximation by cascades.}
Let $F^{-1}$ be the function $F_Y^{-1}$ for the law $\zeta_S$ of
$S_{12}/2$, and let $\zeta_h$ be the law of $F^{-1}(\lceil hV\rceil/h)$.
It has finite support contained in the support of $\zeta_S$, and it
converges weakly to $\zeta_S$ as $h\to\infty$, since
$0\le\lceil hV\rceil/h-V<1/h$ almost surely and $F^{-1}$ is continuous at almost every point of
$(0,1)$. By Steps~1 and~2 and \Cref{I:lo:ext-GG}(b), the cascade
arrays with overlap laws $\zeta_h$, with levels $s^h_0<\cdots<s^h_k$
in $[0,1]$, converge in finite-dimensional distribution to
$(S_{\ell\ell'}/2)_{\ell\ne\ell'}$. Apply the maps
$s\mapsto(\mathsf Q_1(2s),\mathsf Q_2(2s))$ to their entries. The
resulting arrays are the cascade arrays with the paired levels
$(q_l,p_l)=(\mathsf Q_1(2s^h_l),\mathsf Q_2(2s^h_l))$, which are
nondecreasing in $l$ and lie in $[0,1]^2$, because $2s^h_l$ lies in the
support of the law of $S_{12}$. By continuity of $\mathsf Q_1$ and
$\mathsf Q_2$ they converge in finite-dimensional distribution to
$(\mathsf Q_1(S_{\ell\ell'}),\mathsf Q_2(S_{\ell\ell'}))_{\ell\ne\ell'}
=(R^1_{\ell\ell'},R^2_{\ell\ell'})_{\ell\ne\ell'}$. This proves~(ii).
\end{proof}

\section{Perturbations, continuity, and the precision identity}
\label{I:lo:perturbations}

The cavity computation needs three properties of the Gibbs measures,
which we obtain by adding a small perturbation to each Hamiltonian.
First, the Ghirlanda--Guerra identities~\eqref{I:lo:GG} for the spin and
response overlaps must hold in the limit, so that
\Cref{I:thm-external-overlap} applies. Second, the per-configuration
observables $b_N$ and $X_N(\sigma,\sigma)$ must concentrate, so that they
can be replaced by constants in the limit. Third, the perturbations must
be compatible with adding coordinates and rows. In this section we
define the perturbation and state its properties (\Cref{I:lo-perturb}), a
continuity lemma for the functionals that appear in the cavity
computation (\Cref{I:lo-cont}), and an identity for the mean precision
(\Cref{I:lo-precision}). We then explain how these lemmas are combined with
\Cref{I:thm-external-overlap}. The three lemmas are proved in
\Cref{I:sec:lower-technical}. Every assertion in this section concerns a
fixed number $n$ of added coordinates and a fixed cutoff $\Lambda$ for
their squared norm; removing the cutoff is a separate step.

\paragraph{The perturbation.}
Consider a $d$-dimensional system, $d\in\{N,N'\}$, with configurations
$\rho\in S_d$ and rows $g_a\in\R^d$ indexed by a finite set $\cA$ (in
the $N'$-dimensional system, $\cA=\{1,\dots,M\}$ for the Gibbs measure
$\langle\cdot\rangle_{N'}$, and $\cA$ also contains the $\pi$ added rows
when these are present), and write $x_a(\rho)=g_a\cdot\rho/\sqrt d$. The
perturbation has two parts.

\proofpart{Scalar part.} Put
\[
 \tau_1(x)=xU'(x)-U''(x),\qquad \tau_2(x)=U'(x)^2,\qquad
 \xi_d=d^{-1/4},
\]
and add $\xi_d\sum_{a\in\cA}(u_1\tau_1+u_2\tau_2)(x_a(\rho))$ to the
Hamiltonian, where $u_1,u_2\in[1,2]$ are parameters. Equivalently, the
activation $U$ is replaced by
\begin{equation}\label{I:lo:U-xi}
 U^\xi=U+\xi(u_1\tau_1+u_2\tau_2),\qquad \xi=\xi_d .
\end{equation}
By~\eqref{I:lo:class}, $\abs{\tau_i(x)}\le C_\tau(1+x^2)$ for a constant
$C_\tau$ depending only on $L$, and the first and second derivatives of
$\tau_i$ grow at most linearly. The derivative of the Hamiltonian in
$u_i$ is $\xi_d\sum_a\tau_i(x_a(\rho))$. For the reference fields these
sums are exactly
\begin{equation}\label{I:lo:tau-identities}
 \sum_{a\le M}\tau_2(S_a)=N'X_N(\sigma,\sigma),\qquad
 \sum_{a\le M}\tau_1(S_a)=NA_N-N'B_N=N(b_N-1)-nB_N,
\end{equation}
so concentration of these derivatives gives concentration of
$X_N(\sigma,\sigma)$ and $b_N$.

\proofpart{Gaussian part.} We first bound the response vectors without
changing them on a typical event. Fix a smooth function
$\psi_0:[0,\infty)\to(0,1]$ with $\psi_0=1$ on $[0,3/4]$,
$\psi_0(t)\le1/t$ for $t\ge1$, and $\psi_0(t)=1/t$ for $t\ge2$, and define
$\varpi(y)=\psi_0(\norm y)y$ on every Euclidean space. Then $\varpi$ equals
the identity on the ball of radius $3/4$, takes values in the closed unit
ball, and its first and second derivatives are bounded by a constant that
does not depend on the dimension. Put
\[
 \Psi_d(\rho)=\frac{(U'(x_a(\rho)))_{a\in\cA}}{\sqrt{C_Xd}},
\]
where $C_X$ is a constant depending only on $\alpha$ and $L$. We choose
$C_X$ so large that, on the event $\Omega_N$, the vector $\Psi_d(\rho)$
with $\cA=\{1,\dots,M\}$ has norm at most $1/\sqrt2$ for every $\rho\in
S_d$ in each of the three systems. We also require the same bound in the
$N'$-dimensional system when $\cA$ contains the $\pi$ added rows as well,
on the event
\[
 \Omega'_N=\Omega_N\cap\bigl\{\pi\le N,\ \norm{\widetilde\bG}_{\rm op}\le C_1\sqrt N\bigr\},
\]
where $\widetilde\bG$ is the $\pi\times N'$ matrix with rows $\tilde g_i$.
This is possible because
$\norm{\Psi_d(\rho)}^2\le2L^2(\#\cA+\sum_ax_a(\rho)^2)/(C_Xd)$
by~\eqref{I:lo:class}, on $\Omega_N$ the fields of the three systems
((a)--(c) of \Cref{I:lo:coords}, with the fields $S_a+\eta_a$ for the
$N$-dimensional system) satisfy $\sum_{a\le M}x_a(\rho)^2\le CN$, and the
fields of the added rows satisfy
$\sum_{i\le\pi}(\tilde g_i\cdot\rho)^2/N'\le\norm{\widetilde\bG}_{\rm op}^2$.
By \Cref{I:lo:opnorm} and the Poisson tail of $\pi$,
$\Prob(\Omega_N'^{\,c})\le C_n\e^{-N/2}$. Set
\[
 \widehat\Psi_d=\varpi\circ\Psi_d,\qquad
 \widehat X_d(\rho,\rho')=\widehat\Psi_d(\rho)\cdot\widehat\Psi_d(\rho'),
 \qquad R(\rho,\rho')=\frac{\rho\cdot\rho'}d .
\]
Since $1/\sqrt2<3/4$,
we have $\widehat\Psi_d=\Psi_d$ on $\Omega_N$ when $\cA=\{1,\dots,M\}$.
Hence, on $\Omega_N$, $\widehat X_d$ is the response overlap
$d^{-1}\sum_aU'(x_a(\rho))U'(x_a(\rho'))$ of the $d$-dimensional system
divided by $C_X$.

Enumerate the pairs $v=(v_1,v_2)$ of nonnegative rationals with
$v_1+v_2\le1$ as $v^{(1)},v^{(2)},\dots$, write $j(v)$ for the index of
$v$, and put $c_{v,m}=2^{-j(v)-m}$ for integers $m\ge1$. Let $h_{v,m}$
be independent (conditionally on the rows) centered Gaussian processes on
$S_d$ with covariance
\[
 Q_{v,m}(\rho,\rho')=\bigl(v_1R(\rho,\rho')+v_2\widehat X_d(\rho,\rho')\bigr)^m .
\]
These processes exist. Indeed, by the binomial theorem
\[
 Q_{v,m}=\sum_{i=0}^m\binom mi v_1^iv_2^{m-i}R^i\widehat X_d^{\,m-i},
\]
and $R(\rho,\rho')^i\widehat X_d(\rho,\rho')^{m-i}$ is the inner product
of the tensors
$(\rho/\sqrt d)^{\otimes i}\otimes\widehat\Psi_d(\rho)^{\otimes(m-i)}$
and
$(\rho'/\sqrt d)^{\otimes i}\otimes\widehat\Psi_d(\rho')^{\otimes(m-i)}$.
Hence
\begin{equation}\label{I:lo:tensor-field}
 \begin{split}
 h_{v,m}(\rho)&=\langle T_{v,m},F_{v,m}(\rho)\rangle,\\
 F_{v,m}(\rho)&=\Big(\tbinom mi^{1/2}v_1^{i/2}v_2^{(m-i)/2}
 (\rho/\sqrt d)^{\otimes i}\otimes\widehat\Psi_d(\rho)^{\otimes(m-i)}
 \Big)_{0\le i\le m},
 \end{split}
\end{equation}
where $T_{v,m}=(T_{v,m,i})_{0\le i\le m}$ is a family of independent
standard Gaussian tensors of the matching shapes, has covariance
$F_{v,m}(\rho)\cdot F_{v,m}(\rho')=Q_{v,m}(\rho,\rho')$. Every diagonal
covariance satisfies $\norm{F_{v,m}(\rho)}^2=Q_{v,m}(\rho,\rho)\le1$,
since $R(\rho,\rho)=1$, $\widehat X_d(\rho,\rho)\le1$ and $v_1+v_2\le1$.
With $s_d=d^{1/3}$ and parameters $u_{v,m}\in[1,2]$ we add
\[
 s_d\sum_{v,m}c_{v,m}u_{v,m}h_{v,m}(\rho)
\]
to the Hamiltonian. The series converges almost surely, uniformly in
$\rho$ (see~\eqref{I:eq:lo-tensor} below).
The Gaussian part is modeled on Panchenko's perturbation for the
multi-species Sherrington--Kirkpatrick model
\cite[(24)--(28)]{Panchenko2015}, which has weights of the same form
$2^{-j-m}$, parameters uniform on $[1,2]$, and a strength $N^{\gamma}$ with
$1/4<\gamma<1/2$ (here $s_d=d^{1/3}$). In \cite{Panchenko2015} the
covariance is a power of a weighted sum of the overlaps within the species. Here it is a power of a
weighted sum of the spin overlap and the overlap of the response vectors,
which the cutoff $\varpi$ keeps in the unit ball.

\proofpart{Parameters and the three systems.} The parameters $u_1,u_2$ and
$u_{v,m}$ are independent and uniform on $[1,2]$, and they take the same
values in the $N$-dimensional, the $N'$-dimensional, and the reference
system. The first two systems use the construction above with $d=N$ and
$d=N'$. The reference system uses the scalar part
$\xi_{N'}\sum_{a\le M}(u_1\tau_1+u_2\tau_2)(S_a(\sigma))$, and as its
Gaussian part it uses, by definition, the Gaussian part of the
$N'$-dimensional system with the rows $a\le M$, evaluated at
$\rho(\sigma,0)=(\sqrt{N'/N}\,\sigma,0)$. This common restriction is what
makes the comparison in \Cref{I:lo-perturb}(iv) possible. We have
$R(\rho(\sigma,0),\rho(\sigma',0))=R_N(\sigma,\sigma')$ and
$x_a(\rho(\sigma,0))=\sqrt{N'/N}\,S_a(\sigma)$. Thus the response vector
of the reference perturbation is built from $U'(\sqrt{N'/N}\,S_a)$ rather
than $U'(S_a)$. Since
$\abs{U'(\sqrt{N'/N}\,S)-U'(S)}\le L\abs S\,n/N$, the Cauchy--Schwarz
inequality shows that on $\Omega_N$
\begin{equation}\label{I:lo:reference-gram}
 \Bigl|\widehat X_{N'}\bigl(\rho(\sigma,0),\rho(\sigma',0)\bigr)
 -\frac{X_N(\sigma,\sigma')}{C_X}\Bigr|\le\frac{Cn}N
 \qquad(\sigma,\sigma'\in S_N).
\end{equation}
Finally, the reference system is tilted by $\exp(nB_N(\sigma)/2)$. We
write $\langle\cdot\rangle_{\rm ref}$ for the Gibbs measure of the
perturbed and tilted reference system. The tilt will cancel between the
two cavity terms in \Cref{I:lo:cavity-terms}.

\proofpart{Invariance.} The Gaussian tensors are invariant in law under
orthogonal transformations of their spin slots, and $\Psi_d(O\rho)$
computed with the rows $g_a$ equals $\Psi_d(\rho)$ computed with the rows
$O^{\mathsf T}g_a$. Since the rows are standard Gaussian vectors, the
perturbed $N'$-dimensional system is invariant in law under a
simultaneous orthogonal transformation of the configurations and of the
rows. In particular, for every orthogonal $O$ of $\R^{N'}$ and every
bounded measurable $F$,
\begin{equation}\label{I:lo:invariance}
 \E\langle F(O\rho^1,\dots,O\rho^r)\rangle_{N'}
 =\E\langle F(\rho^1,\dots,\rho^r)\rangle_{N'} .
\end{equation}

\paragraph{Properties of the perturbation.}
For a system with Gibbs measure $\langle\cdot\rangle$ and a Gaussian
component with covariance $Q=Q_{v,m}$, write
$Q_{\ell\ell'}=Q(\rho^\ell,\rho^{\ell'})$. For a bounded measurable
function $f$ of the arrays $(R(\rho^\ell,\rho^{\ell'}),\widehat
X_d(\rho^\ell,\rho^{\ell'}))_{\ell,\ell'\le r}$ of $r$ replicas, the defect
in the identity~\eqref{I:lo:GG} is $\abs{\mathfrak D_r(f,Q)}$, where
$\mathfrak D_r$ is the discrepancy~\eqref{I:lo:GG-approx-defect} of the
pair $(R,\widehat X_d)$ with $(v_1,v_2)=v$; its terms
$Q(R^1_{\ell\ell'},R^2_{\ell\ell'})$ are then the values $Q_{\ell\ell'}$. For
the reference system the arrays are those of the points
$\rho(\sigma^\ell,0)$.

\begin{lemma}\label{I:lo-perturb}
Fix $n$ and $\Lambda$. In the following statements $o(1)$ denotes a
quantity that tends to zero as $N\to\infty$, uniformly in the
perturbation parameters and in $M\in W_N$, except where a statement
specifies otherwise: in~(ii) the defects tend to zero after averaging over
the parameters, and in~(iii) uniformly on the sets $\mathcal G_N(M)$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For the $N$-dimensional system with $M\sim\mathrm{Poi}(\alpha N)$
 rows, the perturbation changes the expected log partition function by
 $o(N)$.
\item For the reference system let $A_i(\sigma)=N'^{-1}\sum_{a\le
 M}\tau_i(S_a(\sigma))$, $i=1,2$. After averaging over the perturbation
 parameters, $\E\langle\abs{A_i-\E\langle A_i\rangle_{\rm
 ref}}\rangle_{\rm ref}\to0$. By~\eqref{I:lo:tau-identities}, the
 observables $b_N$ and $X_N(\sigma,\sigma)$ therefore concentrate under
 $\langle\cdot\rangle_{\rm ref}$ about their expectations, and so does the
 diagonal entry $\widehat X_{N'}(\rho(\sigma,0),\rho(\sigma,0))$ of its
 perturbation.
\item There are sets $\mathcal G_N=\mathcal G_N(M)$ of perturbation
 parameters with $\inf_{M\in W_N}\Prob(\mathcal G_N(M))\to1$ such that
 \[
 \sup_{M\in W_N}\ \sup_{\mathcal G_N(M)}\ \sup_{\norm f_\infty\le1}
 \abs{\mathfrak D_r(f,Q_{v,m})}\to0
 \]
 for the reference system and every fixed $r$ and $(v,m)$, and for the
 $N'$-dimensional system with the Gibbs measure
 $\langle\cdot\rangle_{N'}$ and every fixed $r$ and $(v,m)$ with $v_2=0$,
 and such that the concentration defects of~(ii), without the average
 over the parameters, also tend to zero uniformly on $\mathcal G_N(M)$
 and in $M\in W_N$. The sets $\mathcal G_N(M)$ do not depend on $\Lambda$.
\item \emph{Comparison with the reference perturbation.} (a) In the
 partition function of the $N'$-dimensional system with $M$ rows,
 restricted to $\varepsilon\in\mathbb B_\Lambda$, replacing the Gaussian
 part of the perturbation at $\rho(\sigma,\varepsilon)$ by its value at
 $\rho(\sigma,0)$ changes the expected logarithm by $o(1)$, and changes
 the Gibbs expectations of bounded measurable functions of finitely many
 spin overlaps and cavity coordinates by $o(1)$ times their supremum
 norm. (b) In the representation of the $N$-dimensional system through
 the fields $S_a+\eta_a$ of~\eqref{I:lo:N-fields}, replacing its Gaussian
 perturbation by that of the reference system, and the strengths
 $s_N,\xi_N$ by $s_{N'},\xi_{N'}$, changes the expected log partition
 function by $o(1)$.
\item \emph{Rows.} Adding the $\pi$ further rows to the $N'$-dimensional
 system, including the corresponding change of its perturbation,
 increases the expected log partition function by at least
 \[
 \E\log\Big\langle\exp\Big\{\sum_{i\le\pi}U(y_i(\rho))\Big\}\Big\rangle_{N'}
 -o(1),
 \]
 where $y_i(\rho)=\tilde g_i\cdot\rho/\sqrt{N'}$ are the fields of the
 added rows. Moreover, for $N\ge N_0(n)$ the difference between the
 expected log partition functions of the $N'$-dimensional system with
 $M+\pi$ rows and of the $N$-dimensional system with $M$ rows is at least
 $-C_n$, uniformly in the perturbation parameters and in $M\in W_N$, and
 for every $N$ and every number $M$ of rows it is at most $C_n(N+M)$ in
 absolute value.
\end{enumerate}
\end{lemma}

The second lemma provides continuity of the quantities in the cavity
computation under convergence of overlap arrays. We apply it both to the
Gibbs measures of \Cref{I:lo:cavity-terms} and to finite Ruelle
probability cascades, so we state it for a random probability measure
$\mathfrak G$ on a measurable space $\mathsf E$. We write
$\langle\cdot\rangle$ for the average over independent samples
$\rho^1,\rho^2,\dots$ from $\mathfrak G$
(replicas) and $\E\langle\cdot\rangle$ for the expectation over
$\mathfrak G$ and the replicas. Let $R$ and $X$ be random positive
semidefinite kernels on $\mathsf E$ with $R(\rho,\rho)=1$, let $\mathsf b$
be a random function on $\mathsf E$, and let $z:\mathsf E\to\R^n$ and
$y,y_1,y_2,\dots:\mathsf E\to\R$ be random fields, all defined on one
probability space with $\mathfrak G$ and jointly measurable. For $r$
replicas write
$\mathbf A_r=(R(\rho^\ell,\rho^{\ell'}),X(\rho^\ell,\rho^{\ell'}),
\mathsf b(\rho^\ell))_{\ell,\ell'\le r}$ for their arrays. For such an
array $\mathbf a$ let $\mathsf N_{\mathbf a}$ be the centered Gaussian law of vectors
$(z^\ell,y^\ell,y^\ell_1,y^\ell_2,\dots)_{\ell\le r}$ under which the
families $z,y,y_1,y_2,\dots$ are independent and
\[
 \E z^\ell_iz^{\ell'}_j=\delta_{ij}X_{\ell\ell'},\qquad
 \E y^\ell y^{\ell'}=nR_{\ell\ell'}X_{\ell\ell'},\qquad
 \E y^\ell_iy^{\ell'}_i=R_{\ell\ell'};
\]
these matrices are positive semidefinite by the Schur product theorem. We
assume:
\begin{enumerate}[label=\textup{(G)},ref=\textup{(G)}]
\item\label{I:lo:G} For every $r$ and every bounded measurable function
 $\Phi$ of $\mathbf A_r$ and of the values at $\rho^1,\dots,\rho^r$ of
 $z$, $y$, and finitely many $y_i$,
 $\E\langle\Phi\rangle=\E\langle\bar\Phi(\mathbf A_r)\rangle$, where
 $\bar\Phi(\mathbf a)$ is the integral of $\Phi(\mathbf a,\cdot)$ against $\mathsf N_{\mathbf a}$.
\end{enumerate}
This holds, for instance, if $\mathsf E=S_d$ and, conditionally on
$(\mathfrak G,R,X,\mathsf b)$, the fields are independent centered
Gaussian processes with covariances $\delta_{ij}X$, $nRX$, and $R$, and are
independent of the replicas. This is the situation in
\Cref{I:lo:cavity-terms}. The \emph{numerator}, or cavity partition function on
$\mathbb B_\Lambda$, and the \emph{denominator} are
\[
 \mathcal N_\Lambda=\Big\langle\int_{\mathbb B_\Lambda}\nu_n(\dd\varepsilon)
 \e^{\varepsilon\cdot z(\rho)-(\norm\varepsilon^2-n)(\mathsf b(\rho)-1)/2}
 \Big\rangle,\qquad
 \mathcal D=\langle\e^{y(\rho)}\rangle,
\]
and the \emph{cavity measure} is the random probability measure on
$\mathsf E\times\mathbb B_\Lambda$ with density proportional to the
integrand of $\mathcal N_\Lambda$ with respect to
$\mathfrak G\otimes\nu_n$.

\begin{lemma}\label{I:lo-cont}
Consider a sequence of such random measures satisfying~\ref{I:lo:G} for
which, for every $c>0$, the quantities
\[
 \E\bigl\langle\exp\bigl(cX(\rho,\rho)+c\abs{\mathsf b(\rho)}\bigr)
 \bigr\rangle
\]
are bounded along the sequence from some index on, and suppose that the
finite-dimensional distributions of the arrays converge. Then the following quantities
converge, and their limits depend only on the limiting law of the arrays:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\E\log\mathcal N_\Lambda$ and $\E\log\mathcal D$;
\item expectations under the cavity measure of bounded continuous
 functions of the arrays and the cavity coordinates of finitely many
 replicas;
\item the expected logarithmic increment
 $\E\log\langle\exp\{\sum_{i\le\pi}U(y_i(\rho))\}\rangle$, for
 $\pi\sim\mathrm{Poi}(\alpha n)$ independent of the other variables,
 whenever $U$ is continuous and satisfies~\eqref{I:lo:quadratic}.
\end{enumerate}
In particular, if $\E\langle\abs{\mathsf b-\bar b_N}\rangle\to0$ for constants
$\bar b_N\to b_\infty$, then $\mathsf b$ may be replaced by the constant
$b_\infty$ in these limits.
\end{lemma}

\Cref{I:lo-cont} is the analogue for the perceptron of the continuity of the
cavity functionals in the law of the overlap array, proved for mixed
$p$-spin models in \cite[Lemma~3]{Panchenko2014Parisi} and for spherical
models in \cite{Chen2013}. The difference is that the functionals
here also depend on the response overlap and on the precision $\mathsf b$,
and that part~(iii) treats the row term, whose activation may be unbounded
below.

The third lemma is an identity for the mean of $b_N$ under the reference
system, obtained by Gaussian integration by parts in the rows $g_a$; it
turns $S_aU'(S_a)$ into $U''(S_a)+U'(S_a)^2$ minus a two-replica term.
In the limit it shows that the smallest precision of the Gaussian
integral over the added coordinates is at least one (Step~3 of
\Cref{I:lo:proof}).

\begin{lemma}\label{I:lo-precision}
Fix $n$. For two replicas $\sigma^1,\sigma^2$ of the reference system,
uniformly in the perturbation parameters and in $M\in W_N$,
\[
 \E\langle b_N\rangle_{\rm ref}
 =1+\E\langle X_N(\sigma,\sigma)\rangle_{\rm ref}
 -\E\bigl\langle R_N(\sigma^1,\sigma^2)X_N(\sigma^1,\sigma^2)
 \bigr\rangle_{\rm ref}+o(1).
\]
\end{lemma}

\paragraph{Finite cascades as random measures.}
\Cref{I:lo-cont} is also applied to finite Ruelle probability cascades carrying
prescribed diagonal values. Take a cascade as in
\Cref{I:sec-overlap-input}, with depth $k$, weights $(v_\beta)$, and paired
levels $0\le q_0\le\cdots\le q_k\le1$ and $0\le p_0\le\cdots\le p_k$, and
let $\bar p\ge p_k$ and $\bar b\in\R$. Independently of $(v_\beta)$, let
$Y^p$, $Y^c$, and $Y^{q,1},Y^{q,2},\dots$ be independent Gaussian cascade
fields (\Cref{I:up:gaussian-sec}), with values in $\R^n$, $\R$, and
$\R$, and with levels $p$, $c=(nq_lp_l)_{l\le k}$, and $q$, respectively;
the levels $c_l$ are nonnegative and nondecreasing. The \emph{cascade
realization} with diagonal values $(1,\bar p,\bar b)$ is the random
measure
$\mathfrak G=\sum_\beta v_\beta\,\delta_\beta\otimes\nu_n\otimes\nu_1
\otimes\nu_1^{\otimes\N}$ on
$\mathsf E=\N_*^k\times\R^n\times\R\times\R^{\N}$, with $\mathsf b\equiv
\bar b$, with kernels $R$ and $X$ equal to $q_{\beta\wedge\beta'}$ and
$p_{\beta\wedge\beta'}$ at distinct points with leaves $\beta,\beta'$ and
to $1$ and $\bar p$ at equal points, and with the fields
\[
 z(\rho)=Y^p_\beta+\sqrt{\bar p-p_k}\,x,\qquad
 y(\rho)=Y^c_\beta+\sqrt{n(\bar p-q_kp_k)}\,x',\qquad
 y_i(\rho)=Y^{q,i}_\beta+\sqrt{1-q_k}\,x''_i
\]
at $\rho=(\beta,x,x',x'')$. The within-state coordinates $x,x',x''$
carry the nonnegative differences between the diagonal values and the
top levels. Two independent samples from $\mathfrak G$ are distinct
points almost surely, so the arrays of the replicas are cascade
arrays with paired levels $(q_l,p_l)$ off the diagonal, with diagonal
values $1$, $\bar p$, and $\bar b$. Given the cascade weights and the
leaves of the replicas, the values of the fields at the replicas are
centered Gaussian with the covariances in~\ref{I:lo:G}, because the
cascade fields are independent of the weights and the within-state
coordinates are independent standard Gaussian. This gives~\ref{I:lo:G},
and the moment condition of \Cref{I:lo-cont} holds because $X(\rho,\rho)=\bar p$
and $\mathsf b=\bar b$ are constant.

\paragraph{How the lemmas are combined with the overlap theorem.}
Fix $M\in W_N$ and parameters in the set $\mathcal G_N(M)$ of
\Cref{I:lo-perturb}(iii) (in \Cref{I:lo:proof}, $M=M_N$ depends on $N$), and
pass to a subsequence along which the finite-dimensional distributions
of the arrays $(R_N,X_N,b_N)$ under $\E\langle\cdot\rangle_{\rm ref}$
converge; they are tight by~\eqref{I:lo:observable-bounds}
and~\eqref{I:lo:expmoments}. The reference system satisfies~\ref{I:lo:G} with
$\mathfrak G=\langle\cdot\rangle_{\rm ref}$, $R=R_N$, $X=X_N$, and
$\mathsf b=b_N$, for fields that are, conditionally on the disorder,
independent Gaussian processes with the covariances in~\ref{I:lo:G}; for
instance
\begin{align*}
 z_i(\sigma)&=\sum_{a\le M}\frac{U'(S_a(\sigma))}{\sqrt{N'}}\,\mathsf g_{ai},\qquad
 y(\sigma)=\sqrt n\sum_{a\le M}\sum_{i\le N}
 \frac{\sigma_iU'(S_a(\sigma))}{\sqrt{NN'}}\,\mathsf g'_{ai},\\
 y_j(\sigma)&=\sum_{i\le N}\frac{\sigma_i}{\sqrt N}\,\mathsf g''_{ji},
\end{align*}
with independent standard Gaussian variables $\mathsf g_{ai},\mathsf
g'_{ai},\mathsf g''_{ji}$, independent of the reference system.
By~\eqref{I:lo:expmoments}, it satisfies the moment condition of
\Cref{I:lo-cont}. We apply \Cref{I:thm-external-overlap} to the Gram pairs
generated by $\sigma/\sqrt N$ and $\widehat\Psi_{N'}(\rho(\sigma,0))$.
Their limiting arrays have $R^1=R$ and $R^2=X/C_X$, where $(R,X)$ is the
limit of $(R_N,X_N)$, for three reasons.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Both feature vectors lie in unit balls, and on $\Omega_N$ the
 response Gram array differs from $X_N/C_X$ by $O(n/N)$,
 by~\eqref{I:lo:reference-gram}; moreover $\Prob(\Omega_N^c)\to0$.
\item The diagonals concentrate by \Cref{I:lo-perturb}(ii)--(iii), so the
 limiting diagonal values are $1$ and $p_\infty/C_X$, where
 \[
 p_\infty=\lim\E\langle X_N(\sigma,\sigma)\rangle_{\rm ref}
 \]
 along a further subsequence.
\item \Cref{I:lo-perturb}(iii) gives vanishing discrepancies
 $\mathfrak D^N_r(f,Q)$ of~\eqref{I:lo:GG-approx-defect}, uniformly over
 bounded tests, for each fixed number of replicas and each $Q=Q_{v,m}$,
 that is, for $v_1+v_2\le1$. Homogeneity of degree $m$ extends the
 conclusion to every
 nonnegative rational pair $(v_1,v_2)$, so~\eqref{I:lo:GG-approx} holds.
\end{enumerate}
By \Cref{I:thm-external-overlap}(ii), after multiplying the second levels
of its approximating cascades by $C_X$, the off-diagonal limit of
$(R_N,X_N)$ is a limit in finite-dimensional distribution of Ruelle
probability cascade arrays with paired nondecreasing levels $(q_l,p_l)$. The
observable $b_N$ concentrates about $\E\langle b_N\rangle_{\rm ref}$,
which converges along a further subsequence to a constant $b_\infty$; by
the last assertion of \Cref{I:lo-cont}, $b_N$ may be replaced by
$b_\infty$ in all limits.

In the limit, $0\le R_{12}\le1$ and $0\le X_{12}\le p_\infty$ almost
surely. Nonnegativity is \Cref{I:thm-external-overlap}(i), and
$R_N\le1$. For the last bound, the Cauchy--Schwarz inequality gives
$X_N(\sigma^1,\sigma^2)\le(X_N(\sigma^1,\sigma^1)+X_N(\sigma^2,\sigma^2))/2$,
so
$\E\langle(X_N(\sigma^1,\sigma^2)-p_\infty)_+\rangle_{\rm ref}\le
\E\langle\abs{X_N(\sigma,\sigma)-p_\infty}\rangle_{\rm ref}\to0$, and the
left side converges to the corresponding expectation in the limit by
uniform integrability. Projecting the levels of the approximating
cascades onto $[0,1]\times[0,p_\infty]$, which is monotone, continuous,
and the identity on the values of the limiting arrays, we may assume
$0\le q_l\le1$ and $0\le p_l\le p_\infty$. The cascade realizations of
these cascades with diagonal values $(1,p_\infty,b_\infty)$ then have
arrays converging to the limiting arrays of $(R_N,X_N,b_N)$. We apply
\Cref{I:lo-cont} to the sequence that alternates the reference systems
along our subsequence (with $b_N$ replaced by $b_\infty$) and these
cascade realizations, whose arrays converge to the same limit. We conclude
that the limits along our subsequence of the quantities in
\Cref{I:lo-cont}(i)--(ii) for the reference system are the limits of their
values on the cascade realizations.

For the spin overlaps of the $N'$-dimensional system we apply
\Cref{I:thm-external-overlap} to the Gram pairs generated by
$\rho/\sqrt{N'}$ and the zero vector. Then every $Q$ in its hypothesis is
$(v_1x)^m=v_1^mx^m$, so the hypothesis reduces to the defects with
$v=(1,0)$ of \Cref{I:lo-perturb}(iii). By parts~(i)--(ii) of the theorem,
the limiting spin overlap array is a limit in finite-dimensional
distribution of Ruelle probability cascade arrays with nondecreasing levels in
$[0,1]$, and the overlap laws of these cascades converge to the limiting
overlap law $\tilde\zeta$ of the $N'$-dimensional system.

\section{The two cavity terms}\label{I:lo:cavity-terms}

We now compute the increment of the expected log partition function from
dimension $N$ to dimension $N'$ at fixed perturbation parameters and a
fixed number $M\in W_N$ of rows. Write $\log Z_{N'}^{M+\pi}$,
$\log Z_{N'}^{M}$, and $\log Z_N^{M}$ for the log partition functions of
the perturbed $N'$-dimensional system with all $M+\pi$ rows, of the same
system with its first $M$ rows only, and of the perturbed $N$-dimensional
system. The increment splits as
\begin{equation}\label{I:lo:split}
 \E\log Z_{N'}^{M+\pi}-\E\log Z_N^{M}
 =\underbrace{\bigl(\E\log Z_{N'}^{M+\pi}-\E\log Z_{N'}^{M}\bigr)}_{\text{row term}}
 +\underbrace{\bigl(\E\log Z_{N'}^{M}-\E\log Z_N^{M}\bigr)}_{\text{coordinate term}} .
\end{equation}

\paragraph{The row term.}
By \Cref{I:lo-perturb}(v), the row term is at least
$\E\log\langle\exp\{\sum_{i\le\pi}U(y_i(\rho))\}\rangle_{N'}-o(1)$, where
the fields $y_i$ of the added rows are centered Gaussian with covariance
$\rho\cdot\rho'/N'$ and are independent of $\langle\cdot\rangle_{N'}$.
Thus $\langle\cdot\rangle_{N'}$, with $R(\rho,\rho')=\rho\cdot\rho'/N'$,
$X\equiv0$, $\mathsf b\equiv0$, and the fields $y_i$ of the added rows,
satisfies~\ref{I:lo:G} and the moment condition of \Cref{I:lo-cont}.
By \Cref{I:lo-cont}(iii), which applies by~\eqref{I:lo:quadratic}, the limit
of this quantity along a subsequence along which the spin overlap array
converges depends only on the limiting law of that array. For parameters
in $\mathcal G_N(M)$ this array is a limit of Ruelle probability cascade
arrays with nondecreasing levels in $[0,1]$ whose overlap laws $\zeta_h$
converge to the limiting overlap law $\tilde\zeta$
(\Cref{I:lo:perturbations}). Consider the $h$-th of these cascades, with
levels $0\le q_0\le\cdots\le q_k\le1$ (we drop the index $h$ from its
levels and masses), and its cascade realization with diagonal
values $(1,0,0)$ and $p\equiv0$. Given $\pi$, the fields
$y_i(\rho)=Y^{q,i}_\beta+\sqrt{1-q_k}\,x''_i$ of different rows are
independent, so
\[
 \Big\langle\exp\Big\{\sum_{i\le\pi}U(y_i(\rho))\Big\}\Big\rangle
 =\sum_\beta v_\beta\prod_{i\le\pi}
 \E\bigl[\e^{U(Y^{q,i}_\beta+\sqrt{1-q_k}\,G)}\bigm|Y^{q,i}\bigr].
\]
Apply \Cref{I:up-cascade} with the marks $(e^{(i)}_\nu)_{i\le\pi}$, where
$e^{(i)}_\nu$ are the Gaussian increments of $Y^{q,i}$ at the node $\nu$
(with variance $q_0$ at the root and $q_l-q_{l-1}$ at depth $l$), and
with the leaf function $\sum_{i\le\pi}\cT_{1,1-q_k}U(Y^{q,i}_\beta)$. The
leaf function is bounded above and at least $-C\sum_i(1+(Y^{q,i}_\beta)^2)$
by~\eqref{I:lo:quadratic} and~\eqref{I:pf:quadlower}, so all quantities
in~\eqref{I:up-recursion} are finite. Since the marks of different rows are
independent and the leaf function is a sum over the rows, the
recursion~\eqref{I:up-recursion} factorizes over the rows. For one row, its
steps are $\cT_{\theta_l,q_l-q_{l-1}}$ at depth $l$, and the average over
the root mark is $\cT_{0,q_0}$. By~\eqref{I:up-stableidentity} and the
recursion~\eqref{I:pf:recursion}, the expected logarithm of the display
equals
\[
 \pi\,\bigl[\cT_{0,q_0}\cT_{\theta_1,q_1-q_0}\cdots\cT_{\theta_k,q_k-q_{k-1}}
 \cT_{1,1-q_k}U\bigr](0)=\pi\,u_{\zeta_h}(0,0;U),
\]
where $\zeta_h=\sum_lw_l\delta_{q_l}$ is the overlap law of the
cascade, a probability measure on $[0,1]$ whose distribution function
equals $0$ on $[0,q_0)$ and $\theta_{l+1}$ on $[q_l,q_{l+1})$ for $0\le
l\le k$, with $q_{k+1}=1$ (some of these intervals may be empty); its
steps are exactly the operators in the display. Averaging over
$\pi\sim\mathrm{Poi}(\alpha n)$ gives $\alpha n\,u_{\zeta_h}(0,0;U)$. As
$h\to\infty$, these values converge, by \Cref{I:lo-cont}(iii) applied to
the sequence that alternates the $N'$-dimensional systems and the cascade
realizations, to the limit of the lower bound for the row term. Moreover
$u_{\zeta_h}(0,0;U)\to u_{\tilde\zeta}(0,0;U)$ by \Cref{I:lo-phi-cont},
since the laws $\zeta_h$ converge weakly on $[0,1]$ and hence in the
Wasserstein distance. Thus, along the subsequences used below,
\begin{equation}\label{I:lo:row-term}
 \liminf_N\,(\text{row term})\ge\alpha n\,u_{\tilde\zeta}(0,0;U).
\end{equation}
In \Cref{I:lo:proof} we show that $\tilde\zeta$ equals the limiting
overlap law $\zeta$ of the reference system.

\paragraph{Reduction of the coordinate term to the reference system.}
By~\eqref{I:lo-density} and~\eqref{I:lo:D-fields}, $Z_{N'}^M$ is an integral
over $(\sigma,\varepsilon)$ against
$\mu_N(\dd\sigma)f_{N,n}(\varepsilon)\dd\varepsilon$. Restricting
$\varepsilon$ to the ball $\mathbb B_\Lambda$ decreases it, so the
coordinate term is bounded below by the same expression with $Z_{N'}^M$
replaced by its restriction to $\mathbb B_\Lambda$. By
\Cref{I:lo-perturb}(iv)(a) we may replace the Gaussian part of the
perturbation at $\rho(\sigma,\varepsilon)$ by its value at
$\rho(\sigma,0)$, at a cost $o(1)$. After this replacement the Gaussian
part depends only on $\sigma$. We add and subtract the activation terms
$\sum_aU^\xi(S_a)$ at the reference fields, with $\xi=\xi_{N'}$, which
include the scalar part, and factor out the partition function of the
tilted reference system. Similarly, by
\Cref{I:lo-perturb}(iv)(b) the $N$-dimensional system may be written, at a
cost $o(1)$, with the fields $S_a+\eta_a$ of~\eqref{I:lo:N-fields}, the
reference perturbation, and the strength $\xi_{N'}$. Since the reference
partition function is common to both terms, it cancels, and the
coordinate term is at least
\begin{multline}\label{I:lo:before-interpolation}
 \E\log\Big\langle\int_{\mathbb B_\Lambda}f_{N,n}(\varepsilon)
 \e^{\sum_a[U^\xi(\chi(\varepsilon)S_a+w_a(\varepsilon))-U^\xi(S_a)]}
 \dd\varepsilon\;\e^{-nB_N/2}\Big\rangle_{\rm ref}\\
 -\E\log\Big\langle\e^{\sum_a[U^\xi(S_a+\eta_a)-U^\xi(S_a)]}
 \e^{-nB_N/2}\Big\rangle_{\rm ref}-o(1).
\end{multline}
The factors $\e^{-nB_N/2}$ undo the tilt of $\langle\cdot\rangle_{\rm
ref}$; they appear in both terms. Here $S_a=S_a(\sigma)$,
$B_N=B_N(\sigma)$, and $\langle\cdot\rangle_{\rm ref}$ acts on $\sigma$.

\paragraph{Gaussian interpolation for the numerator.}
We replace the activation increment in the first term
of~\eqref{I:lo:before-interpolation} by a Gaussian field. Let
$z(\sigma)=(z_1(\sigma),\dots,z_n(\sigma))$ be, conditionally on the
disorder, a centered Gaussian process with
$\E z_i(\sigma)z_j(\sigma')=\delta_{ij}X_N(\sigma,\sigma')$, independent
of everything else (for instance the process $z$ of
\Cref{I:lo:perturbations}). For $0\le t\le1$ put
$S_a^t=\chi(\varepsilon)S_a+\sqrt t\,w_a(\varepsilon)$ and
\[
 \Delta_t=\sum_a\bigl[U^\xi(S_a^t)-U^\xi(S_a)\bigr]
 +\sqrt{1-t}\,\varepsilon\cdot z(\sigma)
 +(1-t)\frac{\norm\varepsilon^2}{2}B_N(\sigma),
\]
and let $\varphi(t)$ be the first term of~\eqref{I:lo:before-interpolation}
with the exponent replaced by $\Delta_t$; thus $\varphi(1)$ is that term.
Write $\langle\cdot\rangle_t$ for the associated Gibbs measure on
$S_N\times\mathbb B_\Lambda$. We first discuss the terms produced by the
unperturbed activation $U$ and then the terms that carry a factor $\xi$
or $\xi^2$.

The field $w_a(\varepsilon)$ is centered Gaussian with
$\E w_a(\varepsilon)w_a(\varepsilon')=\varepsilon\cdot\varepsilon'/N'$,
independently over $a$, and it is independent of the reference system.
Gaussian integration by parts in the fresh columns $g'_a$ produces the
diagonal terms $\norm\varepsilon^2(U''+U'^2)(S_a^t)$ (the $U''$ part from
differentiating $U'$, the $U'^2$ part from differentiating the Gibbs
density of the same replica) and a two-replica term. Integration by parts
in $z$ produces the $U'^2$ part and the two-replica term at the reference
fields $S_a$, with the opposite sign, and the derivative of the explicit
term $(1-t)\norm\varepsilon^2B_N/2$ supplies the $U''$ part at the
reference fields, also with the opposite sign. The result, for the
activation $U$, is
\begin{equation}\label{I:lo:interp-derivative}
\begin{aligned}
 \varphi'(t)={}&\frac1{2N'}\sum_a\E\bigl\langle\norm\varepsilon^2
 \bigl[(U''+U'^2)(S_a^t)-(U''+U'^2)(S_a)\bigr]\bigr\rangle_t\\
 &-\frac1{2N'}\sum_a\E\bigl\langle(\varepsilon^1\cdot\varepsilon^2)
 \bigl[U'(S_a^{t,1})U'(S_a^{t,2})-U'(S_a^1)U'(S_a^2)\bigr]\bigr\rangle_t ,
\end{aligned}
\end{equation}
where the superscripts $1,2$ refer to two replicas
$(\sigma^1,\varepsilon^1)$, $(\sigma^2,\varepsilon^2)$. The first line
collects the diagonal contributions and the second the two-replica
covariance contributions.

We bound~\eqref{I:lo:interp-derivative} on $\Omega_N$. Uniformly on
$S_N\times\mathbb B_\Lambda$,
\[
 \sum_aS_a^2\le CN,\qquad \sum_a\abs{S_a^t-S_a}^2\le C_{n,\Lambda}.
\]
The second bound follows from $S_a^t-S_a=(\chi(\varepsilon)-1)S_a+\sqrt
t\,w_a(\varepsilon)$, from $\chi(\varepsilon)-1=O_{n,\Lambda}(N^{-1})$, and
from $\sum_aw_a(\varepsilon)^2\le\norm{\bG'}_{\rm op}^2\norm\varepsilon^2/N'
\le C\norm\varepsilon^2$. Since $\abs{U'}$ grows at most linearly and
$U'',U'''$ are bounded, the function $\omega_U=U''+U'^2$ satisfies
$\abs{\omega_U(x)-\omega_U(x')}\le C(1+\abs x+\abs{x-x'})\abs{x-x'}$, and
the Cauchy--Schwarz inequality gives
\begin{align*}
 \frac1{N'}\sum_a\abs{\omega_U(S_a^t)-\omega_U(S_a)}
 &\le\frac C{N'}\Big(\sum_a(1+\abs{S_a}+\abs{S_a^t-S_a})^2\Big)^{1/2}
 \Big(\sum_a\abs{S_a^t-S_a}^2\Big)^{1/2}\\
 &\le C_{n,\Lambda}N^{-1/2}.
\end{align*}
The product difference in the second line obeys the same estimate, after
writing it as $[U'(S_a^{t,1})-U'(S_a^1)]U'(S_a^{t,2})+U'(S_a^1)
[U'(S_a^{t,2})-U'(S_a^2)]$. Since $\norm\varepsilon^2\le\Lambda n$ and
$\abs{\varepsilon^1\cdot\varepsilon^2}\le\Lambda n$ on $\mathbb
B_\Lambda$, the right side of~\eqref{I:lo:interp-derivative} is
$O_{n,\Lambda}(N^{-1/2})$ on $\Omega_N$. On $\Omega_N^c$ the integrand is
bounded by a polynomial in the operator norms, whose moments are bounded,
so its contribution is at most $C_{n,\Lambda}\Prob(\Omega_N^c)^{1/2}$.

The terms carrying $\xi$ or $\xi^2$ arise because the interpolation uses
the activation $U^\xi$ of~\eqref{I:lo:U-xi} while $B_N$ and $X_N$ are defined with
$U$. In~\eqref{I:lo:interp-derivative} they replace $\omega_U(S_a^t)$ by
$\omega_{U^\xi}(S_a^t)$ and $U'(S_a^{t,1})U'(S_a^{t,2})$ by
$(U^\xi)'(S_a^{t,1})(U^\xi)'(S_a^{t,2})$. By~\eqref{I:lo:class} the first and
second derivatives of $\tau_1$ and $\tau_2$ grow at most linearly, and the
first derivatives of $U$ as well; hence
$\abs{\omega_{U^\xi}(x)-\omega_U(x)}\le C(\xi+\xi^2)(1+x^2)$ and
$\abs{(U^\xi)'(x)(U^\xi)'(x')-U'(x)U'(x')}\le C(\xi+\xi^2)(1+x^2+x'^2)$.
Since $N'^{-1}\sum_a(1+(S_a^t)^2)\le C$ on $\Omega_N$, these terms
contribute $O_{n,\Lambda}(\xi_{N'}+\xi_{N'}^2)=o(1)$ on $\Omega_N$; this is
sufficient, although it is weaker than the rate $N^{-1/2}$ available for
the activation $U$.

We conclude that $\varphi(1)-\varphi(0)=o(1)$ for fixed $n$ and $\Lambda$.
The same holds for Gibbs expectations: differentiating
$\E\langle F\rangle_t$ for a bounded measurable function $F$ of the spin
overlaps and cavity coordinates of $r$ replicas, which does not depend on
the fresh Gaussian variables, inserts at most $r+2$ replicas and the same
covariance differences, so $\abs{\partial_t\E\langle F\rangle_t}\le
C_{r,n,\Lambda}\norm F_\infty(N^{-1/2}+\xi_{N'}+\xi_{N'}^2)$ on $\Omega_N$,
up to a contribution $C_{r,n,\Lambda}\norm F_\infty\Prob(\Omega_N^c)^{1/2}$.

\paragraph{The numerator at $t=0$.}
By Taylor's formula and~\eqref{I:lo:density-expansion}, uniformly on
$\mathbb B_\Lambda$ and on $\Omega_N$,
\[
 \begin{split}
 \sum_a\bigl[U(\chi(\varepsilon)S_a)-U(S_a)\bigr]
 &=(\chi(\varepsilon)-1)\sum_aS_aU'(S_a)+O\Big((\chi(\varepsilon)-1)^2
 \sum_aS_a^2\Big)\\
 &=\frac{n-\norm\varepsilon^2}{2}A_N+O_{n,\Lambda}(N^{-1}),
 \end{split}
\]
and the corresponding terms carrying $\xi$ are $O_{n,\Lambda}(\xi_{N'})$.
Adding $\norm\varepsilon^2B_N/2$ and using $b_N-1=A_N-B_N$, the exponent
$\Delta_0$ equals
\[
 \varepsilon\cdot z(\sigma)-\frac{\norm\varepsilon^2-n}{2}\,(b_N-1)
 +\frac n2B_N+o(1).
\]
The term $nB_N/2$ cancels the factor $\e^{-nB_N/2}$
in~\eqref{I:lo:before-interpolation}, and $f_{N,n}(\varepsilon)\dd\varepsilon$
may be replaced by $\nu_n(\dd\varepsilon)$
by~\eqref{I:lo:density-expansion}. This explains the definitions of $A_N$,
$B_N$, and $b_N$.

\paragraph{Gaussian interpolation for the denominator.}
The second term of~\eqref{I:lo:before-interpolation} is treated by the same
interpolation. The field $\eta_a(\sigma)=c_Ng''_a\cdot\sigma$ has
covariance $c_N^2\,\sigma\cdot\sigma'=(n/N')R_N(\sigma,\sigma')$, and on
$\Omega_N$ we have $\sum_a\eta_a^2\le c_N^2\norm{\bG''}_{\rm op}^2N\le
C_n$. Let $y(\sigma)$ be, conditionally on the disorder, a centered
Gaussian process with covariance
$nR_N(\sigma,\sigma')X_N(\sigma,\sigma')$, and interpolate with
\[
 \sum_a\bigl[U^\xi(S_a+\sqrt t\,\eta_a)-U^\xi(S_a)\bigr]
 +\sqrt{1-t}\,y(\sigma)+(1-t)\frac n2B_N(\sigma).
\]
Integration by parts gives~\eqref{I:lo:interp-derivative} with
$\norm\varepsilon^2$ replaced by $n$ and $\varepsilon^1\cdot\varepsilon^2$
replaced by $nR_N(\sigma^1,\sigma^2)$, and the same estimates show that
the two endpoints differ by $o(1)$. At $t=0$ the activation increment is
replaced by $y(\sigma)+nB_N(\sigma)/2$, and $nB_N/2$ again cancels the
factor $\e^{-nB_N/2}$.

\paragraph{The coordinate term.}
Combining the preceding paragraphs, for fixed $n$ and $\Lambda$ the
coordinate term is at least
\begin{equation}\label{I:lo:coordinate-N}
 \E\log\Big\langle\int_{\mathbb B_\Lambda}\nu_n(\dd\varepsilon)\,
 \e^{\varepsilon\cdot z(\sigma)-(\norm\varepsilon^2-n)(b_N(\sigma)-1)/2}
 \Big\rangle_{\rm ref}
 -\E\log\bigl\langle\e^{y(\sigma)}\bigr\rangle_{\rm ref}-o(1).
\end{equation}
The same comparison holds for Gibbs expectations of bounded continuous
functions of finitely many replicas, including their cavity coordinates:
under the Gibbs measure of the $N'$-dimensional system with $M$ rows,
conditioned on $\varepsilon\in\mathbb B_\Lambda$ for each replica, such
expectations differ by $o(1)$ from those under the cavity measure of the
first term of~\eqref{I:lo:coordinate-N}, where the spin overlaps are
$R_N(\sigma^\ell,\sigma^{\ell'})$. Indeed, the chain of comparisons above
consists of \Cref{I:lo-perturb}(iv)(a), the interpolation, whose effect on
Gibbs expectations was bounded above, and the replacement of an exponent
and a density by quantities that differ from them by $o(1)$ uniformly on
$\Omega_N\times\mathbb B_\Lambda$. Moreover, on $\mathbb B_\Lambda$ the
spin overlap $\rho^\ell\cdot\rho^{\ell'}/N'
=[\chi(\varepsilon^\ell)\chi(\varepsilon^{\ell'})N
R_N(\sigma^\ell,\sigma^{\ell'})+\varepsilon^\ell\cdot\varepsilon^{\ell'}]/N'$
of the $N'$-dimensional system differs from $R_N(\sigma^\ell,\sigma^{\ell'})$
by $O_{n,\Lambda}(N^{-1})$, and a continuous function is uniformly
continuous on the compact set of overlaps in $[-1,1]$ and cavity
coordinates in $\mathbb B_\Lambda$.

For parameters in $\mathcal G_N(M)$ and along the subsequences of
\Cref{I:lo:perturbations}, \Cref{I:lo-cont} allows us to replace $b_N$ by
its limit $b_\infty$. Thus, for fixed $n$ and $\Lambda$, the coordinate
term is bounded below, up to $o(1)$, by
\begin{equation}\label{I:lo-coordinate}
 \E\log\Big\langle\int_{\mathbb B_\Lambda}\nu_n(\dd\varepsilon)\,
 \e^{\varepsilon\cdot z(\sigma)-(\norm\varepsilon^2-n)(b_\infty-1)/2}
 \Big\rangle_{\rm ref}
 -\E\log\bigl\langle\e^{y(\sigma)}\bigr\rangle_{\rm ref},
\end{equation}
where, conditionally on the reference system, $z$ and $y$ are centered
Gaussian with
\[
 \E z_i(\sigma)z_j(\sigma')=\delta_{ij}X_N(\sigma,\sigma'),\qquad
 \E y(\sigma)y(\sigma')=nR_N(\sigma,\sigma')X_N(\sigma,\sigma').
\]
The first term of~\eqref{I:lo-coordinate} is the expected logarithm of the
numerator $\mathcal N_\Lambda$ of \Cref{I:lo-cont} for the reference system
with $\mathsf b=b_\infty$, and the second is minus that of the denominator
$\mathcal D$; we call the two expected logarithms the numerator and the
denominator. By
\Cref{I:lo-cont}(i), both converge along the subsequence, and by
\Cref{I:lo:perturbations} their limits are the limits of their values on
cascade realizations. We compute these values next.

\section{The cavity quantities on cascades}\label{I:lo:cascades}

We evaluate the numerator and the denominator of~\eqref{I:lo-coordinate} on
a cascade realization, using \Cref{I:gc:finite}, and we show that the
cutoff $\Lambda$ can be removed when the smallest precision is bounded
below. Throughout this section we use the notation of
\Cref{I:up:gaussian-sec}: a Ruelle probability cascade of depth $k$ with
parameters $\theta_l$ and masses $w_l$, the branching level
$J=\beta^1\wedge\beta^2$ of two replicas, and,
for levels $p\in\mathcal K$ and a precision $b$,
the precisions $d_l$, the mean levels $m_l$, the function $\cG(b,p)$, the
mean squared norm $\varrho=m_k+1/b$, and the tilted measure $\cM$ defined
in~\eqref{I:gc:parameters} and below it.

Fix a cascade with paired levels $0\le q_0\le\cdots\le q_k\le1$ and
$0\le p_0\le\cdots\le p_k$, and its cascade realization with diagonal
values $(1,\bar p,\bar b)$ (\Cref{I:lo:perturbations}). The overlap
law of the cascade is $\sum_lw_l\delta_{q_l}$, and the law of the response
overlap is $\sum_lw_l\delta_{p_l}$. On the realization, the response field $z$
is the cascade field $Y^p_\beta$ plus the within-state variable
$\sqrt{\bar p-p_k}\,x$. Averaging $x$ inside the Gibbs average multiplies
the integrand of the numerator by $\e^{(\bar p-p_k)\norm\varepsilon^2/2}$,
which changes the coefficient of $-\norm\varepsilon^2/2$ from $\bar b-1$ to
$b-1$, where
\begin{equation}\label{I:lo:b}
 b=\bar b-(\bar p-p_k).
\end{equation}
By~\eqref{I:gc:sbp}, the smallest precision $d_0=b-\sum_{l\ge1}\theta_l\Delta
p_l$ of~\eqref{I:gc:parameters} is expressed through the mean of the
response overlap:
\begin{equation}\label{I:lo:d0}
 d_0=b-p_k+\sum_{l=0}^kw_lp_l .
\end{equation}
When $d_0>0$, all precisions are positive and \Cref{I:gc:finite} applies.

\paragraph{The cavity quantities on a cascade realization.}
Averaging the within-state coordinates inside the Gibbs average gives the
following values. The numerator of~\eqref{I:lo-coordinate}, with $b_\infty$
replaced by $\bar b$, equals $\Theta_\Lambda+n(\bar b-1)/2$, where
\[
 \Theta_\Lambda=\E\log\sum_\beta v_\beta\int_{\mathbb B_\Lambda}\nu_n(\dd\varepsilon)
 \e^{\varepsilon\cdot Y^p_\beta-(b-1)\norm\varepsilon^2/2},
\]
and we write $\Theta$ for the same quantity with $\varepsilon$ integrated
over $\R^n$. When $d_0>0$, \eqref{I:gc:value} gives
$\Theta=n[\cG(b,p)-\frac12\log b]$. The denominator equals
\[
 \E\log\sum_\beta v_\beta\e^{Y^c_\beta+n(\bar p-q_kp_k)/2}
 =\frac n2\Big(\bar p-\sum_{l=0}^kw_lq_lp_l\Big),
\]
by~\eqref{I:gc:linear} with the levels $c_l=nq_lp_l$; here $\bar p\ge
p_k\ge q_kp_k$. Hence, when $d_0>0$, the unrestricted numerator minus the
denominator, divided by $n$, is
\begin{equation}\label{I:lo-v}
 \cG(b,p)-\frac12\log b
 +\frac12\Big(\bar b-1-\bar p+\sum_{l=0}^kw_lq_lp_l\Big).
\end{equation}
The last term vanishes in the limit by \Cref{I:lo-precision} (Step~3 of
\Cref{I:lo:proof}).

The cutoff is removed with the following lemma. It concerns the
unrestricted tilted measure $\cM$ of \Cref{I:up:gaussian-sec} with the
field $Y=Y^p$, defined when $d_0>0$, and the random probability measure
$\cM_\Lambda$ on pairs $(\beta,\varepsilon)$ with density proportional to
$v_\beta\nu_n(\dd\varepsilon)\e^{\varepsilon\cdot
Y_\beta-(b-1)\norm\varepsilon^2/2}\1_{\mathbb B_\Lambda}(\varepsilon)$, which
is defined for every $b$; when $d_0>0$, $\cM_\Lambda$ is $\cM$ conditioned
on $\{\varepsilon\in\mathbb B_\Lambda\}$.

\begin{lemma}\label{I:lo-positive-cont}
Fix the cavity dimension $n$ and constants $P_0,B_0,c_0>0$, and consider
finite cascades with
\[
 0\le p_k\le P_0,\qquad d_0\ge c_0,\qquad b\le B_0 .
\]
There are constants $C,c'>0$, depending only on $n,P_0,B_0,c_0$, such
that for all $\Lambda\ge1$
\begin{equation}\label{I:lo-uniform-cutoff}
 0\le\Theta-\Theta_\Lambda\le C\e^{-c'\Lambda},
 \qquad
 \Prob_\cM(\varepsilon^1\notin\mathbb B_\Lambda)\le C\e^{-c'\Lambda} .
\end{equation}
Moreover $\varrho=m_k+1/b\le P_0/c_0^2+1/c_0$.
\end{lemma}

\begin{proof}
Every denominator $d_{l-1}d_l$ and $d_0^2$ in~\eqref{I:gc:parameters} is
at least $c_0^2$, and the increments of $p$ sum to $p_k\le P_0$, so
$m_k\le P_0/c_0^2$; also $1/b\le1/d_0\le1/c_0$. By~\eqref{I:gc:law}, one
replica $\varepsilon^1$ has the law $N(0,\varrho I_n)$ under $\Prob_\cM$,
and the Gaussian tail bound for $\norm{\varepsilon^1}^2$ gives the second
estimate in~\eqref{I:lo-uniform-cutoff}, for $\Lambda$ larger than a
constant; enlarging $C$ covers the remaining $\Lambda\ge1$.

A small averaged probability of $\{\varepsilon\notin\mathbb B_\Lambda\}$
alone would not bound $\Theta-\Theta_\Lambda$, so we use convexity.
Define the leaf functions
\begin{align*}
 \mathsf f(y)&=\log\int\nu_n(\dd\varepsilon)
 \e^{\varepsilon\cdot y-(b-1)\norm\varepsilon^2/2},\\
 \mathsf f_\Lambda(y)&=\log\int_{\mathbb B_\Lambda}\nu_n(\dd\varepsilon)
 \e^{\varepsilon\cdot y-(b-1)\norm\varepsilon^2/2}\qquad(y\in\R^n).
\end{align*}
Then $\mathsf f_\Lambda\le\mathsf f$, so $\Theta_\Lambda\le\Theta$. The
map $\varphi\mapsto\E\log\sum_\beta v_\beta\e^{\varphi(Y_\beta)}$ is convex on
leaf functions, and for a bounded direction $\psi$ its derivative at
$\mathsf f$ is $\E_\cM\psi(Y_{\beta^1})$, by dominated convergence.
Applying convexity with the bounded direction
$\psi_t=\max\{\mathsf f_\Lambda,\mathsf f-t\}-\mathsf f\in[-t,0]$ gives
\[
 \Theta-\E\log\sum_\beta v_\beta\e^{\max\{\mathsf f_\Lambda,\mathsf f-t\}(Y_\beta)}
 \le\E_\cM\bigl[\mathsf f(Y_{\beta^1})-\mathsf f_\Lambda(Y_{\beta^1})\bigr],
\]
and letting $t\to\infty$, by monotone convergence,
$\Theta-\Theta_\Lambda\le\E_\cM[\mathsf f(Y_{\beta^1})-\mathsf
f_\Lambda(Y_{\beta^1})]$. Now $\exp(\mathsf f_\Lambda-\mathsf f)(y)$ is
the probability that a vector with law $N(y/b,b^{-1}I_n)$ lies in
$\mathbb B_\Lambda$, and by \Cref{I:gc:finite}(ii),
$Y_{\beta^1}/b=M_k\sim N(0,m_kI_n)$ under $\Prob_\cM$. Hence
\[
 \Theta-\Theta_\Lambda\le
 \E\Big[-\log\Prob\bigl\{M_k+b^{-1/2}G'\in\mathbb B_\Lambda
 \bigm|M_k\bigr\}\Big],
\]
where $G'$ is a standard Gaussian vector in $\R^n$ independent of
$M_k\sim N(0,m_kI_n)$.

We split the last expectation according to the size of $M_k$. On
$\{\norm{M_k}\le\sqrt{\Lambda n}/2\}$, the conditional probability of
leaving $\mathbb B_\Lambda$ is at most
$\Prob(\norm{G'}^2>b\Lambda n/4)\le\Prob(\norm{G'}^2>c_0\Lambda n/4)\le
C\e^{-c'\Lambda}$, and for $\Lambda$ larger than a constant the negative
logarithm is at most twice this bound, since $-\log(1-x)\le2x$ for
$0\le x\le1/2$. For all $M_k$ and $\Lambda\ge1$, integrating the Gaussian
density of $M_k+b^{-1/2}G'$ over the fixed ball $\mathbb B_1$ and using
$\norm{x-M_k}^2\le2\norm x^2+2\norm{M_k}^2$ gives
\[
 \Prob\bigl\{M_k+b^{-1/2}G'\in\mathbb B_\Lambda\bigm|M_k\bigr\}
 \ge c_2\exp\bigl[-C_2(1+\norm{M_k}^2)\bigr],
\]
with $c_2,C_2$ depending only on $n,c_0,B_0$, since $c_0\le b\le B_0$.
The contribution of $\{\norm{M_k}>\sqrt{\Lambda n}/2\}$ is therefore
bounded by a Gaussian tail expectation of
$\log(1/c_2)+C_2(1+\norm{M_k}^2)$, which is also at most $C\e^{-c'\Lambda}$
uniformly for $m_k\le P_0/c_0^2$. Enlarging $C$ covers the remaining
$\Lambda\ge1$.
\end{proof}

The measure $\cM_\Lambda$ is the law of the leaves and cavity coordinates
under the cavity measure of the cascade realization on $\mathbb
B_\Lambda$, after the within-state coordinates are integrated out. For $r$
replicas, $\cM_\Lambda$ is $\cM$ conditioned on the event that
$\varepsilon^\ell\in\mathbb B_\Lambda$ for $\ell\le r$, realization by
realization. If a probability measure gives mass $1-\delta$ to an event,
then conditioning each of $r$ replicas on this event changes the
expectation of a bounded function $F$ of the $r$ replicas by at most
$2r\norm F_\infty\delta$, because the conditioning event for the $r$
replicas has mass at least $1-r\delta$. Since this bound is linear in
$\delta$, it survives averaging over the disorder:
\begin{equation}\label{I:lo:conditioning}
 \abs{\E_{\cM_\Lambda}F-\E_\cM F}\le2r\norm F_\infty
 \Prob_\cM(\varepsilon^1\notin\mathbb B_\Lambda).
\end{equation}

\section{Rotation invariance}\label{I:lo:rotation-sec}

The two identities that determine the entropy come from the following
lemma. It uses only the invariance~\eqref{I:lo:invariance} of the
$N'$-dimensional system under simultaneous rotations of the
configurations and the rows. In the coordinates
$\rho=\rho(\sigma,\varepsilon)$, the quantity $R^{\rm cav}$ below is the
overlap $\varepsilon^1\cdot\varepsilon^2/n$ of the added coordinates.

\begin{lemma}\label{I:lo-rotation}
Suppose that the disorder-averaged law of a random Gibbs measure on
$S_{N'}$ is invariant under simultaneous orthogonal transformations of
its replicas. For two replicas $\rho^1,\rho^2$ define
\[
 R=\frac{\rho^1\cdot\rho^2}{N'},\qquad
 R^{\rm cav}=\frac1n\sum_{i=N+1}^{N'}\rho_i^1\rho_i^2 .
\]
Then
\begin{equation}\label{I:lo-rotation-bound}
 \E\langle(R^{\rm cav}-R)^2\rangle\le\frac{3N'}{n(N'-1)} .
\end{equation}
Moreover, the averaged one-replica law is uniform on $S_{N'}$, and the
law of its last $n$ coordinates converges to $\nu_n$ as $N\to\infty$.
\end{lemma}

\begin{proof}
By the invariance, we may replace two given replicas by their images
under an independent Haar-distributed rotation without changing the
averaged law. Condition on two unit vectors $\rho^1/\sqrt{N'}$ and
$\rho^2/\sqrt{N'}$ with inner product $R$. Their images can be written as
$x$ and $Rx+\sqrt{1-R^2}\,x^\perp$, where $x$ is uniform on the unit
sphere of $\R^{N'}$ and, given $x$, $x^\perp$ is uniform on the unit
sphere of the orthogonal complement of $x$. For the $n$ coordinate
indices $i\in\{N+1,\dots,N'\}$ put $A=\sum_ix_i^2$ and
$B=\sum_ix_ix_i^\perp$, so that $R^{\rm cav}=(N'/n)(RA+\sqrt{1-R^2}\,B)$.
The variable $A$ has the beta distribution with parameters $n/2$ and
$N/2$, so
\[
 \E A=\frac n{N'},\qquad \Var(A)=\frac{2nN}{N'^2(N'+2)}\le\frac{2n}{N'(N'-1)} .
\]
Given $x$, $\E[x^\perp_ix^\perp_j\mid x]=(\delta_{ij}-x_ix_j)/(N'-1)$,
hence $\E[B\mid x]=0$ and $\E[B^2\mid x]=(A-A^2)/(N'-1)$. Therefore
\[
 \E B^2\le\frac n{N'(N'-1)},\qquad \E[(A-n/N')B]=0 .
\]
Consequently
\[
 \E\bigl[(RA+\sqrt{1-R^2}\,B-Rn/N')^2\bigr]
 =R^2\Var(A)+(1-R^2)\E B^2\le\frac{3n}{N'(N'-1)},
\]
and multiplying by $(N'/n)^2$ gives~\eqref{I:lo-rotation-bound}. The
averaged one-replica law is a rotation-invariant probability measure on
$S_{N'}$, hence uniform. By~\eqref{I:lo-density} its last $n$ coordinates
have the density $f_{N,n}$, which converges pointwise to the standard
Gaussian density; by Scheff\'e's lemma the laws converge to $\nu_n$ in
total variation.
\end{proof}

\section{Proof of the lower bound}\label{I:lo:proof}

The order of the limits matters, because the Gaussian integral over all
of $\R^n$ in the numerator is not a bounded function of the overlaps.
For fixed $n$ we first let $N\to\infty$ along a subsequence at a fixed
cutoff $\Lambda$, then let the index $h$ of the approximating cascades
tend to infinity, then let $\Lambda\to\infty$; the cavity dimension $n$ is
sent to infinity last.

\begin{proof}[Proof of \Cref{I:lo-lower}]
We divide the proof into eight steps.

\proofstep{1}{Increments.}
Let $\Xi_N$ be the expected log partition function of the perturbed
$N$-dimensional system with $M\sim\mathrm{Poi}(\alpha N)$ rows, averaged
also over the perturbation parameters. By the Poissonization estimate of
\Cref{I:lo:coords} and \Cref{I:lo-perturb}(i),
\begin{equation}\label{I:lo:Xi}
 \frac{\Xi_N}N=F_N(U)+o(1).
\end{equation}
For every fixed $n$,
\begin{equation}\label{I:lo-ass-inequality}
 \liminf_{N\to\infty}\frac{\Xi_N}N
 \ge\frac1n\liminf_{N\to\infty}(\Xi_{N+n}-\Xi_N).
\end{equation}
To verify this, let $\ell'$ be smaller than $n$ times the right side.
Then $\Xi_{N+n}-\Xi_N\ge\ell'$ for all $N\ge N_0$. Every $N\ge N_0+n$ can
be written as $N=N_1+jn$ with $N_0\le N_1<N_0+n$ and $j\ge1$, and
telescoping along the residue class of $N_1$ gives
$\Xi_N\ge\min_{N_0\le N_1<N_0+n}\Xi_{N_1}+j\ell'$. Since $j/N\to1/n$,
the left side of~\eqref{I:lo-ass-inequality} is at least $\ell'/n$. This is
the inequality on which the Aizenman--Sims--Starr scheme rests; see
\cite[(53)]{Panchenko2015}.

Let $\ell_n=\liminf_N(\Xi_{N+n}-\Xi_N)$. Then $\ell_n<\infty$, since
$\Xi_N/N$ is bounded above by $\alpha U_{\max}+o(1)$
and~\eqref{I:lo-ass-inequality} holds; and $\ell_n\ge-C_n$ by Step~2.

\proofstep{2}{Choice of parameters and row count.}
For fixed perturbation parameters and a number $M$ of rows, let
$\Delta_N(M)$ be the increment on the left of~\eqref{I:lo:split}, computed
conditionally on the number of rows; thus $\Xi_{N+n}-\Xi_N$ is the
average of $\Delta_N(M)$ over the parameters and over
$M\sim\mathrm{Poi}(\alpha N)$, because $M+\pi\sim\mathrm{Poi}(\alpha N')$.
By \Cref{I:lo-perturb}(v), $\Delta_N(M)\ge-C_n$ uniformly in the parameters
and in $M\in W_N$, and $\abs{\Delta_N(M)}\le C_n(N+M)$ for every $M$.
Since $\Prob(M\notin W_N)\le2\e^{-cN^{1/3}}$ and $\E(N+M)^2\le CN^2$, the
Cauchy--Schwarz inequality shows that the event $\{M\notin W_N\}$
contributes $o(1)$ to the average; in particular $\ell_n\ge-C_n$. Choose
a subsequence along which $\Xi_{N+n}-\Xi_N\to\ell_n$. Let
$\mathcal G'_N$ be the event that $M\in W_N$ and that the parameters lie
in the set $\mathcal G_N(M)$ of \Cref{I:lo-perturb}(iii). Its probability
is at least $\Prob(M\in W_N)\inf_{M\in W_N}\Prob(\mathcal G_N(M))\to1$.
Since $\Delta_N\ge-C_n$ on $\{M\in W_N\}$, the average of $\Delta_N(M)$
over $\mathcal G'_N$ is at most
\[
 \frac{\Xi_{N+n}-\Xi_N+C_n\Prob(\mathcal G_N'^c)+o(1)}
 {\Prob(\mathcal G'_N)}=\ell_n+o(1)
\]
along the subsequence. Hence we can choose $M_N\in W_N$ and parameters in
$\mathcal G_N(M_N)$ whose increment satisfies $\Delta_N(M_N)\le\ell_n+o(1)$.
We fix these parameters and this row count from now on.

\proofstep{3}{One limit of the overlap arrays, and
positive precision.}
Along a further subsequence, the finite-dimensional distributions of the
arrays $(R_N,X_N,b_N)$ under $\E\langle\cdot\rangle_{\rm ref}$ converge,
$\E\langle b_N\rangle_{\rm ref}\to b_\infty$,
$\E\langle X_N(\sigma,\sigma)\rangle_{\rm ref}\to p_\infty$, and the spin
overlap array of the $N'$-dimensional system under
$\E\langle\cdot\rangle_{N'}$ converges. Write $\mathsf L$ for the limiting
law of the arrays of the reference system, with diagonal values
$(1,p_\infty,b_\infty)$, and $\E_{\mathsf L}$ for expectations under it;
let $\zeta$ be the law of $R_{12}$ under $\mathsf L$, and $\tilde\zeta$ the
limiting overlap law of the $N'$-dimensional system. These limits do not
depend on $\Lambda$. The error terms $o(1)$ of
\Cref{I:lo:cavity-terms} depend on $\Lambda$, but for every fixed $\Lambda$
they tend to zero along the whole sequence.

By \Cref{I:lo:perturbations}, there are finite cascades, indexed by $h\ge1$,
with depths $k_h$ and paired levels $0\le q^h_l\le1$ and
$0\le p^h_l\le p_\infty$, whose cascade realizations with diagonal values
$(1,p_\infty,b_\infty)$ have arrays converging to $\mathsf L$. We attach
the index $h$ to the quantities of \Cref{I:lo:cascades} for the $h$-th
cascade, and write $\E_{\mathsf L_h}$ for expectations under its arrays;
the law of $(R_{12},X_{12})$ under it is
$\sum_lw^h_l\delta_{(q^h_l,p^h_l)}$, and its precision~\eqref{I:lo:b} is
$b_h=b_\infty-p_\infty+p^h_{k_h}$. The product
$R_N(\sigma^1,\sigma^2)X_N(\sigma^1,\sigma^2)$ has bounded second moments
by~\eqref{I:lo:observable-bounds} and~\eqref{I:lo:expmoments}, so
$\E\langle R_N(\sigma^1,\sigma^2)X_N(\sigma^1,\sigma^2)\rangle_{\rm ref}\to
\E_{\mathsf L}[R_{12}X_{12}]$, and \Cref{I:lo-precision} gives
\begin{equation}\label{I:lo:binfty}
 b_\infty=1+p_\infty-\E_{\mathsf L}[R_{12}X_{12}] .
\end{equation}
This has two consequences. First, by~\eqref{I:lo:d0} the smallest precision
of the $h$-th cascade is
$d^h_0=b_\infty-p_\infty+\E_{\mathsf L_h}[X_{12}]$, and as $h\to\infty$
\[
 d^h_0\longrightarrow b_\infty-p_\infty+\E_{\mathsf L}[X_{12}]
 =1+\E_{\mathsf L}\bigl[X_{12}(1-R_{12})\bigr]\ge1,
\]
because $X_{12}\ge0$ and $R_{12}\le1$ under $\mathsf L$
(\Cref{I:lo:perturbations}); the convergence holds because $X_{12}$ takes
values in $[0,p_\infty]$ under all these laws. Also
$b_h=1+p^h_{k_h}-\E_{\mathsf L}[R_{12}X_{12}]\le1+p_\infty$, since
$R_{12}X_{12}\ge0$ under $\mathsf L$. So there is $h_0$ such that, for
$h\ge h_0$, the tilted measure $\cM^h$ of \Cref{I:up:gaussian-sec} is
defined, \Cref{I:gc:finite} applies, and \Cref{I:lo-positive-cont} applies
with $c_0=1/2$ and $P_0=B_0=1+p_\infty$, with constants $C,c'$ independent
of $h$. Second, by~\eqref{I:lo:binfty} the last term of~\eqref{I:lo-v} tends
to zero:
\begin{equation}\label{I:lo:cancel}
 b_\infty-1-p_\infty+\sum_lw^h_lq^h_lp^h_l
 =\E_{\mathsf L_h}[R_{12}X_{12}]-\E_{\mathsf L}[R_{12}X_{12}]
 \longrightarrow0 .
\end{equation}

\proofstep{4}{The increment and the cutoff.}
Fix $\Lambda\ge1$. By the choice of parameters in Step~2,
\eqref{I:lo:split}, \eqref{I:lo:row-term} and~\eqref{I:lo-coordinate},
$\ell_n$ is at least $\alpha n\,u_{\tilde\zeta}(0,0;U)$ plus the limit of
the numerator minus the limit of the denominator. By
\Cref{I:lo:perturbations}, these limits are the limits as $h\to\infty$ of
the values $\Theta^h_\Lambda+n(b_\infty-1)/2$ and
$\frac n2(p_\infty-\sum_lw^h_lq^h_lp^h_l)$ on the cascade realizations
(\Cref{I:lo:cascades}). By~\eqref{I:lo:cancel} their difference is
$\Theta^h_\Lambda+o_h(1)$, so $\lim_h\Theta^h_\Lambda$ exists and
$\ell_n\ge\alpha n\,u_{\tilde\zeta}(0,0;U)+\lim_h\Theta^h_\Lambda$. For
$h\ge h_0$, \eqref{I:lo-uniform-cutoff} and~\eqref{I:gc:value} give
$\Theta^h_\Lambda\ge n[\cG(b_h,p^h)-\frac12\log b_h]-C\e^{-c'\Lambda}$.
Letting $\Lambda\to\infty$,
\begin{equation}\label{I:lo:unrestricted}
 \frac{\ell_n}n\ge\alpha u_{\tilde\zeta}(0,0;U)
 +\limsup_{h\to\infty}\Bigl[\cG(b_h,p^h)-\frac12\log b_h\Bigr].
\end{equation}

\proofstep{5}{The rotation identities on the cascades.}
Let $\varrho_h=m^h_{k_h}+1/b_h$, the mean of $\norm{\varepsilon^1}^2/n$
under $\cM^h$ by~\eqref{I:gc:law}. We show that $\tilde\zeta=\zeta$ and
\begin{equation}\label{I:lo-full-constraints}
 \varrho_h\to1,\qquad
 \limsup_{h\to\infty}\E_{\cM^h}\bigl[(\varepsilon^1\cdot\varepsilon^2/n
 -q^h_J)^2\bigr]\le\frac3n .
\end{equation}
All three follow from the fact that, for every bounded continuous
function $F$ of the spin overlaps and the cavity coordinates of $r$
replicas,
\begin{equation}\label{I:lo:transfer}
 \lim_{h\to\infty}\E_{\cM^h}F=\lim_{N\to\infty}\E\langle F\rangle_{N'} ,
\end{equation}
where both limits exist, the second along our subsequence. Here the spin
overlap of two distinct replicas is $\rho^\ell\cdot\rho^{\ell'}/N'$ for the
$N'$-dimensional system and $q^h_{\beta^\ell\wedge\beta^{\ell'}}$ for
$\cM^h$, and the cavity coordinates are the last $n$ coordinates of
$\rho^\ell$ and the vectors $\varepsilon^\ell$, respectively.

To prove~\eqref{I:lo:transfer}, fix $\Lambda$. We condition the Gibbs
measure $\langle\cdot\rangle_{N'}$ on $\{\varepsilon\in\mathbb
B_\Lambda\}$ for each replica. As for~\eqref{I:lo:conditioning}, this
changes $\E\langle F\rangle_{N'}$ by at most
$2r\norm F_\infty\E\langle\1_{\{\varepsilon\notin\mathbb
B_\Lambda\}}\rangle_{N'}$, and by \Cref{I:lo-rotation}, whose hypothesis
holds by~\eqref{I:lo:invariance}, this expected missing mass tends to
$\nu_n(\mathbb B_\Lambda^c)$. By the comparison statement
after~\eqref{I:lo:coordinate-N}, the conditioned expectation differs by
$o(1)$ from the expectation of $F$ under the cavity measure of the
reference system, computed with the spin overlaps $R_N$. By the last
assertion of \Cref{I:lo-cont}, by \Cref{I:lo-cont}(ii) and by
\Cref{I:lo:perturbations}, the latter converges to the limit as
$h\to\infty$ of the expectation of $F$ under the cavity measures of the
cascade realizations on $\mathbb B_\Lambda$, which is
$\lim_h\E_{\cM^h_\Lambda}F$ (\Cref{I:lo:cascades}). For $h\ge h_0$,
\eqref{I:lo:conditioning} and~\eqref{I:lo-uniform-cutoff} give
$\abs{\E_{\cM^h_\Lambda}F-\E_{\cM^h}F}\le2r\norm F_\infty C\e^{-c'\Lambda}$.
Hence the upper and lower limits of $\E_{\cM^h}F$ and of
$\E\langle F\rangle_{N'}$ all lie within
$2r\norm F_\infty(\nu_n(\mathbb B_\Lambda^c)+C\e^{-c'\Lambda})$ of
$\lim_h\E_{\cM^h_\Lambda}F$. Since $\Lambda$ is arbitrary, the four limits
coincide, which proves~\eqref{I:lo:transfer}. We apply it three times.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $F=f(R_{12})$ for a continuous function $f$ on $[-1,1]$. The right
 side of~\eqref{I:lo:transfer} is $\int f\dd\tilde\zeta$. Under $\cM^h$ the
 level $J$ has law $(w^h_l)$ by~\eqref{I:gc:overlap}, so the left side is
 $\lim_h\E_{\mathsf L_h}f(R_{12})=\int f\dd\zeta$. Hence $\tilde\zeta=\zeta$.
\item $F=\min\{\norm\varepsilon^2/n,T\}$ for $T>0$. By \Cref{I:lo-rotation},
 the averaged one-replica law of the last $n$ coordinates of the
 $N'$-dimensional system converges to $\nu_n$, so the right side is
 $\E\min\{\norm{G'}^2/n,T\}$ for a standard Gaussian vector $G'$. For
 $h\ge h_0$, $\varepsilon^1\sim N(0,\varrho_hI_n)$ under $\cM^h$ with
 $\varrho_h\le\bar\varrho=P_0/c_0^2+1/c_0$ (\Cref{I:lo-positive-cont}), and
 $\E[(\norm{G'}^2/n)^2]=1+2/n\le3$. So removing the truncation changes the
 two sides by at most $3\bar\varrho^2/T$ and $3/T$. Letting $T\to\infty$
 gives $\varrho_h\to1$.
\item $F=\min\{(\varepsilon^1\cdot\varepsilon^2/n-R_{12})^2,T\}$. In the
 $N'$-dimensional system $\varepsilon^1\cdot\varepsilon^2/n$ is the
 quantity $R^{\rm cav}$ of \Cref{I:lo-rotation}, so
 $\E\langle F\rangle_{N'}\le3N'/(n(N'-1))$, and the left side
 of~\eqref{I:lo:transfer} is at most $3/n$. For $h\ge h_0$ the fourth
 moment of $\varepsilon^1\cdot\varepsilon^2/n-q^h_J$ under $\cM^h$ is
 bounded uniformly in $h$, since $0\le q^h_J\le1$ and
 $\varepsilon^1,\varepsilon^2$ have the law $N(0,\varrho_hI_n)$ with
 $\varrho_h\le\bar\varrho$. So removing the truncation costs $O(1/T)$
 uniformly in $h$. This gives~\eqref{I:lo-full-constraints}.
\end{enumerate}
In particular, the row term in~\eqref{I:lo:unrestricted} is
$\alpha u_\zeta(0,0;U)$.

\proofstep{6}{The entropy.}
For $h\ge h_0$, \Cref{I:gc:finite}(iv) gives
\begin{equation}\label{I:lo:V-entropy}
 \cG(b_h,p^h)-\frac12\log b_h=\CS(\gamma_h)+\frac12\log\varrho_h,
 \qquad \gamma_h=\gamma_{m^h/\varrho_h}\in\cU,
\end{equation}
where $\gamma_h$ is the order parameter with atoms of mass $w^h_l$ at
$m^h_l/\varrho_h$. The trial order parameters $\gamma_h$ are close to
$\zeta$. The law $\zeta_h=\sum_lw^h_l\delta_{q^h_l}$ of $R_{12}$ under the
$h$-th cascade array converges weakly to $\zeta$, hence in the
Wasserstein distance $W_1$ on $[0,1]$. Under $\Prob_{\cM^h}$ the level $J$
has law $(w^h_l)$, so $(q^h_J,m^h_J/\varrho_h)$ is a coupling of $\zeta_h$
and $\gamma_h$, and since $0\le m^h_J\le m^h_{k_h}\le\varrho_h$,
\[
 W_1(\zeta_h,\gamma_h)\le\E\abs{q^h_J-m^h_J}+\abs{\varrho_h-1}
 \le\bigl(\E(q^h_J-m^h_J)^2\bigr)^{1/2}+\abs{\varrho_h-1},
\]
with expectations under $\Prob_{\cM^h}$. By~\eqref{I:gc:overlap}, $m^h_J$ is
the conditional mean of $\varepsilon^1\cdot\varepsilon^2/n$ given $J$, and
$q^h_J$ is a function of $J$. So conditional Jensen's inequality
and~\eqref{I:lo-full-constraints} give
$\limsup_h\E(q^h_J-m^h_J)^2\le3/n$. Hence
\begin{equation}\label{I:lo-l2}
 \limsup_{h\to\infty}W_1(\zeta,\gamma_h)\le\sqrt{3/n} .
\end{equation}

\proofstep{7}{The lower bound for fixed $n$.}
Let $\delta>0$. By~\eqref{I:lo:unrestricted}, $\tilde\zeta=\zeta$,
\eqref{I:lo:V-entropy}, $\varrho_h\to1$, and~\eqref{I:lo-l2}, there is $h$
such that $\gamma=\gamma_h\in\cU$ satisfies
\[
 \alpha u_\zeta(0,0;U)+\CS(\gamma)\le\frac{\ell_n}n+\delta,\qquad
 W_1(\zeta,\gamma)\le\sqrt{3/n}+\delta .
\]
\Cref{I:lo-phi-cont} gives a constant $C_U$ with
$\abs{u_\zeta(0,0;U)-u_\gamma(0,0;U)}\le C_UW_1(\zeta,\gamma)$, so
\[
 \cP_U(\gamma)=\alpha u_\gamma(0,0;U)+\CS(\gamma)
 \le\frac{\ell_n}n+\alpha C_U\sqrt{3/n}+(1+\alpha C_U)\delta .
\]
Since $\gamma\in\cU$, the left side is at least $\cP_*(U)$. Letting
$\delta\to0$ and using~\eqref{I:lo:Xi} and~\eqref{I:lo-ass-inequality},
\begin{equation}\label{I:lo:fixed-n}
 \liminf_{N\to\infty}F_N(U)\ge\frac{\ell_n}n
 \ge\cP_*(U)-\alpha C_U\sqrt{3/n}.
\end{equation}

\proofstep{8}{The limit $n\to\infty$.}
The constant $C_U$ does not depend on $n$. Letting $n\to\infty$
in~\eqref{I:lo:fixed-n} proves \Cref{I:lo-lower}. The perturbation and the
Poissonization were already removed in~\eqref{I:lo:Xi}. Neither a minimizer
of $\cP_U$ nor the upper bound of \Cref{I:sec:upper} was used.
\end{proof}

\section{Proofs of the perturbation, continuity, and precision lemmas}
\label{I:sec:lower-technical}

We keep the notation of \Cref{I:lo:perturbations}. Throughout, $d\in\{N,N'\}$,
$\cA$ is the set of rows of the system under consideration, $\bG_d$ is its
matrix of rows, and constants may depend on $U$, $\alpha$, $n$, and
$\Lambda$, but not on $N$. Since $M\in W_N$, the number of rows satisfies
$\#\cA\le2\alpha N$, except in part~(i), where $M$ is Poisson, and in
part~(v), where the $\pi$ added rows are included. All bounds on the log
partition function hold uniformly for
parameters $u_i,u_{v,m}$ in $[1/2,5/2]$, which allows difference
quotients at the endpoints of $[1,2]$. We use the Gaussian Poincar\'e
inequality \cite[Theorem~3.20]{BoucheronLugosiMassart2013}: for a
standard Gaussian vector $\mathbf g$ in a Euclidean space and a
continuously differentiable function $\Phi$ with
$\E\norm{\nabla\Phi(\mathbf g)}^2<\infty$,
$\Var\Phi(\mathbf g)\le\E\norm{\nabla\Phi(\mathbf g)}^2$.

We first record an elementary estimate for replacing an activation by a
smaller one on fresh rows. It is used in part~(v) of \Cref{I:lo-perturb}
and in part~(iii) of \Cref{I:lo-cont}.

\begin{lemma}\label{I:lo-trunc}
Let $\langle\cdot\rangle$ be a random probability measure, and let
$V_1\le V_2$ and $Y\ge0$ be random functions on its space such that
$V_2\le A$ for a constant $A$, $V_1\ge-Y$, and
$\E[\langle Y\rangle^2]<\infty$. Then, for every $T>0$,
\[
 0\le\E\log\langle\e^{V_2}\rangle-\E\log\langle\e^{V_1}\rangle
 \le\e^T\,\E\langle\e^{V_2}-\e^{V_1}\rangle
 +\frac{\E[(A_++\langle Y\rangle)^2]}T .
\]
\end{lemma}

\begin{proof}
Put $Z_i=\langle\e^{V_i}\rangle$ and $\Delta=\log Z_2-\log Z_1\ge0$. By
Jensen's inequality $\log Z_1\ge\langle V_1\rangle\ge-\langle Y\rangle$,
and $\log Z_2\le A$; so both logarithms are integrable and
$\Delta\le A_++\langle Y\rangle$. Since $\log x\le x-1$, also
$\Delta\le(Z_2-Z_1)/Z_1$. On $\{Z_1\ge\e^{-T}\}$ this gives
$\Delta\le\e^T(Z_2-Z_1)$. On $\{Z_1<\e^{-T}\}$ we have
$\langle Y\rangle\ge-\log Z_1>T$, so
$\Delta\le A_++\langle Y\rangle\le(A_++\langle Y\rangle)^2/T$. Taking
expectations proves the claim.
\end{proof}

In both applications $V_1$ and $V_2$ are sums of activations over $\pi$
fresh rows $y_i$, and each $y_i(\rho)$ is standard Gaussian for one
replica, so that $\E\langle(1+y_i^2)^2\rangle=6$. Recall the constant $C_0$
of~\eqref{I:lo:quadratic}.

\begin{proof}[Proof of \Cref{I:lo-perturb}]
We divide the proof into eight steps.

\proofstep{1}{Tensor estimates.}
We first record a bound that controls both the countable sum of Gaussian
components and the derivatives of the Gaussian perturbation in the rows.
If $T$ is a standard Gaussian multilinear form with $m$ slots, each of
dimension at most $d+\#\cA$, its injective norm $\norm T_{\rm inj}$ (the
supremum of $\abs{T(x_1,\dots,x_m)}$ over unit vectors) satisfies
\begin{equation}
 \E\norm T_{\rm inj}^2\le Cm(d+\#\cA)\log(12m).
 \label{I:eq:lo-tensor}
\end{equation}
Indeed, a $1/(4m)$-net of the unit ball of $\R^D$ can be chosen with at
most $(12m)^D$ points, so the product net over the $m$ slots has
logarithmic cardinality at most $m(d+\#\cA)\log(12m)$. Changing one
argument at a time from a point of the unit balls to a nearest net point
changes $T$ by at most $\norm T_{\rm inj}/(4m)$ per slot, so
$\norm T_{\rm inj}$ is at most $4/3$ times the maximum over the net. The
values of $T$ at the net points are centered Gaussian with variance at
most one, and $\E\max_{i\le K}\mathsf g_i^2\le4\log K+2$ for $K$ such
variables $\mathsf g_i$, by $\E\e^{\mathsf g_i^2/4}\le\sqrt2$. This
proves~\eqref{I:eq:lo-tensor}. Differentiating a tensor contraction in its
response argument $y=\widehat\Psi_d(\rho)$ frees one slot and sums over
at most $m$ positions; the other arguments are contracted with vectors of
norm at most one, and the coefficients in~\eqref{I:lo:tensor-field} are at
most one because $\sum_i\binom mi v_1^iv_2^{m-i}\le1$. Hence
$\sup_\rho\norm{\partial_yh_{v,m}(\rho)}\le m\sum_{i\le m}\norm{T_{v,m,i}}_{\rm inj}$,
and by~\eqref{I:eq:lo-tensor}, with no attempt to optimize the power of $m$,
\begin{equation}
 \E\sup_\rho\norm{\partial_yh_{v,m}(\rho)}^2
 \le C(m+1)^5\log(12(m+1))(d+\#\cA).
 \label{I:eq:lo-feature-derivative}
\end{equation}
These polynomial factors are summable against $c_{v,m}=2^{-j(v)-m}$. In
the same way $\sup_\rho\abs{h_{v,m}(\rho)}\le\sum_{i\le m}\norm{T_{v,m,i}}_{\rm inj}$,
so $\bigl(\E\sup_\rho\abs{h_{v,m}(\rho)}^2\bigr)^{1/2}\le
C(m+1)^{3/2}\log(12(m+1))^{1/2}(d+\#\cA)^{1/2}$ by the Cauchy--Schwarz
inequality and~\eqref{I:eq:lo-tensor}. Hence
$\sum_{v,m}c_{v,m}\bigl(\E\sup_\rho\abs{h_{v,m}}^2\bigr)^{1/2}<\infty$. By
Tonelli's theorem the series defining the Gaussian part converges absolutely
almost surely, uniformly in $\rho$, and by Minkowski's inequality the
supremum over $\rho$ of its tail after finitely many components tends to
zero in $L^2$. The same summable majorants, with the polynomial factors
of~\eqref{I:eq:lo-feature-derivative}, apply to the derivatives of the
finite truncations used below. Every statement below is first proved with finitely
many components and then passes to the limit.

\proofstep{2}{Part (i).}
Since $\abs{\tau_i(x)}\le C_\tau(1+x^2)$, the scalar part changes $\log Z$
by at most $C\xi_d\sum_a(1+x_a(\rho)^2)\le C\xi_d(\#\cA+\norm{\bG_d}_{\rm
op}^2)$, whose expectation is at most $C\xi_dN$ by \Cref{I:lo:opnorm}
(averaged over $M$). For the Gaussian part, Jensen's inequality,
conditionally on everything except the tensors, shows that its expected
effect lies between $0$ and
$s_d^2\sup_\rho\sum_{v,m}c_{v,m}^2u_{v,m}^2Q_{v,m}(\rho,\rho)/2\le
Cs_d^2$: the lower bound because the Gibbs average of the Gaussian part
under the unperturbed measure has mean zero, the upper bound because
$\E\e^{h}=\e^{\Var(h)/2}$ for a centered Gaussian variable $h$. The total
expected cost is therefore $O(d^{3/4}+d^{2/3})=o(d)$.

\proofstep{3}{Concentration of the free energy.}
For the reference and the $N'$-dimensional system with $\cA=\{1,\dots,M\}$,
we show that
\begin{equation}
 \Var(\log Z)\le Cd,\qquad
 v_d:=\sup\E\abs{\log Z-\E\log Z}\le C\sqrt d,
 \label{I:eq:lo-variance}
\end{equation}
where the supremum is over the parameters. Apply the Gaussian Poincar\'e
inequality, with finitely many tensors, in the rows and the tensor
entries. Its right side is the expected squared gradient, which has three
parts. The gradient in the rows through the activation contributes at
most $C(M+\norm{\bG_d}_{\rm op}^2)$, because $\sum_i\rho_i^2=d$ and the
first derivative of $U^\xi$ grows at most linearly. The gradient in the
tensor entries contributes at most $Cs_d^2$, because each $h_{v,m}$ is
linear in its tensor with coefficient vector of norm at most one. For the
gradient in the rows through the response vector, write
$y=\widehat\Psi_d(\rho)$; then
\[
 \partial_{g_{ai}}h_{v,m}
 =\bigl[D\varpi(\Psi_d)^{\mathsf T}\partial_yh_{v,m}\bigr]_a\,
 U''(x_a(\rho))\,\frac{\rho_i}{d\sqrt{C_X}} .
\]
Summing the squares over $a$ and $i$ and using
$\norm\rho^2=d$, \eqref{I:eq:lo-feature-derivative} bounds the expected
contribution by $Cs_d^2(1+M/d)$. For the reference system, the tilt
$nB_N/2$ adds a row gradient of squared norm at most $C_nM/d^2$. Since
$\E\norm{\bG_d}_{\rm op}^2\le C(M+d)$ by \Cref{I:lo:opnorm} and $M\le2\alpha
N$, the variance is at most $C(M+d)+Cs_d^2(1+M/d)\le Cd$. The bound
passes to infinitely many components by Step~1, which
proves~\eqref{I:eq:lo-variance}.

\proofstep{4}{Part (ii).}
Steps~4 and~5 follow the proof of the Ghirlanda--Guerra identities in
\cite[Theorem~3.2]{PanchenkoBook}; see also \cite[Theorem~2]{Panchenko2015}.
Consider a scalar parameter $u=u_i$. In a $d$-dimensional system it
enters the Hamiltonian as $d\xi_d\,u\,A(\rho)$ with
$A=d^{-1}\sum_a\tau_i(x_a(\rho))$; for the reference system $d=N'$,
$x_a=S_a$, and $A=A_i$. The function $u\mapsto\log Z$ is convex, with
first derivative $d\xi_d\langle A\rangle$ and second derivative
$(d\xi_d)^2\langle(A-\langle A\rangle)^2\rangle$. Integrating the second
derivative over $[1,2]$ and using that $\E\langle\abs A\rangle$ is bounded
by~\eqref{I:lo:observable-bounds},
\[
 \int_1^2\E\langle(A-\langle A\rangle)^2\rangle\dd u\le\frac C{d\xi_d}.
\]
For the fluctuation of $\langle A\rangle$ with the disorder we use the
following consequence of convexity: if $f,g$ are convex and
differentiable, then for $t>0$
\[
 \abs{f'(u)-g'(u)}\le g'(u+t)-g'(u-t)
 +\frac{\abs{f-g}(u+t)+\abs{f-g}(u-t)+2\abs{f-g}(u)}t .
\]
(Bound $f'(u)$ above by $(f(u+t)-f(u))/t$ and below by
$(f(u)-f(u-t))/t$, compare with $g$, and use that $g'$ is
nondecreasing.) Apply it to $f=\log Z$ and $g=\E\log Z$ as functions of
$u$ and integrate over $u\in[1,2]$. For $0<t\le1/2$, the boundary
integrals give
\[
 \int_1^2(g'(u+t)-g'(u-t))\dd u
 =\int_{2-t}^{2+t}g'(u)\dd u-\int_{1-t}^{1+t}g'(u)\dd u
 \le4t\sup\abs{g'}\le Ctd\xi_d,
\]
where the supremum is over $[1/2,5/2]$. Together
with~\eqref{I:eq:lo-variance} this gives
$\int_1^2\E\abs{\langle A\rangle-\E\langle A\rangle}\dd u\le
Ct+4v_d/(td\xi_d)$, and the choice $t=(v_d/(d\xi_d))^{1/2}$, which is at
most $1/2$ for large $N$, gives
\[
 \int_1^2\E\abs{\langle A\rangle-\E\langle A\rangle}\dd u
 \le C\sqrt{v_d/(d\xi_d)}=O(d^{-1/8}).
\]
Together with the thermal bound, $\int_1^2\E\langle\abs{A-\E\langle A
\rangle}\rangle\dd u\to0$, uniformly in the other parameters and in
$M\in W_N$. For the reference system, \eqref{I:lo:tau-identities} gives
$A_2=X_N(\sigma,\sigma)$ and $A_1=(N/N')(b_N-1)-(n/N')B_N$, and
$(n/N')B_N=O(n/N)$ by~\eqref{I:lo:observable-bounds}, so $X_N(\sigma,\sigma)$
and $b_N$ concentrate. By~\eqref{I:lo:reference-gram}, the diagonal entry
of the reference perturbation differs from $X_N(\sigma,\sigma)/C_X$ by
$O(n/N)$ on $\Omega_N$, and both are bounded by polynomial moments off
$\Omega_N$; so it concentrates as well.

\proofstep{5}{Part (iii).}
Fix one Gaussian component, write $\lambda=s_dc_{v,m}u_{v,m}$,
$h=h_{v,m}$ and $Q=Q_{v,m}$. Gaussian integration by parts in the entries
of its tensor, conditionally on the rows (so that the dependence of $Q$ on
the rows produces no extra derivative), gives
$\E\langle fh(\rho^1)\rangle=\lambda\,\E\langle f(\sum_{\ell\le r}Q_{1\ell}
-rQ_{1,r+1})\rangle$ for a test function $f$ of the arrays of $r$
replicas, which does not depend on the tensors, and $\E\langle
h\rangle=\lambda(\E\langle Q_{11}\rangle-\E\langle Q_{12}\rangle)$.
Subtracting $\E\langle f\rangle$ times the second identity from the first
and rearranging, we obtain for $\norm f_\infty\le1$
\[
 r\abs{\mathfrak D_r(f,Q)}\le\E\langle\abs{Q_{11}-\E\langle Q_{11}\rangle}\rangle
 +\lambda^{-1}\E\langle\abs{h-\E\langle h\rangle}\rangle .
\]
The function
$u_{v,m}\mapsto\log Z$ is convex, with derivative
$s_dc_{v,m}\langle h\rangle$ and second derivative
$(s_dc_{v,m})^2\langle(h-\langle h\rangle)^2\rangle$. As in Step~4, since
$\abs{\E\langle h\rangle}\le2\lambda$, the thermal part of the second term,
integrated over $u_{v,m}\in[1,2]$, is at most $C/(s_dc_{v,m})$, and the
difference quotient inequality bounds the disorder part by
$C\sqrt{v_d}/(s_dc_{v,m})$. For each fixed component the resulting bound
$C(1+\sqrt{v_d})/(s_dc_{v,m})$ tends to zero, since $d^{1/4}/s_d=d^{-1/12}$.
For the reference system, the diagonal term tends to zero after averaging
over the parameters, because
$Q_{11}=(v_1+v_2\widehat X_{N'}(\rho(\sigma,0),\rho(\sigma,0)))^m$ is an
$m$-Lipschitz function of this diagonal entry on $[0,1]$, and the entry
concentrates by Step~4. For the $N'$-dimensional system we only need
$v_2=0$; then $Q_{11}=v_1^m$ is constant and the diagonal term vanishes.
The bound does not depend on $f$, so the supremum over $\norm f_\infty\le1$
may be taken before averaging over the parameters.

We now construct the sets $\mathcal G_N(M)$. As in
\cite[Lemma~1]{Panchenko2014Parisi}, we combine the defects in a weighted
sum; there the parameters are also chosen so that the cavity increment is
controlled, as in Step~2 of \Cref{I:lo:proof}. Enumerate the countably many
defects under consideration: the suprema over $\norm f_\infty\le1$ of the
defects $\abs{\mathfrak D_r(f,Q_{v,m})}$ of the two systems for all $r$ and
$(v,m)$
(with $v_2=0$ for the $N'$-dimensional system), and the concentration
defects $\E\langle\abs{A_i-\E\langle A_i\rangle}\rangle$ at fixed
parameters. Each defect is a measurable function of the parameters. For
fixed disorder the Hamiltonian is continuous in the parameters, because
the series defining the Gaussian part converges uniformly by Step~1, so
Gibbs averages of jointly measurable functions are jointly measurable in
the disorder and the parameters. By Tonelli's theorem $\E\langle
g\rangle$ is then measurable in the parameters for every nonnegative
jointly measurable $g$. This covers the concentration defects, since
$\abs{A_i-\E\langle A_i\rangle}$ is jointly measurable in the disorder,
the configuration, and the parameters.
For fixed parameters, $f\mapsto\mathfrak D_r(f,Q_{v,m})$ is the integral of
$f$ against a finite signed measure on the compact space of arrays of $r$
replicas, so the supremum over $\norm f_\infty\le1$ is the total variation
norm of this measure. It equals the supremum of
$\mathfrak D_r(\1_A-\1_{A^c},Q_{v,m})$ over the sets $A$ of a countable
algebra that generates the Borel sets of this space, and is therefore
measurable. Each defect $\mathsf d_i$ is bounded by a constant $\bar c_i$
independent of $N$ and $M$ (the Ghirlanda--Guerra defects by $2$, the
concentration defects by~\eqref{I:lo:observable-bounds}), and its average
over the parameters tends to zero uniformly in $M\in W_N$, by the bounds
above, which depend on $M$ only through $M\le2\alpha N$. Choose weights
$\mathsf w_i>0$ with $\sum_i\mathsf w_i\bar c_i<\infty$, and let $\epsilon_N(M)$
be the average over the parameters of $\sum_i\mathsf w_i\mathsf d_i$. By
dominated convergence, applied to the weighted sum of the suprema over
$M\in W_N$ of the averaged defects, $\bar\epsilon_N=\sup_{M\in
W_N}\epsilon_N(M)\to0$. By Markov's inequality, the set $\mathcal G_N(M)$
where $\sum_i\mathsf w_i\mathsf d_i\le\bar\epsilon_N^{1/2}$ has probability at
least $1-\bar\epsilon_N^{1/2}$, and on $\mathcal G_N(M)$ each fixed defect
$\mathsf d_i$ is at most $\bar\epsilon_N^{1/2}/\mathsf w_i$. None of these defects
involves $\Lambda$, so neither does $\mathcal G_N(M)$. This proves~(iii).

\proofstep{6}{Part (iv)(a).}
We first retain a finite set $\mathcal B$ of components $\beta=(v,m)$;
no constant below depends on $\mathcal B$. Write $s=s_{N'}$,
$\lambda_\beta=c_{v,m}u_{v,m}$, and $h_\beta=h_{v,m}$, and let $C_\varpi$ be
a common bound for the operator norm of $D\varpi(z)$ and the norm of the
bilinear map $D^2\varpi(z)$, uniform in $z$ and in the dimension. Use the
path $\rho^t=\rho(\sigma,t\varepsilon)$, $0\le t\le1$, on $S_{N'}$. Keep
the activation part of the Hamiltonian at $\rho(\sigma,\varepsilon)$
fixed, and evaluate the Gaussian part
$P_t(\sigma,\varepsilon)=s\sum_\beta\lambda_\beta h_\beta(\rho^t)$ at $\rho^t$. Let $Z_t$ be
the partition function restricted to $\varepsilon\in\mathbb B_\Lambda$ and
$\langle\cdot\rangle_t$ its Gibbs measure, and assume $N\ge2\Lambda n$. For
a replica $(\sigma^p,\varepsilon^p)$ put $\rho_p=\rho(\sigma^p,t\varepsilon^p)$,
$r_p=\rho_p/\sqrt{N'}$, $\zeta^p=\varepsilon^p/\sqrt{N'}$, and
\[
 x_{pa}=x_a(\rho_p),\quad
 \bar x_{pa}=x_a(\rho(\sigma^p,\varepsilon^p)),\quad
 \Psi_p=\Psi_{N'}(\rho_p),\quad y_p=\varpi(\Psi_p),\quad
 J_p=D\varpi(\Psi_p).
\]
The fields $\bar x_{pa}$ enter the activation part, and
$\sum_j\abs{\zeta^p_j\zeta^q_j}\le\Lambda n/N'$. A dot denotes $\partial_t$.

\proofpart{The derivative.}
By~\eqref{I:lo:tensor-field}, $F_\beta(\rho)\cdot F_\beta(\rho')$ is the
polynomial $(v_1r\cdot r'+v_2y\cdot y')^m$ in the spin arguments
$r=\rho/\sqrt{N'}$, $r'$ and the response arguments $y,y'$.
Differentiating in the first pair of arguments,
\begin{equation}\label{I:lo:pq-term}
 D^\beta_{pq}:=\partial_tF_\beta(\rho_p)\cdot F_\beta(\rho_q)
 =mK_{pq}^{m-1}\bigl(v_1\dot r_p\cdot r_q+v_2\dot y_p\cdot y_q\bigr),\qquad
 K_{pq}=v_1r_p\cdot r_q+v_2y_p\cdot y_q,
\end{equation}
and $\abs{K_{pq}}\le1$. Since $\partial_t\log Z_t=\langle\partial_tP_t\rangle_t$,
Gaussian integration by parts in the tensor entries, conditionally on the
rows, gives
\[
 \frac{\dd}{\dd t}\E\log Z_t
 =s^2\sum_\beta\lambda_\beta^2\,\E\langle D^\beta_{11}-D^\beta_{12}\rangle_t .
\]
Let $f$ be a bounded measurable function of the configurations of $r$
replicas. The derivative of $\E\langle f\rangle_t$ is
$\E\langle f\sum_{p\le r+1}a_p\partial_tP_t(\sigma^p,\varepsilon^p)\rangle_t$, with $a_p=1$
for $p\le r$ and $a_{r+1}=-r$. Integration by parts in the tensor entries,
now with $r+1$ replicas in the Gibbs average, gives
\[
 \frac{\dd}{\dd t}\E\langle f\rangle_t
 =s^2\sum_\beta\lambda_\beta^2\sum_{p\le r+1}\sum_{q\le r+2}
 a_pb_q\,\E\langle fD^\beta_{pq}\rangle_t ,
\]
with $b_q=1$ for $q\le r+1$ and $b_{r+2}=-(r+1)$, so that
$\sum_p\abs{a_p}=2r$ and $\sum_q\abs{b_q}=2(r+1)$. With finitely many
components, $\partial_tP_t$ and all derivatives in the rows used below
are bounded by polynomials in $\norm{[\bG,\bG']}_{\rm op}$, where
$[\bG,\bG']$ is the $M\times N'$ matrix with rows $(g_a,g'_a)$, and the
injective norms of the tensors, which have moments of all orders. This
justifies the differentiation under $\E$ and the integrations by parts.
Both derivatives are therefore controlled by the following bound: if $f$ is a
bounded measurable function of the configurations of $k$ replicas, which
depends neither on $t$ nor on the disorder, and $p,q\le k$, then
\begin{equation}\label{I:lo:pair-bound}
 \abs{\E\langle fD^\beta_{pq}\rangle_t}\le C_{n,\Lambda}k\norm f_\infty
 \Bigl(\frac{m^2}N+\frac{ms}{N^{3/2}}\Bigr).
\end{equation}

\proofpart{Spin and radial parts.}
We have $\dot\rho_p=(\dot\chi_p\sigma^p,\varepsilon^p)$ with
$\chi_p=\chi(t\varepsilon^p)$ and
$\dot\chi_p=-t\norm{\varepsilon^p}^2/(N\chi_p)$. Since
$N\ge2\Lambda n$, we have $1/2\le\chi_p^2\le N'/N\le2$, so
$\abs{\dot\chi_p}\le2\Lambda n/N$ and $\chi_p\le\sqrt2$. Since
$\norm{\rho_p}^2=N'$, the diagonal term $\dot r_p\cdot r_p$ vanishes, and
for $p\ne q$
\[
 \abs{\dot r_p\cdot r_q}
 =\frac{\abs{\dot\chi_p\chi_q\,\sigma^p\cdot\sigma^q
 +t\,\varepsilon^p\cdot\varepsilon^q}}{N'}\le\frac{4\Lambda n}N .
\]
So the spin part of $D^\beta_{pq}$ is at most $4\Lambda nm/N$. For the
response part, $\dot y_p=J_p\dot\Psi_p$ and
$\dot\Psi_{pa}=U''(x_{pa})\dot x_{pa}/\sqrt{C_XN'}$, where by~\eqref{I:lo:D-fields}
\[
 \dot x_{pa}=\dot\chi_pS_a(\sigma^p)+\sum_{j\le n}g'_{aj}\zeta^p_j .
\]
Put $Y^{pq}=J_p^{\mathsf T}y_q\in\R^M$, so that $\norm{Y^{pq}}\le C_\varpi$
and $\dot y_p\cdot y_q=\sum_aY^{pq}_aU''(x_{pa})\dot x_{pa}/\sqrt{C_XN'}$.
Since $\sum_aS_a(\sigma)^2\le\norm\bG_{\rm op}^2$, the radial part of
$mv_2K_{pq}^{m-1}\dot y_p\cdot y_q$ is at most
$2\Lambda nmLC_\varpi\norm\bG_{\rm op}/(N\sqrt{C_XN'})$, and
$\E\norm\bG_{\rm op}\le C\sqrt N$ by \Cref{I:lo:opnorm}. Both parts
contribute at most $C_{n,\Lambda}m\norm f_\infty/N$
to~\eqref{I:lo:pair-bound}.

\proofpart{Integration by parts in the fresh columns.}
The remaining part of $D^\beta_{pq}$ is $\sum_{a,j}g'_{aj}A^{pq}_{aj}$, where
\[
 A^{pq}_{aj}=\frac{mv_2}{\sqrt{C_XN'}}\,\zeta^p_j\,K_{pq}^{m-1}\,
 U''(x_{pa})\,Y^{pq}_a .
\]
Write $\partial_{aj}=\partial/\partial g'_{aj}$ and let
$\mathcal H_t(\sigma,\varepsilon)=\sum_aU^\xi(x_a(\rho(\sigma,\varepsilon)))
+P_t(\sigma,\varepsilon)$ be the Hamiltonian. The function $f$ does not
depend on $g'_{aj}$. Gaussian integration by parts in $g'_{aj}$ gives
\begin{equation}\label{I:lo:fresh-ibp}
 \E\Bigl\langle f\sum_{a,j}g'_{aj}A^{pq}_{aj}\Bigr\rangle_t
 =\sum_{a,j}\E\langle f\,\partial_{aj}A^{pq}_{aj}\rangle_t
 +\sum_{\ell\le k+1}\eta_\ell\sum_{a,j}
 \E\bigl\langle fA^{pq}_{aj}\,\partial_{aj}\mathcal H_t(\sigma^\ell,\varepsilon^\ell)
 \bigr\rangle_t ,
\end{equation}
where $\eta_\ell=1$ for $\ell\le k$ and $\eta_{k+1}=-k$. The terms
$\ell\le k$ come from the Gibbs densities of the replicas of $fA^{pq}$ (the
same replica when $\ell\in\{p,q\}$, another replica otherwise), and the
term $\ell=k+1$ comes from the normalization; $\sum_\ell\abs{\eta_\ell}=2k$.
Only the $a$-th field depends on $g'_{aj}$, and
\[
 \partial_{aj}x_{pa}=t\zeta^p_j,\qquad
 \partial_{aj}\bar x_{pa}=\zeta^p_j,\qquad
 \partial_{aj}\Psi_p=\frac{t\zeta^p_jU''(x_{pa})}{\sqrt{C_XN'}}\,e_a,
\]
where $e_a$ is the $a$-th unit vector of $\R^M$. In the following bounds
we use $\abs{U''},\abs{U'''}\le L$, $\abs{K_{pq}}\le1$, $t,v_2\le1$, and
$\sum_j\abs{\zeta^p_j\zeta^q_j}\le\Lambda n/N'$.

\proofpart{Derivatives of the coefficient.}
The coefficient $A^{pq}_{aj}$ depends on $g'_{aj}$ through four factors.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Through $U''(x_{pa})$ the derivative is $U'''(x_{pa})t\zeta^p_j$.
 This is the only term with the $\ell^1$ norm of $Y^{pq}$, and
 $\sum_a\abs{Y^{pq}_a}\le\sqrt M\norm{Y^{pq}}$. Its sum over $a,j$ is at
 most $mL\Lambda nC_\varpi\sqrt M/(\sqrt{C_X}N'^{3/2})$, which is
 $O_{n,\Lambda}(m/N)$ since $M\le2\alpha N$.
\item Through the cutoff Jacobian $J_p$ in $Y^{pq}_a=\sum_b(J_p)_{ba}y_{qb}$,
 the derivative of $Y^{pq}_a$ is
 $t\zeta^p_jU''(x_{pa})\,D^2\varpi(\Psi_p)[e_a,e_a]\cdot y_q/\sqrt{C_XN'}$.
 Each term $\abs{D^2\varpi(\Psi_p)[e_a,e_a]\cdot y_q}$ is at most $C_\varpi$,
 so the sum over $a$ of this Hessian trace costs a factor $M$. The sum
 over $a,j$ is at most $mL^2\Lambda nMC_\varpi/(C_XN'^2)=O_{n,\Lambda}(m/N)$.
\item Through the other response vector $y_q$, whose derivative is
 $t\zeta^q_jU''(x_{qa})J_qe_a/\sqrt{C_XN'}$, the derivative of $Y^{pq}_a$
 is $t\zeta^q_jU''(x_{qa})(J_p^{\mathsf T}J_q)_{aa}/\sqrt{C_XN'}$. Since
 $\sum_a\abs{(J_p^{\mathsf T}J_q)_{aa}}\le\norm{J_p}_{\rm F}\norm{J_q}_{\rm F}
 \le MC_\varpi^2$, the sum over $a,j$ is at most
 $mL^2\Lambda nMC_\varpi^2/(C_XN'^2)=O_{n,\Lambda}(m/N)$. When $p=q$,
 (b) and~(c) are the two derivatives of $J_p^{\mathsf T}y_p$.
\item Through the remaining tensor slots, that is, through
 $K_{pq}^{m-1}$, with
 \[
 \partial_{aj}K_{pq}=\frac{v_2t}{\sqrt{C_XN'}}
 \bigl(\zeta^p_jU''(x_{pa})Y^{pq}_a+\zeta^q_jU''(x_{qa})Y^{qp}_a\bigr),
 \]
 since the spin part of $K_{pq}$ does not depend on the rows. The two
 row vectors in each product are paired before norms are taken:
 $\sum_a\abs{Y^{pq}_a}(\abs{Y^{pq}_a}+\abs{Y^{qp}_a})\le2C_\varpi^2$, with
 no factor $M$. The sum over $a,j$ is at most
 $2m(m-1)L^2\Lambda nC_\varpi^2/(C_XN'^2)=O_{n,\Lambda}(m^2/N^2)$.
\end{enumerate}
The first sum on the right of~\eqref{I:lo:fresh-ibp} is therefore at most
$C_{n,\Lambda}\norm f_\infty m^2/N$.

\proofpart{The activation part of the Gibbs density.}
The activation part of $\partial_{aj}\mathcal H_t(\sigma^\ell,\varepsilon^\ell)$
is $(U^\xi)'(\bar x_{\ell a})\zeta^\ell_j$, and
\[
 \sum_{a,j}A^{pq}_{aj}(U^\xi)'(\bar x_{\ell a})\zeta^\ell_j
 =\frac{mv_2K_{pq}^{m-1}\,\zeta^p\cdot\zeta^\ell}{\sqrt{C_XN'}}
 \sum_aU''(x_{pa})Y^{pq}_a(U^\xi)'(\bar x_{\ell a}).
\]
By~\eqref{I:lo:class} and the growth of the derivatives of $\tau_1$ and
$\tau_2$, $\abs{(U^\xi)'(x)}\le C(1+\abs x)$. Since
$\sum_a\bar x_{\ell a}^2\le\norm{[\bG,\bG']}_{\rm op}^2$ for every
configuration, the Cauchy--Schwarz inequality bounds this sum by
$CmL\Lambda nC_\varpi(\sqrt M+\norm{[\bG,\bG']}_{\rm op})/(\sqrt{C_X}N'^{3/2})$.
By \Cref{I:lo:opnorm}, $\E\norm{[\bG,\bG']}_{\rm op}\le C\sqrt N$, so each
replica $\ell$ contributes $C_{n,\Lambda}\norm f_\infty m/N$.

\proofpart{The Gaussian part of the Gibbs density.}
Let $\Gamma_\ell=\sum_{\beta'}\lambda_{\beta'}\partial_yh_{\beta'}$, evaluated at
$\rho_\ell$, be the response gradient of the Gaussian part. Then
$\partial_{aj}P_t(\sigma^\ell,\varepsilon^\ell)=s\Gamma_\ell\cdot\partial_{aj}y_\ell
=st\zeta^\ell_jU''(x_{\ell a})(J_\ell^{\mathsf T}\Gamma_\ell)_a/\sqrt{C_XN'}$,
and
\[
 \sum_{a,j}A^{pq}_{aj}\,\partial_{aj}P_t(\sigma^\ell,\varepsilon^\ell)
 =\frac{stmv_2K_{pq}^{m-1}\,\zeta^p\cdot\zeta^\ell}{C_XN'}
 \sum_aU''(x_{pa})U''(x_{\ell a})Y^{pq}_a(J_\ell^{\mathsf T}\Gamma_\ell)_a .
\]
We bound $\Gamma_\ell$ by a pathwise envelope. By Step~1,
$\norm{\partial_yh_{v,m}}\le m\sum_{i\le m}\norm{T_{v,m,i}}_{\rm inj}$ at
all arguments in the unit balls. Hence $\norm{\Gamma_\ell}\le\mathsf W$
for every configuration, where
$\mathsf W=\sum_{v,m}\lambda_{v,m}m\sum_{i\le m}\norm{T_{v,m,i}}_{\rm inj}$
does not depend on the Gibbs measure. By~\eqref{I:eq:lo-tensor} with
$d=N'$ and $\#\cA=M$,
\[
 \E\mathsf W\le B_*\sqrt{N'+M},\qquad
 B_*=\frac52C^{1/2}\sum_{v,m}c_{v,m}\,m(m+1)\bigl(m\log(12m)\bigr)^{1/2}<\infty .
\]
The Cauchy--Schwarz inequality in $a$ bounds the last sum by
$L^2C_\varpi^2\mathsf W$, so each replica $\ell$ contributes at most
$smL^2\Lambda nC_\varpi^2\norm f_\infty\E\mathsf W/(C_XN'^2)
\le C_{n,\Lambda}\norm f_\infty ms/N^{3/2}$. Bounding the coordinates of
$J_\ell^{\mathsf T}\Gamma_\ell$ one at a time would lose a factor $\sqrt M$.

Summing over $\ell$ with the weights $\eta_\ell$ and adding the previous
parts proves~\eqref{I:lo:pair-bound}.

\proofpart{Summation over the components.}
Since $u_{v,m}\le5/2$ and $c_{v,m}=2^{-j(v)-m}$ with $j(v)\ge1$,
\[
 \sum_{v,m}\lambda_{v,m}^2m^2\le\frac{25}{4}\sum_{j\ge1}4^{-j}\sum_{m\ge1}m^24^{-m}
 =\frac{125}{81} .
\]
By~\eqref{I:lo:pair-bound} with $k=2$ and $m\le m^2$, the derivative of
$\E\log Z_t$ is at most $C_{n,\Lambda}(s^2/N+s^3/N^{3/2})$. Integrating
over $t\in[0,1]$, the complete error is bounded by
\begin{equation}
 C_{n,\Lambda}\bigl(s_{N'}^2/N+s_{N'}^3/N^{3/2}\bigr)=o(1).
 \label{I:eq:lo-cavity-perturbation}
\end{equation}
For a bounded measurable function $f$ of the spin overlaps and cavity
coordinates of $r$ replicas, \eqref{I:lo:pair-bound} applies with
$k=r+2$, and the integration by parts in the fresh columns introduces the
replica $r+3$. So
$\abs{\partial_t\E\langle f\rangle_t}\le4r(r+1)(r+2)C_{n,\Lambda}\norm f_\infty
(s^2/N+s^3/N^{3/2})$.

\proofpart{Infinitely many components and rare events.}
The bounds above do not depend on $\mathcal B$. Let $\mathcal B_K$ be the
set of the first $K$ components and
$\delta_K=s\sum_{\beta\notin\mathcal B_K}\lambda_\beta\sup_\rho\abs{h_\beta(\rho)}$.
By Step~1, $\delta_K\to0$ almost surely and in $L^1$. Truncating the
Gaussian part to $\mathcal B_K$ changes $\log Z_t$ by at most $\delta_K$,
and it changes $\langle f\rangle_t$ by at most
$\norm f_\infty\min(2,\e^{2r\delta_K}-1)$, since the Gibbs density of $r$
replicas changes by a factor in $[\e^{-2r\delta_K},\e^{2r\delta_K}]$. By
dominated convergence, the bounds pass to the full series at $t=0$ and
$t=1$. No restriction to $\Omega_N$ was used: the bounds on $\varpi$ and
its derivatives hold everywhere, and $\norm\bG_{\rm op}$,
$\norm{[\bG,\bG']}_{\rm op}$, and $\mathsf W$ enter only through their
unconditional expectations.

\proofstep{7}{Part (iv)(b).}
In the representation through the fields $x_a=S_a+\eta_a$, the
$N$-dimensional system has the activation $U^{\xi_N}(x_a)$ and the
Gaussian part $s_N\sum_\beta\lambda_\beta h_\beta$ with the response vector
$\varpi(\Psi^1)$, where
\[
 \Psi^t(\sigma)=\frac{(U'(S_a(\sigma)+t\eta_a(\sigma)))_{a\le M}}{\sqrt{C_XN}}
 \qquad(0\le t\le1).
\]
Conditionally on the rows, each Gaussian part considered below consists
of independent centered Gaussian processes on $S_N$ with covariances
$(v_1R_N(\sigma,\sigma')+v_2y(\sigma)\cdot y(\sigma'))^m$ for some response
vector $y$ with values in the unit ball. The expected log partition
function depends on the Gaussian part only through these covariances. We
retain finitely many components and pass to the limit as in Step~6, and
we make four replacements.

\proofpart{The response vector.}
Replace $\varpi(\Psi^1)$ by $\varpi(\Psi^t)$, keeping the activation at
$S_a+\eta_a$, and let $t$ run from $1$ to $0$. Define $y_p$, $J_p$,
$K_{pq}$, and $Y^{pq}$ as in Step~6, with $r_p=\sigma^p/\sqrt N$,
$\Psi_p=\Psi^t(\sigma^p)$,
$x_{pa}=S_a(\sigma^p)+t\eta_a(\sigma^p)$, and $\zeta^p=c_N\sigma^p\in\R^N$.
Then $\sum_i\abs{\zeta^p_i\zeta^q_i}\le c_N^2N=n/N'$. The spin argument
$\sigma/\sqrt N$ does not move, so~\eqref{I:lo:pq-term} has no spin or
radial part, and $\dot x_{pa}=\eta_a(\sigma^p)=\sum_ig''_{ai}\zeta^p_i$.
Hence $D^\beta_{pq}=\sum_{a,i}g''_{ai}A^{pq}_{ai}$ with
\[
 A^{pq}_{ai}=\frac{mv_2}{\sqrt{C_XN}}\,\zeta^p_i\,K_{pq}^{m-1}\,
 U''(x_{pa})\,Y^{pq}_a ,
\]
the coefficient of Step~6 with $\varepsilon^p/\sqrt{N'}$ replaced by
$c_N\sigma^p$ and $N'$ replaced by $N$ in the normalization of the
response vector. Integrate by parts in the entries $g''_{ai}$ of
$\bG''$. Identity~\eqref{I:lo:fresh-ibp} holds with
$\partial_{g''_{ai}}x_{pa}=t\zeta^p_i$, and the derivative of the
activation field $\bar x_{\ell a}=S_a(\sigma^\ell)+\eta_a(\sigma^\ell)$ is $\zeta^\ell_i$. The bounds (a)--(d)
on the coefficient and the bounds on the activation and Gaussian parts
of the Gibbs density hold as in Step~6, with three changes: $\Lambda n/N'$
becomes $n/N'$; $\norm{[\bG,\bG']}_{\rm op}$ becomes
$\norm\bG_{\rm op}+c_N\sqrt N\norm{\bG''}_{\rm op}$, which bounds
$\norm{(\bar x_{\ell a})_a}$ and has expectation at most $C\sqrt N$; and
$\mathsf W$ is formed with the tensors of dimension $N+M$, so
$\E\mathsf W\le B_*\sqrt{N+M}$. Thus~\eqref{I:lo:pair-bound} holds with
$C_n$ and $s=s_N$, and the summation of Step~6 bounds the change of
$\E\log Z$ by $C_n(s_N^2/N+s_N^3/N^{3/2})$.

\proofpart{Normalization and scaling.}
At $t=0$ the response vector is $y^0=\varpi(\Psi^0)$, while that of the
reference perturbation is $y^{\rm ref}=\varpi(\Psi^{\rm ref})$ with
$\Psi^{\rm ref}(\sigma)=(U'(\sqrt{N'/N}\,S_a(\sigma)))_a/\sqrt{C_XN'}$ (see
\Cref{I:lo:perturbations}). The two differ in the normalization ($N$
instead of $N'$) and in the factor $\sqrt{N'/N}$ in the argument of $U'$.
Since $1/\sqrt N-1/\sqrt{N'}\le n/(2N^{3/2})$,
$\abs{U'(\sqrt{N'/N}\,S)-U'(S)}\le L\abs Sn/(2N)$, and
$\norm{(U'(S_a))_a}\le L(\sqrt M+\norm\bG_{\rm op})$, and since $\varpi$ is
$C_\varpi$-Lipschitz,
\[
 \sup_\sigma\norm{y^0(\sigma)-y^{\rm ref}(\sigma)}\le\delta_N,\qquad
 \delta_N=\frac{C_\varpi Ln(\sqrt M+\norm\bG_{\rm op})}{\sqrt{C_X}N^{3/2}},
 \qquad \E\delta_N\le\frac{Cn}N .
\]
All response vectors lie in the unit ball, and
$\abs{k^m-k'^m}\le m\abs{k-k'}$ for $k,k'\in[-1,1]$, so the two
covariances of each component differ by at most $2m\delta_N$. Let
$h^0_\beta$ and $h^{\rm ref}_\beta$ be conditionally independent Gaussian
processes with these covariances, and interpolate with
$\sqrt{1-t}\,h^0_\beta+\sqrt t\,h^{\rm ref}_\beta$. Gaussian integration by
parts gives the derivative
$(s_N^2/2)\sum_\beta\lambda_\beta^2\E\langle\Delta Q^\beta_{11}-\Delta Q^\beta_{12}\rangle$,
where $\Delta Q^\beta$ is the difference of the two covariances. Its absolute
value is at most $2s_N^2\E\delta_N\sum_\beta\lambda_\beta^2m=O_n(s_N^2/N)$.

\proofpart{The strengths.}
The derivative of the expected log partition function in $s$ is
$\sum_\beta\lambda_\beta\E\langle h_\beta\rangle
=s\sum_\beta\lambda_\beta^2\E\langle Q^\beta_{11}-Q^\beta_{12}\rangle$, by
integration by parts, hence $O(s)$. Since
$\abs{s_{N'}-s_N}\le nN^{-2/3}$, changing $s_N$ to $s_{N'}$ costs
$O(nN^{-1/3})$. The derivative in $\xi$ is
$\E\langle\sum_a(u_1\tau_1+u_2\tau_2)(x_a)\rangle$, which is at most
$C(M+\E\norm\bG_{\rm op}^2+c_N^2N\E\norm{\bG''}_{\rm op}^2)=O(N)$. Since
$\abs{\xi_{N'}-\xi_N}\le nN^{-5/4}$, changing $\xi_N$ to $\xi_{N'}$ costs
$O(nN^{-1/4})$. As in Step~6, no restriction to $\Omega_N$ is needed.

\proofstep{8}{Part (v).}
When rows are added, the response vector gains coordinates, and we
realize the tensors of the system with $M$ rows as the restrictions of
those of the system with $M+\pi$ rows to the old response coordinates.
On the event $\Omega'_N$ of \Cref{I:lo:perturbations}, which depends only on
the rows and on $\pi$, the map $\varpi$ is the identity for the old and
the new response vectors, by the choice of $C_X$. There the Gaussian part
of the perturbation changes by a centered Gaussian field that is linear
in the tensor entries involving a new coordinate, and these entries are
independent of the old ones. Since the logarithm of a Gibbs average of
$\e^{h}$ is at least the Gibbs average of $h$, averaging over these
entries shows that this change has a nonnegative effect on the expected
log partition function. On the complement, the change of the log
partition function is at most $s_{N'}\sum_{v,m}c_{v,m}u_{v,m}$ times the
suprema of the old and new components in absolute value, whose second
moment is at most $CN^2$ by Step~1, while
$\Prob(\Omega_N'^{\,c})\le C_n\e^{-N/2}$; by the Cauchy--Schwarz
inequality the complement contributes $o(1)$. The added rows carry the
activation $U^{\xi_{N'}}$. Since
$\abs{\tau_i(x)}\le C_\tau(1+x^2)$, $u_1\le5/2$, $u_2\ge0$, and $\tau_2\ge0$, we have
$U^{\xi_{N'}}\ge U-c(1+x^2)$ with $c=4C_\tau\xi_{N'}$, and $c\le1$ for $N$
large; the expected logarithmic increment is monotone in the activation.
The fields $y_i$ of the added rows are standard Gaussian for each
configuration and independent of $\langle\cdot\rangle_{N'}$. Conditionally
on $\pi$, apply \Cref{I:lo-trunc} to $\langle\cdot\rangle_{N'}$ with
$V_2=\sum_{i\le\pi}U(y_i)$, $V_1=\sum_{i\le\pi}[U(y_i)-c(1+y_i^2)]$,
$A=\pi U_{\max}$, and $Y=(C_0+1)\sum_{i\le\pi}(1+y_i^2)$. Then
$\E[\langle Y\rangle^2]\le\E\langle Y^2\rangle\le6(C_0+1)^2\pi^2$, and
$\e^{V_2}-\e^{V_1}\le\e^{\pi U_{\max}^+}c\sum_{i\le\pi}(1+y_i^2)$ has
expectation at most $2\pi c\,\e^{\pi U_{\max}^+}$. Averaging over
$\pi\sim\mathrm{Poi}(\alpha n)$, whose exponential moments are finite, we
obtain for every $T>0$
\[
 0\le\E\log\Big\langle\e^{\sum_{i\le\pi}U(y_i)}\Big\rangle_{N'}
 -\E\log\Big\langle\e^{\sum_{i\le\pi}[U(y_i)-c(1+y_i^2)]}\Big\rangle_{N'}
 \le C_n\bigl(c\,\e^T+T^{-1}\bigr),
\]
uniformly in the Gibbs measure. Choosing $T=T_N\to\infty$ so slowly that
$\xi_{N'}\e^{T_N}\to0$, we see that replacing $U^{\xi_{N'}}$ by $U$ on the
added rows costs $o(1)$. This proves the first assertion of~(v).

For the uniform lower bound, take $\Lambda=2$ in the coordinate term.
After~\eqref{I:eq:lo-cavity-perturbation}, \Cref{I:lo-perturb}(iv)(b) and the
interpolation of \Cref{I:lo:cavity-terms}, whose errors are uniform in the
parameters and in $M\in W_N$, the coordinate term is at least the
difference~\eqref{I:lo:coordinate-N} minus $o(1)$. Jensen's inequality, for
the Gibbs average and for the normalized restriction of $\nu_n$ to the
centered ball $\mathbb B_2$, bounds the logarithm of the numerator below by
$\log\nu_n(\mathbb B_2)-C_n\langle1+\abs{b_N}\rangle$, whose expectation is
at least $-C_n$ by~\eqref{I:lo:observable-bounds}. Jensen's inequality in
the field $y$ bounds the expected logarithm of the denominator above by
$\E\log\langle\e^{nX_N(\sigma,\sigma)/2}\rangle\le
n\E\sup_\sigma X_N(\sigma,\sigma)/2\le C_n$. By the first assertion of~(v)
and Jensen's inequality for the fresh rows, the row term is at least
$\alpha n\,\E U(G)-o(1)\ge-C_n$. Combining these bounds proves the lower
bound in the last assertion of~(v) for $N\ge N_0(n)$. For the upper bound
on the absolute value, for any number of rows $\abs{\E\log Z}\le
C(d+\#\cA)+Cs_d^2$ in each system: without its Gaussian part, the
Hamiltonian is at most $C(\#\cA+\norm{\bG_d}_{\rm op}^2)+C_n\#\cA/d$ in
absolute value, and Jensen's inequality in the tensors bounds the effect
of the Gaussian part between $0$ and $Cs_d^2$.
\end{proof}

\begin{proof}[Proof of \Cref{I:lo-precision}]
We fix the perturbation parameters and the number $M\le2\alpha N$ of rows.
The Gibbs measure $\langle\cdot\rangle_{\rm ref}$ has density proportional
to $\e^{H}$ with respect to $\mu_N$, where
\[
 H(\sigma)=\sum_{a\le M}U^\xi(S_a(\sigma))+P(\sigma)
 +\frac n{2N'}\sum_{a\le M}U''(S_a(\sigma)),\qquad\xi=\xi_{N'},
\]
$P(\sigma)$ is the Gaussian part of the perturbation of the
$N'$-dimensional system evaluated at $\rho(\sigma,0)$, and the last sum is
the tilt $nB_N/2$. The row $g_a$ enters $H$ through
$S_a=g_a\cdot\sigma/\sqrt{N'}$ and, in $P$, through the response
coordinate $U'(x_a)/\sqrt{C_XN'}$ with $x_a=g_a\cdot\sigma/\sqrt N$.
Hence $\partial_{g_{ai}}H(\sigma)=(\sigma_i/\sqrt{N'})\,\phi_a(\sigma)$
with
\begin{align*}
 \phi_a&=(U^\xi)'(S_a)+\frac n{2N'}U'''(S_a)+\psi_a,\\
 \psi_a&=\sqrt{\frac{N'}N}\,\frac{U''(x_a)}{\sqrt{C_XN'}}\,
 s_{N'}\sum_{v,m}c_{v,m}u_{v,m}\bigl[D\varpi(\Psi_{N'})^{\mathsf T}
 \partial_yh_{v,m}\bigr]_a ,
\end{align*}
all evaluated at $\sigma$ and $\rho(\sigma,0)$. Since
$S_aU'(S_a)=N'^{-1/2}\sum_ig_{ai}\sigma_iU'(S_a)$, Gaussian integration by
parts in $g_{ai}$, conditionally on all other variables, gives
\[
 \E\langle S_aU'(S_a)\rangle_{\rm ref}
 =\frac N{N'}\,\E\Bigl[\langle U''(S_a)\rangle_{\rm ref}
 +\langle U'(S_a)\phi_a\rangle_{\rm ref}
 -\bigl\langle R_N(\sigma^1,\sigma^2)\,U'(S_a(\sigma^1))\,
 \phi_a(\sigma^2)\bigr\rangle_{\rm ref}\Bigr].
\]
The first term comes from differentiating $U'(S_a)$, and the other two
from differentiating the Gibbs density; we used $\sum_i\sigma_i^2=N$ and
$\sum_i\sigma^1_i\sigma^2_i=NR_N(\sigma^1,\sigma^2)$.

We justify the integration by parts. Write
$h_{v,m}(\rho)=H_{v,m}(\rho,\widehat\Psi_{N'}(\rho))$, where
$H_{v,m}(\rho,y)=\langle T_{v,m},F_{v,m}(\rho,y)\rangle$ and
$F_{v,m}(\rho,y)$ is~\eqref{I:lo:tensor-field} with $\widehat\Psi_d(\rho)$
replaced by $y$. For $\rho\in S_{N'}$ and $\norm y\le1$, the derivative
$\partial_yH_{v,m}(\rho,y)$ has norm at most
$\mathcal I_{v,m}=m\sum_i\norm{T_{v,m,i}}_{\rm inj}$, as in Step~1 of the
previous proof. By~\eqref{I:eq:lo-tensor} and Minkowski's inequality,
$\mathcal I=\sum_{v,m}c_{v,m}\mathcal I_{v,m}$ is square integrable, and it
does not depend on the rows. Since $\widehat\Psi_{N'}$ takes values in the
unit ball, $D\varpi$ is bounded, $\abs{U''}\le L$, and
$\abs{\sigma_i}\le\sqrt N$, the derivative in $g_{ai}$ of the term of
index $(v,m)$ of $P$ is bounded by $C_Ns_{N'}c_{v,m}\mathcal I_{v,m}$,
uniformly in $\sigma$ and $g_{ai}$. By the Weierstrass M-test, $P$ is
continuously differentiable in $g_{ai}$, jointly continuous with its
derivative in $(\sigma,g_{ai})$, and its derivative is the termwise one;
the other two parts of $H$ are $C^1$ in $g_{ai}$ since $U\in C^4$.
Differentiating under the integral over the compact sphere $S_N$ shows
that $\mathsf F(g_{ai})=\langle\sigma_iU'(S_a)\rangle_{\rm ref}$, with all
other variables fixed, is $C^1$ with the derivative used above. By
$\abs{\sigma_i}\le\sqrt N$, $\abs{S_a}\le\norm{g_a}$, and the growth bounds
in~\eqref{I:lo:class}, $\abs{\mathsf F}+\abs{\mathsf F'}\le
C_N(1+\norm{g_a})^2(1+\mathcal I)$, which is integrable because $\mathcal
I$ is independent of the rows. Hence Stein's lemma $\E[g\mathsf F(g)]=
\E[\mathsf F'(g)]$ for a standard Gaussian $g$, valid for absolutely
continuous $\mathsf F$ with $\E\abs{\mathsf F'(g)}<\infty$, applies
conditionally on the other variables, and Fubini's theorem gives the
display.

Summing over $a\le M$, dividing by $N$, and writing $\phi_a=U'(S_a)+e_a$,
the definitions in~\eqref{I:lo:observables} give
\begin{multline*}
 \E\langle b_N\rangle_{\rm ref}-1-\E\langle X_N(\sigma,\sigma)\rangle_{\rm ref}
 +\E\langle R_N(\sigma^1,\sigma^2)X_N(\sigma^1,\sigma^2)\rangle_{\rm ref}\\
 =\frac1{N'}\sum_{a\le M}\E\Bigl[\langle U'(S_a)e_a\rangle_{\rm ref}
 -\bigl\langle R_N(\sigma^1,\sigma^2)\,U'(S_a(\sigma^1))\,
 e_a(\sigma^2)\bigr\rangle_{\rm ref}\Bigr].
\end{multline*}
Since $\abs{R_N}\le1$, the Cauchy--Schwarz inequality over $a$ bounds the
right side by
\[
 \frac2{N'}\,\E\Bigl[\sup_\sigma\norm{U'(S(\sigma))}\,
 \sup_\sigma\norm{e(\sigma)}\Bigr],
\]
with Euclidean norms over $a\le M$. We bound the factors separately,
using $\sum_aS_a^2\le\norm\bG_{\rm op}^2$ and $\E\norm\bG_{\rm op}^2\le
C(M+N)$ (\Cref{I:lo:opnorm}).
\begin{enumerate}[label=\textup{(\alph*)}]
\item Since $\abs{U'(x)}\le L(1+\abs x)$,
 $\sup_\sigma\norm{U'(S(\sigma))}^2\le2L^2(M+\norm\bG_{\rm op}^2)$.
\item The scalar perturbation contributes
 $\xi(u_1\tau_1'+u_2\tau_2')(S_a)$ to $e_a$. Since
 $\tau_1'=U'+xU''-U'''$ and $\tau_2'=2U'U''$ grow at most linearly, its
 norm is at most $C\xi(M+\norm\bG_{\rm op}^2)^{1/2}$.
\item The tilt contributes $\frac n{2N'}U'''(S_a)$, of norm at most
 $nL\sqrt M/(2N')$.
\item The Gaussian part contributes $\psi_a$. Since $D\varpi$ is bounded,
 $u_{v,m}\le5/2$ and $\abs{U''}\le L$, we have $\norm\psi\le
 Cs_{N'}N^{-1/2}\sum_{v,m}c_{v,m}\sup_\rho\norm{\partial_yh_{v,m}(\rho)}$.
 By~\eqref{I:eq:lo-feature-derivative} and the Cauchy--Schwarz inequality
 with the summable weights $c_{v,m}$,
 $\E\sup_\sigma\norm{\psi(\sigma)}^2\le Cs_{N'}^2(N'+M)/N$.
\end{enumerate}
Since $M\le2\alpha N$, the right side is at most
$CN^{-1}(CN)^{1/2}(\xi_{N'}^2N+n^2/N+s_{N'}^2)^{1/2}\le
C_n(\xi_{N'}+N^{-1}+s_{N'}N^{-1/2})$, uniformly in the parameters and in
$M\in W_N$. This tends to zero, since $\xi_{N'}=N'^{-1/4}$ and
$s_{N'}=N'^{1/3}$.
\end{proof}

\begin{proof}[Proof of \Cref{I:lo-cont}]
We divide the proof into four steps.

\proofstep{1}{Reduction to the arrays.}
Let $\mathsf S$ be the closed set of arrays in which the $R$- and
$X$-blocks are positive semidefinite; all arrays of the random measures
and their limits lie in $\mathsf S$. By~\ref{I:lo:G}, for every $r$ and
every bounded measurable function $\Phi$ of the arrays of $r$ replicas and
of the values of the fields at these replicas,
$\E\langle\Phi\rangle=\E\langle\bar\Phi(\mathbf A_r)\rangle$. If $\Phi$ is
continuous, then $\bar\Phi$ is continuous on $\mathsf S$, since centered
Gaussian laws depend continuously on their covariance matrices. Hence
$\E\langle\Phi\rangle$ converges under convergence of the
finite-dimensional distributions of the arrays, and its limit depends only
on the limiting law.

\proofstep{2}{Moment bounds.}
Write $W(\rho)=\int_{\mathbb B_\Lambda}\nu_n(\dd\varepsilon)
\e^{\varepsilon\cdot z(\rho)-(\norm\varepsilon^2-n)(\mathsf b(\rho)-1)/2}$,
so that $\mathcal N_\Lambda=\langle W\rangle$. On the fixed ball,
$W\le\exp\{\sqrt{\Lambda n}\norm{z(\rho)}+C_{n,\Lambda}(1+\abs{\mathsf
b(\rho)})\}$, and Jensen's inequality for the normalized restriction of
$\nu_n$ to the centered ball gives
$W\ge\nu_n(\mathbb B_\Lambda)\exp\{-C_{n,\Lambda}(1+\abs{\mathsf
b(\rho)})\}$. Under $\mathsf N_{\mathbf a}$, $z(\rho^1)$ has the law
$N(0,X_{11}I_n)$, and $\E\e^{c\norm z}\le2^n\e^{nc^2X_{11}/2}$ for such a
vector. By~\ref{I:lo:G}, applied to truncations and by monotone convergence,
and by the moment hypothesis, $\E\langle W^q\rangle$ and $\E\langle
W^{-q}\rangle$ are bounded along the sequence for every fixed $q\ge1$. By
Jensen's inequality, $\langle W\rangle^{\pm q}\le\langle W^{\pm q}\rangle$,
so $\E[\mathcal N_\Lambda^q+\mathcal N_\Lambda^{-q}]$ is bounded as well.
The same holds for $\mathcal D=\langle\e^{y}\rangle$, since $y(\rho^1)$ has
the law $N(0,nX_{11})$ under $\mathsf N_{\mathbf a}$.

\proofstep{3}{Parts (i) and (ii).}
Let $T\ge1$, put $W_T=\min\{W,T\}$ and $\mathcal N_T=\langle W_T\rangle$.
Then $0\le\log\mathcal N_\Lambda-\log\mathcal N_T\le(\mathcal
N_\Lambda-\mathcal N_T)/\mathcal N_T$, with $\mathcal N_\Lambda-\mathcal
N_T\le\langle W^2\rangle/T$ and
$\mathcal N_T\ge\langle\min\{W,1\}\rangle$, whose negative moments are
bounded by Step~2. By the Cauchy--Schwarz inequality,
$\E\abs{\log\mathcal N_\Lambda-\log\mathcal N_T}\le C/T$ uniformly along
the sequence. Next let $0<\delta<1$, and let $P$ be a polynomial with
$\abs{P(x)-\log\max\{x,\delta\}}\le\delta$ on $[0,T]$. Since
$\mathcal N_T\in(0,T]$ and $\Prob(\mathcal N_T<\delta)\le\delta^2\E
\mathcal N_T^{-2}$, the moment bounds of Step~2 give
\[
 \E\abs{\log\mathcal N_T-P(\mathcal N_T)}
 \le\delta+\E\bigl[(\abs{\log\mathcal N_T}+\abs{\log\delta})
 \1_{\{\mathcal N_T<\delta\}}\bigr]\le\delta+C\delta\abs{\log\delta},
\]
uniformly along the sequence. Finally, $\E[\mathcal N_T^j]=\E\langle
\prod_{\ell\le j}W_T(\rho^\ell)\rangle$ is the expectation of a bounded
continuous function of the arrays of $j$ replicas and of the values of
$z$ at them, so it converges by Step~1, with a limit that depends only on
the limiting law. Letting $N\to\infty$, then $\delta\to0$ and $T\to\infty$,
proves the assertion of~(i) for $\mathcal N_\Lambda$; the denominator
$\mathcal D$ is treated in the same way. For~(ii), the expectation of a
bounded continuous function $F$ of the arrays and the cavity coordinates
of $r$ replicas under the cavity measure is $\E[\langle\Phi_F\rangle/
\mathcal N_\Lambda^r]$, where
\[
 \Phi_F=\int_{\mathbb B_\Lambda^r}F\prod_{\ell\le r}
 \e^{\varepsilon^\ell\cdot z(\rho^\ell)-(\norm{\varepsilon^\ell}^2-n)
 (\mathsf b(\rho^\ell)-1)/2}\nu_n(\dd\varepsilon^\ell)
\]
satisfies $\abs{\Phi_F}\le\norm F_\infty\prod_\ell W(\rho^\ell)$. Let
$\Phi_F^T$ be defined in the same way with each factor multiplied by
$W_T(\rho^\ell)/W(\rho^\ell)$; it is a bounded continuous function of the
arrays and of the values of $z$ at the $r$ replicas, and
$\abs{\Phi_F^T}\le\norm F_\infty\prod_\ell W_T(\rho^\ell)$. Replacing one
factor at a time gives
$\abs{\langle\Phi_F\rangle-\langle\Phi_F^T\rangle}\le
r\norm F_\infty\mathcal N_\Lambda^{r-1}(\mathcal N_\Lambda-\mathcal N_T)$,
and
$\abs{\mathcal N_\Lambda^{-r}-\mathcal N_T^{-r}}\langle\abs{\Phi_F^T}\rangle
\le r\norm F_\infty(\mathcal N_\Lambda-\mathcal N_T)/\mathcal N_T$. As
above, both errors are at most $C/T$ in expectation, uniformly along the
sequence. Finally,
$\abs{\langle\Phi_F^T\rangle}/\mathcal N_T^r\le\norm F_\infty$, and
replacing $x\mapsto x^{-r}$ by a polynomial that approximates
$\max\{x,\delta\}^{-r}$ within $\delta$ on $[0,T]$ costs at most
$\norm F_\infty(T^r\delta+3\Prob(\mathcal N_T<\delta))$ in expectation.
The expectations
$\E[\langle\Phi_F^T\rangle\mathcal N_T^j]=\E\langle\Phi_F^T(\rho^1,\dots,\rho^r)
\prod_{\ell=r+1}^{r+j}W_T(\rho^\ell)\rangle$ converge by Step~1, and
letting $N\to\infty$, then $\delta\to0$ and $T\to\infty$ proves~(ii).

\proofstep{4}{Part (iii).}
A quadratic lower bound on $U$ suffices; negative exponential moments of
$U$ are not needed. Fix $\pi$ and $T>0$, and put $U_T=\max\{U,-2T\}$.
Apply \Cref{I:lo-trunc} with $V_1=\sum_{i\le\pi}U(y_i)$,
$V_2=\sum_{i\le\pi}U_T(y_i)$, $A=\pi U_{\max}^+$, and
$Y=C_0\sum_{i\le\pi}(1+y_i^2)$; by~\ref{I:lo:G} and $R(\rho,\rho)=1$, each
$y_i(\rho)$ is standard Gaussian for one replica, so
$\E[\langle Y\rangle^2]\le\E\langle Y^2\rangle\le6C_0^2\pi^2$. Since
$0\le\e^{U_T}-\e^U\le\e^{-2T}$ and all activations are at most
$U_{\max}^+$, writing $\e^{V_2}-\e^{V_1}$ as a telescoping sum over the
rows gives $\e^{V_2}-\e^{V_1}\le\pi\e^{(\pi-1)U_{\max}^+}\e^{-2T}$. Hence
\[
 0\le\E\log\langle\e^{V_2}\rangle-\E\log\langle\e^{V_1}\rangle
 \le\pi\e^{(\pi-1)U_{\max}^+}\e^{-T}+\frac{C\pi^2}T
\]
uniformly over the random measures. For fixed $T$ and $\pi$ the weight
$\e^{V_2}$ lies between $\e^{-2\pi T}$ and $\e^{\pi U_{\max}^+}$ and is a
bounded continuous function of the values of $y_1,\dots,y_\pi$, so the
argument of Step~3, with $\log$ approximated by polynomials on this
compact interval, applies to it. Letting $T\to\infty$ proves~(iii) for a
fixed number of rows. For a Poisson number of rows, independent of the
other variables, the bounds above are integrable in $\pi$, and
$\abs{\E\log\langle\e^{V_1}\rangle}\le C(1+\pi)$ given $\pi$, so dominated
convergence applies.

Finally, if $\E\langle\abs{\mathsf b-\bar b_N}\rangle\to0$ and $\bar b_N\to
b_\infty$, then the arrays with $\mathsf b$ and with $\mathsf b$ replaced
by $b_\infty$ have the same limiting finite-dimensional distributions, and
the random measures with the constant $b_\infty$ satisfy the hypotheses of
the lemma. Since the limits depend only on the limiting law, $\mathsf b$
may be replaced by $b_\infty$.
\end{proof}

\chapter{Proof of the Parisi formula}\label{I:sec:parisi}

In this chapter we prove \Cref{I:thm:parisi}: for $U$ in class~\ref{I:class-A}
or class~\ref{I:class-B}, $F_N(U)\to\cP_*(U)$ and $f_N(U)\to\cP_*(U)$ in
probability, the infimum defining $\cP_*(U)$ is attained, and every
minimizer $\gamma$ satisfies
\begin{equation}\label{I:pp:rU}
 Q_\gamma\le r_U,\qquad r_U=\frac{2\alpha C_U}{1+2\alpha C_U},
\end{equation}
where $C_U$ is the constant of \Cref{I:lo-phi-cont}. In class~\ref{I:class-A},
$C_U\le C^{\rm A}_U=\norm{U'}_\infty^2/2$, and since $x\mapsto x/(1+x)$ is
increasing, $r_U\le\alpha\norm{U'}_\infty^2/(1+\alpha\norm{U'}_\infty^2)$, as
stated in \Cref{I:thm:parisi}. We combine the upper
bound of \Cref{I:sec:upper} (\Cref{I:up-soft}, which applies to every
activation of class~\ref{I:class-A}) with the lower bound of
\Cref{I:sec:lower} (\Cref{I:lo-lower}). The lower bound was proved under the
additional smoothness~\eqref{I:lo:class}; \Cref{I:pp:mollify} removes it by
mollification. The upper bound requires a bounded first derivative, which
may fail in class~\ref{I:class-B}; there we approximate $U$ from above by
the activations $-T+\log(1+\e^{U+T})$, which belong to
class~\ref{I:class-A}. Convergence in probability follows from the Gaussian
Poincar\'e inequality and the operator-norm bound of \Cref{I:lo:opnorm}.
Finally, the truncation lemma (\Cref{I:pp:truncation}) reduces the
infimum to the compact class $\cU_{r_U}$, on which $\cP_U$ is continuous,
and places every minimizer in $\cU_{r_U}$.

\section{Mollification}\label{I:pp:mollification}

Fix an even smooth probability density $\vartheta$ on $\R$ supported in
$[-1,1]$, and for $0<\epsilon\le1$ put
$\vartheta_\epsilon(x)=\epsilon^{-1}\vartheta(x/\epsilon)$ and
$U_\epsilon=U*\vartheta_\epsilon$.

\begin{lemma}\label{I:pp:mollify}
Let $U$ belong to class~\ref{I:class-A} or class~\ref{I:class-B}, and put
$\delta_\epsilon=\epsilon^2\norm{U''}_\infty/2$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $U_\epsilon$ satisfies~\eqref{I:lo:class} and belongs to the same
 class as $U$.
\item $\abs{U_\epsilon(x)-U(x)}\le\delta_\epsilon$ for all $x\in\R$.
\item For every $N$, pointwise in the disorder,
 $\abs{f_N(U_\epsilon)-f_N(U)}\le\alpha_N\delta_\epsilon$, where
 $\alpha_N=M_N/N$. For every $\gamma\in\cU$,
 $\abs{\cP_{U_\epsilon}(\gamma)-\cP_U(\gamma)}\le\alpha\delta_\epsilon$;
 consequently $\abs{\cP_*(U_\epsilon)-\cP_*(U)}\le\alpha\delta_\epsilon$.
\end{enumerate}
\end{lemma}

\begin{proof}
We prove the three parts in order.

\proofpart{Proof of (a).} The function $U_\epsilon$ is smooth, and for $2\le j\le4$ its
derivative $U_\epsilon^{(j)}=U''*\vartheta_\epsilon^{(j-2)}$ is bounded by
$\norm{U''}_\infty\norm{\vartheta_\epsilon^{(j-2)}}_{L^1}$; these bounds
depend on $\epsilon$, which is allowed in~\eqref{I:lo:class}. Since
$\vartheta_\epsilon$ is a probability density supported in $[-1,1]$, we
have $\sup U_\epsilon\le\sup U$, $\norm{U_\epsilon''}_\infty\le
\norm{U''}_\infty$, $\norm{U_\epsilon'}_\infty\le\norm{U'}_\infty$, and
$\abs{U_\epsilon'(x)}\le\sup_{\abs y\le1}\abs{U'(x-y)}\le\abs{U'(0)}
+\norm{U''}_\infty(1+\abs x)$. Convolution with a nonnegative kernel
preserves concavity. Hence $U_\epsilon$ belongs to the class of $U$ and
satisfies~\eqref{I:lo:class}, with $L$ chosen large in terms of
$\abs{U_\epsilon(0)}$, $\abs{U'(0)}$, $\norm{U''}_\infty$, and $\epsilon$.

\proofpart{Proof of (b).} By Taylor's formula, $U(x-y)=U(x)-U'(x)y+\frac12U''(\bar x)y^2$ for
some $\bar x$ between $x$ and $x-y$. Integrating against
$\vartheta_\epsilon(y)\dd y$, the linear term vanishes because
$\vartheta_\epsilon$ is even, and the quadratic term is at most
$\frac12\norm{U''}_\infty\int y^2\vartheta_\epsilon(y)\dd y\le
\delta_\epsilon$.

\proofpart{Proof of (c).} By (b), $\e^{-M_N\delta_\epsilon}\le Z_N(U_\epsilon)/Z_N(U)\le
\e^{M_N\delta_\epsilon}$, which gives the first assertion. For the second,
\eqref{I:pf:supcontract}, which holds for every $\gamma\in\cU$ since $U$ and
$U_\epsilon$ belong to the same class by (a), and (b) give
$\abs{u_\gamma(0,0;U_\epsilon)-u_\gamma(0,0;U)}\le\delta_\epsilon$. The
entropy term does not depend on the activation, so
$\abs{\cP_{U_\epsilon}(\gamma)-\cP_U(\gamma)}\le\alpha\delta_\epsilon$, and
taking the infimum over $\gamma$ gives the last assertion.
\end{proof}

\section{Truncation near \texorpdfstring{$q=1$}{q=1}}\label{I:pp:truncation-sec}

The functional $\cP_U$ is continuous on each compact class $\cU_r$,
$r<1$, by~\eqref{I:lo-phi-lip}, but $\cU$ is not compact: mass of an order
parameter can escape to $q=1$. When the mass above the level $r_U$
of~\eqref{I:pp:rU} is moved down to $r_U$, the energy term rises,
measured against $(1-\gamma(s))\dd s$ on $[r_U,1]$, at rate at most
$\alpha C_U$, and the entropy falls at rate at least $s/(2(1-s))$, which
exceeds $\alpha C_U$ for $s>r_U$. The next lemma is the
analogue for $\cP_U$ of a fact about the spherical mixed $p$-spin model, whose
Parisi formula was proved in \cite{Talagrand2006Spherical,Chen2013}: its
Parisi measures are supported in an interval $[0,q_1]$ with $q_1<1$
depending only on the model (see the discussion in
\cite{Talagrand2006Spherical} and \cite[Section~5]{AuffingerChenProperties}).

\begin{lemma}\label{I:pp:truncation}
Let $U$ belong to class~\ref{I:class-A} or class~\ref{I:class-B}, and let
$r_U$ be as in~\eqref{I:pp:rU}. For $\gamma\in\cU$ let
$\widehat\gamma=\gamma$ on $[0,r_U)$ and $\widehat\gamma=1$ on
$[r_U,1]$. Then $\widehat\gamma\in\cU_{r_U}$ and
\begin{equation}\label{I:pp:truncation-gain}
 \cP_U(\widehat\gamma)-\cP_U(\gamma)
 \le-\int_{r_U}^1(1-\gamma(s))\Big(\frac s{2(1-s)}-\alpha C_U\Big)\dd s
 \le0 .
\end{equation}
The inequality $\cP_U(\widehat\gamma)\le\cP_U(\gamma)$ is strict if
$Q_\gamma>r_U$. Consequently $\cP_*(U)=\inf_{\gamma\in\cU_{r_U}}\cP_U(\gamma)$,
and every minimizer $\gamma$ of $\cP_U$ satisfies $Q_\gamma\le r_U$.
\end{lemma}

\begin{proof}
Since $\gamma\le1$, the function $\widehat\gamma$ is nondecreasing and
right-continuous, and it equals one on $[r_U,1]$; so
$\widehat\gamma\in\cU_{r_U}$. Moreover
$\widehat\gamma-\gamma=(1-\gamma)\1_{[r_U,1]}\ge0$, and $1-\gamma(s)=0$ for
$s\ge Q_\gamma$. We divide the rest of the proof into three steps.

\proofstep{1}{The energy term.}
As distribution functions of probability measures on $[0,1]$, $\gamma$ and
$\widehat\gamma$ satisfy $W_1(\gamma,\widehat\gamma)=\int_0^1
(\widehat\gamma-\gamma)\dd s=\int_{r_U}^1(1-\gamma(s))\dd s$, so
\eqref{I:lo-phi-cont-eq} gives
\[
 \alpha u_{\widehat\gamma}(0,0;U)-\alpha u_\gamma(0,0;U)
 \le\alpha C_U\int_{r_U}^1(1-\gamma(s))\dd s .
\]

\proofstep{2}{The entropy term.}
Integrating $\gamma\le\widehat\gamma\le1$ over $[q,1]$ gives
$0<\lambda_\gamma(q)\le\lambda_{\widehat\gamma}(q)\le1-q$ for $q<1$, and
\[
 \lambda_{\widehat\gamma}(q)-\lambda_\gamma(q)
 =\int_{\max\{q,r_U\}}^1(1-\gamma(s))\dd s .
\]
The integrands in \eqref{I:pf:CScutofffree} for $\gamma$ and for
$\widehat\gamma$ take values in $[0,(1-Q_\gamma)^{-1}]$, because
$\lambda_{\widehat\gamma}\ge\lambda_\gamma\ge1-Q_\gamma$ on $[0,Q_\gamma]$,
and they vanish on $[Q_\gamma,1]$. Subtracting the two instances of
\eqref{I:pf:CScutofffree} and using
$\lambda_\gamma\lambda_{\widehat\gamma}\le(1-q)^2$,
\begin{align*}
 \CS(\gamma)-\CS(\widehat\gamma)
 &=\frac12\int_0^1\frac{\lambda_{\widehat\gamma}(q)-\lambda_\gamma(q)}
 {\lambda_\gamma(q)\lambda_{\widehat\gamma}(q)}\dd q
 \ge\frac12\int_0^1\frac{\lambda_{\widehat\gamma}(q)-\lambda_\gamma(q)}
 {(1-q)^2}\dd q\\
 &=\frac12\int_{r_U}^1(1-\gamma(s))\frac s{1-s}\dd s .
\end{align*}
The last equality is Tonelli's theorem: the function
$(1-\gamma(s))(1-q)^{-2}$ is nonnegative on the region
$\{(q,s):0\le q\le s,\ r_U\le s<1\}$, and $\int_0^s(1-q)^{-2}\dd
q=s/(1-s)$.

\proofstep{3}{Conclusion.}
Adding the two estimates gives the first inequality
in~\eqref{I:pp:truncation-gain}. The function $s\mapsto s/(1-s)$ is
increasing on $[0,1)$ and equals $2\alpha C_U$ at $s=r_U$, so the integrand
in~\eqref{I:pp:truncation-gain} is nonnegative, and it is positive at every
$s\in(r_U,Q_\gamma)$, where $\gamma(s)<1$. If $Q_\gamma>r_U$, this
interval has positive length and the inequality is strict. Since
$\cU_{r_U}\subset\cU$, we obtain $\cP_*(U)=\inf_{\cU_{r_U}}\cP_U$. If
$\gamma$ is a minimizer with $Q_\gamma>r_U$, then
$\cP_U(\widehat\gamma)<\cP_U(\gamma)=\cP_*(U)$, which is impossible.
Therefore every minimizer satisfies $Q_\gamma\le r_U$.
\end{proof}

\section{The two bounds and attainment of the infimum}\label{I:pp:proof}

\begin{proof}[Proof of \Cref{I:thm:parisi}]
Let $U$ belong to class~\ref{I:class-A} or class~\ref{I:class-B}. We divide
the proof into four steps: the lower bound, the upper bound, convergence
in probability, and attainment together with~\eqref{I:pp:rU}.

\proofstep{1}{The lower bound.}
Let $0<\epsilon\le1$. By \Cref{I:pp:mollify}(a), $U_\epsilon$
satisfies~\eqref{I:lo:class} and belongs to the class of $U$, so
$U_\epsilon'$ is bounded or $U_\epsilon$ is concave; hence \Cref{I:lo-lower}
gives $\liminf_NF_N(U_\epsilon)\ge\cP_*(U_\epsilon)$. By
\Cref{I:pp:mollify}(c) and $\alpha_N\to\alpha$,
\[
 \liminf_{N\to\infty}F_N(U)\ge\liminf_{N\to\infty}F_N(U_\epsilon)
 -\alpha\delta_\epsilon\ge\cP_*(U_\epsilon)-\alpha\delta_\epsilon
 \ge\cP_*(U)-2\alpha\delta_\epsilon .
\]
Letting $\epsilon\to0$ gives $\liminf_NF_N(U)\ge\cP_*(U)$. The limits are
taken in the order: first $\epsilon$ is fixed and $N\to\infty$ (inside
\Cref{I:lo-lower}, the cavity dimension $n$ is sent to infinity after $N$),
then $\epsilon\to0$.

\proofstep{2}{The upper bound.}
If $U$ belongs to class~\ref{I:class-A}, \Cref{I:up-soft} gives
$\limsup_NF_N(U)\le\cP_U(\gamma)$ for every $\gamma\in\cU$, hence
$\limsup_NF_N(U)\le\cP_*(U)$.

Let now $U$ belong to class~\ref{I:class-B}, and put $B=\sup U$ and
$K=\norm{U''}_\infty$. If $K=0$, then $U$ is affine and bounded above,
hence constant, and it belongs to class~\ref{I:class-A}. Assume $K>0$. We
first show that $\abs{U'}$ is controlled by the distance of $U$ from its
supremum:
\begin{equation}\label{I:pp:slope}
 U'(x)^2\le2K\,(B-U(x)),\qquad x\in\R .
\end{equation}
Indeed, Taylor's formula gives $B\ge U(x+y)\ge U(x)+U'(x)y-Ky^2/2$ for
every $y\in\R$, and the choice $y=U'(x)/K$ gives
$B\ge U(x)+U'(x)^2/(2K)$.

For $T>0$ let $\mathsf s(v)=\e^v/(1+\e^v)$ and
\[
 U_T(x)=-T+\log\bigl(1+\e^{U(x)+T}\bigr).
\]
Then $U_T\ge U$, since $\log(1+\e^v)\ge v$; $U_T$ decreases as $T$
increases, since $\partial_TU_T=\mathsf s(U+T)-1<0$; and $U_T\downarrow U$
pointwise, since $U_T-U=\log(1+\e^{-U-T})$. Moreover $U_T$ belongs to
class~\ref{I:class-A}. It is $C^2$ with $\sup U_T\le-T+\log(1+\e^{B+T})$, and
its derivatives are
\[
 U_T'=\mathsf s(U+T)\,U',\qquad
 U_T''=\mathsf s(U+T)\,U''+\mathsf s'(U+T)\,(U')^2 .
\]
By~\eqref{I:pp:slope}, with $v=U(x)+T\le B+T$,
\[
 \abs{U_T'(x)}^2\le2K\,\mathsf s(v)^2(B+T-v),\qquad
 \abs{U_T''(x)}\le K+2K\,\mathsf s'(v)(B+T-v).
\]
Since $\mathsf s(v)\le\e^v$ and $0\le\mathsf s'(v)\le\e^v$, both right
sides are bounded uniformly in $v\le B+T$. Hence $U_T'$ and $U_T''$ are
bounded.

Fix a step order parameter $\gamma$ and $T>0$. Since $U\le U_T$, we have
$Z_N(U)\le Z_N(U_T)$, and \Cref{I:up-soft} applied to $U_T$ gives
\[
 \limsup_{N\to\infty}F_N(U)\le\limsup_{N\to\infty}F_N(U_T)\le\cP_{U_T}(\gamma).
\]
We now let $T\to\infty$. The quantity $u_\gamma(0,0;U_T)$ is computed by
the recursion~\eqref{I:pf:recursion} started from the terminal datum
$U_T$, and we show by induction over the steps that the intermediate
functions decrease pointwise to those computed from $U$; they decrease in
$T$ by~\eqref{I:pf:monotone}. At a step with positive parameter $m$, the
functions $\e^{mh_T}$ decrease to $\e^{mh}$ and are bounded by
$\e^{m\sup h_{T_0}}$ for $T\ge T_0$, so monotone convergence applies. At a
step with parameter zero, the functions $h_T$ are bounded above by
$\sup h_{T_0}$ and below by $h$, and $h(x)\ge-C(2+x^2)$
by~\eqref{I:pf:quadlower}, since $U(x)\ge U(0)+U'(0)x-Kx^2/2\ge-C(1+x^2)$.
Dominated convergence therefore applies. Hence
$u_\gamma(0,0;U_T)\downarrow u_\gamma(0,0;U)$ and
$\cP_{U_T}(\gamma)\downarrow\cP_U(\gamma)$, so
\[
 \limsup_{N\to\infty}F_N(U)\le\cP_U(\gamma)
\]
for every step order parameter $\gamma$. Finally let $\gamma\in\cU$ be
arbitrary, and fix $\bar q\in[Q_\gamma,1)$. The step order parameters
$\gamma_j$ of \Cref{I:pf:step} with $\gamma_j=1$ on $[\bar q,1]$ and
$\norm{\gamma_j-\gamma}_{L^1}\to0$ satisfy $\cP_U(\gamma_j)\to\cP_U(\gamma)$
by~\eqref{I:lo-phi-lip} with $r=\bar q$. Therefore
$\limsup_NF_N(U)\le\cP_U(\gamma)$ for every $\gamma\in\cU$, that is,
$\limsup_NF_N(U)\le\cP_*(U)$. The order of limits is: first the step
order parameter $\gamma$ and $T$ are fixed and $N\to\infty$; then
$T\to\infty$; then $\gamma$ is approximated.

Combining Steps~1 and~2, $\lim_NF_N(U)=\cP_*(U)$ in both classes.

\proofstep{3}{Convergence in probability.}
We apply the Gaussian Poincar\'e inequality
(\Cref{I:sec:lower-technical}) to $f_N(U)$ as a function
of the entries $g_{ai}$ of $\bG$; it is continuously differentiable, with
$\partial_{g_{ai}}f_N(U)=N^{-3/2}\langle U'(g_a\cdot\sigma/\sqrt
N)\sigma_i\rangle$, where $\langle\cdot\rangle$ is the Gibbs measure with
density proportional to $\exp\{\sum_aU(g_a\cdot\sigma/\sqrt N)\}$. By the
Cauchy--Schwarz inequality and $\norm\sigma^2=N$,
$\sum_i\langle U'(g_a\cdot\sigma/\sqrt N)\sigma_i\rangle^2\le
N\langle U'(g_a\cdot\sigma/\sqrt N)^2\rangle$, so
\[
 \Var(f_N(U))\le\frac1{N^2}\,
 \E\Big\langle\sum_{a\le M_N}U'(g_a\cdot\sigma/\sqrt N)^2\Big\rangle .
\]
In class~\ref{I:class-A} the right side is at most
$\alpha_N\norm{U'}_\infty^2/N$. In class~\ref{I:class-B},
$\abs{U'(x)}\le\abs{U'(0)}+\norm{U''}_\infty\abs x\le C(1+\abs x)$ and
$\sum_a(g_a\cdot\sigma)^2/N\le\norm\bG_{\rm op}^2$, and \Cref{I:lo:opnorm}
gives $\E\norm\bG_{\rm op}^2\le4(M_N+N)+8$. Hence the right side is at most
$C(M_N+\E\norm\bG_{\rm op}^2)/N^2=O(1/N)$. In both cases
$f_N(U)-F_N(U)\to0$ in probability by Chebyshev's inequality, and Steps~1
and~2 give $f_N(U)\to\cP_*(U)$ in probability.

\proofstep{4}{Attainment and the location of minimizers.}
By \Cref{I:pp:truncation}, $\cP_*(U)$ is the infimum of $\cP_U$ over
$\cU_{r_U}$. The class $\cU_{r_U}$ is a compact metric space for the $L^1$
distance (\Cref{I:pf:step}), and $\cP_U$ is Lipschitz on it
by~\eqref{I:lo-phi-lip}. A continuous real function on a compact metric
space attains its infimum, so $\cP_U(\gamma_*)=\cP_*(U)$ for some
$\gamma_*\in\cU_{r_U}$. By \Cref{I:pp:truncation}, every minimizer
satisfies~\eqref{I:pp:rU}. This proves \Cref{I:thm:parisi}.
\end{proof}

\chapter{The variational problem at hard margins}\label{I:sec:hardwall}

This chapter studies the deterministic minimization problem
$\cP_*(\kappa)=\inf_{\gamma\in\cU}\cP_\kappa(\gamma)$ of \eqref{I:eq-kappac} and proves
\Cref{I:thm:jamming}; Step~3 of \Cref{I:sec:ideas} outlines the argument. No random constraints
appear; the only random objects are the Parisi diffusion and auxiliary Gaussian variables.
\Cref{I:hw:value-sec} proves the value identity and the existence of minimizers,
\Cref{I:hw:slope-sec} proves the slope bound, and \Cref{I:hw:top-sec} proves weak top stability,
the replica symmetry of constrained minimizers at very negative margins, and the finiteness of
$\kc$. \Cref{I:hw:critical-sec} proves the divergence of $\cP_*$ at $\kc$ and deduces the replica
symmetry of minimizers at very negative margins. \Cref{I:hw:pin-sec} shows that a very
negative value pins the top of every minimizer close to one, and deduces the collapse of minimizers
at $\kc$. \Cref{I:sec:gardner} uses the definition of $\kc$ and the Gaussian bounds of
\Cref{I:hw:gauss}; \Cref{I:sec:hard-volume} uses the results below to identify the hard-wall volume
and the largest margin, and \Cref{I:sec:gaps} uses the collapse of minimizers to identify the gap
law. The value identity (\Cref{I:fun:value}), the existence of minimizers
(\Cref{I:fun:existence}), the slope bound (\Cref{I:fun:slope}), weak top stability
(\Cref{I:fun:top}), the finiteness of $\kc$ (\Cref{I:fun:finite}) and the divergence at $\kc$
(\Cref{I:fun:critical}) are also used
in Part~II, whose \Cref{II:fun:sec:value,II:fun:sec:thresholds} state them and refer to the proofs
given here (Part~II, \Crefrange{II:lem:value}{II:lem:weaktop}, \Cref{II:fun:existence},
\Cref{II:fun:finite} and \Cref{II:fun:critical}).

The stationarity conditions in \Cref{I:fun:value} and \eqref{I:hw:stat} are the analogues for
$\cP_\kappa$ of the first-order and obstacle conditions for Parisi measures of mixed $p$-spin
models, due to Talagrand \cite{TalagrandParisiMeasures}, to Jagannath and Tobasco
\cite{JagannathTobasco2017}, and to W.-K.\ Chen
\cite[Theorem~2 and Proposition~1]{Chen2017Variational}, and of their spherical versions, which appear in the work of
Jagannath and Tobasco \cite{JagannathTobasco2017Spherical} and of Auffinger and W.-K.\ Chen
\cite[Proposition~4]{AuffingerChenProperties}. Jagannath and Tobasco characterized Parisi
measures as the measures carried by the minimum points of an antiderivative of the first
variation \cite[Proposition~1.1]{JagannathTobasco2017}; there, convexity makes the condition also
sufficient. For the spherical model, whose Crisanti--Sommers functional is the closer analogue of
$\cP_\kappa$, the corresponding characterization is due to Talagrand
\cite[Proposition~2.1]{Talagrand2006Spherical}. For $\cP_\kappa$ itself, El Alaoui and Sellke
obtained $D=0$ and $S=1$ at a minimizer whose support is an interval, in directions supported on
that interval \cite[Proposition~16]{ElAlaouiSellke2022}; see the opening of
\Cref{I:sec:functional}. Here the conditions on $D$ (\Cref{I:fun:value} and \eqref{I:hw:stat})
hold for every minimizer over $\cU_r$, with no assumption on its support and including the case
$Q=r$ of an active cutoff; the condition $S(Q)=1$ appears only at an accumulation point of the
support (proof of \Cref{I:fun:top}). The value identity holds for every order parameter, and so does the
slope bound, with a constant depending only on $\kappa$. These two results, weak top stability,
the pinning of the top, and the collapse of minimizers at $\kc$ do not appear in these works.

\paragraph{Conventions.}
Throughout this chapter, $\alpha>0$ is fixed, and we use the
notation of \Cref{I:fun:finite-cutoff}. For a margin $\kappa\in\R$ and $\gamma\in\cU$ we write
\begin{gather*}
 Q=Q_\gamma,\qquad \delta=1-Q,\qquad \lambda=\lambda_\gamma,\qquad
 u=u_\gamma(\cdot,\cdot\,;\kappa),\\
 b=\partial_xu,\qquad c=-\partial_{xx}u,\qquad
 v=\lambda c,
\end{gather*}
where $u$ is computed with the cutoff $Q$, so that $u(Q,x)=\log\Phi((x-\kappa)/\sqrt\delta)$
by \eqref{I:pf:hardonflat}. Thus $\lambda(q)=\delta+\int_q^Q\gamma$ for $q\le Q$, and in
particular $\lambda\ge\delta$ on $[0,Q]$. The generator is
$\cL=\partial_q+\frac12\partial_{xx}+\gamma b\,\partial_x$, the diffusion $X$ solves
$\dd X_q=\gamma(q)b(q,X_q)\dd q+\dd B_q$ with $X_0=0$, and $D$ and $S$ are the functions in
\eqref{I:fun:D}. For $r<1$, $\cU_r$ is the class of $\gamma\in\cU$ with $\gamma=1$ on $[r,1]$; for
$\gamma\in\cU_r$ the functions $X$, $D$, and $S$ are defined on $[0,r]$. We write $\mu_\gamma$ for
the probability measure on $[0,1]$ with distribution function $\gamma$; its support lies in
$[0,Q]$. When the order parameter or the margin varies, we write $u_{\gamma,\kappa}$,
$b_{\gamma,\kappa}$, and so on; thus $b_{\gamma,\kappa}(0,0)=\partial_xu_\gamma(0,0;\kappa)$. As
in \Cref{I:fun:finite-cutoff}, $R=\phi/\Phi$, $\Rbar(z)=z+R(z)$, and $V=R\Rbar$; we also use
\[
 h(z)=\log\Phi(z)+\frac12R(z)^2 ,\qquad m(k)=\E(k-G)_+^2 ,
\]
where $G$ denotes a standard Gaussian variable independent of $B$. Finally, the
\emph{normalized top position} is
\[
 Z=\frac{X_Q-\kappa}{\sqrt\delta},\qquad\text{so that}\qquad
 u(Q,X_Q)=\log\Phi(Z),\qquad b(Q,X_Q)=\frac{R(Z)}{\sqrt\delta}.
\]

We use the following facts from \Cref{I:fun:finite-cutoff}. For each $r<1$ the class $\cU_r$ is
compact in $L^1([0,1])$, and $\cP_\kappa$ is continuous on $\cU_r$, uniformly for $\kappa$ in
compact intervals (\Cref{I:pf:coef-cont}); in particular $\cP_\kappa$ attains its minimum over
$\cU_r$. By \eqref{I:fun:analytic}, $b>0$ and $0<v<1$, so $0<c<1/\lambda\le1/\delta$, and by
\eqref{I:pf:bmart}, $b(q,X_q)$ is a square-integrable martingale. The function $D$ is continuously differentiable
with $D'=(S-1)/\lambda^2$ (\Cref{I:pf:first-variation}), and the first variation of $\cP_\kappa$
on $\cU_r$ is \eqref{I:fun:variation}. The martingale property gives
\begin{equation}\label{I:hw:mart}
 \sqrt\delta\,b(0,0)=\sqrt\delta\,\E b(Q,X_Q)=\E R(Z).
\end{equation}

\paragraph{Step approximation with a fixed top.}
Some identities below are first proved
for step order parameters, for which $u$ is smooth on every interval of constancy of $\gamma$
and It\^o's formula applies there; polynomial growth of $u$ and its derivatives
(\Cref{I:pf:apriori}) and the moment bounds for $X$ make every stochastic integral below a true
martingale. Let $\gamma\in\cU$ with $Q>0$ and, for $n\ge1$, put
\begin{equation}\label{I:hw:stepapprox}
 \gamma_n(q)=\gamma(jQ/n)\quad\text{for }q\in[jQ/n,(j+1)Q/n),\ 0\le j<n,\qquad
 \gamma_n=1\ \text{on }[Q,1].
\end{equation}
Then $\gamma_n\in\cU_Q$ is a step order parameter with $\gamma_n\le\gamma$. Its top is exactly
$Q$, because $\gamma<1$ on $[0,Q)$, and $\norm{\gamma_n-\gamma}_{L^1}\le Q/n$, because $\gamma$
is nondecreasing with values in $[0,1]$. By \Cref{I:pf:coef-cont} with $r=Q$, the functions
$u_{\gamma_n}$, $b_{\gamma_n}$, and $c_{\gamma_n}$ converge to $u$, $b$, and $c$ locally uniformly
on $[0,Q]\times\R$ with bounds of polynomial growth that are uniform in $n$, the diffusions
$X^{\gamma_n}$ converge to $X$ in every moment, uniformly on $[0,Q]$, and
$\cP_\kappa(\gamma_n)\to\cP_\kappa(\gamma)$. Since $b$ and $c$ have spatial derivatives of
polynomial growth and $0<c_{\gamma_n},c<1/\delta$, it follows that
$\E b_{\gamma_n}(q,X^{\gamma_n}_q)^2\to\E b(q,X_q)^2$ and
$\E c_{\gamma_n}(q,X^{\gamma_n}_q)^2\to\E c(q,X_q)^2$ uniformly in $q\in[0,Q]$.
Indeed, for $R>0$ split each expectation according to whether
$\abs{X^{\gamma_n}_q}\vee\abs{X_q}\le R$. On this event the integrands
differ by at most a constant times the sum of
$\sup_{[0,Q]\times[-R,R]}(\abs{b_{\gamma_n}-b}+\abs{c_{\gamma_n}-c})$ and
$C_R\abs{X^{\gamma_n}_q-X_q}$, because the functions and their spatial
derivatives are bounded on $[0,Q]\times[-R,R]$ uniformly in $n$. On the
complement the integrands are bounded by $C(1+\abs{X^{\gamma_n}_q}+\abs{X_q})^p$,
whose contribution is at most $C_pR^{-1}$ uniformly in $q$ and $n$ by the
uniform moment bounds. Letting $n\to\infty$ and then $R\to\infty$ gives
the uniform convergence. Since also
$\lambda_{\gamma_n}\to\lambda$ uniformly with $\lambda_{\gamma_n}\ge\delta$, the functions $D$
of $\gamma_n$ converge to $D$ uniformly on $[0,Q]$. Since the top is fixed, the normalized top
positions $Z_n$ of $\gamma_n$ converge to $Z$ in $L^2$; as $0<R(z)\le R(0)+\abs z<1+\abs z$ (the
derivative of $R$ lies in $(-1,0)$ by \Cref{I:pf:gauss}), every function $g$ with
$\abs{g'}\le C(1+\abs z)$, such as $\log\Phi$, $R^2$, and $h$, satisfies $\E g(Z_n)\to\E g(Z)$.

\section{A value identity and existence of minimizers}\label{I:hw:value-sec}

We first show that a finite value bounds the top of every minimizer away from one. The
mechanism is an identity (\Cref{I:fun:value}) that rewrites the value along the Parisi diffusion.
It involves the function $h$, whose sign is determined in the next lemma. The lemma also
collects the other Gaussian facts used in this chapter and in \Cref{I:sec:gardner}. The bound
$V<1$ in part~(i) is Sampford's inequality, as noted after \Cref{I:pf:gauss}.

\begin{lemma}\label{I:hw:gauss}
The following statements hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $R'=-V$ and $0<V<1$. The function $\Rbar$ is positive and strictly increasing, $R$ is
 strictly decreasing, and $R(z)>z_-=\max\{-z,0\}$.
\item $V$ is strictly decreasing.
\item $V(z)^2\le2R(z)$ for every $z\in\R$.
\item $h'=R(1-V)>0$ and $h<0$.
\item With $C_0=-\log\Phi(-1)$, for every $t\in\R$,
 \begin{equation}\label{I:hw:tail}
 -\frac12t_+^2-\log(1+t_+)-C_0\le\log\Phi(-t)\le-\frac12t_+^2 .
 \end{equation}
\item For every $t\in\R$ and $\theta>0$, with $\log_+y=\max\{\log y,0\}$,
 \begin{equation}\label{I:hw:tailshift}
 \log\Phi(-t)\ge-\frac12(t+\theta)_+^2-\log_+\frac1\theta-C_0 .
 \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
The functions $R$, $\Rbar$, $V$, and $h$ are those of Part~II, \Cref{II:fun:sec:gauss}.

\proofpart{Proof of (i)--(iv).} These are contained in Part~II, \Cref{II:fun:gauss}. Its
part~(a) gives $R'=-V$, $0<V<1$, $\Rbar>0$, $\Rbar'=1-V>0$, and $R(z)>z_-$, which is (i), since
$R'=-V<0$. Assertion (ii) is the inequality $V'<0$ in \eqref{II:fun:Vpp}, and assertions (iii)
and (iv) are parts~(e) and~(d) of that lemma.

\proofpart{Proof of (v).} The upper bound holds for $t\le0$ because $\Phi\le1$, and for $t>0$ it is the Chernoff
bound $\Prob(G\ge t)\le\e^{-t^2}\E\e^{tG}=\e^{-t^2/2}$. For the lower bound, if $t\le1$ then
$\log\Phi(-t)\ge\log\Phi(-1)=-C_0$. If $t\ge1$, the lower Mills bound of \Cref{I:pf:gauss}(i) and
$2t^2\ge1+t^2$ give
\[
 \Phi(-t)>\frac{t\phi(t)}{1+t^2}\ge\frac{\phi(t)}{2t}
 \ge\frac{\e^{-t^2/2}}{2\sqrt{2\pi}\,(1+t)},
\]
and $\log(2\sqrt{2\pi})<1.62<1.84<C_0$.

\proofpart{Proof of (vi).} If $t\le0$, the right side is at most $-C_0$, and (v) gives $\log\Phi(-t)\ge-C_0$. Let
$t>0$. Since $\frac12(t+\theta)^2\ge\frac12t^2+\theta t$, by (v) it suffices to show
$\log(1+t)\le\theta t+\log_+(1/\theta)$. If $\theta\ge1$, then $\log(1+t)\le t\le\theta t$. If
$\theta<1$, the concave function $t\mapsto\log(1+t)-\theta t$ is maximal at $t=1/\theta-1$,
where it equals $\log(1/\theta)-1+\theta<\log(1/\theta)$.
\end{proof}

The value identity below involves the first-variation function $D$. At a minimizer over
$\cU_r$, stationarity says that the antiderivative of $-D/2$ is minimal on the support of
$\mu_\gamma$; this is the source of the sign information, as in the characterizations of Parisi
measures recalled at the start of the chapter. In the proof, \eqref{I:hw:u00} is the control
representation of Auffinger and W.-K.\ Chen \cite[Theorem~3]{AuffingerChen2015Uniqueness} and of
Jagannath and Tobasco \cite[Lemma~18]{JagannathTobasco2016}, evaluated at its optimal control
$b(q,X_q)$.

\begin{lemma}\label{I:fun:value}
For every $\kappa\in\R$ and $\gamma\in\cU$,
\begin{equation}\label{I:fun:valueidentity}
 \cP_\kappa(\gamma)=\frac12\log\delta+\alpha\E h(Z)-\frac\delta2D(Q)
 -\frac12\int_0^Q\gamma(q)D(q)\dd q .
\end{equation}
If $r\in[0,1)$ and $\gamma$ minimizes $\cP_\kappa$ over $\cU_r$, then
$\int_0^Q\gamma D\dd q=0$ and $D(Q)\ge0$, with $D(Q)=0$ if $Q<r$; consequently
\begin{equation}\label{I:fun:valueineq}
 \cP_\kappa(\gamma)<\frac12\log\delta .
\end{equation}
If $\gamma$ minimizes $\cP_\kappa$ over $\cU$, then $D(Q)=0$ and
$\cP_\kappa(\gamma)=\frac12\log\delta+\alpha\E h(Z)$.
\end{lemma}

\begin{proof}
We first prove \eqref{I:fun:valueidentity}. If $Q=0$, then $\gamma\equiv1$, $\delta=1$,
$Z=-\kappa$, $u(0,0)=\log\Phi(-\kappa)$, $\CS(\gamma)=0$, and $D(0)=\alpha b(0,0)^2=\alpha
R(-\kappa)^2$, and both sides of \eqref{I:fun:valueidentity} equal $\alpha\log\Phi(-\kappa)$.
Let $Q>0$. Both sides of \eqref{I:fun:valueidentity} converge along the approximations
\eqref{I:hw:stepapprox}, so we may assume that $\gamma$ is a step order parameter. By It\^o's
formula on each interval of constancy of $\gamma$, the equation \eqref{I:eq-pde} and the
continuity of $u$,
\begin{align*}
 \dd u(q,X_q)&=\Big(\partial_qu+\frac12\partial_{xx}u+\gamma b^2\Big)(q,X_q)\dd q
 +b(q,X_q)\dd B_q\\
 &=\frac12\gamma(q)b(q,X_q)^2\dd q+b(q,X_q)\dd B_q .
\end{align*}
The stochastic integral has mean zero because $b(q,X_q)$ is square integrable. Since
$u(Q,X_Q)=\log\Phi(Z)$,
\begin{equation}\label{I:hw:u00}
 u(0,0)=\E\log\Phi(Z)-\frac12\int_0^Q\gamma(q)\E b(q,X_q)^2\dd q .
\end{equation}
By \eqref{I:fun:D}, $\alpha\E b(q,X_q)^2=D(q)+\int_0^q\lambda(t)^{-2}\dd t$. Multiplying by
$\gamma(q)$, integrating over $[0,Q]$, exchanging the order of integration, and using
$\int_t^Q\gamma=\lambda(t)-\delta$, we obtain
\[
 \alpha\int_0^Q\gamma(q)\E b(q,X_q)^2\dd q
 =\int_0^Q\gamma D\dd q+\int_0^Q\frac{\dd t}{\lambda(t)}-\delta\int_0^Q\frac{\dd t}{\lambda(t)^2}.
\]
At the terminal time $b(Q,X_Q)=R(Z)/\sqrt\delta$, so the definition of $D(Q)$ gives
$\delta\int_0^Q\lambda^{-2}\dd t=\alpha\E R(Z)^2-\delta D(Q)$. Substituting these two identities
into \eqref{I:hw:u00} and adding $\CS(\gamma)=\frac12\int_0^Q\lambda^{-1}\dd q+\frac12\log\delta$,
the integral $\frac12\int_0^Q\lambda^{-1}$ cancels and we obtain
\[
 \cP_\kappa(\gamma)=\frac12\log\delta+\alpha\E\Big[\log\Phi(Z)+\frac12R(Z)^2\Big]
 -\frac\delta2D(Q)-\frac12\int_0^Q\gamma D\dd q,
\]
which is \eqref{I:fun:valueidentity}.

Now let $\gamma$ minimize over $\cU_r$, and write $\mu=\mu_\gamma$. If $r=0$, then $\gamma\equiv1$,
$Q=0$, and $D(0)=\alpha b(0,0)^2>0$, and the stationarity assertions hold; so let $r>0$. Put
\[
 \cH(t)=\cH_\gamma(t)=-\frac12\int_0^tD(q)\dd q\qquad(t\in[0,r]),
\]
so that $\cH'=-D/2$. For $t\in[0,r]$ the order parameter $\1_{[t,1]}$ belongs to $\cU_r$, and
so does $\gamma+\theta(\1_{[t,1]}-\gamma)$ for $\theta\in[0,1]$. Minimality and
\eqref{I:fun:variation} give $\int_0^r(\1_{[t,1]}-\gamma)D\dd q\ge0$. Here
$\int_0^r\1_{[t,1]}D\dd q=\int_t^rD\dd q=2(\cH(t)-\cH(r))$, while, since
$\gamma(q)=\mu([0,q])$, Fubini's theorem gives
$\int_0^r\gamma D\dd q=\int\big(\int_s^rD(q)\dd q\big)\mu(\dd s)=2\int(\cH(s)-\cH(r))\mu(\dd s)$.
Hence
\begin{equation}\label{I:hw:Hmin}
 \cH(t)\ge\int\cH\dd\mu\qquad(0\le t\le r).
\end{equation}
Since $\mu$ is a probability measure on $[0,Q]\subset[0,r]$, \eqref{I:hw:Hmin} forces
$\int\cH\dd\mu=\min_{[0,r]}\cH$, so $\cH$ equals its minimum $\mu$-almost everywhere and, being
continuous, on $\supp\mu$. The point $Q$ belongs to $\supp\mu$: if $Q>0$, then $\gamma(q)<1$
for $q<Q$, so $\mu((q,Q])>0$ for every $q<Q$; if $Q=0$, then $\mu$ is the point mass at $0$.
Therefore
\[
 \int_0^Q\gamma D\dd q=\int\Big(\int_s^QD(q)\dd q\Big)\mu(\dd s)
 =2\int\big(\cH(s)-\cH(Q)\big)\mu(\dd s)=0 .
\]
Next, $D(0)=\alpha b(0,0)^2>0$ because $X_0=0$ and $b>0$. Since $r>0$, $\cH'(0)=-D(0)/2<0$, so
$0$ is not a minimum point of $\cH$ on $[0,r]$, and $0\notin\supp\mu$; in particular $Q>0$.
Since $Q$ is a minimum point of $\cH$ on $[0,r]$, $\cH(q)\ge\cH(Q)$ for $q<Q$, and the left
derivative satisfies $-D(Q)/2=\cH'(Q)\le0$; thus $D(Q)\ge0$. If moreover $Q<r$, then $Q$ is an
interior minimum point of $\cH$, so $D(Q)=-2\cH'(Q)=0$. This proves the stationarity
assertions for every $r\in[0,1)$. With $h<0$ from \Cref{I:hw:gauss}(iv), they and
\eqref{I:fun:valueidentity} give
$\cP_\kappa(\gamma)\le\frac12\log\delta+\alpha\E h(Z)<\frac12\log\delta$.

Finally, a minimizer $\gamma$ over $\cU$ belongs to $\cU_r$ for every $r\in(Q,1)$ and minimizes
over $\cU_r\subset\cU$. Since $Q<r$, the preceding paragraph gives $D(Q)=0$, and
\eqref{I:fun:valueidentity} with $\int_0^Q\gamma D\dd q=0$ gives the last assertion.
\end{proof}

We record for later use two consequences obtained in the proof. If $\gamma$ minimizes
$\cP_\kappa$ over $\cU_r$ with $r>0$, and $\cH$ is as in the proof (with $\cH'=-D/2$), then
\begin{equation}\label{I:hw:stat}
 \supp\mu_\gamma\subset\argmin_{[0,r]}\cH,\qquad 0\notin\supp\mu_\gamma .
\end{equation}
For comparison, the order parameter $\gamma\equiv1$ has $Q=0$, $\delta=1$,
$u(0,0)=\log\Phi(-\kappa)$ and $\CS(\gamma)=0$. Hence
\begin{equation}\label{I:hw:test}
 \cP_*(\kappa)\le\cP_\kappa(1)=\alpha\log\Phi(-\kappa)<0\qquad(\kappa\in\R).
\end{equation}
For $r\in[0,1)$ we write
\begin{equation}\label{I:hw:mr}
 \cP_*^r(\kappa)=\min_{\gamma\in\cU_r}\cP_\kappa(\gamma)
\end{equation}
for the constrained minimum. Since the classes $\cU_r$ increase with $r$ and their union is
$\cU$, $\cP_*^r(\kappa)$ is nonincreasing in $r$ and decreases to $\cP_*(\kappa)$ as
$r\uparrow1$. Also $\cP_*^0(\kappa)=\alpha\log\Phi(-\kappa)$, since $\cU_0=\{1\}$.

\begin{theorem}\label{I:fun:existence}
Let $\kappa\in\R$ with $\cP_*(\kappa)>-\infty$. Then the infimum defining $\cP_*(\kappa)$ is
attained. Every minimizer $\gamma$ satisfies
\[
 1-Q_\gamma>\e^{2\cP_*(\kappa)},
\]
that is, every minimizer lies in $\cU_r$ with $r=1-\e^{2\cP_*(\kappa)}\in(0,1)$, and the set of
minimizers is compact in $L^1([0,1])$.
\end{theorem}

\begin{proof}
By \eqref{I:hw:test}, $-\infty<\cP_*(\kappa)<0$, so $r_*=1-\e^{2\cP_*(\kappa)}$ lies in $(0,1)$.
For $r\in[0,1)$ let $\gamma_r$ minimize $\cP_\kappa$ over $\cU_r$, with top $Q_r$ and
$\delta_r=1-Q_r$. By \eqref{I:fun:valueineq},
\[
 \frac12\log\delta_r>\cP_\kappa(\gamma_r)\ge\cP_*(\kappa),
\]
so $Q_r<r_*$, and every $\gamma_r$ belongs to the single compact class $\cU_{r_*}$. Hence
$\cP_*^r(\kappa)\ge\cP_*^{r_*}(\kappa)$ for every $r<1$, and letting $r\uparrow1$ gives
$\cP_*(\kappa)=\cP_*^{r_*}(\kappa)$, which is attained.

Every minimizer $\gamma$ over $\cU$ belongs to $\cU_r$ for $r\in(Q_\gamma,1)$ and minimizes over
this $\cU_r$, so $\frac12\log(1-Q_\gamma)>\cP_\kappa(\gamma)=\cP_*(\kappa)$ by \Cref{I:fun:value},
which is the asserted bound; in particular $\gamma\in\cU_{r_*}$. The set of minimizers is
$\{\gamma\in\cU_{r_*}:\cP_\kappa(\gamma)=\cP_*(\kappa)\}$, which is closed in the compact class
$\cU_{r_*}$ by continuity, hence compact.
\end{proof}

The theorem concerns minimizers, and \eqref{I:fun:valueineq} gives the same bound for constrained
minimizers. Neither says that the tops of an
arbitrary minimizing sequence stay away from one: adding a vanishing mass near one changes the
top without changing the $L^1$ limit. Like \Cref{I:pp:truncation}, the theorem is the analogue
for $\cP_\kappa$ of the fact about spherical Parisi measures recalled before that lemma: they are
supported in an interval $[0,q_1]$ with $q_1<1$. Here the bound on the top comes from the value
identity, and it depends on $\cP_*(\kappa)$.

\section{The slope in the margin}\label{I:hw:slope-sec}

To move values between margins we need a bound on how fast $\cP_\kappa(\gamma)$ changes with
$\kappa$. The following bound holds for every order parameter, which is what makes it usable
for near-minimizers and for constrained minimizers alike.

\begin{lemma}\label{I:fun:slope}
Let $C_\kappa=\frac12\big(\kappa+\sqrt{\kappa^2+4}\big)$. For every $\gamma\in\cU$ and
$\kappa\in\R$,
\begin{equation}\label{I:hw:slopebound}
 \E(\kappa-B_Q)_+\le\lambda(0)\,b(0,0)<C_\kappa .
\end{equation}
The map $\kappa\mapsto\cP_\kappa(\gamma)$ is twice continuously differentiable, with
$\partial_\kappa\cP_\kappa(\gamma)=-\alpha b(0,0)<0$ and
$\partial_\kappa^2\cP_\kappa(\gamma)=-\alpha c(0,0)<0$; in particular it is strictly decreasing
and strictly concave. Consequently $\cP_*$, as a function with values in $[-\infty,0)$, is
nonincreasing and concave, and $\kappa\mapsto b_{\gamma,\kappa}(0,0)$ is increasing.
\end{lemma}

\begin{proof}
The upper bound comes from a maximum principle for an explicit combination of $b$ and $c$. Put
$\tau=1-q$ and
\[
 F=\tau c-\lambda b^2-(x-\kappa)b
\]
on $[0,Q]\times\R$. At $q=Q$ we have $\tau=\lambda=\delta$ and, with $z=(x-\kappa)/\sqrt\delta$,
$b(Q,x)=R(z)/\sqrt\delta$ and $c(Q,x)=-R'(z)/\delta=V(z)/\delta$. Thus
\[
 F(Q,x)=V(z)-R(z)^2-zR(z)=V(z)-R(z)\Rbar(z)=0 .
\]
If $Q=0$ this gives $F(0,0)=0$. Let $Q>0$, and first let $\gamma$ be a step order parameter.
For smooth $f,g$ we have $\cL(fg)=f\cL g+g\cL f+\partial_xf\,\partial_xg$. On each interval of
constancy of $\gamma$, \Cref{I:pf:apriori}(ii) gives $\cL b=0$ and $\cL c=\gamma c^2$; together with
$\partial_xb=-c$, $\cL\tau=-1$, $\lambda'=-\gamma$, and $\cL(x-\kappa)=\gamma b$ we obtain
\[
 \cL(\tau c)=-c+\gamma\tau c^2,\qquad \cL(\lambda b^2)=-\gamma b^2+\lambda c^2,\qquad
 \cL\big((x-\kappa)b\big)=\gamma b^2-c .
\]
For instance, $\cL(b^2)=2b\,\cL b+(\partial_xb)^2=c^2$, and
$\cL((x-\kappa)b)=(x-\kappa)\cL b+b\,\cL(x-\kappa)+\partial_xb$. Hence
\[
 \cL F=(\gamma\tau-\lambda)c^2\le0,
\]
because $\gamma$ is nondecreasing and therefore $\lambda(q)=\int_q^1\gamma\ge\gamma(q)(1-q)$.
It\^o's formula on each interval of constancy gives
$F(0,0)=\E F(Q,X_Q)-\E\int_0^Q\cL F(q,X_q)\dd q\ge0$. For general $\gamma$ the inequality
$F(0,0)\ge0$ follows from the step approximations \eqref{I:hw:stepapprox}, since $b(0,0)$, $c(0,0)$
and $\lambda(0)$ converge along them. At $(0,0)$ this inequality reads
$c(0,0)\ge\lambda(0)b(0,0)^2-\kappa b(0,0)$, and $\lambda(0)c(0,0)=v(0,0)<1$. Multiplying by
$\lambda(0)>0$, the number $y=\lambda(0)b(0,0)>0$ satisfies $y^2-\kappa y<1$. Hence $y$ lies
below the positive root $C_\kappa$ of $y^2-\kappa y-1$.

For the lower bound write $X_Q=B_Q+\Delta$ with $\Delta=\int_0^Q\gamma(q)b(q,X_q)\dd q\ge0$.
Since $b(q,X_q)$ is a martingale, $\E\Delta=b(0,0)\int_0^Q\gamma=b(0,0)(\lambda(0)-\delta)$. Since
$(\kappa-X_Q)_+=\sqrt\delta\,Z_-$ and $R(z)\ge z_-$ (\Cref{I:hw:gauss}(i)), \eqref{I:hw:mart} gives
$\E(\kappa-X_Q)_+\le\sqrt\delta\,\E R(Z)=\delta b(0,0)$. Finally
$(\kappa-B_Q)_+\le(\kappa-X_Q)_++\Delta$, and adding the two expectations gives
$\E(\kappa-B_Q)_+\le\lambda(0)b(0,0)$.

The terminal datum depends on $\kappa$ only through $x-\kappa$, and the recursion
\eqref{I:pf:recursion} commutes with translations in $x$, so $u_{\gamma,\kappa}(q,x)=u_{\gamma,0}(q,x-\kappa)$.
By \Cref{I:pf:apriori}(v), which holds for every $\gamma\in\cU_r$ by \Cref{I:pf:coef-cont},
$u_{\gamma,0}(0,\cdot)$ has continuous derivatives of all orders.
Therefore $\kappa\mapsto u_{\gamma,\kappa}(0,0)$ is twice continuously differentiable with
$\partial_\kappa u_{\gamma,\kappa}(0,0)=-b(0,0)$ and $\partial_\kappa^2u_{\gamma,\kappa}(0,0)=-c(0,0)$,
and $\partial_\kappa b_{\gamma,\kappa}(0,0)=c(0,0)>0$. Since $\CS(\gamma)$ does not depend on
$\kappa$, $\partial_\kappa\cP_\kappa(\gamma)=-\alpha b(0,0)<0$ and
$\partial^2_\kappa\cP_\kappa(\gamma)=-\alpha c(0,0)<0$. An infimum of nonincreasing concave
functions is nonincreasing and concave.
\end{proof}

We use the lemma mostly through the tangent-line inequality: by concavity, for every
$\gamma\in\cU$ and all margins $k,k'$,
\begin{equation}\label{I:hw:tangent}
 \cP_{k'}(\gamma)\le\cP_k(\gamma)-\alpha\,b_{\gamma,k}(0,0)\,(k'-k).
\end{equation}
Recall from \eqref{I:eq-kappac} that $\kc=\sup\{\kappa:\cP_*(\kappa)>-\infty\}$. Since $\cP_*$
is nonincreasing, $\cP_*(\kappa)>-\infty$ for $\kappa<\kc$ and $\cP_*(\kappa)=-\infty$ for
$\kappa>\kc$. \Cref{I:fun:finite} shows that $\kc$ is finite, and \Cref{I:fun:critical} shows that
$\cP_*(\kc)=-\infty$.

\section{Weak top stability and finiteness of the critical margin}\label{I:hw:top-sec}

To show that $\kc>-\infty$ we must find margins with $\cP_*(\kappa)>-\infty$. For an order
parameter with a single support point the value is explicit, so it suffices to show that, at
very negative margins, constrained minimizers have a single support point. The next lemma gives
a quantitative obstruction to a second support point, namely a lower bound on $S(Q)$, and a
lower bound on the slope in terms of $S(Q)$. Together with the slope bound, these two bounds give
$\lambda(0)\le C\sqrt\delta$ for a minimizer; this is used again in
\Cref{I:fun:collapse-prop}. The proof follows the endpoint analysis of Auffinger and W.-K.\ Chen
\cite[Proposition~3 and proof of Theorem~4]{AuffingerChenProperties}: when support points
accumulate at $Q$, Rolle's theorem gives $S(Q)=1$. The differences are that both terms in
\eqref{I:hw:c2} are nonnegative, because $c>0$, while the corresponding cubic term in
\cite[Proposition~3]{AuffingerChenProperties} enters with a negative sign, and that an isolated
top is handled by the quantitative inequality \eqref{I:hw:gapineq}.

\begin{lemma}\label{I:fun:top}
Let $\kappa\in\R$ and $r\in[0,1)$, and let $\gamma$ minimize $\cP_\kappa$ over $\cU_r$. If
$\mu_\gamma$ has more than one support point, then $\alpha>1$ and
\[
 S(Q)\ge s_\alpha:=\min\Big\{\frac12,\frac1{16\alpha}\Big\}.
\]
Moreover, every $\gamma\in\cU$ satisfies, at every margin $\kappa$,
\begin{equation}\label{I:hw:topslope}
 \sqrt\delta\,b(0,0)\ge\frac{S(Q)}{2\alpha}.
\end{equation}
Consequently, every minimizer $\gamma$ of $\cP_\kappa$ over $\cU_r$ satisfies
\begin{equation}\label{I:hw:lambdatop}
 \lambda(0)\le\max\Big\{1,\frac{2\alpha C_\kappa}{s_\alpha}\Big\}\sqrt\delta .
\end{equation}
\end{lemma}

\begin{proof}
We first show that $S/\lambda^2$ is nondecreasing on $[0,r]$ and that $S<\alpha$, for every
$\gamma\in\cU_r$. Let first $\gamma$ be a step order parameter. On each interval of constancy of
$\gamma$, $\cL c=\gamma c^2$ gives $\cL(c^2)=2c\,\cL c+(\partial_xc)^2=2\gamma c^3+(\partial_xc)^2$, so
It\^o's formula gives
\begin{equation}\label{I:hw:c2}
 \frac{\dd}{\dd q}\E c(q,X_q)^2=\E\big[(\partial_xc)^2+2\gamma c^3\big](q,X_q)\ge0
\end{equation}
there, because $c>0$. The function $q\mapsto\E c(q,X_q)^2$ is continuous, because $c$ is
continuous and bounded by $(1-r)^{-1}$, so \eqref{I:hw:c2} shows that it is nondecreasing. For general $\gamma\in\cU_r$ take
step order parameters $\gamma_n\in\cU_r$ with $\gamma_n\to\gamma$ in $L^1$. By
\Cref{I:pf:coef-cont}, $c_{\gamma_n}\to c$ locally uniformly on $[0,r]\times\R$ and
$X^{\gamma_n}_q\to X_q$ in $L^2$; since $0<c_{\gamma_n}<(1-r)^{-1}$, dominated convergence gives
$\E c_{\gamma_n}(q,X^{\gamma_n}_q)^2\to\E c(q,X_q)^2$ for each $q$, and a pointwise limit of
nondecreasing functions is nondecreasing. Since $S(q)/\lambda(q)^2=\alpha\E c(q,X_q)^2$, the ratio
$S/\lambda^2$ is nondecreasing. Also $S=\alpha\E v(q,X_q)^2<\alpha$ because $0<v<1$. Recall that
$D$ is continuously differentiable with $D'=(S-1)/\lambda^2$; in particular $S$ is continuous.

Now let $\gamma$ minimize over $\cU_r$, and suppose that $\mu=\mu_\gamma$ has more than one support
point. Then $\gamma\ne1$, so $r>0$, and we use \eqref{I:hw:stat} with $\cH$ as in the proof of
\Cref{I:fun:value}. The support of $\mu$ contains $Q$ and a second point, which lies in $(0,Q)$
because $0\notin\supp\mu$. Every $p\in\supp\mu\cap(0,Q)$ is an interior minimum point of $\cH$ on
$[0,r]$, so $D(p)=-2\cH'(p)=0$. By \Cref{I:fun:value}, $D(Q)\ge0$; this includes the case $Q=r$ of
an active cutoff. One of two cases occurs.

Suppose first that there are $p_n\in\supp\mu$ with $0<p_n<p_{n+1}<Q$ and $p_n\uparrow Q$. By
Rolle's theorem there are $\theta_n\in(p_n,p_{n+1})$ with $D'(\theta_n)=0$, that is,
$S(\theta_n)=1$. Continuity of $S$ gives $S(Q)=1\ge s_\alpha$, and $1=S(\theta_n)<\alpha$.

Otherwise the closed set $\supp\mu\cap[0,Q)$ is nonempty and contained in $[0,Q-\eps]$ for
some $\eps>0$, so $p=\max(\supp\mu\cap[0,Q))$ exists, $0<p<Q$, and $D(p)=0$. Since
$\mu((p,Q))=0$, $\gamma$ is constant on $[p,Q)$, equal to $\gamma(p)=\mu([0,p])$, and $\gamma(p)>0$
because every neighborhood of $p\in\supp\mu$ has positive mass while $\mu((p,Q))=0$. Then
\begin{equation}\label{I:hw:gapint}
 0\le D(Q)-D(p)=\int_p^Q\frac{S(q)-1}{\lambda(q)^2}\dd q .
\end{equation}
If $\alpha\le1$, the integrand is negative because $S<\alpha$, which is impossible; so $\alpha>1$.
Put
\[
 \sigma=S(Q),\qquad \lambda_0=\lambda(Q)=\delta,\qquad \lambda_1=\lambda(p)=\lambda_0+\gamma(p)(Q-p)>\lambda_0 .
\]
On $[p,Q]$ the function $\lambda$ is affine with $\lambda'=-\gamma(p)$. We change variables to
$\ell=\lambda(q)$, so that $\dd\ell=-\gamma(p)\dd q$, and bound $S(q)/\lambda(q)^2$ in two ways: by
$S(Q)/\lambda(Q)^2=\sigma/\lambda_0^2$, since $S/\lambda^2$ is nondecreasing, and by $\alpha/\ell^2$,
since $S<\alpha$. Multiplying \eqref{I:hw:gapint} by $\gamma(p)$ we obtain
\begin{equation}\label{I:hw:gapineq}
 \frac1{\lambda_0}-\frac1{\lambda_1}
 \le\int_{\lambda_0}^{\lambda_1}\min\Big(\frac\sigma{\lambda_0^2},\frac\alpha{\ell^2}\Big)\dd\ell .
\end{equation}
If $\lambda_1\le2\lambda_0$, the left side of \eqref{I:hw:gapineq} is
$(\lambda_1-\lambda_0)/(\lambda_0\lambda_1)\ge(\lambda_1-\lambda_0)/(2\lambda_0^2)$ and the right
side is at most $\sigma(\lambda_1-\lambda_0)/\lambda_0^2$, so $\sigma\ge\frac12$. If
$\lambda_1>2\lambda_0$, the left side is at least $1/(2\lambda_0)$, and the right side is at most
the integral over $(0,\infty)$. Since $\sigma>0$ (because $c>0$), the two terms of the minimum
agree at $\ell_*=\lambda_0\sqrt{\alpha/\sigma}$, so this integral equals
$\sigma\ell_*/\lambda_0^2+\alpha/\ell_*=2\sqrt{\alpha\sigma}/\lambda_0$. Hence
$\frac12\le2\sqrt{\alpha\sigma}$, that is, $\sigma\ge1/(16\alpha)$. Both cases give
$S(Q)\ge s_\alpha$.

For \eqref{I:hw:topslope}, let $\gamma\in\cU$. Since $\lambda(Q)=\delta$ and
$c(Q,x)=V((x-\kappa)/\sqrt\delta)/\delta$,
\begin{equation}\label{I:hw:SQ}
 S(Q)=\alpha\E V(Z)^2 .
\end{equation}
\Cref{I:hw:gauss}(iii) and \eqref{I:hw:mart} give $S(Q)\le2\alpha\E R(Z)=2\alpha\sqrt\delta\,b(0,0)$.

Finally, let $\gamma$ minimize over $\cU_r$. If $\mu_\gamma$ has a single support point, then
$\gamma=\1_{[Q,1]}$ and $\lambda(0)=\delta\le\sqrt\delta$. Otherwise the first assertion and
\eqref{I:hw:topslope} give $\sqrt\delta\,b(0,0)\ge s_\alpha/(2\alpha)$, and \Cref{I:fun:slope} gives
$\lambda(0)<C_\kappa/b(0,0)\le2\alpha C_\kappa\sqrt\delta/s_\alpha$. This proves
\eqref{I:hw:lambdatop}.
\end{proof}

In the physics literature, the conditions $D=0$ and $S=1$ appear as the variational equation for
the order parameter and its derivative in \cite{FranzParisi2016}, where $S=1$ on a continuous part
of the support is interpreted as marginal stability. For the replica-symmetric order parameter
$\1_{[Q,1]}$ with $D(Q)=0$, the condition $S(Q)=1$, with $S(Q)$ as in \eqref{I:hw:SQ}, defines their
de Almeida--Thouless line, the analogue of the instability found in \cite{AlmeidaThouless1978}
for the Sherrington--Kirkpatrick model. The replica-symmetric phase at negative margins is the
region below this line in their phase diagram.

For $q\in[0,1)$ the order parameter $\1_{[q,1]}$, which is the distribution function of the
point mass at $q$, has top $q$ and $\lambda=1-q$ on $[0,q]$. On $[0,q)$ it vanishes, so $u$
solves the heat equation there and $X=B$. Its value is therefore
\begin{equation}\label{I:hw:RS}
 \PRS_\kappa(q):=\cP_\kappa(\1_{[q,1]})
 =\alpha\E\log\Phi\Big(\frac{\sqrt q\,G-\kappa}{\sqrt{1-q}}\Big)+\frac{q}{2(1-q)}+\frac12\log(1-q).
\end{equation}
These are the replica-symmetric order parameters. The next lemma shows that at very negative
margins every constrained minimizer is of this form, with values bounded below. Jagannath and
Tobasco used first-order conditions in a similar way to prove replica symmetry in parts of the
phase diagram of mixed $p$-spin models \cite[Theorem~1.9]{JagannathTobasco2017}. Their argument
checks a sufficient condition for optimality, which relies on convexity; here we instead exclude
a second support point for every constrained minimizer.

\begin{lemma}\label{I:hw:deep}
There is $\kappa_0=\kappa_0(\alpha)\le-1$ such that for every $\kappa\le\kappa_0$ and every
$r\in[0,1)$, every minimizer of $\cP_\kappa$ over $\cU_r$ equals $\1_{[q,1]}$ for some
$q\in[0,r]$, and
\begin{equation}\label{I:hw:RSlower}
 \PRS_\kappa(q)\ge-\frac14-\alpha C_0\qquad(0\le q<1).
\end{equation}
\end{lemma}

\begin{proof}
For $z\ge0$ we have $V(z)\le2\phi(z)(z+1)$ by Part~II, \Cref{II:fun:gauss}(e), so
$V(z)\to0$ as $z\to\infty$. Since $V$ is decreasing (\Cref{I:hw:gauss}(ii)), we can choose
$z_0\ge1$ with $\alpha V(z)^2\le\alpha V(z_0)^2<s_\alpha/2$ for all $z\ge z_0$. Since $\Phi$ and $m$
are increasing, we can then choose $\kappa_0\le-z_0$ with $\alpha\Phi(\kappa_0+z_0)<s_\alpha/2$ and
$\alpha m(\kappa_0+1)\le\frac12$. Let $\kappa\le\kappa_0$; then these three inequalities hold
with $\kappa$ in place of $\kappa_0$.

Let $\gamma\in\cU$ with $Q>0$. Since $\gamma\ge0$ and $b>0$, $X_Q=B_Q+\int_0^Q\gamma b\dd q\ge B_Q$.
Using \eqref{I:hw:SQ}, the bound $V<1$ on $\{Z<z_0\}$, and $\alpha V^2<s_\alpha/2$ on $\{Z\ge z_0\}$,
we get
\[
 S(Q)\le\alpha\Prob(Z<z_0)+\frac{s_\alpha}2\le\alpha\Prob\big(B_Q<\kappa+z_0\sqrt\delta\big)
 +\frac{s_\alpha}2\le\alpha\Phi(\kappa+z_0)+\frac{s_\alpha}2<s_\alpha .
\]
Here $\Prob(B_Q<\kappa+z_0\sqrt\delta)\le\Prob(B_Q<\kappa+z_0)=\Phi((\kappa+z_0)/\sqrt Q)$
because $z_0\sqrt\delta\le z_0$, and $(\kappa+z_0)/\sqrt Q\le\kappa+z_0$ because $\kappa+z_0\le0$
and $\sqrt Q\le1$. An order parameter with $Q=0$ is the point mass at $0$. Hence, by
\Cref{I:fun:top}, for every $r\in[0,1)$ each minimizer of $\cP_\kappa$ over $\cU_r$ has a single
support point, that is, it equals $\1_{[q,1]}$ for some $q\in[0,r]$.

To bound \eqref{I:hw:RS} below, apply \eqref{I:hw:tailshift} with $t=(\kappa-\sqrt q\,G)/\sqrt{1-q}$
and $\theta=1/\sqrt{1-q}\ge1$:
\[
 \log\Phi\Big(\frac{\sqrt q\,G-\kappa}{\sqrt{1-q}}\Big)\ge-\frac{(\kappa+1-\sqrt q\,G)_+^2}{2(1-q)}-C_0 .
\]
Since $\kappa+1\le0$ and $\sqrt q\le1$, for $q>0$ we have
$\E(\kappa+1-\sqrt q\,G)_+^2=q\,m\big((\kappa+1)/\sqrt q\big)\le q\,m(\kappa+1)$, and this also holds
for $q=0$. With $\alpha m(\kappa+1)\le\frac12$ and $\delta=1-q$ we obtain
\[
 \PRS_\kappa(q)\ge\frac{q}{4\delta}+\frac12\log\delta-\alpha C_0
 =\frac14\Big(\frac1\delta-2\log\frac1\delta\Big)-\frac14-\alpha C_0\ge-\frac14-\alpha C_0 ,
\]
because $y\ge2\log y$ for all $y>0$.
\end{proof}

\begin{proposition}\label{I:fun:finite}
For every $\alpha>0$,
\[
 -\infty<\kc(\alpha)\le\kRS(\alpha)<\infty,
\]
where $\kRS(\alpha)$ is the unique solution of $\alpha\,m(\kRS)=1$. In particular $\kc(\alpha)<0$
if $\alpha>2$.
\end{proposition}

\begin{proof}
The function $m$ is continuous and strictly increasing, since $m'(k)=2\E(k-G)_+>0$, and it
tends to $0$ as $k\to-\infty$ and to $\infty$ as $k\to\infty$. Hence $\kRS$ exists, is unique, and
is finite.

\proofpart{The upper bound.} Let $\alpha m(\kappa)>1$. The upper bound in \eqref{I:hw:tail} gives
\[
 \PRS_\kappa(q)\le\frac{q-\alpha\E(\kappa-\sqrt q\,G)_+^2}{2(1-q)}+\frac12\log(1-q).
\]
As $q\uparrow1$ the numerator tends to $1-\alpha m(\kappa)<0$ by dominated convergence, so the
right side tends to $-\infty$. Hence $\cP_*(\kappa)=-\infty$ whenever $\alpha m(\kappa)>1$, and
$\kc\le\kRS$.

\proofpart{The lower bound.} Let $\kappa_0$ be as in \Cref{I:hw:deep}. By that lemma and \eqref{I:hw:RSlower},
$\cP_*^r(\kappa_0)\ge\inf_{q\in[0,1)}\PRS_{\kappa_0}(q)\ge-\frac14-\alpha C_0$ for every $r<1$.
Letting $r\uparrow1$ gives $\cP_*(\kappa_0)>-\infty$, hence $\kc\ge\kappa_0>-\infty$.

Finally $m(0)=\E G_-^2=\frac12$, so $\alpha m(0)>1$ if $\alpha>2$. Since $m$ is increasing and
$\alpha m(\kRS)=1$, this gives $\kc\le\kRS<0$.
\end{proof}

El Alaoui and Sellke observed the bound $\kc\le\kRS$, stated in terms of the constraint density,
in the remark after \cite[Conjecture~1]{ElAlaouiSellke2022}; their argument is the one above,
with $\gamma=\1_{[q,1]}$ and $q\to1$. For $\alpha>2$, combined with \Cref{I:thm:capacity}(ii),
the bound $\kc\le\kRS$ recovers the replica-symmetric upper bound on the capacity, which
Stojnic proved for every margin \cite[Section~2.3]{Stojnic2013Gardner}.

\section{Divergence at the critical margin}\label{I:hw:critical-sec}

Since $\kc$ is finite, we can approach it from both sides. Above $\kc$ the value is $-\infty$,
but the constrained minima $\cP_*^r(k)$ of \eqref{I:hw:mr} take every sufficiently negative finite
value. The value inequality \eqref{I:fun:valueineq} and the slope bound transport such a value down
to $\kc-\eta$.

\begin{theorem}\label{I:fun:critical}
For every $\alpha>0$ the function $\cP_*$ is finite, nonincreasing, concave, and continuous on
$(-\infty,\kc)$, and $\cP_*(\kappa)=-\infty$ for $\kappa\ge\kc$. More precisely, with
$C_*=C_{\kc}$, for all sufficiently small $\eta>0$,
\begin{equation}\label{I:hw:critbound}
 \cP_*(\kc-\eta)\le\frac12\log\eta+\frac12\log(2\alpha C_*)+\frac12 .
\end{equation}
\end{theorem}

\begin{proof}
Let $\kappa<\kc$. By the definition of $\kc$ as a supremum there is $\kappa'>\kappa$ with
$\cP_*(\kappa')>-\infty$, and monotonicity (\Cref{I:fun:slope}) gives
$\cP_*(\kappa)\ge\cP_*(\kappa')>-\infty$; also $\cP_*(\kappa)<0$ by \eqref{I:hw:test}. Thus $\cP_*$
is finite on the open interval $(-\infty,\kc)$, which is nonempty by \Cref{I:fun:finite}, and it is
nonincreasing and concave there by \Cref{I:fun:slope}; a finite concave function on an open
interval is continuous. For $\kappa>\kc$, $\cP_*(\kappa)=-\infty$ by the definition of $\kc$.

Fix $k>\kc$. We first show that $r\mapsto\cP_*^r(k)$ is continuous on $[0,1)$. Let
$r<r'\le r''<1$ and let $\gamma'$ minimize $\cP_k$ over $\cU_{r'}$. The order parameter
$\max\{\gamma',\1_{[r,1]}\}$ belongs to $\cU_r$ and is at $L^1$ distance at most $r'-r$ from
$\gamma'$. If $\omega$ is a modulus of continuity of $\cP_k$ on the compact class $\cU_{r''}$, then
$\cP_*^{r'}(k)\le\cP_*^r(k)\le\cP_*^{r'}(k)+\omega(r'-r)$. This proves continuity on $[0,r'']$ for
every $r''<1$.

Moreover $\cP_*^0(k)=\alpha\log\Phi(-k)<0$, and $\cP_*^r(k)\downarrow\cP_*(k)=-\infty$ as
$r\uparrow1$. By the intermediate value theorem, every $w<\alpha\log\Phi(-k)$ equals
$\cP_*^r(k)$ for some $r\in[0,1)$. Let $\gamma$ minimize $\cP_k$ over this $\cU_r$, so that
$\cP_k(\gamma)=w$. By \eqref{I:fun:valueineq}, $1-Q_\gamma>\e^{2w}$, and hence
$\lambda_\gamma(0)\ge1-Q_\gamma>\e^{2w}$. For $k'<k$, the tangent-line bound \eqref{I:hw:tangent}
and the slope bound \eqref{I:hw:slopebound} give
\[
 \cP_*(k')\le\cP_{k'}(\gamma)\le w+\alpha(k-k')\,b_{\gamma,k}(0,0)\le w+\alpha(k-k')\,C_k\e^{-2w}.
\]
Now let $\eta>0$ and $w<\alpha\log\Phi(-\kc)$. The function $k\mapsto\alpha\log\Phi(-k)$ is
continuous, so $w<\alpha\log\Phi(-k)$ for all $k>\kc$ sufficiently close to $\kc$, and for such
$k$ the bound holds with $k'=\kc-\eta$. Letting $k\downarrow\kc$ and using the continuity of
$k\mapsto C_k$, we obtain
\[
 \cP_*(\kc-\eta)\le w+\alpha\eta C_*\e^{-2w}.
\]
The choice $w=\frac12\log(2\alpha C_*\eta)$ makes the last term equal to $\frac12$, and it is
admissible when $\frac12\log(2\alpha C_*\eta)<\alpha\log\Phi(-\kc)$, that is, for all
sufficiently small $\eta$. This proves \eqref{I:hw:critbound}. Since $\cP_*$ is nonincreasing,
$\cP_*(\kc)\le\cP_*(\kc-\eta)$ for every such $\eta$, so $\cP_*(\kc)=-\infty$.
\end{proof}

We return to the deep margins of \Cref{I:hw:deep}. There the variational problem is replica
symmetric: the infimum is a minimum over the one-parameter family \eqref{I:hw:RS}.

\begin{corollary}\label{I:hw:rsdeep}
Let $\kappa_0=\kappa_0(\alpha)$ be as in \Cref{I:hw:deep}, and let $\kappa\le\kappa_0$. Then
$\kappa<\kc$, and every minimizer of $\cP_\kappa$ over $\cU$ equals $\1_{[q,1]}$ for some
$q\in(0,1)$. In particular
\[
 \cP_*(\kappa)=\min_{q\in[0,1)}\PRS_\kappa(q)>-\infty .
\]
If $\alpha\le1$, the same holds for every $\kappa<\kc$.
\end{corollary}

\begin{proof}
By \Cref{I:hw:deep} and the proof of \Cref{I:fun:finite}, $\cP_*(\kappa)\ge\cP_*(\kappa_0)>-\infty$,
so minimizers exist by \Cref{I:fun:existence}, and $\kappa<\kc$ because $\cP_*(\kc)=-\infty$ by
\Cref{I:fun:critical}. A minimizer $\gamma$ minimizes $\cP_\kappa$ over $\cU_r$ for every
$r\in(Q,1)$, so $\gamma=\1_{[Q,1]}$ by \Cref{I:hw:deep}, and $Q>0$ by \eqref{I:hw:stat}. Hence
$\cP_*(\kappa)=\PRS_\kappa(Q)\ge\inf_q\PRS_\kappa(q)\ge\cP_*(\kappa)$, and the infimum is attained
at $q=Q$. If $\alpha\le1$ and $\kappa<\kc$, minimizers exist by \Cref{I:fun:existence}, and
\Cref{I:fun:top} shows directly that each of them has a single support point.
\end{proof}

\section{Pinning of the top and collapse of minimizers}\label{I:hw:pin-sec}

By \eqref{I:fun:valueineq}, a finite value keeps the top of a minimizer away from one. For a
minimizer over all of $\cU$ the value identity is exact, and it also gives the converse: a very
negative value forces the top close to one. The reason is that the terminal term $\alpha\E h(Z)$
is only logarithmically negative, since $h(z)\ge-\log(1+z_-)-C_0$, and the slope bound
controls the negative part of $Z$.

\begin{lemma}\label{I:fun:pin}
Let $\kappa\in\R$ with $\cP_*(\kappa)>-\infty$, let $\gamma$ minimize $\cP_\kappa$ over $\cU$, and
put $\delta=1-Q_\gamma$. Then
\begin{equation}\label{I:hw:pin}
 \frac{1+\alpha}2\log\delta-\alpha\big(C_0+\log(1+C_\kappa)\big)\le\cP_*(\kappa)<\frac12\log\delta ,
\end{equation}
with $C_0=-\log\Phi(-1)$ as in \Cref{I:hw:gauss} and $C_\kappa$ as in \Cref{I:fun:slope}.
\end{lemma}

\begin{proof}
The upper bound in \eqref{I:hw:pin} is \eqref{I:fun:valueineq}. For the lower bound, the last
assertion of \Cref{I:fun:value} gives $\cP_*(\kappa)=\cP_\kappa(\gamma)=\frac12\log\delta+\alpha\E h(Z)$.
We first show that
\[
 h(z)\ge-\log(1+z_-)-C_0\qquad(z\in\R).
\]
For $z\ge0$ this holds because $h(z)\ge\log\Phi(z)\ge\log\frac12>-C_0$. For $z=-t<0$,
\eqref{I:hw:tail} gives $\log\Phi(-t)\ge-\frac12t^2-\log(1+t)-C_0$, and $R(-t)>t$ by
\Cref{I:hw:gauss}(i), so $\frac12R(z)^2\ge\frac12t^2$. Since $x\mapsto-\log(1+x)$ is convex on
$[0,\infty)$, Jensen's inequality gives $\E h(Z)\ge-\log(1+\E Z_-)-C_0$. By
\Cref{I:hw:gauss}(i), \eqref{I:hw:mart}, \Cref{I:fun:slope} and $\lambda(0)\ge\delta$,
\[
 \E Z_-\le\E R(Z)=\sqrt\delta\,b(0,0)<\frac{\sqrt\delta\,C_\kappa}{\lambda(0)}\le\frac{C_\kappa}{\sqrt\delta}.
\]
Since $\delta\le1$, $1+C_\kappa/\sqrt\delta\le(1+C_\kappa)/\sqrt\delta$. Hence
\[
 \cP_*(\kappa)\ge\frac12\log\delta-\alpha\log\frac{1+C_\kappa}{\sqrt\delta}-\alpha C_0
 =\frac{1+\alpha}2\log\delta-\alpha\big(C_0+\log(1+C_\kappa)\big).
\]
\end{proof}

Combined with the upper bound of \Cref{I:fun:critical} at the margin $\kc-\eta$, the lemma gives the
collapse of minimizers used in \Cref{I:sec:gaps}.

\begin{proposition}\label{I:fun:collapse-prop}
Let $\alpha>0$. There are constants $C,\eta_0>0$, depending only on $\alpha$, such that for
$0<\eta\le\eta_0$ every minimizer $\gamma$ of $\cP_{\kc-\eta}$ over $\cU$ satisfies
\begin{equation}\label{I:hw:collapserates}
 1-Q_\gamma\le C\eta^{1/(1+\alpha)},\qquad \lambda_\gamma(0)\le C\eta^{1/(2+2\alpha)} .
\end{equation}
\end{proposition}

\begin{proof}
Put $C_*=C_{\kc}$. Since $C_\kappa$ is increasing in $\kappa$, $C_\kappa\le C_*$ for $\kappa\le\kc$.
By \Cref{I:fun:critical} there is $\eta_0\in(0,1]$ such that
$\cP_*(\kc-\eta)\le\frac12\log\eta+C_1$ for $0<\eta\le\eta_0$, with
$C_1=\frac12\log(2\alpha C_*)+\frac12$. Fix such $\eta$, put $k=\kc-\eta$, and let $\gamma$ be a
minimizer of $\cP_k$ over $\cU$, which exists by \Cref{I:fun:existence}; write $\delta=1-Q_\gamma$. By
\eqref{I:hw:pin} with $C_k\le C_*$,
\[
 \frac{1+\alpha}2\log\delta-C_2\le\cP_*(k)\le\frac12\log\eta+C_1,\qquad C_2=\alpha\big(C_0+\log(1+C_*)\big),
\]
so $\delta\le C_3\eta^{1/(1+\alpha)}$ with $C_3=\e^{2(C_1+C_2)/(1+\alpha)}$. The minimizer $\gamma$
minimizes $\cP_k$ over $\cU_r$ for every $r\in(Q_\gamma,1)$, so \eqref{I:hw:lambdatop} applies:
with $C_4=\max\{1,2\alpha C_*/s_\alpha\}$,
$\lambda_\gamma(0)\le C_4\sqrt\delta\le C_4C_3^{1/2}\eta^{1/(2+2\alpha)}$.
\end{proof}

The proof uses the exact value of $\cP_*$ at a minimizer, so it says nothing about the tops of
near-minimizers. For $\alpha>2$, the bound $1-Q_\gamma\le C\eta^{1/(1+\alpha)}$ for every $\gamma$ with
$\cP_{\kc-\eta}(\gamma)\le\cP_*(\kc-\eta)+1$, and a lower bound
$\cP_*(\kc-\eta)\ge\alpha\log\eta-C$ of the same logarithmic order as \eqref{I:hw:critbound}, are
proved in Part~II through a comparison with the zero-temperature functional
(Part~II, \Cref{II:fun:rates}); in this part only \Cref{I:cor:logvolume} uses the
lower bound.

\Cref{I:fun:critical} and \Cref{I:fun:collapse-prop} are the bounds behind the comparison with
the physical picture of jamming in \Cref{I:sec:intro}; the mass $\lambda_\gamma(0)$ measures the
order parameter below the top.

\section{Proof of the theorem on the variational problem}\label{I:hw:proof-jamming}

We collect the results of this chapter; recall that $Q_\gamma=1-\delta$ is the top of the support
of $\mu_\gamma$ and that $\lambda_\gamma(0)=\int_0^1\gamma$.

\begin{proof}[Proof of \Cref{I:thm:jamming}]
Part (i) is \Cref{I:fun:existence}, part (ii) is \Cref{I:fun:finite}, and part (iii) is
\Cref{I:fun:critical}, with $C_*=C_{\kc}$. In part (iv), the pinning inequality is \Cref{I:fun:pin},
and the bounds on minimizers at the margin $\kc-\eta$ are \eqref{I:hw:collapserates} in
\Cref{I:fun:collapse-prop}. Part (v) is \Cref{I:hw:rsdeep}. This proves the theorem.
\end{proof}

\chapter{The critical margin near \texorpdfstring{$\alpha=2$}{alpha=2}}\label{I:sec:gardner}

This chapter proves \Cref{I:thm:gardner}: for constraint densities slightly above two, the
critical margin lies below Gardner's prediction $\kRS$ by at least a constant times the cube of the
distance to two. Throughout the chapter, $\alpha=2+e$ with $e>0$ small.

Step~4 of \Cref{I:sec:ideas} outlines the argument. It uses only the definition
\eqref{I:eq-kappac} of $\kc$, the Cole--Hopf recursion of \Cref{I:pf:step} for one explicit order
parameter, the tail bound \eqref{I:hw:tail} and one-dimensional Gaussian calculus, part of which
is taken from Part~II (\Cref{II:fun:gauss,II:lem:krs}). \Cref{I:cub:krs}
records the behavior of $\kRS$ near $\alpha=2$. \Cref{I:cub:twolevel} bounds the value of an
explicit order parameter with two support points near one by an explicit Gaussian integral
$J_\ell$, and deduces that one negative value of $J_\ell$ bounds $\kc$ from above.
\Cref{I:cub:expansion} expands $J_\ell$, and the proof of \Cref{I:thm:gardner} combines the three
lemmas.

In the notation of Part~II, $J_\ell(k)=J^k(\ell^{-1}\1_{[1-\ell,1)})$ is the value of the
zero-temperature functional $J^k$ (Part~II, \eqref{II:fun:J}) at the coefficient $\ell^{-1}$
carried by the block $[1-\ell,1)$. Part~II proves the bound of \Cref{I:thm:gardner} with this
coefficient (Part~II, \Cref{II:thm:cubic}), and transfers it to $\kc$ through the
characterization of $\kc$ as the threshold of $J^k$ (Part~II, \Cref{II:thm:kJ}). The same
characterization and a dual certificate for $J^k$ give the matching bound $\kRS-\kc\le Ce^3$, so
the order $e^3$ is sharp (\Cref{I:cor:thresholds}).
\Cref{I:cub:expansion} is a two-sided form of the bound in Step~3 of the proof of Part~II,
\Cref{II:thm:cubic}. Here \Cref{I:cub:twolevel} bounds $\cP_\kappa$ by $J_\ell$ directly, so we
need only the explicit form of $J_\ell$ and no comparison of $\cP_\kappa$ with $J^k$.

Stojnic proved upper bounds on the capacity through a partially lifted version of his random
duality theory, and numerical evaluation indicates that they lie below Gardner's prediction
\cite{Stojnic2013}; he later proposed fully lifted versions, evaluated numerically at finite levels
of lifting \cite{Stojnic2023}. The upper bound of Montanari, Zhong, and Zhou, discussed after
\Cref{I:cor:gardner}, is expressed through the Gaussian exponential moment
$\E\exp(-t(k-G)_+^2)$ \cite[Definition~2]{MontanariZhongZhou2024}, and $\e^{\cE(z)}$ in
\eqref{I:cub:E} below is this moment at $t=\frac12$ and $k=-z$. The quadratic penalty that replaces
the hard-wall datum in \Cref{I:cub:twolevel} is the jamming-limit boundary condition of Franz and
Parisi \cite[(15)]{FranzParisi2016}, whose scaling regime near jamming also places the relevant
overlaps close to one. What differs here is the trial order parameter, whose second atom sits at
the bottom of a thin layer of relative width $\ell\asymp e^2$ below the top, and the analysis of the
gain of this layer to order $e^3$ near $\alpha=2$, where $\kRS$ is close to zero.

Besides $m(k)=\E(k-G)_+^2$ we use $m_1(k)=\E(k-G)_+$ and $\phi_0=\phi(0)=(2\pi)^{-1/2}$. By
Part~II, \Cref{II:fun:gauss}(g),
\begin{equation}\label{I:cub:mformulas}
 m(k)=(1+k^2)\Phi(k)+k\phi(k),\qquad m_1(k)=k\Phi(k)+\phi(k),\qquad m'=2m_1,\qquad m_1'=\Phi ,
\end{equation}
and $\Phi-m=-k\,m_1$. In particular $m_1>0$, $m$ is increasing and convex, and $m_1$
is increasing. For $\alpha=2+e$, Gardner's prediction $\kRS$ is defined by $\alpha m(\kRS)=1$
(\Cref{I:fun:finite}).

\begin{lemma}\label{I:cub:krs}
There is a numerical constant $e_1\in(0,1]$ such that for $0<e\le e_1$ and $\alpha=2+e$,
\begin{equation}\label{I:cub:krsbounds}
 -\frac12<\kRS<0,\qquad
 \alpha\Phi(\kRS)-1=\alpha\abs{\kRS}\,m_1(\kRS)\ge c_\Phi\,e,\qquad c_\Phi=\frac{m_1(-1/2)}{4\phi_0}>0 .
\end{equation}
\end{lemma}

\begin{proof}
Let $e_{\rm g}$ be the numerical constant of Part~II, \Cref{II:lem:krs}, and put
$e_1=\min\{e_{\rm g},1\}$. For $0<e\le e_1$, part~(a) there gives $-\frac12<\kRS<0$, and part~(b)
gives the identity in \eqref{I:cub:krsbounds} and the lower bound $c_\Phi e$, where $c_\Phi>0$ because
$m_1>0$.
\end{proof}

Part~II, \Cref{II:lem:krs}(a), also gives the expansion of $\kRS$ quoted in the
introduction: for $0<e\le e_1$,
\begin{equation}\label{I:cub:krsexp}
 \kRS(2+e)=-\frac e{8\phi_0}+O(e^2)=-\frac{\sqrt{2\pi}}8\,e+O(e^2).
\end{equation}

We now introduce the explicit Gaussian integral. For $z\in\R$ put
\begin{equation}\label{I:cub:E}
 \cE(z)=\log\E\exp\Big(-\frac12(z+G)_-^2\Big),
\end{equation}
and for $0<\ell\le\frac12$ and $k\in\R$ put
\begin{equation}\label{I:cub:J}
 J_\ell(k)=\alpha\ell\,\E\,\cE\big(Y_\ell(k)\big)+\frac{1-\ell}4+\frac{\ell\log2}2,
 \qquad Y_\ell(k)=\frac{\sqrt{1-\ell}\,G-k}{\sqrt\ell}.
\end{equation}
Since $\e^{-(z+G)_-^2/2}\ge\1_{\{z+G\ge0\}}$ and $(z+G)_-^2\le(z+G)^2$, we have
$\cE(z)\ge\log\Phi(z)$ and $\cE(z)\ge\log\E\e^{-(z+G)^2/2}$; the Gaussian integral
\begin{equation}\label{I:cub:A}
 \E\,\e^{-(z+G)^2/2}=\frac1{\sqrt{2\pi}}\int_\R\e^{-(g+z/2)^2-z^2/4}\dd g=\frac{\e^{-z^2/4}}{\sqrt2}
\end{equation}
follows from $g^2+(z+g)^2=2(g+z/2)^2+z^2/2$. The function $\cE$ is nondecreasing, because $(z+G)_-$ is
nonincreasing in $z$. Hence $0\ge\cE(z)\ge\cE(\min\{z,0\})\ge-\frac14z_-^2-\frac12\log2$ for all $z$,
and $J_\ell(k)$ is finite. Since $Y_\ell(k)$ is decreasing in $k$, the map $k\mapsto J_\ell(k)$ is
nonincreasing.

The next lemma is the only place where the Parisi functional enters. It evaluates the functional
at an order parameter with atoms at two levels near one, and bounds its energy term by replacing
the hard-wall datum with a quadratic penalty.

\begin{lemma}\label{I:cub:twolevel}
Let $\kappa\in\R$, $0<\ell\le\frac12$, and $\delta\in(0,1)$ with $\delta<(1-\delta)\ell$. Put
\[
 Q=1-\delta,\qquad p=Q(1-\ell),\qquad a=\frac\delta{Q\ell}\in(0,1),\qquad
 \gamma_\delta=a\1_{[p,Q)}+\1_{[Q,1]} .
\]
Then $\gamma_\delta\in\cU$, $Q_{\gamma_\delta}=Q$, and
\begin{equation}\label{I:cub:upper}
 \cP_\kappa(\gamma_\delta)\le\frac Q\delta\,J_\ell\Big(\frac\kappa{\sqrt Q}\Big)+\frac12\log\delta .
\end{equation}
Consequently, if $J_\ell(k)<0$ for some $k\in\R$ and $\ell\in(0,\frac12]$, then $\kc\le k$.
\end{lemma}

\begin{proof}
The function $\gamma_\delta$ is nondecreasing, right-continuous, equal to one on $[Q,1]$ and at most
$a<1$ on $[0,Q)$, so $\gamma_\delta\in\cU$ and $Q_{\gamma_\delta}=Q$. It is a step order parameter,
so $u=u_{\gamma_\delta}(\cdot,\cdot\,;\kappa)$ is given on $[0,Q]$ by the recursion
\eqref{I:pf:recursion} with terminal time $Q$ and terminal datum
$f(x)=\log\Phi((x-\kappa)/\sqrt\delta)$:
\[
 u(p,\cdot)=\cT_{a,Q\ell}f,\qquad u(0,\cdot)=\cT_{0,p}\,u(p,\cdot),
\]
because $Q-p=Q\ell$. By the upper bound in \eqref{I:hw:tail} with $t=(\kappa-x)/\sqrt\delta$,
\[
 \delta f(x)\le g(x):=-\frac12(\kappa-x)_+^2\qquad(x\in\R).
\]
By the homogeneity \ref{I:pf:T3} with $t=\delta$ and the monotonicity \ref{I:pf:T1}, and since
$a/\delta=1/(Q\ell)$,
\[
\begin{aligned}
 \delta\,u(p,x)&=\cT_{1/(Q\ell),\,Q\ell}(\delta f)(x)\le\cT_{1/(Q\ell),\,Q\ell}\,g(x)\\
 &=Q\ell\log\E\exp\Big(-\frac{(\kappa-x-\sqrt{Q\ell}\,G)_+^2}{2Q\ell}\Big)
 =Q\ell\,\cE\Big(\frac{x-\kappa}{\sqrt{Q\ell}}\Big),
\end{aligned}
\]
where in the last step we used $(\kappa-x-\sqrt{Q\ell}\,G)/\sqrt{Q\ell}=-(z+G)$ with
$z=(x-\kappa)/\sqrt{Q\ell}$, $(-(z+G))_+=(z+G)_-$, and the definition \eqref{I:cub:E}. Applying the monotone operator $\cT_{0,p}$ and
using $p=Q(1-\ell)$,
\[
 \delta\,u(0,0)\le Q\ell\,\E\,\cE\Big(\frac{\sqrt p\,G-\kappa}{\sqrt{Q\ell}}\Big)
 =Q\ell\,\E\,\cE\Big(Y_\ell\big(\kappa/\sqrt Q\big)\Big).
\]

For the entropy term $\CS(\gamma_\delta)$ we use the cutoff $Q$ in \eqref{I:eq-parisi}. On $[p,Q]$,
$\lambda_{\gamma_\delta}(q)=\delta+a(Q-q)$, and on $[0,p]$, $\lambda_{\gamma_\delta}(q)=\delta+aQ\ell=2\delta$.
Hence
\[
\begin{aligned}
 \CS(\gamma_\delta)&=\frac12\int_0^p\frac{\dd q}{2\delta}+\frac12\int_p^Q\frac{\dd q}{\delta+a(Q-q)}
 +\frac12\log\delta=\frac p{4\delta}+\frac1{2a}\log\frac{\delta+aQ\ell}\delta+\frac12\log\delta\\
 &=\frac Q\delta\Big(\frac{1-\ell}4+\frac{\ell\log2}2\Big)+\frac12\log\delta .
\end{aligned}
\]
Adding $\alpha u(0,0)$ gives \eqref{I:cub:upper}.

For the last assertion, let $J_\ell(k)<0$ and $\kappa'>k$. As $\delta\downarrow0$ we have $Q\to1$
and $\kappa'/\sqrt Q\to\kappa'>k$, so for all sufficiently small $\delta$ the hypothesis
$\delta<(1-\delta)\ell$ holds and $\kappa'/\sqrt Q\ge k$. For such $\delta$, \eqref{I:cub:upper} and the
monotonicity of $J_\ell$ give
\[
 \cP_*(\kappa')\le\cP_{\kappa'}(\gamma_\delta)\le\frac Q\delta J_\ell(k)+\frac12\log\delta ,
\]
and the right side tends to $-\infty$ as $\delta\downarrow0$. Hence $\cP_*(\kappa')=-\infty$ for every
$\kappa'>k$, and \eqref{I:eq-kappac} gives $\kc\le k$.
\end{proof}

The next lemma expands $J_\ell$ in the width $\ell$. The first term of the expansion is the value
obtained from the replica-symmetric order parameters, and the second is the gain produced by the
thin layer.

\begin{lemma}\label{I:cub:expansion}
There is a numerical constant $C_J$ such that for $0<\alpha\le3$, $0<\ell\le\frac12$, and $\abs k\le1$,
\begin{equation}\label{I:cub:expand}
 \Big|J_\ell(k)-\frac{1-\alpha m(k)}4+\frac\ell2\,\mathsf d\,\big(\alpha\Phi(k)-1\big)\Big|\le C_J\ell^{3/2},
 \qquad \mathsf d=\log2-\frac12 .
\end{equation}
Moreover $\mathsf d>0$.
\end{lemma}

\begin{proof}
We divide the proof into three steps. First we isolate an integrable remainder of $\cE$, then we
rewrite $J_\ell$ exactly with it, and finally we expand the explicit terms.

\proofstep{1}{An integrable remainder.} Put
\[
 \cR(z)=\cE(z)+\frac14z_-^2+\frac{\log2}2\1_{\{z<0\}}\qquad(z\in\R).
\]
Let $z<0$ and write $A(z)=\e^{-z^2/4}/\sqrt2$, so that $\cR(z)=\log(\e^{\cE(z)}/A(z))$ by \eqref{I:cub:A}.
Since $(z+G)_-^2\le(z+G)^2$, with equality on $\{z+G\le0\}$,
\[
 0\le\e^{\cE(z)}-A(z)=\E\Big[1-\e^{-(z+G)^2/2};\,z+G>0\Big]\le\Prob(z+G>0)=\Phi(z).
\]
Hence $0\le\cR(z)\le\log(1+\Phi(z)/A(z))\le\sqrt2\,\e^{z^2/4}\Phi(z)$. For $-1\le z<0$ the right
side is at most $\sqrt2\,\e^{1/4}$, and for $z=-t\le-1$ the Mills bound of \Cref{I:pf:gauss}(i) gives
$\sqrt2\,\e^{t^2/4}\Phi(-t)\le\sqrt2\,\e^{t^2/4}\phi(t)/t\le\sqrt2\,\phi_0\e^{-t^2/4}$. Now let
$z\ge0$. Then $\Phi(z)\le\e^{\cE(z)}\le1$, so
$0\le-\cR(z)=-\cE(z)\le-\log\Phi(z)=-\log(1-\Phi(-z))\le2\Phi(-z)$, because $\Phi(-z)\le\frac12$ and
$-\log(1-y)\le2y$ for $0\le y\le\frac12$. Since $\int_0^\infty\Phi(-z)\dd z=\E G_+=\phi_0$, these
bounds give $\norm{\cR}_{L^1(\R)}<\infty$.

\proofstep{2}{An exact formula.} Write $Y=Y_\ell(k)$ and, as in Part~II, put
$m(k;t)=\E(k-\sqrt t\,G)_+^2$ for $t>0$, so that $m(k;1)=m(k)$. Then $\E Y_-^2=m(k;1-\ell)/\ell$ and
$\Prob(Y<0)=\Phi(k/\sqrt{1-\ell})$, so the definitions \eqref{I:cub:J} of $J_\ell$ and of $\cR$ give
\begin{equation}\label{I:cub:exact}
 J_\ell(k)=\frac{1-\ell-\alpha m(k;1-\ell)}4
 +\frac{\ell\log2}2\Big(1-\alpha\Phi\big(k/\sqrt{1-\ell}\big)\Big)+\alpha\ell\,\E\cR(Y).
\end{equation}
The variable $Y$ is Gaussian with variance $(1-\ell)/\ell\ge1/(2\ell)$, so its density is at most
$\phi_0\sqrt{2\ell}$, and
\[
 \abs{\alpha\ell\,\E\cR(Y)}\le3\sqrt2\,\phi_0\norm{\cR}_{L^1}\,\ell^{3/2}.
\]

\proofstep{3}{Expansion of the explicit terms.} Gaussian integration by parts,
$\frac{\dd}{\dd t}\E F(\sqrt t\,G)=\frac12\E F''(\sqrt t\,G)$ applied to $F(y)=(k-y)_+^2$, gives
$\partial_tm(k;t)=\Phi(k/\sqrt t)$. For $t\in[\frac12,1]$,
\[
 \Big|\frac{\dd}{\dd t}\Phi\big(k/\sqrt t\big)\Big|=\frac{\abs k\,\phi(k/\sqrt t)}{2t^{3/2}}
 \le\sqrt2\,\phi_0\abs k\le1 ,
\]
so $\abs{\Phi(k/\sqrt t)-\Phi(k)}\le1-t$. Integrating over $t\in[1-\ell,1]$ gives
$\abs{m(k;1-\ell)-m(k)+\ell\Phi(k)}\le\ell^2/2$, and also $\abs{\Phi(k/\sqrt{1-\ell})-\Phi(k)}\le\ell$.
Inserting these bounds into \eqref{I:cub:exact},
\[
 J_\ell(k)=\frac{1-\alpha m(k)}4+\frac\ell4\big(\alpha\Phi(k)-1\big)
 -\frac{\ell\log2}2\big(\alpha\Phi(k)-1\big)+\eps ,
\]
where $\abs\eps\le\frac{\alpha\ell^2}8+\frac{\alpha\ell^2\log2}2+3\sqrt2\,\phi_0\norm{\cR}_{L^1}\ell^{3/2}$.
The two middle terms combine to $-\frac\ell2\mathsf d(\alpha\Phi(k)-1)$, and $\ell^2\le\ell^{3/2}$, so
\eqref{I:cub:expand} holds with $C_J=\frac38+\frac32\log2+3\sqrt2\,\phi_0\norm{\cR}_{L^1}$. Finally
$\log2=\int_1^2t^{-1}\dd t>\frac12$, so $\mathsf d>0$.
\end{proof}

\begin{proof}[Proof of \Cref{I:thm:gardner}]
Let $c_\Phi$, $C_J$, and $\mathsf d$ be as in \Cref{I:cub:krs,I:cub:expansion}, and put
\[
 t=\Big(\frac{\mathsf d\,c_\Phi}{4C_J}\Big)^2,\qquad c=\frac{t\,\mathsf d\,c_\Phi}8 .
\]
Let $e_0\le e_1$ be so small that $te_0^2\le\frac12$, $ce_0^3\le\frac12$, and $3t\mathsf de_0^2\le1$.
Fix $0<e<e_0$, put $\alpha=2+e\le3$, $\ell=te^2$, $s=ce^3$, and $k=\kRS-s$. By \Cref{I:cub:krs},
$-1<k<0$, so \Cref{I:cub:expansion} applies and gives
\[
 J_\ell(k)\le\frac{1-\alpha m(k)}4-\frac{\ell\mathsf d}2\big(\alpha\Phi(k)-1\big)+C_J\ell^{3/2}.
\]
We bound the two explicit terms at $k=\kRS-s$ by their values at $\kRS$. Since $m$ is convex with
$m'=2m_1$, and $m_1(\kRS)\le m_1(0)=\phi_0$ because $\kRS<0$,
\[
 1-\alpha m(k)=\alpha\big(m(\kRS)-m(k)\big)\le\alpha m'(\kRS)\,s\le2\alpha\phi_0s .
\]
Since $\Phi'\le\phi_0$, \eqref{I:cub:krsbounds} gives $\alpha\Phi(k)-1\ge\alpha\Phi(\kRS)-1-\alpha\phi_0s\ge
c_\Phi e-\alpha\phi_0s$. Using $\alpha\phi_0\le3\phi_0<\frac32$, we obtain
\[
 J_\ell(k)\le\frac34s-\frac{\ell\mathsf d}2c_\Phi e+\frac34\mathsf d\ell s+C_J\ell^{3/2}
 =e^3\Big(\frac34c-\frac{t\mathsf dc_\Phi}2+C_Jt^{3/2}\Big)+\frac34\mathsf d\,t\,c\,e^5 .
\]
By the choice of $t$, $C_Jt^{3/2}=\frac14t\mathsf dc_\Phi$, and $\frac34c=\frac3{32}t\mathsf dc_\Phi$.
By the choice of $e_0$, $\frac34\mathsf dtce^5\le\frac14ce^3=\frac1{32}t\mathsf dc_\Phi e^3$. Hence
\[
 J_\ell(k)\le\Big(\frac3{32}-\frac{16}{32}+\frac8{32}+\frac1{32}\Big)t\mathsf dc_\Phi e^3
 =-\frac18\,t\,\mathsf d\,c_\Phi\,e^3<0 .
\]
Since $\ell\le\frac12$, \Cref{I:cub:twolevel} gives $\kc\le k=\kRS-ce^3$.
\end{proof}

The constant $c$ is not optimized, and the proof does not identify the limit of
$(\kRS-\kc)/e^3$.

\chapter{From soft free energy to hard feasible volume}\label{I:sec:hard-volume}

This chapter proves the lower bounds in \Cref{I:thm:capacity}(i),(ii) and
completes the proof of \Cref{I:thm:capacity}; Step~5 of \Cref{I:sec:ideas}
outlines the argument. The matching upper bounds are
\Cref{I:up-hardvolume,I:up-margin}; the second rests on the volume estimate from
one feasible point in \Cref{I:up-cap}. \Cref{I:vol:repair} shows that a
configuration whose total squared violation $\sum_a(k_0-b_a\cdot\sigma)_+^2$ at a
level $k_0$ is at most $tN$ can
be displaced by a vector of norm at most $4\sqrt{tN}$ to a point that satisfies
every constraint at a slightly smaller margin (\Cref{I:hv-sparse}). This rests
on the conditioning of the pattern matrix on sparse sets of rows
(\Cref{I:hv-matrix}).
\Cref{I:vol:smoothing} transfers volume by a Gaussian perturbation tangent to
the sphere (\Cref{I:hv-smoothing}). \Cref{I:vol:lower} combines the two with the
Parisi formula for a smooth concave penalty (\Cref{I:hv-hard-lower}), and
\Cref{I:vol:proof} proves \Cref{I:thm:capacity}.

For $\kappa\ge0$ the feasibility problem is convex: a nonzero point of the
ball that satisfies the constraints can be moved out along its ray to the
sphere, since $b_a\cdot(t\sigma)\ge b_a\cdot\sigma\ge\kappa$ for $t\ge1$, so
the feasible set on the sphere is nonempty exactly when its convex relaxation
in the ball contains a nonzero point. The passage from smooth concave
penalties to the hard constraints in \cite{ShcherbinaTirozzi2003} and
\cite[Chapter~8]{TalagrandVolII} uses this convexity. For negative margins we
replace convexity by a repair of small violations. For the present model, a
rounding step of this kind appears in \cite[Lemma~11]{ElAlaouiSellke2022}.
There El Alaoui and Sellke project a point with small total violation onto the
feasible polyhedron, and they bound the distance by convex duality and the
smallest positive singular value of the pattern matrix. Montanari, Zhong, and
Zhou use this rounding step in the proofs of
\cite[Theorems~4.1 and~5.1]{MontanariZhongZhou2024}. The repair of
\Cref{I:hv-sparse} also rests on convex duality. Our argument differs in three
respects. The pattern matrix enters through its operator norm and its
conditioning on sparse sets of rows, and not through its smallest positive
singular value. The repaired point satisfies the constraints at a margin lowered
by an additive slack $2\tau$, which allows the rows with small violation to
decrease. Finally, the conclusion is a lower bound on the feasible volume rather
than the existence of one feasible point.

Throughout this chapter, and in \Cref{I:sec:gaps}, $A=N^{-1/2}\bG$ denotes the
$M\times N$ matrix with rows $b_a=g_a/\sqrt N$, so that $(A\sigma)_a=b_a\cdot\sigma$.
We write $\norm{\cdot}$ for the Euclidean norm, $\norm{A}_{\mathrm{op}}$ for the
operator norm, $\1\in\R^M$ for the vector with all entries equal to one, and
$y_+=\max\{y,0\}$, applied entrywise to vectors. Inequalities between vectors
are entrywise. Thus
\[
 S_N(\kappa)=\{\sigma\in S_N:A\sigma\ge\kappa\1\},\qquad
 V_N(\kappa)=\mu_N(S_N(\kappa)).
\]
Since $M/N\to\alpha$, we may and do assume that $N$ is so large that
$\alpha N/2\le M\le(\alpha+1)N$.

\section{Repairing a small violation vector}\label{I:vol:repair}

Let $u\in\R^N$ and $k_0\in\R$, and let $w=(k_0\1-Au)_+$ be the vector of
violations of the constraints at margin $k_0$. We look for a displacement $d$
with $A(u+d)\ge(k_0-2\tau)\1$, where $\tau>0$ is small. If $\norm w^2\le tN$,
then at most $tN/\tau^2$ rows have violation larger than $\tau$. The
displacement must raise these rows by almost their violation, while it may lower
every other row by up to $\tau$. A displacement with this property and with norm
comparable to $\norm w$ exists when $A^{\mathsf T}$ is well conditioned on vectors
supported on few rows. For $1\le m\le\min\{M,N\}$ we therefore define the
smallest singular value of $A^{\mathsf T}$ over vectors supported on at most $m$
rows,
\[
 s_m(A)=\inf\bigl\{\norm{A^{\mathsf T}y}:\ y\in\R^M,\ \norm y=1,\
 \abs{\supp y}\le m\bigr\}.
\]
\Cref{I:hv-matrix} shows that the Gaussian matrix $A$ has this property, together
with a bound on its operator norm, with overwhelming probability, and
\Cref{I:hv-sparse} then constructs the displacement. A lower bound on $s_m(A)$
is the lower half of the restricted isometry property \cite{CandesTao2005} for
the $N\times M$ matrix $A^{\mathsf T}$, and we prove it by the net argument of
\cite{BDDW2008}; see also \cite[Theorem~5.65]{Vershynin2012}.

The proof of \Cref{I:hv-matrix} uses the operator-norm bound of
\Cref{I:lo:opnorm}, nets, and one chi-square tail bound. For each
$\eps\in(0,1]$, the unit sphere of $\R^n$ contains an $\eps$-net with at
most $(1+2/\eps)^n$ points (volumetric bound). If $X$ has the chi-square law
with $n$ degrees of freedom, then $\E\e^{-X/6}=(3/4)^{n/2}$, and Markov's
inequality applied to $\e^{-X/6}$ gives
\begin{equation}\label{I:vol:chi2}
 \Prob\{X\le3n/4\}\le\e^{n/8}\Bigl(\frac34\Bigr)^{n/2}
 =\e^{-n(\frac12\log\frac43-\frac18)}\le\e^{-n/64},
\end{equation}
since $\frac12\log\frac43-\frac18>0.018>\frac1{64}$.

\begin{lemma}\label{I:hv-matrix}
There are constants $s\in(0,\min\{\alpha,1\}/4)$, $K\ge1$, and $c>0$, depending
only on $\alpha$, such that for all sufficiently large $N$ the event
\[
 E_N=\Bigl\{\norm{A}_{\mathrm{op}}\le K,\quad s_{\lfloor2sN\rfloor}(A)\ge\tfrac12\Bigr\}
\]
has probability at least $1-\e^{-cN}$.
\end{lemma}

\begin{proof}
We divide the proof into two steps: we first treat the operator norm and then
the sparse singular values.

\proofstep{1}{The operator norm.} Put $K=\sqrt{\alpha+1}+2$.
Then $K\ge1$, and $K$ depends only on $\alpha$. \Cref{I:lo:opnorm}, applied to
the matrix $\bG=\sqrt N A$ with $t=\sqrt N$, gives
$\Prob\{\norm{A}_{\mathrm{op}}>\sqrt{M/N}+2\}\le2\e^{-N/2}$. Since
$M\le(\alpha+1)N$, it follows that
$\Prob\{\norm{A}_{\mathrm{op}}>K\}\le2\e^{-N/2}$.

\proofstep{2}{Sparse singular values.} Let
$s\in(0,\min\{\alpha,1\}/4)$, to be chosen below, and put $m=\lfloor2sN\rfloor$.
For large $N$ we have $1\le m\le2sN\le\min\{M,N\}$, because $M\ge\alpha N/2$.
Fix a set $S$ of $m$ rows, let $A_S$ be the $m\times N$ submatrix of $A$ formed by
the rows in $S$, and fix a unit vector $v\in\R^S$. The vector
$A_S^{\mathsf T}v=N^{-1/2}\sum_{a\in S}v_ag_a$ has the law $N(0,N^{-1}I_N)$, so
$N\norm{A_S^{\mathsf T}v}^2$ has the chi-square law with $N$ degrees of freedom,
and \eqref{I:vol:chi2} gives $\Prob\{\norm{A_S^{\mathsf T}v}^2\le3/4\}\le\e^{-N/64}$.
Let $\mathcal N_S$ be a $1/(4K)$-net of the unit sphere of $\R^S$ with
$\abs{\mathcal N_S}\le(1+8K)^m$. Suppose that $\norm{A}_{\mathrm{op}}\le K$ and that
$\norm{A_S^{\mathsf T}v_0}^2>3/4$ for every $v_0\in\mathcal N_S$. For a unit vector
$v\in\R^S$ choose $v_0\in\mathcal N_S$ with $\norm{v-v_0}\le1/(4K)$. Then
\[
 \norm{A_S^{\mathsf T}v}\ge\norm{A_S^{\mathsf T}v_0}-\norm{A}_{\mathrm{op}}\norm{v-v_0}
 \ge\frac{\sqrt3}2-\frac14>\frac12 .
\]
Every $y\in\R^M$ with $\abs{\supp y}\le m$ is supported in some set $S$ of
exactly $m$ rows, and then $\norm{A^{\mathsf T}y}=\norm{A_S^{\mathsf T}y_S}$.
Hence, if $\norm{A}_{\mathrm{op}}\le K$ and $s_m(A)<1/2$, then
$\norm{A_S^{\mathsf T}v_0}^2\le3/4$ for some set $S$ of $m$ rows and some
$v_0\in\mathcal N_S$. There are at most $\binom Mm\le(\e M/m)^m$ sets $S$, so a union
bound over $S$ and over $v_0\in\mathcal N_S$ gives
\[
 \Prob\Bigl\{\norm{A}_{\mathrm{op}}\le K,\ s_m(A)<\tfrac12\Bigr\}
 \le\exp\Bigl\{m\log\frac{\e(1+8K)M}{m}-\frac N{64}\Bigr\}.
\]
The map $y\mapsto y\log(\e(1+8K)M/y)$ is increasing on $(0,(1+8K)M]$, and
$m\le2sN\le M\le(\alpha+1)N$. Hence the exponent is at most
$N\{2s\log(\e(1+8K)(\alpha+1)/(2s))-1/64\}$. Since $x\log(C/x)\to0$ as
$x\downarrow0$, we may choose $s$, depending only on $\alpha$ and $K$, so small
that $2s\log(\e(1+8K)(\alpha+1)/(2s))\le1/128$. The probability above is then at
most $\e^{-N/128}$.

Adding the two failure probabilities gives
$\Prob(E_N^c)\le2\e^{-N/2}+\e^{-N/128}\le\e^{-N/256}$ for large $N$. This proves
the lemma with $c=1/256$.
\end{proof}

The next lemma is an error bound of Hoffman type \cite{Hoffman1952} for the
relaxed system $Ax\ge(k_0-2\tau)\1$: if the violation vector $(k_0\1-Au)_+$ has
norm at most $\sqrt{tN}$, then the distance from $u$ to the solution set is at
most $4\sqrt{tN}$. The constant $4$ does not depend on $N$, at the price of the
slack $2\tau$ and of a smallness condition on $t$.

\begin{lemma}\label{I:hv-sparse}
Let $s$ and $K$ be as in \Cref{I:hv-matrix}, suppose that the event $E_N$ occurs,
and let $N\ge1/s$. Let $k_0\in\R$, $\tau>0$, and $t>0$ with
\[
 t\le\frac{\tau^2s}{32K^2}.
\]
If $u\in\R^N$ satisfies $\norm{(k_0\1-Au)_+}^2\le tN$, then there is $d\in\R^N$
with
\[
 A(u+d)\ge(k_0-2\tau)\1,\qquad\norm d\le4\sqrt{tN}.
\]
\end{lemma}

\begin{proof}
Put $w=(k_0\1-Au)_+$ and $S=\{a:w_a>\tau\}$. By the definition of $w$ we have
$Au\ge k_0\1-w$. It therefore suffices to find $d\in\R^N$ with
\begin{equation}\label{I:eq:hv-goal}
 Ad\ge w-2\tau\1,\qquad\norm d\le4\norm w,
\end{equation}
because then $A(u+d)\ge(k_0-2\tau)\1$ and $\norm d\le4\sqrt{tN}$. The target
$w-2\tau\1$ asks that each row be raised by its violation $w_a$ up to an error
$2\tau$. For the rows $a\notin S$ this allows a decrease, since $w_a\le\tau$
there. We divide the proof into two steps.

\proofstep{1}{Counting.} Since
$\tau^2\abs S\le\norm w^2\le tN$ and $t\le\tau^2s/(32K^2)\le\tau^2s/32$, we have
$\abs S\le sN/32$. Put $p=\lfloor sN\rfloor$ and $m=\lfloor2sN\rfloor$. As
$sN\ge1$, we have $p\ge1$ and $p\ge sN/2$. The integer $\abs S+p$ is at most
$(33/32)sN\le2sN$, hence at most $m$. Moreover $m\le\min\{M,N\}$, because
$s<\min\{\alpha,1\}/4$ and $M\ge\alpha N/2$. On $E_N$, by the assumption on $t$,
\begin{equation}\label{I:vol:zeta}
 s_m(A)-\frac{\norm{A}_{\mathrm{op}}\norm w}{\tau\sqrt p}
 \ge\frac12-\frac{K\sqrt{tN}}{\tau\sqrt{sN/2}}
 =\frac12-\frac{\sqrt2\,K\sqrt t}{\tau\sqrt s}\ge\frac14 .
\end{equation}

\proofstep{2}{Separation.} Put $R_0=4\norm w$ and
$v=w-2\tau\1$. The required $d$ exists if and only if $v$ belongs to
\[
 \cK=\bigl\{Ad-z:\ d\in\R^N,\ \norm d\le R_0,\ z\in\R^M,\ z\ge0\bigr\},
\]
since $v=Ad-z$ with $z\ge0$ means $Ad\ge v$. The set $\cK$ is convex. It is
closed, being the sum of the compact set $\{Ad:\norm d\le R_0\}$ and the closed
cone $\{-z:z\ge0\}$. Its support function
$h_\cK(y)=\sup_{x\in\cK}y\cdot x$ equals $R_0\norm{A^{\mathsf T}y}$ if $y\ge0$:
the supremum of $y\cdot Ad$ over $\norm d\le R_0$ is $R_0\norm{A^{\mathsf T}y}$,
and $\sup_{z\ge0}(-y\cdot z)=0$. If some $y_a<0$, then $h_\cK(y)=+\infty$. By the
separating hyperplane theorem, a point lies in the closed convex set $\cK$ if and
only if $y\cdot v\le h_\cK(y)$ for every $y\in\R^M$. It therefore suffices to
prove
\begin{equation}\label{I:eq:hv-separation}
 y\cdot v\le R_0\norm{A^{\mathsf T}y}\qquad\text{for every }y\in\R^M\text{ with }y\ge0 .
\end{equation}

Fix $y\ge0$, and write $y_S$ and $y_{S^c}$ for its restrictions to $S$ and to
$S^c$. For $a\in S$ we have $v_a\le w_a$, and for $a\notin S$ we have
$v_a=w_a-2\tau\le-\tau$. Hence
\[
 y\cdot v\le y_S\cdot w_S-\tau\norm{y_{S^c}}_1 .
\]
The right side of \eqref{I:eq:hv-separation} is nonnegative, so we may assume
$y\cdot v>0$. Then
\begin{equation}\label{I:vol:sep-aux}
 \tau\norm{y_{S^c}}_1<y_S\cdot w_S\le\norm{y_S}\norm w .
\end{equation}
Let $T\subseteq S^c$ be the set of indices of the $p$ largest entries of
$y_{S^c}$ (all of $S^c$ if $\abs{S^c}\le p$), and write $y=y'+y''$, where $y'$ is
the restriction of $y$ to $S\cup T$ and $y''$ its restriction to $S^c\setminus T$.
Each entry of $y''$ is at most the $p$-th largest entry of $y_{S^c}$, and hence
at most $\norm{y_{S^c}}_1/p$. Therefore
\[
 \norm{y''}^2\le\frac{\norm{y_{S^c}}_1}{p}\,\norm{y''}_1
 \le\frac{\norm{y_{S^c}}_1^2}{p}.
\]
This splitting of a vector by the sizes of its entries is standard in
compressed sensing; see \cite{FoucartRauhut2013}. The vector $y'$ has at most
$\abs S+p\le m$ nonzero entries and $\norm{y'}\ge\norm{y_S}$. By the definition of $s_m(A)$, by \eqref{I:vol:sep-aux}
and by \eqref{I:vol:zeta},
\begin{align*}
 \norm{A^{\mathsf T}y}&\ge\norm{A^{\mathsf T}y'}-\norm{A^{\mathsf T}y''}
 \ge s_m(A)\norm{y_S}-\norm{A}_{\mathrm{op}}\frac{\norm{y_{S^c}}_1}{\sqrt p}\\
 &\ge\Bigl(s_m(A)-\frac{\norm{A}_{\mathrm{op}}\norm w}{\tau\sqrt p}\Bigr)\norm{y_S}
 \ge\frac14\norm{y_S}.
\end{align*}
Combining this with \eqref{I:vol:sep-aux} gives
$y\cdot v\le\norm{y_S}\norm w\le4\norm w\norm{A^{\mathsf T}y}=R_0\norm{A^{\mathsf T}y}$.
This proves \eqref{I:eq:hv-separation}, and hence \eqref{I:eq:hv-goal}.
\end{proof}

\section{Transferring volume by a tangent Gaussian perturbation}
\label{I:vol:smoothing}

Let $B\subseteq S_N$, and suppose that every $\sigma\in B$ can be displaced by a
vector $d$ of norm at most $r\sqrt N$ to a point with $A(\sigma+d)\ge k\1$. We
want to show that the volume of a slightly relaxed feasible set is not much
smaller than $\mu_N(B)$. The displaced points $\sigma+d$ may form a set of small
volume, so we perturb $\sigma$ itself. For $\sigma\in S_N$ let
$P_\sigma=I_N-\sigma\sigma^{\mathsf T}/N$ be the orthogonal projection onto
$\sigma^\perp=\{x\in\R^N:x\cdot\sigma=0\}$. Fix $\rho>0$, let $\xi$ be a standard
Gaussian vector in $\R^N$, and put
\[
 Y(\sigma,\xi)=\sqrt N\,\frac{\sigma+\rho P_\sigma\xi}{\norm{\sigma+\rho P_\sigma\xi}}\in S_N .
\]
Since $P_\sigma\xi\perp\sigma$, we have
$\norm{\sigma+\rho P_\sigma\xi}^2=N+\rho^2\norm{P_\sigma\xi}^2\ge N$. Thus $Y$ is a
continuous map from $S_N\times\R^N$ to $S_N$, and $Y(\sigma,\xi)$ is obtained from
$\sigma+\rho P_\sigma\xi$ by multiplication with a number in $(0,1]$. In
particular, normalization can only raise a negative margin. Two properties of
$Y$ are used. If $\sigma$ is uniform on $S_N$ and independent of $\xi$, then so is
$Y(\sigma,\xi)$. For each fixed $\sigma$ that admits a small repair, the point
$Y(\sigma,\xi)$ is feasible at a slightly smaller margin with probability at
least $\e^{-N\eps}$ for a small $\eps>0$. The second property rests on two
Gaussian inequalities. The first compares a symmetric event with its translate.
It is a standard lower bound for the Gaussian measure of a shifted symmetric
set; see \cite{KuelbsLiLinde1994,LiShao2001}.

\begin{lemma}\label{I:vol:shift}
Let $\xi$ be a standard Gaussian vector in $\R^N$, let $\cR\subseteq\R^N$ be a
Borel set with $\cR=-\cR$, and let $y\in\R^N$. Then
\[
 \Prob\{\xi\in y+\cR\}\ge\e^{-\norm y^2/2}\,\Prob\{\xi\in\cR\}.
\]
\end{lemma}

\begin{proof}
The standard Gaussian density $\varphi_N$ on $\R^N$ satisfies
$\varphi_N(x+y)=\varphi_N(x)\e^{-x\cdot y-\norm y^2/2}$. Hence
\begin{align*}
 \Prob\{\xi\in y+\cR\}&=\int_\cR\varphi_N(x+y)\dd x
 =\e^{-\norm y^2/2}\,\E\bigl[\e^{-\xi\cdot y}\1_\cR(\xi)\bigr]\\
 &=\e^{-\norm y^2/2}\,\E\bigl[\cosh(\xi\cdot y)\1_\cR(\xi)\bigr],
\end{align*}
where the last equality holds because $\xi$ and $-\xi$ have the same law and
$\cR=-\cR$. Since $\cosh\ge1$, this proves the lemma.
\end{proof}

The second is \v{S}id\'ak's inequality in the form of \Cref{I:up-sidak}.
In the next lemma the matrix $A$ is fixed, and probabilities refer to $\xi$ and
to the auxiliary uniform point in (b).

\begin{lemma}\label{I:hv-smoothing}
Let $K>0$ be such that $\max_a\norm{b_a}\le K$. Let $k<0$, $0<r\le1/2$, $\eta>0$,
and $\rho>0$, suppose that $\exp(-\eta^2/(2K^2\rho^2))\le1/2$, and put
\[
 k'=\frac k{1-r}-\eta .
\]
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $\sigma\in S_N$ and $d\in\R^N$ satisfy $\norm d\le r\sqrt N$ and
 $A(\sigma+d)\ge k\1$, then
 \begin{equation}\label{I:vol:transfer-point}
 \Prob\bigl\{Y(\sigma,\xi)\in S_N(k')\bigr\}
 \ge\exp\Bigl\{-\frac{2r^2N}{\rho^2}-2M\e^{-\eta^2/(2K^2\rho^2)}\Bigr\}.
 \end{equation}
\item If $B\subseteq S_N$ is a Borel set such that every $\sigma\in B$ admits a
 vector $d$ as in \textup{(a)}, then
 \begin{equation}\label{I:vol:transfer-set}
 V_N(k')\ge\mu_N(B)\exp\Bigl\{-\frac{2r^2N}{\rho^2}-2M\e^{-\eta^2/(2K^2\rho^2)}\Bigr\}.
 \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
We divide the proof into four steps. The first three prove (a): we move the
repair displacement into the tangent space, compare the perturbed point with
its translate, and bound the probability of the untranslated event. The fourth
proves (b) by integration.

\proofstep{1}{A tangent displacement.} The Gaussian vector
$\rho P_\sigma\xi$ lies in $\sigma^\perp$, so we first replace $d$ by a vector in
$\sigma^\perp$. Write $d=c\sigma+P_\sigma d$ with $c=d\cdot\sigma/N$. Then
$\abs c\le\norm d/\sqrt N\le r\le1/2$, and $d'=P_\sigma d/(1+c)\in\sigma^\perp$
satisfies
\[
 \sigma+d'=\frac{(1+c)\sigma+d-c\sigma}{1+c}=\frac{\sigma+d}{1+c}.
\]
Since $k<0$ and $0<1/(1+c)\le1/(1-r)$,
\begin{equation}\label{I:vol:tangent}
 A(\sigma+d')=\frac{A(\sigma+d)}{1+c}\ge\frac k{1+c}\,\1\ge\frac k{1-r}\,\1,
 \qquad
 \norm{d'}\le\frac{\norm d}{1-r}\le2r\sqrt N .
\end{equation}

\proofstep{2}{Shifting the Gaussian vector.} Let
\[
 \cR=\bigl\{x\in\R^N:\abs{b_a\cdot P_\sigma x}\le\eta/\rho\text{ for all }a\le M\bigr\},
\]
a closed set with $\cR=-\cR$, and put $y=d'/\rho$. If $\xi\in y+\cR$, then, since
$P_\sigma y=y$,
\[
 \sigma+\rho P_\sigma\xi=\sigma+d'+\rho P_\sigma(\xi-y),\qquad
 A(\sigma+\rho P_\sigma\xi)\ge\frac k{1-r}\,\1-\eta\1=k'\1,
\]
by \eqref{I:vol:tangent}. Since $k'<0$ and $Y(\sigma,\xi)$ is obtained from
$\sigma+\rho P_\sigma\xi$ by multiplication with a number in $(0,1]$, also
$AY(\sigma,\xi)\ge k'\1$, that is, $Y(\sigma,\xi)\in S_N(k')$. By \Cref{I:vol:shift}
and $\norm y^2=\norm{d'}^2/\rho^2\le4r^2N/\rho^2$,
\begin{equation}\label{I:eq:hv-shift}
 \Prob\bigl\{Y(\sigma,\xi)\in S_N(k')\bigr\}\ge\Prob\{\xi\in y+\cR\}
 \ge\e^{-2r^2N/\rho^2}\,\Prob\{\xi\in\cR\}.
\end{equation}

\proofstep{3}{The untranslated event.} The variables
$\zeta_a=b_a\cdot P_\sigma\xi=(P_\sigma b_a)\cdot\xi$, $a\le M$, are centered and
jointly Gaussian, with $\Var\zeta_a=\norm{P_\sigma b_a}^2\le K^2$, and
$\{\xi\in\cR\}=\{\abs{\zeta_a}\le\eta/\rho\text{ for all }a\}$. By
\Cref{I:up-sidak}, the probability of this event is at least
$\prod_a\Prob\{\abs{\zeta_a}\le\eta/\rho\}$. For $z\ge0$ the Gaussian tail bound
$2\Prob\{G>z\}\le\e^{-z^2/2}$, together with the fact that
$\Prob\{\abs{N(0,v)}>z\}$ is nondecreasing in $v$, gives
$\Prob\{\abs{\zeta_a}>\eta/\rho\}\le\e^{-\eta^2/(2K^2\rho^2)}\le1/2$. Using
$\log(1-x)\ge-2x$ for $0\le x\le1/2$, we obtain
\[
 \Prob\{\xi\in\cR\}\ge\bigl(1-\e^{-\eta^2/(2K^2\rho^2)}\bigr)^M
 \ge\exp\bigl\{-2M\e^{-\eta^2/(2K^2\rho^2)}\bigr\}.
\]
Together with \eqref{I:eq:hv-shift} this proves \eqref{I:vol:transfer-point}.

\proofstep{4}{Integration.} Let $\Sigma$ be a random point with
law $\mu_N$, independent of $\xi$. We first show that $Y(\Sigma,\xi)$ also has law
$\mu_N$. For an orthogonal matrix $O$ we have $P_{O\sigma}=OP_\sigma O^{\mathsf T}$,
and hence $Y(O\sigma,O\xi)=OY(\sigma,\xi)$. The pair $(O\Sigma,O\xi)$ has the same
law as $(\Sigma,\xi)$, so $OY(\Sigma,\xi)=Y(O\Sigma,O\xi)$ has the same law as
$Y(\Sigma,\xi)$. The law $\nu$ of $Y(\Sigma,\xi)$ is therefore a Borel probability
measure on $S_N$ that is invariant under all orthogonal transformations, and
such a measure equals $\mu_N$. Indeed, let $H$ be the Haar probability measure on
the compact group $O(N)$, which is invariant under multiplication from the left
and from the right. Let $f$ be a bounded Borel function on $S_N$. For
$\sigma,\sigma'\in S_N$ choose $O_0\in O(N)$ with $\sigma'=O_0\sigma$. The right
invariance of $H$ gives $\int f(O\sigma')H(\dd O)=\int f(OO_0\sigma)H(\dd O)
=\int f(O\sigma)H(\dd O)$, so this integral is a constant $c_f$ that does not
depend on $\sigma$. By the invariance of $\nu$ and Fubini's theorem,
$\int f\dd\nu=\int\!\int f(O\sigma)H(\dd O)\,\nu(\dd\sigma)=c_f$, and the same
computation gives $\int f\dd\mu_N=c_f$. Hence $\nu=\mu_N$.

The map $Y$ is continuous and $S_N(k')$ is closed, so by independence and
Fubini's theorem $\sigma\mapsto\Prob\{Y(\sigma,\xi)\in S_N(k')\}$ is Borel and
\begin{align*}
 V_N(k')=\Prob\bigl\{Y(\Sigma,\xi)\in S_N(k')\bigr\}
 &\ge\Prob\bigl\{\Sigma\in B,\ Y(\Sigma,\xi)\in S_N(k')\bigr\}\\
 &=\int_B\Prob\bigl\{Y(\sigma,\xi)\in S_N(k')\bigr\}\,\mu_N(\dd\sigma).
\end{align*}
By (a), the integrand is at least the right side of \eqref{I:vol:transfer-point}
for every $\sigma\in B$. This proves \eqref{I:vol:transfer-set}.
\end{proof}

No measurable choice of the repair displacement is needed in (b): the lower
bound \eqref{I:vol:transfer-point} holds at every point of $B$.

\section{The hard-volume lower bound}\label{I:vol:lower}

We now define the penalties to which the Parisi formula is applied. Fix
$\chi\in C^\infty(\R)$ with values in $[0,1]$, $\chi=0$ on $(-\infty,0]$ and
$\chi=1$ on $[1,\infty)$. For $\omega>0$, $\beta>0$, and $\ell\in\R$ put
\[
 h_\omega(y)=\int_0^y\int_0^{y'}2\chi(v/\omega)\dd v\dd y',\qquad
 U_{\beta,\ell}(x)=-\beta h_\omega(\ell-x).
\]
The dependence of $U_{\beta,\ell}$ on $\omega$ and $\chi$ is suppressed. Since
$h_\omega''(y)=2\chi(y/\omega)$ vanishes for $y\le0$, lies in $[0,2]$ and equals
$2$ for $y\ge\omega$, and since $h_\omega(0)=h_\omega'(0)=0$, the function
$h_\omega$ vanishes on $(-\infty,0]$ and is nondecreasing. Moreover
$h_\omega'(y)\ge2(y-\omega)$ for $y\ge\omega$, so that
$h_\omega(y)\ge(y-\omega)_+^2$ for all $y$. Consequently:
\begin{enumerate}[label=(P\arabic*)]
\item\label{I:vol:P1} $U_{\beta,\ell}=0$ on $[\ell,\infty)$ and
 $U_{\beta,\ell}(x)\le-\beta(\ell-\omega-x)_+^2$ for $x\in\R$. In particular
 $H_\ell\le U_{\beta,\ell}\le0$, where $H_\ell(x)=\log\1_{\{x\ge\ell\}}$.
\item\label{I:vol:P2} $U_{\beta,\ell}$ is smooth and concave, with
 $\sup U_{\beta,\ell}=0$ and $-2\beta\le U_{\beta,\ell}''\le0$. Thus
 $U_{\beta,\ell}$ belongs to class~\ref{I:class-B}.
\end{enumerate}

The following theorem gives the lower bounds in \Cref{I:thm:capacity}(i),(ii). The
restriction to negative margins enters only through the transfer of
\Cref{I:hv-smoothing}.

\begin{theorem}
\label{I:hv-hard-lower}
Let $\alpha>0$ and $\kappa<\min\{\kc(\alpha),0\}$. Then $\cP_*(\kappa)$ is
finite, and for every $\eps>0$,
\begin{equation}\label{I:vol:lower-bound}
 \Prob\Bigl\{\frac1N\log V_N(\kappa)\ge\cP_*(\kappa)-\eps\Bigr\}\longrightarrow1.
\end{equation}
Consequently $\Prob\{\kappa_N\ge\kappa\}\to1$.
\end{theorem}

\begin{proof}
We may assume $\eps\le1$. We divide the proof into five steps: regularity of
$\cP_*$, a lower bound for the free energy of one penalty, the choice of
parameters, the passage from the free energy to the volume of approximately
feasible configurations, and the repair and transfer of
\Cref{I:hv-sparse,I:hv-smoothing}.

\proofstep{1}{Regularity of $\cP_*$.} By \Cref{I:fun:critical}, the
function $\cP_*$ is finite, nonincreasing, and continuous on $(-\infty,\kc)$. In
particular $\cP_*(\kappa)$ is finite and $\cP_*$ is continuous at $\kappa$.

\proofstep{2}{The penalty free energy.} Let $\ell\in\R$ and
$\beta,\omega>0$, and write $U=U_{\beta,\ell}$. We show that for every
$\eps'>0$,
\begin{equation}\label{I:vol:soft-prob}
 \Prob\Bigl\{\frac1N\log Z_N(U)\ge\cP_*(\ell)-\eps'\Bigr\}\longrightarrow1 .
\end{equation}
By \ref{I:vol:P2} and \Cref{I:thm:parisi}, $N^{-1}\log Z_N(U)=f_N(U)\to\cP_*(U)$ in
probability, so it suffices to prove $\cP_*(U)\ge\cP_*(\ell)$. Let
$\gamma\in\cU$ and $r\in[Q_\gamma,1)$. First let $\gamma\in\cU_r$ be a step order
parameter. By \ref{I:vol:P1}, $H_\ell\le U$, so \eqref{I:pf:monotone} and \eqref{I:pf:Hkappa}
give $u_\gamma(0,0;U)\ge u_\gamma(0,0;H_\ell)=u_\gamma(0,0;\ell)$. The entropy term
$\CS(\gamma)$ does not depend on the activation, so
$\cP_U(\gamma)\ge\cP_\ell(\gamma)\ge\cP_*(\ell)$. For general $\gamma\in\cU$,
choose step order parameters $\gamma_n\in\cU_r$ with $\gamma_n\to\gamma$ in
$L^1([0,1])$ (\Cref{I:pf:step}). Then $\cP_U(\gamma_n)\ge\cP_*(\ell)$ for every $n$.
Since $U$ belongs to class~\ref{I:class-B}, \eqref{I:lo-phi-lip} in \Cref{I:lo-phi-cont} gives
$\cP_U(\gamma_n)\to\cP_U(\gamma)$. Hence $\cP_U(\gamma)\ge\cP_*(\ell)$ for every
$\gamma\in\cU$, that is, $\cP_*(U)\ge\cP_*(\ell)$, and \eqref{I:vol:soft-prob}
follows.

\proofstep{3}{Choice of parameters.} Let $s$ and $K$ be the
constants of \Cref{I:hv-matrix}. They depend only on $\alpha$. We choose the
remaining parameters in the following order, and each choice depends only on the
earlier ones and on $\alpha,\kappa,\eps$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The level $\ell$. By Step~1, choose $\ell\in(\kappa,\min\{\kc,0\})$ with
 $\cP_*(\ell)\ge\cP_*(\kappa)-\eps/4$. Then $\cP_*(\ell)$ is finite. Put
 $\vartheta=(\ell-\kappa)/5$. The margin decreases from $\ell$ to $\kappa$ in four
 stages: the penalty has transition width $\omega=\vartheta$, the repair of
 \Cref{I:hv-sparse} with $\tau=\vartheta$ loses $2\vartheta$, and the transfer of
 \Cref{I:hv-smoothing} with $\eta=\vartheta$ loses at most $\vartheta$ through the
 factor $1/(1-r)$ and $\vartheta$ through $\eta$.
\item The perturbation size $\rho>0$, chosen so that
 $2(\alpha+1)\exp(-\vartheta^2/(2K^2\rho^2))\le\eps/8$. Since $M\le(\alpha+1)N$
 and $\eps\le1$, this gives $2M\exp(-\vartheta^2/(2K^2\rho^2))\le N\eps/8$ and
 $\exp(-\vartheta^2/(2K^2\rho^2))\le1/16$.
\item The violation level $t>0$, chosen so small that
 \[
 t\le\frac{\vartheta^2s}{32K^2},\qquad\frac{32t}{\rho^2}\le\frac\eps8,
 \qquad r:=4\sqrt t\le\min\Bigl\{\frac12,\frac\vartheta{2\abs\kappa}\Bigr\}.
 \]
 The first condition is the hypothesis of \Cref{I:hv-sparse} with
 $\tau=\vartheta$. The second bounds the shift cost $2r^2/\rho^2=32t/\rho^2$ in
 \Cref{I:hv-smoothing}. The third is the condition $r\le1/2$ of that lemma and
 bounds the margin lost in the factor $1/(1-r)$.
\item The penalty strength $\beta=(\abs{\cP_*(\ell)}+1)/t$, so that configurations
 with total squared violation above $tN$ carry weight at most
 $\e^{-N(\abs{\cP_*(\ell)}+1)}$ in $Z_N(U)$.
\end{enumerate}
Write $U=U_{\beta,\ell}$ with $\omega=\vartheta$, and put
$k_0=\ell-\vartheta$ and $k=\ell-3\vartheta<0$.

\proofstep{4}{Approximately feasible configurations.} Let
\[
 B=\bigl\{\sigma\in S_N:\norm{(k_0\1-A\sigma)_+}^2\le tN\bigr\},
\]
a closed subset of $S_N$. By \ref{I:vol:P1},
$\exp\{\sum_aU(b_a\cdot\sigma)\}\le\exp\{-\beta\norm{(k_0\1-A\sigma)_+}^2\}$, which is
at most $1$ on $B$ and at most $\e^{-\beta tN}$ off $B$. Hence
\[
 Z_N(U)\le\mu_N(B)+\e^{-\beta tN}\le\mu_N(B)+\e^{N(\cP_*(\ell)-1)},
\]
because $-\beta t=-\abs{\cP_*(\ell)}-1\le\cP_*(\ell)-1$. On the event in
\eqref{I:vol:soft-prob} with $\eps'=\eps/8$ we have
$Z_N(U)\ge\e^{N(\cP_*(\ell)-\eps/8)}$. Since $\cP_*(\ell)-1\le\cP_*(\ell)-\eps/8-7/8$,
\[
 \mu_N(B)\ge\e^{N(\cP_*(\ell)-\eps/8)}\bigl(1-\e^{-7N/8}\bigr)
 \ge\e^{N(\cP_*(\ell)-\eps/4)}
\]
as soon as $N\ge8\log2/\eps$, since then $1-\e^{-7N/8}\ge1/2\ge\e^{-N\eps/8}$.

\proofstep{5}{Repair and transfer.} By \Cref{I:hv-matrix} and
Step~4, with probability tending to one the event $E_N$ occurs and
$\mu_N(B)\ge\e^{N(\cP_*(\ell)-\eps/4)}$. We work on this event, with
$N\ge\max\{1/s,8\log2/\eps\}$.

Let $\sigma\in B$. \Cref{I:hv-sparse}, applied with $u=\sigma$, $k_0=\ell-\vartheta$,
$\tau=\vartheta$, and $t$ (condition (iii)), gives $d\in\R^N$ with
$A(\sigma+d)\ge(k_0-2\vartheta)\1=k\1$ and $\norm d\le4\sqrt{tN}=r\sqrt N$. On
$E_N$ we have $\max_a\norm{b_a}\le\norm{A}_{\mathrm{op}}\le K$, because
$b_a=A^{\mathsf T}e_a$ for the $a$-th unit vector $e_a$ of $\R^M$. Condition (ii)
gives $\exp(-\vartheta^2/(2K^2\rho^2))\le1/2$, so \Cref{I:hv-smoothing}(b) applies
with this $K$, the margin $k<0$, $r\le1/2$, $\eta=\vartheta$, and $\rho$. By
conditions (ii) and (iii), it gives
\[
 V_N(k')\ge\mu_N(B)\exp\Bigl\{-\frac{32tN}{\rho^2}-2M\e^{-\vartheta^2/(2K^2\rho^2)}\Bigr\}
 \ge\mu_N(B)\e^{-N\eps/4},
 \qquad k'=\frac k{1-r}-\vartheta .
\]
The margin $k'$ is at least $\kappa$. Indeed, since $\kappa<k<0$ and $r\le1/2$,
\[
 \frac k{1-r}=k-\frac{r\abs k}{1-r}\ge k-2r\abs k\ge k-2r\abs\kappa\ge k-\vartheta,
\]
by condition (iii), and so $k'\ge\ell-3\vartheta-\vartheta-\vartheta=\kappa$. Hence
$S_N(k')\subseteq S_N(\kappa)$ and
\[
 \frac1N\log V_N(\kappa)\ge\frac1N\log\mu_N(B)-\frac\eps4
 \ge\cP_*(\ell)-\frac\eps2\ge\cP_*(\kappa)-\frac{3\eps}4 .
\]
This proves \eqref{I:vol:lower-bound}.

On the same event $V_N(\kappa)\ge\e^{N(\cP_*(\kappa)-\eps)}>0$, because
$\cP_*(\kappa)$ is finite. Then $S_N(\kappa)$ is nonempty, that is, some
$\sigma\in S_N$ has $\min_ab_a\cdot\sigma\ge\kappa$, and $\kappa_N\ge\kappa$. Hence
$\Prob\{\kappa_N\ge\kappa\}\to1$.
\end{proof}

\section{Proof of the capacity theorem}\label{I:vol:proof}

\begin{proof}[Proof of \Cref{I:thm:capacity}]
Let $\alpha>2$. By \Cref{I:fun:finite}, $-\infty<\kc(\alpha)\le\kRS(\alpha)<\infty$
and, since $\alpha>2$, $\kc(\alpha)<0$.

\proofpart{Proof of (i).} Fix $\kappa<\kc$ and $\eps>0$. Since
$\kappa<\kc<0$, \Cref{I:hv-hard-lower} shows that $\cP_*(\kappa)$ is finite and that
\[
 \Prob\Bigl\{\frac1N\log V_N(\kappa)\ge\cP_*(\kappa)-\eps\Bigr\}\longrightarrow1 .
\]
For the upper bound choose $\gamma\in\cU$ with
$\cP_\kappa(\gamma)\le\cP_*(\kappa)+\eps/2$. \Cref{I:up-hardvolume}(i), applied with this
$\gamma$, the margin $\kappa$, and $\eps/2$, gives
$\Prob\{N^{-1}\log V_N(\kappa)>\cP_*(\kappa)+\eps\}\to0$. The two bounds prove (i).

\proofpart{Proof of (ii).} Let $\eps>0$. By \Cref{I:hv-hard-lower} at the
margin $\kc-\eps<0$, $\Prob\{\kappa_N<\kc-\eps\}\to0$. By \Cref{I:up-margin},
$\Prob\{\kappa_N\ge\kc+\eps\}\to0$. Hence $\kappa_N\to\kc$ in probability.

\proofpart{Proof of (iii).} By \Cref{I:fun:critical}, $\cP_*(\kappa)=-\infty$
for every $\kappa\ge\kc$. Let $\kappa\ge\kc$ and $C<\infty$. Choose $\gamma\in\cU$ with
$\cP_\kappa(\gamma)<-C-1$, and apply \Cref{I:up-hardvolume}(i) with this $\gamma$, the
margin $\kappa$, and $\eps=1$:
\[
 \Prob\Bigl\{\frac1N\log V_N(\kappa)>-C\Bigr\}\le
 \Prob\Bigl\{\frac1N\log V_N(\kappa)>\cP_\kappa(\gamma)+1\Bigr\}\longrightarrow0 .
\]
This includes the critical margin $\kappa=\kc$.
\end{proof}

The assumption $\alpha>2$ enters the proof of part (i) only through the
inequality $\kc(\alpha)<0$. \Cref{I:hv-hard-lower} and \Cref{I:up-hardvolume} hold for
every $\alpha>0$, so the proof of part (i) shows that
$N^{-1}\log V_N(\kappa)\to\cP_*(\kappa)$ in probability for every $\alpha>0$ and
every $\kappa<\min\{\kc(\alpha),0\}$. Such $\kappa$ exist because
$\kc(\alpha)>-\infty$ by \Cref{I:fun:finite}.

\chapter{Gap statistics}\label{I:sec:gaps}

This chapter proves \Cref{I:thm:gibbs-gaps,I:thm:gaps}; Step~6 of
\Cref{I:sec:ideas} outlines the argument. Both theorems concern averages of a
test function $\psi$ over the gaps $b_a\cdot\sigma-k$ of the constraints, and
both rest on the deviation inequality of \Cref{I:gap:master}. It compares such
averages over every set $T\subseteq S_N(k)$ of positive volume with
$\alpha\E\psi(X^{\gamma,k}_1-k)$, up to an error that involves a source strength
$\beta>0$, the volume term $\cP_k(\gamma)-N^{-1}\log\mu_N(T)$, and the mass
$\lambda_\gamma(0)$.

\Cref{I:gap:contacts-sec} counts the contacts at optimal configurations.
\Cref{I:gap:recursion} writes the Parisi equation for a step order parameter as a
finite recursion, introduces the Markov chain that describes the linearization
of this recursion, and identifies that chain with the Parisi diffusion.
\Cref{I:gap:transport} proves the quadratic source estimate, and
\Cref{I:gap:gibbs} combines it with Jensen's inequality and the upper bound of
\Cref{I:sec:upper} to prove \Cref{I:gap:master}. For \Cref{I:thm:gibbs-gaps}, at
a fixed margin $\kappa<\kc$, $T$ consists of the configurations in $S_N(\kappa)$
whose gap averages exceed, or fall below, $\alpha\E\psi(X^{\gamma,\kappa}_1-\kappa)$
by more than $\eps$, for a minimizer $\gamma$ of $\cP_\kappa$
(\Cref{I:gap:proof-gibbs}). For
\Cref{I:thm:gaps}, $T$ is the set of \Cref{I:up-cap} near one configuration
$\sigma_0$ of nearly maximal margin (\Cref{I:gap:cap}), and
\Cref{I:gap:proof-gaps} combines this with the collapse of minimizers
(\Cref{I:fun:collapse-prop}) and with the contacts of \Cref{I:gap:contacts}.

\paragraph{Notation.}
Throughout this chapter, $\alpha_N=M/N\to\alpha$ and
$\bar\alpha=\sup_N\alpha_N<\infty$, and $A=N^{-1/2}\bG$ is the matrix with rows
$b_a$, as in \Cref{I:sec:hard-volume}. The letter $k$ denotes a real margin. A
\emph{test function} is a bounded Lipschitz function $\psi:[0,\infty)\to\R$; we
extend it to $\R$ by $\psi(x)=\psi(0)$ for $x<0$, which preserves its bound and
its Lipschitz constant. We call $\psi$ $L$-Lipschitz if
$\abs{\psi(x)-\psi(y)}\le L\abs{x-y}$ for all $x,y$. For $\sigma\in S_N$ and
$k,\beta\in\R$ put
\[
 \Psi_N(\sigma,k)=\frac1N\sum_{a=1}^M\psi(b_a\cdot\sigma-k),
 \qquad
 f_N(k,\beta)=\frac1N\log\int_{S_N(k)}\e^{N\beta\Psi_N(\sigma,k)}\,\mu_N(\dd\sigma),
\]
so that $f_N(k,0)=N^{-1}\log V_N(k)$, and $f_N(k,\beta)=f_N(H_k+\beta\psi(\cdot-k))$ in the
notation of \eqref{I:eq-model}. The test function is suppressed from the notation.
For a Borel set $T\subseteq S_N$ with $\mu_N(T)>0$, $\langle\cdot\rangle_T$ denotes
expectation under the probability measure $\mu_N(\cdot\cap T)/\mu_N(T)$, and
$\langle\cdot\rangle_{N,k}=\langle\cdot\rangle_{S_N(k)}$ when $V_N(k)>0$. Thus
$\int\psi\dd\nu_{N,\sigma}=\Psi_N(\sigma,m_N(\sigma))$, and the average in
\Cref{I:thm:gibbs-gaps} is $\langle\Psi_N(\sigma,\kappa)\rangle_{N,\kappa}$. Several
statements below involve a supremum over a random set of configurations, such as
the set of maximizers of $m_N$. A statement that such an event has probability
tending to one, has probability at least $1-\e^{-cN}$, or occurs almost surely
means that it contains an event, defined without reference to the random set,
with the same property. In particular no measurable
selection of maximizers is needed.

Let $C_{\mathrm{op}}=K$ be the constant of \Cref{I:hv-matrix}, which depends only
on $\alpha$. By that lemma, $\norm{A}_{\mathrm{op}}\le C_{\mathrm{op}}$ with probability
tending to one.
Each $N\norm{b_a}^2$ has the chi-square law with $N$ degrees of freedom, and
Markov's inequality applied to $\e^{N\norm{b_a}^2/4}$, whose mean is $2^{N/2}$, gives
$\Prob\{N\norm{b_a}^2\ge2N\}\le\e^{-N/2}2^{N/2}=\e^{-N(1-\log2)/2}$. A union bound
over $a\le M$ gives
$\Prob\{\max_a\norm{b_a}^2>2\}\le\bar\alpha N\e^{-N(1-\log2)/2}\to0$. Hence the
event
\[
 \Omega_N=\Bigl\{\norm{A}_{\mathrm{op}}\le C_{\mathrm{op}},\ \max_{a\le M}\norm{b_a}^2\le2\Bigr\}
\]
has probability tending to one. On $\Omega_N$ the Cauchy--Schwarz inequality gives,
for every $\sigma\in S_N$,
\begin{equation}\label{I:gap:opnorm}
 \frac1N\sum_{a\le M}\abs{b_a\cdot\sigma}
 \le\frac{\sqrt M}N\norm{A\sigma}
 \le\sqrt{\alpha_N}\,C_{\mathrm{op}}.
\end{equation}

\section{Contacts at optimal configurations}\label{I:gap:contacts-sec}

We first count the contacts at maximizers of $m_N$. The argument uses only the
Gaussian matrix, and not the variational problem. Its probabilistic input is
Wendel's theorem on random half-spaces, which we restate for Gaussian vectors.

\begin{lemma}\label{I:gap:wendel}
Let $M,N\ge1$ and let $g_1,\dots,g_M$ be independent standard Gaussian vectors in
$\R^N$. Then
\begin{equation}\label{I:gap:wendel-formula}
 \Prob\bigl\{\text{there is }y\in\R^N\text{ with }g_a\cdot y>0\text{ for all }a\le M\bigr\}
 =2^{1-M}\sum_{j=0}^{N-1}\binom{M-1}j .
\end{equation}
\end{lemma}

\begin{proof}
This is \cite[(1)]{Wendel1962}. Wendel proved it for random vectors
$x_1,\dots,x_M$ in $\R^N$ whose joint law is invariant under the reflection of each
$x_a$ through the origin and such that, with probability one, every $N$ of them
are linearly independent. The probability computed there is that of the event
that the inner products of all $x_a$ with some vector $y$ are positive. Both
hypotheses hold here. The $g_a$ are independent and have symmetric laws. For every
set of $N$ rows, the determinant of the corresponding $N\times N$ matrix is a
nonzero polynomial in its $N^2$ independent Gaussian entries, and therefore
vanishes with probability zero. See also \cite[Theorem~1 and~(20)]{Cover1965}.
\end{proof}

The right side of \eqref{I:gap:wendel-formula} is the probability that a binomial
variable with parameters $M-1$ and $1/2$ is at most $N-1$. For $M/N\to\alpha>2$ it
tends to zero exponentially fast, and this is the only place where $\alpha>2$
enters the count of contacts.

To describe the maximizers we use the following objects. For a set $S$ of $N$
rows such that $\{g_a:a\in S\}$ is linearly independent, let $y_S\in\R^N$ be the
unique solution of $g_a\cdot y_S=-1$ for $a\in S$, and put
\begin{equation}\label{I:gap:basis}
 u_S=\frac{y_S}{\norm{y_S}},\qquad k_S=-\frac1{\norm{y_S}} .
\end{equation}
Recall that a contact of $\sigma$ is a row $a$ with $b_a\cdot\sigma=m_N(\sigma)$.

\begin{proposition}\label{I:gap:contacts}
Let $\alpha>2$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For every $c<(\alpha-2)^2/(2\alpha)$ and all sufficiently large $N$,
 \begin{equation}\label{I:gap:kappaneg}
 \Prob\{\kappa_N\ge0\}\le\e^{-cN}.
 \end{equation}
\item Almost surely the following holds. If $\kappa_N<0$, then every maximizer
 $\sigma_*$ of $m_N$ has exactly $N$ contacts, the set $S$ of its contacts has
 linearly independent rows $\{g_a:a\in S\}$, and, with the notation
 \eqref{I:gap:basis},
 \begin{equation}\label{I:gap:vertex}
 \sigma_*=\sqrt N\,u_S,\qquad\kappa_N=k_S .
 \end{equation}
\item Let $0<t<\sqrt{2\pi}$ and $\eps>\alpha\log3/\log(\sqrt{2\pi}/t)$. With
 probability tending to one, every maximizer $\sigma_*$ of $m_N$ satisfies
 \begin{equation}\label{I:gap:nearcontact}
 \#\bigl\{a\le M:0<b_a\cdot\sigma_*-\kappa_N\le t\bigr\}<\eps N .
 \end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
Maximizers of $m_N$ exist because $m_N$ is continuous on the compact set $S_N$.
If $M<N$, some $\sigma\in S_N$ is orthogonal to all rows, so $\kappa_N\ge0$ and
(ii) is vacuous. Since $\alpha>2$, we have $M\ge N$ for large $N$, and we assume
$M\ge N$ from now on. Let $\cG$ be the event on which
every $N$ of the rows $g_a$ are linearly independent and, for every set $S$ of $N$
rows and every $a\notin S$, $g_a\cdot y_S\ne-1$. We claim that $\Prob(\cG)=1$. The
first requirement holds almost surely by the determinant argument in the proof of
\Cref{I:gap:wendel}. For the second, fix $S$ and $a\notin S$. Conditionally on the
rows in $S$, the vector $g_a$ is standard Gaussian, so $g_a\cdot y_S$ is Gaussian
with variance $\norm{y_S}^2>0$ and equals $-1$ with probability zero. A union over
the finitely many pairs $(S,a)$ proves the claim. We divide the rest of the proof
into four steps.

\proofstep{1}{Proof of (i).} Suppose that $\cG$ holds and
$\kappa_N\ge0$, and let $\sigma$ be a maximizer of $m_N$, so that $g_a\cdot\sigma\ge0$
for all $a$. Let $J=\{a:g_a\cdot\sigma=0\}$. The rows $g_a$, $a\in J$, lie in the
$(N-1)$-dimensional space $\sigma^\perp$. On $\cG$ every $N$ rows are linearly
independent, so $\abs J\le N-1$ and the rows in $J$ are linearly independent.
Hence there is $v\in\R^N$ with $g_a\cdot v=1$ for all $a\in J$, and for small
$\tau>0$ the vector $y=\sigma+\tau v$ satisfies $g_a\cdot y>0$ for all $a$.
By \Cref{I:gap:wendel},
\[
 \Prob\{\kappa_N\ge0\}\le\Prob\{Y_{M-1}\le N-1\},
\]
where $Y_n$ denotes a binomial variable with parameters $n$ and $1/2$. For
$0<h<1/2$ and $s>0$, Markov's inequality and $\cosh x\le\e^{x^2/2}$ give
\[
 \Prob\{Y_n\le n/2-nh\}\le\e^{s(n/2-nh)}\E\e^{-sY_n}
 =\e^{-snh}\cosh(s/2)^n\le\e^{-snh+ns^2/8},
\]
and the choice $s=4h$ gives $\Prob\{Y_n\le n/2-nh\}\le\e^{-2nh^2}$. Apply this
with $n=M-1$ and $h_N=\frac12-\frac{N-1}{M-1}$, which is positive for large $N$
because $(N-1)/(M-1)\to1/\alpha<1/2$. Since
\[
 \frac{2(M-1)h_N^2}N\longrightarrow2\alpha\Bigl(\frac12-\frac1\alpha\Bigr)^2
 =\frac{(\alpha-2)^2}{2\alpha},
\]
this proves \eqref{I:gap:kappaneg}.

\proofstep{2}{Maximizers as farthest points of a polytope.}
Suppose that $\kappa_N<0$. Consider the polyhedron
\[
 K_N=\{y\in\R^N:g_a\cdot y\ge-1\text{ for all }a\le M\},
\]
which is closed, convex, and contains $0$. It is bounded. Indeed, if $y_n\in K_N$
and $\norm{y_n}\to\infty$, then a limit point $d$ of $y_n/\norm{y_n}$ satisfies
$\norm d=1$ and $g_a\cdot d\ge0$ for all $a$, and $\sigma=\sqrt Nd$ would have
$m_N(\sigma)\ge0>\kappa_N$. For $\sigma\in S_N$ we have $m_N(\sigma)\le\kappa_N<0$,
and $y=\sigma/(\sqrt N\abs{m_N(\sigma)})$ lies in $K_N$ with $\norm y=1/\abs{m_N(\sigma)}$.
Conversely, if $y\in K_N\setminus\{0\}$, then $\sigma=\sqrt Ny/\norm y$ satisfies
$m_N(\sigma)\ge-1/\norm y$, so that $\norm y\le1/\abs{m_N(\sigma)}\le1/\abs{\kappa_N}$.
Hence $\max_{K_N}\norm y=1/\abs{\kappa_N}$, the farthest points of $K_N$ from the
origin are exactly the points $y_*=\sigma_*/(\sqrt N\abs{\kappa_N})$ for maximizers
$\sigma_*$, and $b_a\cdot\sigma_*=\kappa_N$ if and only if $g_a\cdot y_*=-1$.
This description of the largest negative margin through the largest norm of a
point of a polytope appears in \cite[Section~2.2]{MontanariZhongZhou2024}.

A farthest point $y_*$ is an extreme point of $K_N$: if $y_*=\frac12(y_1+y_2)$ with
$y_1\ne y_2$ in $K_N$, strict convexity gives
$\norm{y_*}^2<\frac12(\norm{y_1}^2+\norm{y_2}^2)\le\max_{K_N}\norm y^2$. At an extreme
point the active rows $\{g_a:g_a\cdot y_*=-1\}$ span $\R^N$. Otherwise some
$v\ne0$ is orthogonal to all of them, the inactive rows satisfy $g_a\cdot y_*>-1$,
and $y_*\pm\tau v\in K_N$ for small $\tau>0$. Hence every maximizer has at
least $N$ contacts, and they contain $N$ linearly independent rows. The relation
between extreme points and active constraints is standard in linear
programming; see \cite[Theorem~2.3]{BertsimasTsitsiklis1997}.

\proofstep{3}{Proof of (ii).} Suppose that $\cG$ holds and
$\kappa_N<0$, let $\sigma_*$ be a maximizer, and let $y_*$ be as in Step~2. Choose
a set $S$ of $N$ linearly independent contacts. Then $y_*=y_S$. If $\sigma_*$ had a
further contact $a\notin S$, then $g_a\cdot y_S=-1$, which is excluded on $\cG$.
Hence $S$ is the set of contacts of $\sigma_*$, and
$\norm{y_S}=\norm{y_*}=1/\abs{\kappa_N}$ gives \eqref{I:gap:vertex}.

\proofstep{4}{Proof of (iii).} Put $j_N=\lceil\eps N\rceil$.
If $j_N>M-N$, then on $\cG\cap\{\kappa_N<0\}$ the asserted bound is automatic,
since there are only $M-N$ noncontacts. We may therefore assume $j_N\le M-N$
in the counting argument below.
Suppose that $\cG$ holds, $\kappa_N<0$, and some maximizer $\sigma_*$ violates
\eqref{I:gap:nearcontact}. Let $S$ be its set of contacts. By \eqref{I:gap:vertex},
$b_a\cdot\sigma_*-\kappa_N=g_a\cdot u_S-k_S$ for every $a$. Hence there are a set $S$
of $N$ linearly independent rows and a set $J$ of $j_N$ rows outside $S$ such
that $g_a\cdot u_S\in(k_S,k_S+t]$ for all $a\in J$. Fix $S$ and $J$.
Conditionally on the rows in $S$, the unit vector $u_S$ and the number $k_S$ are
fixed, and the variables $g_a\cdot u_S$, $a\notin S$, are independent standard
Gaussian variables. Since the standard Gaussian density is at most
$1/\sqrt{2\pi}$, the conditional probability of the event for $(S,J)$ is at most
$(t/\sqrt{2\pi})^{j_N}$. The number of pairs $(S,J)$ is the multinomial coefficient
$M!/(N!\,j_N!\,(M-N-j_N)!)$, which is at most $3^M$. By a union bound, by
$t/\sqrt{2\pi}<1$, and by (i),
\begin{align*}
 \Prob\{\text{some maximizer violates }\eqref{I:gap:nearcontact}\}
 &\le\Prob\{\kappa_N\ge0\}+3^M\Bigl(\frac t{\sqrt{2\pi}}\Bigr)^{\eps N}\\
 &=\Prob\{\kappa_N\ge0\}+\exp\Bigl\{-N\Bigl(\eps\log\frac{\sqrt{2\pi}}t-\alpha_N\log3\Bigr)\Bigr\}.
\end{align*}
Both terms tend to zero, the second because $\alpha_N\to\alpha$ and
$\eps\log(\sqrt{2\pi}/t)>\alpha\log3$.
\end{proof}

Parts (i) and (ii) show that, with probability at least $1-\e^{-cN}$, every optimal
configuration is isostatic in the sense recalled in \Cref{I:sec:intro}: its $N$
contacts match the $N-1$ degrees of freedom on the sphere together with the
optimized margin. In the replica computation of Franz, Parisi, Sevelev, Urbani,
and Zamponi, isostaticity at jamming for $\kappa<0$ is derived from the scaling
of the full replica symmetry breaking solution \cite[(100)]{FPSUZ2017}. Part (iii)
is elementary but not sharp. In the proof of \Cref{I:thm:gaps} it gives the
bound \eqref{I:gap:small-gaps} on the limiting gap law.

\section{The finite recursion and the Parisi chain}\label{I:gap:recursion}

Gap averages enter the Parisi functional through its terminal datum. For a
step order parameter the Parisi equation is an explicit recursion, which accepts
a hard wall with a source as terminal datum. We set up this recursion, define
the Markov chain $\cQ$ that describes its linearization, and identify $\cQ$ with
the Parisi diffusion.

Let $\gamma\in\cU$ be a step order parameter. We write
\begin{gather*}
 0=t_0<t_1<\cdots<t_n<t_{n+1}=1,\qquad
 0\le m_0\le m_1\le\cdots\le m_n=1,\\
 \gamma=m_j\ \text{ on }[t_j,t_{j+1}),
\end{gather*}
and $\Delta_j=t_{j+1}-t_j$. Then $Q_\gamma\le t_n$ and
\begin{equation}\label{I:gap:mass}
 \lambda_\gamma(t_j)=\sum_{i=j}^nm_i\Delta_i\quad(0\le j\le n),\qquad
 \lambda_\gamma(0)=\sum_{j=0}^nm_j\Delta_j .
\end{equation}
The representation need not be minimal: we allow $t_n>Q_\gamma$ and consecutive
steps with equal values, so that further breakpoints may always be inserted. For
a measurable terminal datum $F:\R\to[-\infty,\infty)$ that is bounded above we
define $u_\gamma(\cdot,\cdot\,;F)$ at the breakpoints by $u_\gamma(1,x;F)=F(x)$
and, for $j=n,n-1,\dots,0$,
\begin{equation}\label{I:gap:recursion-eq}
 u_\gamma(t_j,x;F)=
 \begin{cases}
 \dfrac1{m_j}\log\E\exp\bigl\{m_j\,u_\gamma\bigl(t_{j+1},x+\sqrt{\Delta_j}\,G;F\bigr)\bigr\},
   & m_j>0,\\[3mm]
 \E\,u_\gamma\bigl(t_{j+1},x+\sqrt{\Delta_j}\,G;F\bigr), & m_j=0,
 \end{cases}
\end{equation}
where $G$ is a standard Gaussian variable. This is the recursion
\eqref{I:pf:recursion} with terminal time one, evaluated at the breakpoints. Every
function in the recursion is bounded above by $\sup F$. By \ref{I:pf:T2}, inserting
breakpoints does not change $u_\gamma(t_j,\cdot\,;F)$ at the original breakpoints,
and $u_\gamma(0,0;F)$ does not depend on the representation (\Cref{I:pf:step}).

\paragraph{The hard wall.}
For $F=H_k=\log\1_{[k,\infty)}$, \eqref{I:pf:Hkappa} with
$\bar q=t_n$ gives
\[
 u^0_j:=u_\gamma(t_j,\cdot\,;H_k)=u_\gamma(t_j,\cdot\,;k),\qquad j\le n,
\]
the hard-wall solution computed with the cutoff $t_n$; in particular
$u^0_n(x)=\log\Phi((x-k)/\sqrt{1-t_n})$. We put $u^0_{n+1}=H_k$. By
\Cref{I:pf:apriori}(i), (iii), and (v), applied with $r=t_n$ and $\kappa=k$, each
$u^0_j$ with $j\le n$ is smooth and concave on $\R$ (since
$-\partial_{xx}u^0_j\ge0$ by (iii)), and $-C(1+x^2)\le u^0_j(x)\le0$.

\paragraph{The source.}
For a test function $\psi$ and $\beta\in\R$ we use the terminal
datum $H_k+\beta\psi(\cdot-k)$ and write
$u^\beta_j=u_\gamma(t_j,\cdot\,;H_k+\beta\psi(\cdot-k))$. The source $\beta\psi(\cdot-k)$ is
bounded by $\abs\beta\norm\psi_\infty$, so \eqref{I:pf:monotone}, applied in both
directions with $a=\abs\beta\norm\psi_\infty$, gives
$\abs{u^\beta_j-u^0_j}\le\abs\beta\norm\psi_\infty$ for $j\le n$. In particular every
$u^\beta_j$ with $j\le n$ is finite. For a terminal datum $F$ as above we put
\[
 \cP_F(\gamma)=\alpha u_\gamma(0,0;F)+\CS(\gamma),\qquad
 \cP_{k,\beta\psi}(\gamma)=\cP_{H_k+\beta\psi(\cdot-k)}(\gamma).
\]
Thus $\cP_U(\gamma)$ and $\cP_{k,0}(\gamma)=\cP_k(\gamma)$ are the functionals of
\Cref{I:sec:model}.

\paragraph{The chain.}
Fix $k\in\R$ and let
$p_\Delta(x,z)=(2\pi\Delta)^{-1/2}\e^{-(z-x)^2/(2\Delta)}$ be the Gaussian kernel. Let
$\cQ$ be the law of the Markov chain $X_{t_0},X_{t_1},\dots,X_{t_n},X_1$ with
$X_{t_0}=0$ and transitions
\begin{equation}\label{I:gap:chain}
 \cQ_j(\dd z\mid x)=p_{\Delta_j}(x,z)\,
 \exp\bigl\{m_ju^0_{j+1}(z)-m_ju^0_j(x)\bigr\}\dd z,
 \qquad j=0,\dots,n,
\end{equation}
from $X_{t_j}=x$ to $X_{t_{j+1}}$. We call $\cQ$ the \emph{Parisi chain}. By
\eqref{I:gap:recursion-eq},
$\e^{m_ju^0_j(x)}=\int p_{\Delta_j}(x,z)\e^{m_ju^0_{j+1}(z)}\dd z$, so each
$\cQ_j(\cdot\mid x)$ is a probability measure. If $m_j=0$, it is the Gaussian law
$N(x,\Delta_j)$. The measure $\cQ_j(\cdot\mid x)$ is carried by $I_j$, where
$I_j=\R$ for $j<n$ and $I_n=[k,\infty)$, and $\cQ_n(\cdot\mid x)$ is $N(x,\Delta_n)$
conditioned on $[k,\infty)$.

The next lemma identifies $\cQ$ with the Parisi diffusion of \Cref{I:sec:model}.
The reason is that on an interval where $\gamma=m>0$, the Parisi diffusion is the
Doob transform \cite{Doob1957,RevuzYor1999} of Brownian motion by the
space-time harmonic function $\e^{mu_\gamma}$. Part (a) also shows that the law
of $X^{\gamma,k}_1$ may be computed with any cutoff $r\ge Q_\gamma$, which is used
for general order parameters.

\begin{lemma}\label{I:gap:diffusion}
Let $\gamma\in\cU$, $k\in\R$, and $r\in[Q_\gamma,1)$, and let
$u=u_\gamma(\cdot,\cdot\,;k)$ be computed with the cutoff $r$. Let $X$ solve
$\dd X_q=\gamma(q)\,\partial_xu(q,X_q)\dd q+\dd B_q$ on $[0,r]$ with $X_0=0$, for a
standard Brownian motion $B$, and let $X_1$ be distributed, given $(X_q)_{q\le r}$,
as $X_r+\sqrt{1-r}\,G$ conditioned on $\{X_r+\sqrt{1-r}\,G\ge k\}$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $((X_q)_{q\le Q_\gamma},X_1)$ has the law of the Parisi diffusion
 $X^{\gamma,k}$.
\item If $\gamma$ is a step order parameter represented as above with $t_n=r$,
 then $(X_{t_0},\dots,X_{t_n},X_1)$ has the law $\cQ$. In particular, for every
 representation of $\gamma$, $X_1$ has the same law under $\cQ$ as $X^{\gamma,k}_1$.
\end{enumerate}
\end{lemma}

\begin{proof}
The drift $\gamma(q)\,\partial_xu(q,x)$ is Lipschitz in $x$, uniformly in $q$, and
has linear growth. This is \Cref{I:pf:apriori}(iii), which extends to all of $\cU_r$
by \Cref{I:pf:coef-cont}. Hence the equation has a unique strong solution from every
starting point. In particular solutions are unique in law, and $X$ is a Markov
process. We use the following fact.

\proofpart{Doob transform.} Let $[a,b]\subseteq[0,r]$ and $m>0$ be such
that $\gamma=m$ on $[a,b)$, and suppose that $w=\e^{mu}$ satisfies
$w(q,x)=\int p_{b-q}(x,z)w(b,z)\dd z$ on $[a,b]\times\R$. Then, given $X_a=x$, the
variable $X_b$ has density $p_{b-a}(x,z)w(b,z)/w(a,x)$. Indeed, let $B$ be a
Brownian motion started from $x$ at time $a$. Since $u\le0$
(\Cref{I:pf:apriori}(i)), we have $0<w\le1$. By the representation of $w$ and the
Markov property of $B$, the process $\Theta_q=w(q,B_q)/w(a,x)$ is a bounded positive
martingale on $[a,b]$ with $\Theta_a=1$. The function $w$ is smooth on $[a,b)\times\R$
and solves $\partial_qw+\frac12\partial_{xx}w=0$ there, and It\^o's formula gives
$\dd\Theta_q=\Theta_q\,\partial_x\log w(q,B_q)\dd B_q$ on $[a,b)$. By Girsanov's theorem
\cite[Theorem~3.5.1]{KaratzasShreve1991},
under the probability measure $\Theta_{b'}\cdot\Prob$, for every $b'<b$, the process
$B_q-\int_a^q\partial_x\log w(q',B_{q'})\dd q'$ is a Brownian motion on $[a,b']$.
Since $\partial_x\log w=m\,\partial_xu=\gamma\,\partial_xu$ on $[a,b)$, under
$\Theta_b\cdot\Prob$ the process $B$ solves the equation for $X$ on $[a,b']$ started
from $x$, for every $b'<b$, and by continuity of paths the laws of $(B_q)_{q\le b}$
under $\Theta_b\cdot\Prob$ and of $(X_q)_{q\le b}$ given $X_a=x$ coincide. Hence $X_b$
given $X_a=x$ has the law of $B_b$ under $\Theta_b\cdot\Prob$, whose density is
$p_{b-a}(x,z)w(b,z)/w(a,x)$.

\proofpart{Proof of (a).} On $[0,Q_\gamma]$ the function $u$ does not
depend on $r$, so the law of $(X_q)_{q\le Q_\gamma}$ is that of the Parisi
diffusion. If $Q_\gamma=r$ there is nothing more to prove. Otherwise, on
$[Q_\gamma,r]$ we have $\gamma=1$ and, by \eqref{I:pf:hardonflat},
$\e^{u(q,x)}=h_k(q,x):=\Prob\{x+\sqrt{1-q}\,G\ge k\}$. This function satisfies
$h_k(q,x)=\int p_{r-q}(x,z)h_k(r,z)\dd z$, because a sum of independent centered
Gaussian variables is Gaussian. The Doob transform with $m=1$ shows that, given
$X_{Q_\gamma}=x$, the variable $X_r$ has density
$p_{r-Q_\gamma}(x,y)h_k(r,y)/h_k(Q_\gamma,x)$. Given $X_r=y$, the variable $X_1$ has
density $p_{1-r}(y,z)\1_{\{z\ge k\}}/h_k(r,y)$. Multiplying, integrating over $y$,
and using $\int p_{r-Q_\gamma}(x,y)p_{1-r}(y,z)\dd y=p_{1-Q_\gamma}(x,z)$, we find that
$X_1$ given $X_{Q_\gamma}=x$ has density
$p_{1-Q_\gamma}(x,z)\1_{\{z\ge k\}}/h_k(Q_\gamma,x)$, that is, the law of
$x+\sqrt{1-Q_\gamma}\,G$ conditioned on $\{x+\sqrt{1-Q_\gamma}\,G\ge k\}$. By the
Markov property this conditional law does not depend on $(X_q)_{q<Q_\gamma}$.
This is the definition in \Cref{I:sec:model}.

\proofpart{Proof of (b).} Let $j<n$. If $m_j>0$, then $w=\e^{m_ju}$
satisfies the hypothesis of the Doob transform on $[t_j,t_{j+1}]$ by the recursion
\eqref{I:pf:recursion}, so the transition from $X_{t_j}$ to $X_{t_{j+1}}$ is $\cQ_j$.
If $m_j=0$, the drift vanishes on $[t_j,t_{j+1})$ and the transition is
$N(x,\Delta_j)=\cQ_j(\cdot\mid x)$. The last transition is $\cQ_n$ by construction.
By the Markov property, $(X_{t_0},\dots,X_{t_n},X_1)$ has the law $\cQ$. The last
assertion follows from (a).
\end{proof}

Accordingly, for a step order parameter $\gamma$ we write $\E_\gamma$ for
expectation under the Parisi chain $\cQ$. By \Cref{I:gap:diffusion}(b),
expectations of functions of $X_1$ under $\cQ$ agree with those under the
Parisi diffusion $X^{\gamma,k}$. A
general order parameter is handled by approximation with step order parameters
that share its cutoff: every $\gamma\in\cU_r$ is the $L^1([0,1])$-limit of step
order parameters in $\cU_r$ (\Cref{I:pf:step}).

\begin{lemma}\label{I:gap:cutoff}
Fix $r\in[0,1)$ and $k\in\R$. If $\gamma_i,\gamma\in\cU_r$ and $\gamma_i\to\gamma$
in $L^1([0,1])$, then
\[
 \cP_k(\gamma_i)\to\cP_k(\gamma),\qquad
 \lambda_{\gamma_i}(0)\to\lambda_\gamma(0),\qquad
 \E\varphi(X^{\gamma_i,k}_1)\to\E\varphi(X^{\gamma,k}_1)
\]
for every bounded continuous $\varphi:\R\to\R$.
\end{lemma}

\begin{proof}
The first limit is the continuity of $\cP_k$ on $\cU_r$ in \Cref{I:pf:coef-cont}, and
$\abs{\lambda_{\gamma_i}(0)-\lambda_\gamma(0)}\le\norm{\gamma_i-\gamma}_{L^1}$. For
the third, let $X^{\gamma_i}$ and $X^\gamma$ be the diffusions of
\Cref{I:gap:diffusion} with cutoff $r$, driven by the same Brownian motion. By
\Cref{I:gap:diffusion}(a),
\[
 \E\varphi(X^{\gamma,k}_1)=\E\,\pi_\varphi(X^\gamma_r),\qquad
 \E\varphi(X^{\gamma_i,k}_1)=\E\,\pi_\varphi(X^{\gamma_i}_r),\qquad
 \pi_\varphi(x)=\frac{\int_k^\infty\varphi(z)p_{1-r}(x,z)\dd z}{\Phi((x-k)/\sqrt{1-r})}.
\]
The numerator of $\pi_\varphi$ is continuous in $x$ by dominated convergence, and
the denominator is continuous and positive, so $\pi_\varphi$ is bounded and
continuous. By \Cref{I:pf:coef-cont}, $\E\abs{X^{\gamma_i}_r-X^\gamma_r}^2\to0$. Hence
$X^{\gamma_i}_r\to X^\gamma_r$ in probability, and
$\E\pi_\varphi(X^{\gamma_i}_r)\to\E\pi_\varphi(X^\gamma_r)$ by bounded convergence.
\end{proof}

\section{A quadratic source estimate}\label{I:gap:transport}

For configurations of nearly maximal margin the source strength will be large
compared with the errors we must control, so we need the dependence of
$\cP_{k,\beta\psi}(\gamma)$ on $\beta$ beyond first order, with a constant proportional to
$\lambda_\gamma(0)$. Write $w_j=u^\beta_j-u^0_j$. By \eqref{I:gap:recursion-eq} and
\eqref{I:gap:chain}, $w_j(x)$ equals $m_j^{-1}\log\int\e^{m_jw_{j+1}}\dd\cQ_j(\cdot\mid x)$
when $m_j>0$: an iterated logarithmic moment along the Parisi chain. If each
transition were the Gaussian law $N(x,\Delta_j)$, the logarithmic moment of $m_j\beta$
times an $L$-Lipschitz function would exceed $m_j\beta$ times its mean by at most
$m_j^2\beta^2L^2\Delta_j/2$. After division by $m_j$, summing $m_j\beta^2L^2\Delta_j/2$
over $j$ would give the bound $\frac12\beta^2L^2\lambda_\gamma(0)$ by \eqref{I:gap:mass}.
The transitions of the Parisi chain are Gaussian laws tilted by the log-concave
weights $\e^{m_ju^0_{j+1}}$. The next lemma shows that they share two properties of Gaussian laws, and the proof of
\Cref{I:obs-transport} shows that these properties suffice. The variance bound
in (a), from which (b) follows, is a case of the Brascamp--Lieb inequality
\cite{BrascampLieb1976}, and the sub-Gaussian bound in (a) also follows from
Caffarelli's contraction theorem \cite{Caffarelli2000} and Gaussian
concentration. In one dimension a direct proof is short.

\begin{lemma}\label{I:gap:onestep}
Let $\gamma\in\cU$ be a step order parameter, $k\in\R$, $0\le j\le n$, and
$x\in\R$, and let $W$ have law $\cQ_j(\cdot\mid x)$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\E\e^{t(W-\E W)}\le\e^{t^2\Delta_j/2}$ for every $t\in\R$. Consequently
 $\Var W\le\Delta_j$ and $\E(W-\E W)^4\le16\Delta_j^2$.
\item If $f:I_j\to\R$ is bounded and $L$-Lipschitz, then
 $x\mapsto\int f\dd\cQ_j(\cdot\mid x)$ is $L$-Lipschitz on $\R$.
\end{enumerate}
\end{lemma}

\begin{proof}
Write $m=m_j$ and $\Delta=\Delta_j$. If $m=0$, then $j<n$ (since $m_n=1$), so
$I_j=\R$ and $W$ has the law $N(x,\Delta)$. Then (a) holds with equality in the
first claim and $\E(W-\E W)^4=3\Delta^2$, and (b) holds because
$\int f\dd\cQ_j(\cdot\mid x)=\E f(x+\sqrt\Delta\,G)$. Let $m>0$.

\proofpart{Proof of (a).} Completing the square gives
$\e^{tz}p_\Delta(x,z)=\e^{tx+t^2\Delta/2}p_\Delta(x+t\Delta,z)$. Since
$\e^{mu^0_j(y)}=\int p_\Delta(y,z)\e^{mu^0_{j+1}(z)}\dd z$ for every $y\in\R$, by
\eqref{I:gap:recursion-eq}, the definition \eqref{I:gap:chain} gives
\begin{equation}\label{I:gap:laplace}
 \E\e^{tW}=\exp\bigl\{tx+\tfrac12t^2\Delta+mu^0_j(x+t\Delta)-mu^0_j(x)\bigr\},
 \qquad t\in\R .
\end{equation}
In particular $W$ has exponential moments of all orders, and differentiating
\eqref{I:gap:laplace} at $t=0$ gives $\E W=x+m\Delta\,\partial_xu^0_j(x)$. Since
$u^0_j$ is concave, $u^0_j(x+t\Delta)-u^0_j(x)\le t\Delta\,\partial_xu^0_j(x)$, and
therefore $\E\e^{t(W-\E W)}\le\e^{t^2\Delta/2}$. Put $Y=W-\E W$. Applying this
bound at $t$ and at $-t$ gives $\E[\e^{tY}+\e^{-tY}-2]\le2(\e^{t^2\Delta/2}-1)$.
Since $\e^y+\e^{-y}-2=2\sum_{i\ge1}y^{2i}/(2i)!$ is at least $y^2$ and at least
$y^4/12$, we obtain $t^2\E Y^2\le2(\e^{t^2\Delta/2}-1)$, which gives
$\Var W\le\Delta$ as $t\to0$, and, with $t^2=1/\Delta$,
$\E Y^4\le24(\e^{1/2}-1)\Delta^2\le16\Delta^2$.

\proofpart{Proof of (b).} By \eqref{I:gap:chain}, $\cQ_j(\dd z\mid x)$ is
proportional to $\e^{xz/\Delta}\mathsf p(z)\dd z$ on $I_j$, with
$\mathsf p(z)=\e^{-z^2/(2\Delta)+mu^0_{j+1}(z)}\le\e^{-z^2/(2\Delta)}$. The Gaussian bound on
$\mathsf p$ justifies differentiation under the integral, which gives
\[
 \frac{\dd}{\dd x}\int f\dd\cQ_j(\cdot\mid x)=\frac1\Delta\Cov\bigl(f(W),W\bigr).
\]
With $W'$ an independent copy of $W$,
$\Cov(f(W),W)=\frac12\E[(f(W)-f(W'))(W-W')]$, which is at most
$\frac L2\E(W-W')^2=L\Var W\le L\Delta$ in absolute value, by (a).
\end{proof}

\begin{lemma}\label{I:obs-transport}
Let $\gamma\in\cU$ be a step order parameter, $k\in\R$, and let $\psi$ be an
$L$-Lipschitz test function. Put $g_\gamma=\alpha\E\psi(X^{\gamma,k}_1-k)$. For every
$\beta\in\R$,
\begin{equation}\label{I:gap:quadratic}
 \cP_{k,\beta\psi}(\gamma)\le\cP_k(\gamma)+\beta g_\gamma+\frac{\alpha L^2\beta^2}{2}\,\lambda_\gamma(0).
\end{equation}
\end{lemma}

\begin{proof}
Fix $\beta\in\R$. Since $\CS(\gamma)$ does not depend on $\beta$, it suffices to show that
\[
 D_\beta=u^\beta_0(0)-u^0_0(0)-\beta\E_\gamma\psi(X_1-k)
\]
satisfies $D_\beta\le\frac12L^2\beta^2\lambda_\gamma(0)$. Neither $D_\beta$ nor $\lambda_\gamma(0)$
depends on the representation of $\gamma$: the values $u^\beta_0(0)$ and $u^0_0(0)$ do
not, as shown after \eqref{I:gap:recursion-eq}, and the law of $X_1$ under $\cQ$ does
not, by \Cref{I:gap:diffusion}(b). Fix $\theta\in(0,1]$ and, by inserting breakpoints,
choose a representation with $\Delta_j\le\theta$ for all $j$. All objects below
refer to this representation. We divide the rest of the proof into three steps.

\proofstep{1}{Conditional expectations.} Put
$\psi_{n+1}(z)=\psi(z-k)$ on $I_n$ and
$\psi_j(x)=\int\psi_{j+1}\dd\cQ_j(\cdot\mid x)$ for $j=n,\dots,0$. Then $\psi_j(x)$ is
the conditional expectation of $\psi(X_1-k)$ given $X_{t_j}=x$ under $\cQ$, and
$\psi_0(0)=\E_\gamma\psi(X_1-k)$. Each $\psi_j$ is bounded by $\norm\psi_\infty$, and
by \Cref{I:gap:onestep}(b) and backward induction each $\psi_j$ is $L$-Lipschitz.

\proofstep{2}{The recursion for the difference.} Put
$w_j=u^\beta_j-u^0_j$ on $\R$ for $j\le n$, and $w_{n+1}=\beta\psi_{n+1}$ on $I_n$. Then
$\abs{w_j}\le\abs\beta\norm\psi_\infty$ for all $j$. Let $j\le n$. On $I_j$ we have
$u^\beta_{j+1}=u^0_{j+1}+w_{j+1}$, and for $j=n$ both $\e^{u^\beta_{n+1}}$ and
$\e^{u^0_{n+1}}$ vanish outside $I_n$. Dividing \eqref{I:gap:recursion-eq} for $u^\beta_j$
by the same formula for $u^0_j$ and using \eqref{I:gap:chain} gives
\begin{equation}\label{I:gap:w-recursion}
 \begin{split}
 w_j(x)&=\frac1{m_j}\log\int\e^{m_jw_{j+1}}\dd\cQ_j(\cdot\mid x)\quad(m_j>0),\\
 w_j(x)&=\int w_{j+1}\dd\cQ_j(\cdot\mid x)\quad(m_j=0).
 \end{split}
\end{equation}

\proofstep{3}{Induction.} Put
\[
 \eps_\theta=\frac{\beta^2L^2}2+\frac83\abs\beta^3L^3\e^{2\abs\beta\norm\psi_\infty}\theta^{1/2},
\]
and $\lambda_\gamma(t_{n+1})=\lambda_\gamma(1)=0$. We show by backward induction that
\begin{equation}\label{I:gap:induction}
 w_j\le\beta\psi_j+\eps_\theta\,\lambda_\gamma(t_j)\qquad(j=n+1,n,\dots,0).
\end{equation}
For $j=n+1$ this holds with equality. Assume it for $j+1$, and recall from
\eqref{I:gap:mass} that $\lambda_\gamma(t_j)=\lambda_\gamma(t_{j+1})+m_j\Delta_j$. If
$m_j=0$, integrating against $\cQ_j(\cdot\mid x)$ gives
$w_j\le\beta\psi_j+\eps_\theta\lambda_\gamma(t_{j+1})=\beta\psi_j+\eps_\theta\lambda_\gamma(t_j)$.
Let $m_j>0$, let $W$ have law $\cQ_j(\cdot\mid x)$, and put
$Y=\psi_{j+1}(W)-\psi_j(x)$, so that $\E Y=0$ and $\abs Y\le2\norm\psi_\infty$. By
\eqref{I:gap:w-recursion} and the induction hypothesis,
\[
 w_j(x)\le\eps_\theta\lambda_\gamma(t_{j+1})+\beta\psi_j(x)+\frac1{m_j}\log\E\e^{m_j\beta Y}.
\]
We bound the last term by a second-order expansion. With $a=m_j\beta$, the
inequalities $\log(1+y)\le y$ and $\e^y\le1+y+\frac12y^2+\frac16\abs y^3\e^{\abs y}$
give
\[
 \log\E\e^{aY}\le\frac{a^2}2\E Y^2+\frac{\abs a^3}6\e^{2\abs a\norm\psi_\infty}\E\abs Y^3 .
\]
Let $W'$ be an independent copy of $W$. The second moment is
$\E Y^2=\frac12\E(\psi_{j+1}(W)-\psi_{j+1}(W'))^2\le L^2\Var W\le L^2\Delta_j$, by
\Cref{I:gap:onestep}(a). For the third moment, $Y$ is the conditional expectation of
$\psi_{j+1}(W)-\psi_{j+1}(W')$ given $W$. By Jensen's inequality, the inequality
$(y-y')^4\le8(y^4+y'^4)$, and \Cref{I:gap:onestep}(a),
\[
 \E Y^4\le L^4\E(W-W')^4\le16L^4\E(W-\E W)^4\le256L^4\Delta_j^2,
\]
and hence $\E\abs Y^3\le(\E Y^2\,\E Y^4)^{1/2}\le16L^3\Delta_j^{3/2}$. Since
$0<m_j\le1$, $\abs a\le\abs\beta$, and $\Delta_j^{1/2}\le\theta^{1/2}$,
\[
 \frac1{m_j}\log\E\e^{m_j\beta Y}
 \le m_j\Delta_j\Bigl(\frac{\beta^2L^2}2+\frac83\abs\beta^3L^3\e^{2\abs\beta\norm\psi_\infty}\theta^{1/2}\Bigr)
 =\eps_\theta\,m_j\Delta_j ,
\]
which completes the induction. At $j=0$ and $x=0$, \eqref{I:gap:induction} gives
$D_\beta=w_0(0)-\beta\psi_0(0)\le\eps_\theta\lambda_\gamma(0)$. Since $D_\beta$ does not depend on
$\theta$, letting $\theta\to0$ gives $D_\beta\le\frac12\beta^2L^2\lambda_\gamma(0)$.
Multiplying by $\alpha$ proves \eqref{I:gap:quadratic}.
\end{proof}

\section{Gap averages on sets of positive volume}\label{I:gap:gibbs}

We now combine the quadratic source estimate with the upper bound of
\Cref{I:sec:upper} for the feasible volume weighted by a source. The latter is
\Cref{I:up-hardvolume}(ii), which we restate in the present notation.

\begin{lemma}\label{I:gap:source-upper}
Let $k,\beta\in\R$, let $\gamma\in\cU$ be a step order parameter, and let $\psi$ be a
test function. For every $\eps>0$,
\[
 \Prob\bigl\{f_N(k,\beta)\le\cP_{k,\beta\psi}(\gamma)+\eps\bigr\}\longrightarrow1.
\]
\end{lemma}

\begin{proof}
The function $\beta\psi(\cdot-k)$ is bounded and Lipschitz on $\R$, and
$\sum_a\beta\psi(b_a\cdot\sigma-k)=N\beta\Psi_N(\sigma,k)$. Hence $f_N(k,\beta)$ is the normalized
logarithm of the integral in \Cref{I:up-hardvolume}(ii) with the margin $k$ and the
source $\beta\psi(\cdot-k)$. The value $\cP_{H_k+\beta\psi(\cdot-k)}(\gamma)$ there is defined by
the recursion \eqref{I:pf:recursion} with the terminal datum $H_k+\beta\psi(\cdot-k)$.
Evaluated at the breakpoints this is \eqref{I:gap:recursion-eq}, so it equals
$\cP_{k,\beta\psi}(\gamma)$, and it does not depend on the representation of $\gamma$.
\Cref{I:up-hardvolume}(ii) is therefore the claim.
\end{proof}

We now state the deviation inequality that both gap theorems use. It holds for
every order parameter; the step approximation of \Cref{I:gap:cutoff} is performed
inside the proof.

\begin{proposition}\label{I:gap:master}
Let $k\in\R$, $\gamma\in\cU$, $\beta>0$, and $\eps>0$, let $\psi$ be an
$L$-Lipschitz test function, and put $g=\alpha\E\psi(X^{\gamma,k}_1-k)$. With
probability tending to one, every Borel set $T\subseteq S_N(k)$ with $\mu_N(T)>0$
satisfies
\begin{equation}\label{I:gap:master-eq}
 \bigl|\langle\Psi_N(\sigma,k)\rangle_T-g\bigr|
 \le\frac{\cP_k(\gamma)-N^{-1}\log\mu_N(T)}\beta
 +\frac{\alpha L^2\beta}2\,\lambda_\gamma(0)+\eps .
\end{equation}
\end{proposition}

\begin{proof}
We divide the proof into two steps: we first treat step order parameters and
then approximate.

\proofstep{1}{Step order parameters.} Let $\gamma$ be a step order
parameter. For every Borel $T\subseteq S_N(k)$ with $\mu_N(T)>0$, restricting the
integral defining $f_N(k,\beta)$ to $T$ and applying Jensen's inequality to
$\langle\e^{N\beta\Psi_N(\sigma,k)}\rangle_T$ gives
\[
 f_N(k,\beta)\ge\frac1N\log\mu_N(T)+\beta\langle\Psi_N(\sigma,k)\rangle_T .
\]
By \Cref{I:gap:diffusion}(b), $g=\alpha\E_\gamma\psi(X_1-k)$. By
\Cref{I:gap:source-upper} with $\beta\eps$ in place of $\eps$, and by
\Cref{I:obs-transport}, with probability tending to one,
\[
 f_N(k,\beta)\le\cP_{k,\beta\psi}(\gamma)+\beta\eps
 \le\cP_k(\gamma)+\beta g+\frac{\alpha L^2\beta^2}2\,\lambda_\gamma(0)+\beta\eps .
\]
On this event, which does not depend on $T$, the two inequalities give
\[
 \langle\Psi_N(\sigma,k)\rangle_T-g\le\frac{\cP_k(\gamma)-N^{-1}\log\mu_N(T)}\beta
 +\frac{\alpha L^2\beta}2\,\lambda_\gamma(0)+\eps
\]
for every such $T$. The test function $-\psi$ is also $L$-Lipschitz, and replacing
$\psi$ by $-\psi$ replaces $\Psi_N$ by $-\Psi_N$ and $g$ by $-g$. The same argument
therefore bounds $g-\langle\Psi_N(\sigma,k)\rangle_T$ on a second event whose
probability tends to one. The intersection of the two events has probability
tending to one.

\proofstep{2}{General order parameters.} Choose
$r\in[Q_\gamma,1)$ and step order parameters $\gamma_i\in\cU_r$ with
$\gamma_i\to\gamma$ in $L^1([0,1])$. By \Cref{I:gap:cutoff}, applied with the bounded
continuous function $\varphi=\psi(\cdot-k)$, we have $\cP_k(\gamma_i)\to\cP_k(\gamma)$,
$\lambda_{\gamma_i}(0)\to\lambda_\gamma(0)$, and
$g_i=\alpha\E\psi(X^{\gamma_i,k}_1-k)\to g$. Fix $i$ such that
\[
 \frac{\abs{\cP_k(\gamma_i)-\cP_k(\gamma)}}\beta
 +\frac{\alpha L^2\beta}2\abs{\lambda_{\gamma_i}(0)-\lambda_\gamma(0)}
 +\abs{g_i-g}\le\frac\eps2 .
\]
Step~1 applied to $\gamma_i$ with $\eps/2$ in place of $\eps$ proves the
proposition for $\gamma$.
\end{proof}

El Alaoui and Sellke described the empirical law of the fields along the
iterates of their algorithm through the Parisi diffusion
\cite[Section~3]{ElAlaouiSellke2022}. Empirical laws of the projections
$b_a\cdot\sigma$ along data-dependent directions $\sigma$ were also studied by
Montanari and Zhou \cite{MontanariZhou2024}; see also \cite{HuangSellkeSun2026}.
Montanari and Zhou characterized the laws attainable by a class of efficient
algorithms through a stochastic control problem. They passed between these laws
and the largest averages of test functions by duality, and obtained a
variational principle that extends the Parisi formula. In \Cref{I:gap:master}
the test function enters the terminal datum of the Parisi functional as a
source, and the bound applies to every set of positive volume in the feasible
set.

\section{Gaps of typical feasible configurations}\label{I:gap:proof-gibbs}

We apply \Cref{I:gap:master} at a fixed margin $\kappa<\kc$, with a minimizer
$\gamma$ of $\cP_\kappa$, to the sets of configurations whose gap average deviates
from $\alpha\E\psi(X^{\gamma,\kappa}_1-\kappa)$. The hard-volume lower bound of
\Cref{I:thm:capacity}(i) controls the volume term.

\begin{proof}[Proof of \Cref{I:thm:gibbs-gaps}]
Let $\alpha>2$ and $\kappa<\kc(\alpha)$. We divide the proof into three steps.

\proofstep{1}{Preliminaries.} By \Cref{I:fun:critical},
$\cP_*(\kappa)>-\infty$. Hence minimizers of $\cP_\kappa$ exist
(\Cref{I:fun:existence}). By \Cref{I:thm:capacity}(i),
$V_N(\kappa)>0$, so that $\langle\cdot\rangle_{N,\kappa}$ is well defined, with
probability tending to one. Let $\gamma$ be a minimizer of $\cP_\kappa$, so that
$\cP_\kappa(\gamma)=\cP_*(\kappa)$, and put $\lambda=\lambda_\gamma(0)$. Then
$\lambda\ge1-Q_\gamma>0$. Let $\psi$ be an $L$-Lipschitz test function with
$L>0$, put $g=\alpha\E\psi(X^{\gamma,\kappa}_1-\kappa)$, and fix $\eps>0$.

\proofstep{2}{Deviation sets.} Put $\beta=\eps/(2\alpha L^2\lambda)$,
so that $\frac12\alpha L^2\beta\lambda=\eps/4$. Let $\cE_N$ be the event on which the
conclusion of \Cref{I:gap:master} holds for the margin $\kappa$, the minimizer
$\gamma$, this $\beta$, and $\eps/8$ in place of $\eps$, and on which
\[
 \frac1N\log V_N(\kappa)\ge\cP_*(\kappa)-\frac{\beta\eps}8 .
\]
By \Cref{I:gap:master} and \Cref{I:thm:capacity}(i), $\Prob(\cE_N)\to1$. The function
$\sigma\mapsto\Psi_N(\sigma,\kappa)$ is continuous, so the sets
\[
 T_\pm=\bigl\{\sigma\in S_N(\kappa):\pm\bigl(\Psi_N(\sigma,\kappa)-g\bigr)>\eps\bigr\}
\]
are Borel. Suppose that $\cE_N$ holds and $\mu_N(T_+)>0$. Every $\sigma\in T_+$ has
$\Psi_N(\sigma,\kappa)-g>\eps$, and $\mu_N(T_+)>0$, so
$\langle\Psi_N(\sigma,\kappa)\rangle_{T_+}-g>\eps$. By \eqref{I:gap:master-eq} with
$T=T_+$,
\[
 \eps<\frac{\cP_*(\kappa)-N^{-1}\log\mu_N(T_+)}\beta+\frac\eps4+\frac\eps8,
 \qquad\text{that is,}\qquad
 \frac1N\log\mu_N(T_+)<\cP_*(\kappa)-\frac{5\beta\eps}8 .
\]
Together with the lower bound on $V_N(\kappa)$ in the definition of $\cE_N$, this
gives $\mu_N(T_+)<\e^{-N\beta\eps/2}V_N(\kappa)$. The same bound holds for $T_-$,
and it also holds if $\mu_N(T_\pm)=0$. Since $\beta\eps/2=\eps^2/(4\alpha L^2\lambda)$, on
$\cE_N$
\[
 \mu_N\bigl(\{\sigma\in S_N(\kappa):\abs{\Psi_N(\sigma,\kappa)-g}>\eps\}\bigr)
 \le2\exp\Bigl\{-\frac{\eps^2N}{4\alpha L^2\lambda}\Bigr\}V_N(\kappa)
 \le\exp\Bigl\{-\frac{\eps^2N}{8\alpha L^2\lambda}\Bigr\}V_N(\kappa)
\]
as soon as $\eps^2N\ge8\alpha L^2\lambda\log2$. This proves
\eqref{I:gap:gibbs-concentration}.

\proofstep{3}{Gibbs averages and the law of $X_1$.} On
$\cE_N$, since $\abs{\Psi_N(\sigma,\kappa)}\le\bar\alpha\norm\psi_\infty$ and
$\abs g\le\alpha\norm\psi_\infty$, Step~2 gives, for large $N$,
\[
 \bigl|\langle\Psi_N(\sigma,\kappa)\rangle_{N,\kappa}-g\bigr|
 \le\eps+(\bar\alpha+\alpha)\norm\psi_\infty
 \exp\Bigl\{-\frac{\eps^2N}{8\alpha L^2\lambda}\Bigr\}\le2\eps .
\]
Since $\eps>0$ is arbitrary, $\langle\Psi_N(\sigma,\kappa)\rangle_{N,\kappa}\to g$ in
probability. The averages $\langle\Psi_N(\sigma,\kappa)\rangle_{N,\kappa}$ do not
depend on $\gamma$, and a limit in probability is unique. Hence
$\E\psi(X^{\gamma,\kappa}_1-\kappa)$ is the same for all minimizers $\gamma$, for
every bounded Lipschitz $\psi$. The variable $X^{\gamma,\kappa}_1-\kappa$ takes values in
$[0,\infty)$, and bounded Lipschitz functions determine a finite Borel measure on
$[0,\infty)$: for a closed set $F$ the functions
$(1-j\operatorname{dist}(\cdot,F))_+$, $j\ge1$, are bounded and Lipschitz
and decrease to $\1_F$, and a finite Borel measure is determined by its values on
closed sets. Hence all minimizers induce the same law of $X^{\gamma,\kappa}_1$.
\end{proof}

In the replica computation of Franz, Parisi, Sevelev, Urbani, and Zamponi, the
gap distribution is obtained as the derivative of the free energy with respect
to a potential acting on the gaps, and it is expressed through the solution of the
Fokker--Planck equation of the Parisi diffusion \cite[(37)]{FPSUZ2017}. The proof
of \Cref{I:gap:master} perturbs the hard wall by a source and compares free
energies in the same way. \Cref{I:thm:gibbs-gaps} is a rigorous counterpart of
this description for the uniform measure on $S_N(\kappa)$ at a fixed margin
$\kappa<\kc$.

\section{Configurations near the optimal margin}\label{I:gap:cap}

We turn to configurations of nearly maximal margin. To apply \Cref{I:gap:master} to
one feasible configuration $\sigma_0$, we need a set of positive volume near
$\sigma_0$ on which the fields $b_a\cdot\sigma$, and hence the gap averages, change
little. \Cref{I:up-cap} provides such a set: a subset of a small cap around
$\sigma_0$ that is feasible at a slightly smaller margin and has volume at least
$\e^{-N(\log(1/\eta)+C)}$. This volume cost, of order $N\log(1/\eta)$ on the
logarithmic scale, is what must be compared with the collapse of
$\lambda_\gamma(0)$ near $\kc$. We record the consequence for gap
averages.

\begin{lemma}\label{I:obs-cap}
Let $I$ be a compact interval. There are constants $N_0$ and $C_1\ge0$, depending
only on $\bar\alpha$ and $I$, with the following property. Let $N\ge N_0$, suppose
that $\Omega_N$ holds, and let $k\in I$, $\sigma_0\in S_N(k)$, and $0<\eta\le1$. There
is a Borel set $T\subseteq S_N(k-\eta)$ with
$-N^{-1}\log\mu_N(T)\le\log(1/\eta)+C_1$ such that, for every $L$-Lipschitz test
function $\psi$ and every $\sigma\in T$,
\begin{equation}\label{I:obs-cap-source}
 \abs{\Psi_N(\sigma,k-\eta)-\Psi_N(\sigma_0,k)}\le C_\psi\eta,
 \qquad C_\psi=L\bigl(\sqrt{\bar\alpha}\,C_{\mathrm{op}}+2\bar\alpha\bigr).
\end{equation}
\end{lemma}

\begin{proof}
Let $K_{\rm cap}\ge1$, $C_{\rm cap}$, and $N_0$ be the constants of \Cref{I:up-cap} for
$\alpha'=\bar\alpha$, let $C_I$ be the constant there for the interval $I$, and put
$C_1=\max\{C_{\rm cap}+C_I,0\}$. On $\Omega_N$ the rows satisfy $\norm{b_a}^2\le2$, and
$M\le\bar\alpha N$, so \Cref{I:up-cap} applies to the margin $k$, the point
$\sigma_0$, and this $\eta$. Since $k\in I$, it gives a Borel set
$T\subseteq S_N(k-\eta)$ with
$\mu_N(T)\ge\exp\{-N(\log(2/s_0)+C_{\rm cap})\}\ge\exp\{-N(\log(1/\eta)+C_1)\}$ and
\[
 \abs{b_a\cdot\sigma-b_a\cdot\sigma_0}\le s_0^2\abs{b_a\cdot\sigma_0}+s_0K_{\rm cap},
 \qquad\sigma\in T,\ a\le M,
\]
where $s_0\le\eta/(2K_{\rm cap})$ by the definition of $s_0$ there. As $K_{\rm cap}\ge1$ and
$\eta\le1$, we have $s_0K_{\rm cap}\le\eta/2$ and $s_0^2\le\eta^2/4\le\eta/4$. Since $\psi$ is
$L$-Lipschitz, for $\sigma\in T$ and $a\le M$,
\[
 \abs{\psi(b_a\cdot\sigma-k+\eta)-\psi(b_a\cdot\sigma_0-k)}
 \le L\bigl(\abs{b_a\cdot\sigma-b_a\cdot\sigma_0}+\eta\bigr)
 \le L\Bigl(\frac\eta4\abs{b_a\cdot\sigma_0}+\frac{3\eta}2\Bigr).
\]
Averaging over $a$, and using \eqref{I:gap:opnorm} for $\sigma_0$ and
$\alpha_N\le\bar\alpha$, gives
$\abs{\Psi_N(\sigma,k-\eta)-\Psi_N(\sigma_0,k)}
\le L\eta\bigl(\frac14\sqrt{\bar\alpha}\,C_{\mathrm{op}}+\frac32\bar\alpha\bigr)
\le C_\psi\eta$.
\end{proof}

We now combine the cap with \Cref{I:gap:master}. The following proposition separates
the probabilistic inputs, which are the convergence of $\kappa_N$ and the bounds
already proved, from the deterministic input, which concerns only the variational
problem: along some sequence of margins $k_n\uparrow\kc$ there are order parameters
whose mass $\lambda_\gamma(0)$ is small compared with the volume cost
$\log(1/(\kc-k_n))$ of the cap.

\begin{proposition}\label{I:obs-optimizer}
Assume that $\kappa_N\to\kc$ in probability, and let $\psi$ be a test function.
Suppose that there are margins $k_n<\kc$ with $k_n\to\kc$ and order parameters
$\gamma_n\in\cU$ such that
\begin{equation}\label{I:gap:deterministic-condition}
 \lambda_{\gamma_n}(0)\Bigl(1+\bigl[\cP_{k_n}(\gamma_n)\bigr]_++\log\frac1{\kc-k_n}\Bigr)
 \longrightarrow0 .
\end{equation}
Then $g_n=\alpha\E\psi(X^{\gamma_n,k_n}_1-k_n)$ converges to a limit $g(\psi)$, and
for every $\eps>0$ there is $\rho>0$ such that
\begin{equation}\label{I:gap:optimizer-conclusion}
 \Prob\Bigl\{\sup_{\sigma\in S_N:\ m_N(\sigma)\ge\kc-\rho}
 \bigl|\Psi_N(\sigma,m_N(\sigma))-g(\psi)\bigr|\le\eps\Bigr\}\longrightarrow1 .
\end{equation}
In particular, since $m_N(\sigma_*)=\kappa_N$ for every maximizer $\sigma_*$ of
$m_N$ and $\Prob\{\kappa_N\ge\kc-\rho\}\to1$, the conclusion applies
simultaneously to all maximizers.
\end{proposition}

\begin{proof}
Let $\psi$ be $L$-Lipschitz with $L>0$ (a Lipschitz function is $L$-Lipschitz for
every large $L$), and write $\lambda_n=\lambda_{\gamma_n}(0)>0$. Discarding finitely
many $n$, we assume $\kc-k_n\le1$, and we put $\eta_n=(\kc-k_n)/2\le\frac12$, so
that $k_n+\eta_n=\kc-\eta_n$. Let $N_0$ and $C_1$ be the constants of
\Cref{I:obs-cap} for the interval $I=[\kc-1,\kc]$, let $C_\psi$ be as in
\eqref{I:obs-cap-source}, and put
\[
 \ell_n=1+\Bigl[\cP_{k_n}(\gamma_n)+\log\frac1{\eta_n}+C_1\Bigr]_+,
 \qquad
 \omega_n=L(2\alpha\lambda_n\ell_n)^{1/2}+(C_\psi+2\bar\alpha L)\eta_n .
\]
We divide the proof into four steps.

\proofstep{1}{Trapping at the margin $\kc-\eta_n$.} Fix $n$ and
$\eps>0$, and put $\beta_n=(2\ell_n/(\alpha L^2\lambda_n))^{1/2}$, so that
\[
 \frac{\ell_n}{\beta_n}+\frac{\alpha L^2\beta_n}2\,\lambda_n=L(2\alpha\lambda_n\ell_n)^{1/2}.
\]
Consider the event on which $\Omega_N$ holds and the conclusion of
\Cref{I:gap:master} holds for the margin $k_n$, the order parameter $\gamma_n$, the
source strength $\beta_n$, and this $\eps$. Its probability tends to one. On this
event, for $N\ge N_0$, let $\sigma_0\in S_N(\kc-\eta_n)$, and let $T$ be the set of
\Cref{I:obs-cap} for the margin $k=\kc-\eta_n\in I$ and $\eta=\eta_n$. Then
$T\subseteq S_N(k-\eta_n)=S_N(k_n)$ and $-N^{-1}\log\mu_N(T)\le\log(1/\eta_n)+C_1$,
so that $\cP_{k_n}(\gamma_n)-N^{-1}\log\mu_N(T)\le\ell_n$. Averaging
\eqref{I:obs-cap-source} over $T$ gives
$\abs{\langle\Psi_N(\sigma,k_n)\rangle_T-\Psi_N(\sigma_0,\kc-\eta_n)}\le C_\psi\eta_n$.
Therefore \eqref{I:gap:master-eq} gives
\[
 \sup_{\sigma_0\in S_N(\kc-\eta_n)}\abs{\Psi_N(\sigma_0,\kc-\eta_n)-g_n}
 \le L(2\alpha\lambda_n\ell_n)^{1/2}+C_\psi\eta_n+\eps .
\]

\proofstep{2}{Changing the reference margin.} Since $\psi$ is
$L$-Lipschitz,
$\abs{\Psi_N(\sigma,r)-\Psi_N(\sigma,r')}\le\alpha_NL\abs{r-r'}\le\bar\alpha L\abs{r-r'}$.
With probability tending to one, $\kappa_N\le\kc+\eta_n$. Let $\sigma$ satisfy
$m_N(\sigma)\ge\kc-\eta_n$. Then $\sigma\in S_N(\kc-\eta_n)$ and
$0\le m_N(\sigma)-(\kc-\eta_n)\le\kappa_N-\kc+\eta_n\le2\eta_n$. Together with
Step~1 this shows that, with probability tending to one,
\begin{equation}\label{I:gap:trap}
 \sup_{\sigma\in S_N:\ m_N(\sigma)\ge\kc-\eta_n}
 \abs{\Psi_N(\sigma,m_N(\sigma))-g_n}\le\omega_n+\eps .
\end{equation}

\proofstep{3}{The errors vanish.} Since
$\log(1/\eta_n)=\log2+\log(1/(\kc-k_n))$, $\log(1/(\kc-k_n))\ge0$, and $C_1\ge0$,
\[
 \ell_n\le(2+\log2+C_1)\Bigl(1+\bigl[\cP_{k_n}(\gamma_n)\bigr]_++\log\frac1{\kc-k_n}\Bigr).
\]
Hence $\lambda_n\ell_n\to0$ by \eqref{I:gap:deterministic-condition}. Since also
$\eta_n\to0$, we have $\omega_n\to0$.

\proofstep{4}{The centers converge.} Fix $n$ and $n'$. With
probability tending to one, $\kappa_N\ge\kc-\min\{\eta_n,\eta_{n'}\}$, and then every
maximizer $\sigma_*$ of $m_N$ lies in both sets in \eqref{I:gap:trap}, for $n$ and for
$n'$. For large $N$ the three events intersect, which gives
$\abs{g_n-g_{n'}}\le\omega_n+\omega_{n'}+2\eps$. Since $\eps$ is arbitrary,
$\abs{g_n-g_{n'}}\le\omega_n+\omega_{n'}$, and $\omega_n\to0$. Thus $(g_n)$ is a Cauchy
sequence. Let $g(\psi)$ be its limit. Then $\abs{g_n-g(\psi)}\le\omega_n$.

Given $\eps>0$, choose $n$ with $2\omega_n\le\eps/2$ and put $\rho=\eta_n$. By
\eqref{I:gap:trap} with $\eps/2$ in place of $\eps$, with probability tending to one,
$\abs{\Psi_N(\sigma,m_N(\sigma))-g(\psi)}\le\omega_n+\eps/2+\abs{g_n-g(\psi)}\le\eps$ for
all $\sigma$ with $m_N(\sigma)\ge\kc-\rho$. This proves \eqref{I:gap:optimizer-conclusion}.
\end{proof}

\section{Gaps of nearly optimal configurations}\label{I:gap:proof-gaps}

We first identify the limits of gap averages of near-maximizers, one test
function at a time, by applying \Cref{I:obs-optimizer} to minimizers. The collapse
of minimizers, \Cref{I:fun:collapse-prop}, supplies its hypothesis. The measure
$\nu_\alpha$ is then obtained by tightness, which we derive from the operator
norm bound \eqref{I:gap:opnorm} at maximizers. Finally, \Cref{I:gap:contacts} gives the
contacts and the small positive gaps at maximizers.

\begin{proof}[Proof of \Cref{I:thm:gaps}]
Let $\alpha>2$. By \Cref{I:thm:capacity}, $\kc<0$ and $\kappa_N\to\kc$ in probability.
We divide the proof into six steps.

\proofstep{1}{Identification along one sequence.} Fix a test
function $\psi$ and margins $k_n<\kc$ with $k_n\to\kc$. By \Cref{I:fun:critical},
$\cP_*(k_n)>-\infty$, and by \Cref{I:fun:existence} there are minimizers $\gamma_n$ of
$\cP_{k_n}$; fix any. By
\eqref{I:hw:test}, $\cP_{k_n}(\gamma_n)=\cP_*(k_n)\le\alpha\log\Phi(-k_n)<0$, so that
$[\cP_{k_n}(\gamma_n)]_+=0$. By \Cref{I:fun:collapse-prop}, applied with
$\eta=\kc-k_n$, there are $C$ and $\eta_0$, depending only on $\alpha$, such that
$\lambda_{\gamma_n}(0)\le C(\kc-k_n)^{1/(2+2\alpha)}$ as soon as $\kc-k_n\le\eta_0$
(the second bound in \eqref{I:hw:collapserates}).
Since $x^{1/(2+2\alpha)}(1+\log(1/x))\to0$ as $x\downarrow0$, the condition
\eqref{I:gap:deterministic-condition} holds. \Cref{I:obs-optimizer} shows that
$\alpha\E\psi(X^{\gamma_n,k_n}_1-k_n)$ converges to a limit $g(\psi)$, and that for
every $\eps>0$ there is $\rho>0$ with
\begin{equation}\label{I:gap:uniform}
 \Prob\Bigl\{\sup_{\sigma\in S_N:\ m_N(\sigma)\ge\kc-\rho}
 \bigl|\Psi_N(\sigma,m_N(\sigma))-g(\psi)\bigr|\le\eps\Bigr\}\longrightarrow1 .
\end{equation}
Given two sequences of margins and minimizers, the sequence obtained by
interleaving them is again of this form, so the two limits coincide. Thus
$g(\psi)$ depends only on $\psi$ and $\alpha$.

\proofstep{2}{Mean gap at maximizers.} Maximizers of $m_N$ exist
by compactness, and $m_N(\sigma_*)=\kappa_N$. For $\sigma\in S_N$, by
\eqref{I:gap:opnorm},
\[
 \int x\,\nu_{N,\sigma}(\dd x)=\frac1N\sum_a\bigl(b_a\cdot\sigma-m_N(\sigma)\bigr)
 \le\sqrt{\alpha_N}\,C_{\mathrm{op}}+\alpha_N\abs{m_N(\sigma)}
\]
on $\Omega_N$. Put $C_2=\sqrt{2\alpha}\,C_{\mathrm{op}}+2\alpha(\abs\kc+1)$. With
probability tending to one, $\Omega_N$ holds and $\abs{\kappa_N}\le\abs\kc+1$. Then,
for $N$ so large that $\alpha_N\le2\alpha$, every maximizer satisfies
$\int x\,\nu_{N,\sigma_*}(\dd x)\le C_2$, and hence
\begin{equation}\label{I:gap:tail-max}
 \nu_{N,\sigma_*}((t,\infty))\le\frac{C_2}t\qquad(t>0).
\end{equation}

\proofstep{3}{The measure $\nu_\alpha$; parts (i) and (iii).} Let
$k_n$ and $\gamma_n$ be as in Step~1, and let
$\pi_n=\alpha\Law(X^{\gamma_n,k_n}_1-k_n)$, a measure on $[0,\infty)$ of mass
$\alpha$. For $t>0$ let $\chi_t(x)=\min\{1,(x-t)_+\}$, a bounded Lipschitz function
with $\1_{[t+1,\infty)}\le\chi_t\le\1_{(t,\infty)}$. We first show that
$g(\chi_t)\le C_2/t$. Given $\eps>0$, let $\rho$ be as in \eqref{I:gap:uniform} for
$\chi_t$. With probability tending to one, $\kappa_N\ge\kc-\rho$, the event in
\eqref{I:gap:uniform} holds, and the conclusion of Step~2 holds. For large $N$ these
events intersect, and for a maximizer $\sigma_*$ they give
\[
 g(\chi_t)\le\int\chi_t\dd\nu_{N,\sigma_*}+\eps\le\nu_{N,\sigma_*}((t,\infty))+\eps
 \le\frac{C_2}t+\eps .
\]
Hence $g(\chi_t)\le C_2/t$, and
\[
 \limsup_{n\to\infty}\pi_n([t+1,\infty))\le\lim_{n\to\infty}\int\chi_t\dd\pi_n
 =g(\chi_t)\le\frac{C_2}t .
\]
For every $\eps>0$, choose $t$ so that $C_2/t<\eps/2$. The tail masses above
$t+1$ are then less than $\eps$ for all sufficiently large $n$. Enlarging the
compact interval to control the finitely many remaining measures proves that
$(\pi_n)$ is tight. Apply Prokhorov's theorem \cite{Prokhorov1956} to the
probability measures $\pi_n/\alpha$ on the Polish space $[0,\infty)$ and rescale.
Every subsequence has a further subsequence converging weakly to a measure
$\pi$ of mass $\alpha$, and by Step~1, $\int\psi\dd\pi=g(\psi)$ for every test
function $\psi$.
Bounded Lipschitz functions determine a finite measure on $[0,\infty)$, as shown in
the proof of \Cref{I:thm:gibbs-gaps}, so $\pi$ depends neither on the subsequence nor
on the sequence $(k_n,\gamma_n)$. We call it
$\nu_\alpha$. Then $\nu_\alpha([0,\infty))=\alpha$ and $\int\psi\dd\nu_\alpha=g(\psi)$
for every test function $\psi$. Along every such sequence, every subsequence of
$(\pi_n)$ has a further subsequence converging weakly to $\nu_\alpha$, and hence
$\pi_n\to\nu_\alpha$ weakly. This proves (iii). Since
$\int\psi\dd\nu_{N,\sigma}=\Psi_N(\sigma,m_N(\sigma))$, \eqref{I:gap:uniform} is (i).

\proofstep{4}{Weak convergence at maximizers.} Let $\psi$ be a
bounded continuous function on $[0,\infty)$, and let $0<\eps\le1$. Choose $t\ge1$
with $C_2/t\le\eps$ and $\nu_\alpha((t,\infty))\le\eps$, and let
$\chi(x)=\min\{1,(t+1-x)_+\}$. The function $\psi\chi$ is continuous and vanishes on
$[t+1,\infty)$, hence uniformly continuous. Its piecewise linear interpolation on
a sufficiently fine uniform grid of $[0,t+1]$, extended by zero, is a bounded
Lipschitz function $\psi'$ with $\sup\abs{\psi\chi-\psi'}\le\eps$. Since
$\abs{\psi(1-\chi)}\le\norm\psi_\infty\1_{(t,\infty)}$, every maximizer satisfies
\begin{align*}
 \Bigl|\int\psi\dd\nu_{N,\sigma_*}-\int\psi\dd\nu_\alpha\Bigr|
 &\le\Bigl|\int\psi'\dd\nu_{N,\sigma_*}-\int\psi'\dd\nu_\alpha\Bigr|
 +\eps(\alpha_N+\alpha)\\
 &\qquad+\norm\psi_\infty\bigl(\nu_{N,\sigma_*}((t,\infty))+\nu_\alpha((t,\infty))\bigr).
\end{align*}
By part (i), applied to $\psi'$, and since $\kappa_N\to\kc$, the first term on the
right is at most $\eps$ for all maximizers with probability tending to one. By
\eqref{I:gap:tail-max} and the choice of $t$, for $N$ so large that $\alpha_N\le\alpha+1$
the remaining terms are at most $(2\alpha+1)\eps+2\norm\psi_\infty\eps$ with probability
tending to one. Hence, for every bounded continuous $\psi$,
$\sup_{\sigma_*}\abs{\int\psi\dd\nu_{N,\sigma_*}-\int\psi\dd\nu_\alpha}\to0$ in probability,
the supremum being over all maximizers. This is the weak convergence in (ii).

\proofstep{5}{Contacts and the atom at zero.} By
\Cref{I:gap:contacts}(i) and (ii), for every $c<(\alpha-2)^2/(2\alpha)$ and all
sufficiently large $N$, with probability at least $1-\e^{-cN}$ every maximizer has
exactly $N$ contacts. This is the first assertion of (ii). On this event
$\nu_{N,\sigma_*}(\{0\})=1$ for every maximizer. Let $\eps>0$, and
choose $t\in(0,\sqrt{2\pi})$ so small that $\alpha\log3/\log(\sqrt{2\pi}/t)<\eps$. By
\Cref{I:gap:contacts}(iii), with probability tending to one every maximizer also
satisfies $\nu_{N,\sigma_*}((0,t])<\eps$, and hence $\nu_{N,\sigma_*}([0,t])<1+\eps$.

For $h>0$ let $\psi_h(x)=(1-x/h)_+$, a test function with
$\1_{\{0\}}\le\psi_h\le\1_{[0,h)}$. With probability tending to one,
$\int\psi_h\dd\nu_{N,\sigma_*}\ge\nu_{N,\sigma_*}(\{0\})=1$ and
$\int\psi_t\dd\nu_{N,\sigma_*}\le\nu_{N,\sigma_*}([0,t])<1+\eps$. By part (i) at
maximizers, $\int\psi_h\dd\nu_{N,\sigma_*}\to\int\psi_h\dd\nu_\alpha$ in probability for
every $h>0$. Hence $\int\psi_h\dd\nu_\alpha\ge1$ for every $h>0$, and letting
$h\downarrow0$ gives $\nu_\alpha(\{0\})\ge1$ by dominated convergence. Also
$\nu_\alpha(\{0\})\le\int\psi_t\dd\nu_\alpha\le1+\eps$ for every $\eps>0$. Therefore
$\nu_\alpha(\{0\})=1$.

\proofstep{6}{Small positive gaps.} Let $t>0$ be a continuity
point of $\nu_\alpha$. For $0<h<t$ let $\psi^+$ equal one on $[0,t]$, zero on
$[t+h,\infty)$ and be linear in between, and let $\psi^-$ equal one on $[0,t-h]$,
zero on $[t,\infty)$ and be linear in between. Then
$\int\psi^-\dd\nu_{N,\sigma_*}\le\nu_{N,\sigma_*}([0,t])\le\int\psi^+\dd\nu_{N,\sigma_*}$.
The outer integrals converge in probability to $\int\psi^\pm\dd\nu_\alpha$ by part
(i), and both of these tend to $\nu_\alpha([0,t])$ as $h\downarrow0$ because
$\nu_\alpha(\{t\})=0$. So $\nu_{N,\sigma_*}([0,t])\to\nu_\alpha([0,t])$ in
probability, uniformly over maximizers. With probability tending to one
$\nu_{N,\sigma_*}(\{0\})=1$, and therefore
\begin{equation}\label{I:gap:count-limit}
 \frac1N\#\{a\le M:0<b_a\cdot\sigma_*-\kappa_N\le t\}
 =\nu_{N,\sigma_*}([0,t])-1\longrightarrow\nu_\alpha([0,t])-\nu_\alpha(\{0\})
 =\nu_\alpha((0,t])
\end{equation}
in probability. Together with Steps~4 and~5 this proves (ii).

It remains to prove \eqref{I:gap:small-gaps}. For $0<t<\sqrt{2\pi}$ put
$\delta(t)=\alpha\log3/\log(\sqrt{2\pi}/t)$, a continuous function of $t$. Let
$t_1\in(0,\sqrt{2\pi})$ and $\eps>\delta(t_1)$, and let $t'\le t_1$ be a continuity point
of $\nu_\alpha$. By \Cref{I:gap:contacts}(iii) with $t_1$ in place of $t$, with
probability tending to one every maximizer satisfies
\[
 \frac1N\#\{a\le M:0<b_a\cdot\sigma_*-\kappa_N\le t'\}
 \le\frac1N\#\{a\le M:0<b_a\cdot\sigma_*-\kappa_N\le t_1\}<\eps .
\]
By \eqref{I:gap:count-limit} at $t'$, this gives $\nu_\alpha((0,t'])\le\eps$. Since this holds for every
$\eps>\delta(t_1)$, letting $\eps\downarrow\delta(t_1)$ gives
$\nu_\alpha((0,t'])\le\delta(t_1)$. The continuity points of $\nu_\alpha$ are dense,
because $\nu_\alpha$ has at most countably many atoms, so
$\nu_\alpha((0,t_1))\le\delta(t_1)$ by continuity of measures along increasing unions.
For $0<t<\sqrt{2\pi}$, letting $t_1\downarrow t$ gives
$\nu_\alpha((0,t])=\lim_{t_1\downarrow t}\nu_\alpha((0,t_1))\le\delta(t)$, by continuity
of $\delta$. This proves \eqref{I:gap:small-gaps}.
\end{proof}

The bound \eqref{I:gap:small-gaps} tends to zero only logarithmically as $t\downarrow0$.
It comes from the union bound over sets of $N$ rows in
\Cref{I:gap:contacts}(iii). The limiting measure $\nu_\alpha$ is
identified only through the Parisi minimizers in part (iii), and its behavior
near zero is not determined by our arguments. Franz and Parisi
\cite{FranzParisi2016} and Franz, Parisi, Sevelev, Urbani, and Zamponi
\cite[(75) and~(106)]{FPSUZ2017} predicted that, at jamming with $\kappa<0$,
the gap distribution consists of an atom carrying the contacts and a density
that diverges like $h^{-0.41269\ldots}$ as $h\downarrow0$. This is the exponent
predicted for hard spheres in infinite dimension \cite{CKPUZ2014JSM}.
\Cref{I:thm:gaps} gives the atom, and the power law remains open.

\begin{partabstract}
We study the Parisi variational problem of the negative spherical perceptron, a mean-field model of jamming, at constraint densities $\alpha=2+e$ with $e>0$ small. We prove that replica symmetry is lost exactly at the de Almeida--Thouless margin, through a continuous transition to full replica symmetry breaking: in a window of width of order $e^2$ ending at this margin the replica-symmetric order parameter is the unique minimizer, and in a window of the same width beyond it every minimizer has a Parisi measure supported on one interval, with density of order $e^{-2}$ and atoms at both endpoints. In the second window the no-overlap-gap hypothesis of El Alaoui and Sellke holds. The de Almeida--Thouless margin lies $\theta_{\mathrm d}e^2(1+o(1))$ below Gardner's prediction $\kRS$ for the capacity, for an explicit $\theta_{\mathrm d}>0$, and $\kRS$ exceeds the critical margin of the functional by exact order $e^3$. With the identification of the capacity in Part~I, Gardner's formula therefore overestimates the capacity by exact order $(\alpha-2)^3$. The proof rests on a compactness theorem for minimizers and on a universal flat limit. In the compactness theorem, a balance law implied by the optimality conditions bounds the depth of the support. A jamming identity for the functional and a bound on the jump at the top of the support give the remaining bounds.
\end{partabstract}
\part{Full replica symmetry breaking in the negative spherical perceptron}

\chapter{Introduction}\label{II:sec:intro}

Let $N\ge1$, and let $\mu_N$ be the uniform probability measure on the sphere $S_N=\{\sigma\in\R^N:\norm\sigma^2=N\}$. Fix a constraint density $\alpha>0$ and a margin $\kappa\in\R$, let $M=M_N$ be integers with $M/N\to\alpha$, and let $g_1,\dots,g_M$ be independent standard Gaussian vectors in $\R^N$. The spherical perceptron asks for points of the sphere that satisfy the $M$ random linear constraints
\begin{equation}\label{II:eq:constraints}
 \frac{g_a\cdot\sigma}{\sqrt N}\ge\kappa,\qquad a=1,\dots,M.
\end{equation}
Let $S_N(\kappa)$ be the set of $\sigma\in S_N$ that satisfy \eqref{II:eq:constraints}, let $V_N(\kappa)=\mu_N(S_N(\kappa))$ be its volume, and let $\kappa_N=\max_{\sigma\in S_N}\min_a g_a\cdot\sigma/\sqrt N$ be the largest achievable margin. The basic questions are the exponential rate $N^{-1}\log V_N(\kappa)$, called the free energy, and the limit of $\kappa_N$, called the capacity. For $\kappa\ge0$ each constraint confines $\sigma$ to a spherical cap, and the feasible set is an intersection of geodesically convex sets. For $\kappa<0$ each constraint removes a spherical cap, and the feasible set need be neither convex nor connected. Franz and Parisi proposed this negative spherical perceptron as the simplest mean-field model of jamming \cite{FranzParisi2016}: its capacity is a satisfiability (SAT--UNSAT) transition, whose critical behavior was argued to be that of the jamming of hard spheres \cite{FPSUZ2017}.

Gardner and Derrida computed the free energy by the replica method, under the replica-symmetric ansatz \cite{Gardner1988,GardnerDerrida1988}. Their formula predicts the capacity $\kRS(\alpha)$, the solution of
\[
 \alpha\,\E(\kRS-G)_+^2=1 ,
\]
where $G$ is a standard Gaussian variable; $\kRS(\alpha)$ is negative exactly when $\alpha>2$. For $\kappa\ge0$ the replica-symmetric formula was proved by Shcherbina and Tirozzi \cite{ShcherbinaTirozzi2003} and by Talagrand \cite[Chapter~8]{TalagrandVolII}; for this and other rigorous work on perceptrons see Part~I, \Cref{I:sec:intro}. For $\kappa<0$ the physical picture is richer \cite{FranzParisi2016,FPSUZ2017}. At small constraint densities the replica-symmetric solution is predicted to be correct. As the constraints become more demanding, it loses stability on a de Almeida--Thouless line \cite{AlmeidaThouless1978}, inside the satisfiable phase. For margins between $\kappa_{\rm 1RSB}\approx-2.05$ and zero \cite{FranzParisi2016}, this instability is predicted to be a continuous transition to full replica symmetry breaking in the sense of Parisi \cite{Parisi1979,Parisi1980Sequence}. In this phase the order parameter, a probability measure that describes the overlaps of typical solutions, has an interval in its support. The jamming line then lies inside the broken phase, and Gardner's formula for the capacity should be an upper bound that is not exact. Annesi, Malatesta, and Zamponi computed the satisfiability threshold numerically from the full replica-symmetry-breaking equations, and located the region of the phase diagram in which the overlap distribution of typical solutions has connected support \cite{AnnesiMalatestaZamponi2025}.

Rigorous results for negative margins have been partial. Stojnic proved, using Gordon's comparison inequality \cite{GordonY1985}, that Gardner's prediction $\kRS$ bounds the capacity from above for every margin \cite{Stojnic2013Gardner}. The upper bound of Montanari, Zhong, and Zhou \cite[Theorem~4.2]{MontanariZhongZhou2024} shows that Gardner's formula overestimates the capacity when the margin is sufficiently negative, that is, when $\alpha$ is large. Near $\alpha=2$, where $\kRS(\alpha)$ is close to zero, these bounds do not quantify the separation.

El Alaoui and Sellke stated the Parisi variational problem for this model in the form studied below, and conjectured, following \cite{FPSUZ2017}, that it gives the free energy and the capacity \cite[Conjecture~1]{ElAlaouiSellke2022}. In their terms, the model has no overlap gap if some minimizer has a Parisi measure supported on an interval on which its distribution function is strictly increasing \cite[Definition~2]{ElAlaouiSellke2022}. Under this hypothesis they constructed an efficient algorithm that, given oracle access to such a minimizer, produces vectors of norm close to $\sqrt{QN}$ with a small vector of constraint violations, where $Q$ is the top of the support of that minimizer \cite[Theorem~1]{ElAlaouiSellke2022}; they expect these vectors to approximate barycenters of pure states. They left open whether the hypothesis holds for any parameters. In Part~I we prove a Parisi formula for this model (Part~I, \Cref{I:thm:parisi}), and we deduce that, for $\alpha>2$, the free energy converges to the infimum of the Parisi functional below its critical margin and $\kappa_N$ converges to this critical margin (Part~I, \Cref{I:thm:capacity}). This part studies the variational problem itself.

The structure of Parisi minimizers has been determined rigorously for spin glasses of Sherrington--Kirkpatrick (SK) type. Following Guerra's interpolation bound \cite{Guerra2003}, Talagrand proved the Parisi formula for the SK model and mixed even $p$-spin models \cite{Talagrand2006}, and Panchenko extended it to general mixtures \cite{Panchenko2014Parisi,PanchenkoBook}. For spherical models with even interactions, Talagrand proved the Crisanti--Sommers formula \cite{Talagrand2006Spherical} (see \cite{CrisantiSommers1992} for the formula), and W.-K.\ Chen proved it for general mixtures \cite{Chen2013}. Auffinger and W.-K.\ Chen proved that the Parisi functional is strictly convex, so that its minimizer is unique \cite{AuffingerChen2015Uniqueness}, and Jagannath and Tobasco gave another proof \cite[Theorem~2]{JagannathTobasco2016}. Auffinger and W.-K.\ Chen also established structural properties of Parisi measures \cite{AuffingerChenProperties}; see also \cite{TalagrandParisiMeasures}. Jagannath and Tobasco recast the Parisi functional through stochastic dynamic programming, which gives the well-posedness of the Parisi equation and its control representation \cite{JagannathTobasco2016}, and they derived first-variation criteria for its minimizer \cite{JagannathTobasco2017}. W.-K.\ Chen developed variational representations and optimality conditions \cite{Chen2017Variational}. By strict convexity, an order parameter that satisfies these first-order conditions is the Parisi measure. Toninelli proved that the replica-symmetric formula fails below the de Almeida--Thouless line of the SK model \cite{Toninelli2002}. Jagannath and Tobasco proved that every replica-symmetric Parisi measure of a mixed $p$-spin model satisfies the de Almeida--Thouless condition, and that replica symmetry holds up to the de Almeida--Thouless line in parts of the phase diagram \cite[Theorems~1.8, 1.9, and~1.13]{JagannathTobasco2017}. W.-K.\ Chen proved that the de Almeida--Thouless line is the exact transition line for the SK model with a centered Gaussian external field \cite{ChenAT2021}, and Lopatto proved that replica symmetry holds up to the de Almeida--Thouless line for the SK model with a uniform external field $h>0$ \cite{LopattoAT}.

The support of the Parisi measure has since been determined in several regimes. Auffinger, W.-K.\ Chen, and Zeng proved that the zero-temperature Parisi measure of mixed $p$-spin models has infinitely many points in its support \cite{AuffingerChenZeng2020}. Zhou proved full replica symmetry breaking for the SK model at zero external field and inverse temperatures slightly above the critical value (one in the usual SK normalization) \cite{ZhouFRSB}. There the Parisi measure is supported on an interval, with a smooth density below its endpoint and an atom at the endpoint. A recent preprint extends this description to every inverse temperature above one \cite{LopattoFRSB}, and a recent preprint by H.-B.\ Chen shows that at zero temperature the SK order parameter has full support on $[0,1)$ \cite{Chen2026ZeroTempFRSB}. Another recent preprint constructs mixed even $p$-spin Ising models whose Parisi measures have exactly $k$ steps of replica symmetry breaking, for every $k$, together with transitions from $r$ to $r+1$ steps \cite{AronowLopattoDepth}. These structural results rely on the strict convexity of the Parisi functional and on the resulting characterization of the unique Parisi measure by its first-order conditions.

The perceptron differs from these models in three ways. First, the terminal datum of its Parisi equation, \eqref{II:eq:intro-pde} below, is the logarithm of a Gaussian probability, and it becomes singular as the top of the support of the Parisi measure approaches one. This hard wall must be kept at a distance from every minimizer. Second, the functional is not known to be convex. Its first-order conditions are necessary for minimality but are not known to be sufficient, and minimizers are not known to be unique. A candidate that satisfies the first-order conditions therefore cannot be certified as a minimizer, and every minimizer has to be described. Third, the transition studied here takes place in a singular limit with several scales. For $\alpha=2+e$ the relevant margins lie within $O(e^2)$ of $\kRS$, the relevant overlaps lie within $O(e^2)$ of one, and the Parisi measure has a density of order $e^{-2}$. The scaling limit is itself a nontrivial variational problem, and the order parameter must be controlled both near the top of its support and far below it.

To our knowledge, full replica symmetry breaking has not been established for any perceptron model. Our contribution is to determine the minimizers near the de Almeida--Thouless line for constraint densities slightly above two. Let $\alpha=2+e$ with $e>0$ small. We prove that the replica-symmetric order parameter is the unique minimizer at the de Almeida--Thouless margin $\kd$ and in a window of width of order $e^2$ below it. In a window of the same width above $\kd$, every minimizer has a Parisi measure supported on a single interval $[q_0,Q]$, with a density of order $e^{-2}$ on $(q_0,Q)$ and atoms at both endpoints (\Cref{II:thm:main}). Thus replica symmetry is lost exactly at the de Almeida--Thouless line, through a continuous transition that passes directly to full replica symmetry breaking, as predicted in \cite{FranzParisi2016,FPSUZ2017}. We also locate the three thresholds. The critical margin $\kc$ of the functional satisfies $\kd<\kc<\kRS$, the distance $\kRS-\kd$ is $\thd e^2+O(e^3\log(1/e))$ for an explicit $\thd>0$, and $\kRS-\kc$ is of exact order $e^3$ (\Cref{II:thm:thresholds}). Combined with the capacity theorem of Part~I, the last statement shows that Gardner's formula overestimates the capacity by an amount of exact order $(\alpha-2)^3$ (Part~I, \Cref{I:cor:thresholds}).

The main step is a compactness theorem (\Cref{II:thm:compact}). In variables adapted to the scale $e^2$, it places the order parameter of every minimizer, at all margins $\kRS-\theta e^2$ with $\theta$ in a fixed compact subset of $(0,\infty)$, in one compact class. The obstruction is a thin tail of the support at large depth, which costs little in the value of the functional. We exclude it with a balance law, obtained by integrating the first-order conditions against an integrating factor. On the compact class the functional has a universal limit, the flat functional, whose unique minimizer at the crossing is replica symmetric (\Cref{II:thm:flat}). A local analysis of the first-order conditions near the crossing then gives \Cref{II:thm:main}.

\section{The Parisi variational problem}\label{II:sec:intro-problem}

An \emph{order parameter} is a right-continuous nondecreasing function $\gamma\colon[0,1]\to[0,1]$ with $\gamma=1$ on a neighborhood of one. We write $\cU$ for the set of order parameters and $\mu_\gamma$ for the probability measure on $[0,1]$ with distribution function $\gamma$, called the \emph{Parisi measure} of $\gamma$. For $\gamma\in\cU$ put
\[
\begin{gathered}
 Q=\inf\{q:\gamma(q)=1\}<1,\qquad \delta=1-Q,\\
 \lambda_\gamma(q)=\int_q^1\gamma(t)\dd t,\qquad q_0=\min\supp\mu_\gamma .
\end{gathered}
\]
Thus $\supp\mu_\gamma\subset[q_0,Q]$ and $q_0,Q\in\supp\mu_\gamma$. We call $\lambda_\gamma(0)$ the \emph{mass} of $\gamma$, and we call $\gamma$ \emph{replica symmetric} if $\mu_\gamma$ is a point mass, that is, if $\gamma=\1_{[q,1]}$ for some $q\in[0,1)$.

Let $\phi$ and $\Phi$ be the standard Gaussian density and distribution function, and put $\phi_0=\phi(0)=(2\pi)^{-1/2}$. Fix $\alpha>0$ and $\kappa\in\R$. For $\gamma\in\cU$ let $u=u_\gamma(\cdot,\cdot\,;\kappa)$ solve the Parisi equation
\begin{equation}\label{II:eq:intro-pde}
 \partial_qu=-\frac12\bigl(\partial_{xx}u+\gamma(q)(\partial_xu)^2\bigr)\quad\text{on }[0,Q)\times\R,\qquad
 u(Q,x)=\log\Phi\Bigl(\frac{x-\kappa}{\sqrt\delta}\Bigr).
\end{equation}
On an interval where $\gamma$ is constant the equation is solved by a Cole--Hopf transformation \cite{Hopf1950,Cole1951}, and for general $\gamma$ the solution is the limit of the solutions for step order parameters (\Cref{II:sec:functional}). This construction goes back to Parisi \cite{Parisi1980Sequence}, the equation \eqref{II:eq:intro-pde} to Duplantier \cite{Duplantier1981}, and the passage to general $\gamma$ uses Lipschitz continuity in the order parameter, due to Guerra \cite{Guerra2001}; see also \cite[Lemma~14 and Remark~15]{JagannathTobasco2016}. For this terminal datum, El Alaoui and Sellke constructed the solution in the same way and proved its regularity \cite[Section~4]{ElAlaouiSellke2022}. The terminal datum is $\log\Prob(x+\sqrt\delta\,G\ge\kappa)$. It is the hard-wall form of the constraint \eqref{II:eq:constraints}, smoothed by the Gaussian fluctuations of the overlaps above $Q$. The \emph{Parisi functional} and its infimum are
\begin{equation}\label{II:eq:intro-functional}
 \cP_\kappa(\gamma)=\alpha\,u_\gamma(0,0;\kappa)+\frac12\int_0^Q\frac{\dd q}{\lambda_\gamma(q)}+\frac12\log\delta,\qquad
 \cP_*(\kappa)=\inf_{\gamma\in\cU}\cP_\kappa(\gamma).
\end{equation}
The last two terms of $\cP_\kappa$ form the Crisanti--Sommers entropy of spherical spin glasses \cite{CrisantiSommers1992,Talagrand2006Spherical,Chen2013}. For the replica-symmetric order parameters the functional is explicit:
\begin{equation}\label{II:eq:intro-rs}
 \PRS_\kappa(q):=\cP_\kappa(\1_{[q,1]})=\alpha\E\log\Phi\Bigl(\frac{\sqrt q\,G-\kappa}{\sqrt{1-q}}\Bigr)+\frac q{2(1-q)}+\frac12\log(1-q)\qquad(0\le q<1).
\end{equation}
This is Gardner's replica-symmetric functional \cite{Gardner1988,GardnerDerrida1988}, and its minimum over $q$ is Gardner's formula for the free energy. The \emph{critical margin} of the functional is
\begin{equation}\label{II:eq:intro-kc}
 \kc(\alpha)=\sup\{\kappa\in\R:\cP_*(\kappa)>-\infty\}.
\end{equation}
By \Cref{II:fun:finite,II:fun:existence,II:fun:critical}, $\kc(\alpha)$ is finite, $\kc(\alpha)\le\kRS(\alpha)$, and $\kc(\alpha)<0$ for $\alpha>2$. For $\kappa<\kc$ the infimum $\cP_*(\kappa)$ is attained, and every minimizer satisfies $1-Q>\e^{2\cP_*(\kappa)}$. Moreover $\cP_*(\kappa)\to-\infty$ as $\kappa\uparrow\kc$.

Every theorem of this part is a deterministic statement about $\cP_\kappa$ and its minimizers. The results of \Cref{II:fun:sec:value,II:fun:sec:thresholds} are proved in Part~I, \Cref{I:sec:hardwall}, and are only stated here. No other proof in this part uses Part~I. The random model enters only through the consequences of Part~I recalled after \Cref{II:thm:thresholds,II:thm:main}. Unlike the Parisi functionals of SK-type models, $\cP_\kappa$ is not known to be convex, and its minimizers are not known to be unique in general. Our theorems therefore describe every minimizer. By a minimizer we always mean a global minimizer of $\cP_\kappa$ over $\cU$.

The first-order conditions for minimizers are expressed through the \emph{Parisi diffusion}
\[
 \dd X_q=\gamma(q)\,\partial_xu(q,X_q)\dd q+\dd B_q,\qquad X_0=0,
\]
where $B$ is a standard Brownian motion, and through the functions
\begin{equation}\label{II:eq:intro-D}
 D(q)=\alpha\E\bigl[\partial_xu(q,X_q)^2\bigr]-\int_0^q\frac{\dd t}{\lambda_\gamma(t)^2},\qquad \cH_\gamma(t)=-\frac12\int_0^tD(q)\dd q .
\end{equation}
The right derivative of $\vartheta\mapsto\cP_\kappa(\gamma+\vartheta(\widetilde\gamma-\gamma))$ at $\vartheta=0$ equals $\int\cH_\gamma\dd\mu_{\widetilde\gamma}-\int\cH_\gamma\dd\mu_\gamma$. Consequently every minimizer $\gamma$ satisfies the obstacle condition $\supp\mu_\gamma\subset\argmin_{[0,1)}\cH_\gamma$ (\Cref{II:prop:kkt}); in particular $D=0$ on $\supp\mu_\gamma$. These conditions are necessary but, in the absence of convexity, not known to be sufficient.

For a replica-symmetric order parameter $\1_{[q,1]}$ the diffusion is a Brownian motion up to the level $q$, and everything is explicit. Let $R=\phi/\Phi$, and let
\[
 V(z)=R(z)\bigl(z+R(z)\bigr)=-\frac{\dd^2}{\dd z^2}\log\Phi(z),
\]
which takes values in $(0,1)$. The derivative of $\PRS_\kappa$ at $q$ is $-\frac12D(q)$, where $D$ is the function \eqref{II:eq:intro-D} of $\1_{[q,1]}$, and one half of the curvature of the obstacle potential at the atom is
\begin{equation}\label{II:eq:intro-replicon}
 \Lambda_{\mathrm R}=\frac12\cH_{\1_{[q,1]}}''(q)=\frac{1-\alpha\E V(Z)^2}{4(1-q)^2},\qquad Z=\frac{\sqrt q\,G-\kappa}{\sqrt{1-q}}
\end{equation}
(\Cref{II:rs:lem-formulas}). This is the replicon eigenvalue of the replica-symmetric solution. The equation $\alpha\E V(Z)^2=1$ is the de Almeida--Thouless condition of the physics analysis of this model \cite[(52)]{FPSUZ2017}; for perceptrons, the stability of the replica-symmetric solution was studied by Gardner and Derrida \cite{GardnerDerrida1988} and by Bouten \cite{Bouten1994}. If $q$ is a critical point of $\PRS_\kappa$ and $\Lambda_{\mathrm R}<0$, then moving a small amount of mass from the atom at $q$ to a nearby level lowers the functional, so $\1_{[q,1]}$ is not a minimizer.

\section{Main results}\label{II:sec:intro-results}

Three margins organize our results: Gardner's prediction $\kRS$, the critical margin $\kc$, and the de Almeida--Thouless margin $\kd$, which we now define. For $0<\alpha<\pi^2/4$ and $\kappa<\kRS(\alpha)$, the function $\PRS_\kappa$ has exactly one critical point $q^*(\kappa)$ in $(0,1)$, which is its unique minimizer on $[0,1)$ (\Cref{II:rs:lem-unique} and \Cref{II:rs:lem-formulas}(c)). Thus $\1_{[q^*(\kappa),1]}$ is the only replica-symmetric order parameter whose atom satisfies $D=0$, and $\PRS_\kappa(q^*(\kappa))=\min_q\PRS_\kappa(q)$ is Gardner's formula for the free energy. Let $\Lambda_{\mathrm R}(\kappa)$ denote the replicon eigenvalue \eqref{II:eq:intro-replicon} at $q=q^*(\kappa)$. For $\alpha=2+e$ with $e>0$ sufficiently small, there is exactly one margin $\kd(\alpha)\in(\kRS-c_2,\kRS)$ with $\Lambda_{\mathrm R}(\kd)=0$, where $c_2>0$ is a numerical constant, and
\[
 \Lambda_{\mathrm R}(\kappa)<0\quad(\kd<\kappa<\kRS),\qquad \Lambda_{\mathrm R}(\kappa)>0\quad(\kRS-c_2\le\kappa<\kd)
\]
(\Cref{II:prop:crossing}). We call $\kd(\alpha)$ the \emph{de Almeida--Thouless margin}, and put $\qd=q^*(\kd)$ and $\gamma_{\mathrm d}=\1_{[\qd,1]}$. On $(\kd,\kRS)$ the replica-symmetric solution is unstable. Finally, put
\[
 c_0=\int_\R V(z)\bigl(1-V(z)\bigr)\dd z\in(0,\infty),\qquad \thd=\frac{(2\pi)^{3/2}}{128\,c_0^2} .
\]

Our first result is the ordering of the three margins near $\alpha=2$.

\begin{theorem}\label{II:thm:thresholds}
There are numerical constants $e_0,c>0$ and $C<\infty$ such that for every $0<e<e_0$ and $\alpha=2+e$,
\begin{equation}\label{II:eq:intro-thresholds}
 \kRS(\alpha)-\kd(\alpha)=\thd e^2+O\bigl(e^3\log(1/e)\bigr),\qquad c\,e^3\le\kRS(\alpha)-\kc(\alpha)\le C\,e^3 .
\end{equation}
In particular $\kd(\alpha)<\kc(\alpha)<\kRS(\alpha)$, and $\kc(\alpha)-\kd(\alpha)=\thd e^2+O\bigl(e^3\log(1/e)\bigr)$.
\end{theorem}

Since $\kRS(2+e)=-e/(8\phi_0)+O(e^2)$ (\Cref{II:lem:krs}), the three margins are of order $e$, and they lie within $O(e^2)$ of each other. On the interval $(\kd,\kc)$, whose length is asymptotic to $\thd e^2$, the replica-symmetric solution is unstable while $\cP_*$ is finite and attained; there no minimizer is replica symmetric (\Cref{II:cor:nonrs}). Gardner's formula overestimates the critical margin of the functional by an amount of exact order $e^3$: it is not exact for any small $e>0$, yet its error is one order smaller than the length of the unstable interval. The expansion of $\kRS-\kd$ is part of \Cref{II:prop:crossing}. The two cubic bounds use a zero-temperature characterization of $\kc$, as the threshold at which a functional $J^k$ with the quadratic terminal penalty $-\frac12(k-x)_+^2$ first takes a negative value (\Cref{II:thm:kJ}). The upper bound on $\kRS-\kc$ comes from an explicit dual certificate for $J^k$: a single function $g\ge k-x$ with $\alpha\E g(G)^2\le1$ and $\alpha\E g'(G)^2\le1$ forces $J^k\ge0$ (\Cref{II:rs:thm-dual,II:thm:ordering}). The lower bound comes from an explicit coefficient, carried by a layer of width of order $e^2$ just below the top, at which $J^k$ is negative for $k=\kRS-ce^3$ (\Cref{II:thm:cubic}). Part~I, \Cref{I:thm:gardner}, proves the same lower bound by evaluating $\cP_\kappa$ directly at an order parameter with two support points near one, whose top layer plays the role of this coefficient. The constants $c$ and $C$ are not matched, and we do not identify the limit of $(\kRS-\kc)/e^3$.

\Cref{II:thm:thresholds} concerns the functional. In Part~I we prove that, for every $\alpha>2$,
\begin{equation}\label{II:eq:intro-capacity}
 \frac1N\log V_N(\kappa)\longrightarrow\cP_*(\kappa)\quad(\kappa<\kc(\alpha)),\qquad
 \kappa_N\longrightarrow\kc(\alpha),
\end{equation}
in probability, and that $\Prob\{N^{-1}\log V_N(\kappa)>-C\}\to0$ for every $\kappa\ge\kc(\alpha)$ and every $C<\infty$ (Part~I, \Cref{I:thm:capacity}). In Part~I this capacity theorem is combined with \Cref{II:thm:thresholds}, \Cref{II:cor:nonrs} and \Cref{II:fun:rates} (Part~I, \Cref{I:cor:thresholds,I:cor:logvolume}). For $\alpha=2+e$ with $e>0$ small enough, the capacity $\kc(\alpha)$ satisfies $c\,e^3\le\kRS(\alpha)-\kc(\alpha)\le C\,e^3$, and Gardner's formula for the free energy fails at every margin in $(\kd,\kRS)$. For every $\alpha>2$, the free energy diverges only logarithmically at the capacity. The limit $N\to\infty$ is taken at fixed $e$, and the bounds describe how this limit behaves as $e\downarrow0$.

Our main theorem describes all minimizers at, below, and above the de Almeida--Thouless margin. Put
\[
 B_V=\int_\R V(z)^2\bigl(1-V(z)\bigr)\dd z,\qquad x_{\mathrm f}=\frac12-\frac{c_0}{4B_V} .
\]
By \Cref{II:frsb:lem-flatconst}, $x_{\mathrm f}=\int_\R V'(z)^2\dd z\big/(2B_V)$ and $0<x_{\mathrm f}<\frac14$.

\begin{theorem}\label{II:thm:main}
There are numerical constants $e_0,c>0$ and $C<\infty$ such that the following holds for every $0<e<e_0$ and $\alpha=2+e$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For every $\kappa\in[\kd-ce^2,\kd]$, the replica-symmetric order parameter $\1_{[q^*(\kappa),1]}$ is the unique minimizer of $\cP_\kappa$. In particular $\gamma_{\mathrm d}=\1_{[\qd,1]}$ is the unique minimizer of $\cP_{\kd}$.
\item For every $\kappa\in(\kd,\kd+ce^2)$, the functional $\cP_\kappa$ has minimizers, and every minimizer $\gamma$ has the following properties.
 \begin{enumerate}[label=\textup{(\alph*)}]
 \item The Parisi measure is supported on one nondegenerate interval: $\supp\mu_\gamma=[q_0,Q]$ with $0<q_0<Q<1$.
 \item The distribution function $\gamma$ is continuously differentiable on $(q_0,Q)$, and
 \[
 \frac c{e^2}\le\gamma'(q)\le\frac C{e^2}\qquad(q_0<q<Q).
 \]
 \item $\mu_\gamma$ has an atom at $q_0$ of mass larger than $\frac12x_{\mathrm f}$ and an atom at $Q$ of mass larger than $\frac14$. As $e\to0$ and $(\kappa-\kd)/e^2\to0$, these masses converge to $x_{\mathrm f}$ and $1-x_{\mathrm f}$, uniformly over minimizers.
 \item $Q-q_0\le C(\kappa-\kd)$, $|t-\qd|\le C(\kappa-\kd)$ for every $t\in\supp\mu_\gamma$, and $\|\gamma-\gamma_{\mathrm d}\|_{L^1}\le C(\kappa-\kd)$.
 \end{enumerate}
\end{enumerate}
\end{theorem}

Part (i) says that the replica-symmetric order parameter is optimal at the de Almeida--Thouless margin and in a window of width $ce^2$ below it. Part (ii) says that immediately beyond this margin every optimal order parameter has full replica symmetry breaking. The support of its Parisi measure is an interval, so no order parameter with finitely many steps of replica symmetry breaking is a minimizer. By (d), the minimizers converge to $\gamma_{\mathrm d}$ as $\kappa\downarrow\kd$. Thus the transition out of replica symmetry is continuous, and it passes directly to full replica symmetry breaking. All constants are numerical, so the two windows have width $ce^2$ uniformly in $\alpha$. Since $\kc-\kd=\thd e^2+O(e^3\log(1/e))$, the window $(\kd,\kd+ce^2)$ is a fixed fraction of the interval $(\kd,\kc)$ on which the replica-symmetric solution is unstable.

By (b), the order parameter increases at rate of order $e^{-2}$ across the interval, which is the scale on which it varies near $\alpha=2$. The continuous part of $\mu_\gamma$ has mass of order $(Q-q_0)/e^2$ (\Cref{II:frsb:cor-densityscale}), so near the transition most of the mass sits in the two atoms, and most of it in the top atom. The theorem gives no lower bound on $Q-q_0$, and it does not assert uniqueness of the minimizer above $\kd$. On the interval of the support, $D\equiv0$, and the density of $\mu_\gamma$ is given by an explicit formula in terms of the solution of \eqref{II:eq:intro-pde} (\Cref{II:thm:uniform}).

\Cref{II:thm:main} verifies the hypothesis of El Alaoui and Sellke, whose functional coincides with \eqref{II:eq:intro-functional}. For every $\kappa\in(\kd,\kd+ce^2)$ and every minimizer $\gamma$, part (ii) shows that $q_0<Q$ and that $\gamma$ is strictly increasing on $[q_0,Q]$, which is the no-overlap-gap condition of \cite[Definition~2]{ElAlaouiSellke2022}. Since minimizers exist, their algorithm \cite[Theorem~1]{ElAlaouiSellke2022} applies at these margins, with any minimizer as the oracle. In part (i) the hypothesis fails, because the unique minimizer is a point mass. Combined with \eqref{II:eq:intro-capacity}, part (i) also shows that $N^{-1}\log V_N(\kappa)\to\PRS_\kappa(q^*(\kappa))$ in probability for $\kappa\in[\kd-ce^2,\kd]$. Hence, near $\alpha=2$, Gardner's formula for the free energy is exact at the de Almeida--Thouless margin and in a window of width $ce^2$ below it.

The proofs rest on control of all minimizers at the natural scales near $\alpha=2$, uniformly in a window of margins. For $\theta>0$ put
\[
 \kappa_e(\theta)=\kRS(2+e)-e^2\theta ,
\]
and measure overlaps from the top through the rescaled level $s=(1-q)/e^2$. For $\gamma\in\cU$ let
\[
 \zeta(s)=\gamma(1-e^2s),\qquad d=\frac{1-Q}{e^2},\qquad s_0=\frac{1-q_0}{e^2},\qquad \ell_0=\frac{\lambda_\gamma(0)}{e^2}
\]
be the \emph{rescaled profile}, the rescaled \emph{top gap}, the rescaled \emph{depth}, and the rescaled \emph{mass}. The profile $\zeta$ is nonincreasing, equals one on $[0,d]$, vanishes beyond $s_0$, and has integral $\ell_0$. A replica-symmetric order parameter has $d=s_0=\ell_0$. By \Cref{II:thm:thresholds}, $\kd=\kappa_e(\thd+O(e\log(1/e)))$, and by \Cref{II:thm:ordering}(iii) the margins $\kappa_e(\theta)$, $\theta$ in a compact interval $\Theta\subset(0,\infty)$, lie below $\kc$ by at least $\frac12e^2\min\Theta$ for small $e$, so that minimizers exist.

\begin{theorem}\label{II:thm:compact}
Let $\Theta\subset(0,\infty)$ be a compact interval. There are constants
\[
 0<d_1\le\Dtop<\infty,\qquad 0<\ellmin\le L<\infty,\qquad S_*<\infty,\qquad m_*<1,\qquad e_0>0,
\]
depending only on $\Theta$, such that for every $0<e<e_0$ and $\theta\in\Theta$, every minimizer $\gamma$ of $\cP_{\kappa_e(\theta)}$ satisfies
\[
 d_1<d\le\Dtop,\qquad \ellmin\le\ell_0\le L,\qquad s_0\le S_*,\qquad \gamma(Q-)\le m_* .
\]
Moreover, every minimizer that is not replica symmetric satisfies $s_0\le1/(4c_w^2)$, where
\[
 c_w=\frac{3\phi_0}4\bigl[\phi(3)-3\Phi(-3)\bigr]>0 .
\]
\end{theorem}

In the original variables, the support of every minimizer lies in $[1-S_*e^2,\,1-d_1e^2]$, its mass lies between $\ellmin e^2$ and $Le^2$, and the jump of $\gamma$ at the top of the support is at least $1-m_*$. The difficult statement is the bound on the depth $s_0$; the other bounds use it. Comparison with replica-symmetric trial order parameters and the first-order condition at the bottom of the support give only $s_0\le C_0e^{-2/3}$ (\Cref{II:thm:upper}). This leaves room for minimizers with a large atom near the top, above a thin tail of small mass that extends to depths much larger than $e^2$. Such a tail costs little in the value of the functional, and indeed near-minimizers can have tails of vanishing mass at arbitrary depth (\Cref{II:rem:nearmin}). Thus no estimate of the minimal value alone yields \Cref{II:thm:compact}; the proof uses the first-order conditions of exact minimizers.

Finally, the rescaled problem has a universal limit as $e\to0$. A \emph{profile} is a nonincreasing function $\zeta\colon[0,\infty)\to[0,1]$; it is \emph{normalized} if $\int\zeta=1$. The \emph{normalized profile} of $\gamma$ is $\widetilde\zeta(s)=\zeta(\ell_0s)=\gamma(1-e^2\ell_0s)$, and the replica-symmetric normalized profile is $\1_{[0,1]}$. For normalized profiles $\zeta$ with bounded support that equal one on some interval $[0,d_1]$, we define in \Cref{II:def:flat} the \emph{flat functional}
\[
 F_t(\zeta)=A(\zeta)+t\,I(\zeta),\qquad t\in\R .
\]
Here $A(\zeta)$ is an explicit entropy term, and $I(\zeta)$ is a renormalized integral over $y\in\R$ of the solution $U=U_\zeta$ of
\begin{equation}\label{II:eq:intro-flatpde}
 \partial_sU=\frac12\bigl(\partial_{yy}U+\zeta(s)(\partial_yU)^2\bigr),\qquad U(s,y)=\log\Phi\bigl(y/\sqrt s\bigr)\quad(0<s\le d_1),
\end{equation}
which is the Parisi equation in rescaled variables, with neither $e$ nor the margin. In the limit, the Gaussian law of the bottom of the Parisi diffusion is replaced by Lebesgue measure in $y$, which is the reason for the name. The term $A$ is maximized by $\1_{[0,1]}$ (\Cref{II:flat:cor-Amax}), so it favors replica symmetry breaking, while $I$ is minimized by $\1_{[0,1]}$ (\Cref{II:thm:flatuniq}). The parameter at the crossing is $\td=1/(4c_0)$.

\begin{theorem}\label{II:thm:flat}
\begin{enumerate}[label=\textup{(\roman*)}]
\item Let $\zeta$ be a normalized profile with bounded support that equals one on a neighborhood of zero. Then
\begin{equation}\label{II:eq:intro-flatmod}
 F_{\td}(\zeta)-F_{\td}(\1_{[0,1]})\ge\frac9{1024}\,\bigl\|\zeta-\1_{[0,1]}\bigr\|_{L^1}^3 ,
\end{equation}
and more generally $F_t(\zeta)-F_t(\1_{[0,1]})\ge\frac{9c_0t}{256}\|\zeta-\1_{[0,1]}\|_{L^1}^3$ for every $t\ge\td$. In particular, for every $t\ge\td$ the replica-symmetric profile $\1_{[0,1]}$ is the unique minimizer of $F_t$ among such profiles.
\item Let $\Theta\subset(0,\infty)$ be a compact interval, and let $0<d_1\le S$. There are $C<\infty$ and $e_0>0$, depending only on $\Theta$, $d_1$, and $S$, such that the following holds for $0<e<e_0$ and $\theta\in\Theta$. There is a number $K_e$, depending only on $e$ and $\theta$, such that every $\gamma\in\cU$ with $d\ge d_1$ and $s_0\le S$ satisfies
\begin{multline}\label{II:eq:intro-expansion}
 \Bigl|\cP_{\kappa_e(\theta)}(\gamma)-K_e-\Psi_\theta(\ell_0)-e\Bigl\{\Bigl(\phi_0-\frac1{8\phi_0}\Bigr)\frac\theta{\ell_0}\\
 +\frac18\log\ell_0+2\phi_0+F_{2\phi_0\sqrt{\ell_0}}(\widetilde\zeta)\Bigr\}\Bigr|\le Ce^2\log(1/e),
\end{multline}
where $\Psi_\theta(\ell)=2\phi_0\theta/\ell+\log\ell$.
\end{enumerate}
\end{theorem}

The number $K_e$ does not depend on $\gamma$; it is defined at the beginning of \Cref{II:flat:ss-exp}. Thus, to leading order, the value depends on the order parameter only through its mass, via $\Psi_\theta(\ell_0)$, which is minimized at $\ell_0=2\phi_0\theta$. The shape of the profile enters at order $e$ through $F_t$ at $t=2\phi_0\sqrt{\ell_0}$, and at $\theta=\thd$ and $\ell_0=2\phi_0\thd$ this parameter is exactly $\td$; see \eqref{II:flat:eq-td}. The threshold $\td$ is sharp: for $t<\td$ the profile $\1_{[0,1]}$ is not a minimizer of $F_t$, as shown after \Cref{II:flat:prop-fs}. This is the flat counterpart of the instability of the replica-symmetric solution beyond $\kd$.

Several ingredients of the proofs hold far from $\alpha=2$ and may be of independent interest. The critical margin $\kc(\alpha)$ equals the threshold $\kJ(\alpha)$ of the zero-temperature functional $J^k$ for every $\alpha>0$ (\Cref{II:thm:kJ}). For every $\alpha>2$ the infimum diverges logarithmically at the critical margin, $\alpha\log\eta-C_\alpha\le\cP_*(\kc-\eta)\le\frac12\log\eta+C_\alpha$ for small $\eta>0$ (\Cref{II:fun:rates}). Finally, for every $\alpha>0$, every margin, and every order parameter with $q_0>0$, the value $\cP_\kappa(\gamma)$ equals the replica-symmetric value $\PRS_\kappa(1-\lambda_\gamma(0))$ of the same mass plus an integral over the levels $q\in[q_0,Q]$, with weight $(1-\gamma(q))/(2\lambda_\gamma(q))$, of an explicit coefficient (\Cref{II:cpt:lem-jam} and \eqref{II:cpt:eq-samemass}). We call this the jamming identity.

Throughout, $c$ and $C$ denote positive numerical constants, and constants with subscripts, such as $C_\alpha$, depend only on the indicated quantities. Their values may change from one occurrence to the next. Unless stated otherwise, $O(\cdot)$ refers to $e\downarrow0$ with a numerical implied constant. No constant depends on the order parameter under consideration.

\section{Ideas of the proof}\label{II:sec:intro-ideas}

The proof has two stages. The first is global: it places the rescaled profiles of all minimizers, at all margins $\kappa_e(\theta)$ with $\theta$ in a compact interval, in one compact class (Steps~1--3). The second is local: on this class the functional has a universal limit, which forces minimizers near $\kd$ to be close to $\gamma_{\mathrm d}$, and the first-order conditions can then be analyzed near $\gamma_{\mathrm d}$ (Steps~4 and~5). \Cref{II:fig:map} shows how the steps depend on one another. Throughout we use the function $v=-\lambda_\gamma\partial_{xx}u$, which takes values in $(0,1)$, and the scalar functions
\[
 S(q)=\alpha\E v(q,X_q)^2,\qquad \chi(q)=\frac{\alpha\E v(q,X_q)-1}{\lambda_\gamma(q)},\qquad w(q)=\alpha\E\bigl[v(1-v)\bigr](q,X_q).
\]
The function $D$ of \eqref{II:eq:intro-D} is continuously differentiable with $D'=(S-1)/\lambda_\gamma^2$, and every minimizer satisfies $D=0$ and $S\le1$ on its support (\Cref{II:lem:generator,II:prop:kkt}). For a minimizer whose support is an interval, El Alaoui and Sellke proved $D=0$ and $S=1$ on the support; see the remark after \Cref{II:prop:kkt}.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[
  font=\scriptsize,
  box/.style={draw,rounded corners=2pt,align=center,execute at begin node={\hyphenpenalty=10000\exhyphenpenalty=10000},text width=0.19\linewidth,minimum height=1.55cm,inner sep=3pt},
  arr/.style={-{Latex[length=5pt]},thick},
  lab/.style={font=\tiny\itshape,fill=white,inner sep=1pt,align=center},
  stage/.style={draw,dotted,rounded corners=4pt,inner sep=5pt},
  stagelab/.style={font=\tiny\scshape,anchor=south west,inner sep=2pt}]
\node[box] (RS) at (0,0) {Ch.~\ref{II:sec:rs}: replica-symmetric order parameters\\[1pt] {\itshape crossing, dual certificate, cubic bound}\\ $\Rightarrow$ Theorem~\ref{II:thm:thresholds}};
\node[box] (S1) at (0.255\linewidth,0) {\textsc{Step 1} \textperiodcentered{} \S\S\ref{II:fun:sec:value}--\ref{II:fun:sec:J}, Ch.~\ref{II:sec:apriori}\\ A priori bounds\\[1pt] {\itshape zero-temperature slack, bottom identity}};
\node[box] (S2) at (0.51\linewidth,0) {\textsc{Step 2} \textperiodcentered{} Ch.~\ref{II:sec:depth}\\ Bounded depth\\[1pt] {\itshape the balance law}};
\node[box] (S3) at (0.765\linewidth,0) {\textsc{Step 3} \textperiodcentered{} Ch.~\ref{II:sec:compact}, App.~\ref{II:app:compact}\\ Compactness\\[1pt] {\itshape jamming identity, top-jump bound}\\ $\Rightarrow$ Theorem~\ref{II:thm:compact}};
\node[box] (S4) at (0.45\linewidth,-3.0) {\textsc{Step 4} \textperiodcentered{} Ch.~\ref{II:sec:flat}, App.~\ref{II:app:flat}\\ The flat limit\\[1pt] {\itshape convexity in the inverse coordinate}\\ $\Rightarrow$ Theorem~\ref{II:thm:flat}};
\node[box] (S5) at (0.765\linewidth,-3.0) {\textsc{Step 5} \textperiodcentered{} Ch.~\ref{II:sec:frsb}, App.~\ref{II:app:local}\\ Local analysis at the crossing\\[1pt] {\itshape localization, window rigidity}\\ $\Rightarrow$ Theorem~\ref{II:thm:main}};
\node[box,dashed,minimum height=1.1cm] (C) at (0.15\linewidth,-3.0) {with Part~I, Theorem~\ref{I:thm:capacity}\\ $\Rightarrow$ Part~I, Corollary~\ref{I:cor:thresholds}: the capacity};
\begin{scope}[on background layer]
\node[stage,fit=(S1)(S2)(S3)] (G) {};
\node[stage,fit=(S4)(S5)] (L) {};
\end{scope}
\node[stagelab] at (G.north west) {global stage: one compact class};
\node[stagelab] at (L.north west) {local stage: near the crossing};
\draw[arr] (RS) -- (S1);
\draw[arr] (S1) -- (S2);
\draw[arr] (S2) -- (S3);
\draw[arr] (S3) -- (S5);
\draw[arr] (S3.south west) -- node[lab,pos=0.45] {compact class} (S4.north east);
\draw[arr] (S4) -- node[lab,above=2pt] {$L^1$-close\\ to $\gamma_{\mathrm d}$} (S5);
\draw[arr] (RS.south east) -- (C.north west);
\draw[arr] ([xshift=-0.06\linewidth]RS.south) |- ([yshift=-0.8cm]S4.south)
  -| node[lab,pos=0.25] {the obstacle of $\gamma_{\mathrm d}$ at $\kd$} (S5.south);
\end{tikzpicture}
\caption{Selected dependencies in the two stages of the proof. Each solid box names a step (or, at the left, \Cref{II:sec:rs}), the chapters or sections that carry it out and, where there is one, the theorem it proves; an arrow runs from a box to a box that uses it. The dashed box is the consequence for the random model, proved in Part~I. The general facts about the Parisi functional in \Cref{II:fun:sec:gauss,II:fun:sec:def,II:fun:sec:reg,II:fun:sec:gen,II:fun:sec:kkt} and \Cref{II:app:functional} are used throughout and are not drawn. The results of \Cref{II:fun:sec:value,II:fun:sec:thresholds} are proved in Part~I, \Cref{I:sec:hardwall}.}
\label{II:fig:map}
\end{figure}

\paragraph{Step 1: A priori bounds.} Two inputs give the preliminary bounds. The first is the zero-temperature functional $J^k$. The certified margin $k_*\ge\kRS-Ce^3$ of the dual certificate lies below $\kc$. The resulting slack of $J^k$ (\Cref{II:fun:slack}), together with a universal bound on the mass of minimizers in terms of their top gap (\Cref{II:lem:weaktop}), keeps the top away from the wall: $d\ge ce^2$ (\Cref{II:thm:gapD}). The second input is the first-order condition $D(q_0)=0$ at the bottom of the support. Since the Parisi diffusion is a Brownian motion up to the level $q_0$, this condition is an exact Gaussian identity at a single level. In the rescaled space variable $y=(x-\kappa)/e$, the negative half-line controls the mass, and a window of width of order $\sqrt{s_0}$ to the right of zero controls the depth. This gives $\ell_0\le L$ and $s_0\le C_0e^{-2/3}$ (\Cref{II:lem:bottom,II:thm:upper}). These bounds are proved in \Cref{II:sec:functional,II:sec:rs,II:sec:apriori}.

\paragraph{Step 2: Bounded depth.} To exclude thin tails at large depth we use the balance law
\begin{equation}\label{II:eq:intro-balance}
 \bigl(\lambda_\gamma D\bigr)'=\chi(0)-\frac w{\lambda_\gamma}\qquad\text{almost everywhere on }[0,1),
\end{equation}
valid for every order parameter that satisfies the first-order conditions (\Cref{II:lem:if}). It follows from $D'=(S-1)/\lambda_\gamma^2$, the identity $S-1=\lambda_\gamma\chi-w$, and the relation $\chi=\chi(0)+\gamma D$, which holds because $D$ vanishes on the support. The integrating factor $\lambda_\gamma$ cancels the unknown term $\gamma D$ exactly. Integrating \eqref{II:eq:intro-balance} between $q_0$ and $Q$, where $D$ vanishes, and passing to rescaled variables gives
\begin{equation}\label{II:eq:intro-balance-int}
 \int_d^{s_0}\frac{w(s)}{\ell(s)}\dd s=\widetilde\chi\,(s_0-d),\qquad \widetilde\chi=e^2\chi(0)=\frac{\alpha\E v(s_0,Y_0)-1}{\ell_0},
\end{equation}
where $\ell(s)=\lambda_\gamma(1-e^2s)/e^2\le\ell_0$ and $Y_0$ is the rescaled position of the diffusion at the bottom of the support, which is Gaussian. The right side is computed through an exact cancellation. At every level, $v-\1_{\{y<0\}}$ has integral zero in the rescaled space variable $y$ (\Cref{II:lem:cancel}), so the Gaussian average $\alpha\E v(s_0,Y_0)$ equals $\alpha\Prob(Y_0<0)$ up to $O(e^2(1+s_0))$, and $\widetilde\chi\ell_0=\frac e4+o(e)$. For the left side, a heat-semigroup lower bound for the rescaled derivative of the solution and a density floor for the diffusion (\Cref{II:lem:tilted}) give $w(s)\ge c_we\sqrt s$ at every level $s\in[d,s_0]$. Hence
\[
 \frac{2c_we}{3\ell_0}\bigl(s_0^{3/2}-d^{3/2}\bigr)\le\frac e{3\ell_0}(s_0-d),
\]
and for a minimizer that is not replica symmetric, $s_0>d$ and this forces $s_0\le1/(4c_w^2)$. The factors $e$ and $\ell_0$ cancel, so no lower bound on the mass or the top gap is needed. This is carried out in \Cref{II:sec:depth}.

\paragraph{Step 3: Compactness.} It remains to bound the mass and the top gap from below and the mass below the top atom from above. The main tool is the jamming identity (\Cref{II:cpt:lem-jam}). In rescaled variables it reads
\begin{equation}\label{II:eq:intro-jam}
 \cP_\kappa(\gamma)=\Pi(\ell_0;q_0)+\int_d^{s_0}\frac{1-\zeta(t)}{2\ell(t)}\,\mathcal J(t)\dd t ,
\end{equation}
where $\Pi(\ell_0;q_0)=\alpha\E\log\Phi((\sqrt{q_0}\,G-\kappa)/\sqrt{\lambda_\gamma(0)})+q_0/(2\lambda_\gamma(0))+\frac12\log\lambda_\gamma(0)$ is the replica-symmetric expression \eqref{II:eq:intro-rs} with the bottom and the mass decoupled, and $\mathcal J$ is an explicit jamming coefficient with values in $(1-\alpha,1)$. Near $\alpha=2$, for profiles of bounded depth,
\[
 \mathcal J(t)\ge c\,e\min\Bigl\{\frac{\ell_0}{\sqrt{\ell(t)}},\frac1{2e}\Bigr\}-Ce
\]
(\Cref{II:cpt:lem-J}). Thus the coefficient is at least $-Ce$ at every level, and it is large near the top, where $\ell(t)$ is small. This gives three bounds. A profile of bounded depth and small mass has a value above the replica-symmetric value, so $\ell_0\ge\ellmin$ (\Cref{II:prop:massLB}). The first-order conditions express the mass $\gamma(Q-)$ below the top atom through a ratio of Gaussian averages of derivatives of $u$ near the top of the support (\Cref{II:cpt:lem-topKKT}). The tilted-density representation of the law of the diffusion and a Chebyshev association inequality \cite{BoucheronLugosiMassart2013} bound this ratio, so that $\gamma(Q-)\le m_*<1$ (\Cref{II:thm:topjump,II:app:compact}). This bound is global: it does not assume closeness to a replica-symmetric order parameter. Finally, if the top gap is small and $\gamma(Q-)\le m_*$, the profile is jammed just below the wall, where $\mathcal J$ is large, and \eqref{II:eq:intro-jam} shows that the replica-symmetric order parameter of the same mass has a smaller value (\Cref{II:cpt:prop-gap}). Hence $d>d_1$. This is carried out in \Cref{II:sec:compact}, which completes the proof of \Cref{II:thm:compact}.

\paragraph{Step 4: The flat limit.} On the compact class, \Cref{II:thm:flat}(ii) holds (\Cref{II:thm:compactexp}). To prove \Cref{II:thm:flat}(i) we parametrize a normalized profile by the inverse $T=\ell^{-1}$ of its primitive $\ell$. In this coordinate the entropy term $A$ is affine (\Cref{II:flat:prop-inverse}), and $I$ is convex along every segment from the replica-symmetric profile to a normalized step profile (\Cref{II:flat:cor-rayconv}). The convexity comes from an exact formula for the second variation (\Cref{II:flat:prop-zform}), whose integrand is nonnegative because an associated flat density is monotone (\Cref{II:flat:prop-mono}). It then suffices that the first variation of $F_{\td}$ at $\1_{[0,1]}$ is positive in every admissible direction. Along the segment in the inverse coordinate from $\1_{[0,1]}$ toward a normalized step profile with inverse profile $T$, this first variation equals $\int_{(0,1]}\mathcal E(r)\dd\dot\sigma(r)$, where $\dot\sigma=(T-\mathrm{id})'$ is nonnegative and nondecreasing. The kernel $\mathcal E(r)$ is a positive weighted integral, over $\rho\in(r,1)$, of the decrease of $\int V^2$ when Lebesgue measure is transported for the time $\log(1/\rho)$ by the replica-symmetric top diffusion
\[
 \dd Z_\varsigma=\Bigl(R(Z_\varsigma)+\frac{Z_\varsigma}2\Bigr)\dd\varsigma+\dd B_\varsigma .
\]
A synchronous coupling with an Ornstein--Uhlenbeck process gives $\mathcal E(r)\ge(1-r)^3/96$ (\Cref{II:flat:prop-fs}), and convexity turns this cubic contact into the modulus $\frac9{1024}$ of \eqref{II:eq:intro-flatmod}.

Combining the expansion with the modulus gives a stability estimate that is uniform in $\theta$ near $\thd$ (\Cref{II:flat:cor-nearmin}): every minimizer at the margin $\kappa_e(\theta)$ satisfies
\[
 \bigl(\ell_0-2\phi_0\theta\bigr)^2+e\,\bigl\|\widetilde\zeta-\1_{[0,1]}\bigr\|_{L^1}^3\le C\bigl(e^2\log(1/e)+e|\theta-\thd|\bigr).
\]
Consequently, for every $\varepsilon>0$ there is $\rho>0$ such that for small $e$, every minimizer at every margin within $\rho e^2$ of $\kd$ is within $\varepsilon(1-\qd)$ of $\gamma_{\mathrm d}$ in $L^1$ (\Cref{II:ext:cor-flat}). The flat-limit analysis is carried out in \Cref{II:sec:flat,II:app:flat}; the last consequence is proved in \Cref{II:frsb:ss-loc}.

\paragraph{Step 5: Local analysis at the crossing.} The last step turns closeness in $L^1$ into the structure asserted in \Cref{II:thm:main}. First, the supports localize (\Cref{II:prop:localize}): for margins within a small multiple of $e^2$ of $\kd$, every support point of every minimizer lies within a small multiple of $e^2$ of $\qd$. The mechanism is the obstacle condition, written through the obstacle potential anchored at a support point and compared with the obstacle potential of $\gamma_{\mathrm d}$ at $\kd$. The latter is explicit and has a strict cubic minimum at $\qd$ of depth proportional to $e$, because the replicon eigenvalue vanishes at the crossing (\Cref{II:frsb:prop-rsobstacle}). The comparison uses continuity of $S$ at the natural scale, uniformly over order parameters close to $\gamma_{\mathrm d}$ (\Cref{II:frsb:lem-natcont}) and over the margins in the window (\Cref{II:ext:lem-margin}).

Second, window rigidity (\Cref{II:prop:window}) describes every order parameter that satisfies the first-order conditions and has its support in such a window. On a gap of the support the order parameter is constant, and the first-order conditions force a local curvature $\widetilde\Sigma$ to be nonpositive somewhere in the gap (\Cref{II:lem:gap} and \Cref{II:frsb:lem-gapint}). In the window, the ratio of $\widetilde\Sigma$ to the positive function $\E[v^2(1-v)](q,X_q)$ is close to a positive constant of the flat limit (\Cref{II:frsb:lem-natcont}), so $\widetilde\Sigma>0$ and the support is an interval. On an interval of the support, $D\equiv0$ and $S\equiv1$, which give the density of $\mu_\gamma$ explicitly; it is of order $e^{-2}$. Finally, if $Q>q_0$, comparing the bottom of the interval with the replica-symmetric order parameter of the same mean (\Cref{II:frsb:lem-bottom}) gives the width estimate
\[
 c\,e\,\frac{Q-q_0}{e^2}\le-\tau(\kappa),\qquad \tau(\kappa)=4\bigl(1-q^*(\kappa)\bigr)^2\Lambda_{\mathrm R}(\kappa),
\]
where $\tau(\kappa)$ has the sign of $\kd-\kappa$. At and below $\kd$ this forces $Q=q_0$, and the minimizer is replica symmetric. Above $\kd$ it gives $Q-q_0\le C(\kappa-\kd)$, while $q_0=Q$ is excluded because the replicon eigenvalue is negative. This is carried out in \Cref{II:sec:frsb,II:app:local}, and the main theorems are assembled in \Cref{II:sec:proofs}.

Steps~3 and~5 follow arguments for the SK model. The top-jump bound of Step~3 follows the endpoint strategy of \cite[Theorem~4]{AuffingerChenProperties}, as in \cite[Proposition~9.3]{LopattoFRSB}: the first-order conditions at the top of the support relate the mass below the top atom to Gaussian averages of derivatives of $u$ there, and these averages are then bounded. Step~5 follows the near-critical architecture of Zhou \cite{ZhouFRSB}: closeness to the replica-symmetric order parameter, then positivity of a local curvature, then exclusion of gaps of the support through the first-order conditions at their endpoints. In \cite[Section~9]{LopattoFRSB} gaps are excluded through the same endpoint conditions, combined with a sign condition inside the gap. Compared to these works, the local analysis differs in three ways. The functional here is not known to be convex, so the first-order conditions do not identify a minimizer, and every minimizer has to be localized before the local analysis applies. The windows of margins have width $ce^2$ with numerical constants, uniformly over all minimizers. The Parisi measures have atoms at both endpoints of the support, not only at the top. In every step, the terminal datum is the hard wall, which becomes singular as the top of the support approaches one. The differences in Step~3 are listed in \Cref{II:cpt:ssec-top}.

\medskip
The steps are arranged so that no step uses a later conclusion; the logical order is recorded in \Cref{II:proofs:ss-order}. \Cref{II:app:functional} proves the regularity of the Parisi equation used in \Cref{II:sec:functional}.

\chapter{The Parisi functional and its optimality conditions}\label{II:sec:functional}

This chapter collects the deterministic facts about the hard-wall Parisi functional on which the rest of this part is built. \Cref{II:fun:sec:gauss,II:fun:sec:def,II:fun:sec:reg,II:fun:sec:gen,II:fun:sec:kkt} contain general structural facts, valid for every order parameter and every margin. \Cref{II:fun:gauss} collects the facts about Gaussian functions used throughout this part. We define the functional through a finite-cutoff form of the Parisi equation (\Cref{II:def:orderparam,II:fun:cutoff}), prove that its solution is regular and depends Lipschitz continuously on the order parameter (\Cref{II:lem:regularity}), and record the Cole--Hopf description on constant blocks together with a comparison principle (\Cref{II:fun:colehopf}). We then introduce the diffusion along which all first-order quantities are evaluated (\Cref{II:fun:diffusion}), describe its law (\Cref{II:lem:tilted}), and state the stochastic control representation (\Cref{II:fun:control}). \Cref{II:lem:generator} gives the generator identities for the derivatives of the solution along the diffusion, and \Cref{II:lem:sandwich} gives a pointwise sandwich inequality. Finally, \Cref{II:prop:kkt} computes the first variation and derives the obstacle conditions, of Karush--Kuhn--Tucker (KKT) type, satisfied by minimizers, and \Cref{II:lem:gap} turns these conditions into a principle for gaps and intervals of the support. The remaining sections, \Cref{II:fun:sec:value,II:fun:sec:thresholds,II:fun:sec:J,II:fun:sec:rates}, study the variational problem itself; their contents are described at the beginning of \Cref{II:fun:sec:value}. Besides the first-order conditions, Step~1 in \Cref{II:sec:intro-ideas} uses three results of these sections: the value inequality (\Cref{II:lem:value}), the slack of the zero-temperature functional (\Cref{II:fun:slack}) and the bound on the mass in terms of the top gap (\Cref{II:lem:weaktop}).

Every statement of \Cref{II:fun:sec:gauss,II:fun:sec:def,II:fun:sec:reg,II:fun:sec:gen,II:fun:sec:kkt} holds for general order parameters, not only for step order parameters. The one exception is the control representation of \Cref{II:fun:control}, which is stated for step coefficients and is used only through inequalities that extend to general order parameters by continuity.

The functional $\cP_\kappa$ defined in \eqref{II:fun:P} below is the Parisi functional of the negative spherical perceptron with hard-wall activation \cite{FranzParisi2016,ElAlaouiSellke2022}; see also Part~I, \Cref{I:sec:model}. Nothing in this part depends on that interpretation.

Many of the facts in \Cref{II:fun:sec:def,II:fun:sec:reg,II:fun:sec:gen,II:fun:sec:kkt} have counterparts in earlier work, which are credited in remarks next to the individual results. What is specific here is the following. The terminal datum is the hard wall $\log\Phi((x-\kappa)/\sqrt\delta)$, which is increasing and concave in $x$ rather than even, and which is singular as $Q\to1$; this is why all estimates are stated in the classes $\cU_r$. The first variation is computed at every $\gamma\in\cU_r$ in every direction of $\cU_r$, and the obstacle conditions are derived for every global minimizer and every KKT point, with no assumption on the support; the remark after \Cref{II:prop:kkt} compares this with \cite[Proposition~16]{ElAlaouiSellke2022}. Part~I, \Cref{I:sec:functional}, derives several of its lemmas on the hard-wall functional from the results of \Cref{II:fun:sec:gauss,II:fun:sec:def,II:fun:sec:reg,II:fun:sec:gen,II:fun:sec:kkt} and \Cref{II:app:functional}.

\section{Gaussian functions and Mills ratios}\label{II:fun:sec:gauss}

Throughout, $G$ denotes a standard Gaussian variable, $\phi$ and $\Phi$ denote its density and distribution function, and $\phi_0=\phi(0)=(2\pi)^{-1/2}$. For $q>0$ let $\phi_q(x)=q^{-1/2}\phi(x/q^{1/2})$ be the $N(0,q)$ density. We use the functions
\begin{equation}\label{II:fun:RetaV}
R(z)=\frac{\phi(z)}{\Phi(z)},\qquad \Rbar(z)=z+R(z),\qquad V(z)=R(z)\Rbar(z),\qquad h(z)=\log\Phi(z)+\tfrac12R(z)^2 ,
\end{equation}
and
\[
m(k)=\E(k-G)_+^2,\qquad m_1(k)=\E(k-G)_+,\qquad \varrho(z)=R(z)^2-z_-^2 .
\]
The function $\log\Phi((x-\kappa)/\sqrt\delta)$ will be the terminal datum of the Parisi equation. Its first two derivatives in $x$ are $R/\sqrt\delta$ and $-V/\delta$, which explains the role of $R$ and $V$ below. For $z\in\R$ let $T_z$ be the random variable $z+G$ conditioned on the event $\{z+G\ge0\}$; its density on $[0,\infty)$ is proportional to $\e^{zt-t^2/2}$.

\begin{lemma}\label{II:fun:gauss}
\begin{enumerate}[label=\textup{(\alph*)}]
\item $R>0$, $\Rbar>0$, $0<V<1$, $R'=-V$, and $\Rbar'=1-V\in(0,1)$. Hence $R$ is decreasing, $\Rbar$ is increasing, and $z_-<R(z)\le z_-+R(0)$, where $R(0)=2\phi_0$. Moreover
\begin{equation}\label{II:fun:Vpp}
V'=R\bigl(1-V-\Rbar^2\bigr)<0,\qquad V''=-(z+2R)V'-2V(1-V),
\end{equation}
so $\Rbar$ is strictly convex. Finally $\E T_z=\Rbar(z)$, $\Var T_z=1-V(z)$, and $\E T_z^2=1+z\Rbar(z)>0$, and
\begin{equation}\label{II:fun:khintchine}
1-V(z)\ge\tfrac13\Rbar(z)^2\qquad(z\le0).
\end{equation}
\item For $t>0$,
\[
\frac{t\phi(t)}{1+t^2}<\Phi(-t)<\frac{\phi(t)}{t}.
\]
Consequently $t<R(-t)<t+t^{-1}$ and $0<\Rbar(-t)<t^{-1}$ for $t>0$, and $\Rbar(-t)\ge t^{-1}-3t^{-3}$ and $0<1-V(-t)<3t^{-2}$ for $t\ge2$.
\item For $t\ge0$, $-\tfrac12t^2-\log(1+t)-2\le\log\Phi(-t)\le-\tfrac12t^2$. For $z\ge0$, $\log\Phi(z)\ge-2\Phi(-z)$.
\item $h<0$ and $h'=R(1-V)>0$.
\item $V^2\le 2R$. For $z\ge0$, $R(z)\le2\phi(z)$ and $V(z)\le2(1+z)\phi(z)$.
\item The constant $c_0:=\int_\R V(1-V)\dd z$ lies in $(0,\infty)$, and
\[
 \int_\R\bigl(V-\1_{\{z<0\}}\bigr)\dd z=0,\qquad \int_\R\bigl(V^2-\1_{\{z<0\}}\bigr)\dd z=-c_0 .
\]
The function $\varrho$ is continuous and positive, $M_\varrho:=\sup\varrho<\infty$, and there is a numerical constant $C_{\rm g}$ with
\[
 |V(z)^2-\1_{\{z<0\}}|+|\varrho(z)-2\cdot\1_{\{z<0\}}|\le\frac{C_{\rm g}}{1+z^2}\qquad(z\in\R).
\]
\item $m(k)=(1+k^2)\Phi(k)+k\phi(k)$, $m_1(k)=k\Phi(k)+\phi(k)=\Phi(k)\Rbar(k)>0$, $m'=2m_1$, $m_1'=\Phi$, $m''=2\Phi$, and $\Phi-m=-k\,m_1$.
\end{enumerate}
\end{lemma}

Most of these facts are classical. The two bounds in (b) are Gordon's bounds for the Mills ratio \cite{Gordon1941}, and the bound $V<1$ in (a) is due to Sampford \cite{Sampford1953}. The proof of \eqref{II:fun:khintchine} uses Khintchine's representation of unimodal distributions (see \cite{DharmadhikariJoagDev1988}). Parts of (a)--(e) are used in Part~I, \Cref{I:pf:gauss} and \Cref{I:hw:gauss}; in \Cref{I:hw:gauss}(v) the constant $2$ in the lower bound of (c) is replaced by $-\log\Phi(-1)<2$.

\begin{proof}
(a) Integrating against $\phi$ on $[-z,\infty)$ and using $\phi'(t)=-t\phi(t)$ gives $\E[G\mid G\ge-z]=R(z)$ and $\E[G^2\mid G\ge-z]=1-zR(z)$, so
\[
\E T_z=\Rbar(z),\qquad \Var(T_z)=1-zR(z)-R(z)^2=1-V(z).
\]
Hence $\Rbar>0$, $V=R\Rbar>0$, and $V<1$, since $T_z$ is positive and not almost surely constant; also $\E T_z^2=1-V+\Rbar^2=1+\Rbar(\Rbar-R)=1+z\Rbar$. The identities $R'=-zR-R^2=-V$ and $\Rbar'=1-V$ follow by differentiation. In particular $R$ is decreasing, so $R(z)\le R(0)=2\phi_0$ for $z\ge0$, while $R(z)-R(0)=\int_z^0V\le|z|$ for $z<0$; and $R>-z$ (from $\Rbar>0$) gives $R>z_-$. Next
\[
V'=R'\Rbar+R\Rbar'=R\big(1-V-\Rbar^2\big)=R\big\{\Var(T_z)-(\E T_z)^2\big\},
\]
and differentiating once more, with $V(1-V-\Rbar^2)=\Rbar V'$,
\[
V''=-V(1-V-\Rbar^2)+R\bigl(-V'-2\Rbar(1-V)\bigr)=-(\Rbar+R)V'-2V(1-V),
\]
which is \eqref{II:fun:Vpp} because $\Rbar+R=z+2R$. To see $V'<0$, it suffices that $\E T_z^2<2(\E T_z)^2$. The survival function $H(s)=\Prob(T_z>s)$ has hazard rate $\mathfrak m(s-z)$, where $\mathfrak m(s)=\phi(s)/\Phi(-s)$. Since $\mathfrak m'=\mathfrak m(\mathfrak m-s)$ and $\mathfrak m(s)>s$ (by (b) for $s>0$, and because $\mathfrak m>0$ for $s\le0$), the hazard rate is strictly increasing. Hence $H(s+t)<H(s)H(t)$ for $s,t>0$, and integrating over $s,t>0$ gives
\[
\tfrac12\E T_z^2=\int_0^\infty sH(s)\dd s<\Big(\int_0^\infty H\Big)^2=(\E T_z)^2 .
\]
Then $\Rbar''=-V'>0$. Finally let $z\le0$. The density $p(t)=c\,\e^{zt-t^2/2}$ of $T_z$ on $[0,\infty)$ is $C^1$, nonincreasing, and tends to zero at infinity. Hence
\[
 p(t)=\int_t^\infty\bigl(-p'(s)\bigr)\dd s=\int_{(0,\infty)}\frac{\1_{\{t<s\}}}s\,\nu(\dd s),\qquad \nu(\dd s):=s\bigl(-p'(s)\bigr)\dd s\ge0 ,
\]
and integrating in $t$ (Tonelli) shows that $\nu$ is a probability measure. So $T_z$ has the law of $SU$, where $S\sim\nu$ and $U$ is uniform on $[0,1]$ and independent of $S$. Therefore $\E T_z^2=\frac13\E S^2\ge\frac13(\E S)^2=\frac43(\E T_z)^2$, and $\Var T_z\ge\frac13(\E T_z)^2$ is \eqref{II:fun:khintchine}.

(b) For $t>0$ and $j\ge0$ set $I_j(t)=\int_t^\infty\phi(s)s^{-j}\dd s$. Since $\phi'(s)=-s\phi(s)$, integration by parts gives the recurrence
\begin{equation}\label{II:fun:mills-rec}
I_j(t)=\phi(t)t^{-j-1}-(j+1)I_{j+2}(t),\qquad
0<I_j(t)<\phi(t)t^{-j-1}.
\end{equation}
In particular $\Phi(-t)=\phi(t)/t-I_2(t)$ and $0<I_2(t)<t^{-2}\Phi(-t)$, which proves Gordon's two Mills-ratio bounds and $t<R(-t)<t+t^{-1}$. Iterating \eqref{II:fun:mills-rec} gives, for every integer $N\ge1$,
\[
\Phi(-t)=\phi(t)\sum_{j=0}^{N-1}(-1)^j(2j-1)!!\,t^{-2j-1}
          +(-1)^N(2N-1)!!\,I_{2N}(t),
\]
where $(-1)!!=1$. Take $N=3$ and put $\varepsilon=t^{-2}\le\frac14$. Since $I_6>0$, this gives $R(-t)>t(1-\varepsilon+3\varepsilon^2)^{-1}\ge t(1+\varepsilon-3\varepsilon^2)$, because $(1-\varepsilon+3\varepsilon^2)(1+\varepsilon-3\varepsilon^2)=1-(\varepsilon-3\varepsilon^2)^2\le1$ and both factors are positive. Thus $\Rbar(-t)>t^{-1}-3t^{-3}$. For $t\ge2$ both lower bounds $R(-t)>t$ and $\Rbar(-t)>t^{-1}-3t^{-3}$ are positive, so $V(-t)=R(-t)\Rbar(-t)>1-3t^{-2}$.

(c) The upper bound is the Chernoff bound $\Prob(G\ge t)\le \e^{-t^2/2}$. For $t\ge1$, (b) gives $\Phi(-t)\ge\phi(t)/(2t)\ge\phi(t)/(2(1+t))$, and $\log(2\sqrt{2\pi})<2$. For $0\le t\le1$, $\log\Phi(-t)\ge\log\Phi(-1)>-2$. The last claim follows from $\log(1-p)\ge-2p$ for $0\le p\le\frac12$.

(d) By (a), $h'=R+RR'=R(1-V)>0$. As $z\to\infty$, $\log\Phi(z)\to0$ and $R(z)\to0$, so $h<0$.

(e) For $z\le0$, $\Rbar(z)\le\Rbar(0)=2\phi_0<2$, so $V^2\le V=R\Rbar\le2R$. For $z\ge0$, $\Phi(z)\ge\frac12$ gives $R\le2\phi$, and $R(z)\le R(0)<1$ gives $\Rbar(z)\le z+1$; hence $V=R\Rbar\le2(1+z)\phi(z)$. Moreover $V^2/R=R\Rbar^2\le2\phi(z)(1+z)^2\le8\phi(1)<2$, because $(1+z)^2\phi(z)$ is maximal at $z=1$.

(f) Positivity of $c_0$ follows from $0<V<1$. By (b) and (e), $V(1-V)\le1-V\le3/z^2$ for $z\le-2$ and $V(1-V)\le V\le2(1+z)\phi(z)$ for $z\ge0$, so $c_0<\infty$; the same bounds show that $V-\1_{\{z<0\}}$ is integrable. Since $V=-R'$,
\[
 \int_{-T}^T\bigl(V-\1_{\{z<0\}}\bigr)\dd z=R(-T)-R(T)-T=\Rbar(-T)-R(T)\longrightarrow0\qquad(T\to\infty),
\]
by (b). Since $V^2-\1_{\{z<0\}}=(V-\1_{\{z<0\}})-V(1-V)$, its integral is $-c_0$. The function $\varrho$ is continuous because $R$ is. For $z\ge0$, $\varrho=R^2>0$; for $z<0$, $\varrho=\Rbar(z)(R(z)-z)>0$. For the pointwise bound, $1-V^2\le2(1-V)\le6/z^2$ for $z\le-2$, and $V^2\le V\le2(1+z)\phi(z)$ for $z\ge0$. For $z=-t\le-2$ we have $\varrho(-t)=\Rbar(-t)(R(-t)+t)$, which by (b) lies between $(\frac1t-\frac3{t^3})\cdot2t=2-\frac6{t^2}$ and $\frac1t(2t+\frac1t)=2+\frac1{t^2}$; for $z\ge0$, $\varrho=R^2\le4\phi^2$. On $[-2,0]$ both functions are bounded. These estimates also give $M_\varrho<\infty$.

(g) These are direct computations: $m_1(k)=k\Phi(k)-\E[G;G<k]=k\Phi(k)+\phi(k)$; $m'=2m_1$ by differentiation under the expectation; $m_1'=\Phi$; the formula for $m$ has derivative $2m_1$ and vanishes at $-\infty$; and $\Phi-m=-k^2\Phi-k\phi=-k\,m_1$.
\end{proof}

\section{Order parameters and the finite-cutoff problem}\label{II:fun:sec:def}

The hard-wall terminal datum at $q=1$ is singular. Its usual finite-cutoff representation is imposed at the top $Q<1$ of the support of the order parameter, where the datum is smooth. This top does not depend continuously on the order parameter in $L^1$, because adding a small mass near one moves it. We therefore evaluate every order parameter in a class $\cU_r$ with a common terminal time $r<1$, where the terminal datum is smooth. The resulting solution does not depend on $r$ (\Cref{II:fun:cutoff}).

\begin{definition}\label{II:def:orderparam}
\begin{enumerate}[label=(\roman*)]
\item $\cU$ is the set of right-continuous nondecreasing functions $\gamma:[0,1]\to[0,1]$ with $\gamma=1$ on a neighborhood of $1$. For $\gamma\in\cU$ put
\[
Q=Q_\gamma=\inf\{q:\gamma(q)=1\}<1,\qquad \delta=1-Q,\qquad \lambda(q)=\lambda_\gamma(q)=\int_q^1\gamma(t)\dd t .
\]
Thus $\lambda'=-\gamma$ almost everywhere, $\lambda(q)=1-q$ on $[Q,1]$, $\gamma(q)(1-q)\le\lambda(q)\le1-q$, and $\lambda\ge\delta$ on $[0,Q]$. Let $\mu_\gamma$ be the probability measure on $[0,1]$ with $\mu_\gamma([0,q])=\gamma(q)$. Then $\supp\mu_\gamma\subset[0,Q]$ and $Q\in\supp\mu_\gamma$; put $q_0=\min\supp\mu_\gamma$.
\item For $r\in[0,1)$ let $\cU_r=\{\gamma\in\cU:\gamma=1\text{ on }[r,1]\}$. Every $\gamma\in\cU_r$ has $Q\le r$, and $\cU=\bigcup_{r<1}\cU_r$. A \emph{step order parameter} is a $\gamma\in\cU$ that takes finitely many values.
\item Fix $\kappa\in\R$ and $r\in[0,1)$, and put $f_r(x)=\log\Phi\big((x-\kappa)/\sqrt{1-r}\big)$. For $m\ge0$ set $\cT_{m,0}g=g$, and for $s>0$ define the Gaussian recursion
\begin{equation}\label{II:fun:recursion}
\cT_{m,s}g(x)=\frac1m\log\E\exp\big(m\,g(x+\sqrt s\,G)\big)\quad(m>0),\qquad \cT_{0,s}g(x)=\E g(x+\sqrt s\,G).
\end{equation}
If $r=0$, then $\cU_0=\{\1_{[0,1]}\}$, and we set $u(0,\cdot)=f_0$. If $r>0$ and $\gamma\in\cU_r$ is a step order parameter, choose $0=t_0<t_1<\dots<t_n=r$ such that $\gamma=m_j$ on $[t_{j-1},t_j)$, and define $u=u_\gamma(\cdot,\cdot\,;\kappa)$ on $[0,r]\times\R$ by
\begin{equation}\label{II:fun:steprec}
u(r,\cdot)=f_r,\qquad u(q,\cdot)=\cT_{m_j,t_j-q}\,u(t_j,\cdot)\quad(q\in[t_{j-1},t_j)).
\end{equation}
For a general $\gamma\in\cU_r$, $u_\gamma(\cdot,\cdot\,;\kappa)$ is the limit of $u_{\gamma_n}(\cdot,\cdot\,;\kappa)$ along any sequence of step order parameters $\gamma_n\in\cU_r$ with $\gamma_n\to\gamma$ in $L^1(0,1)$. The limit exists and does not depend on the sequence, because the Lipschitz bound of \Cref{II:lem:regularity}(f) is first proved for step order parameters (\Cref{II:appA:sec:cont}), and there it shows that $(u_{\gamma_n})$ is a Cauchy sequence.
\end{enumerate}
We write $u=u_\gamma(\cdot,\cdot\,;\kappa)$ when $\gamma$ and $\kappa$ are fixed, and
\[
b=\partial_xu,\qquad c=-\partial_{xx}u,\qquad v=\lambda c .
\]
\end{definition}

The right-continuity of $\gamma$ gives $\gamma(Q)=1$, while $\gamma<1$ on $[0,Q)$; hence every neighborhood of $Q$ has positive $\mu_\gamma$-mass, which is the assertion $Q\in\supp\mu_\gamma$. The inequality $\lambda(q)\ge\gamma(q)(1-q)$ holds because $\gamma$ is nondecreasing.

The expectations in \eqref{II:fun:recursion} are finite for every measurable $g$ that is bounded above and satisfies $g(x)\ge-C_0(1+x^2)$, and $\cT_{m,s}$ preserves these two properties, the lower bound because $\cT_{m,s}g\ge\cT_{0,s}g$ by Jensen's inequality. For such functions $g\le g'$, and for constants $C\in\R$ and $K>0$,
\begin{equation}\label{II:fun:Tprops}
\cT_{m,s}g\le\cT_{m,s}g',\qquad \cT_{m,s}(g+C)=\cT_{m,s}g+C,\qquad \cT_{m,s}g=K^{-1}\,\cT_{m/K,s}(Kg).
\end{equation}
The first two properties are immediate from \eqref{II:fun:recursion}, and the third follows from $\frac Km\log\E\e^{(m/K)Kg}=\frac Km\log\E\e^{mg}$ if $m>0$, and from linearity if $m=0$. Consequently the recursion \eqref{II:fun:steprec} is nondecreasing in its terminal datum and commutes with the addition of constants.

On a block where $\gamma=m>0$, the recursion \eqref{II:fun:steprec} says that $\e^{mu}$ is transported by the backward heat equation. This is the Cole--Hopf transform of the Parisi equation
\begin{equation}\label{II:fun:pde}
u_q=-\tfrac12\big(u_{xx}+\gamma\,u_x^2\big),
\end{equation}
since for constant $\gamma=m$ the function $\e^{mu}$ solves $\partial_q \e^{mu}=-\frac12\partial_{xx}\e^{mu}$ exactly when $u$ solves \eqref{II:fun:pde}. \Cref{II:fun:colehopf} below records the consequences used later. The next lemma shows that the cutoff $r$ is only a device.

\begin{lemma}\label{II:fun:cutoff}
Let $\gamma\in\cU_r$ and $r\le r'<1$. Then $\gamma\in\cU_{r'}$, and the solutions computed with the cutoffs $r$ and $r'$ agree on $[0,r]\times\R$. Consequently $u_\gamma(\cdot,\cdot\,;\kappa)$ is defined on $[0,1)\times\R$ for every $\gamma\in\cU$, independently of the cutoff, and
\begin{equation}\label{II:fun:top}
u_\gamma(q,x;\kappa)=\log\Phi\Big(\frac{x-\kappa}{\sqrt{1-q}}\Big)\qquad(Q\le q<1).
\end{equation}
\end{lemma}

\begin{proof}
Since $\gamma=1$ on $[r,r']$, the recursion with cutoff $r'$ performs one step with $m=1$ on $[r,r']$. With $G'$ an independent standard Gaussian,
\[
\cT_{1,r'-r}f_{r'}(x)=\log\Prob\big(\sqrt{1-r'}\,G'\le x-\kappa+\sqrt{r'-r}\,G\big)=\log\Phi\Big(\frac{x-\kappa}{\sqrt{1-r}}\Big)=f_r(x).
\]
Below $r$ the two recursions coincide, which proves the claim for step order parameters. The general case follows by taking limits in \Cref{II:def:orderparam}(iii), since step approximations in $\cU_r$ also lie in $\cU_{r'}$. For $q\in[Q,1)$ we have $\gamma\in\cU_q$, and the cutoff $q$ gives $u(q,\cdot)=f_q$, which is \eqref{II:fun:top}.
\end{proof}

In particular $u(Q,x)=\log\Phi((x-\kappa)/\sqrt\delta)$, which is the usual terminal datum at the top of the support. We use the notation $u$, $b$, $c$, $v$ on $[0,1)\times\R$ without reference to a cutoff. On $[Q,1)$, with $z=(x-\kappa)/\sqrt{1-q}$, formula \eqref{II:fun:top} and $\lambda(q)=1-q$ give
\begin{equation}\label{II:fun:topderiv}
b=\frac{R(z)}{\sqrt{1-q}},\qquad c=\frac{V(z)}{1-q},\qquad v=V(z).
\end{equation}

For $\alpha>0$ and $\kappa\in\R$ the \emph{Parisi functional} and its infimum are
\begin{equation}\label{II:fun:P}
\begin{gathered}
\cP_\kappa(\gamma)=\alpha\,u_\gamma(0,0;\kappa)+\CS(\gamma),\qquad \CS(\gamma)=\frac12\int_0^Q\frac{\dd q}{\lambda(q)}+\frac12\log\delta,\\
\cP_*(\kappa)=\inf_{\gamma\in\cU}\cP_\kappa(\gamma).
\end{gathered}
\end{equation}
We minimize $\cP_\kappa$. When the dependence on $\alpha$ matters we write $\cP_\kappa(\gamma;\alpha)$ and $\cP_*(\kappa;\alpha)$. Since $\lambda(q)=1-q$ on $[Q,1]$, the Crisanti--Sommers entropy $\CS(\gamma)$ satisfies, for every $r\in[Q,1)$,
\begin{equation}\label{II:fun:entropy}
\CS(\gamma)=\frac12\int_0^r\frac{\dd q}{\lambda(q)}+\frac12\log(1-r)=\frac12\int_0^1\Big(\frac1{\lambda(q)}-\frac1{1-q}\Big)\dd q\ \ge0 ,
\end{equation}
where the inequality holds because $\lambda(q)\le1-q$. Thus on $\cU_r$ the functional involves only the solution on $[0,r]$ and the entropy term $\frac12\int_0^r\lambda^{-1}+\frac12\log(1-r)$, in which $\lambda\ge1-r$. For $\gamma=\1_{[0,1]}$ one has $Q=0$, $\CS(\gamma)=0$, and $\cP_\kappa(\gamma)=\alpha\log\Phi(-\kappa)<0$; hence $\cP_*(\kappa)<0$ for every $\kappa$.

\section{Regularity, constant blocks, and the diffusion}\label{II:fun:sec:reg}

We first record the properties of $u$ proved in \Cref{II:app:functional}. All constants in the following lemma depend only on the cutoff $r$, on a bound $K_0\ge|\kappa|$, and on the order of differentiation. They do not depend on $\gamma$ or, for step order parameters, on the number of steps.

\begin{lemma}\label{II:lem:regularity}
Fix $r\in[0,1)$ and $K_0\ge0$. Let $\gamma\in\cU_r$, $|\kappa|\le K_0$, and $u=u_\gamma(\cdot,\cdot\,;\kappa)$.
\begin{enumerate}[label=(\alph*)]
\item \emph{Smoothness.} For every $k\ge0$, $\partial_x^ku$ exists and is continuous on $[0,r]\times\R$, and
\[
u(q,x)=f_r(x)+\frac12\int_q^r\big(u_{xx}+\gamma\,u_x^2\big)(s,x)\dd s\qquad(q\in[0,r],\ x\in\R).
\]
If $\gamma$ is constant on an interval $[s,t)\subset[0,r)$, then $u$ is $C^\infty$ on $[s,t)\times\R$, its derivatives from this block extend continuously to $[s,t]\times\R$, and \eqref{II:fun:pde} holds classically for $s<q<t$, with the corresponding one-sided derivatives at the endpoints.
\item \emph{Growth.} $-C(1+x^2)\le u\le0$, $0<b\le C(1+|x|)$, and $|\partial_x^ku(q,x)|\le C_k(1+|x|^{p_k})$ for every $k\ge1$, where $p_k$ depends only on $k$.
\item \emph{Signs.} $0<c<1/\lambda$, that is, $0<v<1$; and $c_x<0$, that is, $v_x<0$. In particular $u(q,\cdot)$ is increasing and strictly concave.
\item \emph{Behavior at $+\infty$.} For $x\ge\kappa$, $0\ge u(q,x)\ge-C\exp\{-(x-\kappa)^2/(8(1-q))\}$.
\item \emph{Behavior at $-\infty$.} Put
\begin{equation}\label{II:fun:omega}
\omega(q)=\log\lambda(q)-\tfrac12\log\delta-\frac12\int_q^Q\frac{\dd t}{\lambda(t)}-\tfrac12\log(2\pi)\qquad(0\le q<1),
\end{equation}
where for $q>Q$ the integral is oriented, $\int_q^Q=-\int_Q^q$. There are $C,x_\infty$ such that for $q\in[0,r]$ and $x\le\kappa-x_\infty$,
\[
\begin{gathered}
\Big|u(q,x)+\frac{(x-\kappa)^2}{2\lambda(q)}+\log(\kappa-x)-\omega(q)\Big|\le\frac{C}{(\kappa-x)^2},\\
\Big|\lambda(q)b(q,x)-(\kappa-x)-\frac{\lambda(q)}{\kappa-x}\Big|\le\frac C{(\kappa-x)^3}.
\end{gathered}
\]
\item \emph{Continuity in $\gamma$.} For $\gamma,\widetilde\gamma\in\cU_r$ and $k\ge0$,
\[
\big|\partial_x^ku_{\widetilde\gamma}(q,x;\kappa)-\partial_x^ku_{\gamma}(q,x;\kappa)\big|\le C_k\,\|\widetilde\gamma-\gamma\|_{L^1(0,1)}\,(1+|x|^{p_k})\qquad(q\in[0,r]),
\]
where one may take $p_0=2$ and $p_1=1$. Moreover $\cU_r$ is compact in $L^1(0,1)$, and $|\cP_\kappa(\widetilde\gamma;\alpha)-\cP_\kappa(\gamma;\alpha)|\le C(1+\alpha)\|\widetilde\gamma-\gamma\|_{L^1}$. In particular $\cP_\kappa$ is continuous on $\cU_r$, uniformly for $|\kappa|\le K_0$.
\item \emph{Translation.} $u_\gamma(q,x;\kappa)=u_\gamma(q,x-\kappa;0)$.
\end{enumerate}
\end{lemma}

Every $\gamma\in\cU$ belongs to $\cU_r$ for all $r\in[Q,1)$, and by \Cref{II:fun:cutoff} the solution does not depend on $r$. Hence (a)--(e) describe $u$ on all of $[0,1)\times\R$, with constants that are uniform on $[0,r]$. The proofs of (a)--(d), (f), and (g) are in \Cref{II:appA:sec:step,II:appA:sec:cont}. The proof of (e) uses \Cref{II:lem:generator,II:lem:sandwich} below, whose proofs do not use (e), and is given in \Cref{II:appA:sec:asym}. On $[Q,1)$ all statements can be read off from \eqref{II:fun:top}. For instance $\omega(q)=\frac12\log(1-q)-\frac12\log(2\pi)$ there, which is the constant in the expansion $\log\Phi(z)=-\frac12z^2-\log|z|-\log\sqrt{2\pi}+O(z^{-2})$ at $z=(x-\kappa)/\sqrt{1-q}\to-\infty$. Below $Q$ the constant evolves by $\omega'=(1-2\gamma)/(2\lambda)$, which is what \eqref{II:fun:pde} forces on the expansion in (e). The construction of $u$ for general $\gamma$, growth bounds, the non-strict form of the bounds on $c$ in (c), and a local form of the Lipschitz bound (f), for $x$ in bounded sets, are in \cite[Propositions~12 and~13, Lemma~14]{ElAlaouiSellke2022}. The proof of (f) rests on a Feynman--Kac identity for the difference of two solutions (\Cref{II:appA:diff}). This identity and the resulting Lipschitz bound appear in \cite[Lemma~14]{JagannathTobasco2016}, and the Lipschitz bound goes back to Guerra \cite{Guerra2001} (see \cite[Remark~15]{JagannathTobasco2016}).

Next we record the Cole--Hopf description of $u$ on an interval where $\gamma$ is constant, and the monotonicity of $u$ in the order parameter. Together they are the form in which Jensen's inequality enters later chapters.

\begin{lemma}\label{II:fun:colehopf}
Let $\gamma\in\cU$ and $\kappa\in\R$, and write $u=u_\gamma(\cdot,\cdot\,;\kappa)$.
\begin{enumerate}[label=(\alph*)]
\item \emph{Constant blocks.} If $0\le s<t<1$ and $\gamma=m$ on $[s,t)$, then $\lambda(q)=\lambda(t)+m(t-q)$ and $u(q,\cdot)=\cT_{m,t-q}\,u(t,\cdot)$ for $q\in[s,t]$. For $m>0$ this reads $\e^{mu(q,x)}=\E\,\e^{mu(t,x+\sqrt{t-q}\,G)}$, so $\e^{mu}$ solves the backward heat equation on $[s,t]\times\R$.
\item \emph{Comparison.} If $\widetilde\gamma\in\cU$, $q'\in[0,1)$ and $\widetilde\gamma\le\gamma$ on $[q',1]$, then $u_{\widetilde\gamma}(q',\cdot\,;\kappa)\le u_\gamma(q',\cdot\,;\kappa)$. In particular $u_\gamma(q',\cdot\,;\kappa)$ depends only on the restriction of $\gamma$ to $[q',1]$.
\item \emph{Heat lower bound.} For $0\le q\le t<1$ and $x\in\R$, $u(q,x)\ge\E\,u(t,x+\sqrt{t-q}\,G)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) For step order parameters this is the definition \eqref{II:fun:steprec}, after refining the grid so that $s$ and $t$ are grid points. For general $\gamma$ it is obtained in \Cref{II:appA:sec:cont} by passing to the limit along step order parameters equal to $m$ on $[s,t)$. The formula for $\lambda$ follows from $\lambda'=-m$ on $[s,t)$.

(b) Choose $r\in(q',1)$ with $\gamma,\widetilde\gamma\in\cU_r$. \Cref{II:appA:diff}, applied with $\xi=\widetilde\gamma$ and $\widetilde\xi=\gamma$, gives
\[
u_\gamma(q',x;\kappa)-u_{\widetilde\gamma}(q',x;\kappa)=\frac12\,\E\int_{q'}^r(\gamma-\widetilde\gamma)(t)\,b_{\widetilde\gamma}(t,Y_t)^2\dd t\ \ge0,
\]
where $Y$ is the diffusion of that lemma started at $(q',x)$. If $\widetilde\gamma=\gamma$ on $[q',1]$, the inequality holds in both directions.

(c) We may assume $q<t$. Let $\widetilde\gamma=\gamma\1_{[t,1]}$. Then $\widetilde\gamma\in\cU$, $\widetilde\gamma\le\gamma$, and $\widetilde\gamma=\gamma$ on $[t,1]$, so $u_{\widetilde\gamma}(t,\cdot)=u(t,\cdot)$ by (b). By (b), and by (a) applied to $\widetilde\gamma$, which vanishes on $[q,t)$,
\[
u(q,x)\ge u_{\widetilde\gamma}(q,x)=\cT_{0,t-q}\,u(t,\cdot)(x)=\E\,u(t,x+\sqrt{t-q}\,G).
\]
This proves (c).
\end{proof}

We now introduce the diffusion along which all first-order quantities are evaluated. By \Cref{II:lem:regularity}(b),(c), on $[0,r]$ the drift $\gamma(q)b(q,x)$ is Lipschitz in $x$ with constant $(1-r)^{-1}$, since $\partial_x(\gamma b)=-\gamma c$ and $0<c<1/\lambda\le(1-r)^{-1}$, and it has linear growth. Hence for every $\gamma\in\cU$ the equation
\begin{equation}\label{II:fun:X}
\dd X_q=\gamma(q)\,b(q,X_q)\dd q+\dd B_q,\qquad X_0=0,
\end{equation}
driven by a standard Brownian motion $B$, has a unique strong solution on $[0,1)$. We call $X=X^{\gamma,\kappa}$ the \emph{Parisi diffusion} \cite[Theorem~3 and~(17)]{AuffingerChen2015Uniqueness}; for this functional see \cite[(2.8) and (4.13)]{ElAlaouiSellke2022}. For $(s,x)\in[0,1)\times\R$ we write $X^{s,x}$ for the solution on $[s,1)$ started from $X^{s,x}_s=x$. The generator of $X$ acting on smooth functions is
\[
\cL=\partial_q+\tfrac12\partial_{xx}+\gamma\,b\,\partial_x .
\]
Since $b>0$, the drift is nonnegative, and therefore
\begin{equation}\label{II:fun:XgeB}
X_q\ge B_q\qquad\text{and}\qquad X^{s,x}_q\ge x+B_q-B_s\qquad(q\ge s).
\end{equation}

For a general $\gamma$ the function $u$ is not differentiable in $q$ at the discontinuities of $\gamma$, so It\^o's formula along $X$ is used in the integrated form below. Let $\mathscr D$ be the set of functions of the form
\[
g(q,x)=\sum_i\pi_i\big(q,x,\lambda(q),\lambda(q)^{-1}\big)\prod_j\partial_x^{k_{ij}}u(q,x),
\]
finite sums with polynomials $\pi_i$ and integers $k_{ij}\ge0$. For $g\in\mathscr D$ we define $\cL g$ formally: we compute $\partial_q$ of each factor with the rules $\partial_q\partial_x^ku=-\frac12\partial_x^{k+2}u-\frac12\gamma\,\partial_x^k(u_x^2)$ (the $x$-derivatives of \eqref{II:fun:pde}) and $\lambda'=-\gamma$, and add $\frac12g_{xx}+\gamma bg_x$. Since these rules are affine in $\gamma$, we can write $\cL g=\cL_0g+\gamma\,\cL_1g$ with $\cL_0g,\cL_1g\in\mathscr D$ not involving $\gamma$. Where $\gamma$ is constant, $\cL g$ is the classical generator applied to $g$. The formal time derivative is a derivation on $\mathscr D$, and it commutes with $\partial_x$, because the rule for $\partial_q\partial_x^{k+1}u$ is the $x$-derivative of the rule for $\partial_q\partial_x^ku$. Hence the formal generator obeys the product rule and the commutation rule
\begin{equation}\label{II:fun:Lrules}
\cL(fg)=f\,\cL g+g\,\cL f+f_xg_x,\qquad \cL(g_x)=\partial_x(\cL g)+\gamma\,c\,g_x\qquad(f,g\in\mathscr D),
\end{equation}
where the second identity uses $\partial_x(\gamma bg_x)=\gamma bg_{xx}-\gamma cg_x$.

\begin{lemma}\label{II:fun:diffusion}
Fix $r\in[0,1)$, $K_0\ge0$, and $p\ge1$; let $\gamma\in\cU_r$ and $|\kappa|\le K_0$.
\begin{enumerate}[label=(\alph*)]
\item $\E\sup_{s\le q\le r}|X^{s,x}_q|^p\le C(1+|x|^p)$, with $C=C(r,K_0,p)$.
\item If $\widetilde\gamma\in\cU_r$ and $\widetilde X^{s,x}$ is the diffusion of $\widetilde\gamma$ driven by the same Brownian motion, then $\E\sup_{s\le q\le r}|\widetilde X^{s,x}_q-X^{s,x}_q|^p\le C(1+|x|^p)\|\widetilde\gamma-\gamma\|_{L^1}^p$.
\item \emph{It\^o's formula along $X$.} For $g\in\mathscr D$ and $s\le t\le r$,
\[
\E\,g(t,X^{s,x}_t)-g(s,x)=\int_s^t\E\big[\cL_0g+\gamma(q)\cL_1g\big](q,X^{s,x}_q)\dd q,
\]
and $q\mapsto\E h(q,X^{s,x}_q)$ is continuous on $[s,r]$ for every $h\in\mathscr D$. Consequently $e_g(q)=\E g(q,X_q)$ is Lipschitz on $[0,r]$; its right derivative at $q$ is $\E[\cL_0g+\gamma(q)\cL_1g](q,X_q)$ and its left derivative is $\E[\cL_0g+\gamma(q-)\cL_1g](q,X_q)$. If $\gamma$ is constant on $[s',t')$, then $e_g$ is $C^\infty$ on $[s',t']$ (with one-sided derivatives at the endpoints), and its derivatives are obtained by iterating $\cL$ with $\gamma$ frozen at its value on $[s',t')$.
\end{enumerate}
\end{lemma}

The proof is in \Cref{II:appA:sec:ito}. In particular, if $\cL g=0$, then $g(q,X_q)$ is a martingale on $[0,1)$: applying (c) to the diffusion started from $(s,X_s)$ and using the Markov property gives $\E[g(t,X_t)\mid X_s]=g(s,X_s)$ for $s\le t<1$.

The first-order quantities of \Cref{II:fun:sec:gen,II:fun:sec:kkt} are expectations over the law of $X_q$. The following structural fact about this law is used for lower bounds on densities in \Cref{II:sec:depth} and for the control of the top of the support in \Cref{II:sec:compact}. At $q=0$ the law of $X_0$ is a point mass, so the statement concerns $q>0$ only.

\begin{lemma}\label{II:lem:tilted}
Let $\gamma\in\cU$, $\kappa\in\R$, and $q\in(0,1)$. The law of $X_q$ has a density $p_q$ of the form
\begin{equation}\label{II:fun:tilted}
p_q(x)=\e^{\gamma(q)u(q,x)}\,\phi_q(x)\,g_q(x),
\end{equation}
where $g_q:\R\to[0,\infty)$ is nonincreasing. Moreover $g_q\ge1$ and $\e^{\gamma(q)u(q,x)}\ge\Phi\big((x-\kappa)/\sqrt{1-q}\big)$. Consequently
\begin{equation}\label{II:fun:floor}
p_q(x)\ge\Phi\Big(\frac{x-\kappa}{\sqrt{1-q}}\Big)\phi_q(x)\qquad(x\in\R).
\end{equation}
\end{lemma}

\begin{proof}
We divide the proof into three steps. First we compute the density when $\gamma$ is piecewise constant below $q$, then we approximate, and finally we prove the two lower bounds.

\proofstep{1}{$\gamma$ piecewise constant on $[0,q)$.} Suppose that $\gamma=m_j$ on $[t_{j-1},t_j)$ for $0=t_0<\dots<t_n=q$, with $\gamma$ arbitrary on $[q,1]$. On a block $[t_{j-1},t_j]$ with $m_j>0$, the function $H=\e^{m_ju}$ is positive, bounded by one, and solves $H_q+\frac12H_{xx}=0$ by \Cref{II:fun:colehopf}(a). The drift of $X$ on this block is $m_jb=H_x/H$. Thus $X$ is the Doob transform \cite{Doob1957,RevuzYor1999} of Brownian motion by $H$ on this block: for $t_{j-1}\le s<t\le t_j$,
\begin{equation}\label{II:fun:doob}
\Prob\big(X_t\in\dd y\,\big|\,X_s=x\big)=\phi_{t-s}(y-x)\,\frac{H(t,y)}{H(s,x)}\dd y .
\end{equation}
To verify \eqref{II:fun:doob}, fix a bounded continuous $F$ and put $W(s',x)=\E[(FH)(t,x+B_t-B_{s'})]/H(s',x)$ for $s'\in[s,t)$. The numerator solves the backward heat equation, and dividing by $H$ gives $W_{s'}+\frac12W_{xx}+(H_x/H)W_x=0$. Moreover $|W|\le\sup|F|$, because $H(s',x)=\E H(t,x+B_t-B_{s'})$, and $W(s',\cdot)\to F$ locally uniformly as $s'\uparrow t$. It\^o's formula shows that $W(s',X_{s'})$ is a bounded martingale on $[s,t)$, whence $\E[F(X_t)\mid X_s=x]=W(s,x)$ by bounded convergence. If $m_j=0$, \eqref{II:fun:doob} holds with $H\equiv1$.

By the Markov property and \eqref{II:fun:doob}, the vector $(X_{t_1},\dots,X_{t_n})$ has the density
\[
\prod_{j=1}^n\phi_{t_j-t_{j-1}}(x_j-x_{j-1})\,\e^{m_j(u_j-u_{j-1})},\qquad x_0=0,\quad u_j=u(t_j,x_j).
\]
The product of the Gaussian factors is the density of $(B_{t_1},\dots,B_{t_n})$. Put $m_{n+1}=\gamma(q)$. Summation by parts gives
\[
\sum_{j=1}^nm_j(u_j-u_{j-1})=\gamma(q)\,u_n-m_1u(0,0)+\sum_{j=1}^n(m_{j+1}-m_j)(-u_j).
\]
Given $B_q=x$, the vector $(B_{t_1},\dots,B_{t_n})$ has the law of $(\beta^x_1,\dots,\beta^x_n)$, where
\[
\beta_j^x=\frac{t_j}{q}\,x+\Big(B_{t_j}-\frac{t_j}qB_q\Big)
\]
is the Brownian bridge representation; in particular $\beta^x_n=x$, and the bridge $B_{t_j}-\frac{t_j}qB_q$ does not depend on $x$. Integrating out $x_1,\dots,x_{n-1}$ therefore gives \eqref{II:fun:tilted} with
\[
g_q(x)=\e^{-m_1u(0,0)}\,\E\exp\Big(\sum_{j=1}^n(m_{j+1}-m_j)\big(-u(t_j,\beta_j^x)\big)\Big).
\]
Since $m_{j+1}\ge m_j$, $u(t_j,\cdot)$ is increasing by \Cref{II:lem:regularity}(c), and $\beta^x_j$ is nondecreasing in $x$, every summand in the exponent is nonincreasing in $x$. Hence $g_q$ is nonincreasing.

\proofstep{2}{General $\gamma$.} For partitions $0=t_0<\dots<t_n=q$ of $[0,q]$ with mesh tending to zero, let $\gamma_n(t)=\gamma(t_j)$ on $[t_j,t_{j+1})$ and $\gamma_n=\gamma$ on $[q,1]$. Then $\gamma_n\in\cU$ and $\|\gamma_n-\gamma\|_{L^1}\to0$. Moreover $\gamma_n(q)=\gamma(q)$ and, by \Cref{II:fun:colehopf}(b), $u_{\gamma_n}(q,\cdot)=u(q,\cdot)$. By Step~1 the law of $X^n_q$ (the diffusion of $\gamma_n$ at time $q$) has density $\mathfrak p g_n$ with $\mathfrak p=\e^{\gamma(q)u(q,\cdot)}\phi_q$ and $g_n$ nonincreasing, and by \Cref{II:fun:diffusion}(b), $X^n_q\to X_q$ in $L^2$. Put $\mathfrak P(x)=\int_{-\infty}^x\mathfrak p>0$. Monotonicity gives $g_n(x)\mathfrak P(x)\le\int_{-\infty}^x\mathfrak p g_n\le1$, so $\sup_ng_n\le1/\mathfrak P(x_0)$ on $[x_0,\infty)$. By Helly's selection theorem and a diagonal argument, a subsequence converges pointwise on $\R$ to a nonincreasing function $g\ge0$. For continuous $F$ with compact support in $(x_0,\infty)$, dominated convergence gives $\E F(X^n_q)=\int F\mathfrak p g_n\to\int F\mathfrak p g$, while $\E F(X^n_q)\to\E F(X_q)$. Hence the law of $X_q$ coincides with $\mathfrak p g\dd x$ on every half-line $(x_0,\infty)$, and therefore on $\R$.

\proofstep{3}{The lower bounds.} Since $u\le0$ and $g_q$ is nonincreasing, for every $x$
\[
\Prob(X_q>x)=\int_x^\infty \e^{\gamma(q)u}\phi_q\,g_q\le g_q(x)\,\Prob(B_q>x),
\]
while $\Prob(X_q>x)\ge\Prob(B_q>x)$ by \eqref{II:fun:XgeB}. Hence $g_q\ge1$. For the second bound put $m=\gamma(q)$. For $q\ge Q$ equality holds by \eqref{II:fun:top}, so let $q<Q$. The order parameter $\widetilde\gamma=\gamma\1_{[0,q)}+m\1_{[q,Q)}+\1_{[Q,1]}$ belongs to $\cU$, satisfies $\widetilde\gamma\le\gamma$ on $[q,1]$, and equals $m$ on $[q,Q)$ and $1$ on $[Q,1]$. Put $Y=x+\sqrt{Q-q}\,G$. By \Cref{II:fun:colehopf}(b),(a) and \eqref{II:fun:top}, and since $0\le m\le1$ and $\Phi\le1$,
\[
\e^{mu(q,x)}\ge\e^{mu_{\widetilde\gamma}(q,x)}=\E\,\Phi\Big(\frac{Y-\kappa}{\sqrt\delta}\Big)^m\ge\E\,\Phi\Big(\frac{Y-\kappa}{\sqrt\delta}\Big)=\Phi\Big(\frac{x-\kappa}{\sqrt{1-q}}\Big).
\]
For $m=0$ the first three expressions equal one. Combining with $g_q\ge1$ gives \eqref{II:fun:floor}.
\end{proof}

In the Brownian-bridge representation of \cite[Proposition~7.1]{LopattoFRSB} for the SK model, the terminal datum is even and the transformed density is even and log-concave. Here the solution is increasing in $x$, and the conclusion is that $g_q$ is nonincreasing, which gives the density floor \eqref{II:fun:floor}.

Finally, the Parisi equation is the Hamilton--Jacobi--Bellman equation of a stochastic control problem \cite{JagannathTobasco2016,Chen2017Variational}. We use this representation for step coefficients and for a class of terminal data that contains $f_r$ and the quadratic penalty $-\frac12(k-x)_+^2$ of the zero-temperature functional. Let $\mathfrak F$ be the set of $f\in C^1(\R)$ such that $f\le0$, $f$ is nondecreasing and concave, $f'$ is Lipschitz, and $f(x)\ge-C_f(1+x^2)$ for a constant $C_f$. For $T>0$, a nondecreasing right-continuous step function $\xi:[0,T)\to[0,\infty)$ and $f\in\mathfrak F$, let $\Upsilon=\Upsilon_{\xi,f}$ be defined on $[0,T]\times\R$ by \eqref{II:fun:steprec} with $r$ replaced by $T$, $f_r$ by $f$, and $\gamma$ by $\xi$. A \emph{control} is a progressively measurable process $\theta$ on $[0,T]$ with $\theta=0$ almost everywhere on $\{\xi=0\}$ and $\E\int_0^T\theta_q^2/\xi(q)\dd q<\infty$, with the convention $0/0=0$.

\begin{lemma}\label{II:fun:control}
In this setting, $\Upsilon$ and $\Upsilon_x$ are continuous on $[0,T]\times\R$, $\Upsilon$ is smooth and satisfies $\Upsilon_q=-\frac12(\Upsilon_{xx}+\xi\Upsilon_x^2)$ on each open interval of constancy of $\xi$, and
\[
\begin{gathered}
\E f(x+\sqrt{T-q}\,G)\le\Upsilon(q,x)\le0,\qquad 0\le\Upsilon_x(q,x)\le C(1+|x|),\\
0\le-\Upsilon_{xx}\le\Lip(f').
\end{gathered}
\]
These bounds hold for $0\le q<T$; the first two also hold at $q=T$, while the curvature bound at $T$ is understood almost everywhere in $x$. For every control $\theta$ and $x\in\R$,
\begin{equation}\label{II:fun:controlineq}
\Upsilon(0,x)\ge\E f\Big(x+B_T+\int_0^T\theta_q\dd q\Big)-\frac12\E\int_0^T\frac{\theta_q^2}{\xi(q)}\dd q ,
\end{equation}
with equality for the feedback control $\theta^*_q=\xi(q)\Upsilon_x(q,X^*_q)$, where $X^*$ is the unique strong solution of $\dd X^*_q=\xi(q)\Upsilon_x(q,X^*_q)\dd q+\dd B_q$, $X^*_0=x$. Moreover $\Upsilon_x(q,X^*_q)$ is a square-integrable martingale on $[0,T]$ with terminal value $f'(X^*_T)$.
\end{lemma}

The feedback control $\theta^*$ need not be bounded. It is square integrable because $\Upsilon_x$ has linear growth and $X^*$ has moments of all orders. The proof is in \Cref{II:appA:sec:control}. For a step order parameter $\gamma\in\cU_r$ with $r>0$, the lemma applies with $T=r$, $\xi=\gamma$, and $f=f_r$, and then $\Upsilon=u_\gamma(\cdot,\cdot\,;\kappa)$ and $X^*=X$ when $x=0$. For the SK and mixed $p$-spin models, Auffinger and W.-K.\ Chen proved the control representation with the Bou\'e--Dupuis formula \cite[Theorem~3]{AuffingerChen2015Uniqueness}, \cite{BoueDupuis1998}, and Jagannath and Tobasco proved it by dynamic programming \cite[Lemma~18]{JagannathTobasco2016}.

\section{Generator identities and the sandwich inequality}\label{II:fun:sec:gen}

The first-order optimality conditions are expressed through expectations of derivatives of $u$ along $X$. We collect the identities for these expectations here. Besides $b,c,v$ we use the function
\begin{equation}\label{II:fun:psi}
\psi(q,x)=\lambda(q)\,b(q,x)+x-\kappa ,
\end{equation}
which is harmonic for $\cL$, and the scalar functions of $q\in[0,1)$
\begin{equation}\label{II:fun:scalars}
\begin{gathered}
D(q)=\alpha\E b(q,X_q)^2-\int_0^q\frac{\dd t}{\lambda(t)^2},\qquad S(q)=\alpha\E v(q,X_q)^2,\qquad \chi(q)=\frac{\alpha\E v(q,X_q)-1}{\lambda(q)},\\
w(q)=\alpha\E\big[v(1-v)\big](q,X_q),\qquad \cN(q)=\E\,v_x(q,X_q)^2,\qquad \widetilde B(q)=\E\big[v^2(1-v)\big](q,X_q).
\end{gathered}
\end{equation}
Thus $S=\alpha\lambda^2\E c(q,X_q)^2$, and $\cN>0$ and $\widetilde B>0$ by \Cref{II:lem:regularity}(c). For $K\in\R$ put
\begin{equation}\label{II:fun:Sigma}
\Sigma(q;K)=\E\Big[v_{xx}^2+4K(3v-1)v_x^2+2K^2v^2(1-v)(1-3v)\Big](q,X_q),\qquad \widetilde x(q)=\frac{\lambda(q)\cN(q)}{2\widetilde B(q)} .
\end{equation}

\begin{lemma}\label{II:lem:generator}
Let $\gamma\in\cU$ and $\kappa\in\R$.
\begin{enumerate}[label=(\alph*)]
\item With $K=\gamma/\lambda$, in the sense of the formal generator of \Cref{II:fun:diffusion} (and classically where $\gamma$ is constant),
\[
\begin{gathered}
\cL u=\tfrac12\gamma\,b^2,\qquad \cL b=0,\qquad \cL c=\gamma\,c^2,\qquad \cL c_x=3\gamma\,c\,c_x,\qquad \cL\psi=0,\\
\cL v=-K\,v(1-v),\qquad \cL v_x=K(3v-1)v_x,\qquad \cL v_{xx}=K\big(3v_x^2+(4v-1)v_{xx}\big).
\end{gathered}
\]
\item $\psi_x=1-v\in(0,1)$ and $\psi_{xx}=-v_x>0$, so $\psi(q,\cdot)$ is increasing and strictly convex for every $q\in[0,1)$. The processes $b(q,X_q)$ and $\psi(q,X_q)$ are martingales on $[0,1)$: for $0\le s\le t<1$, $b(s,x)=\E b(t,X^{s,x}_t)$ and $\psi(s,x)=\E\psi(t,X^{s,x}_t)$. For $s\le Q$ this gives
\begin{equation}\label{II:fun:psirep}
\psi(s,x)=\E\,\psi(Q,X^{s,x}_Q)=\sqrt\delta\,\E\,\Rbar\Big(\frac{X^{s,x}_Q-\kappa}{\sqrt\delta}\Big)\ \ge\ \sqrt\delta\,\Rbar\Big(\frac{\sqrt\delta\,(x-\kappa)}{\lambda(s)}\Big)>0 ,
\end{equation}
and $b(0,0)=\delta^{-1/2}\E R(Z)$ with $Z=(X_Q-\kappa)/\sqrt\delta$. On $[Q,1)$, $\psi=\sqrt{1-q}\,\Rbar\big((x-\kappa)/\sqrt{1-q}\big)>0$.
\item The functions $\E b(q,X_q)^2$, $S$, $\E v(q,X_q)$, $\chi$, $w$, $\cN$, and $\widetilde B$ are Lipschitz on $[0,r]$ for every $r<1$, and the following hold.
\begin{enumerate}[label=(\roman*)]
\item $\frac{\dd}{\dd q}\E b(q,X_q)^2=\E c(q,X_q)^2$, a continuous function. Hence $D\in C^1([0,1))$ and $D'=(S-1)/\lambda^2$.
\item $S/\lambda^2=\alpha\E c(q,X_q)^2$ is nondecreasing on $[0,1)$.
\item $q\mapsto\E v(q,X_q)$ is absolutely continuous with $\frac{\dd}{\dd q}\E v(q,X_q)=-\frac{\gamma(q)}{\lambda(q)}\E[v(1-v)](q,X_q)$ for almost every $q$, and $\chi'=\gamma D'$ almost everywhere.
\item At every $q\in[0,1)$ the functions $S$, $\cN$, and $\widetilde B$ have right derivatives
\[
\begin{gathered}
S'(q+)=\alpha\big(\cN(q)-2K\widetilde B(q)\big),\qquad \cN'(q+)=\E\big[v_{xx}^2+2K(3v-1)v_x^2\big](q,X_q),\\
\widetilde B'(q+)=\E\big[(1-3v)v_x^2-Kv^2(1-v)(2-3v)\big](q,X_q),
\end{gathered}
\]
with $K=\gamma(q)/\lambda(q)$, and left derivatives given by the same formulas with $K=\gamma(q-)/\lambda(q)$.
\item $S-1=\lambda\chi-w$.
\end{enumerate}
\item If $\gamma=m$ on $[s,t)$ with $0\le s<t<1$, then $S\in C^\infty([s,t])$ with one-sided derivatives at the endpoints, and with $K=m/\lambda(q)$,
\[
S'=\alpha\big(\cN-2K\widetilde B\big)=\frac{2\alpha\widetilde B}{\lambda}\,(\widetilde x-m),\qquad S''=\alpha\,\Sigma(q;K).
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The function $u$ belongs to $\mathscr D$, and \eqref{II:fun:pde} gives $\cL u=u_q+\frac12u_{xx}+\gamma bu_x=\frac12\gamma b^2$. By the commutation rule in \eqref{II:fun:Lrules},
\[
\cL b=\partial_x\big(\tfrac12\gamma b^2\big)+\gamma cb=\gamma bb_x+\gamma bc=0,
\]
because $b_x=-c$. Next $\cL c=-\cL(b_x)=-\partial_x(\cL b)-\gamma cb_x=\gamma c^2$, and $\cL c_x=\partial_x(\gamma c^2)+\gamma c\,c_x=3\gamma c\,c_x$. Since $\lambda'=-\gamma$, $\cL v=-\gamma c+\lambda\gamma c^2=-Kv(1-v)$. The identities for $v_x$ and $v_{xx}$ follow from \eqref{II:fun:Lrules} and $\gamma c=Kv$:
\[
\cL v_x=-K(1-2v)v_x+Kv\,v_x=K(3v-1)v_x,\qquad \cL v_{xx}=K\big(3v_x^2+(3v-1)v_{xx}\big)+Kv\,v_{xx}.
\]
Finally $\cL(x-\kappa)=\gamma b$, so $\cL\psi=-\gamma b+\lambda\cL b+\gamma b=0$. These are identities between formal expressions affine in $\gamma$, that is, they hold separately for the parts $\cL_0$ and $\cL_1$; they are valid classically where $\gamma$ is constant.

(b) $\psi_x=\lambda b_x+1=1-v$ and $\psi_{xx}=-v_x$; the signs come from \Cref{II:lem:regularity}(c). Since $b$ and $\psi$ belong to $\mathscr D$ and have zero formal generator, \Cref{II:fun:diffusion}(c) applied to the diffusion started at $(s,x)$ gives the martingale identities. At $q=Q$, \eqref{II:fun:topderiv} gives $\psi(Q,x)=\sqrt\delta\,\Rbar((x-\kappa)/\sqrt\delta)$ and $b(Q,x)=R((x-\kappa)/\sqrt\delta)/\sqrt\delta$, which yields the equality in \eqref{II:fun:psirep} and the formula for $b(0,0)$. In particular $\psi>0$, since $\Rbar>0$. For the lower bound, let $M_q=(X^{s,x}_q-\kappa)/\lambda(q)$ for $q\in[s,Q]$. It\^o's formula and $\lambda'=-\gamma$ give
\begin{equation}\label{II:fun:Mq}
\dd M_q=\frac{\gamma(q)}{\lambda(q)^2}\,\psi(q,X^{s,x}_q)\dd q+\frac{\dd B_q}{\lambda(q)} .
\end{equation}
The drift is nonnegative because $\psi>0$, and the martingale part has a deterministic bounded integrand. Hence $\E M_Q\ge M_s=(x-\kappa)/\lambda(s)$. Since $\lambda(Q)=\delta$, we have $(X^{s,x}_Q-\kappa)/\sqrt\delta=\sqrt\delta M_Q$, and Jensen's inequality for the convex increasing function $\Rbar$ gives the lower bound. The formula on $[Q,1)$ is \eqref{II:fun:topderiv}.

(c) By \Cref{II:fun:diffusion}(c) each of the listed functions is Lipschitz on $[0,r]$; for $\chi$ also use $\lambda\ge1-r$. By \eqref{II:fun:Lrules}, $\cL(b^2)=2b\cL b+b_x^2=c^2$ contains no factor $\gamma$, so $\E b^2$ is $C^1$ with derivative $\E c^2$, which is continuous by \Cref{II:fun:diffusion}(c). As $S=\alpha\lambda^2\E c^2$, this gives $D'=\alpha\E c^2-\lambda^{-2}=(S-1)/\lambda^2$, which is (i). Next $\cL(c^2)=2c\cL c+c_x^2=2\gamma c^3+c_x^2\ge0$, so the Lipschitz function $\E c^2$ has a nonnegative right derivative everywhere and is nondecreasing; this is (ii). By (a), $\cL v=-Kv(1-v)$, which gives the derivative of $\E v$ at every continuity point of $\gamma$, hence almost everywhere. Then, using $(1/\lambda)'=\gamma/\lambda^2$,
\[
\chi'=\frac{\alpha\frac{\dd}{\dd q}\E v}{\lambda}+\frac{\gamma(\alpha\E v-1)}{\lambda^2}=\frac{\gamma}{\lambda^2}\big(-\alpha\E[v(1-v)]+\alpha\E v-1\big)=\frac{\gamma(S-1)}{\lambda^2}=\gamma D'
\]
almost everywhere, which is (iii). For (iv), (a) and \eqref{II:fun:Lrules} give
\[
\begin{gathered}
\cL(v^2)=v_x^2-2Kv^2(1-v),\qquad \cL(v_x^2)=v_{xx}^2+2K(3v-1)v_x^2,\\
\cL(v^3)=3v\,v_x^2-3Kv^3(1-v),
\end{gathered}
\]
and $\widetilde B=\E v^2-\E v^3$. Since each of these expressions is affine in $\gamma$ through $K$, \Cref{II:fun:diffusion}(c) gives the one-sided derivatives. Identity (v) is $\lambda\chi-w=\alpha\E v-1-\alpha\E v+\alpha\E v^2$.

(d) On $[s,t)$ we have $\lambda'=-m$, so $K'=K^2$. By \Cref{II:fun:diffusion}(c) the functions $S$, $\cN$, and $\widetilde B$ are $C^\infty$ on $[s,t]$, and their derivatives are given by (c)(iv) with $\gamma=m$. The first formula for $S'$ is (c)(iv), and the second is its rewriting with \eqref{II:fun:Sigma}. Differentiating $S'/\alpha=\cN-2K\widetilde B$ and using $K'=K^2$,
\begin{align*}
\frac{S''}\alpha={}&\E v_{xx}^2+2K\E[(3v-1)v_x^2]-2K^2\widetilde B\\
&-2K\E[(1-3v)v_x^2]+2K^2\E[v^2(1-v)(2-3v)]=\Sigma(q;K),
\end{align*}
since $2-3v-1=1-3v$. This proves (d).
\end{proof}

The identities $\cL b=0$ and $\cL c=\gamma c^2$ in (a) are the hard-wall forms of \cite[Lemma~2]{AuffingerChen2015Uniqueness}, and the one-sided derivatives in (c)(iv) are the analogue of \cite[Proposition~3]{AuffingerChenProperties}. The process $X_q+\lambda(q)b(q,X_q)$ is the conditional expectation of the terminal position in \cite[(3.19)]{ElAlaouiSellke2022}, and (b) extends the positivity $\psi(q,X_q)\ge0$ at levels $q\ge Q$ of \cite[Lemma~10]{ElAlaouiSellke2022} to all levels.

The next inequality compares $b\psi$ with $v$. It is the main pointwise tool for the rescaled analysis of later chapters: it controls $v$, $b$, and $\psi$ far from $\kappa$ in terms of the single parameter $1-q$.

\begin{lemma}\label{II:lem:sandwich}
Let $\gamma\in\cU$ and $\kappa\in\R$, and write $\tau=1-q$.
\begin{enumerate}[label=(\alph*)]
\item For $(q,x)\in[0,1)\times\R$,
\begin{equation}\label{II:fun:sandwich}
v\le b\,\psi\le\frac\tau\lambda\,v .
\end{equation}
The upper inequality is equivalent to $F:=\tau c-\lambda b^2-(x-\kappa)b=\tau c-b\psi\ge0$. More precisely, for $q\le Q$,
\[
\begin{gathered}
b\psi-v=\E\int_q^Q\big[(1-\gamma)\,c\,(1-v)\big](t,X^{q,x}_t)\dd t,\\
F(q,x)=\E\int_q^Q\big[(\lambda-\gamma\tau)\,c^2\big](t,X^{q,x}_t)\dd t ,
\end{gathered}
\]
and both $b\psi-v$ and $F$ vanish on $[Q,1)$. The function $F$ satisfies $\cL F=(\gamma\tau-\lambda)c^2\le0$.
\item For $q\in[0,1)$: $0<\psi(q,x)\le\tau/(\kappa-x)$ for $x<\kappa$; $0<\lambda b(q,x)\le\tau/(x-\kappa)$ for $x>\kappa$; $\psi(q,\kappa)=\lambda b(q,\kappa)\le\sqrt\tau$, and $\psi(q,\kappa)\ge2\phi_0\sqrt\delta$ if $q\le Q$;
\[
\big|v(q,x)-\1_{\{x<\kappa\}}\big|\le\min\Big\{1,\frac{4\tau}{(x-\kappa)^2}\Big\};
\]
and
\[
\int_{-\infty}^\kappa(1-v)(q,x)\dd x=\int_\kappa^\infty v(q,x)\dd x=\psi(q,\kappa),\qquad \int_\R\big(v(q,x)-\1_{\{x<\kappa\}}\big)\dd x=0 .
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The product rule \eqref{II:fun:Lrules} and \Cref{II:lem:generator}(a) give $\cL(b\psi)=b_x\psi_x=-c(1-v)$, hence
\[
\cL(v-b\psi)=-\frac\gamma\lambda v(1-v)+c(1-v)=(1-\gamma)\,c\,(1-v),
\]
because $\frac\gamma\lambda v=\gamma c$. Similarly, $\tau'=-1$ and $\lambda'=-\gamma$ give
\[
\cL(\tau c)=-c+\gamma\tau c^2,\qquad \cL(\lambda b^2)=-\gamma b^2+\lambda c^2,\qquad \cL\big((x-\kappa)b\big)=\gamma b^2-c,
\]
so $\cL F=(\gamma\tau-\lambda)c^2$, which is nonpositive because $\lambda(q)=\int_q^1\gamma\ge\gamma(q)\tau$. On $[Q,1)$, \eqref{II:fun:topderiv} and $\lambda=\tau$ give $b\psi=R\Rbar=V=v$ and $F=V-R\Rbar=0$. The functions $v-b\psi$ and $F$ belong to $\mathscr D$, so \Cref{II:fun:diffusion}(c) on $[q,Q]$, started at $(q,x)$, gives the two representations. Their integrands are nonnegative, since $\gamma\le1$, $c>0$, $v<1$, and $\lambda\ge\gamma\tau$. This proves \eqref{II:fun:sandwich}, the upper bound being $F\ge0$, because $\tau c=\frac\tau\lambda v$.

(b) Put $f=\lambda b$, so that $f_x=-v<0$, $f>0$, $\psi=f+x-\kappa$ and, by \eqref{II:fun:sandwich}, $f\psi=\lambda b\psi\le\tau v<\tau$. For $x<\kappa$, $f=\psi+\kappa-x>\kappa-x$ since $\psi>0$, so $\psi\le\tau/f\le\tau/(\kappa-x)$. For $x>\kappa$, $\psi>x-\kappa$, so $f\le\tau/(x-\kappa)$. At $x=\kappa$, $\psi=f$ and $\psi^2\le\tau$. The lower bound $\psi(q,\kappa)\ge\sqrt\delta\,\Rbar(0)=2\phi_0\sqrt\delta$ for $q\le Q$ is \eqref{II:fun:psirep}. For $x<\kappa$ let $x'=(x+\kappa)/2$. By convexity of $\psi$ and $\psi>0$,
\[
1-v(q,x)=\psi_x(q,x)\le\frac{\psi(q,x')}{x'-x}\le\frac{2\tau}{\kappa-x}\cdot\frac2{\kappa-x}.
\]
For $x>\kappa$ let $x'=(x+\kappa)/2$. Since $v$ is decreasing in $x$,
\[
v(q,x)\,(x-x')\le\int_{x'}^xv=f(x')-f(x)\le f(x')\le\frac{2\tau}{x-\kappa}.
\]
Together with $0<v<1$ this proves the bound on $|v-\1_{\{x<\kappa\}}|$. Finally, $\psi_x=1-v$ and $\psi(q,x)\to0$ as $x\to-\infty$ give $\int_{-\infty}^\kappa(1-v)=\psi(q,\kappa)$, and $f_x=-v$ and $f(q,x)\to0$ as $x\to\infty$ give $\int_\kappa^\infty v=f(q,\kappa)=\psi(q,\kappa)$. The difference of the two identities is the last one; all integrals converge absolutely by the bound on $|v-\1_{\{x<\kappa\}}|$.
\end{proof}

\section{First variation and the obstacle conditions}\label{II:fun:sec:kkt}

We now differentiate $\cP_\kappa$ along segments in $\cU_r$. The derivative has the form of a transport cost for the \emph{obstacle potential}
\begin{equation}\label{II:fun:H}
\cH(t)=\cH_\gamma(t)=-\frac12\int_0^tD(q)\dd q\qquad(0\le t<1).
\end{equation}
By \Cref{II:lem:generator}(c), $\cH\in C^2([0,1))$, $\cH'=-D/2$, and $\cH''=(1-S)/(2\lambda^2)$. Since $D(0)=\alpha b(0,0)^2>0$, $\cH$ is strictly decreasing near $0$.

\begin{proposition}\label{II:prop:kkt}
Let $\alpha>0$ and $\kappa\in\R$.
\begin{enumerate}[label=(\alph*)]
\item \emph{First variation.} Let $r\in[0,1)$ and $\gamma,\widetilde\gamma\in\cU_r$. Then
\begin{equation}\label{II:fun:variation}
\frac{\dd}{\dd\vartheta}\cP_\kappa\big(\gamma+\vartheta(\widetilde\gamma-\gamma)\big)\Big|_{\vartheta=0+}=\frac12\int_0^r(\widetilde\gamma-\gamma)(q)\,D(q)\dd q=\int_{[0,r]}\cH\dd\mu_{\widetilde\gamma}-\int_{[0,r]}\cH\dd\mu_\gamma ,
\end{equation}
where $D$ and $\cH$ are those of $\gamma$.
\item \emph{Minimizers at a fixed cutoff.} Let $r\in(0,1)$ and let $\gamma$ minimize $\cP_\kappa$ over $\cU_r$. Then $\supp\mu_\gamma\subset\argmin_{[0,r]}\cH$ and $0\notin\supp\mu_\gamma$. Every $t\in\supp\mu_\gamma$ with $t<r$ satisfies $D(t)=0$ and $S(t)\le1$. Moreover $D(Q)\ge0$, with $D(Q)=0$ and $S(Q)\le1$ if $Q<r$, and
\[
\int_0^Q\gamma(q)D(q)\dd q=0 .
\]
\item \emph{Global minimizers and KKT points.} We call $\gamma\in\cU$ a \emph{KKT point} of $\cP_\kappa$ if $\supp\mu_\gamma\subset\argmin_{[0,r]}\cH_\gamma$ for some $r\in(Q,1)$. If $\gamma$ minimizes $\cP_\kappa$ over $\cU$, then for every $r\in(Q,1)$, $\gamma$ minimizes $\cP_\kappa$ over $\cU_r$ and $\supp\mu_\gamma\subset\argmin_{[0,r]}\cH$; in particular $\gamma$ is a KKT point, and
\[
\cH(t)\ge\cH(Q)\quad(0\le t<1),\qquad \cH=\cH(Q)\ \text{on}\ \supp\mu_\gamma ,
\]
that is, $\supp\mu_\gamma\subset\argmin_{[0,1)}\cH$. If $\gamma$ is a KKT point (in particular, if $\gamma$ is a global minimizer), then $0<q_0\le Q<1$, and $D(t)=0$ and $S(t)\le1$ for every $t\in\supp\mu_\gamma$; in particular $D(q_0)=D(Q)=0$. Moreover, on $[0,q_0)$ one has $\gamma=0$, $X_q=B_q$, and $\lambda=\lambda(0)$; $S$ is strictly increasing on $[0,q_0]$, and $D>0$ on $[0,q_0)$.
\item \emph{The scalar $\chi$.} If $\gamma$ is a KKT point (in particular, a global minimizer), then $\chi(q)=\chi(0)+\gamma(q)D(q)$ for every $q\in[0,1)$. In particular $\chi$ is constant on $[0,q_0]\cup\supp\mu_\gamma$.
\end{enumerate}
\end{proposition}

The conditions in (b)--(c) are necessary conditions only. The inequality $S\le1$ at support points uses that each support point minimizes $\cH$; it does not follow from $D=0$ on the support alone. For a global minimizer the conditions are obtained in $\cU_r$ with $Q<r<1$, so that every support point is interior to $[0,r]$. Part (d) and \Cref{II:lem:gap} below use only the KKT property, so they apply to every KKT point. For this functional, El Alaoui and Sellke computed the first variation at a minimizer whose support is an interval, in directions supported on that interval, and deduced $D=0$ and $S=1$ there \cite[Proposition~16]{ElAlaouiSellke2022}. Here (a) holds at every $\gamma\in\cU_r$ in every direction of $\cU_r$, and (b)--(c) hold for every global minimizer and every KKT point, with no assumption on the support. The first-order and obstacle conditions are the analogues of known conditions for other models. For mixed $p$-spin models, Jagannath and Tobasco proved the first-variation formula and the obstacle condition \cite[Lemma~3.2 and Proposition~1.1]{JagannathTobasco2017}, and conditions on the support appear in the work of Talagrand \cite{TalagrandParisiMeasures}, Auffinger and W.-K.\ Chen \cite[Theorem~5]{AuffingerChenProperties}, and W.-K.\ Chen \cite[Theorem~2 and Proposition~1]{Chen2017Variational}. For spherical models, where the Crisanti--Sommers term enters as here, the obstacle condition appears in the work of Talagrand \cite[Proposition~2.1]{Talagrand2006Spherical}, Jagannath and Tobasco \cite{JagannathTobasco2017Spherical}, and Auffinger and W.-K.\ Chen \cite[Proposition~4]{AuffingerChenProperties}.

\begin{proof}
(a) Put $\gamma_\vartheta=\gamma+\vartheta(\widetilde\gamma-\gamma)$, which lies in the convex set $\cU_r$ for $\vartheta\in[0,1]$. \Cref{II:appA:diff}, applied with $\xi=\gamma$ and $\widetilde\xi=\gamma_\vartheta$ at $(q,x)=(0,0)$, gives
\[
u_{\gamma_\vartheta}(0,0)-u_\gamma(0,0)=\frac\vartheta2\int_0^r(\widetilde\gamma-\gamma)(q)\,\E\,b_\gamma(q,Y^\vartheta_q)^2\dd q ,
\]
where $Y^\vartheta$ solves $\dd Y^\vartheta_q=\frac12\gamma_\vartheta(q)(b_{\gamma_\vartheta}+b_\gamma)(q,Y^\vartheta_q)\dd q+\dd B_q$ with $Y^\vartheta_0=0$. By \Cref{II:lem:regularity}(b) and (f) with $k=1$, this drift differs from the drift $\gamma b_\gamma$ of $X$ by at most $C\vartheta\big(|\widetilde\gamma-\gamma|(q)+\|\widetilde\gamma-\gamma\|_{L^1}\big)(1+|y|)$, and it is Lipschitz in $y$ with constant $(1-r)^{-1}$. The Gronwall bound \eqref{II:appA:gronwall} and \Cref{II:fun:diffusion}(a) give $\E\sup_{q\le r}|Y^\vartheta_q-X_q|^2\le C\vartheta^2$. Since $|\partial_x(b_\gamma^2)|=2b_\gamma c_\gamma\le C(1+|x|)$, it follows that $\E b_\gamma(q,Y^\vartheta_q)^2\to\E b_\gamma(q,X_q)^2$ uniformly in $q\in[0,r]$ as $\vartheta\downarrow0$. Hence the derivative of the energy term $\alpha u_{\gamma_\vartheta}(0,0)$ at $\vartheta=0+$ is $\frac\alpha2\int_0^r(\widetilde\gamma-\gamma)\E b(q,X_q)^2\dd q$. By \eqref{II:fun:entropy} the entropy term is $\CS(\gamma_\vartheta)=\frac12\int_0^r\lambda_{\gamma_\vartheta}^{-1}+\frac12\log(1-r)$, with $\lambda_{\gamma_\vartheta}=\lambda_\gamma+\vartheta(\lambda_{\widetilde\gamma}-\lambda_\gamma)\ge1-r$ and $\lambda_{\widetilde\gamma}(q)-\lambda_\gamma(q)=\int_q^r(\widetilde\gamma-\gamma)$. Differentiating under the integral and applying Fubini's theorem, its derivative is
\[
-\frac12\int_0^r\frac1{\lambda(q)^2}\int_q^r(\widetilde\gamma-\gamma)(s)\dd s\dd q=-\frac12\int_0^r(\widetilde\gamma-\gamma)(s)\int_0^s\frac{\dd q}{\lambda(q)^2}\dd s .
\]
Adding the two derivatives gives the first equality in \eqref{II:fun:variation}, by the definition \eqref{II:fun:scalars} of $D$. For the second, let $\pi$ be a probability measure on $[0,r]$ with distribution function $F_\pi$. By Fubini's theorem,
\[
\int_0^rF_\pi(q)D(q)\dd q=\int_{[0,r]}\int_s^rD(q)\dd q\dd\pi(s)=2\int_{[0,r]}\big(\cH(s)-\cH(r)\big)\dd\pi(s).
\]
Apply this with $\pi=\mu_{\widetilde\gamma}$ and $\pi=\mu_\gamma$, whose distribution functions on $[0,r]$ are $\widetilde\gamma$ and $\gamma$, and subtract.

(b) Since $\gamma$ minimizes over the convex set $\cU_r$, the right derivative in \eqref{II:fun:variation} is nonnegative for every $\widetilde\gamma\in\cU_r$. Taking $\widetilde\gamma=\1_{[t,1]}$ with $t\in[0,r]$, so that $\mu_{\widetilde\gamma}$ is the point mass at $t$, gives $\cH(t)\ge\int\cH\dd\mu_\gamma$. Hence $\min_{[0,r]}\cH\ge\int\cH\dd\mu_\gamma\ge\min_{[0,r]}\cH$, so $\cH=\min_{[0,r]}\cH$ $\mu_\gamma$-almost everywhere, and by continuity on $\supp\mu_\gamma$. Because $\cH'(0)<0$ and $r>0$, the point $0$ is not a minimum point, so $0\notin\supp\mu_\gamma$. A support point $t\in(0,r)$ is an interior minimum point of the $C^2$ function $\cH$, so $\cH'(t)=0$ and $\cH''(t)\ge0$, that is, $D(t)=0$ and $S(t)\le1$. Since $Q\in\supp\mu_\gamma$, this applies to $Q$ if $Q<r$. If $Q=r$, minimality at the right endpoint gives $\cH'(r)\le0$, that is, $D(Q)\ge0$. Finally, by Fubini's theorem and the constancy of $\cH$ on $\supp\mu_\gamma$,
\[
\int_0^Q\gamma(q)D(q)\dd q=\int_{[0,Q]}\int_s^QD(q)\dd q\dd\mu_\gamma(s)=2\int\big(\cH(s)-\cH(Q)\big)\dd\mu_\gamma(s)=0 .
\]

(c) If $\gamma$ is a global minimizer and $r\in(Q,1)$, then $\gamma\in\cU_r\subset\cU$, so $\gamma$ minimizes over $\cU_r$, and (b) gives $\supp\mu_\gamma\subset\argmin_{[0,r]}\cH$ and $\cH(Q)=\min_{[0,r]}\cH$. As $r\in(Q,1)$ is arbitrary, $\cH\ge\cH(Q)$ on $[0,1)$, and $\cH=\cH(Q)$ on $\supp\mu_\gamma$. Now let $\gamma$ be a KKT point, with $r\in(Q,1)$ as in the definition. Since $r>0$ and $\cH'(0)<0$, the point $0$ does not minimize $\cH$ on $[0,r]$, so $0\notin\supp\mu_\gamma$ and $q_0>0$. Every support point $t$ lies in $(0,Q]\subset(0,r)$ and is therefore an interior minimum point of $\cH$ on $[0,r]$; hence $D(t)=0$ and $S(t)\le1$, as in (b). For $q<q_0$, $\gamma(q)=\mu_\gamma([0,q])=0$, so the drift in \eqref{II:fun:X} vanishes, $X_q=B_q$, and $\lambda(q)=\lambda(0)$. By \Cref{II:lem:generator}(c)(iv), $S'(q+)=\alpha\cN(q)>0$ for $q\in[0,q_0)$. A continuous function with positive right derivative is strictly increasing, so $S$ is strictly increasing on $[0,q_0]$. Hence $S<S(q_0)\le1$ on $[0,q_0)$, so $D'<0$ there, and $D>D(q_0)=0$ on $[0,q_0)$.

(d) By \Cref{II:lem:generator}(c)(iii), $\chi(q)-\chi(0)=\int_0^q\gamma D'\dd t$. The integration by parts formula for the right-continuous function $\gamma$ of bounded variation and the $C^1$ function $D$ reads
\[
\gamma(q)D(q)-\gamma(0)D(0)=\int_{(0,q]}D\dd\mu_\gamma+\int_0^q\gamma(t)D'(t)\dd t .
\]
Here $\gamma(0)=\mu_\gamma(\{0\})=0$ because $0\notin\supp\mu_\gamma$, and the Stieltjes integral vanishes because $D=0$ on $\supp\mu_\gamma$ by (c). Hence $\chi(q)-\chi(0)=\gamma(q)D(q)$. The right side vanishes on $[0,q_0)$, where $\gamma=0$, and on $\supp\mu_\gamma$, where $D=0$.
\end{proof}

A gap of the support is an interval on which $\gamma$ is constant. On such an interval the obstacle conditions force a critical point of $S$ with a sign condition on $S''$, which by \Cref{II:lem:generator}(d) is a sign condition on $\Sigma$. This is the mechanism by which gaps are excluded in \Cref{II:sec:frsb}. For the SK model, Zhou excluded gaps of the support through the first-order conditions at their endpoints \cite{ZhouFRSB}, and Lopatto added a sign condition inside the gap \cite[Section~9]{LopattoFRSB}; \Cref{II:lem:gap} combines the two.

\begin{lemma}\label{II:lem:gap}
Let $\gamma$ be a KKT point of $\cP_\kappa$ in the sense of \Cref{II:prop:kkt}(c), with $r\in(Q,1)$ as in the definition; for instance, let $\gamma$ be a global minimizer.
\begin{enumerate}[label=(\alph*)]
\item Let $p<p'$ be points of $\supp\mu_\gamma$ with $(p,p')\cap\supp\mu_\gamma=\emptyset$. Then $\gamma=m:=\gamma(p)$ on $[p,p')$, with $0<m<1$. Moreover $D(p)=D(p')=0$, $S(p)\le1$, $S(p')\le1$, $\cH\ge\cH(p)=\cH(p')$ on $[p,p']$, $\lambda(q)=\lambda(p')+m(p'-q)$ on $[p,p']$, and $S\in C^\infty([p,p'])$. There is $x^*\in(p,p')$ with
\[
S(x^*)\ge1,\qquad S'(x^*)=0,\qquad S''(x^*)\le0;
\]
equivalently, $\widetilde x(x^*)=m$ and $\Sigma\big(x^*;m/\lambda(x^*)\big)\le0$. If $D$ does not vanish identically on $[p,p']$, then $x^*$ can be taken to be a maximum point of $S$ on $[p,p']$, and $S(x^*)>1$. If $D\equiv0$ on $[p,p']$, then $S\equiv1$, $\widetilde x\equiv m$, and $\Sigma(\cdot\,;m/\lambda)\equiv0$ on $[p,p']$.
\item If $[c_1,c_2]\subset\supp\mu_\gamma$ with $c_1<c_2$, then $D=0$ and $S=1$ on $[c_1,c_2]$, $\gamma=\widetilde x$ on $[c_1,c_2)$, and $\gamma(q-)=\widetilde x(q)$ for $q\in(c_1,c_2]$. In particular $\gamma$ is continuous on $(c_1,c_2)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Since $\mu_\gamma((p,p'))=0$, $\gamma$ is constant on $[p,p')$. As $p\in\supp\mu_\gamma$ and $\mu_\gamma((p,p'))=0$, every interval $(p-\varepsilon,p]$ has positive mass, so $m=\gamma(p)>0$. As $p'\in\supp\mu_\gamma$, $\mu_\gamma([p',1])>0$ and $m=1-\mu_\gamma([p',1])<1$. The statements about $D$ and $S$ at $p,p'$ are \Cref{II:prop:kkt}(c). Since $p,p'\in\supp\mu_\gamma\subset\argmin_{[0,r]}\cH$ and $[p,p']\subset[0,Q]\subset[0,r]$, we have $\cH\ge\cH(p)=\cH(p')$ on $[p,p']$. The formula for $\lambda$ follows from $\lambda'=-m$. Smoothness of $S$ is \Cref{II:lem:generator}(d) with $[s,t]=[p,p']$. Put $\mathcal G=\cH-\cH(p)\ge0$ on $[p,p']$, so $\mathcal G(p)=\mathcal G(p')=0$ and $\mathcal G'=-D/2$. If $\mathcal G\equiv0$, then $D\equiv0$ and $D'=(S-1)/\lambda^2\equiv0$, so $S\equiv1$ and $S'\equiv S''\equiv0$ on $[p,p']$; \Cref{II:lem:generator}(d) and $\widetilde B>0$ give $\widetilde x\equiv m$ and $\Sigma(\cdot\,;m/\lambda)\equiv0$. Otherwise $\mathcal G$ has a positive maximum at some $s_M\in(p,p')$. The mean value theorem gives $t_1\in(p,s_M)$ and $t_2\in(s_M,p')$ with $\mathcal G'(t_1)>0>\mathcal G'(t_2)$, that is, $D(t_1)<0<D(t_2)$, and then $x_2\in(t_1,t_2)$ with $D'(x_2)>0$, that is, $S(x_2)>1$. Since $S(p),S(p')\le1$, the maximum of $S$ on $[p,p']$ exceeds $1$ and is attained at an interior point $x^*$, where $S'(x^*)=0$ and $S''(x^*)\le0$. The equivalent form follows from \Cref{II:lem:generator}(d) with $K=m/\lambda$ and $\widetilde B>0$.

(b) By \Cref{II:prop:kkt}(c), $D=0$ on $[c_1,c_2]$; hence $D'=0$ and $S=1$ there. For $q\in[c_1,c_2)$ the right derivative of $S$ vanishes, and \Cref{II:lem:generator}(c)(iv) gives $\cN(q)=2\frac{\gamma(q)}{\lambda(q)}\widetilde B(q)$, that is, $\gamma(q)=\widetilde x(q)$. The left derivative at $q\in(c_1,c_2]$ gives $\gamma(q-)=\widetilde x(q)$ in the same way. Since $\widetilde x$ is continuous, so is $\gamma$ on $(c_1,c_2)$.
\end{proof}

\section{The value identity, the slope in the margin, and weak top stability}\label{II:fun:sec:value}

The rest of this chapter studies the variational problem $\cP_*(\kappa)=\inf_{\gamma\in\cU}\cP_\kappa(\gamma)$.
\Cref{II:fun:sec:value,II:fun:sec:thresholds} contain the value identity (\Cref{II:lem:value}), the universal
slope bound (\Cref{II:lem:slope}), weak top stability (\Cref{II:lem:weaktop}), the existence of minimizers
(\Cref{II:fun:existence}), the finiteness of the critical margin (\Cref{II:fun:finite}) and the divergence of
$\cP_*$ at the critical margin (\Cref{II:fun:critical}). They appear with the same statements in Part~I, \Cref{I:fun:value,I:fun:slope,I:fun:top,I:fun:existence,I:fun:finite,I:fun:critical}, and we refer to Part~I, \Cref{I:sec:hardwall}, for their proofs. \Cref{II:fun:sec:J} introduces the
zero-temperature functional $J^k$, compares $\cP_\kappa$ with it through an order-preserving rescaling
of the Cole--Hopf recursion (\Cref{II:fun:compare}), identifies $\kc$ with the threshold of $J^k$
(\Cref{II:thm:kJ}), and records the slack of $J^k$ below $\kc$ (\Cref{II:fun:slack}), which enters the
top-gap bound of \Cref{II:sec:apriori}. \Cref{II:fun:sec:rates} proves that $\cP_*(\kc-\eta)$ is of
logarithmic order in $\eta$ for $\alpha>2$ (\Cref{II:fun:rates}); no later chapter uses it, and it enters only
the consequences for the random model stated in \Cref{II:sec:intro-results}.

\paragraph{Conventions.} Throughout the rest of this chapter $\alpha>0$ is fixed. For
$\kappa\in\R$ and $\gamma\in\cU$ we use the notation of \Cref{II:def:orderparam}: $Q=Q_\gamma$,
$\delta=1-Q$, $\lambda=\lambda_\gamma$, $u=u_\gamma(\cdot,\cdot\,;\kappa)$, $b=\partial_xu$,
$c=-\partial_{xx}u$, and $v=\lambda c$. The diffusion $X$ of \eqref{II:fun:X} is driven by the Brownian
motion $B$, and $D$ and $S$ are the functions of \eqref{II:fun:scalars}. When the order parameter or the
margin varies, we write $u_\gamma(q,x;\kappa)$ as in \Cref{II:def:orderparam}, and
$b_{\gamma,\kappa}=\partial_xu_\gamma(\cdot,\cdot\,;\kappa)$, $c_{\gamma,\kappa}$, and so on. The \emph{normalized top
position} is
\[
 Z=\frac{X_Q-\kappa}{\sqrt\delta},\qquad\text{so that}\qquad u(Q,X_Q)=\log\Phi(Z),\qquad
 b(Q,X_Q)=\frac{R(Z)}{\sqrt\delta}
\]
by \eqref{II:fun:top} and \eqref{II:fun:topderiv}, and $\sqrt\delta\,b(0,0)=\E R(Z)$ by
\Cref{II:lem:generator}(b). Here and below, $G$ is a standard Gaussian variable independent of $B$. Besides \Cref{II:fun:gauss}(c) we use the following shifted form of
the Gaussian tail bound: for every $t\in\R$ and $\theta>0$, with $\log_+y=\max\{\log y,0\}$,
\begin{equation}\label{II:fun:tailshift}
 \log\Phi(-t)\ge-\frac12(t+\theta)_+^2-\log_+\frac1\theta-2 .
\end{equation}
Indeed, if $t\le0$ the left side is at least $\log\frac12>-2$. If $t>0$, then
$\frac12(t+\theta)^2\ge\frac12t^2+\theta t$, and by \Cref{II:fun:gauss}(c) it suffices to show
$\log(1+t)\le\theta t+\log_+(1/\theta)$. For $\theta\ge1$ this follows from $\log(1+t)\le t$; for
$\theta<1$ the concave function $t\mapsto\log(1+t)-\theta t$ is maximal at $t=1/\theta-1$, where it
equals $\log(1/\theta)-1+\theta<\log(1/\theta)$. Part~I, \eqref{I:hw:tailshift}, states the same bound with
$-\log\Phi(-1)<2$ in place of $2$.

The next identity expresses $\cP_\kappa(\gamma)$ through the terminal law of $X$ and the function $D$.
For a minimizer the $D$-terms vanish or have a sign, and the identity then bounds the top gap $\delta$
from below by the value.

\begin{lemma}\label{II:lem:value}
For every $\kappa\in\R$ and $\gamma\in\cU$,
\begin{equation}\label{II:fun:valueid}
 \cP_\kappa(\gamma)=\frac12\log\delta+\alpha\E h(Z)-\frac\delta2D(Q)
 -\frac12\int_0^Q\gamma(q)D(q)\dd q .
\end{equation}
If $r\in[0,1)$ and $\gamma$ minimizes $\cP_\kappa$ over $\cU_r$, then
$\int_0^Q\gamma D\dd q=0$ and $D(Q)\ge0$, with $D(Q)=0$ if $Q<r$; consequently
\begin{equation}\label{II:fun:valueineq}
 \cP_\kappa(\gamma)<\frac12\log\delta .
\end{equation}
If $\gamma$ minimizes $\cP_\kappa$ over $\cU$, then $D(Q)=0$ and
$\cP_\kappa(\gamma)=\frac12\log\delta+\alpha\E h(Z)$.
\end{lemma}

\begin{proof}
This is Part~I, \Cref{I:fun:value}.
\end{proof}

We next study the dependence on the margin. By \Cref{II:lem:regularity}(g), changing $\kappa$ translates
$u$, so $\partial_\kappa$ acts as $-\partial_x$. The next lemma bounds the slope $b(0,0)$ for every
order parameter, which is what makes it usable for near-minimizers and constrained minimizers alike.
Its upper bound follows from the inequality $F\ge0$ of \Cref{II:lem:sandwich}(a) at $(q,x)=(0,0)$ and
from $v<1$.

\begin{lemma}\label{II:lem:slope}
Let $C_\kappa=\frac12\big(\kappa+\sqrt{\kappa^2+4}\big)$. For every $\gamma\in\cU$ and
$\kappa\in\R$,
\begin{equation}\label{II:fun:slope}
 \E(\kappa-B_Q)_+\le\lambda(0)\,b(0,0)<C_\kappa .
\end{equation}
The map $\kappa\mapsto\cP_\kappa(\gamma)$ is twice continuously differentiable, with
$\partial_\kappa\cP_\kappa(\gamma)=-\alpha b(0,0)<0$ and
$\partial_\kappa^2\cP_\kappa(\gamma)=-\alpha c(0,0)<0$; in particular it is strictly decreasing
and strictly concave. Consequently $\cP_*$, as a function with values in $[-\infty,0)$, is
nonincreasing and concave, and $\kappa\mapsto b_{\gamma,\kappa}(0,0)$ is increasing.
\end{lemma}

\begin{proof}
This is Part~I, \Cref{I:fun:slope}.
\end{proof}

We use the lemma mostly through the tangent-line inequality: by concavity, for every $\gamma\in\cU$ and
all margins $k,k'$,
\begin{equation}\label{II:fun:tangent}
 \cP_{k'}(\gamma)\le\cP_k(\gamma)-\alpha\,b_{\gamma,k}(0,0)\,(k'-k).
\end{equation}

When the support of $\mu_\gamma$ has more than one point, the curvature $S$ at the top cannot be small;
this is the content of the next lemma. Together with \Cref{II:lem:slope} it bounds the mass $\lambda(0)$ of
a minimizer by a multiple of $\sqrt\delta$.

\begin{lemma}\label{II:lem:weaktop}
Let $\kappa\in\R$ and $r\in[0,1)$, and let $\gamma$ minimize $\cP_\kappa$ over $\cU_r$. If
$\mu_\gamma$ has more than one support point, then $\alpha>1$ and
\[
 S(Q)\ge s_\alpha:=\min\Big\{\frac12,\frac1{16\alpha}\Big\}.
\]
Moreover, every $\gamma\in\cU$ satisfies, at every margin $\kappa$,
\begin{equation}\label{II:fun:topslope}
 \sqrt\delta\,b(0,0)\ge\frac{S(Q)}{2\alpha}.
\end{equation}
Consequently, every minimizer $\gamma$ of $\cP_\kappa$ over $\cU_r$ satisfies
\begin{equation}\label{II:fun:lambdatop}
 \lambda(0)\le\max\Big\{1,\frac{2\alpha C_\kappa}{s_\alpha}\Big\}\sqrt\delta .
\end{equation}
\end{lemma}

\begin{proof}
This is Part~I, \Cref{I:fun:top}.
\end{proof}

\section{The critical margin and existence of minimizers}\label{II:fun:sec:thresholds}

By \Cref{II:lem:slope}, $\cP_*(\cdot\,;\alpha)$ is nonincreasing. By \eqref{II:fun:P} and $u\le0$,
$\cP_\kappa(\gamma;\alpha)$ and $\cP_*(\kappa;\alpha)$ are nonincreasing in $\alpha$. The \emph{critical
margin} is
\begin{equation}\label{II:fun:kc}
 \kc(\alpha)=\sup\{\kappa\in\R:\cP_*(\kappa;\alpha)>-\infty\}.
\end{equation}
Thus $\cP_*>-\infty$ on $(-\infty,\kc)$ and $\cP_*=-\infty$ on $(\kc,\infty)$, and $\alpha\mapsto\kc(\alpha)$
is nonincreasing. For $r\in[0,1)$ we write
\begin{equation}\label{II:fun:constrained}
 \cP_*^r(\kappa)=\min_{\gamma\in\cU_r}\cP_\kappa(\gamma)
\end{equation}
for the constrained minimum, which is attained because $\cU_r$ is compact and $\cP_\kappa$ is continuous
on it (\Cref{II:lem:regularity}(f)). Since the classes $\cU_r$ increase with $r$ and their union is $\cU$,
$\cP_*^r(\kappa)$ decreases to $\cP_*(\kappa)$ as $r\uparrow1$. Also $\cP_*^0(\kappa)=\alpha\log\Phi(-\kappa)<0$,
since $\cU_0=\{\1_{[0,1]}\}$; in particular $\cP_*(\kappa)<0$.

\begin{theorem}\label{II:fun:existence}
Let $\kappa\in\R$ with $\cP_*(\kappa)>-\infty$. Then the infimum defining $\cP_*(\kappa)$ is
attained. Every minimizer $\gamma$ satisfies
\[
 1-Q_\gamma>\e^{2\cP_*(\kappa)},
\]
that is, every minimizer lies in $\cU_r$ with $r=1-\e^{2\cP_*(\kappa)}\in(0,1)$, and the set of
minimizers is compact in $L^1([0,1])$.
\end{theorem}

\begin{proof}
This is Part~I, \Cref{I:fun:existence}.
\end{proof}

The theorem concerns minimizers. It does not assert that the tops of an arbitrary minimizing sequence
stay away from one: adding a vanishing mass near one changes the top without changing the $L^1$ limit.

For the replica-symmetric order parameter $\1_{[q,1]}$, $0\le q<1$, the order parameter vanishes on $[0,q)$, so
$X=B$ there and $\lambda=1-q$ on $[0,q]$. Hence
\begin{equation}\label{II:fun:PRS}
 \PRS_\kappa(q):=\cP_\kappa(\1_{[q,1]})=\alpha\E\log\Phi\Big(\frac{\sqrt q\,G-\kappa}{\sqrt{1-q}}\Big)
 +\frac q{2(1-q)}+\frac12\log(1-q).
\end{equation}

\begin{proposition}\label{II:fun:finite}
For every $\alpha>0$,
\[
 -\infty<\kc(\alpha)\le\kRS(\alpha)<\infty,
\]
where $\kRS(\alpha)$ is the unique solution of $\alpha\,m(\kRS)=1$. In particular $\kc(\alpha)<0$
if $\alpha>2$.
\end{proposition}

\begin{proof}
This is Part~I, \Cref{I:fun:finite}.
\end{proof}

The bound $\kc\le\kRS$ comes from the limit $q\uparrow1$ in \eqref{II:fun:PRS}: if $\alpha m(\kappa)>1$, then
$\PRS_\kappa(q)\to-\infty$ as $q\uparrow1$. This is the limit in which Gardner computed the
replica-symmetric capacity \cite{Gardner1988}. For this functional, El Alaoui and Sellke made the same
observation in the remark after \cite[Conjecture~1]{ElAlaouiSellke2022}.

\begin{theorem}\label{II:fun:critical}
For every $\alpha>0$ the function $\cP_*$ is finite, nonincreasing, concave, and continuous on
$(-\infty,\kc)$, and $\cP_*(\kappa)=-\infty$ for $\kappa\ge\kc$. More precisely, with
$C_*=C_{\kc}$, for all sufficiently small $\eta>0$,
\begin{equation}\label{II:fun:critbound}
 \cP_*(\kc-\eta)\le\frac12\log\eta+\frac12\log(2\alpha C_*)+\frac12 .
\end{equation}
\end{theorem}

\begin{proof}
This is Part~I, \Cref{I:fun:critical}.
\end{proof}

\section{The zero-temperature functional}\label{II:fun:sec:J}

The critical margin also has a zero-temperature characterization, which is used to certify bounds on
$\kc$ in \Cref{II:sec:rs}. It involves the Parisi equation with a quadratic terminal penalty in place of
$\log\Phi$. Zero-temperature Parisi functionals were introduced for the ground state energy of mixed
$p$-spin models by Auffinger and W.-K.\ Chen \cite{AuffingerChen2017GroundState}, and for spherical models
by W.-K.\ Chen and Sen \cite{ChenSen2017Spherical} and by Jagannath and Tobasco
\cite{JagannathTobasco2017Spherical}; see also \cite{JagannathSen2021}. For the negative perceptron, the
quadratic penalty is the boundary condition of the jamming limit in the replica analysis of Franz and Parisi
\cite[(15)]{FranzParisi2016}; see also \cite{FPSUZ2017}. For $k\in\R$ let
\[
 f_k(x)=-\frac12(k-x)_+^2 ,
\]
which belongs to the class $\mathfrak F$ of \Cref{II:fun:control}, with $f_k'(x)=(k-x)_+$. For $T>0$ let
$\mathfrak X_T$ be the set of bounded, nondecreasing, right-continuous functions
$\xi:[0,T)\to[0,\infty)$, and put $\mathfrak X=\mathfrak X_1$; the values of $\xi$ may exceed one. For a
step function $\xi\in\mathfrak X_T$ let $\Upsilon=\Upsilon^k_{T,\xi}=\Upsilon_{\xi,f_k}$ be the solution
of the recursion of \Cref{II:fun:control}, that is, of
\begin{equation}\label{II:fun:quadpde}
 \Upsilon_q=-\frac12\big(\Upsilon_{xx}+\xi\,\Upsilon_x^2\big),\qquad\Upsilon(T,x)=f_k(x),
\end{equation}
and for general $\xi\in\mathfrak X_T$ let $\Upsilon^k_{T,\xi}$ be the $L^1$-limit of step approximations
(\Cref{II:fun:quad}(a)). Define
\begin{equation}\label{II:fun:J}
 J^k_T(\xi)=\alpha\,\Upsilon^k_{T,\xi}(0,0)+\frac12\int_0^T\frac{\dd q}{\Lambda_\xi(q)},\qquad
 \Lambda_\xi(q)=1+\int_q^T\xi(t)\dd t,\qquad J^k=J^k_1 ,
\end{equation}
and the thresholds
\begin{align*}
 \kJ(\alpha)&=\inf\{k:\ J^k(\xi)<0\ \text{for some }\xi\in\mathfrak X\},\\
 \kappa^0_{\mathrm c}(\alpha)&=\inf\{k:\ J^k(\xi)<0\ \text{for some step function }\xi\in\mathfrak X\}.
\end{align*}
If $k<\kJ$, then $J^k(\xi)\ge0$ for every $\xi\in\mathfrak X$.

Two elementary properties of the Cole--Hopf step $\cT_{m,s}$ of \eqref{II:fun:recursion} drive this
section. Let $m\ge0$, $s>0$, and let $g$ be bounded above with $g(x)\ge-C(1+x^2)$. For $K>0$ and
$T>0$,
\begin{equation}\label{II:fun:onestep}
 K\,\cT_{m,s}g=\cT_{m/K,s}(Kg),\qquad
 \frac1T(\cT_{m,s}g)(\sqrt T\,y)=\cT_{Tm,s/T}\,g^\sharp(y),\quad g^\sharp(y)=\frac1Tg(\sqrt T\,y).
\end{equation}
The first identity is \eqref{II:fun:Tprops}. For the second, if $m>0$ the right side equals
$(Tm)^{-1}\log\E\exp\{m\,g(\sqrt T\,y+\sqrt s\,G)\}$, which is the left side, and if $m=0$ both sides
equal $T^{-1}\E g(\sqrt T\,y+\sqrt s\,G)$. By the first identity, multiplying the terminal datum by $K$
and dividing all coefficients by $K$ multiplies the solution of the recursion by $K$. By the second,
rescaling time by $T$ and space by $\sqrt T$ maps a recursion on $[0,T]$ to a recursion on $[0,1]$.
Together with the monotonicity in \eqref{II:fun:Tprops}, these identities are all that the comparison of
$\cP_\kappa$ with $J^k$ requires.

\begin{lemma}\label{II:fun:quad}
Let $T>0$, $M>0$, and $K_0\ge0$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item For step functions $\xi,\widetilde\xi\in\mathfrak X_T$ with $\xi,\widetilde\xi\le M$ and for
 $\abs k\le K_0$,
 \[
 \begin{gathered}
 \abs{\Upsilon^k_{T,\widetilde\xi}(q,x)-\Upsilon^k_{T,\xi}(q,x)}\le C(1+x^2)\norm{\widetilde\xi-\xi}_{L^1(0,T)},\\
 \abs{J^k_T(\widetilde\xi)-J^k_T(\xi)}\le C(1+\alpha)\norm{\widetilde\xi-\xi}_{L^1(0,T)},
 \end{gathered}
 \]
 with $C=C(T,M,K_0)$. Hence $\Upsilon^k_{T,\xi}$ and $J^k_T(\xi)$ extend uniquely to all
 $\xi\in\mathfrak X_T$, continuously in $L^1$ on $\{\xi\le M\}$.
\item For $\xi\in\mathfrak X$ and $k<k'$,
 \[
 \frac\alpha{\Lambda_\xi(0)}\int_k^{k'}m_1(t)\dd t\ \le\ J^k(\xi)-J^{k'}(\xi)\ \le\ \alpha\int_k^{k'}m_1(t)\dd t .
 \]
 In particular $k\mapsto J^k(\xi)$ is continuous and strictly decreasing. For step functions $\xi$,
 $k\mapsto J^k(\xi)$ is continuously differentiable with $\partial_kJ^k(\xi)=-\alpha\,\partial_x\Upsilon^k_{1,\xi}(0,0)$.
\item \emph{Brownian scaling.} For $\xi\in\mathfrak X_T$ put $\widetilde\xi(t)=T\xi(Tt)$ on $[0,1)$. Then
 $J^k_T(\xi)=T\,J^{k/\sqrt T}(\widetilde\xi)$.
\item $\kJ(\alpha)=\kappa^0_{\mathrm c}(\alpha)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The datum $f_k$ belongs to $\mathfrak F$, with $f_k(x)\ge-(K_0^2+x^2)$ and $\Lip(f_k')=1$. Hence
\Cref{II:appA:diff} gives the first bound, with $C$ depending only on $T$, $M$, and $K_0$. Since
$\Lambda_\xi,\Lambda_{\widetilde\xi}\ge1$ and $\abs{\Lambda_{\widetilde\xi}-\Lambda_\xi}\le\norm{\widetilde\xi-\xi}_{L^1}$,
the entropy terms differ by at most $\frac T2\norm{\widetilde\xi-\xi}_{L^1}$. Every $\xi\in\mathfrak X_T$ with
$\xi\le M$ is the $L^1$-limit of the nondecreasing step functions $\xi_n\le M$ that equal $\xi(jT/n)$ on
$[jT/n,(j+1)T/n)$; the two bounds show that $\Upsilon^k_{T,\xi_n}$ and $J^k_T(\xi_n)$ are Cauchy
sequences whose limits do not depend on the approximating sequence, and the bounds pass to the limit.

(b) Let $\xi$ be a step function, and let $X^*$ be the optimal process of \Cref{II:fun:control} with
$T=1$, $f=f_k$, and $x=0$. Then $M_q=\partial_x\Upsilon^k_{1,\xi}(q,X^*_q)\ge0$ is a martingale with
$M_1=(k-X^*_1)_+$. Write $X^*_1=B_1+\Delta$ with $\Delta=\int_0^1\xi(q)M_q\dd q\ge0$, so that
$\E\Delta=M_0\int_0^1\xi=M_0(\Lambda_\xi(0)-1)$. Since $(k-X^*_1)_+\le(k-B_1)_+\le(k-X^*_1)_++\Delta$,
taking expectations gives $M_0\le m_1(k)\le\Lambda_\xi(0)M_0$. The recursion commutes with translations
and $f_k(x)=f_0(x-k)$, so $\Upsilon^k_{1,\xi}(0,0)=\Upsilon^0_{1,\xi}(0,-k)$; since
$\partial_x\Upsilon^0_{1,\xi}$ is continuous (\Cref{II:fun:control}), $k\mapsto\Upsilon^k_{1,\xi}(0,0)$ is
continuously differentiable with derivative $-M_0=-\partial_x\Upsilon^k_{1,\xi}(0,0)$. Hence
$-\alpha m_1(k)\le\partial_kJ^k(\xi)\le-\alpha m_1(k)/\Lambda_\xi(0)$, and integrating over $[k,k']$ gives (b)
for step functions. By (a) and the continuity of $\xi\mapsto\Lambda_\xi(0)$ in $L^1$, (b) extends to all
$\xi\in\mathfrak X$.

(c) Let $\xi$ be a step function, equal to $m_j$ on $[t_j,t_{j+1})$. Then $\widetilde\xi$ equals $Tm_j$ on
$[t_j/T,t_{j+1}/T)$, and $f_k^\sharp(y)=T^{-1}f_k(\sqrt T\,y)=f_{k/\sqrt T}(y)$. Applying the second
identity in \eqref{II:fun:onestep} to the steps of the recursion, from the last to the first, gives
$T^{-1}\Upsilon^k_{T,\xi}(Tt,\sqrt T\,y)=\Upsilon^{k/\sqrt T}_{1,\widetilde\xi}(t,y)$ at the breakpoints
$t=t_j/T$, and in particular at $t=0$. The substitution $q=Tt$ and
$\Lambda_\xi(Tt)=1+\int_t^1T\xi(Ts)\dd s=\Lambda_{\widetilde\xi}(t)$ give
$\frac12\int_0^T\Lambda_\xi^{-1}\dd q=\frac T2\int_0^1\Lambda_{\widetilde\xi}^{-1}\dd t$. This proves (c) for step
functions. For general $\xi$ it follows from (a), since
$\norm{\widetilde\xi_1-\widetilde\xi_2}_{L^1(0,1)}=\norm{\xi_1-\xi_2}_{L^1(0,T)}$ and $\widetilde\xi\le T\norm\xi_\infty$.

(d) Since step functions belong to $\mathfrak X$, $\kJ\le\kappa^0_{\mathrm c}$. Conversely, if $J^k(\xi)<0$ for some $\xi\in\mathfrak X$ with
$\xi\le M$, then by (a) the same holds for a nondecreasing step function $\xi_n\le M$ close to $\xi$ in
$L^1$, and $\xi_n$ can be taken right-continuous.
\end{proof}

The comparison with $\cP_\kappa$ rests on the terminal data. By \Cref{II:fun:gauss}(c) and
\eqref{II:fun:tailshift} with $t=(\kappa-x)/\sqrt\delta$ and $\theta=\rho/\sqrt\delta$, for $\delta>0$,
$\rho>0$, and $x\in\R$,
\begin{equation}\label{II:fun:termcmp}
 f_{\kappa+\rho}(x)-\delta\Big(2+\log_+\frac{\sqrt\delta}\rho\Big)\le\delta\log\Phi\Big(\frac{x-\kappa}{\sqrt\delta}\Big)
 \le f_\kappa(x),
\end{equation}
because $\delta t_+^2=(\kappa-x)_+^2$ and $\delta(t+\theta)_+^2=(\kappa+\rho-x)_+^2$. Multiplying the hard-wall
datum by $\delta$ therefore turns it into the quadratic penalty, up to a shift of the margin and an
additive error of order $\delta$.

\begin{lemma}\label{II:fun:compare}
Let $\kappa\in\R$ and $\gamma\in\cU$ with $Q>0$, and put $\xi_\gamma=\gamma/\delta$ on $[0,Q)$. Then
\begin{equation}\label{II:fun:cmpupper}
 \cP_\kappa(\gamma)\le\frac{J^\kappa_Q(\xi_\gamma)}\delta-\frac12\log\frac1\delta ,
\end{equation}
and, for every $\rho>0$,
\begin{equation}\label{II:fun:cmprho}
 \cP_\kappa(\gamma)\ge\frac{J^{\kappa+\rho}_Q(\xi_\gamma)}\delta+\frac12\log\delta
 -\alpha\Big(2+\log_+\frac{\sqrt\delta}\rho\Big).
\end{equation}
In particular,
\begin{equation}\label{II:fun:cmpshift}
 \cP_\kappa(\gamma)\ge\frac{J^{\kappa+\rho}_Q(\xi_\gamma)}\delta+\frac12\log\delta-2\alpha\qquad
 \text{for every }\rho\ge\sqrt\delta .
\end{equation}
Moreover $J^k_Q(\xi_\gamma)=Q\,J^{k/\sqrt Q}(\widetilde\xi_\gamma)$ for every $k\in\R$, where
$\widetilde\xi_\gamma(t)=Q\gamma(Qt)/\delta$ for $t\in[0,1)$.
\end{lemma}

\begin{proof}
The function $\xi_\gamma$ belongs to $\mathfrak X_Q$ and is bounded by $1/\delta$. Since
$\Lambda_{\xi_\gamma}(q)=1+\delta^{-1}\int_q^Q\gamma=\lambda(q)/\delta$, the entropy terms satisfy exactly
\begin{equation}\label{II:fun:entid}
 \frac12\int_0^Q\frac{\dd q}{\lambda(q)}=\frac1\delta\cdot\frac12\int_0^Q\frac{\dd q}{\Lambda_{\xi_\gamma}(q)} .
\end{equation}
It remains to prove
\begin{equation}\label{II:fun:energycmp}
 \Upsilon^{\kappa+\rho}_{Q,\xi_\gamma}(0,0)-\delta\Big(2+\log_+\frac{\sqrt\delta}\rho\Big)\le\delta\,u(0,0)
 \le\Upsilon^\kappa_{Q,\xi_\gamma}(0,0);
\end{equation}
multiplying by $\alpha/\delta$ and adding \eqref{II:fun:entid} and $\frac12\log\delta$ gives \eqref{II:fun:cmpupper}
and \eqref{II:fun:cmprho}, and \eqref{II:fun:cmpshift} is the case $\sqrt\delta/\rho\le1$ of \eqref{II:fun:cmprho}.

Suppose first that $\gamma$ is a step order parameter. Then $\gamma\in\cU_Q$, and $u$ is obtained on $[0,Q]$ from
the datum $f_Q(x)=\log\Phi((x-\kappa)/\sqrt\delta)$ at time $Q$ by the recursion \eqref{II:fun:steprec} with the
blocks of $\gamma$. By the first identity in \eqref{II:fun:onestep} with $K=\delta$, applied to the steps from
the last to the first, $\delta u(0,\cdot)$ is obtained from the datum $\delta f_Q$ at time $Q$ by the
recursion with the coefficients $\gamma/\delta=\xi_\gamma$. The recursion with these coefficients is
nondecreasing in its datum and commutes with the addition of constants \eqref{II:fun:Tprops}, and
$\Upsilon^{k}_{Q,\xi_\gamma}$ is the same recursion started from $f_k$. Hence \eqref{II:fun:termcmp} gives
\eqref{II:fun:energycmp}.

For general $\gamma$, choose partitions of $[0,Q]$ containing $Q$ with mesh tending to zero, and let
$\gamma_n(q)=\gamma(t_j)$ on $[t_j,t_{j+1})$ and $\gamma_n=1$ on $[Q,1]$. Then $\gamma_n$ is a step order parameter
with $\gamma_n\le\gamma$ and the same top $Q$, because $\gamma<1$ on $[0,Q)$; moreover $\gamma_n\to\gamma$ in
$L^1$, and $\xi_{\gamma_n}\to\xi_\gamma$ in $L^1(0,Q)$ with $\xi_{\gamma_n}\le1/\delta$. \Cref{II:lem:regularity}(f)
and \Cref{II:fun:quad}(a) pass \eqref{II:fun:cmpupper} and \eqref{II:fun:cmprho} to the limit. The last assertion is
\Cref{II:fun:quad}(c) with $T=Q$, since $Q\xi_\gamma(Qt)=\widetilde\xi_\gamma(t)$.
\end{proof}

We can now state the main result of this section, the zero-temperature characterization of $\kc$.

\begin{theorem}\label{II:thm:kJ}
For every $\alpha>0$, $\kc(\alpha)=\kJ(\alpha)=\kappa^0_{\mathrm c}(\alpha)$.
\end{theorem}

The two directions of \Cref{II:thm:kJ} play different roles in \Cref{II:sec:rs}. The inequality
$\kc\le\kappa^0_{\mathrm c}$ says that a single negative value of $J^k$ at a step coefficient forces $\kc\le k$;
this gives the upper bound on $\kc$ in \Cref{II:thm:cubic}. The inequality $\kJ\le\kc$ is the converse: if
$J^k\ge0$ for all coefficients, then $\kc\ge\kJ\ge k$; this turns the dual certificate of \Cref{II:sec:rs} into a
lower bound on $\kc$.

\begin{proof}
We divide the proof into three steps.

\proofstep{1}{The inequality $\kc\le\kappa^0_{\mathrm c}$.} Let $\xi\in\mathfrak X$ be a step function with $\xi\le M$ and
$J^k(\xi)<0$, and let $k'>k$. For $\delta\in(0,\frac12)$ with $2\delta M<1$ put $Q=1-\delta$ and
$\gamma(q)=\delta Q^{-1}\xi(q/Q)$ for $q<Q$, $\gamma=1$ on $[Q,1]$. Then $\gamma$ is a step order parameter with values
in $[0,2\delta M]\subset[0,1)$ on $[0,Q)$, so its top is $Q$, and $\widetilde\xi_\gamma(t)=Q\gamma(Qt)/\delta=\xi(t)$. By
\eqref{II:fun:cmpupper} and the last assertion of \Cref{II:fun:compare},
\[
 \cP_{k'}(\gamma)\le\frac Q\delta\,J^{k'/\sqrt Q}(\xi)+\frac12\log\delta .
\]
As $\delta\downarrow0$, $k'/\sqrt Q\to k'>k$, so $k'/\sqrt Q\ge k$ for small $\delta$, and then
$J^{k'/\sqrt Q}(\xi)\le J^k(\xi)<0$ by \Cref{II:fun:quad}(b). Hence $\cP_{k'}(\gamma)\to-\infty$, and
$\cP_*(k')=-\infty$ for every $k'>k$. Thus $\kc\le k$, and taking the infimum over $k$ gives
$\kc\le\kappa^0_{\mathrm c}$.

\proofstep{2}{The inequality $\kJ\le\kc$.} Fix margins $\kc<k<k''$. We produce negative values of $J$ at margins close
to $k''$ from constrained minimizers at the margin $k$, where $\cP_*(k)=-\infty$. For $r\in[0,1)$ let
$\gamma_r$ minimize $\cP_k$ over $\cU_r$, and write $w_r=\cP_*^r(k)$, $Q_r=Q_{\gamma_r}$, $\delta_r=1-Q_r$, and
$b_r=b_{\gamma_r,k}(0,0)$. We use four facts.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $w_r\to-\infty$ as $r\uparrow1$, because $\cP_*^r(k)\downarrow\cP_*(k)$.
\item $\frac12\log\delta_r>w_r$, by \eqref{II:fun:valueineq}.
\item $\delta_r\to0$ as $r\uparrow1$. Indeed, for fixed $r_0<1$ the minimum $\cP_*^{r_0}(k)$ is finite;
 once $w_r<\cP_*^{r_0}(k)$, the minimizer $\gamma_r$ does not belong to $\cU_{r_0}$, that is, $Q_r>r_0$.
\item The slope $b_r$ is large: by \eqref{II:fun:tangent} at the margin $\kc-1$, where $\cP_*$ is finite,
 $\cP_*(\kc-1)\le\cP_{\kc-1}(\gamma_r)\le w_r+\alpha(k-\kc+1)b_r$.
\end{enumerate}
By \eqref{II:fun:tangent} at the margin $k''$ and by (iv), with $\vartheta=(k''-k)/(k-\kc+1)>0$,
\[
 \cP_{k''}(\gamma_r)\le w_r-\alpha(k''-k)b_r\le w_r-\vartheta\big(\cP_*(\kc-1)-w_r\big).
\]
For $r$ close to one, $Q_r>0$ by (iii), and \eqref{II:fun:cmpshift} at the margin $k''$ with $\rho=\sqrt{\delta_r}$,
followed by (ii), gives
\[
 \frac{J^{k''+\sqrt{\delta_r}}_{Q_r}(\xi_{\gamma_r})}{\delta_r}\le\cP_{k''}(\gamma_r)-\frac12\log\delta_r+2\alpha
 <-\vartheta\big(\cP_*(\kc-1)-w_r\big)+2\alpha .
\]
By (i) the right side tends to $-\infty$ as $r\uparrow1$. For $r$ close to one it is negative, and the last
assertion of \Cref{II:fun:compare} gives $J^{(k''+\sqrt{\delta_r})/\sqrt{Q_r}}(\widetilde\xi_{\gamma_r})<0$ with
$\widetilde\xi_{\gamma_r}\in\mathfrak X$. Hence $\kJ\le(k''+\sqrt{\delta_r})/\sqrt{Q_r}$, and by (iii) this margin
tends to $k''$. Thus $\kJ\le k''$ for every $k''>\kc$, that is, $\kJ\le\kc$.

\proofstep{3}{Conclusion.} By Steps 1 and 2 and \Cref{II:fun:quad}(d),
$\kc\le\kappa^0_{\mathrm c}=\kJ\le\kc$. This proves the theorem.
\end{proof}

Since $J^{\kc}(\xi)\ge0$ for every $\xi\in\mathfrak X$, \Cref{II:fun:quad}(b) yields a quantitative lower bound on
$J$ below the critical margin. Combined with \eqref{II:fun:cmpshift} it bounds $\cP_\kappa(\gamma)$ from below
in terms of $\lambda(0)$ and $\delta$; this is the form used for the top-gap lower bound in
\Cref{II:sec:apriori}.

\begin{corollary}\label{II:fun:slack}
For $k<\kc(\alpha)$ and every $\xi\in\mathfrak X$,
\[
 J^k(\xi)\ge\frac{A(k)}{\Lambda_\xi(0)},\qquad A(k)=\alpha\int_k^{\kc}m_1(t)\dd t>0 .
\]
Consequently, for $\gamma\in\cU$ with $Q>0$, $\rho\ge\sqrt\delta$, and $(\kappa+\rho)/\sqrt Q\le k<\kc$,
\[
 \cP_\kappa(\gamma)\ge\frac{Q\,A(k)}{\lambda(0)}+\frac12\log\delta-2\alpha .
\]
\end{corollary}

\begin{proof}
If $J^{\kc}(\xi)<0$ for some $\xi$, the continuity in \Cref{II:fun:quad}(b) gives $J^{k'}(\xi)<0$ for some
$k'<\kc=\kJ$, contradicting the definition of $\kJ$. Hence $J^{\kc}(\xi)\ge0$, and the lower bound in
\Cref{II:fun:quad}(b) with $k'=\kc$ gives the first claim. For the second, \eqref{II:fun:cmpshift}, the last
assertion of \Cref{II:fun:compare}, the monotonicity in $k$, and $\Lambda_{\widetilde\xi_\gamma}(0)=\Lambda_{\xi_\gamma}(0)=\lambda(0)/\delta$
give $J^{\kappa+\rho}_Q(\xi_\gamma)=Q\,J^{(\kappa+\rho)/\sqrt Q}(\widetilde\xi_\gamma)\ge Q\,J^k(\widetilde\xi_\gamma)\ge
Q\,A(k)\,\delta/\lambda(0)$.
\end{proof}

\section{Logarithmic divergence at the critical margin}\label{II:fun:sec:rates}

By \Cref{II:fun:critical}, $\cP_*(\kc-\eta)\le\frac12\log\eta+O(1)$. For $\alpha>2$ the comparison with
$J^k$ gives a lower bound of the same logarithmic order. The reason is that $\kc<0$ for $\alpha>2$: dividing a
margin below $\kc$ by $\sqrt Q\le1$, as in the last assertion of \Cref{II:fun:compare}, moves it further
below $\kc=\kJ$, where $J\ge0$. The first lemma records the resulting lower bound, which holds for every
order parameter.

\begin{lemma}\label{II:fun:below}
Let $\alpha>2$. Let $\gamma\in\cU$, $\kappa\in\R$, and $\rho>0$ with $\kappa+\rho<\kc$. Then
\[
 \cP_\kappa(\gamma)\ge\frac12\log\delta-\alpha\Big(2+\log_+\frac{\sqrt\delta}\rho\Big).
\]
\end{lemma}

\begin{proof}
By \Cref{II:fun:finite}, $\kappa+\rho<\kc<0$. If $Q=0$, then $\gamma=\1_{[0,1]}$, $\delta=1$, and
$\cP_\kappa(\gamma)=\alpha\log\Phi(-\kappa)\ge\alpha\log\frac12>-2\alpha$ because $-\kappa>\rho>0$. If $Q>0$, then
$0<\sqrt Q\le1$ gives $(\kappa+\rho)/\sqrt Q\le\kappa+\rho<\kc=\kJ$ (\Cref{II:thm:kJ}), so
$J^{(\kappa+\rho)/\sqrt Q}(\widetilde\xi_\gamma)\ge0$. By the last assertion of \Cref{II:fun:compare},
$J^{\kappa+\rho}_Q(\xi_\gamma)\ge0$, and \eqref{II:fun:cmprho} gives the claim.
\end{proof}

\begin{proposition}\label{II:fun:rates}
Let $\alpha>2$. There are constants $C,\eta_0>0$, depending only on $\alpha$, such that for $0<\eta\le\eta_0$
\begin{equation}\label{II:fun:valuerates}
 \alpha\log\eta-C\le\cP_*(\kc-\eta)\le\frac12\log\eta+C ,
\end{equation}
and every $\gamma\in\cU$ with $\cP_{\kc-\eta}(\gamma)\le\cP_*(\kc-\eta)+1$ satisfies
$1-Q_\gamma\le C\eta^{1/(1+\alpha)}$.
\end{proposition}

\begin{proof}
We divide the proof into four steps. First we bound $\cP_\kappa(\gamma)$ below in terms of the top of
$\gamma$, for every order parameter. This bounds the tops of near-minimizers. Then we bound the mass and the
slope of minimizers, and finally we bound the value below by distinguishing two cases for the top gap.

Put $C_*=C_{\kc}$; since $C_\kappa$ is increasing in $\kappa$, $C_\kappa\le C_*$ for $\kappa\le\kc$. By
\Cref{II:fun:critical} there is $\eta_1\in(0,1]$ such that $\cP_*(\kc-\eta)\le\frac12\log\eta+C_1$ for
$0<\eta\le\eta_1$, with $C_1=\frac12\log(2\alpha C_*)+\frac12$. This is the upper bound in
\eqref{II:fun:valuerates}.

\proofstep{1}{A lower bound in terms of the top.} We show that for all $\gamma\in\cU$ and
$\kappa\le\kc$,
\begin{equation}\label{II:fun:topbound}
 \cP_\kappa(\gamma)\ge\frac{1+\alpha}2\log\delta-C_2,\qquad C_2=\alpha(2+\log2+C_*).
\end{equation}
\Cref{II:fun:below} at the margin $\kc-\delta$ with $\rho=\delta/2$ gives, since $\sqrt\delta/\rho=2/\sqrt\delta\ge1$,
\[
 \cP_{\kc-\delta}(\gamma)\ge\frac12\log\delta-2\alpha-\alpha\log\frac2{\sqrt\delta}
 =\frac{1+\alpha}2\log\delta-\alpha(2+\log2).
\]
If $\kappa\le\kc-\delta$, then $\cP_\kappa(\gamma)\ge\cP_{\kc-\delta}(\gamma)$ because $\cP_\cdot(\gamma)$ is decreasing.
If $\kc-\delta<\kappa\le\kc$, then $\cP_\kappa(\gamma)\ge\cP_{\kc}(\gamma)$, and on $[\kc-\delta,\kc]$ the derivative
of $\cP_\cdot(\gamma)$ is at least $-\alpha C_*/\lambda(0)\ge-\alpha C_*/\delta$ by \Cref{II:lem:slope}; integrating over
this interval of length $\delta$ gives $\cP_{\kc}(\gamma)\ge\cP_{\kc-\delta}(\gamma)-\alpha C_*$. This proves
\eqref{II:fun:topbound}.

\proofstep{2}{Tops of near-minimizers.} Let $0<\eta\le\eta_1$, put $k=\kc-\eta$, and let
$\gamma\in\cU$ satisfy $\cP_k(\gamma)\le\cP_*(k)+1$. By \eqref{II:fun:topbound} and the upper bound in
\eqref{II:fun:valuerates}, $\frac{1+\alpha}2\log\delta-C_2\le\frac12\log\eta+C_1+1$, that is,
\[
 1-Q_\gamma=\delta\le C_3\eta^{1/(1+\alpha)},\qquad C_3=\e^{2(C_1+C_2+1)/(1+\alpha)} .
\]
We fix $\eta_0\in(0,\eta_1]$ with $C_3\eta_0^{1/(1+\alpha)}\le\frac12$. From now on $0<\eta\le\eta_0$,
$k=\kc-\eta$, and $\gamma$ is a minimizer of $\cP_k$ over $\cU$, which exists by \Cref{II:fun:existence}. We write
$\delta,\lambda,b$ for its quantities at the margin $k$. By the bound just proved, $\delta\le\frac12$, that is,
$Q\ge\frac12$.

\proofstep{3}{The mass and the slope.} The minimizer $\gamma$ minimizes $\cP_k$ over $\cU_r$ for
every $r\in(Q,1)$, so \eqref{II:fun:lambdatop} and $C_k\le C_*$ give $\lambda(0)\le C_4\sqrt\delta$ with
$C_4=\max\{1,2\alpha C_*/s_\alpha\}$. By \eqref{II:fun:slope}, $\lambda(0)b(0,0)\ge\E(k-\sqrt Q\,G)_+$. Since
$k\ge\kc-1$, $\kc-1<0$, and $\frac12\le Q\le1$, we have $(\kc-1)/\sqrt Q\ge\sqrt2(\kc-1)$, and therefore
\[
 \lambda(0)b(0,0)\ge\sqrt Q\,m_1\Big(\frac{\kc-1}{\sqrt Q}\Big)\ge\frac1{\sqrt2}\,m_1\big(\sqrt2(\kc-1)\big)=:c_4>0 .
\]

\proofstep{4}{The lower bound in \eqref{II:fun:valuerates}.} Put $s=\sqrt\delta\le1$. We distinguish
two cases.

\emph{Case A: $s\ge\eta/4$.} \Cref{II:fun:below} at the margin $k$ with $\rho=\eta/2$ gives
$\cP_*(k)=\cP_k(\gamma)\ge\log s-2\alpha-\alpha\log_+(2s/\eta)$. If $2s\ge\eta$, the right side equals
$\alpha\log\eta+(1-\alpha)\log s-\alpha(2+\log2)\ge\alpha\log\eta-\alpha(2+\log2)$, because $s\le1$ and $\alpha>1$. If
$2s<\eta$, it equals $\log s-2\alpha\ge\log\eta-\log4-2\alpha\ge\alpha\log\eta-\log4-2\alpha$, because $\eta\le1$.

\emph{Case B: $s<\eta/4$.} Here the margin shift in \Cref{II:fun:below} costs nothing, but $\frac12\log\delta$
may be very negative; the slope compensates. By \eqref{II:fun:tangent} and Step 3,
\[
 \cP_k(\gamma)\ge\cP_{k+\eta/2}(\gamma)+\frac{\alpha\eta}2\,b(0,0)\ge\cP_{k+\eta/2}(\gamma)+\frac{\alpha c_4\eta}{2\lambda(0)} .
\]
\Cref{II:fun:below} at the margin $k+\eta/2=\kc-\eta/2$ with $\rho=\eta/4$ gives
$\cP_{k+\eta/2}(\gamma)\ge\log s-2\alpha$, because $\sqrt\delta/\rho=4s/\eta<1$. With $\lambda(0)\le C_4s$ we obtain,
with $c_5=\alpha c_4/(2C_4)$,
\[
 \cP_*(k)\ge\log s+\frac{c_5\eta}s-2\alpha\ge\log\eta+1+\log c_5-2\alpha ,
\]
since $s\mapsto\log s+c_5\eta/s$ is minimal at $s=c_5\eta$. As $\log\eta\ge\alpha\log\eta$, both cases give the
lower bound in \eqref{II:fun:valuerates} with a constant depending only on $\alpha$.
\end{proof}

The exponent $1/(1+\alpha)$ for near-minimizers comes from the factor $\frac{1+\alpha}2$ in \eqref{II:fun:topbound}.
The proposition does not identify the coefficient of $\log\eta$ in $\cP_*(\kc-\eta)$. For exact
minimizers, Part~I, \Cref{I:fun:pin,I:fun:collapse-prop}, prove the bound on $1-Q_\gamma$ for every
$\alpha>0$, directly from the value identity.

\chapter{Replica-symmetric order parameters, the de Almeida--Thouless line, and the ordering of thresholds}\label{II:sec:rs}

This chapter studies the replica-symmetric order parameters $\1_{[q,1]}$ and the three margins $\kRS$, $\kd$, and $\kc$ for $\alpha=2+e$ with $e>0$ small. The margin $\kRS$ is Gardner's prediction, and \Cref{II:fun:finite} gives $\kc\le\kRS$. \Cref{II:rs:sec-krs} expands $\kRS$ near $\alpha=2$, and \Cref{II:rs:sec-rs} computes the functional, the function $D$, and the replicon eigenvalue at a replica-symmetric order parameter. In \Cref{II:rs:sec-curve} an exact formula for the derivative of $D$ along the replica-symmetric family (\Cref{II:rs:lem-unique}) shows that, for $\alpha<\pi^2/4$, every margin below $\kRS$ has exactly one stationary replica-symmetric order parameter, and \Cref{II:prop:crossing} shows that its replicon eigenvalue changes sign at a single margin $\kd$, with $\kRS-\kd=\thd e^2+O(e^3\log(1/e))$. \Cref{II:rs:sec-J} proves a duality bound for the zero-temperature functional $J^k$ of \Cref{II:sec:functional} (\Cref{II:rs:thm-dual}). In \Cref{II:rs:sec-order} we construct an explicit dual certificate and an explicit negative value of $J^k$. This gives $\kRS-C_{\rm ord}e^3\le\kc\le\kRS-c_{\rm cub}e^3$ (\Cref{II:thm:ordering,II:thm:cubic}); on the interval $(\kd,\kc)$ no minimizer is replica symmetric (\Cref{II:cor:nonrs}). In the terms of \Cref{II:sec:intro-ideas}, the certified margin $k_*$ of \Cref{II:thm:ordering} enters Step~1 through the top-gap lower bound of \Cref{II:sec:apriori}; \Cref{II:thm:ordering}(iii) places every compact window $\Theta$ of rescaled margins below $\kc$ (\Cref{II:rs:rem-Theta}); and Steps~4 and~5 use the order parameter $\gamma_{\mathrm d}=\1_{[\qd,1]}$ of \Cref{II:prop:crossing} and the asymptotics of $1-\qd$.

\section{Gardner's prediction near \texorpdfstring{$\alpha=2$}{alpha=2}}\label{II:rs:sec-krs}

We use the Gaussian functions $R$, $\Rbar$, $V$, $m$, $m_1$, and $\varrho$ of \Cref{II:fun:sec:gauss} and the facts collected in \Cref{II:fun:gauss}. The next lemma expands Gardner's prediction $\kRS$ near $\alpha=2$. Its part (b) identifies the quantity $\alpha\Phi(\kRS)-1\approx e/4$, which drives both the de Almeida--Thouless crossing and the cubic separation below.

\begin{lemma}\label{II:lem:krs}
There is $e_{\rm g}>0$ such that for $0<e\le e_{\rm g}$ and $\alpha=2+e$:
\begin{enumerate}[label=\textup{(\alph*)}]
\item $-\frac12<\kRS<0$ and $\frac{e}{4\alpha\phi_0}\le|\kRS|\le\frac{e}{8m_1(-1/2)}$; moreover $\kRS=-\frac{e}{8\phi_0}+O(e^2)$;
\item $\alpha\Phi(\kRS)-1=\alpha|\kRS|\,m_1(\kRS)$; in particular $0<\alpha\Phi(\kRS)-1\le\alpha\phi_0|\kRS|$, $\alpha\Phi(\kRS)-1\ge\frac{m_1(-1/2)}{4\phi_0}\,e$, and $\alpha\Phi(\kRS)-1=\frac e4+O(e^2)$;
\item $\alpha m'(\kRS)=4\phi_0+e\bigl(2\phi_0-\frac1{4\phi_0}\bigr)+O(e^2)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) From $\alpha m(\kRS)=1$ and $m(0)=\frac12$ we get $m(0)-m(\kRS)=\frac12-\frac1{2+e}=\frac{e}{2\alpha}>0$, so $\kRS<0$. Since $m(-\frac12)<\frac12$, for small $e$ we have $m(\kRS)=\frac1{2+e}>m(-\frac12)$, that is, $\kRS>-\frac12$. By convexity of $m$ and \Cref{II:fun:gauss}(g),
\[
 2m_1(-\tfrac12)|\kRS|\le m'(\kRS)|\kRS|\le m(0)-m(\kRS)=\frac e{2\alpha}\le m'(0)|\kRS|=2\phi_0|\kRS| ,
\]
which gives the two-sided bound, since $\alpha\ge2$. Taylor's formula with $0<m''\le2$ gives $|m(\kRS)-\frac12-2\phi_0\kRS|\le\kRS^2$, and $\frac e{2\alpha}=\frac e4+O(e^2)$; hence $\kRS=-e/(8\phi_0)+O(e^2)$.

(b) The identity follows from $\alpha m(\kRS)=1$ and $\Phi-m=-km_1$. Since $m_1$ is increasing, $m_1(-\frac12)\le m_1(\kRS)\le m_1(0)=\phi_0$; combine with (a). For the expansion, $m_1(\kRS)=\phi_0+O(e)$ and $\alpha|\kRS|=(2+e)(\frac e{8\phi_0}+O(e^2))$.

(c) Since $m_1'(0)=\Phi(0)=\frac12$ and $m_1''=\phi$ is bounded, $m'(\kRS)=2m_1(\kRS)=2\phi_0+\kRS+O(\kRS^2)$; multiply by $\alpha=2+e$ and insert (a).
\end{proof}

\section{Replica-symmetric order parameters}\label{II:rs:sec-rs}

\begin{definition}\label{II:def:rs}
For $q\in[0,1)$ the \emph{replica-symmetric} (RS) order parameter is $\gamma_q:=\1_{[q,1]}\in\cU$. Its measure is the point mass at $q$, so $q_0=Q=q$ and $\delta=1-q=:\delta_q$. The \emph{RS value} is $\PRS_\kappa(q):=\cP_\kappa(\gamma_q)$.
For $q\in(0,1)$ we use the parameters
\[
 k:=\frac{\kappa}{\sqrt q},\qquad \beta:=\sqrt{\frac{1-q}{q}},\qquad Z^q:=\frac{\sqrt q\,G-\kappa}{\sqrt{\delta_q}}=\frac{G-k}\beta ,
\]
and we define, for $k\in\R$ and $\beta>0$,
\[
 \rsF(k,\beta):=\beta^2\,\E R\Bigl(\frac{G-k}\beta\Bigr)^2,\qquad \rsH(k,\beta):=\E V\Bigl(\frac{G-k}\beta\Bigr)^2 .
\]
We call $q\in(0,1)$ \emph{RS-stationary} at $\kappa$ if $D_{\gamma_q}(q)=0$. At an RS-stationary $q$ the \emph{replicon eigenvalue} is
\[
 \Lambda_{\mathrm R}:=\frac{1-\alpha\rsH(k,\beta)}{4(1-q)^2}.
\]
When $\kappa$ admits exactly one RS-stationary point, we call it the \emph{stationary RS point} and denote it by $q^*(\kappa)$.
\end{definition}

For $\gamma_q$ the diffusion is a Brownian motion on $[0,q]$, so $Z^q$ is the normalized top position $Z=(X_Q-\kappa)/\sqrt\delta$ of $\gamma_q$. The quantity $\rsH$ is the Gaussian second moment of $V$; it should not be confused with the obstacle potential $\cH$. The next lemma identifies $\Lambda_{\mathrm R}$ with one half of the curvature of $\cH_{\gamma_q}$ at the atom, as in \eqref{II:eq:intro-replicon}. Its sign decides whether moving a small part of the mass of the atom to a nearby point lowers the functional. At an RS-stationary point, $\alpha\rsH(k,\beta)=1$ is the de Almeida--Thouless condition recalled in \Cref{II:sec:intro-problem}, and the stationarity condition $\alpha\rsF(k,\beta)=1$ is \cite[(43)]{FPSUZ2017}.

\begin{lemma}\label{II:rs:lem-formulas}
Let $\alpha>0$, $\kappa\in\R$, $q\in(0,1)$, $\gamma=\gamma_q$, and $r\in(q,1)$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\displaystyle\PRS_\kappa(q)=\alpha\E\log\Phi\Bigl(\frac{\sqrt q\,G-\kappa}{\sqrt{1-q}}\Bigr)+\frac q{2(1-q)}+\frac12\log(1-q)$. The same formula holds at $q=0$.
\item $\displaystyle D_\gamma(q)=\frac{q\bigl(\alpha\rsF(k,\beta)-1\bigr)}{(1-q)^2}$ and $S_\gamma(q)=\alpha\rsH(k,\beta)$. Moreover $D_\gamma\in C^1([0,r])$ and $D_\gamma'=(S_\gamma-1)/\lambda_\gamma^2$.
\item $q\mapsto\PRS_\kappa(q)$ is $C^1$ on $(0,1)$ with $\frac{\dd}{\dd q}\PRS_\kappa(q)=-\frac12D_{\gamma_q}(q)$.
\item If $q$ is RS-stationary, then $\cH_\gamma(s)-\cH_\gamma(q)=\Lambda_{\mathrm R}(s-q)^2+o((s-q)^2)$ as $s\to q$.
\item If $q$ is RS-stationary and $\Lambda_{\mathrm R}<0$, then $q$ is a strict local maximum of $\cH_\gamma$. For every $q'\ne q$ sufficiently close to $q$ and all sufficiently small $t>0$,
\[
 \cP_\kappa\bigl((1-t)\gamma_q+t\,\gamma_{q'}\bigr)<\cP_\kappa(\gamma_q) .
\]
In particular $\gamma_q$ is neither a global minimizer of $\cP_\kappa$ nor a local minimizer for the $L^1$ distance.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Since $\gamma=0$ on $[0,q)$, \Cref{II:fun:colehopf}(a) with $m=0$ and \eqref{II:fun:top} give $u_\gamma(0,0;\kappa)=\E u_\gamma(q,B_q;\kappa)=\E\log\Phi(Z^q)$. Since $\lambda_\gamma=1-q$ on $[0,q]$ and $\lambda_\gamma(t)=1-t$ on $[q,1]$,
\[
 \CS(\gamma)=\frac12\int_0^q\Bigl(\frac1{1-q}-\frac1{1-t}\Bigr)\dd t=\frac q{2(1-q)}+\frac12\log(1-q).
\]
At $q=0$ both sides equal $\alpha\log\Phi(-\kappa)$.

(b) By \eqref{II:fun:topderiv} with $z=(x-\kappa)/\sqrt{1-q}$ we have $b(q,x)=R(z)/\sqrt{1-q}$ and $c(q,x)=V(z)/(1-q)$, and $X_q=B_q$ has the law of $\sqrt q\,G$. Hence, as $\lambda_\gamma=1-q$ on $[0,q]$,
\[
 D_\gamma(q)=\frac{\alpha\E R(Z^q)^2}{1-q}-\frac q{(1-q)^2}=\frac{\alpha(1-q)\E R(Z^q)^2-q}{(1-q)^2},
\]
and $\alpha(1-q)\E R(Z^q)^2=q\alpha\rsF(k,\beta)$ because $\beta^2=(1-q)/q$. Similarly $S_\gamma(q)=\alpha(1-q)^2\E c(q,X_q)^2=\alpha\E V(Z^q)^2$.
The last claim is \Cref{II:lem:generator}(c)(i).

(c) The derivative of $\frac q{2(1-q)}+\frac12\log(1-q)$ is $\frac q{2(1-q)^2}$. Next
\[
 \frac{\dd Z^q}{\dd q}=\frac{G}{2\sqrt{q(1-q)}}+\frac{Z^q}{2(1-q)},
\]
and Gaussian integration by parts with $R'=-V$ gives $\E[R(Z^q)G]=-\sqrt{q/(1-q)}\,\E V(Z^q)$. Since $V(z)=zR(z)+R(z)^2$,
\[
 \frac{\dd}{\dd q}\E\log\Phi(Z^q)=\E\Bigl[R(Z^q)\frac{\dd Z^q}{\dd q}\Bigr]=\frac{\E[R(Z^q)Z^q-V(Z^q)]}{2(1-q)}=-\frac{\E R(Z^q)^2}{2(1-q)} .
\]
Differentiation under $\E$ is justified by $0<R(z)\le|z|+1$. Summing,
\[
 \frac{\dd}{\dd q}\PRS_\kappa(q)=-\frac{\alpha(1-q)\E R(Z^q)^2-q}{2(1-q)^2}=-\frac12D_{\gamma_q}(q).
\]

(d) By (b), $\cH_\gamma'=-D_\gamma/2$ is $C^1$ near $q$, $\cH_\gamma'(q)=0$, and $\cH_\gamma''(q)=-\frac12D_\gamma'(q)=\frac{1-S_\gamma(q)}{2(1-q)^2}=2\Lambda_{\mathrm R}$. Taylor's formula gives the claim.

(e) By (d), $\cH_\gamma(s)<\cH_\gamma(q)$ for $s\ne q$ near $q$. For $q'<q$ close to $q$, $\gamma_{q'}-\gamma_q=\1_{[q',q)}$, and the first-variation formula \eqref{II:fun:variation} of \Cref{II:prop:kkt}(a) (both order parameters lie in $\cU_{r'}$ for $r'\in(\max\{q,q'\},1)$) gives the right derivative
\[
 \frac{\dd}{\dd t}\cP_\kappa\bigl((1-t)\gamma_q+t\gamma_{q'}\bigr)\Big|_{t=0+}=\frac12\int_{q'}^qD_\gamma(s)\dd s=\cH_\gamma(q')-\cH_\gamma(q)<0 ;
\]
the case $q'>q$ is identical with $\gamma_{q'}-\gamma_q=-\1_{[q,q')}$. Moreover $\|(1-t)\gamma_q+t\gamma_{q'}-\gamma_q\|_{L^1}=t|q'-q|\to0$.
\end{proof}

Part (e) is the analogue for $\cP_\kappa$ of the instability of the replica-symmetric solution beyond the de Almeida--Thouless line for SK-type models \cite{Toninelli2002}, \cite[Theorem~1.8]{JagannathTobasco2017}, recalled in \Cref{II:sec:intro}.

\section{The stationary curve and the crossing}\label{II:rs:sec-curve}

We now locate the RS-stationary points. By \Cref{II:rs:lem-formulas}(b), $q$ is RS-stationary exactly when $\alpha\rsF(k,\beta)=1$. Uniqueness of the stationary point comes from an exact formula for the derivative of $D_{\gamma_q}(q)$ in $q$ (\Cref{II:rs:lem-unique}); the crossing is then located by following the replicon eigenvalue along the stationary curve, parametrized by $\beta$.

\begin{lemma}\label{II:rs:lem-F}
Let $k\in\R$ and $\beta>0$, and write $Z:=(G-k)/\beta$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\rsF(k,\beta)=m(k)+\beta^2\E\varrho(Z)$; hence $m(k)<\rsF(k,\beta)\le m(k)+M_\varrho\beta^2$.
\item $|\rsF(k,\beta)-m(k)-2\beta^2\Phi(k)|\le C_F\beta^3$, with $C_F:=\phi_0\|\varrho-2\cdot\1_{(-\infty,0)}\|_{L^1}$.
\item $\rsF$ is continuous on $\R\times(0,\infty)$ and strictly increasing in each variable. For fixed $\beta$, $\rsF(\cdot,\beta)$ increases from $0$ to $\infty$.
\item For $\alpha>0$ and $\beta>0$ there is a unique $K_\alpha(\beta)$ with $\alpha\rsF(K_\alpha(\beta),\beta)=1$. The function $K_\alpha$ is continuous and strictly decreasing, and $m(K_\alpha(\beta))\in[\frac1\alpha-M_\varrho\beta^2,\frac1\alpha)$. In particular $K_\alpha(\beta)<\kRS(\alpha)$, and $K_\alpha(\beta)\uparrow\kRS(\alpha)$ as $\beta\downarrow0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Since $\beta Z_-=(k-G)_+$, we have $\beta^2\E Z_-^2=m(k)$ and $\beta^2\E R(Z)^2=m(k)+\beta^2\E\varrho(Z)$. Use $0<\varrho\le M_\varrho$.

(b) $Z$ has density $z\mapsto\beta\phi(k+\beta z)\le\beta\phi_0$, and $\Prob(Z<0)=\Phi(k)$. Hence $|\E\varrho(Z)-2\Phi(k)|\le\beta\phi_0\|\varrho-2\cdot\1_{(-\infty,0)}\|_{L^1}$, which is finite by \Cref{II:fun:gauss}(f).

(c) $\rsF(k,\beta)=\E f_{k,\beta}(G)^2$ with $f_{k,\beta}(g):=\beta R((g-k)/\beta)>0$. For fixed $g$, $f_{k,\beta}(g)$ is strictly increasing in $k$ because $R$ is decreasing. It is strictly increasing in $\beta$ because, with $z=(g-k)/\beta$,
\[
 \partial_\beta f_{k,\beta}(g)=R(z)-zR'(z)=R(z)\bigl(1+z\Rbar(z)\bigr)=R(z)\,\E T_z^2>0
\]
by \Cref{II:fun:gauss}(a). Since $R(z)\le z_-+R(0)$ (\Cref{II:fun:gauss}(a)), we have $f_{k,\beta}(g)\le(k-g)_++\beta R(0)$, and dominated convergence gives continuity and $\rsF\to0$ as $k\to-\infty$, where $f_{k,\beta}\to0$ pointwise. Finally $\rsF\ge m(k)\to\infty$ as $k\to\infty$.

(d) Existence and uniqueness follow from (c). If $\beta<\beta'$, then $\alpha\rsF(K_\alpha(\beta),\beta')>1$, so $K_\alpha(\beta')<K_\alpha(\beta)$. For continuity at $\beta$, let $\varepsilon>0$; the strict inequalities $\alpha\rsF(K_\alpha(\beta)-\varepsilon,\cdot)<1<\alpha\rsF(K_\alpha(\beta)+\varepsilon,\cdot)$ hold at $\beta$, hence near $\beta$, and there $|K_\alpha-K_\alpha(\beta)|<\varepsilon$. By (a), $m(K_\alpha(\beta))=\frac1\alpha-\beta^2\E\varrho(Z)\in[\frac1\alpha-M_\varrho\beta^2,\frac1\alpha)$. Since $m$ is continuous and strictly increasing and $\alpha m(\kRS)=1$, this gives $K_\alpha(\beta)<\kRS$ and $K_\alpha(\beta)\to\kRS$ as $\beta\to0$.
\end{proof}

The next lemma is the structural input for the uniqueness of the stationary RS point: along the RS family, every zero of $D$ is a strict down-crossing. It holds for every margin below $\kRS$, as soon as $\alpha<\pi^2/4$.

\begin{lemma}\label{II:rs:lem-unique}
Let $0<\alpha<\pi^2/4$ and $\kappa<\kRS(\alpha)$. For $q\in[0,1)$ put $\delta_q=1-q$, $Z^q=(\sqrt q\,G-\kappa)/\sqrt{\delta_q}$,
\begin{equation}\label{II:rs:eq-DRS}
 D_{\rm RS}(q;\kappa):=\frac\alpha{\delta_q}\E R(Z^q)^2-\frac q{\delta_q^2},\qquad S_{\rm RS}(q;\kappa):=\alpha\E V(Z^q)^2 .
\end{equation}
Then $D_{\rm RS}(q;\kappa)=D_{\gamma_q}(q)$ and $S_{\rm RS}(q;\kappa)=S_{\gamma_q}(q)$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $q\mapsto D_{\rm RS}(q;\kappa)$ is $C^1$ on $[0,1)$, and
\begin{equation}\label{II:rs:eq-DRSderiv}
 \delta_q^2\,\partial_qD_{\rm RS}=\alpha\E\bigl[V^2-2R^2(1-V)\bigr](Z^q)-1+2\delta_qD_{\rm RS}.
\end{equation}
\item There is exactly one $q^*(\kappa)\in(0,1)$ with $D_{\rm RS}(q^*(\kappa);\kappa)=0$. Moreover $D_{\rm RS}>0$ on $[0,q^*(\kappa))$ and $D_{\rm RS}<0$ on $(q^*(\kappa),1)$.
\item $\kappa\mapsto q^*(\kappa)$ is continuous and strictly increasing on $(-\infty,\kRS)$.
\end{enumerate}
\end{lemma}

\begin{proof}
For $q>0$ the identities $D_{\rm RS}=D_{\gamma_q}(q)$ and $S_{\rm RS}=S_{\gamma_q}(q)$ are contained in the proof of \Cref{II:rs:lem-formulas}(b). For $q=0$ the order parameter $\gamma_0=\1_{[0,1]}$ has $u(q,x)=\log\Phi((x-\kappa)/\sqrt{1-q})$ on $[0,1)$ by \eqref{II:fun:top}, so $D_{\gamma_0}(0)=\alpha b(0,0)^2=\alpha R(-\kappa)^2$ and $S_{\gamma_0}(0)=\alpha V(-\kappa)^2$, as claimed.

(a) Let $\bar b(q,x):=\partial_x\log\Phi\bigl((x-\kappa)/\sqrt{\delta_q}\bigr)=R\bigl((x-\kappa)/\sqrt{\delta_q}\bigr)/\sqrt{\delta_q}$, so that $D_{\rm RS}=\alpha\E\bar b(q,B_q)^2-q/\delta_q^2$ for a Brownian motion $B$. The function $\Phi((x-\kappa)/\sqrt{\delta_q})=\Prob(x+\sqrt{\delta_q}\,G\ge\kappa)$ solves the backward heat equation, so its logarithm $\bar u$ solves $\bar u_q=-\frac12(\bar u_{xx}+\bar u_x^2)$, and $\bar b=\bar u_x$ solves $\bar b_q=-\frac12(\bar b_{xx}+2\bar b\bar b_x)$; also $\bar b_x=-V((x-\kappa)/\sqrt{\delta_q})/\delta_q$. On $[0,r]\times\R$ with $r<1$ these functions are smooth, $\bar b$ grows at most linearly in $x$ (as $R(z)\le z_-+R(0)$), and $\bar b_x,\bar b_{xx}$ are bounded, because $V$ and $V'=R(1-V-\Rbar^2)$ are bounded by \Cref{II:fun:gauss}(a),(b),(e). By It\^o's formula,
\[
 \frac{\dd}{\dd q}\E\bar b(q,B_q)^2=\E\bigl[2\bar b\bar b_q+\bar b_x^2+\bar b\bar b_{xx}\bigr]=\E\bigl[\bar b_x^2-2\bar b^2\bar b_x\bigr]=\delta_q^{-2}\,\E\bigl[V^2+2R^2V\bigr](Z^q),
\]
which is continuous in $q$. Since $\partial_q(q/\delta_q^2)=\delta_q^{-2}+2q\delta_q^{-3}$ and $2q\delta_q^{-3}=2\delta_q^{-2}\bigl(\alpha\E R(Z^q)^2-\delta_qD_{\rm RS}\bigr)$ by the definition of $D_{\rm RS}$, \eqref{II:rs:eq-DRSderiv} follows.

(b) Put $\mathfrak p:=V^2-2R^2(1-V)$. For $z\ge0$, $\mathfrak p\le V^2\le V(0)^2=4/\pi^2$, because $V$ is decreasing and $V(0)=R(0)^2=2/\pi$. For $z<0$, \eqref{II:fun:khintchine} gives $2R^2(1-V)\ge\frac23R^2\Rbar^2=\frac23V^2$, so $\mathfrak p\le\frac13V^2<\frac13<\frac4{\pi^2}$. Hence at every zero $q$ of $D_{\rm RS}(\cdot;\kappa)$, (a) gives $\delta_q^2\partial_qD_{\rm RS}\le4\alpha/\pi^2-1<0$. A $C^1$ function on an interval whose zeros are all strict down-crossings has at most one zero. Indeed, suppose $q_1<q_2$ are zeros, and let $q_3$ be the smallest zero in $(q_1,q_2]$, which exists because the function is negative on a right neighborhood of $q_1$. Then the function is negative on $(q_1,q_3)$, so its derivative at $q_3$ is nonnegative, a contradiction. For existence, $D_{\rm RS}(0;\kappa)=\alpha R(-\kappa)^2>0$, while by \Cref{II:rs:lem-formulas}(b) and \Cref{II:rs:lem-F}(a), $\delta_q^2D_{\rm RS}=q(\alpha\rsF(\kappa/\sqrt q,\beta)-1)$ with $\beta^2=\delta_q/q$ and $m(\kappa/\sqrt q)<\rsF(\kappa/\sqrt q,\beta)\le m(\kappa/\sqrt q)+M_\varrho\beta^2$. Thus $\delta_q^2D_{\rm RS}\to\alpha m(\kappa)-1<0$ as $q\uparrow1$. The intermediate value theorem and uniqueness give the sign pattern.

(c) For fixed $q$, $Z^q$ decreases in $\kappa$ and $R$ is positive and decreasing, so $D_{\rm RS}(q;\kappa)$ is strictly increasing in $\kappa$; it is continuous in $\kappa$ by dominated convergence. If $\kappa<\kappa'<\kRS$, then $D_{\rm RS}(q^*(\kappa);\kappa')>0$, so $q^*(\kappa)<q^*(\kappa')$ by (b). For continuity at $\kappa$, let $\varepsilon>0$. The strict inequalities $D_{\rm RS}(q^*(\kappa)-\varepsilon;\cdot)>0>D_{\rm RS}(q^*(\kappa)+\varepsilon;\cdot)$ (the first omitted if $q^*(\kappa)\le\varepsilon$) hold at $\kappa$, hence near $\kappa$, and there $|q^*-q^*(\kappa)|<\varepsilon$ by (b).
\end{proof}

The stability function $\rsH$ is expanded next. Its first-order term in $\beta$ comes from the signed area $\int(V^2-\1_{\{z<0\}})=-c_0$ of \Cref{II:fun:gauss}(f).

\begin{lemma}\label{II:rs:lem-H}
There is a numerical constant $C_H<\infty$ such that, for $|k|\le1$ and $0<\beta\le\frac12$,
\[
\begin{gathered}
 \bigl|\rsH(k,\beta)-\Phi(k)+c_0\beta\phi(k)\bigr|\le C_H\beta^2\log(1/\beta),\\
 \bigl|\partial_\beta\rsH(k,\beta)+c_0\phi(k)\bigr|\le C_H\beta\log(1/\beta).
\end{gathered}
\]
Moreover $\rsH(\cdot,\beta)$ is nondecreasing for every $\beta>0$.
\end{lemma}

\begin{proof}
Put $\mathfrak v:=V^2-\1_{\{z<0\}}$, so that $|\mathfrak v(z)|\le C_{\rm g}/(1+z^2)$ and $\int\mathfrak v=-c_0$ by \Cref{II:fun:gauss}(f). Since $Z=(G-k)/\beta$ has density $\beta\phi(k+\beta z)$ and $\Prob(Z<0)=\Phi(k)$,
\begin{align*}
 \rsH(k,\beta)&=\Phi(k)+\beta\int_\R\phi(k+\beta z)\mathfrak v(z)\dd z\\
 &=\Phi(k)-c_0\beta\phi(k)+\beta\int_\R\bigl(\phi(k+\beta z)-\phi(k)\bigr)\mathfrak v(z)\dd z .
\end{align*}
Since $|\phi'|\le\phi_0$, $|\phi(k+\beta z)-\phi(k)|\le\phi_0\min\{1,\beta|z|\}$, and
\begin{align*}
 \int_\R\frac{\min\{1,\beta|z|\}}{1+z^2}\dd z&\le\beta\int_{|z|\le1/\beta}\frac{|z|}{1+z^2}\dd z+\int_{|z|>1/\beta}\frac{\dd z}{z^2}\\
 &=\beta\log\bigl(1+\beta^{-2}\bigr)+2\beta\le C\beta\log(1/\beta)
\end{align*}
for $\beta\le\frac12$. This proves the first bound. Differentiating under the integral, which is justified by the same majorants,
\[
 \partial_\beta\rsH=\int_\R\phi(k+\beta z)\mathfrak v(z)\dd z+\beta\int_\R z\,\phi'(k+\beta z)\mathfrak v(z)\dd z .
\]
The first integral is $-c_0\phi(k)+O(\beta\log(1/\beta))$ by the estimate above. Since $|z|/(1+z^2)\le\beta$ for $|z|>1/\beta$ and $\int_\R|\phi'(k+\beta z)|\dd z=\beta^{-1}\|\phi'\|_{L^1}=2\phi_0\beta^{-1}$, the second is at most
\[
 \beta C_{\rm g}\Bigl[\phi_0\int_{|z|\le1/\beta}\frac{|z|}{1+z^2}\dd z+\beta\int_{|z|>1/\beta}|\phi'(k+\beta z)|\dd z\Bigr]\le C\beta\log(1/\beta).
\]
Finally, $Z=(G-k)/\beta$ decreases in $k$ and $V$ is positive and decreasing, so $V(Z)^2$ increases in $k$.
\end{proof}

For $\alpha>0$ and $\beta>0$ put
\[
 \kappa_\alpha(\beta):=\frac{K_\alpha(\beta)}{\sqrt{1+\beta^2}},\qquad \varpi_\alpha(\beta):=\alpha\rsH\bigl(K_\alpha(\beta),\beta\bigr)-1 .
\]
For $q\in(0,1)$ write $\beta(q)=\sqrt{(1-q)/q}$, so that $\kappa/\sqrt q=\kappa\sqrt{1+\beta(q)^2}$. By \Cref{II:rs:lem-formulas}(b) and part (a) of the next lemma, $\varpi_\alpha(\beta(q))=S_{\gamma_q}(q)-1=-4(1-q)^2\Lambda_{\mathrm R}$ whenever $q$ is RS-stationary.

\begin{lemma}\label{II:rs:lem-curve}
\begin{enumerate}[label=\textup{(\alph*)}]
\item For every $\alpha>0$, $\kappa\in\R$, and $q\in(0,1)$, $\operatorname{sign}D_{\gamma_q}(q)=\operatorname{sign}\bigl(\kappa-\kappa_\alpha(\beta(q))\bigr)$. Thus $q$ is RS-stationary at $\kappa$ exactly when $\kappa=\kappa_\alpha(\beta(q))$, and then $k=K_\alpha(\beta)$ and $\alpha\rsH(k,\beta)-1=\varpi_\alpha(\beta)$.
\item There are numerical constants $\beta_0\in(0,\frac14]$, $e_{\rm a}>0$, and $C_{\rm c}<\infty$ such that for $0<e\le e_{\rm a}$, $\alpha=2+e$, and $0<\beta'<\beta\le\beta_0$: $|K_\alpha(\beta)|\le\frac14$,
\begin{equation}\label{II:rs:eq-curve}
\begin{gathered}
 \Bigl|\kRS-\kappa_\alpha(\beta)-\frac{\beta^2}{2\phi_0}\Bigr|\le C_{\rm c}(e\beta^2+\beta^3)\le\frac{\beta^2}{4\phi_0},\\
 \Bigl|\varpi_\alpha(\beta)-\frac e4+2c_0\phi_0\beta\Bigr|\le C_{\rm c}\bigl(e^2+e\beta+\beta^2\log(1/\beta)\bigr),
\end{gathered}
\end{equation}
and
\begin{equation}\label{II:rs:eq-varpimono}
 \varpi_\alpha(\beta)\le\varpi_\alpha(\beta')-\tfrac12c_0\phi_0(\beta-\beta') .
\end{equation}
Moreover $\varpi_\alpha$ is continuous on $(0,\infty)$ and $\varpi_\alpha(0+)=\alpha\Phi(\kRS)-1$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By \Cref{II:rs:lem-formulas}(b), $\operatorname{sign}D_{\gamma_q}(q)=\operatorname{sign}(\alpha\rsF(k,\beta)-1)$ with $k=\kappa\sqrt{1+\beta^2}$. Since $\rsF(\cdot,\beta)$ is strictly increasing and $\alpha\rsF(K_\alpha(\beta),\beta)=1$, this is the sign of $\kappa\sqrt{1+\beta^2}-K_\alpha(\beta)$.

(b) \emph{Size of $K$.} Fix $\beta_1\in(0,\frac14]$ with $M_\varrho\beta_1^2\le\frac12(\frac12-m(-\frac12))$ and $M_\varrho\beta_1^2\le\frac14m_1(-\frac12)$, and let $e_{\rm a}\le e_{\rm g}$ be so small that $\frac1{2+e}-\frac12\ge-\frac12(\frac12-m(-\frac12))$ and $|\kRS|\le\frac18$ for $e\le e_{\rm a}$ (\Cref{II:lem:krs}). Let $0<\beta\le\beta_1$ and $K=K_\alpha(\beta)$. By \Cref{II:rs:lem-F}(d), $m(K)\ge\frac1\alpha-M_\varrho\beta^2\ge m(-\frac12)$, so $K\ge-\frac12$, and $m(\kRS)-m(K)\le M_\varrho\beta^2$. Since $m'=2m_1\ge2m_1(-\frac12)$ on $[-\frac12,0]$,
\[
 0\le\kRS-K\le\frac{M_\varrho\beta^2}{2m_1(-\frac12)}\le\frac18 ;
\]
hence $|K|\le\frac14$.

\emph{Expansions.} Subtract $\alpha m(\kRS)=1$ from $\alpha\rsF(K,\beta)=1$ and use \Cref{II:rs:lem-F}(b):
\[
 \alpha\bigl(m(\kRS)-m(K)\bigr)=2\alpha\beta^2\Phi(K)+O(\beta^3).
\]
The left side equals $\alpha m'(\xi)(\kRS-K)$ for some $\xi\in[K,\kRS]$, and $|\xi-\kRS|\le C\beta^2$. By \Cref{II:lem:krs}(b),(c) and $|m''|,|\Phi'|\le2$, $\alpha m'(\xi)=4\phi_0+O(e+\beta^2)$ and $\alpha\Phi(K)=1+O(e+\beta^2)$. Dividing, $\kRS-K=\frac{\beta^2}{2\phi_0}+O(e\beta^2+\beta^3)$. Finally $K-\kappa_\alpha(\beta)=K(1-(1+\beta^2)^{-1/2})$ has absolute value at most $|K|\beta^2/2$, and $|K|\le|\kRS|+C\beta^2\le C(e+\beta^2)$.
For $\varpi_\alpha$, \Cref{II:rs:lem-H} (applicable as $|K|\le\frac14$ and $\beta\le\frac14$) gives $\varpi_\alpha(\beta)=\alpha\Phi(K)-1-\alpha c_0\beta\phi(K)+O(\beta^2\log(1/\beta))$. Here $\alpha\Phi(K)-1=\alpha\Phi(\kRS)-1+O(\beta^2)=\frac e4+O(e^2+\beta^2)$ by \Cref{II:lem:krs}(b), and $\alpha c_0\phi(K)=2c_0\phi_0+O(e+K^2)=2c_0\phi_0+O(e+\beta^2)$. This defines $C_{\rm c}$, for $\beta\le\beta_1$ and $e\le e_{\rm a}$. Now fix $\beta_0\le\beta_1$ with
\[
 C_{\rm c}\beta_0\le\frac1{8\phi_0},\qquad C_H\beta_0\log(1/\beta_0)\le\tfrac14c_0\phi_0,
\]
and decrease $e_{\rm a}$ so that $C_{\rm c}e_{\rm a}\le\frac1{8\phi_0}$; this gives the second inequality in the first display of \eqref{II:rs:eq-curve}.

\emph{Monotonicity and limits.} Let $0<\beta'<\beta\le\beta_0$ and $K'=K_\alpha(\beta')$. By \Cref{II:rs:lem-F}(d) and \Cref{II:rs:lem-H}, $K_\alpha(\beta)<K'$ and $\rsH(\cdot,\beta)$ is nondecreasing, so
\begin{align*}
 \rsH(K_\alpha(\beta),\beta)&\le\rsH(K',\beta)=\rsH(K',\beta')+\int_{\beta'}^\beta\partial_b\rsH(K',b)\dd b\\
 &\le\rsH(K',\beta')-\tfrac14c_0\phi_0(\beta-\beta').
\end{align*}
Indeed, for $b\le\beta_0$, $\partial_b\rsH(K',b)\le-c_0\phi(K')+C_Hb\log(1/b)\le-\frac12c_0\phi_0+\frac14c_0\phi_0$ by \Cref{II:rs:lem-H}, since $\phi(K')\ge\phi(\frac14)\ge\frac12\phi_0$, $b\log(1/b)$ is increasing on $(0,\frac14]$, and $\beta_0$ was chosen accordingly. Multiplying by $\alpha\ge2$ gives \eqref{II:rs:eq-varpimono}. Since $K_\alpha(\beta)\to\kRS$ (\Cref{II:rs:lem-F}(d)) and $\rsH(k,\beta)\to\Phi(k)$ uniformly for $|k|\le1$ (\Cref{II:rs:lem-H}), $\varpi_\alpha(0+)=\alpha\Phi(\kRS)-1$. Continuity of $\varpi_\alpha$ follows from that of $K_\alpha$ and of $\rsH$, the latter by dominated convergence.
\end{proof}

We can now describe the replica-symmetric family near $\alpha=2$. Part (i) is global in the margin; parts (ii)--(iv) locate the crossing and expand the stationary point and the replicon eigenvalue in the window of margins $\kappa_e(\theta)=\kRS(2+e)-e^2\theta$ used in the rest of this part.

\begin{proposition}\label{II:prop:crossing}
There are numerical constants $e_1>0$ and $c_2>0$ such that for every $0<e<e_1$ and $\alpha=2+e$ the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item \emph{Stationary points.} For every $\kappa<\kRS$, in particular for $\kappa\in[\kRS-c_2,\kRS)$, there is exactly one RS-stationary point $q^*(\kappa)\in(0,1)$. Moreover $D_{\gamma_q}(q)>0$ for $q\in[0,q^*)$ and $D_{\gamma_q}(q)<0$ for $q\in(q^*,1)$; $q^*(\kappa)$ is the unique minimizer of $\PRS_\kappa$ on $[0,1)$; and $\kappa\mapsto q^*(\kappa)$ is continuous and strictly increasing.
\item \emph{The crossing and the replicon eigenvalue.} There is exactly one $\kd=\kd(\alpha)\in(\kRS-c_2,\kRS)$ at which $\alpha\rsH=1$ at $q^*(\kd)$. Put $\qd:=q^*(\kd)$ and $\gamma_{\mathrm d}:=\1_{[\qd,1]}$. The replicon eigenvalue $\Lambda_{\mathrm R}(\kappa)$ of \Cref{II:def:rs} at $q^*(\kappa)$ satisfies
\[
 \Lambda_{\mathrm R}(\kappa)<0\quad(\kd<\kappa<\kRS),\qquad \Lambda_{\mathrm R}(\kd)=0,\qquad \Lambda_{\mathrm R}(\kappa)>0\quad(\kRS-c_2\le\kappa<\kd).
\]
Consequently, for $\kappa\in(\kd,\kRS)$ the stationary replica-symmetric order parameter $\gamma_{q^*(\kappa)}$ is unstable in the sense of \Cref{II:rs:lem-formulas}(e).
\item \emph{Asymptotics.} As $e\downarrow0$, with $\beta_{\mathrm d}:=\beta(\qd)$,
\[
\begin{gathered}
 \kRS-\kd=\thd e^2+O\bigl(e^3\log(1/e)\bigr),\qquad \thd=\frac{(2\pi)^{3/2}}{128\,c_0^2},\\
 \beta_{\mathrm d}=\frac{e}{8c_0\phi_0}+O\bigl(e^2\log(1/e)\bigr),
\end{gathered}
\]
and the rescaled top gap of $\gamma_{\mathrm d}$ satisfies
\[
 d_{\mathrm d}:=\frac{1-\qd}{e^2}=\frac1{64c_0^2\phi_0^2}+O\bigl(e\log(1/e)\bigr)=2\phi_0\thd+O\bigl(e\log(1/e)\bigr).
\]
\item \emph{The stationary point in the window.} For every compact $\Theta\subset(0,\infty)$ there are $e_\Theta>0$ and $C_\Theta<\infty$ such that, for $0<e<e_\Theta$ and $\theta\in\Theta$, $\kappa_e(\theta)\in[\kRS-c_2,\kRS)$ and
\[
 \Bigl|\frac{1-q^*(\kappa_e(\theta))}{e^2}-2\phi_0\theta\Bigr|\le C_\Theta e .
\]
Moreover, with $t(\theta):=2\phi_0\sqrt{2\phi_0\theta}$, the value $\rsH$ at $q^*(\kappa_e(\theta))$ satisfies
\[
 \Bigl|\bigl(1-\alpha\rsH\bigr)-e\Bigl(c_0\,t(\theta)-\frac14\Bigr)\Bigr|\le C_\Theta e^2\log(1/e).
\]
In particular $c_0t(\thd)=\frac14$, that is, $t(\thd)=\td=1/(4c_0)$.
\end{enumerate}
\end{proposition}

\begin{proof}
Let $\beta_0,e_{\rm a},C_{\rm c}$ be as in \Cref{II:rs:lem-curve}(b), put $c_2:=\beta_0^2/(4\phi_0)$, and let $e_1\le\min\{e_{\rm a},\frac14\}$, to be decreased finitely often below. Then $\alpha=2+e<\pi^2/4$.

(i) By \Cref{II:rs:lem-unique}, applicable because $\alpha<\pi^2/4$, every $\kappa<\kRS$ has exactly one RS-stationary point $q^*(\kappa)$, with the stated sign pattern, and $q^*$ is continuous and strictly increasing. By \Cref{II:rs:lem-formulas}(c), $\PRS_\kappa$ strictly decreases on $[0,q^*]$ and strictly increases on $[q^*,1)$; it is continuous at $0$ by dominated convergence in \Cref{II:rs:lem-formulas}(a).

(ii) For $\kappa<\kRS$ put $\beta^*(\kappa):=\beta(q^*(\kappa))$. By (i) it is continuous and strictly decreasing, and $\kappa_\alpha(\beta^*(\kappa))=\kappa$ by \Cref{II:rs:lem-curve}(a). Conversely, for $\beta\in(0,\beta_0]$, \eqref{II:rs:eq-curve} gives $\kRS-\kappa_\alpha(\beta)\ge\beta^2/(4\phi_0)>0$, and $1/(1+\beta^2)$ is RS-stationary at $\kappa_\alpha(\beta)$ by \Cref{II:rs:lem-curve}(a); so $\beta^*(\kappa_\alpha(\beta))=\beta$ by (i). In particular $\kappa_\alpha(\beta_0)\le\kRS-c_2$, hence $\beta^*(\kappa)\in(0,\beta_0]$ for $\kappa\in[\kRS-c_2,\kRS)$. By \Cref{II:rs:lem-curve}(b), $\varpi_\alpha$ is continuous and strictly decreasing on $(0,\beta_0]$, $\varpi_\alpha(0+)=\alpha\Phi(\kRS)-1>0$ by \Cref{II:lem:krs}(b), and
\[
 \varpi_\alpha(\beta_0)\le\alpha\Phi(\kRS)-1-\tfrac12c_0\phi_0\beta_0\le\alpha\phi_0|\kRS|-\tfrac12c_0\phi_0\beta_0<0
\]
after decreasing $e_1$ (\Cref{II:lem:krs}(a),(b)). Hence $\varpi_\alpha$ has exactly one zero $\beta_{\mathrm d}\in(0,\beta_0)$, with $\varpi_\alpha>0$ on $(0,\beta_{\mathrm d})$ and $\varpi_\alpha<0$ on $(\beta_{\mathrm d},\beta_0]$. Put $\kd:=\kappa_\alpha(\beta_{\mathrm d})$, so that $\beta^*(\kd)=\beta_{\mathrm d}$. By (iii) below, $\beta_{\mathrm d}\le\beta_0/2$ after decreasing $e_1$, so $\kRS-\kd\le\frac{3\beta_{\mathrm d}^2}{4\phi_0}<c_2$ by \eqref{II:rs:eq-curve}. At $q^*(\kappa)$ we have $\alpha\rsH-1=\varpi_\alpha(\beta^*(\kappa))$ by \Cref{II:rs:lem-curve}(a), so $\Lambda_{\mathrm R}(\kappa)=-\varpi_\alpha(\beta^*)/(4(1-q^*)^2)$. For $\kappa\in[\kRS-c_2,\kRS)$, $\beta^*(\kappa)<\beta_{\mathrm d}$ exactly when $\kappa>\kd$. This gives the signs and the uniqueness of $\kd$, and \Cref{II:rs:lem-formulas}(e) applies for $\kappa\in(\kd,\kRS)$.

(iii) Letting $\beta'\downarrow0$ in \eqref{II:rs:eq-varpimono} and using \Cref{II:lem:krs}(b), $0=\varpi_\alpha(\beta_{\mathrm d})\le\alpha\phi_0|\kRS|-\frac12c_0\phi_0\beta_{\mathrm d}$, so $\beta_{\mathrm d}\le2\alpha|\kRS|/c_0\le Ce$ by \Cref{II:lem:krs}(a). As $x^2\log(1/x)$ is increasing on $(0,\frac12]$, $\beta_{\mathrm d}^2\log(1/\beta_{\mathrm d})\le Ce^2\log(1/e)$, and the expansion \eqref{II:rs:eq-curve} of $\varpi_\alpha$ at $\beta_{\mathrm d}$ gives $|\frac e4-2c_0\phi_0\beta_{\mathrm d}|\le Ce^2\log(1/e)$. Hence
\[
 \beta_{\mathrm d}=\frac{e}{8c_0\phi_0}+O\bigl(e^2\log(1/e)\bigr),\qquad \beta_{\mathrm d}^2=\frac{e^2}{64c_0^2\phi_0^2}+O\bigl(e^3\log(1/e)\bigr).
\]
By \eqref{II:rs:eq-curve} at $\beta=\beta_{\mathrm d}$, $\kRS-\kd=\beta_{\mathrm d}^2/(2\phi_0)+O(e^3)=e^2/(128c_0^2\phi_0^3)+O(e^3\log(1/e))$, and $1/(128\phi_0^3)=(2\pi)^{3/2}/128$. Finally $1-\qd=\beta_{\mathrm d}^2/(1+\beta_{\mathrm d}^2)$, so $d_{\mathrm d}=\beta_{\mathrm d}^2e^{-2}(1+O(e^2))$, and $2\phi_0\thd=1/(64c_0^2\phi_0^2)$.

(iv) Let $e_\Theta\le e_1$ be so small that $e_\Theta^2\max\Theta\le c_2$; then $\kappa_e(\theta)\in[\kRS-c_2,\kRS)$, and $\beta^*:=\beta^*(\kappa_e(\theta))\in(0,\beta_0]$ by the proof of (ii). By \Cref{II:rs:lem-curve}(a) and \eqref{II:rs:eq-curve},
\[
 e^2\theta=\kRS-\kappa_\alpha(\beta^*)=\frac{\beta^{*2}}{2\phi_0}+O\bigl(e\beta^{*2}+\beta^{*3}\bigr),\qquad \frac{\beta^{*2}}{4\phi_0}\le e^2\theta\le\frac{3\beta^{*2}}{4\phi_0} .
\]
Hence $\frac43\phi_0\theta e^2\le\beta^{*2}\le4\phi_0\theta e^2$, and then $\beta^{*2}=2\phi_0\theta e^2+O(e^3)$, with constants depending on $\Theta$. Since $1-q^*=\beta^{*2}/(1+\beta^{*2})$, the first claim follows. For the second, $\beta^*=e\sqrt{2\phi_0\theta}+O(e^2)$, $\beta^{*2}\log(1/\beta^*)\le Ce^2\log(1/e)$, and $1-\alpha\rsH=-\varpi_\alpha(\beta^*)$ by \Cref{II:rs:lem-curve}(a); insert these into \eqref{II:rs:eq-curve}. Finally $2\phi_0\thd=1/(64c_0^2\phi_0^2)$ gives $c_0t(\thd)=c_0\cdot2\phi_0\cdot\frac1{8c_0\phi_0}=\frac14$.
\end{proof}

At the stationary RS point, $\cH_{\gamma_{q^*}}(s)-\cH_{\gamma_{q^*}}(q^*)=\Lambda_{\mathrm R}(s-q^*)^2+o((s-q^*)^2)$ by \Cref{II:rs:lem-formulas}(d). The instability for $\kappa>\kd$ concerns mass split off near the atom. The longitudinal direction, in which the whole atom moves, is stable on both sides of $\kd$, since $q^*$ minimizes $\PRS_\kappa$. \Cref{II:prop:crossing} does not assert that $\gamma_{q^*}$ is a global minimizer for $\kappa\le\kd$; for $\kappa\in[\kd-ce^2,\kd]$ this is proved in \Cref{II:sec:frsb} (\Cref{II:thm:uniform}).

\section{The zero-temperature functional and a dual certificate}\label{II:rs:sec-J}

The critical margin is defined through the divergence of $\cP_*$, which is not directly computable. \Cref{II:thm:kJ} characterizes it through the zero-temperature functional $J^k$ of \eqref{II:fun:J}, in which the terminal datum $\log\Phi((x-\kappa)/\sqrt\delta)$ is replaced by its Gaussian-tail approximation $-(\kappa-x)_+^2/(2\delta)$ and the top gap is scaled out. We first record the consequences of \Cref{II:sec:functional} used below. We then prove a duality bound: a single function $g\ge k-x$ satisfying two Gaussian moment constraints forces $J^k\ge0$ for all coefficients at once, and hence $\kc\ge k$.

For $T\in(0,1]$ let $\rsS_T$ be the set of nondecreasing, right-continuous step functions $\xi:[0,T)\to[0,\infty)$ with finitely many values. For $\xi\in\rsS_T$ and $k\in\R$, $\Upsilon=\Upsilon^k_{T,\xi}$ denotes the solution of \eqref{II:fun:quadpde}, given by the Cole--Hopf recursion run backwards from the terminal datum $f_k(x)=-\frac12(k-x)_+^2$ at time $T$ with coefficient $\xi$. As in \eqref{II:fun:J}, $\Lambda_\xi(q)=1+\int_q^T\xi$, $L_\xi=\Lambda_\xi(0)$, $J^k_T(\xi)=\alpha\Upsilon(0,0)+\frac12\int_0^T\Lambda_\xi(q)^{-1}\dd q$ and $J^k=J^k_1$. The coefficient $\xi$ may exceed one. For $\xi=0$, $\Upsilon(0,0)=-\frac12\E(k-\sqrt TG)_+^2$, so
\begin{equation}\label{II:rs:eq-J0}
 J^k(0)=\tfrac12\bigl(1-\alpha m(k)\bigr),
\end{equation}
which vanishes exactly at $k=\kRS$.

\begin{lemma}\label{II:rs:lem-J}
Let $\alpha>0$ and $k\in\R$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item \emph{Two criteria.} If $J^k(\xi)<0$ for some $\xi\in\rsS_1$, then $\kc\le k$. If $J^k(\xi)\ge0$ for every $\xi\in\rsS_1$, then $\kc\ge k$.
\item \emph{The optimal process.} Let $\xi\in\rsS_1$ and $\Upsilon=\Upsilon^k_{1,\xi}$, let $B$ be a Brownian motion with natural filtration $(\cF_q)$, and let $X^*$ be the strong solution of $\dd X^*_q=\xi(q)\Upsilon_x(q,X^*_q)\dd q+\dd B_q$, $X^*_0=0$. Then $M_q:=\Upsilon_x(q,X^*_q)$ is a square-integrable $(\cF_q)$-martingale on $[0,1]$ with $M_1=(k-X^*_1)_+$, and
\[
 \Upsilon(0,0)=-\frac12\,\E\Bigl[M_1^2+\int_0^1\xi(q)M_q^2\dd q\Bigr].
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By \Cref{II:thm:kJ}, $\kc=\kappa^0_{\mathrm c}$, the infimum of the margins $k'$ for which $J^{k'}(\xi)<0$ for some nondecreasing step function $\xi$ on $[0,1)$. The first claim follows. For the second, $k'\mapsto J^{k'}(\xi)$ is nonincreasing by \Cref{II:fun:quad}(b), so $J^{k'}(\xi)\ge J^k(\xi)\ge0$ for all $k'\le k$ and $\xi\in\rsS_1$; hence $\kappa^0_{\mathrm c}\ge k$.

(b) The terminal datum $f_k$ belongs to the class of terminal data of \Cref{II:fun:control}, with $f_k'(x)=(k-x)_+$, and $\Upsilon$ is the solution considered there. By \Cref{II:fun:control}, $X^*$ exists and $M$ is a square-integrable martingale with $M_1=f_k'(X^*_1)=(k-X^*_1)_+$; it is adapted to $(\cF_q)$ because $X^*$ is a strong solution. Equality holds in the control inequality \eqref{II:fun:controlineq} for the feedback control $\theta^*_q=\xi(q)M_q$, whose cost is $\theta^{*2}_q/\xi(q)=\xi(q)M_q^2$. Hence $\Upsilon(0,0)=\E f_k(X^*_1)-\frac12\E\int_0^1\xi M_q^2\dd q$, and $f_k(X^*_1)=-\frac12M_1^2$.
\end{proof}

We now prove the duality bound. A trial control in the variational representation of $\Upsilon(0,0)$ (\Cref{II:fun:control}) gives a lower bound on $J^k(\xi)$ for a fixed $\xi$. To obtain a nonnegative lower bound uniformly in $\xi$, we use a dual object: a function $g$ lying above $k-x$ that is small in $L^2$ of the Gaussian measure and has small slope in the same space. Neither condition involves $\xi$.

\begin{theorem}\label{II:rs:thm-dual}
Let $\alpha>0$ and $k\in\R$, and let $g:\R\to\R$ be Lipschitz with $g(x)\ge k-x$ for all $x\in\R$. Assume
\begin{equation}\label{II:rs:eq-C12}
 \text{\textup{(C1)}}\quad \alpha\E g(G)^2\le1,\qquad\qquad \text{\textup{(C2)}}\quad \alpha\E g'(G)^2\le1 .
\end{equation}
Then $J^k(\xi)\ge0$ for every $\xi\in\rsS_1$.
\end{theorem}

\begin{proof}
Fix $\xi\in\rsS_1$, write $\Lambda=\Lambda_\xi$ and $L=L_\xi$, and let $B$, $(\cF_t)$, $\Upsilon$, $X^*$, and $M$ be as in \Cref{II:rs:lem-J}(b). Put $\nu:=M_1=(k-X^*_1)_+\ge0$, so that $M_s=\E[\nu\mid\cF_s]$. We divide the proof into four steps.

\proofstep{0}{Martingale representations.} Let $(P_t)$ denote the heat semigroup. Since $g$ is Lipschitz, $\partial_xP_tg=P_tg'$ for $t>0$ and $|P_tg'|\le\Lip(g)$. The martingale $\E[g(B_1)\mid\cF_r]=(P_{1-r}g)(B_r)$ has terminal value $g(B_1)$, and for $r'<1$ It\^o's formula, with $\partial_r(P_{1-r}g)=-\frac12\partial_{xx}P_{1-r}g$, gives
\[
 (P_{1-r'}g)(B_{r'})=\E g(B_1)+\int_0^{r'}(P_{1-r}g')(B_r)\dd B_r .
\]
Letting $r'\uparrow1$ in $L^2$, we obtain $g(B_1)=\E g(B_1)+\int_0^1\varsigma_r\dd B_r$ with $\varsigma_r:=(P_{1-r}g')(B_r)$, which is the Clark--Ocone formula for $g(B_1)$. By Jensen's inequality and (C2),
\begin{equation}\label{II:rs:eq-varsigma}
 \E\varsigma_r^2\le\E(P_{1-r}g'^2)(B_r)=\E g'(G)^2\le\frac1\alpha\qquad(0\le r<1).
\end{equation}
Similarly write $\nu=\E\nu+\int_0^1n_r\dd B_r$ (by the martingale representation theorem; see \cite{KaratzasShreve1991}), so that $\E M_s^2=(\E\nu)^2+\int_0^s\E n_r^2\dd r$.

\proofstep{1}{$J$ in terms of $\nu$.} Put
\[
 \mathcal Q:=\E\nu^2+\int_0^1\xi(s)\,\E M_s^2\dd s=(\E\nu)^2L+\int_0^1\Lambda(r)\,\E n_r^2\dd r ,
\]
where the second expression follows from the formula for $\E M_s^2$, Fubini's theorem, and $\Lambda(r)=1+\int_r^1\xi$. By \Cref{II:rs:lem-J}(b), $J^k(\xi)=\frac12\int_0^1\Lambda^{-1}-\frac\alpha2\mathcal Q$. Moreover $\mathcal Q=\E[\nu(k-B_1)]$. Indeed $k-B_1=(k-X^*_1)+\int_0^1\xi M_s\dd s$ and $\nu(k-X^*_1)=\nu^2$, so
\[
 \E[\nu(k-B_1)]=\E\nu^2+\int_0^1\xi(s)\E[\nu M_s]\dd s=\E\nu^2+\int_0^1\xi(s)\E M_s^2\dd s=\mathcal Q .
\]

\proofstep{2}{Comparison with $g(B_1)$.} Since $\nu\ge0$ and $g(B_1)\ge k-B_1$, the It\^o isometry and the Cauchy--Schwarz inequality, applied to $(\sqrt L\,\E\nu)(\E g(B_1)/\sqrt L)$ and to $(\sqrt{\Lambda(r)}\,n_r)(\varsigma_r/\sqrt{\Lambda(r)})$, give
\[
\begin{gathered}
 \mathcal Q\le\E[\nu g(B_1)]=\E\nu\,\E g(B_1)+\int_0^1\E[n_r\varsigma_r]\dd r\le\mathcal Q^{1/2}\mathcal R^{1/2},\\
 \mathcal R:=\frac{(\E g(B_1))^2}{L}+\int_0^1\frac{\E\varsigma_r^2}{\Lambda(r)}\dd r .
\end{gathered}
\]
Hence $\mathcal Q\le\mathcal R$ and $J^k(\xi)\ge\frac12\bigl[\int_0^1\Lambda^{-1}-\alpha\mathcal R\bigr]$.

\proofstep{3}{The sign.} The function $\Lambda^{-1}$ is nondecreasing with $\Lambda(0)^{-1}=1/L$, and $\int_0^1\E\varsigma_r^2\dd r=\Var g(B_1)$ by the It\^o isometry. Hence
\[
\begin{aligned}
 \int_0^1\frac{\dd r}{\Lambda(r)}-\alpha\mathcal R&=\frac1L\bigl[1-\alpha\Var g(B_1)-\alpha(\E g(B_1))^2\bigr]+\int_0^1\Bigl(\frac1{\Lambda(r)}-\frac1L\Bigr)\bigl(1-\alpha\E\varsigma_r^2\bigr)\dd r\\
 &\ge\frac1L\bigl(1-\alpha\E g(G)^2\bigr)\ \ge0,
\end{aligned}
\]
by \eqref{II:rs:eq-varsigma} for the integral and (C1) for the last inequality. This proves the theorem.
\end{proof}

\section{Ordering of the thresholds}\label{II:rs:sec-order}

We now construct an explicit certificate. A natural candidate is $g(x)=\beta R((x-k)/\beta)$, the terminal value of $\lambda b$ for a replica-symmetric order parameter. It satisfies $g(x)\ge(k-x)_+$, $\E g(G)^2=\rsF(k,\beta)$ and $\E g'(G)^2=\rsH(k,\beta)$, so (C1) and (C2) read $\alpha\rsF\le1$ and $\alpha\rsH\le1$. Along the stationary curve $\alpha\rsF=1$ they hold only for $\beta\ge\beta_{\mathrm d}$ (on the range of \Cref{II:rs:lem-curve}), and the certified margins $K_\alpha(\beta)\le K_\alpha(\beta_{\mathrm d})=\kd\sqrt{1+\beta_{\mathrm d}^2}$ lie below $\kd$. The loss comes from the left tail: $R(z)^2-z^2\to2$ as $z\to-\infty$, which costs $2\beta^2\Phi(k)$ in (C1) (\Cref{II:rs:lem-F}(b)). A certificate that equals $k-x$ exactly outside a window of width $O(e)$ around $k$ avoids this cost. Its price in (C1) is only cubic in the width, while it still lowers the slope enough to satisfy (C2).

\begin{theorem}\label{II:thm:ordering}
There are numerical constants $e_2>0$ and $C_{\rm ord}<\infty$ such that for $0<e<e_2$ and $\alpha=2+e$ the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item There is $k_*=k_*(\alpha)$ with $\kRS-C_{\rm ord}e^3\le k_*<\kRS$ such that $J^{k_*}(\xi)\ge0$ for every $\xi\in\rsS_1$. Consequently
\begin{equation}\label{II:rs:eq-kcupper}
 \kc(\alpha)\ge k_*(\alpha)\ge\kRS(\alpha)-C_{\rm ord}e^3 .
\end{equation}
\item $\kc(\alpha)-\kd(\alpha)\ge\frac12\thd e^2$.
\item \emph{Subcritical window.} For every compact $\Theta\subset(0,\infty)$ there is $e_\Theta>0$ such that, for $0<e<e_\Theta$ and $\theta\in\Theta$,
\[
 k_*(2+e)-\kappa_e(\theta)\ge\tfrac12e^2\min\Theta,\qquad\text{in particular}\qquad \kc(2+e)-\kappa_e(\theta)\ge\tfrac12e^2\min\Theta .
\]
\item \emph{Distance from the crossing.} There is a numerical constant $C_{\rm dc}<\infty$ such that
\[
\begin{gathered}
 \bigl|\kc(\alpha)-\kd(\alpha)-\thd e^2\bigr|\le C_{\rm dc}\,e^3\log(1/e),\qquad\text{that is,}\\
 \kc-\kd=\thd e^2+O\bigl(e^3\log(1/e)\bigr).
\end{gathered}
\]
\end{enumerate}
\end{theorem}

\begin{proof}
(i) Let $e\le e_{\rm g}$ (\Cref{II:lem:krs}), and put
\[
 \bar\beta:=2\alpha|\kRS|,\qquad \Delta:=\frac{3\phi_0\bar\beta^3}{2m_1(-1/2)},\qquad k_*:=\kRS-\Delta .
\]
By \Cref{II:lem:krs}(a), $\bar\beta\le Ce$ and $\Delta\le C_{\rm ord}e^3$, and for small $e$ we have $k_*\ge-\frac12$ and $|k_*|+\bar\beta\le\frac12$. Define $\mathfrak g:\R\to\R$ by $\mathfrak g(z)=-z$ for $z\le-1$, $\mathfrak g(z)=1$ for $-1\le z\le0$, and $\mathfrak g(z)=(1-z/2)_+$ for $z\ge0$, and put
\[
 g(x):=\bar\beta\,\mathfrak g\Bigl(\frac{x-k_*}{\bar\beta}\Bigr).
\]
Since $\mathfrak g(z)\ge-z$ for all $z$, $g(x)\ge k_*-x$. The function $g$ is Lipschitz with $g'=-1$ on $(-\infty,k_*-\bar\beta)$, $g'=0$ on $(k_*-\bar\beta,k_*)$, $g'=-\frac12$ on $(k_*,k_*+2\bar\beta)$ and $g'=0$ on $(k_*+2\bar\beta,\infty)$.

\emph{Condition (C2).} Since $\phi\ge\phi(|k_*|+\bar\beta)$ on $[k_*-\bar\beta,k_*]$ and $\phi\le\phi_0$,
\begin{align*}
 \E g'(G)^2&=\Phi(k_*-\bar\beta)+\tfrac14\bigl(\Phi(k_*+2\bar\beta)-\Phi(k_*)\bigr)\\
 &\le\Phi(k_*)-\bar\beta\,\phi\bigl(|k_*|+\bar\beta\bigr)+\tfrac12\bar\beta\phi_0\le\Phi(\kRS)-\tfrac38\bar\beta\phi_0,
\end{align*}
because $\phi(|k_*|+\bar\beta)\ge\phi(\frac12)=\phi_0\e^{-1/8}\ge\frac78\phi_0$ and $k_*<\kRS$. By \Cref{II:lem:krs}(b), $\alpha\Phi(\kRS)\le1+\alpha\phi_0|\kRS|$; with $\bar\beta=2\alpha|\kRS|$ and $\alpha\ge2$,
\[
 \alpha\E g'(G)^2\le1+\alpha\phi_0|\kRS|\bigl(1-\tfrac34\alpha\bigr)\le1-\tfrac12\alpha\phi_0|\kRS|<1 .
\]

\emph{Condition (C1).} With $z=(x-k_*)/\bar\beta$, we have $0\le g(x)^2-(k_*-x)_+^2=\bar\beta^2(\mathfrak g(z)^2-z_-^2)\le\bar\beta^2\1_{[-1,2]}(z)$: on $[-1,0]$ the difference is $1-z^2$, and on $[0,2]$ it is $(1-z/2)^2$. Hence
\[
 \E g(G)^2\le m(k_*)+\bar\beta^2\Prob\bigl(G\in[k_*-\bar\beta,k_*+2\bar\beta]\bigr)\le m(k_*)+3\phi_0\bar\beta^3 .
\]
By convexity of $m$ and $m'=2m_1\ge2m_1(-\frac12)$ on $[-\frac12,0]$,
\[
 \alpha m(k_*)\le\alpha m(\kRS)-2\alpha m_1(-\tfrac12)\Delta=1-3\alpha\phi_0\bar\beta^3 .
\]
Therefore $\alpha\E g(G)^2\le1$.
By \Cref{II:rs:thm-dual}, $J^{k_*}(\xi)\ge0$ for every $\xi\in\rsS_1$, and \Cref{II:rs:lem-J}(a) gives $\kc\ge k_*$.

(ii) Take $e_2\le e_1$. By (i) and \Cref{II:prop:crossing}(iii), $\kc-\kd\ge\kRS-\kd-C_{\rm ord}e^3=\thd e^2-O(e^3\log(1/e))\ge\frac12\thd e^2$ for small $e$.

(iii) $k_*-\kappa_e(\theta)=e^2\theta-\Delta\ge e^2\min\Theta-C_{\rm ord}e^3\ge\frac12e^2\min\Theta$ for small $e$.

(iv) By \Cref{II:fun:finite}, $\kc\le\kRS$; with (i), $0\le\kRS-\kc\le C_{\rm ord}e^3$. Write $\kc-\kd=(\kRS-\kd)-(\kRS-\kc)$ and use \Cref{II:prop:crossing}(iii): $|\kc-\kd-\thd e^2|\le|\kRS-\kd-\thd e^2|+C_{\rm ord}e^3\le Ce^3\log(1/e)$.
\end{proof}

\begin{remark}\label{II:rs:rem-Theta}
By \Cref{II:thm:ordering}(iii), every compact interval $\Theta\subset(0,\infty)$ lies in the \emph{subcritical range}: for all sufficiently small $e$, the margins $\kappa_e(\theta)$, $\theta\in\Theta$, lie below $\kc$ by at least $\frac12e^2\min\Theta$. This rests on the lower bound \eqref{II:rs:eq-kcupper}, which is proved with the explicit dual certificate; every later use of the subcriticality of $\Theta$ depends on it. From now on $\Theta\subset(0,\infty)$ denotes a fixed compact interval, and we write $\theta_-:=\min\Theta>0$ and $\theta_+:=\max\Theta$. Up to \Cref{II:flat:ss-conv-cross}, $\Theta$ is arbitrary, and all constants depend on $\Theta$ only through $\theta_\pm$. From \Cref{II:flat:ss-conv-cross} on, we assume in addition that $\Theta$ contains $\thd$ in its interior; \Cref{II:sec:frsb} takes $\Theta=[\frac12\thd,2\thd]$.
\end{remark}

We now prove that the replica-symmetric formula overestimates $\kc$ at order $e^3$. The negative witness is a coefficient carried by a top layer of width $\varepsilon\asymp e^2$ and total mass one. At $k=\kRS$ the value $J^{\kRS}(0)$ vanishes by \eqref{II:rs:eq-J0}; the layer gains an amount linear in $\varepsilon$ with coefficient proportional to $\alpha\Phi(\kRS)-1\approx e/4$, at a cost of order $\varepsilon^{3/2}$, and the choice $\varepsilon\asymp e^2$ balances the two. The value of $J^k$ at a one-block coefficient involves exponential moments of the form $\E\exp(-t(a-G)_+^2)$, which also enter the upper bound on the capacity in \cite[Definition~2 and Theorem~4.2]{MontanariZhongZhou2024}. The function $J_\ell(k)$ of Part~I, \Cref{I:sec:gardner}, is $J^k(\xi_\varepsilon)$ at $\varepsilon=\ell$, for the one-block coefficient $\xi_\varepsilon=\varepsilon^{-1}\1_{[1-\varepsilon,1)}$ of Step~1 below.

\begin{theorem}\label{II:thm:cubic}
There are numerical constants $e_3>0$ and $c_{\rm cub}>0$ such that for $0<e<e_3$ and $\alpha=2+e$,
\[
 \kRS(\alpha)-\kc(\alpha)\ge c_{\rm cub}e^3 .
\]
Together with \Cref{II:thm:ordering}(i), $c_{\rm cub}e^3\le\kRS-\kc\le C_{\rm ord}e^3$.
\end{theorem}

\begin{proof}
We divide the proof into four steps.

\proofstep{1}{An exact formula.} For $0<\varepsilon\le\frac12$ let $\xi_\varepsilon:=\varepsilon^{-1}\1_{[1-\varepsilon,1)}\in\rsS_1$ and $p:=1-\varepsilon$. Put
\[
 \mathfrak f(z):=\log\E\exp\bigl(-\tfrac12(z+G)_-^2\bigr)=\log\Bigl[\Phi(z)+2^{-1/2}\e^{-z^2/4}\Phi(-z/\sqrt2)\Bigr],
\]
where the second expression follows by splitting the expectation according to the sign of $z+G$ and completing the square, $(z+g)^2+g^2=2(g+z/2)^2+z^2/2$. On the top block the coefficient is $1/\varepsilon$, and $(k-x-\sqrt\varepsilon G)_+^2/\varepsilon=(z+G)_-^2$ with $z=(x-k)/\sqrt\varepsilon$; so the Cole--Hopf step gives $\Upsilon(p,x)=\varepsilon\,\mathfrak f((x-k)/\sqrt\varepsilon)$. Below $p$ the coefficient vanishes, so $\Upsilon(0,0)=\varepsilon\E\mathfrak f(Z_\varepsilon)$ with $Z_\varepsilon:=(\sqrt pG-k)/\sqrt\varepsilon$. Since $\Lambda_{\xi_\varepsilon}=2$ on $[0,p)$ and $\Lambda_{\xi_\varepsilon}(q)=1+(1-q)/\varepsilon$ on $[p,1)$, the entropy term equals $\frac12(\frac p2+\varepsilon\log2)$. Hence
\[
 J^k(\xi_\varepsilon)=\alpha\varepsilon\,\E\mathfrak f(Z_\varepsilon)+\frac p4+\frac{\varepsilon\log2}2 .
\]

\proofstep{2}{The remainder.} Put $\mathfrak r(z):=\mathfrak f(z)+\frac14z_-^2+\frac{\log2}2\1_{\{z<0\}}$; only an upper bound on $\mathfrak r$ is needed. For $z\ge0$, $\e^{\mathfrak f}\le1$, so $\mathfrak r(z)=\mathfrak f(z)\le0$. For $z<0$ let $\mathfrak a(z):=\E\,\e^{-(z+G)^2/2}=2^{-1/2}\e^{-z^2/4}$. Then $\mathfrak r=\log(\e^{\mathfrak f}/\mathfrak a)$, and $\e^{\mathfrak f}-\mathfrak a=\E[1-\e^{-(z+G)^2/2};z+G>0]\le\Phi(z)$, so $\mathfrak r(z)\le\Phi(z)/\mathfrak a(z)$. The right side is at most $\sqrt2\,\e^{1/4}$ on $[-1,0)$, and at most $\sqrt2\phi_0\e^{-z^2/4}/|z|$ for $z\le-1$ by \Cref{II:fun:gauss}(b). Thus $\mathfrak r\le\bar{\mathfrak r}:=(\Phi/\mathfrak a)\1_{(-\infty,0)}\in L^1(\R)$. Using $\E(Z_\varepsilon)_-^2=m(k;p)/\varepsilon$ with $m(k;p):=\E(k-\sqrt pG)_+^2$, so that $m(k;1)=m(k)$, and $\Prob(Z_\varepsilon<0)=\Phi(k/\sqrt p)$,
\[
 J^k(\xi_\varepsilon)=\frac{p-\alpha m(k;p)}4+\frac{\varepsilon\log2}2\bigl(1-\alpha\Phi(k/\sqrt p)\bigr)+\alpha\varepsilon\,\E\mathfrak r(Z_\varepsilon).
\]

\proofstep{3}{Expansion.} Let $|k|\le1$ and $\alpha\le3$. The density of $Z_\varepsilon$ is $z\mapsto\sqrt\varepsilon\,\phi_p(k+\sqrt\varepsilon z)\le\sqrt{2\varepsilon}\,\phi_0$, where $\phi_p$ is the $N(0,p)$ density, so $\alpha\varepsilon\E\mathfrak r(Z_\varepsilon)\le3\sqrt2\phi_0\|\bar{\mathfrak r}\|_{L^1}\varepsilon^{3/2}$. By Gaussian integration by parts, $\partial_tm(k;t)=\Phi(k/\sqrt t)$. For $t\in[\frac12,1]$, $|\partial_t\Phi(k/\sqrt t)|=|k|\phi(k/\sqrt t)/(2t^{3/2})\le\sqrt2\phi_0|k|\le|k|$, so $|\Phi(k/\sqrt t)-\Phi(k)|\le|k|(1-t)$. Since $m(k)-m(k;p)=\int_p^1\Phi(k/\sqrt t)\dd t$, this gives $|m(k;p)-m(k)+\varepsilon\Phi(k)|\le\varepsilon^2$ and $|\Phi(k/\sqrt p)-\Phi(k)|\le\varepsilon$. Hence, with $p=1-\varepsilon$,
\[
\begin{aligned}
 \frac{p-\alpha m(k;p)}4&\le\frac{1-\alpha m(k)}4+\frac\varepsilon4\bigl(\alpha\Phi(k)-1\bigr)+\frac{\alpha\varepsilon^2}4,\\
 \frac{\varepsilon\log2}2\bigl(1-\alpha\Phi(k/\sqrt p)\bigr)&\le-\frac{\varepsilon\log2}2\bigl(\alpha\Phi(k)-1\bigr)+\frac{\alpha\log2}2\varepsilon^2 .
\end{aligned}
\]
Adding these bounds and the bound on $\alpha\varepsilon\E\mathfrak r(Z_\varepsilon)$, and using $\varepsilon^2\le\varepsilon^{3/2}$ and $\alpha\le3$, we obtain, with $\mathsf d:=\log2-\frac12$,
\begin{equation}\label{II:rs:eq-cubexp}
 J^k(\xi_\varepsilon)\le\frac{1-\alpha m(k)}4-\frac\varepsilon2\,\mathsf d\,\bigl(\alpha\Phi(k)-1\bigr)+C_J\varepsilon^{3/2},
\end{equation}
where $C_J:=\frac34+\frac32\log2+3\sqrt2\phi_0\|\bar{\mathfrak r}\|_{L^1}$ is a numerical constant. Here $\mathsf d>0$ because $\log2=\int_1^2t^{-1}\dd t>\frac12$.

\proofstep{4}{Choice of $\varepsilon$.} At $k=\kRS$, $1-\alpha m(\kRS)=0$ and, by \Cref{II:lem:krs}(b), $\alpha\Phi(\kRS)-1\ge c_\Phi e$ with $c_\Phi:=m_1(-\frac12)/(4\phi_0)$. Let $t_*:=(\mathsf dc_\Phi/(4C_J))^2$ and $\varepsilon:=t_*e^2\le\frac12$. Then \eqref{II:rs:eq-cubexp} gives
\[
 J^{\kRS}(\xi_\varepsilon)\le-\frac{\mathsf dc_\Phi}2t_*e^3+C_Jt_*^{3/2}e^3=-\frac{\mathsf dc_\Phi}4t_*e^3=:-c_4e^3 .
\]
Let $c_{\rm cub}:=c_4/3$. By \Cref{II:fun:quad}(b), and since $m_1(t)\le m_1(0)=\phi_0$ for $t\le0$ and $\alpha\phi_0\le3\phi_0\le\frac32$,
\[
 J^{\kRS-c_{\rm cub}e^3}(\xi_\varepsilon)\le J^{\kRS}(\xi_\varepsilon)+\alpha\phi_0c_{\rm cub}e^3\le-c_4e^3+\tfrac12c_4e^3<0 .
\]
By \Cref{II:rs:lem-J}(a), $\kc\le\kRS-c_{\rm cub}e^3$.
\end{proof}

The two cubic bounds are statements about the zero-temperature functional $J$ only: \Cref{II:thm:ordering}(i) certifies $J^{k_*}\ge0$ and \Cref{II:thm:cubic} exhibits $J^{\kRS-c_{\rm cub}e^3}(\xi_\varepsilon)<0$; they are transferred to $\kc$ through the characterization $\kc=\kappa^0_{\mathrm c}$ of \Cref{II:thm:kJ}.

\begin{corollary}\label{II:cor:nonrs}
Let $0<e<\min\{e_1,e_2,e_3\}$ and $\alpha=2+e$. Then $\kd<\kc<\kRS$, and for every $\kappa\in(\kd,\kc)$ the functional $\cP_\kappa$ has global minimizers, and no global minimizer is replica symmetric: $\mu_\gamma$ is not a point mass. In particular every global minimizer has at least two support points.
\end{corollary}

\begin{proof}
The inequalities $\kd<\kc$ and $\kc<\kRS$ are \Cref{II:thm:ordering}(ii) and \Cref{II:thm:cubic}. Minimizers exist by \Cref{II:fun:critical,II:fun:existence}. Suppose that $\gamma=\gamma_q$ is a global minimizer at some $\kappa\in(\kd,\kc)$. By \Cref{II:prop:kkt}(c), $0<q<1$ and $D_{\gamma_q}(q)=0$, so $q$ is RS-stationary at $\kappa$. Since $\kappa\in(\kd,\kRS)$, \Cref{II:prop:crossing}(i) gives $q=q^*(\kappa)$, and \Cref{II:prop:crossing}(ii) gives $\Lambda_{\mathrm R}(\kappa)<0$. By \Cref{II:rs:lem-formulas}(e), $\gamma_q$ is not a global minimizer, a contradiction.
\end{proof}

\Cref{II:cor:nonrs} says nothing about the structure of the minimizers beyond having two support points, and it does not use the uniqueness results of later chapters. Their interval structure for $\kappa$ immediately above $\kd$ is established in \Cref{II:sec:frsb}.

\chapter{Rescaled variables and a priori bounds for minimizers}\label{II:sec:apriori}

For $\alpha=2+e$ and margins $\kappa=\kappa_e(\theta)=\kRS-e^2\theta$, the relevant overlaps lie within $O(e^2)$ of one, and the relevant values of $x-\kappa$ are of order $e$. This chapter introduces variables adapted to these scales and proves the a priori bounds of Step~1 in \Cref{II:sec:intro-ideas} for all exact global minimizers. In \Cref{II:ap:sec-resc,II:ap:sec-decomp} we restate the identities of \Cref{II:sec:functional} in rescaled variables (\Cref{II:ap:lem-rescaled}) and write the value $\cP_\kappa(\gamma)$ exactly in terms of the rescaled solution at the bottom of the support (\Cref{II:lem:valueformula}). \Cref{II:prop:decomp} splits this value into a term $K_e(q_0)$ that depends only on $q_0$, three explicit terms that depend on $\gamma$ only through the bottom $q_0$, the rescaled mass $\ell_0$, and an entropy-type quantity $\widetilde\Gamma$, and a remainder $\alpha\E W(Y_0)$ with $W$ integrable; \Cref{II:lem:level0} expands the coefficients to first order in $e$, and \Cref{II:lem:rsvalue} evaluates the replica-symmetric trial order parameters. In \Cref{II:ap:sec-bottom} we read off bounds on the mass and the depth from the first-order condition $D(q_0)=0$ at the bottom of the support (\Cref{II:lem:bottom}). In \Cref{II:ap:sec-bounds} we prove that every global minimizer satisfies $c\,e^2\le d\le\Dtop$, $\ell_0\le L$, and $s_0\le C_0e^{-2/3}$, uniformly in $\theta\in\Theta$ (\Cref{II:thm:gapD,II:thm:upper}). \Cref{II:sec:depth} improves the depth bound to $s_0=O(1)$, and \Cref{II:sec:compact} uses all of these bounds; \Cref{II:prop:decomp,II:lem:level0,II:lem:rsvalue} are also the starting point of the flat limit in \Cref{II:sec:flat}.

Rescalings of a similar kind appear in the physics analysis of the jamming limit \cite[(67)--(68)]{FPSUZ2017}, where $\lambda$ is divided by the distance to the jamming line and $x-\kappa$ is compared with $\sqrt{1-q}$; see also \cite{CKPUZ2014JSM} for hard spheres.

Throughout this chapter, $\alpha=2+e$ with $e\in(0,1]$, $\Theta\subset(0,\infty)$ is a compact interval as in \Cref{II:rs:rem-Theta}, $\theta_-=\min\Theta$ and $\theta_+=\max\Theta$, and $\kappa=\kappa_e(\theta)$ with $\theta\in\Theta$ unless stated otherwise. Constants $c,C$ depend only on $\Theta$ unless stated otherwise.

\section{Rescaled variables}\label{II:ap:sec-resc}

\begin{definition}\label{II:def:rescaled}
Let $e>0$, $\kappa\in\R$, and let $\gamma\in\cU$ have top $Q=1-\delta$ and bottom $q_0=\min\supp\mu_\gamma$; write $\lambda=\lambda_\gamma$ and $u=u_\gamma(\cdot,\cdot;\kappa)$. The \emph{level} and the \emph{rescaled space variable} are
\[
 s=\frac{1-q}{e^2},\qquad q(s):=1-e^2s,\qquad y=\frac{x-\kappa}e .
\]
The \emph{rescaled profile} and its primitive are
\[
 \zeta(s):=\gamma(1-e^2s)\quad(s\in[0,e^{-2}]),\qquad \ell(s):=\int_0^s\zeta(t)\dd t,
\]
so that $\lambda(q(s))=e^2\ell(s)$. The \emph{top gap}, the \emph{depth}, and the \emph{mass} are
\[
 d:=\frac\delta{e^2},\qquad s_0:=\frac{1-q_0}{e^2},\qquad \ell_0:=\ell(s_0)=\frac{\lambda(0)}{e^2}.
\]
On $(0,e^{-2}]\times\R$ we put
\[
 U(s,y):=u\bigl(q(s),\kappa+ey\bigr),\qquad v(s,y):=-\ell(s)U_{yy}(s,y),\qquad \Psi(s,y):=\ell(s)U_y(s,y)+y,
\]
\[
 F(s,y):=s\bigl(-U_{yy}(s,y)\bigr)-U_y(s,y)\Psi(s,y).
\]
The endpoint $s=0$ corresponds to the singular hard wall $q=1$ and is not in the domain of these smooth functions; the profile $\zeta$ and its primitive $\ell$ are nevertheless defined at $s=0$.
For $s\ge d$ also put
\[
 \Gamma(s):=\frac12\log d+\frac12\int_d^s\frac{\dd t}{\ell(t)},\qquad \widetilde\Gamma:=\Gamma(s_0)-\frac12\log\ell_0 .
\]
Finally $Y_s:=(X_{q(s)}-\kappa)/e$ for $s\in[d,e^{-2}]$, and $Y_0:=Y_{s_0}$. We call $\gamma$ (or $\zeta$) a \emph{step profile} if it takes finitely many values.
\end{definition}

Levels $s\in[d,e^{-2}]$ correspond to $q\in[0,Q]$. In rescaled variables $v=\lambda c$ becomes $v=-\ell U_{yy}$, and the harmonic function $\psi=\lambda b+x-\kappa$ of \eqref{II:fun:psi} becomes $\Psi=\psi/e$. The rescaled profile $\zeta$ is nonincreasing and left-continuous, $\zeta=1$ on $[0,d]$, $\zeta<1$ on $(d,e^{-2}]$ (because $Q\in\supp\mu_\gamma$), $\zeta>0$ on $[0,s_0)$ (because $q_0\in\supp\mu_\gamma$) and $\zeta=0$ on $(s_0,e^{-2}]$; also $\zeta(d+)=\gamma(Q-)$. Hence $\ell$ is concave and nondecreasing, $\ell(s)=s$ on $[0,d]$, $\ell\le s$, and $d\le\ell_0\le s_0$. Since $(\log\ell)'=\zeta/\ell\le1/\ell$ on $[d,s_0]$,
\begin{equation}\label{II:ap:eq-Gammatilde}
 \widetilde\Gamma=\frac12\log\frac d{\ell_0}+\frac12\int_d^{s_0}\frac{\dd t}{\ell(t)}\ \ge\ 0 .
\end{equation}

\begin{lemma}\label{II:ap:lem-rescaled}
Let $\gamma\in\cU$, $\kappa\in\R$, and $e>0$. On $[d,e^{-2}]\times\R$:
\begin{enumerate}[label=\textup{(\alph*)}]
\item $U\le0$, $U_y>0$, $0<v<1$, $v_y<0$, $\Psi>0$, and $\Psi_y=1-v$; $\Psi(s,\cdot)$ is convex and increasing, and $\ell U_y$ is decreasing in $y$, with $(\ell U_y)_y=-v$. At the top level,
\[
 U(d,y)=\log\Phi(y/\sqrt d),\qquad U_y(d,y)=R(y/\sqrt d)/\sqrt d,\qquad \Psi(d,y)=\sqrt d\,\Rbar(y/\sqrt d).
\]
On every open interval of levels on which $\zeta\equiv m$, $U$ is smooth and $U_s=\frac12\bigl(U_{yy}+mU_y^2\bigr)$.
\item \emph{The sandwich.}
\begin{equation}\label{II:ap:eq-P}
 v\le U_y\Psi\le\frac s{\ell(s)}\,v ;
\end{equation}
equivalently, $F\ge0$ and $v\le U_y\Psi$.
\item For $y<0$: $U_y(s,y)\ge|y|/\ell(s)$ and $\Psi(s,y)\le\min\{\sqrt s,s/|y|\}$. For $y>0$: $y<\Psi(s,y)\le y+\min\{\sqrt s,s/y\}$.
\item Let $q=q(s)$, $x=\kappa+ey$, and let $X^{q,x}$ be the diffusion \eqref{II:fun:X} started from $x$ at time $q$. Then
\[
 \Psi(s,y)=\E\Bigl[\sqrt d\,\Rbar\Bigl(\frac{X^{q,x}_Q-\kappa}{e\sqrt d}\Bigr)\Bigr]\ \ge\ \max\Bigl\{\E\bigl(y+\sqrt{s-d}\,G\bigr)_+,\ \sqrt d\,\Rbar\bigl(y/\sqrt d\bigr)\Bigr\}.
\]
\end{enumerate}
\end{lemma}

\begin{proof}
Under the change of variables, $b=U_y/e$, $c=-U_{yy}/e^2$, $\lambda=e^2\ell$, $\lambda c=v$, $\psi=e\Psi$, $\partial_x=e^{-1}\partial_y$, and $(1-q)/\lambda=s/\ell$.

(a) The signs are \Cref{II:lem:regularity}(b),(c) and \Cref{II:lem:generator}(b), and $(\ell U_y)_y=\ell U_{yy}=-v$. The top formulas follow from \eqref{II:fun:top}, $R'=-V$, and $\Rbar=z+R$. Since $\partial_s=-e^2\partial_q$, the equation $u_q=-\frac12(u_{xx}+\gamma u_x^2)$ becomes $U_s=\frac12(U_{yy}+\zeta U_y^2)$ (\Cref{II:lem:regularity}(a)).

(b) The sandwich $v\le b\psi\le\frac{1-q}\lambda v$ of \Cref{II:lem:sandwich}(a) becomes \eqref{II:ap:eq-P}. Since $s(-U_{yy})=\frac s\ell v$, the upper half is $F\ge0$.

(c) Let $y<0$. Since $\Psi>0$, $\ell U_y=\Psi-y>|y|$. By \eqref{II:ap:eq-P} and $v<1$, $\Psi\le s/(\ell U_y)<s/|y|$. At $y=0$, $\Psi=\ell U_y$, so $\Psi(s,0)^2=\ell U_y\Psi\le sv<s$; since $\Psi$ increases in $y$, $\Psi(s,y)\le\sqrt s$ for $y\le0$. Let $y>0$. Then $\Psi>y$ because $U_y>0$, so $\ell U_y\le s/\Psi<s/y$ by \eqref{II:ap:eq-P}; and $\ell U_y$ is decreasing in $y$, so $\ell U_y(s,y)\le\ell U_y(s,0)=\Psi(s,0)\le\sqrt s$.

(d) By \Cref{II:lem:generator}(b), $\psi(q,x)=\E\psi(Q,X^{q,x}_Q)$, and $\psi(Q,x')=\sqrt\delta\,\Rbar((x'-\kappa)/\sqrt\delta)$; divide by $e$. Put $\Xi:=(X^{q,x}_Q-\kappa)/e$. Since the drift of $X$ is nonnegative, \eqref{II:fun:XgeB} gives $X^{q,x}_Q\ge x+B_Q-B_q$, so $\Xi\ge y+(B_Q-B_q)/e$, a Gaussian variable with mean $y$ and variance $s-d$. Since $\Rbar(z)>z$, $\Rbar>0$, and $\Rbar$ is increasing, $\sqrt d\,\Rbar(\Xi/\sqrt d)\ge\Xi_+\ge(y+(B_Q-B_q)/e)_+$, which gives the first lower bound. Since $\Rbar$ is convex and increasing (\Cref{II:fun:gauss}(a)) and $\E\Xi\ge y$, Jensen's inequality gives the second.
\end{proof}

\section{The value formula and the exact decomposition}\label{II:ap:sec-decomp}

Below its bottom $q_0$ the order parameter vanishes, so the diffusion $X$ is a Brownian motion there and $u$ solves the heat equation. This makes the input of the rescaled problem an explicit Gaussian.

\begin{lemma}\label{II:lem:valueformula}
Let $\alpha>0$, let $\gamma\in\cU$ with $q_0>0$, let $\kappa\in\R$ and $e>0$. Then $Y_0=(B_{q_0}-\kappa)/e$ has the Gaussian law $N(-\kappa/e,\,q_0/e^2)$, with density
\[
 p_0(y)=\frac e{\sqrt{q_0}}\,\phi\Bigl(\frac{ey+\kappa}{\sqrt{q_0}}\Bigr)\le\frac{e\phi_0}{\sqrt{q_0}},
\]
and
\begin{equation}\label{II:ap:eq-value}
 \cP_\kappa(\gamma)=\alpha\E U(s_0,Y_0)+\Gamma(s_0)+\frac{q_0}{2e^2\ell_0}+\log e .
\end{equation}
\end{lemma}

\begin{proof}
Since $\gamma=0$ on $[0,q_0)$, the drift of $X$ vanishes there, so $X_{q_0}=B_{q_0}$; and by \Cref{II:fun:colehopf}(a) with $m=0$, $u(0,0)=\E u(q_0,B_{q_0})=\E U(s_0,Y_0)$. The entropy is $\CS(\gamma)=\frac12\int_0^Q\lambda^{-1}+\frac12\log\delta$. On $[0,q_0]$ we have $\lambda=\lambda(0)=e^2\ell_0$, so $\frac12\int_0^{q_0}\lambda^{-1}=\frac{q_0}{2e^2\ell_0}$. Substituting $q=1-e^2t$ on $[q_0,Q]$ gives $\frac12\int_{q_0}^Q\lambda^{-1}\dd q=\frac12\int_d^{s_0}\ell^{-1}\dd t$. Finally $\frac12\log\delta=\log e+\frac12\log d$.
\end{proof}

The proof uses only that $\gamma=0$ on $[0,q_0)$. Hence \Cref{II:lem:valueformula}, and with it \Cref{II:prop:decomp} below, remains valid verbatim if $q_0$ is replaced by any level $q_1\in(0,q_0]$, with $s_0$ replaced by $s_1=(1-q_1)/e^2$ and $Y_0$ by $(B_{q_1}-\kappa)/e$; the mass is unchanged, $\ell(s_1)=\ell_0$, because $\zeta=0$ on $(s_0,s_1]$, and \eqref{II:ap:eq-Gammatilde} continues to hold with $s_1$ in place of $s_0$.

The next lemma records the tails of $U$. In the far left, the terminal datum $\log\Phi(y/\sqrt d)$ behaves like $-y^2/(2d)-\log|y|$. Below the top the quadratic coefficient becomes $1/(2\ell(s))$, the logarithm keeps coefficient one, and the constant term records the entropy $\Gamma$. This is \Cref{II:lem:regularity}(b),(d),(e) in rescaled variables.

\begin{lemma}\label{II:ap:lem-asym}
Let $\gamma\in\cU$, let $\kappa\in\R$ and $e>0$, and let $r\in(Q,1)$. There are $C,Y_1<\infty$, depending only on $e$, $|\kappa|$, and $r$, such that for $s\in[d,e^{-2}]$:
\begin{enumerate}[label=\textup{(\alph*)}]
\item $0\ge U(s,y)\ge-C(1+y^2)$ for all $y\in\R$, and $U(s,y)\ge-C\,\e^{-y^2/(8s)}$ for $y\ge0$;
\item with $\omega(s):=\log\ell(s)-\Gamma(s)-\log\sqrt{2\pi}$,
\[
 \Bigl|U(s,y)+\frac{y^2}{2\ell(s)}+\log|y|-\omega(s)\Bigr|\le\frac{C}{y^2}\qquad(y\le-Y_1).
\]
\end{enumerate}
\end{lemma}

\begin{proof}
Put $q=1-e^2s\in[0,Q]$ and $x=\kappa+ey$, and apply \Cref{II:lem:regularity}(b),(d),(e) with the cutoff $r$ and $K_0=|\kappa|$. Part (a) follows from $u\le0$, the quadratic lower bound of \Cref{II:lem:regularity}(b), \Cref{II:lem:regularity}(d), and $(x-\kappa)^2/(8(1-q))=y^2/(8s)$. For (b), we have $(x-\kappa)^2/(2\lambda(q))=y^2/(2\ell(s))$ and $\log(\kappa-x)=\log e+\log|y|$. Since $\lambda=e^2\ell$, $\delta=e^2d$, and the substitution $t=1-e^2t'$ gives $\int_q^Q\lambda(t)^{-1}\dd t=\int_d^s\ell(t')^{-1}\dd t'$, the constant \eqref{II:fun:omega} of \Cref{II:lem:regularity}(e) equals
\[
 \log\bigl(e^2\ell(s)\bigr)-\tfrac12\log\bigl(e^2d\bigr)-\tfrac12\int_d^s\frac{\dd t'}{\ell(t')}-\log\sqrt{2\pi}=\log e+\omega(s).
\]
The terms $\log e$ cancel, and the error $C/(\kappa-x)^2$ equals $Ce^{-2}/y^2$.
\end{proof}

We now split $\cP_\kappa(\gamma)$. The explicit left asymptotics of \Cref{II:ap:lem-asym} can be integrated against the Gaussian law exactly. What remains is a function $W$ that is integrable on $\R$. The estimate $|\alpha\E W(Y_0)|\le\alpha e\phi_0q_0^{-1/2}\|W\|_{L^1}$ makes this contribution $O(e)$ on classes where $q_0$ is bounded away from zero and $\|W\|_{L^1}$ is uniformly bounded.

\begin{proposition}\label{II:prop:decomp}
Let $\alpha>0$, let $\gamma\in\cU$ with $q_0>0$, let $\kappa\in\R$ and $e>0$. Define
\[
\begin{gathered}
 k_0:=\frac\kappa{\sqrt{q_0}},\qquad \rho:=\alpha\Phi(k_0),\qquad c_e(q_0):=\frac{q_0\bigl(1-\alpha m(k_0)\bigr)}{2e^2},\\
 \omega(s_0):=\log\ell_0-\Gamma(s_0)-\log\sqrt{2\pi},
\end{gathered}
\]
\[
 K_e(q_0):=\log e-\alpha\E\bigl[\log|Y_0|;\,Y_0\le-1\bigr]-\rho\log\sqrt{2\pi},
\]
\[
 W(y):=U(s_0,y)+\frac{y_-^2}{2\ell_0}-\omega(s_0)\1_{\{y\le0\}}+\log|y|\,\1_{\{y\le-1\}},
\]
and the profile-independent constant $K_e:=\log e-\alpha\E[\log|Y^*|;Y^*\le-1]-\alpha\Phi(\kappa)\log\sqrt{2\pi}$, where $Y^*:=(G-\kappa)/e$; this is $K_e(q_0)$ at $q_0=1$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\E|W(Y_0)|<\infty$ and
\begin{equation}\label{II:ap:eq-decomp}
 \cP_\kappa(\gamma)=K_e(q_0)+\frac{c_e(q_0)}{\ell_0}+\frac{1+\rho}2\log\ell_0+(1-\rho)\widetilde\Gamma+\alpha\E W(Y_0).
\end{equation}
Here $K_e(q_0)$, $c_e(q_0)$, and $\rho$ depend on $\gamma$ only through $q_0$, and $\widetilde\Gamma\ge0$.
\item $W$ is bounded on compact sets, $W(y)=O(y^{-2})$ as $y\to-\infty$, and $W(y)=U(s_0,y)\in[-C_\gamma\e^{-y^2/(8s_0)},0]$ for $y>0$. In particular $W\in L^1(\R)$. The constants here depend on $\gamma$ (through a cutoff $r\in(Q,1)$) and on $e$; no bound on $\|W\|_{L^1}$ uniform in $e$ is claimed at this stage.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Put $\mathcal E(y):=-\frac{y_-^2}{2\ell_0}+\omega(s_0)\1_{\{y\le0\}}-\log|y|\1_{\{y\le-1\}}$, so that $U(s_0,\cdot)=\mathcal E+W$. Both $U(s_0,\cdot)$ (by \Cref{II:ap:lem-asym}(a)) and $\mathcal E$ have at most quadratic growth, so $W(Y_0)$ is integrable. Since $e(Y_0)_-=(\kappa-B_{q_0})_+$ and $\Prob(Y_0\le0)=\Phi(k_0)$,
\[
 \alpha\E\mathcal E(Y_0)=-\frac{\alpha q_0m(k_0)}{2e^2\ell_0}+\rho\,\omega(s_0)-\alpha\E\bigl[\log|Y_0|;Y_0\le-1\bigr].
\]
Add $\Gamma(s_0)+\frac{q_0}{2e^2\ell_0}+\log e$ as in \eqref{II:ap:eq-value}. The first term and $\frac{q_0}{2e^2\ell_0}$ combine to $c_e(q_0)/\ell_0$. Using $\omega(s_0)=\log\ell_0-\Gamma(s_0)-\log\sqrt{2\pi}$ and $\Gamma(s_0)=\widetilde\Gamma+\frac12\log\ell_0$,
\begin{align*}
 \rho\,\omega(s_0)+\Gamma(s_0)&=\rho\log\ell_0+(1-\rho)\Bigl(\widetilde\Gamma+\frac12\log\ell_0\Bigr)-\rho\log\sqrt{2\pi}\\
 &=\frac{1+\rho}2\log\ell_0+(1-\rho)\widetilde\Gamma-\rho\log\sqrt{2\pi}.
\end{align*}
Collecting the remaining terms gives $K_e(q_0)$. Nonnegativity of $\widetilde\Gamma$ is \eqref{II:ap:eq-Gammatilde}.

(b) $U(s_0,\cdot)$ is continuous (\Cref{II:lem:regularity}(a)), and $\mathcal E$ is bounded on compact sets. The left tail is \Cref{II:ap:lem-asym}(b) at $s=s_0$, and the right tail is \Cref{II:ap:lem-asym}(a).
\end{proof}

The coefficients in \eqref{II:ap:eq-decomp} depend on $\gamma$ only through $q_0=1-e^2s_0$. The next lemma expands them. The main term of $c_e$ is $2\phi_0\theta$, coming from $\kRS-\kappa=e^2\theta$ and $\alpha m'(\kRS)\approx4\phi_0$; the correction $es_0/8$ comes from the shift of the effective margin $\kappa/\sqrt{q_0}$ with depth.

\begin{lemma}\label{II:lem:level0}
There are $e_{\rm L}>0$ and $C_{\rm L}<\infty$, depending only on $\Theta$, such that for $0<e\le e_{\rm L}$, $\theta\in\Theta$, and $\kappa=\kappa_e(\theta)$:
\begin{enumerate}[label=\textup{(\alph*)}]
\item $|\kRS+e/(8\phi_0)|\le C_{\rm L}e^2$ and $-e/2\le\kappa<0$.
\item For every $q_0\in[\frac12,1]$, with $s_0=(1-q_0)/e^2$,
\[
 \Bigl|\alpha\Phi\Bigl(\frac{\kappa}{\sqrt{q_0}}\Bigr)-1-\frac e4\Bigr|\le C_{\rm L}(e^2+e^3s_0),
\]
\[
 \Bigl|c_e(q_0)-2\phi_0\theta-e\Bigl[\Bigl(\phi_0-\frac1{8\phi_0}\Bigr)\theta+\frac{s_0}8\Bigr]\Bigr|\le C_{\rm L}\bigl(e^2+e^2s_0+e^3s_0^2\bigr),
\]
\[
 |K_e(q_0)-K_e|\le C_{\rm L}\,e^2s_0\log(1/e),\qquad |K_e-2\log e|\le C_{\rm L}.
\]
\item For every $q\in(0,1)$, with $s=(1-q)/e^2$,
\[
 0\le c_e(q)\le\frac{5\phi_0}2\Bigl(\theta+\frac12\min\Bigl\{es,\frac{\sqrt q}e\Bigr\}\Bigr).
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The first bound is \Cref{II:lem:krs}(a). Since $\kappa=\kRS-e^2\theta<0$ and $\frac1{8\phi_0}=\frac{\sqrt{2\pi}}8<\frac12$ (as $2\pi<16$), $\kappa\ge-\frac e{8\phi_0}-(C_{\rm L}+\theta_+)e^2\ge-\frac e2$ for small $e$.

(b) Put $\tau_0:=1-q_0=e^2s_0\le\frac12$, $k_0:=\kappa/\sqrt{q_0}$ and $\Delta_0:=\kRS-k_0=e^2\theta+|\kappa|(q_0^{-1/2}-1)$. For $\tau_0\le\frac12$, Taylor's formula for $(1-\tau_0)^{-1/2}$ gives $0\le q_0^{-1/2}-1-\frac{\tau_0}2\le3\tau_0^2$; with (a),
\[
 \Delta_0=e^2\theta+\frac{e\tau_0}{16\phi_0}+O(e^2\tau_0+e\tau_0^2),\qquad 0\le \Delta_0\le C(e^2+e\tau_0).
\]
\emph{The factor $\rho$.} We have $\alpha\Phi(k_0)-1-\frac e4=[\alpha\Phi(\kRS)-1-\frac e4]-\alpha[\Phi(\kRS)-\Phi(k_0)]$; the first bracket is $O(e^2)$ by \Cref{II:lem:krs}(b), and the second lies in $[0,\alpha\phi_0\Delta_0]$.
\emph{The coefficient $c_e$.} Since $\alpha m(\kRS)=1$ and $0<m''\le2$, $1-\alpha m(k_0)=\alpha m'(\kRS)\Delta_0+O(\Delta_0^2)$. By \Cref{II:lem:krs}(c),
\[
 1-\alpha m(k_0)=4\phi_0e^2\theta+e^3\Bigl(2\phi_0-\frac1{4\phi_0}\Bigr)\theta+\frac{e\tau_0}4+O\bigl(e^4+e^2\tau_0+e\tau_0^2\bigr).
\]
Multiplying by $q_0/(2e^2)=(1-\tau_0)/(2e^2)$ and using $\tau_0=e^2s_0$ gives the expansion of $c_e(q_0)$.
\emph{The constant $K_e(q_0)$.} For $q\in[\frac12,1]$ write $\E[\log|Y_q|;Y_q\le-1]=\E\mathfrak l(\sqrt q\,G)$, with $Y_q=(\sqrt q\,G-\kappa)/e$ and $\mathfrak l(x):=\log((\kappa-x)/e)\1_{\{x\le\kappa-e\}}$. The function $\mathfrak l$ is continuous, with $\mathfrak l'=-1/(\kappa-x)$ on $(-\infty,\kappa-e)$ and $\mathfrak l'=0$ on $(\kappa-e,\infty)$. By the heat equation, and since $\int_{-\infty}^{\kappa-e}(\kappa-x)^{-2}\dd x=1/e$ equals the jump of $\mathfrak l'$ at $\kappa-e$,
\[
 \frac{\dd}{\dd q}\E\mathfrak l(\sqrt q\,G)=\frac12\int_{-\infty}^{\kappa-e}\frac{\phi_q(\kappa-e)-\phi_q(x)}{(\kappa-x)^2}\dd x ,
\]
where $\phi_q$ is the $N(0,q)$ density of \Cref{II:fun:sec:gauss}. Since $|\phi_q(\kappa-e)-\phi_q(x)|\le C\min\{1,\kappa-e-x\}$ for $q\in[\frac12,1]$, this is at most $C\int_e^\infty\min\{1,u-e\}u^{-2}\dd u\le C(1+\log(1/e))$. Also $|\frac{\dd}{\dd q}\Phi(\kappa/\sqrt q)|\le C|\kappa|\le C$. Integrating over $[q_0,1]$ gives the bound on $K_e(q_0)-K_e$. Finally,
\[
 K_e=\bigl(1+\alpha\Phi(\kappa-e)\bigr)\log e-\alpha\E\bigl[\log(\kappa-G);G\le\kappa-e\bigr]-\alpha\Phi(\kappa)\log\sqrt{2\pi};
\]
the middle term is bounded because $\log$ is integrable near zero, and $\alpha\Phi(\kappa-e)=1+O(e)$.

(c) Let $k=\kappa/\sqrt q$. Since $\kappa<0$, $k\le\kappa<\kRS$, so $\alpha m(k)\le1$ and $c_e(q)\ge0$. By convexity of $m$, $1-\alpha m(k)\le\alpha m'(\kRS)(\kRS-k)$, and
\[
 q(\kRS-k)=qe^2\theta+|\kappa|(\sqrt q-q),\qquad \sqrt q-q\le\min\{1-q,\sqrt q\}.
\]
With $|\kappa|\le e/2$ (by (a)) and $\alpha m'(\kRS)\le5\phi_0$ for small $e$ (by \Cref{II:lem:krs}(c)), this gives the bound.
\end{proof}

The replica-symmetric trial order parameters give an upper bound on the minimal value.

\begin{lemma}\label{II:lem:rsvalue}
\begin{enumerate}[label=\textup{(\alph*)}]
\item For $e>0$, $\kappa\in\R$, and $0<d<e^{-2}$, the replica-symmetric order parameter with rescaled top gap $d$, namely $\gamma=\1_{[q_0,1]}$ with $q_0=1-e^2d$, has $s_0=\ell_0=d$, $\widetilde\Gamma=0$, $U(d,\cdot)=\log\Phi(\cdot/\sqrt d)$ and
\[
 \cP_\kappa(\gamma)=\alpha\E\log\Phi\bigl(Y_0/\sqrt d\bigr)+\frac12\log d+\frac{q_0}{2e^2d}+\log e .
\]
Its remainder in \eqref{II:ap:eq-decomp} is
\[
 W_{{\rm RS},d}(y):=\log\Phi(y/\sqrt d)+\frac{y_-^2}{2d}-\Bigl(\frac12\log d-\log\sqrt{2\pi}\Bigr)\1_{\{y\le0\}}+\log|y|\1_{\{y\le-1\}},
\]
and $\|W_{{\rm RS},d}\|_{L^1(\R)}\le C_W(d)$ with $C_W$ bounded on compact subsets of $(0,\infty)$.
\item There are $e_{\rm R}>0$ and $C_{\rm RS}<\infty$, depending only on $\Theta$, such that for $0<e\le e_{\rm R}$ and $\theta\in\Theta$,
\[
 \cP_*(\kappa_e(\theta))\le K_e+1+\log(2\phi_0\theta)+C_{\rm RS}\,e ,
\]
with $K_e$ as in \Cref{II:prop:decomp}. In particular $\cP_*(\kappa_e(\theta))\le K_e+C_{\rm RS}'$ with $C'_{\rm RS}:=1+\log(2\phi_0\theta_+)+C_{\rm RS}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The first formula is \eqref{II:ap:eq-value} with $\Gamma(d)=\frac12\log d$, and the formula for $W_{{\rm RS},d}$ is the definition of $W$ with $\omega(d)=\frac12\log d-\log\sqrt{2\pi}$. With $z=y/\sqrt d$ and $\mathfrak w(z):=\log\Phi(z)+\frac{z_-^2}2+\log\sqrt{2\pi}\1_{\{z\le0\}}+\log|z|\1_{\{z\le-1\}}$,
\[
 W_{{\rm RS},d}(y)=\mathfrak w(z)+\log|z|\bigl(\1_{\{y\le-1\}}-\1_{\{z\le-1\}}\bigr)+\tfrac12\log d\bigl(\1_{\{y\le-1\}}-\1_{\{y\le0\}}\bigr).
\]
For $z=-t\le-1$, $\mathfrak w(-t)=\log(tM(t))\in(-t^{-2},0)$, where $M(t)=\Phi(-t)/\phi(t)$ and $t^2/(1+t^2)<tM(t)<1$ by \Cref{II:fun:gauss}(b); for $z\ge0$, $|\mathfrak w|\le2(1-\Phi(z))$ by \Cref{II:fun:gauss}(c); so $\mathfrak w\in L^1$. The second term is supported where exactly one of $y\le-1$, $y\le-\sqrt d$ holds, a set of length at most $|1-\sqrt d|$ on which $|\log|z||\le\frac12|\log d|$. Hence
\[
 \|W_{{\rm RS},d}\|_{L^1}\le\sqrt d\,\|\mathfrak w\|_{L^1}+\tfrac12|\log d|\bigl(|1-\sqrt d|+1\bigr).
\]

(b) Take $d=\ell^*:=2\phi_0\theta\in[2\phi_0\theta_-,2\phi_0\theta_+]$ and $q_0=1-e^2\ell^*$, which lies in $[\frac12,1]$ for small $e$. By \eqref{II:ap:eq-decomp}, (a), and \Cref{II:lem:level0}(b),
\[
 \cP_*(\kappa)\le\cP_\kappa(\gamma)=K_e+\frac{2\phi_0\theta}{\ell^*}+\log\ell^*+O(e)+\alpha\E W_{{\rm RS},\ell^*}(Y_0),
\]
and, since $Y_0$ has density at most $e\phi_0/\sqrt{q_0}\le\sqrt2\phi_0e$ (\Cref{II:lem:valueformula}) and $\alpha\le3$, $|\alpha\E W_{{\rm RS},\ell^*}(Y_0)|\le3\sqrt2\phi_0e\,C_W(\ell^*)$. The first two explicit terms equal $1+\log(2\phi_0\theta)$.
\end{proof}

Finally we record a crude lower bound on $\cP_\kappa$ at a fixed top. Together with \Cref{II:lem:rsvalue}(b) it shows that the top gap of a global minimizer is small.

\begin{lemma}\label{II:ap:lem-crude}
For every $\gamma\in\cU$ with top $Q$ and every $\kappa\in\R$,
\[
 \cP_\kappa(\gamma)\ge\alpha\,\E\log\Phi\Bigl(\frac{B_Q-\kappa}{\sqrt\delta}\Bigr)+\frac12\log\delta .
\]
\end{lemma}

\begin{proof}
The entropy satisfies $\CS(\gamma)=\frac12\int_0^Q\lambda^{-1}+\frac12\log\delta\ge\frac12\log\delta$. The heat lower bound of \Cref{II:fun:colehopf}(c) with $(q,t,x)=(0,Q,0)$ and \eqref{II:fun:top} give $u_\gamma(0,0;\kappa)\ge\E u_\gamma(Q,B_Q;\kappa)=\E\log\Phi((B_Q-\kappa)/\sqrt\delta)$.
\end{proof}

\section{The stationary bottom}\label{II:ap:sec-bottom}

At the bottom $q_0$ of a global minimizer, $D(q_0)=0$ (\Cref{II:prop:kkt}(c)). As in \Cref{II:ap:sec-decomp}, the diffusion is a Brownian motion below $q_0$, so this condition is an exact Gaussian identity at the single level $s_0$. For a replica-symmetric order parameter, $D(q_0)=0$ is the saddle-point equation of Gardner's replica-symmetric computation \cite{Gardner1988} (see \Cref{II:rs:lem-unique}). For mixed $p$-spin models, Auffinger and W.-K.\ Chen used the same observation, that the order parameter vanishes below the bottom of the support, in the proof of \cite[Theorem~1]{AuffingerChenProperties}.

\begin{lemma}\label{II:lem:bottom}
Let $0<e\le e_{\rm B}:=\min\{e_{\rm L},\frac18\}$, $\theta\in\Theta$, and $\kappa=\kappa_e(\theta)$, and let $\gamma\in\cU$ have bottom $q_0\in(0,1)$ with $D(q_0)=0$; by \Cref{II:prop:kkt}(c), every global minimizer qualifies. Put $k_0:=\kappa/\sqrt{q_0}$ and
\[
 g(y):=\bigl(\ell_0U_y(s_0,y)\bigr)^2-y_-^2=\bigl(\Psi(s_0,y)-y\bigr)^2-y_-^2 .
\]
\begin{enumerate}[label=\textup{(\alph*)}]
\item $g\ge0$ on $\R$, and $2c_e(q_0)=\alpha\E g(Y_0)$, with $c_e$ as in \Cref{II:prop:decomp}.
\item \emph{Depth.} $s_0\le\max\{2d,\ C_1e^{-2/3},\ C_2\}$, where
\[
 c_G:=\frac{\phi(1)\,\phi_0^3}{2^{9/2}},\qquad C_1:=\Bigl(\frac{10\phi_0\theta_+}{c_G}\Bigr)^{2/3},\qquad C_2:=\Bigl(\frac{5\phi_0}{c_G}\Bigr)^2 .
\]
\item \emph{Mass.} If $e\sqrt{s_0}\le\frac15$, then $\ell_0\le5\phi_0\theta_++e\,s_0+4e\,s_0^{3/2}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Since $\gamma=0$ on $[0,q_0)$, we have $X_{q_0}=B_{q_0}$ and $\lambda=\lambda(0)=e^2\ell_0$ on $[0,q_0]$, so $\int_0^{q_0}\lambda^{-2}=q_0/(e^4\ell_0^2)$. With $b(q_0,\kappa+ey)=U_y(s_0,y)/e$ and $B_{q_0}=\kappa+eY_0$, the condition $D(q_0)=0$ reads $\alpha\E\bigl(\ell_0U_y(s_0,Y_0)\bigr)^2=q_0/e^2$. Since $e(Y_0)_-=(\kappa-B_{q_0})_+$, $\E(Y_0)_-^2=q_0m(k_0)/e^2$. Subtracting $\alpha$ times this, $\alpha\E g(Y_0)=q_0(1-\alpha m(k_0))/e^2=2c_e(q_0)$. The second expression for $g$ is the definition of $\Psi$. For $y\ge0$, $g=(\Psi-y)^2\ge0$; for $y<0$, $g=\Psi^2+2|y|\Psi>0$ because $\Psi>0$ (\Cref{II:ap:lem-rescaled}(a)).

Two further facts are used in (b) and (c). By \Cref{II:lem:valueformula}, $Y_0$ has density $p_0\le e\phi_0/\sqrt{q_0}$. By \Cref{II:lem:level0}(a),(c), $-\frac e2\le\kappa<0$ and
\begin{equation}\label{II:ap:eq-ce}
 2c_e(q_0)\le5\phi_0\theta_++\tfrac52\phi_0\,e\,s_0 .
\end{equation}

(b) Suppose that $s_0>\max\{2d,C_2\}$; we show $s_0\le C_1e^{-2/3}$. Put $\sigma_0:=\sqrt{s_0-d}$ and $y_1:=\frac12\phi_0\sigma_0$. Since $s_0>2d$, $\sigma_0^2\ge s_0/2$. For $y\ge0$, \Cref{II:ap:lem-rescaled}(d) and the monotonicity of $y\mapsto\E(y+\sigma_0G)_+$ give $\Psi(s_0,y)\ge\E(\sigma_0G)_+=\phi_0\sigma_0$; hence $g(y)=(\Psi-y)^2\ge\frac14\phi_0^2\sigma_0^2$ for $0\le y\le y_1$. Put $x_1:=ey_1=\frac12e\phi_0\sigma_0$. Then $x_1\le\frac12\phi_0<1$ because $e^2s_0=1-q_0<1$. Also $c_G<\phi_0^3$ gives $C_2>(5/\phi_0^2)^2>16\pi$, so $\sigma_0^2\ge s_0/2>8\pi=4/\phi_0^2$ and $x_1\ge e\ge2|\kappa|$. As $\kappa<0<\kappa+x_1\le1$ and $q_0\le1$,
\begin{align*}
 \Prob(0\le Y_0\le y_1)&=\Prob\bigl(\kappa\le\sqrt{q_0}\,G\le\kappa+x_1\bigr)\ge\Prob(0\le G\le\kappa+x_1)\\
 &\ge\phi(1)(\kappa+x_1)\ge\tfrac12\phi(1)x_1 .
\end{align*}
By (a), $g\ge0$ and $\alpha\ge2$,
\[
 2c_e(q_0)\ge\alpha\E\bigl[g(Y_0);0\le Y_0\le y_1\bigr]\ge2\cdot\frac{\phi_0^2\sigma_0^2}4\cdot\frac{\phi(1)\phi_0e\sigma_0}4=\frac{\phi(1)\phi_0^3}8\,e\,\sigma_0^3\ge c_G\,e\,s_0^{3/2}.
\]
Since $s_0>C_2$, we have $\frac52\phi_0es_0<\frac12c_Ges_0^{3/2}$, so \eqref{II:ap:eq-ce} gives $\frac12c_Ges_0^{3/2}<5\phi_0\theta_+$, that is, $s_0<C_1e^{-2/3}$.

(c) Let $e\sqrt{s_0}\le\frac15$. Then $1-q_0=e^2s_0\le\frac1{25}$, so $p_0\le\sqrt2\phi_0e$ and $\sqrt2\phi_0e\sqrt{s_0}\le\frac{\sqrt2\phi_0}5<\frac18$; also $|k_0|\le\sqrt2|\kappa|\le e\le\frac18$, so $\Phi(k_0)\ge\Phi(-\frac18)>\frac38$. Let $y<0$. The lower half of the sandwich \eqref{II:ap:eq-P} at level $s_0$ gives $(\Psi+|y|)\Psi=\ell_0U_y\Psi\ge\ell_0v$, so
\[
 g(y)=2(\Psi+|y|)\Psi-\Psi^2\ge2\ell_0-2\ell_0(1-v)-\Psi^2 .
\]
By \Cref{II:ap:lem-rescaled}(a),(c), $\Psi(s_0,\cdot)$ is increasing with $\Psi_y=1-v$ and $\Psi(s_0,y)\le\min\{\sqrt{s_0},s_0/|y|\}$ for $y<0$. Hence
\[
\begin{gathered}
 \int_{-\infty}^0(1-v)(s_0,y)\dd y=\Psi(s_0,0)\le\sqrt{s_0},\\
 \int_{-\infty}^0\Psi(s_0,y)^2\dd y\le\int_0^\infty\min\Bigl\{s_0,\frac{s_0^2}{u^2}\Bigr\}\dd u=2s_0^{3/2}.
\end{gathered}
\]
Using $g\ge0$ on $[0,\infty)$, $\Prob(Y_0<0)=\Phi(k_0)$, and $p_0\le\sqrt2\phi_0e$,
\[
 2c_e(q_0)=\alpha\E g(Y_0)\ge\alpha\Bigl[2\ell_0\bigl(\Phi(k_0)-\sqrt2\phi_0e\sqrt{s_0}\bigr)-2\sqrt2\phi_0e\,s_0^{3/2}\Bigr]\ge\ell_0-6\sqrt2\phi_0e\,s_0^{3/2},
\]
where we used $\Phi(k_0)-\sqrt2\phi_0e\sqrt{s_0}\ge\frac14$ and $2\le\alpha\le3$. Combining with \eqref{II:ap:eq-ce}, and using $\frac52\phi_0<1$ and $6\sqrt2\phi_0<4$, gives (c).
\end{proof}

Only the stationarity $D(q_0)=0$ of the bottom enters \Cref{II:lem:bottom}, not global minimality. The two parts use disjoint regions of the Gaussian input. On $\{Y_0<0\}$ the sandwich makes $g\ge2\ell_0v-\Psi^2$, which forces $\ell_0\lesssim c_e(q_0)$. On $\{0\le Y_0\lesssim\sqrt{s_0}\}$, heat smoothing over the levels $[d,s_0]$ makes $g$ of order $s_0$ on a set of probability of order $e\sqrt{s_0}$; this gain of order $es_0^{3/2}$ cannot be balanced by $2c_e(q_0)=O(1+es_0)$ at large depth.

\section{A priori bounds for global minimizers}\label{II:ap:sec-bounds}

The top gap is bounded below by comparison with the certified margin $k_*\le\kc$ of \Cref{II:thm:ordering}. At a distance $\eta\asymp e^2$ below $k_*$, the slack bound of \Cref{II:fun:slack} makes $\cP_\kappa(\gamma)$ large when $\delta\ll\eta^2$, unless $\lambda(0)\gtrsim\eta$; weak top stability (\Cref{II:lem:weaktop}) forces $\lambda(0)\lesssim\sqrt\delta$ for minimizers; and the value inequality of \Cref{II:lem:value} closes the argument.

\begin{theorem}\label{II:thm:gapD}
There are $e_{\rm D}>0$, depending only on $\Theta$, and $c_{\rm D}>0$, depending only on $\theta_-$, such that for $0<e<e_{\rm D}$ and $\theta\in\Theta$, every global minimizer $\gamma$ of $\cP_{\kappa_e(\theta)}$ satisfies
\[
 \delta=1-Q\ge c_{\rm D}\,e^4,\qquad\text{that is,}\qquad d\ge c_{\rm D}\,e^2 .
\]
\end{theorem}

\begin{proof}
Let $e$ be so small that \Cref{II:thm:ordering} and \Cref{II:lem:level0}(a) apply, so that $k_*=k_*(2+e)<\kRS<0$, $k_*\le\kc$, and $\kappa=\kappa_e(\theta)\in[-\frac e2,0)$. Put $\eta:=k_*-\kappa$. By \Cref{II:thm:ordering}(iii), which rests on the certificate bound \eqref{II:rs:eq-kcupper}, $\eta\ge\frac12\theta_-e^2$; also $\eta\le|\kappa|\le\frac12$. If $\delta>\eta^2/9$, then $\delta\ge\theta_-^2e^4/36$. Assume from now on that $\delta\le\eta^2/9$, so that $Q\ge\frac{35}{36}$. We divide the rest of the proof into three steps.

\proofstep{1}{A lower bound on $\lambda(0)$.} Apply \Cref{II:fun:slack} with the margin shift $\eta/3\ge\sqrt\delta$ and with $k:=k_*-\eta/3<\kc$. Its hypothesis holds: $\kappa+\eta/3=k_*-\frac23\eta<0$ and $Q\le1$, so $(\kappa+\eta/3)/\sqrt Q\le\kappa+\eta/3\le k$. Since $k_*\le\kc$ and $m_1>0$ is increasing, with $k\ge\kappa\ge-1$, the constant of \Cref{II:fun:slack} satisfies $A(k)\ge\alpha\int_k^{k_*}m_1(t)\dd t\ge\alpha m_1(-1)\eta/3$. Hence
\[
 \cP_\kappa(\gamma)\ge\frac{Q\,\alpha\,m_1(-1)\,\eta}{3\lambda(0)}+\frac12\log\delta-2\alpha .
\]
Together with $\cP_\kappa(\gamma)<\frac12\log\delta$ (\Cref{II:lem:value}) and $Q\ge\frac12$, this gives $\lambda(0)>m_1(-1)\eta/12$.

\proofstep{2}{An upper bound on $\lambda(0)$.} A global minimizer minimizes $\cP_\kappa$ over $\cU_r$ for every $r\in(Q,1)$ (\Cref{II:prop:kkt}(c)), so \eqref{II:fun:lambdatop} of \Cref{II:lem:weaktop} gives $\lambda(0)\le\max\{1,2\alpha C_\kappa/s_\alpha\}\sqrt\delta\le C_\lambda\sqrt\delta$ with the numerical constant $C_\lambda:=288$. Indeed $\alpha\le3$, $C_\kappa\le1$ for $\kappa\le0$, and $s_\alpha=\min\{\frac12,\frac1{16\alpha}\}=\frac1{16\alpha}$ for $\alpha\ge2$, so that $2\alpha C_\kappa/s_\alpha\le32\alpha^2\le288$.

\proofstep{3}{Conclusion.} By Steps 1 and 2, $\sqrt\delta\ge m_1(-1)\eta/(12C_\lambda)\ge m_1(-1)\theta_-e^2/(24C_\lambda)$. Both cases give $\delta\ge c_{\rm D}e^4$ with $c_{\rm D}:=(m_1(-1)\theta_-/(24C_\lambda))^2$, which is smaller than $\theta_-^2/36$ because $m_1(-1)<1<C_\lambda$.
\end{proof}

The constants $m_1(-1)$ and $C_\lambda$ do not depend on $\alpha\in(2,3]$: the only $\alpha$-dependent input of weak top stability is $s_\alpha=\min\{\frac12,\frac1{16\alpha}\}\ge\frac1{48}$ for $\alpha\le3$. This is why the bound is uniform as $e\downarrow0$. The argument uses the value inequality only in the direction $\cP_\kappa(\gamma)<\frac12\log\delta$; it gives no lower bound on the optimal value $\cP_*$, and none is claimed.

The next theorem concerns exact global minimizers. In its proof, global minimality is used once, through comparison with the replica-symmetric trial order parameter of \Cref{II:lem:rsvalue}, to make the top gap small in original units (Step~1). The upper bounds then follow from the stationarity $D(q_0)=0$ of the bottom (\Cref{II:lem:bottom}).

\begin{theorem}\label{II:thm:upper}
There are $e_{\rm U}>0$ and $\Dtop,L,C_0<\infty$, depending only on $\Theta$, such that for $0<e<e_{\rm U}$, $\theta\in\Theta$, and $\kappa=\kappa_e(\theta)$, every global minimizer $\gamma$ of $\cP_\kappa$ satisfies
\[
 d\le\Dtop,\qquad \ell_0\le L,\qquad s_0\le C_0e^{-2/3},\qquad q_0\ge\tfrac12,\qquad |\kappa|\le e .
\]
More precisely, $s_0\le\max\{2d,C_1e^{-2/3},C_2\}$ with $C_1,C_2$ as in \Cref{II:lem:bottom}, and one may take $\Dtop=L$.
\end{theorem}

\begin{proof}
Let $e<e_{\rm U}\le\min\{e_{\rm B},e_{\rm R}\}$, with $e_{\rm U}$ further reduced below. The bound $|\kappa|\le e$ is \Cref{II:lem:level0}(a). By \Cref{II:prop:kkt}(c), $0<q_0\le Q<1$ and $D(q_0)=0$, so \Cref{II:lem:bottom} applies. Fix $\bar\delta:=2^{-12}$. We divide the proof into four steps.

\proofstep{1}{$\delta<\bar\delta$.} Let $\gamma\in\cU$ have $\delta\ge\bar\delta$. By \Cref{II:fun:gauss}(c), $\log\Phi(z)\ge-\frac12z_-^2-z_--2$ for all $z$. For $|\kappa|\le1$ and $Q\le1$ we have $\E(\kappa-B_Q)_+^2\le4$ and $\E(\kappa-B_Q)_+\le2$. Hence \Cref{II:ap:lem-crude} and $\alpha\le3$ give
\[
 \cP_\kappa(\gamma)\ge-3\Bigl(\frac2{\bar\delta}+\frac2{\sqrt{\bar\delta}}+2\Bigr)+\frac12\log\bar\delta=:-C(\bar\delta).
\]
By \Cref{II:lem:rsvalue}(b) and \Cref{II:lem:level0}(b), $\cP_*(\kappa)\le K_e+C'_{\rm RS}\le2\log e+C_{\rm L}+C'_{\rm RS}<-C(\bar\delta)$ for small $e$. Hence every global minimizer has $\delta<\bar\delta$.

\proofstep{2}{Depth.} By \Cref{II:lem:bottom}(b), $s_0\le\max\{2d,\sigma_e\}$ with $\sigma_e:=\max\{C_1e^{-2/3},C_2\}$. In both cases $e\sqrt{s_0}\le\frac15$: if $s_0\le2d$, then $e^2s_0\le2\delta<2^{-11}$; otherwise $e^2s_0\le\max\{C_1e^{4/3},C_2e^2\}\le\frac1{25}$ for small $e$. In particular $q_0=1-e^2s_0\ge\frac12$.

\proofstep{3}{Mass.} By Step 2 and \Cref{II:lem:bottom}(c), $\ell_0\le5\phi_0\theta_++es_0+4es_0^{3/2}$. If $s_0\le2d$, then $s_0\le2\ell_0$ (as $d\le\ell_0$), so $es_0\le2e\ell_0\le\frac14\ell_0$ and $4es_0^{3/2}=4(e\sqrt{s_0})s_0\le4\cdot2^{-11/2}\cdot2\ell_0<\frac14\ell_0$; hence $\ell_0\le10\phi_0\theta_+$. Otherwise $s_0\le\sigma_e$, and $es_0\le1$, $es_0^{3/2}\le\max\{C_1^{3/2},C_2^{3/2}e\}\le C_1^{3/2}+1$ for small $e$; hence $\ell_0\le5\phi_0\theta_++5+4C_1^{3/2}$. In both cases
\[
 \ell_0\le L:=10\phi_0\theta_++5+4C_1^{3/2}.
\]

\proofstep{4}{Conclusion.} Since $d\le\ell_0$, $d\le\Dtop:=L$. By Step 2, $s_0\le\max\{2L,C_1e^{-2/3},C_2\}\le C_0e^{-2/3}$ with $C_0:=2L+C_1+C_2$ (as $e\le1$), and $q_0\ge\frac12$.
\end{proof}

The constants are chosen in the following order: $\Theta$ (\Cref{II:rs:rem-Theta}); the constant $C_{\rm ord}$ and the thresholds $e_2,e_\Theta$ of \Cref{II:thm:ordering}; $C_1,C_2$ (\Cref{II:lem:bottom}); then $\bar\delta$ and $\Dtop=L$, $C_0$ (\Cref{II:thm:upper}); and $c_{\rm D}$ (\Cref{II:thm:gapD}), which does not depend on the upper bounds. Each threshold for $e$ is chosen after the constants it involves, and none of the constants depends on the minimizer or on $\theta\in\Theta$.

\chapter{Bounded depth of minimizers}\label{II:sec:depth}

The coarse bound $s_0\le C_0e^{-2/3}$ of \Cref{II:thm:upper} permits thin tails of the support at unbounded rescaled depth. This chapter excludes them: \Cref{II:thm:depth} shows that every global minimizer in the window of margins has $s_0=O(1)$, which is what places all minimizers in one compact class in \Cref{II:sec:compact}. The proof is Step~2 of \Cref{II:sec:intro-ideas}. In \Cref{II:dep:sec-if} the first-order conditions give the balance law of \Cref{II:lem:if}, which equates the integral of the width $w=\alpha\E[v(1-v)]$ over the rescaled levels with a single scalar $\widetilde\chi$ evaluated at the bottom. In \Cref{II:dep:sec-cancel} a signed-area identity (\Cref{II:lem:cancel}) gives $\widetilde\chi$ to leading order. In \Cref{II:dep:sec-proof} we bound $w$ from below on a fixed window and show that the two estimates are incompatible at large depth.

The condition $D=0$ on the support is the analogue for $\cP_\kappa$ of the condition satisfied on the support by Parisi measures, and the term $\int_0^q\lambda^{-2}$ in $D$ comes from the Crisanti--Sommers entropy, as for spherical spin glasses; the earlier work is described in the remark after \Cref{II:prop:kkt}. The formula $D'=(S-1)/\lambda^2$ is the analogue of a derivative formula of Auffinger and W.-K.\ Chen (see the remark after \Cref{II:lem:generator}). In the physics literature, $D=0$ on the support and $S=1$ on its intervals are the saddle-point equations \cite[(34)--(35)]{FPSUZ2017} of the full replica symmetry breaking solution of the perceptron.

Throughout this chapter, $\alpha=2+e$ with $e\in(0,1]$ and $\kappa=\kappa_e(\theta)$ with $\theta\in\Theta$, a compact window as in \Cref{II:rs:rem-Theta}, unless stated otherwise. We use the rescaled variables of \Cref{II:def:rescaled}, and the same letter for a function of $q$ and of $s=(1-q)/e^2$; thus
\[
 w(s)=\alpha\E\bigl[v(1-v)\bigr](s,Y_s)\qquad(d\le s<e^{-2}),
\]
and $p_s$ denotes the density of $Y_s$. Recall that $\gamma\in\cU$ is replica symmetric if $\mu_\gamma$ is a point mass, that is, if $\gamma$ is one of the order parameters $\1_{[q,1]}$ of \Cref{II:sec:rs}. Since $Q\in\supp\mu_\gamma$, this happens exactly when $q_0=Q$, that is, $s_0=d$; then $\zeta=\1_{[0,d]}$ and $\ell_0=d=s_0$. Put
\begin{equation}\label{II:dep:cw}
 c_w:=\frac{3\phi_0\,m_1(-3)}4=\frac{3\phi_0}{4}\bigl[\phi(3)-3\Phi(-3)\bigr]>0 ;
\end{equation}
it is positive by the Mills-ratio bound $\Phi(-3)<\phi(3)/3$ of \Cref{II:fun:gauss}(b).

\begin{theorem}\label{II:thm:depth}
There is $e_{\rm S}>0$, depending only on $\Theta$, such that for $0<e<e_{\rm S}$ and $\theta\in\Theta$ every global minimizer of $\cP_{\kappa_e(\theta)}$ satisfies the following.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If the minimizer is not replica symmetric, then $s_0\le1/(4c_w^2)$.
\item In all cases, $s_0\le S_*:=\max\{L,1/(4c_w^2)\}$, where $L$ is the mass bound of \Cref{II:thm:upper}.
\end{enumerate}
Thus $1-q_0\le S_*e^2$.
\end{theorem}

The theorem concerns exact global minimizers; \Cref{II:rem:nearmin} below shows that near-minimality of the value alone cannot bound the depth.

\section{The balance law}\label{II:dep:sec-if}

The first-order conditions of \Cref{II:prop:kkt} give $D=0$ at every support point and $\chi=\chi(0)+\gamma D$. The next lemma combines them into an identity in which the unknown term $\gamma D$ cancels.

\begin{lemma}\label{II:lem:if}
Let $\alpha>0$, $\kappa\in\R$, and let $\gamma$ be a KKT point of $\cP_\kappa$ in the sense of \Cref{II:prop:kkt}(c); for instance, let $\gamma$ be a global minimizer. Then $\lambda D$ is absolutely continuous on $[0,r]$ for every $r<1$, and
\begin{equation}\label{II:dep:IF}
 (\lambda D)'=\chi(0)-\frac w\lambda\qquad\text{almost everywhere on }[0,1).
\end{equation}
Consequently $\int_{q_0}^Qw/\lambda\dd q=\chi(0)(Q-q_0)$. If $\alpha=2+e$ and $\widetilde\chi:=e^2\chi(0)$, then
\begin{equation}\label{II:dep:chitilde}
 \widetilde\chi=\frac{\alpha\E v(s_0,Y_0)-1}{\ell_0}
\end{equation}
and
\begin{equation}\label{II:dep:IF-int}
 \int_d^{s_0}\frac{w(s)}{\ell(s)}\dd s=\widetilde\chi\,(s_0-d).
\end{equation}
\end{lemma}

\begin{proof}
The function $\lambda$ is Lipschitz with $\lambda'=-\gamma$ almost everywhere, and $D\in C^1([0,1))$ with $D'=(S-1)/\lambda^2$ by \Cref{II:lem:generator}(c)(i). Hence $\lambda D$ is absolutely continuous on $[0,r]$, and almost everywhere
\[
 (\lambda D)'=-\gamma D+\frac{S-1}{\lambda}=-\gamma D+\frac{\lambda\chi-w}{\lambda}=-\gamma D+\chi(0)+\gamma D-\frac w\lambda ,
\]
by the identity $S-1=\lambda\chi-w$ of \Cref{II:lem:generator}(c)(v) and by $\chi=\chi(0)+\gamma D$ from \Cref{II:prop:kkt}(d). The points $q_0$ and $Q$ lie in $\supp\mu_\gamma$, so $D(q_0)=D(Q)=0$ by \Cref{II:prop:kkt}(c), and integrating \eqref{II:dep:IF} over $[q_0,Q]$ gives the integrated identity. By \Cref{II:prop:kkt}(c),(d), $\chi$ is constant on $[0,q_0]$, $\lambda=\lambda(0)=e^2\ell_0$ there, and $X_{q_0}=B_{q_0}$; hence
\[
 \chi(0)=\chi(q_0)=\frac{\alpha\E v(q_0,X_{q_0})-1}{\lambda(0)},
\]
and $v(q_0,X_{q_0})=v(s_0,Y_0)$ gives \eqref{II:dep:chitilde}. The substitution $q=1-e^2s$, $\lambda=e^2\ell$ has $\dd q=-e^2\dd s$ and maps $q_0,Q$ to $s_0,d$; reversing the limits gives \eqref{II:dep:IF-int}.
\end{proof}

The identity uses $D=0$ at every support point, through $\chi=\chi(0)+\gamma D$; the endpoint conditions $D(q_0)=D(Q)=0$ alone would not suffice.

\begin{remark}\label{II:dep:rem-weighted}
The same argument gives a family of weighted balance laws, which we do not use below. Let $\varphi:[0,1]\to\R$ be continuous and monotone. The measure $\dd(\varphi\circ\gamma)$ is carried by $\supp\mu_\gamma$, because $\gamma$ is constant on each component of the complement, and $\lambda D$ vanishes on $\supp\mu_\gamma$. Integration by parts therefore gives
\[
 \int_{q_0}^Q\varphi(\gamma(q))\Bigl(\chi(0)-\frac{w(q)}{\lambda(q)}\Bigr)\dd q=-\int_{(q_0,Q]}\lambda D\dd(\varphi\circ\gamma)=0 .
\]
The weight $\varphi\equiv1$ is \Cref{II:lem:if}. The weight $\varphi(t)=1-t$, together with the representation of $b\psi-v$ in \Cref{II:lem:sandwich}(a), the identity $c(1-v)=v(1-v)/\lambda$, and the Markov property of $X$, gives the identity $s_0/\ell_0-1=\alpha\E F(s_0,Y_0)$ at the bottom. It involves only the solution at the level $s_0$ and the Gaussian law of $Y_0$, and it expresses stationarity under dilations. For $c$ close to one let $\gamma_c\in\cU$ have rescaled profile $\zeta(\cdot/c)$. Its rescaled solution at level $cs$ is $U(s,y/\sqrt c)$, by the Cole--Hopf recursion of \Cref{II:fun:colehopf}(a), Brownian scaling, and approximation in $L^1$ (\Cref{II:lem:regularity}(f)). Differentiating \eqref{II:ap:eq-value} for $\gamma_c$ at $c=1$ gives
\[
 \frac{\dd}{\dd c}\cP_\kappa(\gamma_c)\Big|_{c=1}=\frac12\Bigl(\alpha\E F(s_0,Y_0)-\frac{s_0}{\ell_0}+1\Bigr)+\frac12\lambda(0)D(q_0).
\]
Thus, when $D(q_0)=0$, stationarity under dilations of the rescaled profile carries no information beyond the weighted balance laws. The dilation $\gamma\mapsto\gamma_c$ pushes $\mu_\gamma$ forward by the affine map $q\mapsto1-c(1-q)$, so it is a transport variation of the kind used by Talagrand \cite[Lemma~3.7]{TalagrandParisiMeasures}, and by Auffinger and W.-K.\ Chen to derive the conditions on the support of Parisi measures \cite[Section~3]{AuffingerChenProperties}.
\end{remark}

\section{Signed-area cancellation}\label{II:dep:sec-cancel}

The bottom scalar $\widetilde\chi$ of \eqref{II:dep:chitilde} is a Gaussian average of $v(s_0,\cdot)$. At every level, $v$ passes from one to zero around $y=0$, and the excess of $\Psi$ over its asymptote measures the signed area between $v$ and the step function $\1_{\{y<0\}}$. At a level $s\in[d,e^{-2}]$ put
\begin{equation}\label{II:dep:excess}
 \mathfrak o_s(y):=\Psi(s,y)-y_+=\begin{cases}\Psi(s,y),&y\le0,\\ \ell(s)U_y(s,y),&y>0,\end{cases},
\end{equation}
the two expressions agreeing at $y=0$ because $\Psi=\ell U_y+y$.

\begin{lemma}\label{II:lem:cancel}
Let $e>0$, $\kappa\in\R$, $\gamma\in\cU$, and $s\in[d,e^{-2}]$, and write $v=v(s,\cdot)$. The function $\mathfrak o_s$ is Lipschitz, tends to zero at $\pm\infty$, and satisfies
\[
 \mathfrak o_s'=\1_{\{y<0\}}-v\quad\text{almost everywhere},\qquad
 0<\mathfrak o_s\le\sqrt s,\qquad |y|\,\mathfrak o_s(y)\le s\quad(y\in\R).
\]
In particular $v-\1_{\{y<0\}}$ is integrable, and
\begin{equation}\label{II:dep:Z}
 \int_{-\infty}^0\bigl(1-v(y)\bigr)\dd y=\Psi(s,0)=\int_0^\infty v(y)\dd y,
 \qquad \int_\R\bigl(v(y)-\1_{\{y<0\}}\bigr)\dd y=0.
\end{equation}
For every Gaussian random variable $Y'$ with mean $\bar y$ and variance $\sigma^2>0$,
\begin{equation}\label{II:dep:gauss-cancel}
 \E v(Y')-\Prob(Y'<0)
 =-\frac{\E[\mathfrak o_s(Y')(Y'-\bar y)]}{\sigma^2},\qquad
 \bigl|\E v(Y')-\Prob(Y'<0)\bigr|\le\frac{s+|\bar y|\sqrt s}{\sigma^2}.
\end{equation}
\end{lemma}

\begin{proof}
By \Cref{II:ap:lem-rescaled}(a), $\Psi_y=1-v$ and $(\ell U_y)_y=-v$, with $0<v<1$; this gives the formula for $\mathfrak o_s'$ and the Lipschitz property. By \Cref{II:ap:lem-rescaled}(a),(c), for $y\le0$ we have $0<\Psi(s,y)\le\min\{\sqrt s,s/|y|\}$, and for $y>0$ we have $0<\ell U_y(s,y)=\Psi(s,y)-y\le\min\{\sqrt s,s/y\}$. These are the two bounds, and they give the zero limits at $\pm\infty$. Integrating $\mathfrak o_s'$ over each half-line gives \eqref{II:dep:Z}. If $p_{Y'}$ is the density of $Y'$, then $p_{Y'}'=-(y-\bar y)p_{Y'}/\sigma^2$ and $v-\1_{\{y<0\}}=-\mathfrak o_s'$. Integration by parts, in which the boundary terms vanish because $\mathfrak o_s$ is bounded and $p_{Y'}$ decays, gives the identity in \eqref{II:dep:gauss-cancel}. The bounds $|y|\mathfrak o_s\le s$ and $\mathfrak o_s\le\sqrt s$ give $|\E[\mathfrak o_s(Y')(Y'-\bar y)]|\le s+|\bar y|\sqrt s$.
\end{proof}

The cancellation \eqref{II:dep:Z} is essential below. The cruder bound $\|p_{s_0}\|_\infty\int_\R|v-\1_{\{y<0\}}|\dd y=2\|p_{s_0}\|_\infty\Psi(s_0,0)$ is of order $e\sqrt{s_0}$, which is the same order as the width contribution in \eqref{II:dep:IF-int}.

\section{Proof of the bounded-depth theorem}\label{II:dep:sec-proof}

\begin{proof}[Proof of \Cref{II:thm:depth}]
Fix a global minimizer $\gamma$. By \Cref{II:thm:upper} and \Cref{II:lem:level0}(a), for $e$ small enough, depending only on $\Theta$,
\[
 q_0\ge\tfrac12,\qquad s_0\le C_0e^{-2/3},\qquad \ell_0\le L,
 \qquad -\tfrac e2\le\kappa<0.
\]
If $\gamma$ is replica symmetric, then $s_0=d=\ell_0\le L\le S_*$. Assume from now on that $s_0>d$. We divide the rest of the proof into three steps.

\proofstep{1}{The bottom scalar.}
By \Cref{II:lem:valueformula}, $Y_0$ is Gaussian with mean $-\kappa/e\in(0,\frac12]$ and variance $q_0/e^2\ge1/(2e^2)$, and $\Prob(Y_0<0)=\Phi(\kappa/\sqrt{q_0})$. Applying \eqref{II:dep:gauss-cancel} at the level $s_0$ and using $\alpha\le3$ gives
\[
 \bigl|\alpha\E v(s_0,Y_0)-\alpha\Phi(\kappa/\sqrt{q_0})\bigr|\le6e^2\bigl(s_0+\tfrac12\sqrt{s_0}\bigr)\le Ce^2(1+s_0).
\]
Combined with the expansion $\alpha\Phi(\kappa/\sqrt{q_0})-1=\frac e4+O(e^2+e^3s_0)$ of \Cref{II:lem:level0}(b), \eqref{II:dep:chitilde} yields
\begin{equation}\label{II:dep:chi-bound}
 \widetilde\chi\ell_0=\frac e4+O\bigl(e^2(1+s_0)\bigr)\le\frac e3
\end{equation}
for small $e$: since $s_0\le C_0e^{-2/3}$, the error is $O(e^2+e^{4/3})=o(e)$, uniformly in the minimizer.

\proofstep{2}{A fixed positive window.}
Let $s\in[d,s_0]$, $q=1-e^2s$, and $x=\kappa+ey$. By \Cref{II:ap:lem-rescaled}(d) and the pathwise comparison \eqref{II:fun:XgeB}, since $\Rbar$ is increasing,
\[
 \Psi(s,y)\ge\E\Bigl[\sqrt d\,\Rbar\Bigl(\frac{y+\sqrt{s-d}\,G}{\sqrt d}\Bigr)\Bigr].
\]
For every $z$, $\sqrt d\,\Rbar(z/\sqrt d)\ge\sqrt d\,\Phi(z/\sqrt d)\Rbar(z/\sqrt d)=\sqrt d\,m_1(z/\sqrt d)=\E(z+\sqrt d\,G')_+$ by \Cref{II:fun:gauss}(g), where $G'$ is a standard Gaussian independent of $G$. Adding the two independent Gaussian variances,
\begin{equation}\label{II:dep:heat}
 \Psi(s,y)\ge\E\bigl(y+\sqrt s\,G\bigr)_+=\sqrt s\,m_1\bigl(y/\sqrt s\bigr)\qquad(y\in\R).
\end{equation}
Since $v(s,\cdot)$ is decreasing and $\int_0^\infty v(s,y)\dd y=\Psi(s,0)\le\sqrt s$ by \eqref{II:dep:Z} and \Cref{II:ap:lem-rescaled}(c),
\[
 v(s,2\sqrt s)\le\frac1{2\sqrt s}\int_0^{2\sqrt s}v(s,y)\dd y\le\frac12.
\]
The upper half of the sandwich \eqref{II:ap:eq-P} reads $sv\ge\ell U_y\Psi=(\Psi-y)\Psi$. At $y=3\sqrt s$ we have $\Psi\ge3\sqrt s$ by \Cref{II:ap:lem-rescaled}(c), and $\Psi-3\sqrt s\ge\sqrt s\,(m_1(3)-3)=\sqrt s\,m_1(-3)$ by \eqref{II:dep:heat}, because $m_1(k)-m_1(-k)=\E(k-G)=k$. Hence
\[
 v(s,3\sqrt s)\ge3m_1(-3).
\]
Since $v$ is decreasing and $3m_1(-3)\le\frac12$, throughout the interval $[2\sqrt s,3\sqrt s]$
\[
 v(s,y)\bigl(1-v(s,y)\bigr)\ge3m_1(-3)\bigl(1-3m_1(-3)\bigr)\ge\tfrac32m_1(-3).
\]
On this interval the density floor \eqref{II:fun:floor}, applied to the density $p^X_q$ of $X_q$, gives
\[
 p_s(y)=e\,p^X_q(\kappa+ey)\ge e\,\Phi(y/\sqrt s)\,\phi_q(\kappa+ey)\ge\frac{e\phi_0}{4}.
\]
Indeed $\Phi(y/\sqrt s)\ge\Phi(2)\ge\frac12$; and $q\ge q_0\ge\frac12$ gives $\phi_q(x)\ge\phi_0\e^{-x^2}$, while $|\kappa+ey|\le\frac e2+3e\sqrt{s_0}\le\frac e2+3\sqrt{C_0}e^{2/3}$, whose square is at most $\log2$ for small $e$, so that $\phi_q(\kappa+ey)\ge\phi_0/2$. Integrating over the interval, which has length $\sqrt s$, and using $\alpha\ge2$ proves
\begin{equation}\label{II:dep:width}
 w(s)\ge2\cdot\tfrac32m_1(-3)\cdot\frac{e\phi_0}4\cdot\sqrt s=c_we\sqrt s\qquad(d\le s\le s_0).
\end{equation}

\proofstep{3}{The scalar inequality.}
Since $\ell$ is nondecreasing, $\ell(s)\le\ell_0$ on $[d,s_0]$. Inserting \eqref{II:dep:chi-bound} and \eqref{II:dep:width} into \eqref{II:dep:IF-int} gives
\[
 \frac{c_we}{\ell_0}\cdot\frac23\bigl(s_0^{3/2}-d^{3/2}\bigr)
 \le\int_d^{s_0}\frac{w(s)}{\ell(s)}\dd s=\widetilde\chi(s_0-d)\le\frac e{3\ell_0}(s_0-d).
\]
Cancel $e/(3\ell_0)$ and use $s_0^{3/2}-d^{3/2}-\sqrt{s_0}(s_0-d)=d(\sqrt{s_0}-\sqrt d)\ge0$. Since $s_0>d$, division by $s_0-d$ gives $2c_w\sqrt{s_0}\le1$. This proves (i), and together with the replica-symmetric case it proves (ii).
\end{proof}

The factors $e$ and $\ell_0$ cancel in the last display, so the proof uses no lower bound on $d$ or $\ell_0$; it also uses no bound on the number of steps of $\gamma$ and no approximation by stationary step profiles. The obstacle inequality $S\le1$ is not used either: the balance law uses only $D=0$ on the support. The coarse depth bound of \Cref{II:thm:upper} is used only to make the bottom error in \eqref{II:dep:chi-bound} of order $o(e)$ and to keep the window $[2\sqrt s,3\sqrt s]$ in the region where the density floor is of order $e$. The conclusion says that the entire rescaled profile of a global minimizer is supported in $[0,S_*]$.

\begin{remark}\label{II:rem:nearmin}
For fixed $e$ and $\theta$, let $\gamma$ be a global minimizer and choose any $S\in(s_0,e^{-2})$. Put $q_1=1-e^2S$ and, for $0<\varepsilon<1$, let $\gamma_\varepsilon=\max\{\gamma,\varepsilon\1_{[q_1,1]}\}$. Then $\gamma_\varepsilon\in\cU$ has rescaled depth $S$, it lies in the same class $\cU_r$ as $\gamma$ for every $r\in(Q,1)$, and
\[
 \|\gamma_\varepsilon-\gamma\|_{L^1}\le\varepsilon e^2(S-d)\longrightarrow0\qquad(\varepsilon\downarrow0).
\]
By \Cref{II:lem:regularity}(f), $\cP_\kappa(\gamma_\varepsilon)\to\cP_\kappa(\gamma)=\cP_*(\kappa)$. Thus profiles of every admissible depth have values arbitrarily close to the minimum, and near-minimality of the value alone cannot bound the depth, even for fixed $e$; exact stationarity is what excludes a tail whose mass tends to zero.
\end{remark}

\chapter{Compactness of minimizers}\label{II:sec:compact}

This chapter proves that, uniformly for $\theta\in\Theta$ and small $e$, the rescaled profile of every global minimizer lies in a fixed compact class. \Cref{II:thm:depth} bounds the depth by $s_0\le S_*$. What remains are lower bounds on the rescaled mass $\ell_0$ and on the rescaled top gap $d$, with constants that do not depend on $e$ or $\theta$.

This is Step~3 of \Cref{II:sec:intro-ideas}. The main tool is the jamming identity of \Cref{II:cpt:lem-jam}, which is exact for every $\alpha>0$, every $\kappa\in\R$, and every order parameter $\gamma$ with $q_0>0$. It writes $\cP_\kappa(\gamma)$ as a replica-symmetric expression $\Pi(\ell_0;q_0)$ in the mass and the bottom, plus an integral over the \emph{jammed} levels, where $\zeta<1$, with weight $(1-\zeta)/(2\ell)$ and an explicit \emph{jamming coefficient} $\mathcal J$. Near $\alpha=2$ this coefficient is bounded below in \Cref{II:cpt:lem-J}: a jammed top is expensive.

The proof of \Cref{II:thm:T1} has three steps. First, a profile of bounded depth and small mass has a value above the replica-symmetric value, so every global minimizer has $\ell_0\ge\ellmin$ (\Cref{II:prop:massLB}). Second, the first-order conditions of \Cref{II:prop:kkt} bound the mass $\gamma(Q-)$ just below the top atom of every global minimizer by a fixed $m_*<1$ (\Cref{II:thm:topjump}); the long estimates for this step are proved in \Cref{II:app:compact}. Third, a profile of bounded depth, with mass at least $\ellmin$, top jump $1-\gamma(Q-)\ge1-m_*$, and a small rescaled top gap, has a larger value than the replica-symmetric order parameter of the same mass (\Cref{II:cpt:prop-gap}). Hence $d>d_1$ for every global minimizer.

The value comparisons in the first and third steps are inequalities for all profiles; only their conclusions use minimality. The third step uses the bounds of the first two as hypotheses, and the first uses the bounded depth. The constants are therefore chosen in the order
\begin{equation}\label{II:cpt:eq-order}
 \Theta\ \longrightarrow\ (\Dtop,L,C_0,c_{\mathrm D},C'_{\mathrm{RS}})\ \longrightarrow\ S_*\ \longrightarrow\ \ellmin\ \longrightarrow\ m_*\ \longrightarrow\ d_1 ,
\end{equation}
and each is independent of $e$ and $\theta$. The constant $m_*$ is in fact numerical (\Cref{II:thm:topjump}); it appears after $\ellmin$ in \eqref{II:cpt:eq-order} because $d_1$ depends on both. For $0<d_1\le S$ let $\cK(d_1,S)$ be the set of nonincreasing functions $\zeta\colon[0,\infty)\to[0,1]$ with $\zeta=1$ almost everywhere on $[0,d_1]$ and $\zeta=0$ almost everywhere on $(S,\infty)$, where the rescaled profile of \Cref{II:def:rescaled} is extended by zero to $(e^{-2},\infty)$. The rescaled profile of $\gamma\in\cU$ lies in $\cK(d_1,S)$ exactly when $d\ge d_1$ and $s_0\le S$. By Helly's selection theorem and dominated convergence, this class is compact in $L^1$. It is the setting of the uniform expansion of \Cref{II:sec:flat} and of the support localization of \Cref{II:sec:frsb}.

\begin{theorem}\label{II:thm:T1}
There are constants $\ellmin>0$, $m_*\in(0,1)$, $d_1>0$, and $e_*>0$, depending only on $\Theta$ and chosen in the order \eqref{II:cpt:eq-order}, such that the following holds for $0<e<e_*$ and $\theta\in\Theta$. Every global minimizer $\gamma$ of $\cP_{\kappa_e(\theta)}$ satisfies
\[
 s_0\le S_*,\qquad \ell_0\ge\ellmin,\qquad \gamma(Q-)\le m_*,\qquad d>d_1 .
\]
In particular the rescaled profile of $\gamma$ belongs to $\cK(d_1,S_*)$.
\end{theorem}

The proof is given in \Cref{II:cpt:ssec-T1}, after the three steps. The relation of the second step to earlier work is described in \Cref{II:cpt:ssec-top}.

\section{Conventions and inputs}\label{II:cpt:ssec-conv}

Throughout this chapter, except in \Cref{II:cpt:ssec-nonstep,II:cpt:ssec-jam}, $\alpha=2+e$ and $\kappa=\kappa_e(\theta)=\kRS(2+e)-e^2\theta$ with $\theta\in\Theta$, where $\Theta\subset(0,\infty)$ is a compact interval as in \Cref{II:rs:rem-Theta}; as there, $\theta_-=\min\Theta$ and $\theta_+=\max\Theta$. Unless stated otherwise, $c$ and $C$ denote positive constants that depend only on $\Theta$ and on the constants named in the statement at hand. They never depend on $e$, on $\theta$, or on the profile, and their values may change from line to line.

We use the following inputs from \Cref{II:sec:apriori,II:sec:depth}. Let $e_{\mathrm I}>0$ be smaller than the thresholds of \Cref{II:thm:upper,II:thm:gapD,II:thm:depth}, of \Cref{II:lem:level0} and of \Cref{II:lem:rsvalue}(b). For $0<e<e_{\mathrm I}$, $\theta\in\Theta$, and every global minimizer $\gamma$ of $\cP_{\kappa_e(\theta)}$:
\begin{enumerate}[label=(I\arabic*),leftmargin=3em]
\item\label{II:cpt:in-upper} $d\le\Dtop$, $\ell_0\le L$, $s_0\le C_0e^{-2/3}$, and $q_0\ge\frac12$ (\Cref{II:thm:upper});
\item\label{II:cpt:in-gap} $d\ge c_{\mathrm D}e^2$ for a constant $c_{\mathrm D}>0$ (\Cref{II:thm:gapD});
\item\label{II:cpt:in-depth} $s_0\le S_*$ (\Cref{II:thm:depth});
\item\label{II:cpt:in-rs} $\cP_\kappa(\gamma)=\cP_*(\kappa)\le K_e+C'_{\mathrm{RS}}$, where $K_e$ is the profile-independent constant of \Cref{II:prop:decomp} and $C'_{\mathrm{RS}}$ is the constant of \Cref{II:lem:rsvalue}(b).
\end{enumerate}
Moreover $-e/2\le\kappa<0$ by \Cref{II:lem:level0}(a). The resulting bound $|\kappa|\le e$ does not involve the profile, and we use it for every profile. The constant $L$ chosen in the proof of \Cref{II:thm:upper} satisfies $L\ge5$, and $S_*\ge L$ by \Cref{II:thm:depth}; in particular $L\ge1$ and $S_*\ge1$.

\paragraph{Rescaled variables.}
We use the rescaled variables $s,y,\zeta,\ell,d,s_0,\ell_0,U,v,\Psi,\Gamma,\widetilde\Gamma,Y_0$ of \Cref{II:def:rescaled} and the properties of $U$, $v$, and $\Psi$ listed in \Cref{II:ap:lem-rescaled}. They are defined for every $e>0$, $\kappa\in\R$, and $\gamma\in\cU$. Recall that $\zeta$ is nonincreasing and left-continuous, that $\zeta=1$ on $[0,d]$ and $\zeta<1$ on $(d,\infty)$, that $\zeta>0$ on $[0,s_0)$ and $\zeta=0$ on $(s_0,\infty)$, and that $\zeta(d+)=\gamma(Q-)$. Hence $\ell$ is concave and nondecreasing with $\ell(0)=0$ and $\ell(d)=d$, so that $\ell\ge d$ on $[d,\infty)$ and
\begin{equation}\label{II:cpt:eq-concave}
 \frac{\ell_0}{s_0}\,t\ \le\ \ell(t)\ \le\ t\qquad(0\le t\le s_0).
\end{equation}
Since $(\log\ell)'=\zeta/\ell$ on $[d,s_0]$ and $\Gamma(s)=\frac12\log d+\frac12\int_d^s\ell^{-1}$,
\begin{equation}\label{II:cpt:eq-Gtilde-int}
 \widetilde\Gamma=\frac12\log\frac d{\ell_0}+\frac12\int_d^{s_0}\frac{\dd t}{\ell(t)}=\frac12\int_d^{s_0}\frac{1-\zeta(t)}{\ell(t)}\dd t .
\end{equation}
If $q_0>0$, then $Y_0$ is Gaussian with mean $-\kappa/e$ and variance $q_0/e^2$ (\Cref{II:lem:valueformula}); we denote its density by $p_0$.

\paragraph{Coefficients.}
The quantities $K_e(q_0)$, $c_e(q_0)$, and $\rho=\alpha\Phi(\kappa/\sqrt{q_0})$ of \Cref{II:prop:decomp} depend on the profile only through $q_0$. For $q\in(0,1]$ we write $K_e(q)$, $c_e(q)$, and $\rho_q:=\alpha\Phi(\kappa/\sqrt q)$ for the same formulas with $q$ in place of $q_0$. Let $S\ge1$. By \Cref{II:lem:level0}(b) there are $e_{\mathrm K}(S)\in(0,(2S)^{-1/2}]$ and $C'_S<\infty$, depending only on $S$ and $\Theta$, such that for $0<e\le e_{\mathrm K}(S)$, $\theta\in\Theta$, and $q\in[1-e^2S,1]$,
\begin{equation}\label{II:cpt:eq-coef}
 c_e(q)\ge2\phi_0\theta-C'_Se,\qquad K_e(q)\ge K_e-C'_Se^2\log(1/e) .
\end{equation}
We also use the elementary bound
\begin{equation}\label{II:cpt:eq-rho}
 |\rho_q-1|\le3e\qquad\bigl(0<e\le1,\ |\kappa|\le e,\ q\in[\tfrac12,1]\bigr).
\end{equation}
Indeed, $|\Phi(\kappa/\sqrt q)-\frac12|\le\phi_0|\kappa|/\sqrt q\le\sqrt2\phi_0e$ and $\rho_q-1=2(\Phi(\kappa/\sqrt q)-\frac12)+e\Phi(\kappa/\sqrt q)$, so $|\rho_q-1|\le2\sqrt2\phi_0e+e(\frac12+\sqrt2\phi_0e)\le(3\sqrt2\phi_0+\frac12)e\le3e$.

\section{Approximation by step profiles at fixed \texorpdfstring{$e$}{e}}\label{II:cpt:ssec-nonstep}

The jamming identity of \Cref{II:cpt:ssec-jam} is first proved for step profiles, on whose blocks the solution is smooth, and then extended by approximation. The following lemma provides the approximation. It works at a fixed value of $e$ and on one common cutoff, and it preserves exactly the rescaled quantities on which our constants depend. The approximants are never asserted to be minimizers or KKT points, and no limit in $e$ is interchanged with the limit $n\to\infty$.

\begin{lemma}\label{II:lem:nonstep}
Fix $e>0$, $\kappa\in\R$, and $\gamma\in\cU$ with $q_0>0$, with rescaled data $(d,s_0,\ell_0)$. Let $T\subset[d,s_0]$ be a finite set containing $d$ and $s_0$. For $n\ge1$ let $\mathcal P_n$ be the partition of $[d,s_0]$ generated by $T$ and the points $d+k2^{-n}(s_0-d)$, $0\le k\le2^n$. Define $\zeta_n=1$ on $[0,d]$, $\zeta_n=0$ on $(s_0,\infty)$, and, on each cell $(t',t'']$ of $\mathcal P_n$, $\zeta_n\equiv(t''-t')^{-1}\int_{t'}^{t''}\zeta$. Let $\gamma_n(q)=\zeta_n((1-q)/e^2)$ for $q\ge q_0$ and $\gamma_n(q)=0$ for $q<q_0$. Then:
\begin{enumerate}[label=(\alph*)]
\item $\gamma_n\in\cU$ is a step profile with the same $q_0$, the same top gap $d$, and the same depth $s_0$ as $\gamma$. Moreover $\int_0^t\zeta_n=\int_0^t\zeta$ for every point $t$ of $\mathcal P_n$ (in particular $\ell_n(s_0)=\ell_0$), $\zeta_n(d+)\le\zeta(d+)$, and $\zeta_n\ge\zeta(t)$ on $[0,t]$ for every $t\in T$.
\item $\gamma_n$ and $\gamma$ belong to $\cU_r$ with $r:=1-e^2d$, and $\|\gamma_n-\gamma\|_{L^1(0,1)}=e^2\|\zeta_n-\zeta\|_{L^1(0,\infty)}\to0$.
\item $\sup_{t\ge0}|\ell_n(t)-\ell(t)|\to0$ and $\Gamma_n(t)\to\Gamma(t)$ for every $t\ge d$.
\item $\cP_\kappa(\gamma_n)\to\cP_\kappa(\gamma)$, and $U_n(t,y)\to U(t,y)$ for every $t\in[d,e^{-2}]$ and $y\in\R$.
\end{enumerate}
\end{lemma}

\begin{proof}
If $s_0=d$, the profile is replica symmetric, $\zeta_n=\zeta=\1_{[0,d]}$, and every assertion is immediate. We may therefore assume $s_0>d$.

(a) Averages of a nonincreasing function over consecutive intervals are nonincreasing, the first average is at most $\zeta(d+)$, and all averages are positive because $\zeta>0$ on $[0,s_0)$. The first average is smaller than one because $\zeta<1$ on $(d,\infty)$. Thus $\zeta_n$ is a nonincreasing left-continuous step function with $\zeta_n=1$ exactly on $[0,d]$ and $\zeta_n>0$ exactly on $[0,s_0]$. Hence $\gamma_n\in\cU$ has the same $q_0$, $d$, and $s_0$. Integrals over cells are preserved by construction. If $t\in T$ and $(t',t'']\subset[0,t]$ is a cell, then $\zeta\ge\zeta(t)$ on $(t',t'']$, so the average over this cell is at least $\zeta(t)$.
(b) Both profiles equal one on $[1-e^2d,1]$. For every continuity point $s\in(d,s_0)$ of $\zeta$, the cell containing $s$ shrinks to $s$, so $\zeta_n(s)\to\zeta(s)$. A monotone function has countably many discontinuities and $0\le\zeta_n\le1$, so $\zeta_n\to\zeta$ in $L^1$. The identity for $\|\gamma_n-\gamma\|_{L^1}$ is the change of variables $q=1-e^2s$.
(c) $|\ell_n(t)-\ell(t)|\le\|\zeta_n-\zeta\|_{L^1}$. For $t\ge d$ both $\ell_n$ and $\ell$ are at least $d$ on $[d,t]$, so $|\Gamma_n(t)-\Gamma(t)|\le(t-d)\sup|\ell_n-\ell|/(2d^2)$.
(d) By (b) and \Cref{II:lem:regularity}(f), $\cP_\kappa$ is continuous on $\cU_r$ in $L^1$, and $u_{\gamma_n}(q,x;\kappa)\to u_\gamma(q,x;\kappa)$ for each $q\le r$ and $x\in\R$.
\end{proof}

\section{The jamming identity}\label{II:cpt:ssec-jam}

In this section $\alpha>0$, $\kappa\in\R$, and $e>0$ are arbitrary, and the relation $\alpha=2+e$ is not used; $e$ only fixes the units of the rescaled variables. The next lemma compares the solution $U$, at every level, with the replica-symmetric solution of the same mass. For $\ell>0$ and $q\in(0,1]$ put
\begin{equation}\label{II:cpt:eq-Pi}
 Y^{(q)}:=\frac{\sqrt q\,G-\kappa}{e},\qquad \Pi(\ell;q):=\alpha\E\log\Phi\bigl(Y^{(q)}/\sqrt\ell\bigr)+\frac{q}{2e^2\ell}+\frac12\log(e^2\ell) .
\end{equation}
This is the replica-symmetric expression with the mass $\ell$ and the bottom $q$ decoupled. If $e^2\ell<1$, then $\Pi(\ell;1-e^2\ell)=\PRS_\kappa(1-e^2\ell)$ is the value of the replica-symmetric order parameter $\1_{[1-e^2\ell,1]}$ of rescaled mass $\ell$, by \Cref{II:lem:rsvalue}(a). If $\gamma\in\cU$ has $q_0>0$, then $Y^{(q_0)}$ has the law of $Y_0$. The dependence on the bottom is explicit:
\begin{equation}\label{II:cpt:eq-dPi}
 \partial_q\Pi(\ell;q)=\frac{1-\alpha\E V\bigl(Y^{(q)}/\sqrt\ell\bigr)}{2e^2\ell}\qquad(0<q\le1).
\end{equation}
Indeed, put $f(x):=\log\Phi((x-\kappa)/(e\sqrt\ell))$, so that $\E\log\Phi(Y^{(q)}/\sqrt\ell)=\E f(\sqrt q\,G)$. Since $f''=-V((\cdot-\kappa)/(e\sqrt\ell))/(e^2\ell)$ is bounded and continuous and $f$ has at most quadratic growth (\Cref{II:fun:gauss}(c)), the heat equation $\partial_q\phi_q=\frac12\phi_q''$ and two integrations by parts give $\frac{\dd}{\dd q}\E f(\sqrt q\,G)=\frac12\E f''(\sqrt q\,G)$.

The comparison function is
\begin{equation}\label{II:cpt:eq-g}
 \mathsf g(s,y):=\log\Phi\bigl(y/\sqrt{\ell(s)}\bigr)+\tfrac12\log\ell(s)-\Gamma(s)\qquad(s\in[d,s_0],\ y\in\R).
\end{equation}
It satisfies $\mathsf g(d,\cdot)=U(d,\cdot)$, and it is a subsolution of the rescaled Parisi equation whose defect is proportional to $1-\zeta$; see \eqref{II:cpt:eq-defect} below.

\begin{lemma}\label{II:cpt:lem-jam}
Let $\alpha>0$, $\kappa\in\R$, and $e>0$, let $\gamma\in\cU$ with $q_0>0$, and put $\mathsf w:=U-\mathsf g$ on $[d,s_0]\times\R$. For $(s,y)\in[d,s_0]\times\R$ let $\widehat Y=\widehat Y^{s,y}$ be the solution, indexed by the decreasing level $t$, of
\begin{equation}\label{II:cpt:eq-Yhat}
 \widehat Y_t=y+\int_t^s\tfrac12\zeta(r)\bigl(U_y+\mathsf g_y\bigr)(r,\widehat Y_r)\dd r+B_{s-t},\qquad d\le t\le s ,
\end{equation}
where $(B_\tau)_{\tau\ge0}$ is a standard Brownian motion. This equation has a unique strong solution, and the following hold.
\begin{enumerate}[label=(\alph*)]
\item For $s\in[d,s_0]$ and $y\in\R$,
\[
 \mathsf w(s,y)=\E\int_d^s\frac{1-\zeta(t)}{2\ell(t)}\Bigl(1-V\bigl(\widehat Y^{s,y}_t/\sqrt{\ell(t)}\bigr)\Bigr)\dd t\ \ge0 .
\]
\item $\widehat Y_t\ge y+B_{s-t}$ and $\widehat Y_t/\ell(t)\ge y/\ell(s)+N_t$ for $t\in[d,s]$, where $N_t:=\int_0^{s-t}\dd B_\tau/\ell(s-\tau)$ is a centered Gaussian variable.
\item Define the \emph{jamming coefficient}
\begin{equation}\label{II:cpt:eq-J}
 \mathcal J(t):=\alpha\int_\R p_0(y)\,\E\Bigl[1-V\bigl(\widehat Y^{s_0,y}_t/\sqrt{\ell(t)}\bigr)\Bigr]\dd y-(\alpha-1)\qquad(d\le t\le s_0).
\end{equation}
Then
\begin{equation}\label{II:cpt:eq-jam}
 \cP_\kappa(\gamma)=\Pi(\ell_0;q_0)+\int_d^{s_0}\frac{1-\zeta(t)}{2\ell(t)}\,\mathcal J(t)\dd t .
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
We divide the proof into five steps. Part (a) is first proved for step profiles and then extended to all profiles by \Cref{II:lem:nonstep} (Steps 2 and 3); part (b) is proved directly (Step 4), and part (c) follows from part (a) (Step 5).

\proofstep{1}{Well-posedness and the defect of $\mathsf g$.}
Write $z=y/\sqrt{\ell(s)}$. Then $\mathsf g_y=R(z)/\sqrt\ell$ and $\mathsf g_{yy}=-V(z)/\ell$, while $U_{yy}=-v/\ell$ with $0<v<1$ (\Cref{II:ap:lem-rescaled}(a)). Since $\ell\ge d$ on $[d,s_0]$, the drift $\widehat b:=\frac12\zeta(U_y+\mathsf g_y)$ of \eqref{II:cpt:eq-Yhat} is Lipschitz in $y$ with constant $1/d$, uniformly in the level. It is measurable in the level and nonnegative, and it has linear growth, because $0<U_y\le C(1+|y|)$ by \Cref{II:lem:regularity}(b) and $0<R(z)\le|z|+2$ by \Cref{II:fun:gauss}(b) (on $[-1,\infty)$ one has $R\le R(-1)<2$). Hence \eqref{II:cpt:eq-Yhat} has a unique strong solution, with moments of every order, which depends continuously on $y$. Let $s$ be a level at which $\ell$ is differentiable with $\ell'(s)=\zeta(s)$. Then $\partial_sz=-\zeta z/(2\ell)$ and $\Gamma'=1/(2\ell)$, so $\mathsf g_s=-\zeta zR(z)/(2\ell)+(\zeta-1)/(2\ell)$. Using $V=zR+R^2$,
\begin{equation}\label{II:cpt:eq-defect}
 2\ell\Bigl(\mathsf g_s-\tfrac12\mathsf g_{yy}-\tfrac12\zeta \mathsf g_y^2\Bigr)=-\zeta zR+\zeta-1+V-\zeta R^2=-(1-\zeta)\bigl(1-V(z)\bigr).
\end{equation}

\proofstep{2}{Part (a) for step profiles.}
Let $\gamma$ be a step profile, with $\zeta=m_j$ on $(t_{j-1},t_j]$ for $d=t_0<t_1<\dots<t_n=s_0$. On each closed block $[t_{j-1},t_j]\times\R$ the function $U$ is $C^\infty$, with one-sided derivatives at the ends, and $U_s=\frac12(U_{yy}+m_jU_y^2)$ (\Cref{II:lem:regularity}(a), \Cref{II:ap:lem-rescaled}(a)); since $\ell$ is affine on the block, the same smoothness holds for $\mathsf g$. Subtracting \eqref{II:cpt:eq-defect} from the equation for $U$ and writing $U_y^2-\mathsf g_y^2=(U_y+\mathsf g_y)\mathsf w_y$ gives, on each block,
\begin{equation}\label{II:cpt:eq-wpde}
 \mathsf w_s=\tfrac12\mathsf w_{yy}+\widehat b\,\mathsf w_y+\frac{1-\zeta}{2\ell}\bigl(1-V(z)\bigr).
\end{equation}
Moreover $\mathsf w(d,\cdot)=0$, because $U(d,y)=\log\Phi(y/\sqrt d)$ (\Cref{II:ap:lem-rescaled}(a)), $\ell(d)=d$, and $\Gamma(d)=\frac12\log d$; and $\mathsf w$ is continuous on $[d,s_0]\times\R$. Fix $(s,y)$. By \eqref{II:cpt:eq-Yhat}, $\tau\mapsto\widehat Y_{s-\tau}$ has drift $\widehat b(s-\tau,\cdot)$ and noise $\dd B_\tau$. On each block, It\^o's formula and \eqref{II:cpt:eq-wpde} give
\[
 \dd\,\mathsf w(s-\tau,\widehat Y_{s-\tau})=-\Bigl[\frac{1-\zeta}{2\ell}\Bigl(1-V\bigl(\widehat Y/\sqrt\ell\,\bigr)\Bigr)\Bigr](s-\tau)\dd\tau+\mathsf w_y(s-\tau,\widehat Y_{s-\tau})\dd B_\tau .
\]
The stochastic integral is a martingale, since $\mathsf w_y=U_y-\mathsf g_y$ has linear growth and $\widehat Y$ has moments of every order. Summing over the blocks between $d$ and $s$, which is possible because $\mathsf w$ is continuous, taking expectations, and using $\mathsf w(d,\cdot)=0$ gives the formula in (a). The integrand is nonnegative because $\zeta\le1$ and $V<1$.

\proofstep{3}{Part (a) for general profiles.}
Let $\gamma\in\cU$ with $q_0>0$, and let $\gamma_n$ be the step profiles of \Cref{II:lem:nonstep} with $T=\{d,s_0\}$. They have the same $q_0$, $d$, and $s_0$ as $\gamma$. We mark the objects of $\gamma_n$ by an index $n$. Fix $(s,y)$ and drive $\widehat Y^n=\widehat Y^{n,s,y}$ and $\widehat Y=\widehat Y^{s,y}$ by the same Brownian motion. Since $\widehat b_n$ is Lipschitz in $y$ with constant $1/d$,
\[
 |\widehat Y^n_t-\widehat Y_t|\le\frac1d\int_t^s|\widehat Y^n_r-\widehat Y_r|\dd r+\int_d^s|\widehat b_n-\widehat b|(r,\widehat Y_r)\dd r ,
\]
and Gronwall's inequality gives $\sup_{t\in[d,s]}|\widehat Y^n_t-\widehat Y_t|\le\e^{(s-d)/d}\int_d^s|\widehat b_n-\widehat b|(r,\widehat Y_r)\dd r$. Now
\[
 |\widehat b_n-\widehat b|\le\tfrac12|\zeta_n-\zeta|\bigl(|U_y|+|\mathsf g_y|\bigr)+\tfrac12|U_{n,y}-U_y|+\tfrac12|\mathsf g_{n,y}-\mathsf g_y| .
\]
All $\gamma_n$ and $\gamma$ lie in the common class $\cU_r$ of \Cref{II:lem:nonstep}(b). By \Cref{II:lem:regularity}(b),(f), in rescaled form, $|U_y|+|\mathsf g_y|\le C(1+|y|)$ and $|U_{n,y}-U_y|\le C\|\gamma_n-\gamma\|_{L^1}(1+|y|)$ on $[d,s_0]\times\R$. Since $R$ is Lipschitz ($|R'|=V\le1$) and $\ell_n,\ell\ge d$ on $[d,s_0]$, also $|\mathsf g_{n,y}-\mathsf g_y|\le C(1+|y|)\sup|\ell_n-\ell|$. Here $C$ depends on $\gamma$, $e$, and $\kappa$, but not on $n$. Since $\widehat Y$ has moments of every order,
\[
 \E\sup_{t\in[d,s]}|\widehat Y^n_t-\widehat Y_t|\le C\bigl(\|\zeta_n-\zeta\|_{L^1}+\|\gamma_n-\gamma\|_{L^1}+\sup|\ell_n-\ell|\bigr)\longrightarrow0
\]
by \Cref{II:lem:nonstep}(b),(c). As $V$ is bounded and continuous and $\ell_n\to\ell$ uniformly, $\E V(\widehat Y^n_t/\sqrt{\ell_n(t)})\to\E V(\widehat Y_t/\sqrt{\ell(t)})$ for every $t$. The weights satisfy $|(1-\zeta_n)/\ell_n-(1-\zeta)/\ell|\le|\zeta_n-\zeta|/d+|\ell_n-\ell|/d^2$, so they converge in $L^1(d,s_0)$, and they are bounded by $1/d$. By dominated convergence the right side of (a) for $\gamma_n$ converges to the right side for $\gamma$, while the left side $\mathsf w_n(s,y)=U_n(s,y)-\mathsf g_n(s,y)$ converges to $\mathsf w(s,y)$ by \Cref{II:lem:nonstep}(c),(d). This proves (a) for $\gamma$.

\proofstep{4}{Part (b).}
The drift $\widehat b$ is nonnegative because $U_y>0$ and $R>0$; this gives the first inequality. For the second, $\ell$ is absolutely continuous with $\ell'=\zeta$ almost everywhere, so It\^o's formula for the product of $\widehat Y_{s-\tau}$ with the absolutely continuous function $1/\ell(s-\tau)$ gives
\[
\begin{aligned}
 \dd\Bigl(\frac{\widehat Y}{\ell}\Bigr)(s-\tau)
 &=\Bigl[\frac{\ell\,\widehat b+\zeta\widehat Y}{\ell^2}\Bigr](s-\tau)\dd\tau+\frac{\dd B_\tau}{\ell(s-\tau)},\\
 \ell\,\widehat b+\zeta\widehat Y
 &=\tfrac12\zeta\bigl(\ell U_y+\widehat Y\bigr)+\tfrac12\zeta\bigl(\ell \mathsf g_y+\widehat Y\bigr)=\tfrac12\zeta\Psi+\tfrac12\zeta\sqrt\ell\,\Rbar(z),
\end{aligned}
\]
with $z=\widehat Y/\sqrt\ell$. This is nonnegative because $\Psi>0$ (\Cref{II:ap:lem-rescaled}(a)) and $\Rbar>0$ (\Cref{II:fun:gauss}(a)). Integrating over $\tau\in[0,s-t]$ gives the claim. The variable $N_t$ is centered Gaussian with variance $\int_t^s\ell(r)^{-2}\dd r$.

\proofstep{5}{Part (c).}
By \Cref{II:lem:valueformula},
\[
 \cP_\kappa(\gamma)=\alpha\E U(s_0,Y_0)+\Gamma(s_0)+\frac{q_0}{2e^2\ell_0}+\log e .
\]
Insert $U(s_0,\cdot)=\mathsf g(s_0,\cdot)+\mathsf w(s_0,\cdot)$. Since $Y_0$ has the law of $Y^{(q_0)}$ and $\Gamma(s_0)=\widetilde\Gamma+\frac12\log\ell_0$, the terms not involving $\mathsf w$ equal
\[
 \alpha\E\log\Phi\bigl(Y_0/\sqrt{\ell_0}\bigr)+\frac\alpha2\log\ell_0-(\alpha-1)\Gamma(s_0)+\frac{q_0}{2e^2\ell_0}+\log e=\Pi(\ell_0;q_0)-(\alpha-1)\widetilde\Gamma .
\]
By (a) with $s=s_0$, the integrand there being nonnegative, and Tonelli's theorem,
\[
 \alpha\int_\R p_0(y)\,\mathsf w(s_0,y)\dd y=\int_d^{s_0}\frac{1-\zeta(t)}{2\ell(t)}\bigl(\mathcal J(t)+\alpha-1\bigr)\dd t .
\]
Both sides are finite, since $0\le \mathsf w(s_0,\cdot)\le\widetilde\Gamma$ by (a) and \eqref{II:cpt:eq-Gtilde-int}. Together with \eqref{II:cpt:eq-Gtilde-int} for $(\alpha-1)\widetilde\Gamma$, this gives \eqref{II:cpt:eq-jam}.
\end{proof}

The proof of part (a) follows the argument of \cite[Lemma~14]{JagannathTobasco2016}: the difference $\mathsf w$ solves a linear equation with the averaged drift of \eqref{II:cpt:eq-Yhat}, and the Feynman--Kac formula represents $\mathsf w$ through the source term of that equation. Jagannath and Tobasco use it to compare the Parisi solutions of two order parameters; the history of the resulting Lipschitz bound is recalled after \Cref{II:lem:regularity}. Here $\mathsf g$ solves the rescaled Parisi equation only up to the defect \eqref{II:cpt:eq-defect}, which is proportional to $1-\zeta$ and is the source term, so the identity isolates the contribution of the jammed levels.

The identity \eqref{II:cpt:eq-jam} is exact and holds for every order parameter with $q_0>0$; its proof uses nothing specific to $\alpha$ near two. In the original variables the weight $\frac{1-\zeta(t)}{2\ell(t)}\dd t$ is $\frac{1-\gamma(q)}{2\lambda(q)}\dd q$ on $[q_0,Q]$, so only the levels where $\gamma<1$ contribute. Each of them contributes with the sign of $\mathcal J$. Since $0<1-V<1$, the jamming coefficient takes values in $(1-\alpha,1)$, and \eqref{II:cpt:eq-jam} together with \eqref{II:cpt:eq-Gtilde-int} gives the two-sided bound
\[
 \Pi(\ell_0;q_0)-(\alpha-1)\widetilde\Gamma\ \le\ \cP_\kappa(\gamma)\ \le\ \Pi(\ell_0;q_0)+\widetilde\Gamma .
\]
Part (a) says that $U+\Gamma\ge\log\Phi(y/\sqrt\ell)+\frac12\log\ell$ at every level: the Cole--Hopf steps never lower $U+\Gamma$ below the replica-symmetric solution of the same mass.

Below we use \eqref{II:cpt:eq-jam}, together with a Lipschitz bound for $\Pi$ in $q$ (\Cref{II:cpt:lem-Pi}(c)).

\begin{remark}\label{II:cpt:rem-samemass}
The first term $\Pi(\ell_0;q_0)$ depends on the mass and the bottom separately. The replica-symmetric order parameter $\1_{[1-\lambda(0),1]}$ of the same mass has the bottom $1-e^2\ell_0\ge q_0$, and the difference $e^2(s_0-\ell_0)=e^2\int_d^{s_0}(1-\zeta)$ is again carried by the jammed levels. Integrating \eqref{II:cpt:eq-dPi} along $\hat q(t):=1-e^2(\ell_0+t-\ell(t))$, which decreases from $1-e^2\ell_0$ at $t=d$ to $q_0$ at $t=s_0$ with $\hat q'=-e^2(1-\zeta)$, turns \eqref{II:cpt:eq-jam} into
\begin{equation}\label{II:cpt:eq-samemass}
 \cP_\kappa(\gamma)=\PRS_\kappa\bigl(1-\lambda(0)\bigr)+\int_d^{s_0}\frac{1-\zeta(t)}{2\ell(t)}\Bigl[\mathcal J(t)-\frac{\ell(t)}{\ell_0}\Bigl(1-\alpha\E V\bigl(Y^{(\hat q(t))}/\sqrt{\ell_0}\bigr)\Bigr)\Bigr]\dd t .
\end{equation}
Thus the value of every order parameter is the replica-symmetric value of the same mass plus an integral over its jammed levels. This form is not used below.
\end{remark}

\section{The jamming coefficient near \texorpdfstring{$\alpha=2$}{alpha=2}}\label{II:cpt:ssec-J}

From now on $\alpha=2+e$ again, so that $\alpha-1=1+e$ and $2\le\alpha\le3$ for $e\le1$. We first record the Gaussian input and the properties of $\Pi$ that we need.

\begin{lemma}\label{II:cpt:lem-Y0}
Let $0<e\le1/4$, $|\kappa|\le e$, and $q\in[\frac12,1]$. The density $p$ of $Y^{(q)}$ satisfies $p\le e/\sqrt\pi$ on $\R$ and $p\ge c_pe$ on $[-1/(2e),1/(2e)]$, where $c_p:=\phi(\sqrt2)$. Moreover $\Prob(Y^{(q)}\le0)=\Phi(\kappa/\sqrt q)$.
\end{lemma}

\begin{proof}
We have $p(y)=(e/\sqrt q)\,\phi((ey+\kappa)/\sqrt q)$. Since $q\ge\frac12$, $p\le\sqrt2\phi_0e=e/\sqrt\pi$. If $|y|\le1/(2e)$, then $|ey+\kappa|\le\frac12+e\le\frac34$, and hence $|ey+\kappa|/\sqrt q\le3\sqrt2/4<\sqrt2$. Since $q\le1$, also $e/\sqrt q\ge e$, and therefore $p(y)\ge e\phi(\sqrt2)$. The last identity holds because $Y^{(q)}\le0$ exactly when $\sqrt q\,G\le\kappa$.
\end{proof}

For $\ell>0$ let $W_{\mathrm{RS},\ell}$ be the remainder of \Cref{II:lem:rsvalue}(a), with $d$ replaced by $\ell$:
\begin{equation}\label{II:cpt:eq-WRS}
 W_{\mathrm{RS},\ell}(y):=\log\Phi\bigl(y/\sqrt\ell\bigr)+\frac{y_-^2}{2\ell}-\Bigl(\frac12\log\ell-\log\sqrt{2\pi}\Bigr)\1_{\{y\le0\}}+\1_{\{y\le-1\}}\log|y| .
\end{equation}

\begin{lemma}\label{II:cpt:lem-Pi}
Let $0<e\le1/4$, $|\kappa|\le e$, $\ell>0$, and $q,q'\in[\frac12,1]$.
\begin{enumerate}[label=(\alph*)]
\item $\Pi(\ell;q)=K_e(q)+c_e(q)/\ell+\frac{1+\rho_q}2\log\ell+\alpha\E W_{\mathrm{RS},\ell}(Y^{(q)})$.
\item If $0<\ell\le L'$, then $W_{\mathrm{RS},\ell}\ge-\log(1+L')$ on $(-\infty,0]$, and $\alpha\E W_{\mathrm{RS},\ell}(Y^{(q)})\ge-3\log(1+L')-3\sqrt{L'}\,e$.
\item $|\Pi(\ell;q)-\Pi(\ell;q')|\le3(1+\sqrt\ell)\,|q-q'|/(2e\ell)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Write $Y=Y^{(q)}$ and $k=\kappa/\sqrt q$. Since $eY_-=(\kappa-\sqrt q\,G)_+$, we have $\E Y_-^2=q\,m(k)/e^2$; also $\Prob(Y\le0)=\Phi(k)$. Hence, by \eqref{II:cpt:eq-WRS},
\begin{align*}
 \alpha\E\log\Phi(Y/\sqrt\ell)={}&\alpha\E W_{\mathrm{RS},\ell}(Y)-\frac{\alpha q\,m(k)}{2e^2\ell}\\
 &+\rho_q\Bigl(\frac12\log\ell-\log\sqrt{2\pi}\Bigr)-\alpha\E\bigl[\log|Y|;Y\le-1\bigr].
\end{align*}
Adding $\frac q{2e^2\ell}+\log e+\frac12\log\ell$ gives $\Pi(\ell;q)$ on the left. On the right, $\frac{q(1-\alpha m(k))}{2e^2\ell}=c_e(q)/\ell$ and $\log e-\alpha\E[\log|Y|;Y\le-1]-\rho_q\log\sqrt{2\pi}=K_e(q)$ by the definitions in \Cref{II:prop:decomp}, which proves (a).

(b) Put $z=y/\sqrt\ell$. Since $\log\Phi(z)+z^2/2+\log\sqrt{2\pi}=-\log R(z)$, for $y\le0$ we have $W_{\mathrm{RS},\ell}(y)=-\log R(z)-\frac12\log\ell+\1_{\{y\le-1\}}\log|y|$. We use the Mills-ratio bounds $t<R(-t)<t+1/t$ for $t>0$ of \Cref{II:fun:gauss}(b). If $y\le-1$, then $t:=|z|\ge1/\sqrt\ell$ and $W_{\mathrm{RS},\ell}(y)=-\log(R(-t)/t)\ge-\log(1+t^{-2})\ge-\log(1+\ell)$. If $-1<y\le0$, then $R(z)\le R(-1/\sqrt\ell)<\sqrt\ell+1/\sqrt\ell$ because $R$ is decreasing, so $W_{\mathrm{RS},\ell}(y)\ge-\log(1+\ell)$. For $y>0$, $W_{\mathrm{RS},\ell}(y)=\log\Phi(z)\ge-2\Phi(-z)$ by \Cref{II:fun:gauss}(c), and $\int_0^\infty2\Phi(-y/\sqrt\ell)\dd y=2\phi_0\sqrt\ell$. With $\alpha\le3$ and the density bound of \Cref{II:cpt:lem-Y0},
\[
 \alpha\E W_{\mathrm{RS},\ell}(Y^{(q)})\ge-3\log(1+L')-\frac{3e}{\sqrt\pi}\,2\phi_0\sqrt{L'},
\]
and $6\phi_0/\sqrt\pi<3$.

(c) By \eqref{II:cpt:eq-dPi}, it suffices to show $|1-\alpha\E V(Y^{(q)}/\sqrt\ell)|\le3e(1+\sqrt\ell)$. By \Cref{II:cpt:lem-Y0} and \eqref{II:cpt:eq-rho}, $|1-\alpha\Prob(Y^{(q)}<0)|=|1-\rho_q|\le3e$. By the density bound of \Cref{II:cpt:lem-Y0} and $\alpha\le3$,
\[
 \alpha\bigl|\E\bigl[V(Y^{(q)}/\sqrt\ell)-\1_{\{Y^{(q)}<0\}}\bigr]\bigr|\le\frac{3e}{\sqrt\pi}\sqrt\ell\int_\R\bigl|V(z)-\1_{\{z<0\}}\bigr|\dd z=\frac{3e}{\sqrt\pi}\sqrt\ell\cdot2R(0)\le3e\sqrt\ell .
\]
Here $\int_{-\infty}^0(1-V)=\Rbar(0)=R(0)$ and $\int_0^\infty V=R(0)=2\phi_0$, because $\Rbar'=1-V$, $R'=-V$, and $\Rbar(-\infty)=R(\infty)=0$ (\Cref{II:fun:gauss}(a),(b)); and $12\phi_0/\sqrt\pi<3$.
\end{proof}

In \eqref{II:cpt:eq-jam} every jammed level contributes with the sign of $\mathcal J$. The next lemma shows that $\mathcal J$ is at least $-Ce$ at every level and is large and positive near the top. The source of the gain is \Cref{II:cpt:lem-jam}(b): the process $\widehat Y/\ell$ has nonnegative drift, so the diffusion started at $y\in[-\ell_0/\sqrt{\ell(t)},0]$ reaches level $t$ within $\sqrt{\ell(t)}$ of the wall, or beyond it, with probability at least $\frac12$. The Gaussian input puts mass of order $e\,\ell_0/\sqrt{\ell(t)}$ on this interval.

\begin{lemma}\label{II:cpt:lem-J}
Let $S\ge1$, let $0<e\le1/4$ with $e^2S\le\frac12$, and let $|\kappa|\le e$. Put
\[
 c_{\mathcal J}:=c_p\bigl(1-V(-1)\bigr)>0,\qquad C_S:=3+3\sqrt S .
\]
For every $\gamma\in\cU$ with $q_0>0$ and $s_0\le S$, and every $t\in[d,s_0]$,
\[
 \mathcal J(t)\ \ge\ c_{\mathcal J}\,e\,\min\Bigl\{\frac{\ell_0}{\sqrt{\ell(t)}},\frac1{2e}\Bigr\}-C_Se .
\]
\end{lemma}

\begin{proof}
We have $q_0=1-e^2s_0\in[\frac12,1]$, so \Cref{II:cpt:lem-Y0} applies to $p_0$. Write $\widehat Y^y:=\widehat Y^{s_0,y}$, $\ell=\ell(t)$, and $A:=\ell_0/\sqrt\ell$. Since $1-V>0$, we may restrict the integral in \eqref{II:cpt:eq-J} to $\{y>0\}\cup[-A,0]$. We treat the two regions separately and then combine them.

\proofstep{1}{The region $y>0$.}
By \Cref{II:cpt:lem-jam}(b) and since $V$ is decreasing, $V(\widehat Y^y_t/\sqrt\ell)\le V((y+B_{s_0-t})/\sqrt\ell)$ almost surely, and $B_{s_0-t}$ has the law of $\sigma G$ with $\sigma^2=s_0-t\le S$. For fixed $G$, since $0<V<1$,
\[
 \int_0^\infty V\Bigl(\frac{y+\sigma G}{\sqrt\ell}\Bigr)\dd y\le\sigma G_-+\int_0^\infty V\bigl(u/\sqrt\ell\bigr)\dd u=\sigma G_-+2\phi_0\sqrt\ell .
\]
Moreover $\E G_-=\phi_0$ and $\ell\le s_0\le S$. With $p_0\le e/\sqrt\pi$ and $\alpha\le3$,
\begin{align*}
 \alpha\int_0^\infty p_0(y)\,\E\bigl[1-V(\widehat Y^y_t/\sqrt\ell)\bigr]\dd y&\ge\alpha\Prob(Y_0>0)-\frac{3e}{\sqrt\pi}\,3\phi_0\sqrt S\\
 &\ge\alpha\bigl(1-\Phi(\kappa/\sqrt{q_0})\bigr)-3\sqrt S\,e ,
\end{align*}
because $9\phi_0/\sqrt\pi<3$.

\proofstep{2}{The region $-A\le y\le0$.}
By \Cref{II:cpt:lem-jam}(b) with $s=s_0$, $\widehat Y^y_t\ge\ell\,y/\ell_0+\ell N_t\ge-\sqrt\ell+\ell N_t$. The centered Gaussian variable $N_t$ satisfies $\Prob(N_t\ge0)\ge\frac12$, with equality unless its variance vanishes, which happens at $t=s_0$, where $\Prob(N_t\ge0)=1$. On the event $\{N_t\ge0\}$ we get $\widehat Y^y_t/\sqrt\ell\ge-1$, and hence $1-V(\widehat Y^y_t/\sqrt\ell)\ge1-V(-1)$ because $V$ is decreasing. By \Cref{II:cpt:lem-Y0}, $\Prob(-A\le Y_0\le0)\ge c_pe\min\{A,1/(2e)\}$. Since $\alpha/2\ge1$,
\[
 \alpha\int_{-A}^0p_0(y)\,\E\bigl[1-V(\widehat Y^y_t/\sqrt\ell)\bigr]\dd y\ge c_{\mathcal J}\,e\min\{A,1/(2e)\}.
\]

\proofstep{3}{Conclusion.}
Since $\alpha-(\alpha-1)=1$, we have $\alpha(1-\Phi(\kappa/\sqrt{q_0}))-(\alpha-1)=1-\rho\ge-3e$ by \eqref{II:cpt:eq-rho}. Adding the two regions and subtracting $\alpha-1$ gives the claim.
\end{proof}

\begin{corollary}\label{II:cpt:cor-jam}
Let $S\ge1$, and let $c_{\mathcal J},C_S$ be as in \Cref{II:cpt:lem-J}. Put $e_{\mathrm J}=e_{\mathrm J}(S,\Theta):=\min\{e_{\mathrm I},\frac14,(2S)^{-1/2},c_{\mathcal J}/(4C_S)\}$. For $0<e<e_{\mathrm J}$ and $\theta\in\Theta$, every $\gamma\in\cU$ with $q_0>0$ and $s_0\le S$ satisfies
\begin{equation}\label{II:cpt:eq-jamLB}
 \cP_\kappa(\gamma)\ \ge\ \Pi(\ell_0;q_0)+\frac{c_{\mathcal J}e}4\int_d^{t_1}\frac{1-\zeta(t)}{\ell(t)}\min\Bigl\{\frac{\ell_0}{\sqrt{\ell(t)}},\frac1{2e}\Bigr\}\dd t-C_Se\,\frac{s_0}{2\ell_0}\log\frac{s_0}{t_1},
\end{equation}
where $t_1:=\min\{s_0,(c_{\mathcal J}\ell_0/(2C_S))^2\}$, and the integral is zero if $t_1\le d$.
\end{corollary}

\begin{proof}
The choice of $e_{\mathrm J}$ gives $|\kappa|\le e\le\frac14$, $e^2S\le\frac12$, and $c_{\mathcal J}/(2e)\ge2C_S$, so \Cref{II:cpt:lem-J} applies. We use \eqref{II:cpt:eq-jam}. For $t\in[d,t_1]$ we have $\ell(t)\le t\le t_1$, so $c_{\mathcal J}\ell_0/\sqrt{\ell(t)}\ge2C_S$. Together with $c_{\mathcal J}/(2e)\ge2C_S$, \Cref{II:cpt:lem-J} gives $\mathcal J(t)\ge\frac12c_{\mathcal J}e\min\{\ell_0/\sqrt{\ell(t)},1/(2e)\}$ there. For $t\in[\max\{d,t_1\},s_0]$ we use $\mathcal J(t)\ge-C_Se$, $1-\zeta\le1$, and $\ell(t)\ge\ell_0t/s_0$ from \eqref{II:cpt:eq-concave}; the integral of $s_0/(2\ell_0t)$ over $[\max\{d,t_1\},s_0]$ is at most $\frac{s_0}{2\ell_0}\log\frac{s_0}{t_1}$.
\end{proof}

\section{The mass lower bound}\label{II:cpt:ssec-mass}

We now show that the rescaled mass of a global minimizer of bounded depth cannot be small. The mechanism is visible in \Cref{II:cpt:lem-Pi}(a): the coefficient $c_e(q_0)\approx2\phi_0\theta$ of $1/\ell_0$ is positive, so $c_e(q_0)/\ell_0$ dominates $\log\ell_0$ as $\ell_0\downarrow0$. By \eqref{II:cpt:eq-jamLB}, the jammed levels lower $\cP_\kappa(\gamma)$ below $\Pi(\ell_0;q_0)$ by at most $O(e\log(1/e)/\ell_0)$.

\begin{lemma}\label{II:cpt:lem-allLB}
Let $S\ge1$ and $L\ge1$. There are $C_{\mathrm A},C'_{\mathrm A}<\infty$ and $e_{\mathrm A}>0$, depending only on $S$, $L$, $c_{\mathrm D}$, and $\Theta$, with the following property. Let $0<e<e_{\mathrm A}$ and $\theta\in\Theta$, and let $\gamma\in\cU$ with $q_0>0$ have rescaled data satisfying
\[
 s_0\le S,\qquad \ell_0\le L,\qquad d\ge c_{\mathrm D}e^2 .
\]
Then
\begin{equation}\label{II:cpt:eq-allLB}
 \cP_\kappa(\gamma)\ \ge\ K_e+\frac{2\phi_0\theta-C_{\mathrm A}e\log(1/e)}{\ell_0}+\frac{1+\rho}2\log\ell_0-C'_{\mathrm A} .
\end{equation}
\end{lemma}

\begin{proof}
Let $e_{\mathrm A}:=\min\{e_{\mathrm J}(S,\Theta),e_{\mathrm K}(S),1/\e\}$, so that \eqref{II:cpt:eq-jamLB} and \eqref{II:cpt:eq-coef} apply and $\log(1/e)\ge1$. Drop the nonnegative middle term in \eqref{II:cpt:eq-jamLB}. If $t_1<s_0$, then $t_1=(c_{\mathcal J}\ell_0/(2C_S))^2$, and since $\ell_0\ge d\ge c_{\mathrm D}e^2$ and $s_0\le S$,
\[
 \log\frac{s_0}{t_1}\le\log\frac{4C_S^2S}{c_{\mathcal J}^2c_{\mathrm D}^2e^4}\le C\log(1/e) ;
\]
if $t_1=s_0$, the logarithm vanishes. Hence $\cP_\kappa(\gamma)\ge\Pi(\ell_0;q_0)-Ce\log(1/e)/\ell_0$. Now $q_0=1-e^2s_0\in[1-e^2S,1]\subset[\frac12,1]$, so \Cref{II:cpt:lem-Pi}(a),(b) with $L'=L$ and \eqref{II:cpt:eq-coef} give
\[
 \Pi(\ell_0;q_0)\ge K_e-C'_Se^2\log\frac1e+\frac{2\phi_0\theta-C'_Se}{\ell_0}+\frac{1+\rho}2\log\ell_0-3\log(1+L)-3\sqrt L\,e .
\]
Since $e\le e\log(1/e)$ and $e^2\log(1/e)\le1$, this gives \eqref{II:cpt:eq-allLB} with $C_{\mathrm A}:=C'_S+C$ and $C'_{\mathrm A}:=C'_S+3\log(1+L)+3\sqrt L$.
\end{proof}

\begin{proposition}\label{II:prop:massLB}
Let $S\ge1$. There are $\ellmin=\ellmin(S,\Theta)\in(0,1]$ and $e_{\mathrm M}>0$ such that for $0<e<e_{\mathrm M}$ and $\theta\in\Theta$, every global minimizer $\gamma$ of $\cP_{\kappa_e(\theta)}$ with $s_0\le S$ satisfies $\ell_0\ge\ellmin$.
\end{proposition}

\begin{proof}
Let $e_{\mathrm M}\le\min\{e_{\mathrm I},e_{\mathrm A}\}$ be so small that $C_{\mathrm A}e\log(1/e)\le\phi_0\theta_-$ for $e<e_{\mathrm M}$, where $C_{\mathrm A},C'_{\mathrm A},e_{\mathrm A}$ are given by \Cref{II:cpt:lem-allLB} with the constant $S$ and with $L$ the mass bound of \Cref{II:thm:upper}. Since $q_0>0$ (\Cref{II:prop:kkt}(c)), \ref{II:cpt:in-upper} and \ref{II:cpt:in-gap} show that $\gamma$ satisfies the hypotheses of \Cref{II:cpt:lem-allLB}. Combining \eqref{II:cpt:eq-allLB} with \ref{II:cpt:in-rs},
\[
 \frac{\phi_0\theta_-}{\ell_0}+\frac{1+\rho}2\log\ell_0\le C'_{\mathrm{RS}}+C'_{\mathrm A}=:C''_{\mathrm A} .
\]
Suppose $\ell_0<1$. Since $0<(1+\rho)/2\le2$, the second term is at least $2\log\ell_0$. Let $x_0\in(0,1)$ be such that $2x\log(1/x)\le\phi_0\theta_-/2$ for $0<x\le x_0$. If $\ell_0\le x_0$, then $2\log\ell_0\ge-\phi_0\theta_-/(2\ell_0)$, hence $\phi_0\theta_-/(2\ell_0)\le C''_{\mathrm A}$. Therefore
\[
 \ell_0\ \ge\ \ellmin:=\min\bigl\{x_0,\ \phi_0\theta_-/(2\max\{C''_{\mathrm A},1\}),\ 1\bigr\} .
\]
The constant $\ellmin$ depends only on $S$ and $\Theta$, since $L$ and $c_{\mathrm D}$ depend only on $\Theta$.
\end{proof}

We apply \Cref{II:prop:massLB} with $S=S_*$ from \Cref{II:thm:depth}, which fixes $\ellmin$.

\section{The top-jump bound}\label{II:cpt:ssec-top}

We next bound the top jump of every global minimizer. The argument works in the original variables $(q,x)$ and holds for every $\alpha>0$; only the smallness of $\kappa$ and of the mass $\lambda(0)$ enters. For $\gamma\in\cU$ let $X$ be its Parisi diffusion. We use the scalar functions $\cN$ and $\widetilde B$ of \eqref{II:fun:scalars} and the \emph{breakpoint ratio} $\widetilde x$ of \eqref{II:fun:Sigma}, with a subscript $\gamma$ when the dependence on the order parameter matters:
\begin{equation}\label{II:cpt:eq-xt}
 \widetilde B_\gamma(q)=\E\bigl[v^2(1-v)\bigr](q,X_q)>0,\qquad
 \cN_\gamma(q)=\E\bigl[v_x(q,X_q)^2\bigr],\qquad
 \widetilde x_\gamma(q)=\frac{\lambda(q)\cN_\gamma(q)}{2\,\widetilde B_\gamma(q)} .
\end{equation}
The breakpoint ratio governs the derivative of $S_\gamma(q):=\alpha\E v(q,X_q)^2$, the function $S$ of \eqref{II:fun:scalars}, for which $D'=(S_\gamma-1)/\lambda^2$. By \Cref{II:lem:generator}(c)(iv), $S_\gamma$ has one-sided derivatives at every $q\in[0,1)$,
\begin{equation}\label{II:cpt:eq-Sprime}
 S_\gamma'(q+)=\frac{2\alpha\widetilde B_\gamma(q)}{\lambda(q)}\bigl(\widetilde x_\gamma(q)-\gamma(q)\bigr),\qquad S_\gamma'(q-)=\frac{2\alpha\widetilde B_\gamma(q)}{\lambda(q)}\bigl(\widetilde x_\gamma(q)-\gamma(q-)\bigr),
\end{equation}
and the functions $\widetilde B_\gamma$ and $\widetilde x_\gamma$ are continuous (\Cref{II:lem:generator}(c)). These are the analogues of the one-sided derivatives in \cite[Proposition~3]{AuffingerChenProperties}, which also differ only through the value of the distribution function at $q$ or at $q-$. In the physics literature, $\widetilde x$ is the formula for the order parameter on an interval of the support in the full replica symmetry breaking solution of the perceptron \cite[(36)]{FPSUZ2017}.

The argument of this section follows the strategy of Auffinger and W.-K.\ Chen in the proof of \cite[Theorem~4]{AuffingerChenProperties}. There, continuity of a Parisi measure at the top of its support and these one-sided derivatives identify the mass below the top with a ratio of two expectations, and Jensen's inequality shows that this ratio is not one under a condition on the mixture. The same strategy is used for the Sherrington--Kirkpatrick model at every $\beta>1$ in \cite[Proposition~9.3]{LopattoFRSB}, where the log-concavity of a transformed density and a covariance inequality exclude the corresponding relation. The argument here differs from these works as follows. The functional has a hard wall: at the top of the support the solution is $\log\Phi((x-\kappa)/\sqrt\delta)$, in place of $\log\cosh x$ up to a constant. When the top is isolated in the support, $\gamma(Q-)<1$ is automatic but a bound uniform in the minimizer is not; in this case the gap principle (\Cref{II:lem:gap}) produces a level $x^*$ below the top with $\widetilde x_\gamma(x^*)=\gamma(Q-)$. The conclusion is a bound $\gamma(Q-)\le m_*$, not only an atom at the top, and $m_*$ is uniform: \Cref{II:cpt:prop-topcheb} holds for all order parameters, and $m_*$ does not depend on $e$, $\theta$, or the minimizer. Finally, the monotone weight comes from the tilted-density representation of \Cref{II:lem:tilted}, not from log-concavity; Auffinger and W.-K.\ Chen express the corresponding averages through a Brownian motion and an exponential weight \cite[(18)]{AuffingerChenProperties}. As in \cite[Proposition~9.3]{LopattoFRSB}, the ratio is then bounded by a covariance inequality, here Chebyshev's association inequality combined with the monotonicity of $(V')^2/(V^2(1-V))$ (\Cref{II:appB:lem-mlr}); Auffinger and W.-K.\ Chen use Jensen's inequality at this point.

We first translate the first-order conditions at the top into a statement about $\widetilde x_\gamma$.

\begin{lemma}\label{II:cpt:lem-topKKT}
Let $\gamma$ be a global minimizer of $\cP_\kappa$ with top $Q$ and $\mu_\gamma\ne\delta_Q$.
\begin{enumerate}[label=(\alph*)]
\item If $Q$ is a limit of points of $\supp\mu_\gamma\cap[0,Q)$, then $\gamma(Q-)=\widetilde x_\gamma(Q)$.
\item Otherwise let $p:=\max(\supp\mu_\gamma\cap[0,Q))$. Then $\gamma\equiv m:=\gamma(Q-)$ on $[p,Q)$, $0<m<1$, and there is $x^*\in(p,Q)$ with $\widetilde x_\gamma(x^*)=m$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $t_n\in\supp\mu_\gamma$ with $t_n\uparrow Q$. By \Cref{II:prop:kkt}(c), $D(t_n)=D(Q)=0$, so Rolle's theorem gives $s_n\in(t_n,Q)$ with $D'(s_n)=0$, that is, $S_\gamma(s_n)=1$; by continuity $S_\gamma(Q)=1$. Hence $(S_\gamma(Q)-S_\gamma(s_n))/(Q-s_n)=0$ for all $n$, and since the left derivative $S_\gamma'(Q-)$ exists, it vanishes. By \eqref{II:cpt:eq-Sprime} and $\widetilde B_\gamma(Q)>0$, $\gamma(Q-)=\widetilde x_\gamma(Q)$.
(b) Since $Q$ is isolated from the left in $\supp\mu_\gamma$ and $\mu_\gamma\ne\delta_Q$, the point $p$ exists and $(p,Q)\cap\supp\mu_\gamma=\emptyset$. The gap principle, \Cref{II:lem:gap}(a) with $p'=Q$, gives $\gamma\equiv m=\gamma(p)$ on $[p,Q)$ with $0<m<1$, and a point $x^*\in(p,Q)$ with $\widetilde x_\gamma(x^*)=m$. As $\gamma$ is constant on $[p,Q)$, $m=\gamma(Q-)$.
\end{proof}

The first-order conditions thus force $\gamma(Q-)$ to equal the value of $\widetilde x_\gamma$ at $Q$ or at a point of the last gap. The top-jump bound follows once $\widetilde x_\gamma$ is bounded away from one there. This is the content of the next proposition, which is a statement about \emph{arbitrary} order parameters and is proved in \Cref{II:app:compact}. Let
\begin{equation}\label{II:cpt:eq-xPhi}
 x_\Phi:=\frac{\int_\R\Phi\,(V')^2\dd z}{2\int_\R\Phi\,V^2(1-V)\dd z} .
\end{equation}
By \Cref{II:appB:lem-xPhi}, $x_\Phi<1$.

\begin{proposition}\label{II:cpt:prop-topcheb}
For every $\eps>0$ there is $\bar\eta\in(0,1/4]$ such that the following holds for every $\kappa\in[-\bar\eta,\bar\eta]$ and every $\gamma\in\cU$ with top $Q$.
\begin{enumerate}[label=(\alph*)]
\item If $\delta=1-Q\le\bar\eta$, then $\widetilde x_\gamma(Q)\le x_\Phi+\eps$.
\item If $\gamma\equiv m$ on $[p,Q)$ for some $p<Q$, with $1-\bar\eta\le m<1$ and $\lambda(p)\le\bar\eta$, then $\widetilde x_\gamma(q)\le x_\Phi+\eps$ for every $q\in[p,Q)$.
\end{enumerate}
\end{proposition}

The proof, in \Cref{II:appB:ssec-topcheb}, has three ingredients. First, on a last constant piece of mass $m$ the functions $v$ and $v_x$ depend on $(q,x)$ only through the scale-free variable $z=(x-\kappa)/\sqrt{\lambda(q)}$ and the ratio $\delta/\lambda(q)\in(0,1]$. We prove bounds on them that are uniform in this ratio, including the tails $z\to\pm\infty$ (\Cref{II:appB:prop-vunif}). The left-tail bounds follow by completing the square in a one-dimensional Gaussian convolution and differentiating its rescaled tail integral. Second, by the tilted-density representation of \Cref{II:lem:tilted}, the law of $z$ at level $q$ is a fixed weight multiplied by a nonincreasing function. Third, the ratio $(V')^2/(V^2(1-V))$ is nondecreasing (\Cref{II:appB:lem-mlr}), so Chebyshev's association inequality (\Cref{II:appB:lem-mix}) bounds the weighted average defining $\widetilde x_\gamma$ by its unweighted Gaussian value $x_\Phi$, up to errors that vanish as $(\kappa,\lambda(p),1-m)\to0$.

\begin{theorem}\label{II:thm:topjump}
There are a numerical constant $m_*\in(0,1)$ and $e_{\mathrm T}>0$ depending only on $\Theta$ such that for $0<e<e_{\mathrm T}$ and $\theta\in\Theta$, every global minimizer $\gamma$ of $\cP_{\kappa_e(\theta)}$ satisfies $\gamma(Q-)\le m_*$.
\end{theorem}

\begin{proof}
Apply \Cref{II:cpt:prop-topcheb} with $\eps:=(1-x_\Phi)/4$, which is positive by \Cref{II:appB:lem-xPhi}, obtaining $\bar\eta$, and put
\[
 \eta_0:=\min\{\bar\eta,(1-x_\Phi)/2\},\qquad m_*:=1-\eta_0 .
\]
Then $x_\Phi+\eps<x_\Phi+(1-x_\Phi)/2\le m_*$. Let $e_{\mathrm T}\le e_{\mathrm I}$ be such that $e_{\mathrm T}\le\bar\eta$ and $e_{\mathrm T}^2L\le\bar\eta$. Let $0<e<e_{\mathrm T}$ and $\theta\in\Theta$, and let $\gamma$ be a global minimizer. By \ref{II:cpt:in-upper} and the bound $|\kappa|\le e$ of \Cref{II:cpt:ssec-conv}, $|\kappa|\le e\le\bar\eta$ and, since $\lambda$ is nonincreasing,
\[
 \lambda(q)\le\lambda(0)=e^2\ell_0\le e^2L\le\bar\eta\qquad(q\in[0,1]) .
\]
If $\mu_\gamma=\delta_Q$, then $\gamma(Q-)=0$. Otherwise we use \Cref{II:cpt:lem-topKKT}. In case (a), $\delta=\lambda(Q)\le\bar\eta$, so \Cref{II:cpt:prop-topcheb}(a) gives $\gamma(Q-)=\widetilde x_\gamma(Q)\le x_\Phi+\eps<m_*$. In case (b), suppose that $m=\gamma(Q-)>m_*$. Then $1-\bar\eta\le1-\eta_0<m<1$ and $\lambda(p)\le\bar\eta$, so \Cref{II:cpt:prop-topcheb}(b) at $q=x^*$ gives $m=\widetilde x_\gamma(x^*)\le x_\Phi+\eps<m_*$. This contradicts $m>m_*$. Hence $\gamma(Q-)\le m_*$.
\end{proof}

The theorem is global: it assumes neither closeness of $\gamma$ to a replica-symmetric order parameter nor any bound on $d$. The smallness needed in \Cref{II:cpt:prop-topcheb} comes only from $\lambda(p)\le\lambda(0)=e^2\ell_0\le e^2L$ and $|\kappa|\le e$. The modulus in \Cref{II:cpt:prop-topcheb} is small only when $\kappa$, $\lambda(p)$, and $1-m$ are all small, which is why $m_*$ is chosen through $\bar\eta$ and is not explicit. The bound uses stationarity and fails for arbitrary order parameters: for $\gamma=m\1_{[p,Q)}+\1_{[Q,1]}$ the jump $1-\gamma(Q-)=1-m$ can be arbitrarily small.

\section{The top-gap bound}\label{II:cpt:ssec-gap}

If the top gap $d$ is small and $\gamma(Q-)\le m_*<1$, then just below the wall the profile is jammed: on $(d,2d]$ one has $1-\zeta\ge1-m_*$ and $\ell\le2d$. By \Cref{II:cpt:lem-J} the jamming coefficient there is of order $e\min\{\ell_0/\sqrt d,1/e\}$, which dominates every other term of \eqref{II:cpt:eq-jamLB} once $d$ is small. The competitor is the replica-symmetric order parameter of the same mass.

\begin{proposition}\label{II:cpt:prop-gap}
Let $S\ge1$, $\ellmin\in(0,1]$ and $m_*\in(0,1)$. There are $d_1>0$ and $e_{\mathrm E}>0$, depending only on $S$, $\ellmin$, $m_*$, and $\Theta$, such that the following holds for $0<e<e_{\mathrm E}$ and $\theta\in\Theta$. Let $\gamma\in\cU$ with $q_0>0$ have rescaled data satisfying
\[
 s_0\le S,\qquad \ell_0\ge\ellmin,\qquad \gamma(Q-)=\zeta(d+)\le m_*,\qquad d\le d_1 ,
\]
and let $\gamma^\natural:=\1_{[1-e^2\ell_0,1]}$ be the replica-symmetric order parameter of the same mass. Then $\cP_\kappa(\gamma)>\cP_\kappa(\gamma^\natural)$.
\end{proposition}

\begin{proof}
Let $c_{\mathcal J},C_S$ be as in \Cref{II:cpt:lem-J} and put
\[
\begin{gathered}
 t_{\min}:=\min\bigl\{\ellmin,(c_{\mathcal J}\ellmin/(2C_S))^2\bigr\},\qquad
 C_\sharp:=\frac{3(1+\sqrt S)S}{2\ellmin}+\frac{C_SS}{2\ellmin}\log\frac S{t_{\min}},\\
 \Lambda_\sharp:=\frac{8C_\sharp}{c_{\mathcal J}(1-m_*)\log2},\qquad
 d_1:=\min\Bigl\{\frac{t_{\min}}2,\ \frac{\ellmin^2}{2\Lambda_\sharp^2}\Bigr\},\qquad e_{\mathrm E}:=\min\Bigl\{e_{\mathrm J}(S,\Theta),\ \frac1{2\Lambda_\sharp}\Bigr\}.
\end{gathered}
\]
Let $0<e<e_{\mathrm E}$ and let $\gamma$ be as in the statement. Since $e^2\ell_0\le e^2S\le\frac12$, we have $\gamma^\natural\in\cU$ and $\cP_\kappa(\gamma^\natural)=\Pi(\ell_0;1-e^2\ell_0)$ by \Cref{II:lem:rsvalue}(a). Both $q_0=1-e^2s_0$ and $1-e^2\ell_0$ lie in $[1-e^2S,1]\subset[\frac12,1]$, and they differ by $e^2(s_0-\ell_0)\le e^2S$. Hence \Cref{II:cpt:lem-Pi}(c) and $\ellmin\le\ell_0\le S$ give
\[
 \Pi(\ell_0;q_0)\ge\cP_\kappa(\gamma^\natural)-\frac{3(1+\sqrt S)S}{2\ellmin}\,e .
\]
In \eqref{II:cpt:eq-jamLB}, $\ell_0\ge\ellmin$ and $s_0\ge\ell_0\ge\ellmin$ give $t_1\ge t_{\min}$, so the last term is at least $-e\,C_SS\log(S/t_{\min})/(2\ellmin)$. Moreover $2d\le t_{\min}\le t_1$. On $(d,2d]$ we have $\zeta\le\zeta(d+)\le m_*$ and $\ell(t)\le t\le2d$, so
\[
 \int_d^{t_1}\frac{1-\zeta}{\ell}\min\Bigl\{\frac{\ell_0}{\sqrt\ell},\frac1{2e}\Bigr\}\dd t\ge(1-m_*)\log2\,\min\Bigl\{\frac{\ellmin}{\sqrt{2d}},\frac1{2e}\Bigr\}\ge(1-m_*)\log2\,\Lambda_\sharp ,
\]
by the choices of $d_1$ and $e_{\mathrm E}$. Inserting these bounds into \eqref{II:cpt:eq-jamLB},
\[
 \cP_\kappa(\gamma)-\cP_\kappa(\gamma^\natural)\ge e\Bigl[\frac{c_{\mathcal J}}4(1-m_*)\log2\,\Lambda_\sharp-C_\sharp\Bigr]=e\,C_\sharp>0 .
\]
This proves the proposition.
\end{proof}

The proposition is an inequality for all order parameters, and it is combined with minimality only in the proof of \Cref{II:thm:T1}. It needs no lower bound on $d$ in terms of $e$: when $d\lesssim e^2$ the minimum in the gain is $1/(2e)$, and the gain is of order one. The bounds $\ell_0\ge\ellmin$ and $s_0\le S$ enter only through $t_1\ge t_{\min}$, the Lipschitz bound of \Cref{II:cpt:lem-Pi}(c) and the factor $\ell_0/\sqrt\ell$ in the gain.

\section{Proof that minimizers lie in a compact class}\label{II:cpt:ssec-T1}

\begin{proof}[Proof of \Cref{II:thm:T1}]
We fix the constants in the order \eqref{II:cpt:eq-order}. The window $\Theta$ fixes $\Dtop$, $L$ and $C_0$ (\Cref{II:thm:upper}), $c_{\mathrm D}$ (\Cref{II:thm:gapD}), $C'_{\mathrm{RS}}$ (\Cref{II:lem:rsvalue}(b)), and then $S_*$ (\Cref{II:thm:depth}). Let $\ellmin:=\ellmin(S_*,\Theta)$ and $e_{\mathrm M}$ be given by \Cref{II:prop:massLB} with $S=S_*$, and let $m_*$ and $e_{\mathrm T}$ be given by \Cref{II:thm:topjump}. Let $d_1$ and $e_{\mathrm E}$ be given by \Cref{II:cpt:prop-gap} with $(S,\ellmin,m_*)=(S_*,\ellmin,m_*)$. Put $e_*:=\min\{e_{\mathrm I},e_{\mathrm M},e_{\mathrm T},e_{\mathrm E}\}$.

Let $0<e<e_*$ and $\theta\in\Theta$, and let $\gamma$ be a global minimizer of $\cP_{\kappa_e(\theta)}$. Then $q_0>0$ by \Cref{II:prop:kkt}(c). By \Cref{II:thm:depth}, $s_0\le S_*$. By \Cref{II:prop:massLB}, $\ell_0\ge\ellmin$. By \Cref{II:thm:topjump}, $\gamma(Q-)\le m_*$. Suppose that $d\le d_1$. Then $\gamma$ satisfies all hypotheses of \Cref{II:cpt:prop-gap}, so $\cP_\kappa(\gamma^\natural)<\cP_\kappa(\gamma)=\cP_*(\kappa)$, which contradicts the definition of $\cP_*(\kappa)$. Hence $d>d_1$, and the rescaled profile of $\gamma$ lies in $\cK(d_1,S_*)$. Each constant depends only on the constants preceding it in \eqref{II:cpt:eq-order}, and none depends on $e$, $\theta$, or the minimizer. This proves the theorem.
\end{proof}

\chapter{The flat limit}\label{II:sec:flat}

\Cref{II:sec:depth,II:sec:compact} show that, for $\alpha=2+e$ with $e$ small and
$\theta\in\Theta$, the rescaled profile of every global minimizer lies in a
fixed compact class $\cK(d_1,S_*)$ (\Cref{II:thm:T1}). This chapter converts that
compactness into closeness to the replica-symmetric crossing order parameter
$\gamma_{\mathrm d}=\1_{[\qd,1]}$. This is Step~4 of \Cref{II:sec:intro-ideas}.

\Cref{II:flat:ss-def} defines the flat functional $F_t=A+tI$ (\Cref{II:def:flat}).
In \Cref{II:flat:ss-exp} we expand $\cP_\kappa(\gamma)$ to order $e$, uniformly on
compact classes (\Cref{II:thm:compactexp}). \Cref{II:flat:ss-inverse,II:flat:ss-mono,II:flat:ss-conv}
pass to the inverse profile $T=\ell^{-1}$ and prove that $I$ is convex along
every segment from the replica-symmetric profile to a normalized step profile.
\Cref{II:flat:ss-fs} computes the first variation of $F_{\td}$ at $\1_{[0,1]}$, and
\Cref{II:flat:ss-uniq} combines the two into the cubic modulus of
\Cref{II:thm:flatuniq}, for every $t\ge\td=1/(4c_0)$. In \Cref{II:flat:ss-conv-cross}
the expansion and the modulus give a stability estimate
(\Cref{II:flat:cor-nearmin}), uniform in $\theta$ near $\thd$, from which
\Cref{II:sec:frsb} starts.

Throughout this chapter, $\alpha=2+e$, $\Theta$ is a compact window as in
\Cref{II:rs:rem-Theta}, with endpoints $\theta_-\le\theta_+$, and
$\kappa=\kappa_e(\theta)=\kRS(2+e)-e^2\theta$ with $\theta\in\Theta$. We use the
rescaled variables of \Cref{II:def:rescaled}, and we write $L_e=\log(1/e)$.
Constants $c,C$ depend only on $\Theta$ and on the parameters named in each
statement. The longer proofs are in \Cref{II:app:flat}.

\section{Compact classes and the flat functional}\label{II:flat:ss-def}

A \emph{profile} is a nonincreasing function $\zeta\colon[0,\infty)\to[0,1]$.
Profiles that agree almost everywhere are identified, and we use the distance
of $L^1(0,\infty)$. The class $\cK(d_1,S)$, $0<d_1\le S$, defined before
\Cref{II:thm:T1}, consists of the profiles that equal one almost everywhere on $[0,d_1]$ and
vanish almost everywhere on $(S,\infty)$; rescaled profiles $\zeta_\gamma$ are extended by zero
to $(e^{-2},\infty)$. For a profile $\zeta$ we write $d$ for the largest $s$ with
$\zeta=1$ almost everywhere on $[0,s]$ and $s_0$ for the smallest $s$ with $\zeta=0$ almost everywhere on
$(s,\infty)$. For $\zeta=\zeta_\gamma$ these are the top gap and the depth of
\Cref{II:def:rescaled}, and $\zeta\in\cK(d_1,S)$ means $d\ge d_1$ and $s_0\le S$. The
class $\cK(d_1,S)$ is compact in $L^1$.
For $\zeta\in\cK(d_1,S)$ we write $\ell(s)=\int_0^s\zeta$ and call
$\ell_0=\int_0^\infty\zeta$ its \emph{mass}. Then
\begin{equation}\label{II:flat:eq-ellbounds}
\min\{s,d_1\}\le\ell(s)\le\min\{s,\ell_0\},\qquad d_1\le\ell_0\le S .
\end{equation}
The \emph{normalized class} is $\cK^1(d_1,S)=\{\zeta\in\cK(d_1,S):\ell_0=1\}$. It
is closed in $\cK(d_1,S)$, hence compact. The \emph{normalization} of
$\zeta\in\cK(d_1,S)$ is $\widetilde\zeta(s)=\zeta(\ell_0s)$, and
$\widetilde\zeta\in\cK^1(d_1/\ell_0,S/\ell_0)$. A \emph{step profile} is a profile
that takes finitely many values.

Step profiles are dense in every class, in a form that preserves the class and
the mass. This is the cell-average construction of \Cref{II:lem:nonstep}, which
involves only the profile. Let $\zeta\in\cK(d_1,S)$, fix $e>0$ with $e^2S<1$, and let $\gamma\in\cU$
be the right-continuous function with $\gamma(q)=\zeta((1-q)/e^2)$ for $q\ge1-e^2S$
and $\gamma=0$ below. Then $\zeta_\gamma=\zeta$, the bottom of
the support of $\mu_\gamma$ is $1-e^2s_0>0$, and $\gamma$ has rescaled top gap $d$
and depth $s_0$. Apply \Cref{II:lem:nonstep}(a),(b) with the finite set $\{d,s_0\}$. The rescaled
profiles $\zeta_n$ of the step profiles $\gamma_n$ do not depend on $e$; they are
nonincreasing step functions, equal to one on $[0,d]$ and to zero on
$(s_0,\infty)$, and they preserve the mass. Thus
\begin{equation}\label{II:flat:eq-steps}
\zeta_n\in\cK(d,s_0)\subset\cK(d_1,S),\qquad \int_0^\infty\zeta_n=\int_0^\infty\zeta,\qquad
\zeta_n\to\zeta\ \text{ in }L^1 .
\end{equation}
In particular $\zeta_n\in\cK^1(d_1,S)$ if $\zeta\in\cK^1(d_1,S)$. We call $(\zeta_n)$ the
\emph{step approximations} of $\zeta$.

For $\zeta\in\cK(d_1,S)$, let $U=U_\zeta$ be the solution on $(0,S]\times\R$ of
\begin{equation}\label{II:flat:eq-pde}
U_s=\tfrac12\bigl(U_{yy}+\zeta\,U_y^2\bigr)\quad(d_1<s\le S),\qquad
U(s,y)=\log\Phi\bigl(y/\sqrt s\bigr)\quad(0<s\le d_1).
\end{equation}
By the dilation of \Cref{II:appC:lem-dilation}, \eqref{II:flat:eq-pde} is the
finite-cutoff Parisi equation of an order parameter in $\cU_r$, $r=1-d_1/S$, at
margin zero, written in rescaled variables. This defines $U_\zeta$ for every
$\zeta\in\cK(d_1,S)$ (by the Cole--Hopf recursion for step profiles, and as a
limit in general), and \Cref{II:lem:regularity,II:lem:generator,II:lem:sandwich} apply
to it with constants that depend only on $(d_1,S)$. If $\zeta=\zeta_\gamma$ for
some $\gamma\in\cU$ and $e^2S<1$, then
$U_\zeta(s,y)=u_\gamma(1-e^2s,\kappa+ey)$ on $[d_1,S]\times\R$; so $U_\zeta$ is the
rescaled solution $U$ of \Cref{II:def:rescaled}, and it depends neither on $e$ nor
on $\kappa$. As in \Cref{II:def:rescaled} we write
\[
v=-\ell\,U_{yy}\in(0,1),\qquad \Psi=\ell\,U_y+y>0 .
\]

The flat functional renormalizes $U(S,\cdot)$ by its behavior as
$y\to-\infty$. By \Cref{II:flat:lem-tails} below this behavior is
$-y^2/(2\ell_0)-\log|y|+\omega(S)$, where, for $s\ge d_1$,
\begin{equation}\label{II:flat:eq-Gamma}
\Gamma(s)=\tfrac12\log d_1+\tfrac12\int_{d_1}^s\frac{\dd t}{\ell(t)},\qquad
\omega(s)=\log\ell(s)-\Gamma(s)-\log\sqrt{2\pi} .
\end{equation}
Since $\ell(t)=t$ on $[d_1,d]$, $\Gamma(s)$ agrees with $\frac12\log d+\frac12\int_d^s\dd t/\ell(t)$, the
function $\Gamma$ of \Cref{II:def:rescaled}.

\begin{definition}\label{II:def:flat}
Let $\zeta\in\cK(d_1,S)$. Put
\begin{align*}
W_\zeta(y)&=U_\zeta(S,y)+\frac{y_-^2}{2\ell_0}-\omega(S)\1_{\{y\le0\}}
            +\log|y|\,\1_{\{y\le-1\}},\\
\widetilde A(\zeta)&=\frac18\Bigl[\int_{d_1}^S\Bigl(\frac1{\ell_0}-\frac1{\ell(s)}\Bigr)\dd s
      +\frac{d_1}{\ell_0}-\log d_1\Bigr],\qquad
\cP^{(1)}(\zeta)=\widetilde A(\zeta)+2\phi_0\int_\R W_\zeta(y)\dd y .
\end{align*}
For a normalized profile $\zeta\in\cK^1(d_1,S)$ we write $A(\zeta)=\widetilde A(\zeta)$,
$I(\zeta)=\int_\R W_\zeta\dd y-1$ and, for $t\in\R$,
\[
F_t(\zeta)=A(\zeta)+t\,I(\zeta).
\]
We call $F_t$ the \emph{flat functional}. Its \emph{crossing parameter} is
$\td=1/(4c_0)$, where $c_0=\int_\R V(1-V)$.
\end{definition}

\Cref{II:flat:lem-tails} shows that $W_\zeta\in L^1(\R)$, and
\Cref{II:flat:cor-welldef} shows that $\cP^{(1)}(\zeta)$ does not depend on the pair
$(d_1,S)$ used to compute it. The two terms have different roles. The term
$\widetilde A$ collects the order-$e$ part of the entropy and of the bottom
Gaussian term. On normalized profiles it is maximized by $\1_{[0,1]}$
(\Cref{II:flat:cor-Amax}), so it favors replica symmetry breaking. The term
$\int W_\zeta$ is the order-$e$ part of the energy $\alpha\E U(s_0,Y_0)$. On
bounded sets the law of the bottom position $Y_0$, multiplied by $\alpha$, has
density $2e\phi_0(1+o(1))$ by \Cref{II:lem:valueformula}, which is why Lebesgue
measure appears.

\section{The compact-class expansion}\label{II:flat:ss-exp}

Let $K_e=\log e-\alpha\E[\log|Y^*|;\,Y^*\le-1]-\alpha\Phi(\kappa)\log\sqrt{2\pi}$,
with $Y^*=(G-\kappa)/e$, be the profile-independent constant of
\Cref{II:prop:decomp}. For $l>0$ put
\begin{equation}\label{II:flat:eq-Ke}
\Psi_\theta(l)=\frac{2\phi_0\theta}{l}+\log l,\qquad
g_\theta(l)=\Bigl(\phi_0-\frac1{8\phi_0}\Bigr)\frac\theta l+\frac14\log l .
\end{equation}
The scalar function $\Psi_\theta$ of the mass always carries the subscript
$\theta$; it is unrelated to the spatial function $\Psi(s,y)=\ell U_y+y$.

The following uniform description of $U_\zeta$ as $y\to\pm\infty$ is the
analytic input of the expansion. Parts (a) and (d) are the asymptotics of
\Cref{II:lem:regularity} read through the dilation; parts (b) and (c) come from
Feynman--Kac representations along the rescaled diffusion and a transport
estimate for it. The proof is in \Cref{II:appC:ss-tails}.

\begin{lemma}\label{II:flat:lem-tails}
Fix $0<d_1\le S$. There are $C,y_*<\infty$, depending only on $(d_1,S)$, such
that for every $\zeta\in\cK(d_1,S)$ and every $s\in[d_1,S]$ the following hold.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $|\Psi(s,y)-\ell(s)/|y||\le C|y|^{-3}$ for $y\le-y_*$.
\item $0\le1-v(s,y)\le C(1+y^2)^{-1}$ for $y\le0$, and
  $0\le v(s,y)\le C\e^{-y^2/C}$ for $y\ge0$.
\item $|v_y(s,y)|+|v_{yy}(s,y)|\le C(1+|y|)^{-3}$ for $y\le0$, and
  $|v_y(s,y)|+|v_{yy}(s,y)|\le C\e^{-y^2/C}$ for $y\ge0$.
\item $|W_\zeta(y)|\le C(1+y^2)^{-1}$ for all $y\in\R$; in particular
  $W_\zeta\in L^1(\R)$.
\end{enumerate}
Moreover $\zeta\mapsto W_\zeta$ is continuous from $(\cK(d_1,S),L^1)$ to
$L^1(\R)$, and $\widetilde A$ is Lipschitz on $(\cK(d_1,S),L^1)$.
\end{lemma}

\begin{theorem}\label{II:thm:compactexp}
Fix $0<d_1\le S$. There are $C,e_{\mathrm x}>0$ such that for $0<e<e_{\mathrm x}$,
$\theta\in\Theta$, and every $\gamma\in\cU$ whose rescaled profile
$\zeta=\zeta_\gamma$ lies in $\cK(d_1,S)$,
\begin{equation}\label{II:flat:eq-compactexp}
\Bigl|\cP_{\kappa_e(\theta)}(\gamma)-K_e-\Psi_\theta(\ell_0)
      -e\bigl\{g_\theta(\ell_0)+\cP^{(1)}(\zeta)\bigr\}\Bigr|
\le Ce^2L_e ,
\end{equation}
where $\ell_0=\lambda_\gamma(0)/e^2$ is the mass. The function $\cP^{(1)}$ is
continuous on $(\cK(d_1,S),L^1)$, and for every $\zeta\in\cK(d_1,S)$
\begin{equation}\label{II:flat:eq-scaling}
\cP^{(1)}(\zeta)=F_{2\phi_0\sqrt{\ell_0}}(\widetilde\zeta)-\tfrac18\log\ell_0+2\phi_0 .
\end{equation}
\end{theorem}

The proof is in \Cref{II:appC:ss-exp}. It applies the exact decomposition of
\Cref{II:prop:decomp} at the declared level $q_1=1-e^2S$, which may lie below the
bottom of the support, and expands the scalar coefficients with
\Cref{II:lem:level0}. The only term that is not explicit is $\alpha\E W_\zeta(Y_1)$,
where $Y_1=(B_{q_1}-\kappa)/e$; it equals $2e\phi_0\int W_\zeta+O(e^2L_e)$ because of the
uniform majorant of \Cref{II:flat:lem-tails}(d). The constants depend on $\Theta$ only
through $\theta_\pm$.

\begin{corollary}\label{II:flat:cor-welldef}
$\cP^{(1)}(\zeta)$ does not depend on the choice of $(d_1,S)$ with
$\zeta\in\cK(d_1,S)$.
\end{corollary}

\begin{proof}
Let $\zeta\in\cK(d_1,S)\cap\cK(d_1',S')$. Then $\zeta\in\cK(d_1'',S'')$ with
$d_1''=\min\{d_1,d_1'\}$ and $S''=\max\{S,S'\}$. Fix $\theta\in\Theta$. For $e<(S'')^{-1/2}$ let
$\gamma\in\cU$ be the right-continuous function with $\gamma(q)=\zeta((1-q)/e^2)$
for $q\ge1-e^2S''$ and $\gamma=0$ below, so that $\zeta_\gamma=\zeta$. Apply
\Cref{II:thm:compactexp} to $\gamma$ with the pairs $(d_1,S)$ and $(d_1'',S'')$. Both
expansions have the same left side and the same terms $K_e$, $\Psi_\theta(\ell_0)$,
and $g_\theta(\ell_0)$. Subtracting, dividing by $e$, and letting $e\to0$ shows
that the two values of $\cP^{(1)}(\zeta)$ coincide. The same argument compares
$(d_1',S')$ with $(d_1'',S'')$.
\end{proof}

The expansion identifies the minimization problem in two layers. The
order-one term $\Psi_\theta(\ell_0)$ has a unique nondegenerate minimum at
\begin{equation}\label{II:flat:eq-ellstar}
\ell^*=2\phi_0\theta,\qquad \Psi_\theta(l)-\Psi_\theta(\ell^*)
=\frac{\ell^*}{l}-1-\log\frac{\ell^*}{l}\ \ge0 ,
\end{equation}
so it fixes the mass. At order $e$ the profile is selected by $\cP^{(1)}$, that
is, by the flat functional of the normalized profile at $t=2\phi_0\sqrt{\ell_0}$.
At the crossing margin $\kd$, the parameter $\theta=(\kRS-\kd)/e^2$ tends to
$\thd=(2\pi)^{3/2}/(128c_0^2)=1/(128c_0^2\phi_0^3)$ as $e\to0$
(\Cref{II:prop:crossing}(iii)). At $\theta=\thd$ the optimal mass is
$\ell^*=d_0:=2\phi_0\thd=1/(64c_0^2\phi_0^2)$, and, as in \Cref{II:prop:crossing}(iv),
\begin{equation}\label{II:flat:eq-td}
2\phi_0\sqrt{2\phi_0\thd}=\frac{2\phi_0}{8c_0\phi_0}=\frac1{4c_0}=\td .
\end{equation}

\section{The inverse parametrization}\label{II:flat:ss-inverse}

For normalized profiles we change the independent variable from the depth $s$
to the mass $l=\ell(s)\in[0,1]$. This makes the entropy term affine.

Let $\zeta\in\cK^1(d_1,S)$ and let $s_0=\inf\{s:\ell(s)=1\}\le S$ be the bottom of
its support. Since $\zeta$ is nonincreasing and $\ell(s)<1=\ell(s_0)$ for $s<s_0$,
$\zeta>0$ on $[0,s_0)$, so $\ell$ is strictly increasing on $[0,s_0]$. Let
$T\colon[0,1]\to[0,s_0]$ be its inverse. Then $T(l)=l$ on $[0,d_1]$, $T(1)=s_0$,
and $T'(l)=1/\zeta(T(l))\ge1$ for almost every $l$. Since $\zeta$ is nonincreasing,
$\ell$ is concave, so its increasing inverse $T$ is convex. The inverse $T$ is
continuous on $[0,1]$. Convexity together with continuity at both endpoints
implies that $T$ is absolutely continuous on $[0,1]$.
Conversely, every continuous convex $T$ on $[0,1]$ with $T(0)=0$,
$T'=1$ on $[0,d_1]$ and $T(1)<\infty$
is the inverse of a unique $\zeta\in\cK^1(d_1,T(1))$, namely the derivative of
$T^{-1}$ extended by zero. Normalized step profiles correspond to piecewise
linear $T$. Bounded support is used here: a normalized profile with unbounded
support has $T(1)=\infty$. We write $\sigma=T'$, a nondecreasing function. In
the variable $l$, $\sigma$ plays the role of a diffusivity. The
replica-symmetric profile $\1_{[0,1]}$ corresponds to $T=\mathrm{id}$ and
$\sigma\equiv1$.

Neither $A$ nor $I$ depends on the pair $(d_1,S)$ with $\zeta\in\cK^1(d_1,S)$.
Indeed, $\ell(s)=s$ on $[d_1,d]$ and
$\ell=\ell_0$ on $[s_0,S]$, so
\[
8\widetilde A(\zeta)=\int_d^{s_0}\Bigl(\frac1{\ell_0}-\frac1{\ell(s)}\Bigr)\dd s+\frac d{\ell_0}-\log d ,
\]
which involves neither $d_1$ nor $S$; and $2\phi_0(I+1)=\cP^{(1)}-\widetilde A$ does not
depend on them by \Cref{II:flat:cor-welldef}. We therefore compute $A$ and $I$ with
the cutoff $S=s_0=T(1)$ whenever we work in the variable $l$.

\begin{proposition}\label{II:flat:prop-inverse}
Let $\zeta\in\cK^1(d_1,S)$, with inverse profile $T$ and $\sigma=T'$. Then
\begin{equation}\label{II:flat:eq-Aaffine}
8A(\zeta)=1-\int_0^1(\sigma(l)-1)\frac{1-l}{l}\dd l,\qquad
\Gamma(s_0)=\frac12\int_0^1\frac{\sigma(l)-1}{l}\dd l .
\end{equation}
Moreover, $\mathcal U(l,y)=U_\zeta(T(l),y)$ satisfies $\mathcal U(l,y)=\log\Phi(y/\sqrt l)$
for $l\le d_1$, $\mathcal U(1,\cdot)=U_\zeta(s_0,\cdot)$, and, for almost every
$l\in(d_1,1)$,
\begin{equation}\label{II:flat:eq-lpde}
\mathcal U_l=\tfrac12\mathcal U_y^2+\tfrac{\sigma(l)}2\,\mathcal U_{yy} .
\end{equation}
\end{proposition}

\begin{proof}
Substitute $s=T(l)$, $\dd s=\sigma\dd l$, and $\ell(T(l))=l$. Since
$(1-1/l)\sigma=-(\sigma-1)(1-l)/l+(1-1/l)$,
\[
\int_{d_1}^{s_0}\Bigl(1-\frac1{\ell(s)}\Bigr)\dd s
=\int_{d_1}^1\Bigl(1-\frac1l\Bigr)\sigma\dd l
=-\int_{d_1}^1(\sigma-1)\frac{1-l}{l}\dd l+1-d_1+\log d_1 .
\]
Adding $d_1-\log d_1$ and using $\sigma=1$ on $[0,d_1]$ gives the formula for
$8A$. Similarly,
$\Gamma(s_0)=\frac12\log d_1+\frac12\int_{d_1}^1\sigma\dd l/l=\frac12\int_{d_1}^1(\sigma-1)\dd l/l$.
Finally, $\mathcal U_l=\sigma\,U_s$ and $\sigma\,\zeta(T(l))=1$ give
\eqref{II:flat:eq-lpde}.
\end{proof}

From now on, in the variable $l$, we write $U(l,y)$ for $\mathcal U(l,y)$. Since
$\ell_0=1$, we have $\omega(s_0)=-\Gamma(s_0)-\log\sqrt{2\pi}$, and
\begin{equation}\label{II:flat:eq-Il}
\begin{split}
I(\zeta)&=\int_\R\Bigl[U(1,y)+\frac{y_-^2}2+\bigl(\Gamma_\sigma+\log\sqrt{2\pi}\bigr)\1_{\{y\le0\}}
+\log|y|\,\1_{\{y\le-1\}}\Bigr]\dd y-1,\\
\Gamma_\sigma&=\frac12\int_0^1\frac{\sigma-1}{l}\dd l .
\end{split}
\end{equation}
Only $U(1,\cdot)$ depends nonlinearly on $\sigma$; the counterterms are affine in
$\sigma$.

\begin{corollary}\label{II:flat:cor-Amax}
For every normalized profile $\zeta$ with bounded support and $\zeta=1$ near $0$,
$A(\zeta)\le1/8$, with equality if and only if $\zeta=\1_{[0,1]}$.
\end{corollary}

\begin{proof}
In \eqref{II:flat:eq-Aaffine}, $\sigma-1\ge0$ and $(1-l)/l>0$ on $(0,1)$. The integral
vanishes if and only if $\sigma=1$ almost everywhere, that is, $T=\mathrm{id}$.
\end{proof}

\Cref{II:flat:cor-Amax} explains why the flat problem is not trivial: moving away
from $\1_{[0,1]}$ always decreases $A$, and the question is whether $tI$
increases enough to compensate. For $t$ near $0$ it does not.

\section{Monotonicity of the flat density}\label{II:flat:ss-mono}

We now fix a normalized step profile, that is, a piecewise linear convex $T$.
Its breakpoints $d_1\le l_0<l_1<\dots<l_n=1$ define \emph{blocks}
$(l_{j-1},l_j]$, on which $\sigma=\sigma_j$ is constant, and $\sigma=1$ on
$(0,l_0]$. The statements of this section hold for every positive step
function $\sigma$ of this form, not only for $\sigma\ge1$ nondecreasing, and we
state them in that generality because the proofs use only $\sigma>0$.

On a block, $F:=\e^{U/\sigma_j}$ solves the heat equation $F_l=\frac{\sigma_j}2F_{yy}$,
by \eqref{II:flat:eq-lpde}. Hence, with $P_\tau f(y)=\E f(y+\sqrt\tau\,G)$,
\begin{equation}\label{II:flat:eq-colehopf}
U(l,\cdot)=\sigma_j\log P_{\sigma_j(l-l_{j-1})}\bigl[\e^{U(l_{j-1},\cdot)/\sigma_j}\bigr],
\qquad l\in(l_{j-1},l_j].
\end{equation}
We take \eqref{II:flat:eq-colehopf}, with $U(l,y)=\log\Phi(y/\sqrt l)$ for $l\le l_0$,
as the definition of $U$ for a general positive step function $\sigma$. Write
$b=U_y$ and $c=-U_{yy}$, and let
\[
\mathcal G=b\,\partial_y+\frac\sigma2\,\partial_{yy}
\]
be the operator that appears in the linearization of \eqref{II:flat:eq-lpde}.

The following signs are the rescaled counterparts of \Cref{II:lem:regularity}(c);
for $\sigma$ that comes from a profile, the upper bound $c\le1/l$ is the rescaled
form of the bound $c<1/\lambda$ there. What the lemma adds is that the signs,
including $c\le1/l$, hold for every positive step function $\sigma$. The bound
$c\le1/l$ controls the flat density below. For the Sherrington--Kirkpatrick
datum $\log\cosh$, the analogous bounds on the first two derivatives are \cite[Proposition~2]{AuffingerChenProperties},
\cite[Proposition~2]{AuffingerChen2015Uniqueness}, and
\cite[Lemma~16]{JagannathTobasco2016}, and the sign of the third derivative on
the positive half-line is \cite[(7.6)]{LopattoFRSB}.

\begin{lemma}\label{II:flat:lem-signs}
Let $\sigma>0$ be a step function on a grid of $[l_0,1]$ with $\sigma=1$ on
$(0,l_0]$, and let $U$ be defined by \eqref{II:flat:eq-colehopf}. For every
$l\in(0,1]$, $U(l,\cdot)\le0$ is smooth, $b>0$, and
\[
0<c(l,y)\le1/l,\qquad c_y(l,y)\le0 .
\]
\end{lemma}

\begin{proof}
For $l\le l_0$ we have $U=\log\Phi(y/\sqrt l)$, so $b=R(y/\sqrt l)/\sqrt l>0$,
$c=V(y/\sqrt l)/l\in(0,1/l)$ and $c_y=V'(y/\sqrt l)\,l^{-3/2}<0$ by
\Cref{II:fun:gauss}(a). We argue by induction over the blocks. Let
$l\in(l_{j-1},l_j]$, $\sigma=\sigma_j$, $\tau=\sigma(l-l_{j-1})$, and
$f=\e^{U(l_{j-1},\cdot)/\sigma}$.

We verify the four claims in turn.

\proofstep{1}{$U\le0$ and $b>0$.} The function $f$ takes values in $(0,1]$ and is
strictly increasing, and $P_\tau$ preserves both properties.

\proofstep{2}{$c\ge0$.} The function $f$ is log-concave because $U(l_{j-1},\cdot)$ is
concave. The Gaussian convolution $P_\tau f$ is a marginal of the log-concave
function $(w,y)\mapsto f(w)\phi_\tau(y-w)$, where $\phi_\tau$ is the $N(0,\tau)$
density, and the marginal of a log-concave function is log-concave by
Pr\'ekopa's theorem \cite[Theorem~6]{Prekopa1973}.

\proofstep{3}{$c\le1/l$.} By induction, $-(\log f)''=c(l_{j-1},\cdot)/\sigma\le K_0:=1/(\sigma l_{j-1})$,
so $f(w)=\e^{-K_0w^2/2}g(w)$ with $g$ log-convex. Completing the square,
\[
P_\tau f(y)=\frac{\e^{-K_0y^2/(2(1+K_0\tau))}}{\sqrt{1+K_0\tau}}\;
\E\,g\Bigl(\frac{y}{1+K_0\tau}+\sqrt{\frac{\tau}{1+K_0\tau}}\,G\Bigr).
\]
A mixture of log-convex functions is log-convex, so the expectation is
log-convex in $y$. Hence $-(\log P_\tau f)''\le K_0/(1+K_0\tau)=1/(\sigma l)$, that
is, $c\le1/l$.

\proofstep{4}{$c>0$ and $c_y\le0$.} Differentiating \eqref{II:flat:eq-lpde} twice and three
times in $y$ gives, on each block,
\[
c_l=\mathcal Gc-c\cdot c,\qquad g_l=\mathcal Gg-3c\,g\quad(g=c_y),
\]
and $c,g$ are continuous in $l$ across the breakpoints. The potentials $c$ and
$3c$ are nonnegative and bounded by $3/l_0$, the drift $b$ is Lipschitz in $y$
(because $|b_y|=c\le1/l_0$), and $c,g$ have polynomial growth. Let $Y$ solve
\[
Y_\lambda=y+\int_\lambda^lb(\lambda',Y_{\lambda'})\dd\lambda'+\int_\lambda^l\sqrt{\sigma(\lambda')}\,\dd\overline B_{\lambda'}\qquad(l_0\le\lambda\le l),
\]
where $\overline B$ is a Brownian motion in the reversed time $l-\lambda$. This is the
diffusion with generator $\mathcal G$ run from $(l,y)$ downward in $l$, and it is
well posed because $b$ is Lipschitz in $y$. By the Feynman--Kac formula along $Y$
(see \cite{KaratzasShreve1991}),
\[
c(l,y)=\E\Bigl[c(l_0,Y_{l_0})\,\e^{-\int_{l_0}^lc(\lambda,Y_\lambda)\dd\lambda}\Bigr]>0,\qquad
g(l,y)=\E\Bigl[g(l_0,Y_{l_0})\,\e^{-\int_{l_0}^l3c(\lambda,Y_\lambda)\dd\lambda}\Bigr]\le0,
\]
because $c(l_0,\cdot)>0$ and $g(l_0,\cdot)<0$.
\end{proof}

The diffusion in the Feynman--Kac formula is the rescaled Parisi diffusion of
\Cref{II:def:rescaled}, written in the variable $l$ (see \eqref{II:appC:eq-Y}). Started
at the initial level $l=1$ (the bottom of the support), it defines the density
that governs the second variation.

\begin{definition}\label{II:flat:def-density}
Let $\sigma$ be as in \Cref{II:flat:lem-signs}. For $y\in\R$ let
$(Y^y_l)_{0<l\le1}$ solve, downward in $l$,
\[
Y^y_1=y,\qquad Y^y_l=y+\int_l^1b(\lambda,Y^y_\lambda)\dd\lambda+\int_l^1\sqrt{\sigma(\lambda)}\,\dd\overline B_\lambda ,
\]
where $\overline B$ is a Brownian motion in the reversed time $1-l$. The
\emph{flat density} $p_l$ is the density of the measure
$E\mapsto\int_\R\Prob(Y^y_l\in E)\dd y$.
\end{definition}

For each Brownian path, $y\mapsto Y^y_l$ is an increasing $C^1$ bijection of $\R$,
because $b$ is smooth and Lipschitz in $y$; differentiating the equation gives
the Jacobian $\partial_yY^y_l=\exp(-\int_l^1c(\lambda,Y^y_\lambda)\dd\lambda)$,
which lies in $[l,1]$ by \Cref{II:flat:lem-signs}. The image of Lebesgue measure
under such a map has density $1/\partial_yY_l^y$ at the point $Y^y_l$, which lies
in $[1,1/l]$. Averaging over the Brownian path, $p_l$ exists and
\begin{equation}\label{II:flat:eq-pbound}
1\le p_l\le1/l,\qquad p_1\equiv1 .
\end{equation}
When $\sigma$ comes from a profile, $p_l$ plays the role of the law of the rescaled
Parisi diffusion at the level $l$, with Lebesgue measure at $l=1$ in place of the
law of the bottom position $Y_0$ (see the end of \Cref{II:flat:ss-def}).

On a block, the diffusion is the Doob transform, by the space-time harmonic
function $F=\e^{U/\sigma_j}$, of a Brownian motion with variance rate $\sigma_j$
(see \cite{Doob1957,RevuzYor1999}).
Its transition density from level $l_j$ to level $l\in[l_{j-1},l_j]$ is
$\phi_\Delta(x-y)F(l,x)/F(l_j,y)$, where $\Delta=\sigma_j(l_j-l)$ and $\phi_\Delta$ is
the $N(0,\Delta)$ density. Integrating
against $p_{l_j}$,
\begin{equation}\label{II:flat:eq-doob}
p_l(x)=F(l,x)\int_\R\phi_\Delta(x-y)\,\frac{p_{l_j}(y)}{F(l_j,y)}\dd y,
\qquad F(l_j,\cdot)=P_\Delta F(l,\cdot).
\end{equation}
The integral converges: $p_{l_j}\le1/l_j$; by concavity and $c\le1/l_j$,
$U(l_j,y)\ge U(l_j,0)+b(l_j,0)y-y^2/(2l_j)$, so
$1/F(l_j,y)\le\exp((y^2/(2l_j)+C(1+|y|))/\sigma_j)$; and $\Delta<\sigma_jl_j$.

For the Sherrington--Kirkpatrick model, monotonicity and log-concavity properties of
a density of the Parisi diffusion were proved in \cite[Proposition~7.1]{LopattoFRSB},
for the product of the density with an exponential of the solution of the Parisi
equation, by following the heat evolution between successive atoms. The next
proposition is proved in the same block-by-block way. Here the initial law is
Lebesgue measure, the monotone quantity is the density itself, and $\sigma$ is an
arbitrary positive step function.

\begin{proposition}\label{II:flat:prop-mono}
Let $\sigma>0$ be a step function on a grid of $[l_0,1]$ with $\sigma=1$ on
$(0,l_0]$. For every $l\in[l_0,1]$ the function $y\mapsto p_l(y)$ is
nonincreasing. In particular $y\mapsto p_l(y)c(l,y)$ is nonincreasing.
\end{proposition}

\begin{proof}
We argue by induction from the initial level $l=1$ downward. At $l=1$, $p_1\equiv1$.
Suppose that $p_{l_j}$ is nonincreasing, and let $l\in[l_{j-1},l_j)$. Write
$\sigma=\sigma_j$, $\Delta=\sigma(l_j-l)$, and $f_\lambda=U(\lambda,\cdot)/\sigma=\log F(\lambda,\cdot)$.
By \Cref{II:flat:lem-signs}, at every level $\lambda$ the function $f_\lambda'=b/\sigma$
is positive, decreasing ($f_\lambda''=-c/\sigma<0$), and convex
($f_\lambda'''=-c_y/\sigma\ge0$).

Fix $y$ and let $\mathbb Q_y(\dd x)\propto\phi_\Delta(x-y)\,p_{l_j}(x)F(l_j,x)^{-1}\dd x$.
Differentiating \eqref{II:flat:eq-doob} and integrating by parts in $x$ (the
boundary terms vanish by the bounds after \eqref{II:flat:eq-doob}),
\[
(\log p_l)'(y)=f_l'(y)+\E_{\mathbb Q_y}\Bigl[\frac{X-y}\Delta\Bigr]
=f_l'(y)+\E_{\mathbb Q_y}\bigl[(\log p_{l_j})'(X)-f'_{l_j}(X)\bigr].
\]
Put $\bar r=\E_{\mathbb Q_y}f_{l_j}'(X)$. Since $(\log p_{l_j})'\le0$, the two
expressions for the same expectation give
\begin{equation}\label{II:flat:eq-mono1}
(\log p_l)'(y)\le f'_l(y)-\bar r,\qquad \E_{\mathbb Q_y}X\le y-\Delta\bar r .
\end{equation}

\proofstep{1}{A lower bound for $\bar r$.} By Jensen's inequality ($f'_{l_j}$ is
convex), then monotonicity ($f'_{l_j}$ is decreasing), and \eqref{II:flat:eq-mono1},
\[
\bar r\ge f'_{l_j}\bigl(\E_{\mathbb Q_y}X\bigr)\ge f'_{l_j}(y-\Delta\bar r).
\]

\proofstep{2}{A fixed point.} The function $\mathcal R(r)=f'_{l_j}(y-\Delta r)-r$ is
continuous, and by $c\le1/l_j$,
\[
\mathcal R'(r)=\frac\Delta\sigma\,c(l_j,y-\Delta r)-1=(l_j-l)\,c(l_j,y-\Delta r)-1\le\frac{l_j-l}{l_j}-1=-\frac l{l_j}<0 .
\]
Hence $\mathcal R$ has a unique zero $r^*$. Step~1 says $\mathcal R(\bar r)\le0$, so
$\bar r\ge r^*$. Let $x^*=y-\Delta r^*$. Then $r^*=f'_{l_j}(x^*)$ and
$y=x^*+\Delta f'_{l_j}(x^*)$.

\proofstep{3}{Tweedie's formula.} Since $F(l_j,\cdot)=P_\Delta F(l,\cdot)$, the
probability measure $\pi(\dd w)\propto F(l,w)\,\phi_\Delta(w-x^*)\dd w$ satisfies
\begin{align*}
\E_\pi W&=x^*+\Delta\,(\log F(l_j,\cdot))'(x^*)=x^*+\Delta f'_{l_j}(x^*)=y,
\\
f'_{l_j}(x^*)&=\frac{(P_\Delta F(l,\cdot))'(x^*)}{P_\Delta F(l,\cdot)(x^*)}=\E_\pi f_l'(W).
\end{align*}
By Jensen's inequality ($f_l'$ is convex), $r^*=\E_\pi f_l'(W)\ge f'_l(\E_\pi W)=f_l'(y)$.
The formula for $\E_\pi W$ is Tweedie's formula \cite{Robbins1956,Efron2011}.

Combining the three steps with \eqref{II:flat:eq-mono1},
$(\log p_l)'(y)\le f'_l(y)-\bar r\le f'_l(y)-r^*\le0$. The flat density is
continuous in $l$ at the breakpoints (at $l=l_j$, \eqref{II:flat:eq-doob} returns
$p_{l_j}$), so the induction proceeds block by block. Since $p_l$ and $c$ are
positive and nonincreasing, so is $p_lc$.
\end{proof}

\section{Convexity along ordered rays}\label{II:flat:ss-conv}

Let $T_0,T_1$ be the inverse profiles of two normalized step profiles, on a
common grid with $\sigma=1$ on $(0,l_0]$, such that $K:=T_1-T_0\ge0$ on $[0,1]$.
For $\vartheta\in[0,1]$ put $T_\vartheta=T_0+\vartheta K$, so that
$\sigma_\vartheta=T_\vartheta'=\sigma_0+\vartheta\dot\sigma$ with $\dot\sigma=K'$, and let
$U^\vartheta$ be the corresponding solution and $I(\vartheta)=I(\zeta_\vartheta)$.
The main example is the ray from replica symmetry: $T_0=\mathrm{id}$ and $T_1=T$
the inverse of an arbitrary normalized step profile, for which
$K=T-\mathrm{id}\ge0$ because $T'\ge1$. For $\vartheta\in[0,1]$, $T_\vartheta$ is again
convex with $T_\vartheta'\ge1$, $T_\vartheta'=1$ on $[0,l_0]$ and
$T_\vartheta(1)\le\max\{T_0(1),T_1(1)\}$, so every $\zeta_\vartheta$ lies in the fixed
class $\cK^1(l_0,\max\{T_0(1),T_1(1)\})$.

Write $\dot U=\partial_\vartheta U^\vartheta$ and $\ddot U=\partial_\vartheta^2U^\vartheta$.
Differentiating \eqref{II:flat:eq-lpde} in $\vartheta$, and using that $\sigma_\vartheta$ is
affine in $\vartheta$,
\begin{equation}\label{II:flat:eq-var}
\dot U_l=\mathcal G\dot U-\tfrac{\dot\sigma}2\,c,\qquad
\ddot U_l=\mathcal G\ddot U+\dot U_y^2+\dot\sigma\,\dot U_{yy},\qquad
\dot U=\ddot U=0\ \text{ for } l\le l_0 .
\end{equation}
The function that makes the second variation transparent is
\begin{equation}\label{II:flat:eq-Z}
\mathcal Z=\dot U+\tfrac K2\,c,\qquad\text{which solves}\qquad
\mathcal Z_l=\mathcal G\mathcal Z-\tfrac K2\,c^2,\quad \mathcal Z=0 \ (l\le l_0).
\end{equation}
Indeed, $c_l=\mathcal Gc-c^2$ (proof of \Cref{II:flat:lem-signs}), $K'=\dot\sigma$, and $K$
depends on $l$ only, so $\mathcal G(Kc)=K\mathcal Gc$.

\begin{proposition}\label{II:flat:prop-zform}
In the setting above, $\vartheta\mapsto I(\vartheta)$ is of class $C^2$ on $[0,1]$
and
\begin{equation}\label{II:flat:eq-zform}
I''(\vartheta)=\int_{l_0}^1\!\!\int_\R\Bigl[p_l\,\mathcal Z_y^2-2K\,(p_lc)_y\,\mathcal Z_y
+\frac{K^2}2\,p_l\,c_y^2\Bigr]\dd y\,\dd l ,
\end{equation}
where $p$, $c$, and $\mathcal Z$ are computed at $\sigma_\vartheta$.
\end{proposition}

The proof, in \Cref{II:appC:ss-zform}, starts from
$I''=\iint p\,(\dot U_y^2+\dot\sigma\dot U_{yy})$ and substitutes $\dot U=\mathcal Z-Kc/2$.
All terms that involve derivatives in $l$ combine into
$(\partial_l-\mathcal G)(K\mathcal Z_{yy}-K^2c_{yy}/4)$, whose integral against $p$
vanishes; one integration by parts in $y$ then gives \eqref{II:flat:eq-zform}.

\begin{corollary}\label{II:flat:cor-rayconv}
In the setting of \Cref{II:flat:prop-zform},
\[
I''(\vartheta)\ge\frac12\int_{l_0}^1K(l)^2\int_\R p_l\,c_y^2\,\dd y\,\dd l\ \ge0 .
\]
Consequently, for every $t\ge0$, $\vartheta\mapsto F_t(\zeta_\vartheta)$ is convex on
$[0,1]$.
\end{corollary}

\begin{proof}
We show that each term in \eqref{II:flat:eq-zform} is nonnegative. By
\eqref{II:flat:eq-Z} and the Feynman--Kac formula along the diffusion of
\Cref{II:flat:def-density},
\[
\mathcal Z(l,y)=-\frac12\,\E\int_{l_0}^lK(\lambda)\,c(\lambda,Y_\lambda)^2\dd\lambda,
\]
where $Y$ starts at $(l,y)$ and runs downward in $l$. By \Cref{II:flat:lem-signs},
$c^2$ is nonincreasing in $y$, and the flow $y\mapsto Y_\lambda$ is increasing;
since $K\ge0$, $\mathcal Z$ is nondecreasing in $y$, so $\mathcal Z_y\ge0$. By
\Cref{II:flat:prop-mono}, $(p_lc)_y\le0$. Hence $-2K(p_lc)_y\mathcal Z_y\ge0$, and the
other two terms are nonnegative. The functional $A$ is affine in $T$ by
\Cref{II:flat:prop-inverse}, so $F_t=A+tI$ is convex along the segment for
$t\ge0$.
\end{proof}

Only the ordering $K\ge0$ enters the proof. For directions $K$ of both signs
the middle term of \eqref{II:flat:eq-zform} has no sign, and we do not know whether
$I$ is convex along such segments; the ordered rays from the replica-symmetric
profile suffice for \Cref{II:thm:flatuniq}. \Cref{II:flat:lem-signs,II:flat:prop-mono}
hold for every positive step function $\sigma$, while the proof of
\Cref{II:flat:prop-zform} uses the tail estimates of \Cref{II:flat:lem-tails}, which
are proved for profiles.

This convexity differs from the classical convexity of Parisi functionals: of the
Crisanti--Sommers functional for spherical models \cite{Talagrand2006Spherical},
and of the Parisi functional for Ising spins
\cite[Theorem~2]{AuffingerChen2015Uniqueness} (see \Cref{II:sec:intro}). Those results concern linear interpolation of distribution
functions, and the proofs for Ising spins use the convexity of the terminal
datum $\log\cosh$ in the spatial variable. The terminal datum $\log\Phi$ of
\eqref{II:eq:intro-pde} is concave (see the opening of \Cref{II:sec:functional}),
so these arguments do not apply to $\cP_\kappa$. \Cref{II:flat:cor-rayconv} concerns only the flat functional, interpolates
linearly in the inverse profile $T$ rather than in the profile, and is proved only
along ordered segments.

\section{The first variation at the replica-symmetric profile}\label{II:flat:ss-fs}

By \Cref{II:flat:cor-rayconv}, $F_{\td}(\zeta)-F_{\td}(\1_{[0,1]})$ is bounded below by
the one-sided derivative of $F_{\td}$ at $T=\mathrm{id}$ in the direction
$K=T-\mathrm{id}$. We now compute this derivative and show that it is positive,
with cubic contact at the edge of the admissible cone.

At $T=\mathrm{id}$ the solution is $U(l,y)=\log\Phi(y/\sqrt l)$, and the diffusion
of \Cref{II:flat:def-density} is the Doob transform of Brownian motion by
$\Phi(\cdot/\sqrt l)$. In the variables
\[
Z=Y_l/\sqrt l,\qquad \varsigma=\log(1/l),
\]
It\^o's formula gives the time-homogeneous diffusion
\begin{equation}\label{II:flat:eq-topdiff}
\dd Z=\bigl(R(Z)+\tfrac Z2\bigr)\dd\varsigma+\dd B_\varsigma,\qquad
\mathcal G_{\mathrm{top}}=\tfrac12\partial_{zz}+\bigl(R(z)+\tfrac z2\bigr)\partial_z .
\end{equation}
It describes the normalized position of the Parisi
diffusion above the atom of a replica-symmetric order parameter, which is why it
reappears in \Cref{II:sec:frsb}; its transition kernel is computed in
\Cref{II:appD:lem-kernel}. We write
$Z^z$ for the solution started at $Z_0=z$. For $0<\rho<1$ define
\begin{equation}\label{II:flat:eq-calI}
\mathcal Q(\rho)=\int_\R\Bigl[V(z)^2-\E\,V\bigl(Z^z_{\log(1/\rho)}\bigr)^2\Bigr]\dd z .
\end{equation}
This is the decrease of $\int V^2$ when Lebesgue measure is transported by the
diffusion \eqref{II:flat:eq-topdiff} for the time $\log(1/\rho)$. The integrand is
integrable by the Dynkin calculation in the proof below, although $V^2$ itself
is not integrable.

\begin{proposition}\label{II:flat:prop-fs}
Let $T$ be the inverse profile of a normalized step profile, let $K=T-\mathrm{id}$,
and let $\zeta_\vartheta$ be the normalized profile with inverse profile
$\mathrm{id}+\vartheta K$. The function $\dot\sigma=K'=\sigma-1$ is a nonnegative
nondecreasing step function that vanishes on $[0,l_0]$, and
\begin{equation}\label{II:flat:eq-firstvar}
\frac{\dd}{\dd\vartheta}F_{\td}(\zeta_\vartheta)\Big|_{\vartheta=0}
=\int_{(0,1]}\mathcal E(r)\,\dd\dot\sigma(r),\qquad
\mathcal E(r)=\frac1{8c_0}\int_r^1\mathcal Q(\rho)\,\frac{\rho-r}{\rho^2}\,\dd\rho ,
\end{equation}
where $\dd\dot\sigma$ is the Stieltjes measure of $\dot\sigma$. Moreover $\mathcal Q>0$ on
$(0,1)$, and with $c_{\mathrm{FS}}=1/96$,
\begin{equation}\label{II:flat:eq-FS}
\mathcal E(r)\ge c_{\mathrm{FS}}(1-r)^3\qquad(0<r<1).
\end{equation}
\end{proposition}

\begin{proof}
We divide the proof into three steps. First, we write the derivative as an
integral of $\dot\sigma$ against the defect of a transported Lebesgue measure.
Second, a Dynkin calculation expresses that defect through $\mathcal Q$. Third, a
comparison with an Ornstein--Uhlenbeck process bounds $\mathcal Q$ from below.

\proofstep{1}{The first variation.}
By \Cref{II:appC:lem-derivs} at $\vartheta=0$ and \eqref{II:flat:eq-Il},
$I'(0)=\int_\R[\dot U(1,y)+\dot\Gamma\1_{\{y\le0\}}]\dd y$ with
$\dot\Gamma=\frac12\int_0^1\dot\sigma(l)\dd l/l$ and
$\dot U(1,y)=-\frac12\E\int_0^1\dot\sigma(l)\,c(l,Y^y_l)\dd l$. At $T=\mathrm{id}$,
$c(l,y)=V(y/\sqrt l)/l$ and $Y^y_l/\sqrt l=Z^y_{\varsigma_l}$ with
$\varsigma_l=\log(1/l)$. Hence
\[
\dot U(1,y)+\dot\Gamma\1_{\{y\le0\}}
=\frac12\int_0^1\frac{\dot\sigma(l)}l\Bigl[\1_{\{y\le0\}}-\E V\bigl(Z^y_{\varsigma_l}\bigr)\Bigr]\dd l .
\]
For fixed $y$ the integrand has a constant sign ($0<V<1$), and the left side is
bounded by $C(1+y^2)^{-1}$ by \Cref{II:appC:lem-derivs}(a). Tonelli's theorem on
$\{y\le0\}$ and on $\{y>0\}$ therefore allows us to integrate first in $y$.
Since $\int_\R(\1_{\{y\le0\}}-V)=0$ by \Cref{II:fun:gauss}(f),
\[
I'(0)=\frac12\int_0^1\frac{\dot\sigma(l)}l\,M(l)\dd l,\qquad
M(l):=\int_\R\Bigl[V(y)-\E V\bigl(Z^y_{\varsigma_l}\bigr)\Bigr]\dd y .
\]
By \eqref{II:flat:eq-Aaffine}, $A(\zeta_\vartheta)=\frac18-\frac\vartheta8\int_0^1\dot\sigma(l)(1-l)l^{-1}\dd l$.
Since $\td/2=1/(8c_0)$,
\begin{equation}\label{II:flat:eq-e}
\frac{\dd}{\dd\vartheta}F_{\td}(\zeta_\vartheta)\Big|_{\vartheta=0}=\int_0^1\dot\sigma(l)\,\mathfrak e(l)\dd l,\qquad
\mathfrak e(l)=\frac{M(l)-c_0(1-l)}{8c_0\,l}.
\end{equation}

\proofstep{2}{A Dynkin calculation for the transported Lebesgue measure.}
The drift $R(z)+z/2$ of \eqref{II:flat:eq-topdiff} has derivative $\frac12-V\in(-\frac12,\frac12)$,
so the flow $z\mapsto Z^z_\varsigma$ is an increasing $C^1$ bijection with Jacobian in
$[\e^{-\varsigma/2},\e^{\varsigma/2}]$. Let $\nu_\varsigma$ be the density of the image of
Lebesgue measure under this flow; then $\nu_\varsigma\le\e^{\varsigma/2}$. Using the
identity \eqref{II:fun:Vpp} for $V''$,
\begin{equation}\label{II:flat:eq-AV}
\begin{split}
\mathcal G_{\mathrm{top}}V&=-V(1-V),\qquad \mathcal G_{\mathrm{top}}(V^2)=k_1:=V'^2-2V^2(1-V),\\
\mathcal G_{\mathrm{top}}\bigl(V(1-V)\bigr)&=-V(1-V)-k_1 .
\end{split}
\end{equation}
All three right sides are bounded and integrable by \Cref{II:appC:lem-gauss}(a).
For $f\in\{V,V^2,V(1-V)\}$, Dynkin's formula for each starting point, and
Fubini's theorem (justified by $\nu_\varsigma\le\e^{\varsigma/2}$ and
$\mathcal G_{\mathrm{top}}f\in L^1$), give
\[
\int_\R\bigl[\E f(Z^z_\varsigma)-f(z)\bigr]\dd z=\int_0^\varsigma\!\!\int_\R\nu_u\,\mathcal G_{\mathrm{top}}f\,\dd z\,\dd u .
\]
Put $\mathfrak j(u)=\int\nu_uV(1-V)$ and $\mathfrak k(u)=\int\nu_uk_1$, which are bounded on
bounded intervals. With $f=V$, $f=V^2$, and $f=V(1-V)$ this gives
\[
M(l)=\int_0^{\varsigma_l}\mathfrak j(u)\dd u,\qquad
\mathcal Q(\rho)=-\int_0^{\varsigma_\rho}\mathfrak k(u)\dd u,\qquad
\mathfrak j(u)=c_0-\int_0^u\bigl(\mathfrak j+\mathfrak k\bigr).
\]
The last identity is the integral form of $\mathfrak j'=-\mathfrak j-\mathfrak k$,
$\mathfrak j(0)=c_0$, so
$\mathfrak j(u)=c_0\e^{-u}-\int_0^u\e^{u'-u}\mathfrak k(u')\dd u'$. Integrating over $[0,\varsigma_l]$
and applying Fubini's theorem twice (with $\e^{-\varsigma_l}=l$),
\[
M(l)-c_0(1-l)=-\int_0^{\varsigma_l}\mathfrak k(u')\bigl(1-l\,\e^{u'}\bigr)\dd u'
=l\int_l^1\mathcal Q(\rho)\rho^{-2}\dd\rho .
\]
The second equality follows by inserting the formula for $\mathcal Q$, since
$u'\le\varsigma_\rho$ if and only if $\rho\le\e^{-u'}$, and
$l\int_l^{\e^{-u'}}\rho^{-2}\dd\rho=1-l\,\e^{u'}$. Hence
$\mathfrak e(l)=(8c_0)^{-1}\int_l^1\mathcal Q(\rho)\rho^{-2}\dd\rho$. Since
$\dot\sigma(l)=\int_{(0,l]}\dd\dot\sigma(r)$, Fubini's theorem turns \eqref{II:flat:eq-e}
into \eqref{II:flat:eq-firstvar} with
$\mathcal E(r)=\int_r^1\mathfrak e(l)\dd l=(8c_0)^{-1}\int_r^1\mathcal Q(\rho)(\rho-r)\rho^{-2}\dd\rho$.

\proofstep{3}{One comparison gives positivity and the cubic bound.}
Couple \eqref{II:flat:eq-topdiff}, started at $z$, with the Ornstein--Uhlenbeck
process $\dd X=-\frac12X\dd\varsigma+\dd B_\varsigma$, $X_0=z$, driven by the same
Brownian motion. The difference $\Xi=Z-X$ satisfies
$\Xi'=R(Z)+\frac12Z+\frac12X=\Rbar(Z)-\frac12\Xi$ and $\Xi_0=0$, so
\[
\Xi_\varsigma=\int_0^\varsigma\e^{-(\varsigma-u)/2}\,\Rbar(Z_u)\dd u>0,
\]
because $\Rbar>0$ (\Cref{II:fun:gauss}(a)). Thus $Z_\varsigma\ge X_\varsigma$, and
$X_\varsigma\sim N(\sqrt\rho\,z,1-\rho)$ with $\rho=\e^{-\varsigma}$. This is a
pathwise comparison of the type of \cite{IkedaWatanabe1977}, made explicit here
by the linear equation for $\Xi$. Since $V^2$ is
decreasing, with $P_v$ the convolution with the $N(0,v)$ density,
\[
\E\,V(Z^z_\varsigma)^2\le P_{1-\rho}(V^2)(\sqrt\rho\,z).
\]
This comparison can be integrated despite the nonzero left limit of $V^2$. Put
$f=V^2-\1_{\{z<0\}}$. By \Cref{II:fun:gauss}(f), $f\in L^1$ and
$\int f=-c_0$. The function $\1_{\{z<0\}}-P_{1-\rho}\1_{\{\cdot<0\}}(\sqrt\rho\,z)
=\1_{\{z<0\}}-\Phi(-az)$, $a=\sqrt{\rho/(1-\rho)}$, is integrable with integral
$\int_{-\infty}^0\Phi(az)\dd z-\int_0^\infty\Phi(-az)\dd z=0$. The substitution
$w=\sqrt\rho\,z+\sqrt{1-\rho}\,g$ shows $\int P_{1-\rho}f(\sqrt\rho\,z)\dd z=\rho^{-1/2}\int f$.
Hence
\[
\int_\R\Bigl[V(z)^2-P_{1-\rho}(V^2)(\sqrt\rho\,z)\Bigr]\dd z
=\bigl(1-\rho^{-1/2}\bigr)\int_\R f
=c_0\bigl(\rho^{-1/2}-1\bigr).
\]
The integrand of \eqref{II:flat:eq-calI} is integrable by Step~2 and pointwise at
least the integrand on the left. Since
$\rho^{-1/2}-1\ge1-\sqrt\rho=(1-\rho)/(1+\sqrt\rho)\ge(1-\rho)/2$,
\begin{equation}\label{II:flat:eq-ougain}
\mathcal Q(\rho)\ge c_0\bigl(\rho^{-1/2}-1\bigr)\ge\tfrac{c_0}{2}(1-\rho)>0\qquad(0<\rho<1).
\end{equation}
With the formula for $\mathfrak e$ from Step~2 and $\rho^{-2}\ge1$,
\[
\mathfrak e(l)\ge\frac1{16}\int_l^1(1-\rho)\dd\rho=\frac{(1-l)^2}{32},\qquad
\mathcal E(r)=\int_r^1\mathfrak e(l)\dd l\ge\frac{(1-r)^3}{96}.
\]
This proves \eqref{II:flat:eq-FS}.
\end{proof}

The number $\mathcal E(r)$ is the derivative of $F_{\td}$ in the one-step direction
$K=(l-r)_+$. Its positivity for every $r$ is the flat counterpart of the
statement that the obstacle potential of the replica-symmetric crossing
order parameter is strictly increasing above its atom (\Cref{II:frsb:prop-rsobstacle}).
The contact at $r=1$ is cubic because at $t=\td$ the term of order $1-l$ in
$\mathfrak e(l)$ cancels, which is the flat analogue of the vanishing of the
replicon eigenvalue at $\kd$. More precisely,
$\mathfrak k$ is continuous at $0$ with $\mathfrak k(0)=\int k_1=A_V-2B_V$, where
$A_V=\int V'^2$ and $B_V=\int V^2(1-V)$: for $f\in C_c^2$, Dynkin's formula gives
$|\int\nu_uf-\int f|\le u\,\e^{u/2}\|\mathcal G_{\mathrm{top}}f\|_{L^1}$, and $k_1\in L^1$ is approximated
by such $f$ while $\nu_u\le\e^{u/2}$. With $x_{\mathrm f}=A_V/(2B_V)$ the flat breakpoint
of \Cref{II:frsb:def-curv}, this gives $\mathcal Q(\rho)=2B_V(1-x_{\mathrm f})(1-\rho)+o(1-\rho)$ and
\[
\mathcal E(r)=\frac{B_V(1-x_{\mathrm f})}{24\,c_0}\,(1-r)^3+o\bigl((1-r)^3\bigr)\qquad(r\uparrow1).
\]
We do not use this expansion. The same computation at a general parameter $t$
shows that $\td$ is sharp. By Step~1, the derivative of $F_t(\zeta_\vartheta)$ at
$\vartheta=0$ in the direction $K=(l-r)_+$ equals
$\int_r^1[tM(l)-\frac14(1-l)]\,(2l)^{-1}\dd l$, and $M(l)=c_0(1-l)+O((1-l)^2)$ by Step~2
(because $|\mathfrak k|\le\e^{1/2}\|k_1\|_{L^1}$ on $[0,1]$). For $t<\td$ this derivative
is negative for $r$ close to one, so $\1_{[0,1]}$ is not a minimizer of $F_t$.
This is the flat counterpart of the instability of the replica-symmetric
order parameter beyond $\kd$ (\Cref{II:prop:crossing}(ii)).

\section{Uniqueness of the flat minimizer}\label{II:flat:ss-uniq}

We now combine the ray convexity with the first variation. The cubic contact
of \eqref{II:flat:eq-FS} becomes a cubic $L^1$ modulus.

\begin{theorem}\label{II:thm:flatuniq}
Let $\zeta$ be a normalized profile with bounded support and $\zeta=1$ on a
neighborhood of $0$, that is, $\zeta\in\bigcup_{0<d_1\le S}\cK^1(d_1,S)$. Then
\begin{equation}\label{II:flat:eq-cubicmod}
F_{\td}(\zeta)-F_{\td}(\1_{[0,1]})\ge
\frac{9}{1024}\,\bigl\|\zeta-\1_{[0,1]}\bigr\|_{L^1(0,\infty)}^3 .
\end{equation}
Moreover $I(\zeta)\ge I(\1_{[0,1]})$, and for every $t\ge\td$,
\begin{equation}\label{II:flat:eq-tmod}
F_t(\zeta)-F_t(\1_{[0,1]})\ge\frac{9c_0\,t}{256}\,\bigl\|\zeta-\1_{[0,1]}\bigr\|_{L^1(0,\infty)}^3 .
\end{equation}
In particular, for every $t\ge\td$, $\1_{[0,1]}$ is the unique minimizer of $F_t$
on this class.
\end{theorem}

\begin{proof}
We divide the proof into three steps.

\proofstep{1}{Reduction to the first variation for step profiles.}
Let $\zeta$ be a normalized step profile, with inverse profile $T$, and let
$K=T-\mathrm{id}$ and $\dot\sigma=T'-1$. By \Cref{II:flat:cor-rayconv} with $t=\td>0$,
$\vartheta\mapsto F_{\td}(\zeta_\vartheta)$ is convex on $[0,1]$, where $\zeta_\vartheta$ has
inverse profile $\mathrm{id}+\vartheta K$; it is differentiable by
\Cref{II:flat:prop-zform}. By \Cref{II:flat:prop-fs},
\[
F_{\td}(\zeta)-F_{\td}(\1_{[0,1]})\ge\frac{\dd}{\dd\vartheta}F_{\td}(\zeta_\vartheta)\Big|_{\vartheta=0}
\ge\frac1{96}\int_{(0,1]}(1-r)^3\dd\dot\sigma(r).
\]

\proofstep{2}{Comparison with the $L^1$ distance.}
Let $l_*=\ell(1)\in(0,1]$, so that $T(l_*)=1$. Since
$\int\zeta=1=\int\1_{[0,1]}$,
\[
\tfrac12\bigl\|\zeta-\1_{[0,1]}\bigr\|_{L^1}=\int_0^1(1-\zeta)=1-l_* .
\]
From $T(l)=l+\int_0^l\dot\sigma$ and $T(l_*)=1$,
$1-l_*=\int_0^{l_*}\dot\sigma(u)\dd u=\int_{(0,1]}(l_*-r)_+\dd\dot\sigma(r)$. For $r\le l_*$ put
$a=1-l_*$ and $b=l_*-r$. Then
$(1-r)^3=(a+b)^3\ge\frac{27}4a^2b$, because
$(a+b)^3-\frac{27}4a^2b=(b-\frac a2)^2(b+4a)\ge0$. Therefore
\[
\int_{(0,1]}(1-r)^3\dd\dot\sigma(r)\ge\frac{27}4(1-l_*)^2\int_{(0,1]}(l_*-r)_+\dd\dot\sigma(r)
=\frac{27}4(1-l_*)^3=\frac{27}{32}\bigl\|\zeta-\1_{[0,1]}\bigr\|_{L^1}^3 .
\]
With Step~1 and $\frac{27}{32}\cdot\frac1{96}=\frac9{1024}$, this proves
\eqref{II:flat:eq-cubicmod} for step profiles.

\proofstep{3}{General profiles and the parameters $t\ge\td$.}
Let $\zeta\in\cK^1(d_1,S)$. By \eqref{II:flat:eq-ellbounds}, $d_1\le1\le S$, so
$\1_{[0,1]}\in\cK^1(d_1,S)$. Let $\zeta_n\in\cK^1(d_1,S)$ be the step approximations
\eqref{II:flat:eq-steps} of $\zeta$. By \Cref{II:flat:lem-tails}, $A$ and $\zeta\mapsto\int W_\zeta$
are continuous on $\cK^1(d_1,S)$, hence so is $F_{\td}$. Both sides of
\eqref{II:flat:eq-cubicmod} are continuous in $L^1$, so the inequality passes to
the limit along $\zeta_n\to\zeta$. Next,
$\td\,(I(\zeta)-I(\1_{[0,1]}))=F_{\td}(\zeta)-F_{\td}(\1_{[0,1]})+A(\1_{[0,1]})-A(\zeta)$, and
$A(\zeta)\le A(\1_{[0,1]})$ by \Cref{II:flat:cor-Amax}; hence
$I(\zeta)-I(\1_{[0,1]})\ge\frac9{1024\,\td}\|\zeta-\1_{[0,1]}\|_{L^1}^3\ge0$. For $t\ge\td$,
\[
F_t(\zeta)-F_t(\1_{[0,1]})=F_{\td}(\zeta)-F_{\td}(\1_{[0,1]})+(t-\td)\bigl(I(\zeta)-I(\1_{[0,1]})\bigr)
\ge\frac9{1024}\,\frac t{\td}\,\bigl\|\zeta-\1_{[0,1]}\bigr\|_{L^1}^3 ,
\]
which is \eqref{II:flat:eq-tmod} because $t/\td=4c_0t$.
\end{proof}

The constant in \eqref{II:flat:eq-cubicmod} is $\frac{27}{32}c_{\mathrm{FS}}$. The factor
$\frac{27}{32}$ comes from Step~2 and cannot be improved there: for the
one-step directions $\dot\sigma=2\cdot\1_{(r,1]}$ one has $l_*-r=\frac12(1-l_*)$, and the
two sides of the inequality in Step~2 are equal. Without the elementary
inequality $(a+b)^3\ge\frac{27}4a^2b$, the same argument gives the constant
$\frac18c_{\mathrm{FS}}=\frac1{768}$. The theorem is a statement about one explicit
variational problem, in which neither $e$ nor $\theta$ appears; its link with the functional
$\cP_\kappa$ at finite $e$ is \Cref{II:thm:compactexp}.

\section{Stability at the crossing}\label{II:flat:ss-conv-cross}

From now on we assume, as announced in \Cref{II:rs:rem-Theta}, that $\thd$ lies in
the interior of $\Theta$. Put $\theta_e=(\kRS-\kd)/e^2$, so that $\kappa_e(\theta_e)=\kd$. By
\Cref{II:prop:crossing}(iii), $\theta_e\to\thd$; hence
$\theta_e\in\Theta$ for small $e$, and \Cref{II:prop:crossing}(iv) applies at
$\theta=\theta_e$, where $q^*(\kd)=\qd$. Together,
\begin{equation}\label{II:flat:eq-crossing}
\begin{split}
\theta_e&=\frac{\kRS-\kd}{e^2}=\thd+O(eL_e),\\
d_{\mathrm d}&=\frac{1-\qd}{e^2}=2\phi_0\theta_e+O(e)\longrightarrow
d_0=2\phi_0\thd=\frac1{64c_0^2\phi_0^2}.
\end{split}
\end{equation}
The following estimate controls the mass and the shape of a profile at once.
It is uniform in $\theta$ near $\thd$, which is what the uniform window of
\Cref{II:sec:frsb} needs, and at $\theta=\theta_e$ it gives the convergence of
minimizers at the crossing.

\begin{proposition}\label{II:flat:cor-nearmin}
Fix $0<m<d_0<M<\infty$ and put $\Theta(m,M)=\{\theta\in\Theta:m\le2\phi_0\theta\le M\}$.
There are $C,e_0>0$, depending only on $(m,M)$ and $\Theta$, such that the
following holds for $0<e<e_0$, $\theta\in\Theta(m,M)$ and $\varepsilon\ge0$. Let
$\gamma^*_\theta=\1_{[1-2\phi_0\theta e^2,1]}$ be the replica-symmetric order parameter
of rescaled mass $2\phi_0\theta$. If $\gamma\in\cU$ has $\zeta_\gamma\in\cK(m,M)$ and
\[
\cP_{\kappa_e(\theta)}(\gamma)\le\cP_{\kappa_e(\theta)}(\gamma^*_\theta)+\varepsilon ,
\]
then
\begin{equation}\label{II:flat:eq-stability}
\bigl(\ell_0(\gamma)-2\phi_0\theta\bigr)^2
 +e\bigl\|\widetilde\zeta_\gamma-\1_{[0,1]}\bigr\|_{L^1}^3
 \le C\bigl(e^2L_e+e(\thd-\theta)_++\varepsilon\bigr).
\end{equation}
In particular the left side is at most $C(e^2L_e+e|\theta-\thd|+\varepsilon)$, and
every global minimizer $\gamma$ of $\cP_{\kappa_e(\theta)}$ with $\zeta_\gamma\in\cK(m,M)$
satisfies \eqref{II:flat:eq-stability} with $\varepsilon=0$.
\end{proposition}

\begin{proof}
We divide the proof into five steps.

\proofstep{1}{Constants.} Let $C_{\mathrm x},e_{\mathrm x}$ be the constants of
\Cref{II:thm:compactexp} for the class $\cK(m,M)$, let
$C_I=\sup\{|I(\zeta)|:\zeta\in\cK^1(m/M,M/m)\}$, which is finite by the continuity
of $I$ on this compact class (\Cref{II:flat:lem-tails}), and let
$L_g=\sup\{|g_\theta'(l)|:\theta\in\Theta,\ l\in[m,M]\}$. Put $a_0=m^2/(2M^4)$ and
$C_t=2\phi_0\sqrt{2\phi_0/\thd}$. Take $e_0\le\min\{e_{\mathrm x},\e^{-1}\}$ with
$2\phi_0\theta_+e_0^2<1$, so that $\gamma^*_\theta\in\cU$ and $L_e\ge1$.

\proofstep{2}{Expansion.} Write $\ell^*=2\phi_0\theta\in[m,M]$, $h=\ell_0-\ell^*$,
$r=\1_{[0,1]}$, $x=\|\widetilde\zeta-r\|_{L^1}$, $t=2\phi_0\sqrt{\ell_0}$, and
$t^*=2\phi_0\sqrt{\ell^*}$. The rescaled profile of $\gamma^*_\theta$ is
$\1_{[0,\ell^*]}\in\cK(m,M)$, and its normalization is $r$. Applying
\Cref{II:thm:compactexp} to $\gamma$ and to $\gamma^*_\theta$, subtracting (the terms $K_e$
cancel), and using the hypothesis,
\begin{equation}\label{II:flat:eq-conv1}
\Psi_\theta(\ell_0)-\Psi_\theta(\ell^*)
 +e\bigl[g_\theta(\ell_0)-g_\theta(\ell^*)
 +\cP^{(1)}(\zeta)-\cP^{(1)}(\1_{[0,\ell^*]})\bigr]
 \le2C_{\mathrm x}e^2L_e+\varepsilon.
\end{equation}

\proofstep{3}{Mass terms.} Let $x_1=\ell^*/\ell_0\in[m/M,M/m]$. The function
$u\mapsto u-1-\log u$ vanishes with its derivative at $u=1$ and has second
derivative $u^{-2}\ge(m/M)^2$ on $[m/M,M/m]$. By \eqref{II:flat:eq-ellstar},
\[
\Psi_\theta(\ell_0)-\Psi_\theta(\ell^*)=x_1-1-\log x_1\ge\frac{m^2}{2M^2}(x_1-1)^2
=\frac{m^2}{2M^2}\,\frac{h^2}{\ell_0^2}\ge a_0h^2 .
\]
Also $|g_\theta(\ell_0)-g_\theta(\ell^*)|\le L_g|h|$.

\proofstep{4}{Flat terms.} By \eqref{II:flat:eq-scaling} for $\zeta$ and for $\1_{[0,\ell^*]}$,
and since $F_s=A+sI$ for every $s$,
\begin{align*}
\cP^{(1)}(\zeta)-\cP^{(1)}(\1_{[0,\ell^*]})
={}&F_{\td}(\widetilde\zeta)-F_{\td}(r)
 +(t-t^*)I(\widetilde\zeta)\\
&+(t^*-\td)\bigl[I(\widetilde\zeta)-I(r)\bigr]
 -\tfrac18\log(\ell_0/\ell^*).
\end{align*}
Here $\widetilde\zeta\in\cK^1(m/\ell_0,M/\ell_0)\subset\cK^1(m/M,M/m)$ and
$r\in\cK^1(m/M,M/m)$, so $|I(\widetilde\zeta)|,|I(r)|\le C_I$. By \Cref{II:thm:flatuniq},
$F_{\td}(\widetilde\zeta)-F_{\td}(r)\ge\frac9{1024}x^3$ and $I(\widetilde\zeta)-I(r)\ge0$. By
\eqref{II:flat:eq-td}, $t^*-\td=2\phi_0\sqrt{2\phi_0}(\sqrt\theta-\sqrt\thd)$. If $\theta\ge\thd$,
the third term is nonnegative. If $\theta<\thd$, it is at least
$-2C_I(\td-t^*)\ge-2C_IC_t(\thd-\theta)$, because
$\sqrt\thd-\sqrt\theta\le(\thd-\theta)/\sqrt\thd$. Finally
$|t-t^*|=2\phi_0|h|/(\sqrt{\ell_0}+\sqrt{\ell^*})\le\phi_0|h|/\sqrt m$ and
$|\log(\ell_0/\ell^*)|\le|h|/m$. Hence
\[
\cP^{(1)}(\zeta)-\cP^{(1)}(\1_{[0,\ell^*]})
 \ge\frac9{1024}x^3-\Bigl(\frac{C_I\phi_0}{\sqrt m}+\frac1{8m}\Bigr)|h|-2C_IC_t(\thd-\theta)_+ .
\]

\proofstep{5}{Conclusion.} Inserting the bounds of Steps 3 and 4 into \eqref{II:flat:eq-conv1}, with
$C_1=L_g+C_I\phi_0/\sqrt m+1/(8m)$ and $C_2=2C_IC_t$,
\[
a_0h^2+\frac{9e}{1024}x^3\le eC_1|h|+eC_2(\thd-\theta)_++2C_{\mathrm x}e^2L_e+\varepsilon .
\]
Young's inequality gives $eC_1|h|\le\frac12a_0h^2+\frac{C_1^2}{2a_0}e^2$, and
$e^2\le e^2L_e$. Hence
$\frac12a_0h^2+\frac{9e}{1024}x^3\le C_3(e^2L_e+e(\thd-\theta)_++\varepsilon)$ with
$C_3=\max\{2C_{\mathrm x}+C_1^2/(2a_0),C_2,1\}$. Dividing by $\min\{\frac12a_0,\frac9{1024}\}$
gives \eqref{II:flat:eq-stability}.
The second statement holds because $(\thd-\theta)_+\le|\theta-\thd|$. A global
minimizer satisfies the hypothesis with $\varepsilon=0$, because
$\cP_{\kappa_e(\theta)}(\gamma)=\cP_*(\kappa_e(\theta))\le\cP_{\kappa_e(\theta)}(\gamma^*_\theta)$.
\end{proof}

The hypothesis holds whenever $\cP_{\kappa_e(\theta)}(\gamma)\le\cP_*(\kappa_e(\theta))+\varepsilon$.
At the crossing, $\kappa=\kd$ and $\theta=\theta_e\in\Theta(m,M)$ for small $e$, and it
also holds whenever $\cP_{\kd}(\gamma)\le\cP_{\kd}(\gamma_{\mathrm d})+\varepsilon$, because
$\qd=q^*(\kd)$ minimizes $\PRS_{\kd}$ (\Cref{II:prop:crossing}(i)). The proposition
requires $\zeta_\gamma\in\cK(m,M)$ as a hypothesis. For global minimizers this
follows from \Cref{II:thm:T1}, and \Cref{II:ext:cor-flat} combines the two into
closeness to $\gamma_{\mathrm d}$ in $L^1$ on the scale $1-\qd$, uniformly for
margins within a small multiple of $e^2$ of $\kd$.

\chapter{Uniqueness at the crossing and full replica symmetry breaking}\label{II:sec:frsb}

This chapter proves the local statement behind \Cref{II:thm:main}. \Cref{II:thm:uniform} shows that there is a numerical constant $c>0$ with the following property for all small $e=\alpha-2>0$. For every margin in $[\kd-ce^2,\kd]$, the replica-symmetric order parameter is the unique global minimizer. For every margin in $(\kd,\kd+ce^2)$, every global minimizer has a Parisi measure supported on one nondegenerate interval, with atoms at both ends and a distribution function that is continuously differentiable on the interior, where its derivative is of order $e^{-2}$. The case $\kappa=\kd$ is recorded separately in \Cref{II:thm:uniqd}.

The proof is Step~5 of \Cref{II:sec:intro-ideas}. \Cref{II:frsb:ss-kkt} writes the KKT condition through anchored obstacles, which involve only $S$ and $\lambda$, and defines the local curvature $\widetilde\Sigma$. \Cref{II:frsb:ss-rs} treats the obstacle potential of the crossing order parameter $\gamma_{\mathrm d}=\1_{[\qd,1]}$ at $\kd$, which has a strict cubic minimum at $\qd$ of depth proportional to $e$, and the replica-symmetric family near the crossing. \Cref{II:frsb:ss-nat} proves estimates at the natural scale in the crossing window. In \Cref{II:frsb:ss-loc}, the stability estimate \Cref{II:flat:cor-nearmin} gives closeness of every global minimizer to $\gamma_{\mathrm d}$ in $L^1$, on the scale $1-\qd\asymp e^2$ (\Cref{II:ext:cor-flat}), and a comparison of anchored obstacles upgrades this to localization of the supports (\Cref{II:prop:localize}). \Cref{II:frsb:ss-window} shows that a KKT point with support in a small window has no gap and satisfies a width estimate (\Cref{II:prop:window}), and \Cref{II:frsb:ss-uniform} combines the two steps. The relation to earlier work is discussed at the end of the chapter.

Throughout this chapter, $\alpha=2+e$, $\kd=\kd(\alpha)$, and $\qd$, $\delta_{\mathrm d}=1-\qd$, and $\gamma_{\mathrm d}=\1_{[\qd,1]}$ are as in \Cref{II:prop:crossing}. We write
\[
 \hat s(q)=\frac{1-q}{\delta_{\mathrm d}},\qquad \cW_\eta=\bigl\{q\in[0,1]:|q-\qd|\le\eta e^2\bigr\}.
\]
Thus $\hat s(\qd)=1$, and $\cW_\eta$ is a window of fixed rescaled width around the atom of $\gamma_{\mathrm d}$. In this chapter we fix the window $\Theta=[\thd/2,2\thd]$ of \Cref{II:rs:rem-Theta}, which contains $\thd$ in its interior, so that the results of \Cref{II:sec:apriori,II:sec:depth,II:sec:compact,II:sec:flat} apply to it, and every constant that depends on $\Theta$ is numerical. The distance from $\thd$ to $\R\setminus\Theta$ is $\Delta_\Theta=\thd/2$. Recall from \Cref{II:sec:flat} that $L_e=\log(1/e)$, $\theta_e=(\kRS-\kd)/e^2$, $d_{\mathrm d}=\delta_{\mathrm d}/e^2$, and $d_0=2\phi_0\thd=1/(64c_0^2\phi_0^2)$. By \eqref{II:flat:eq-crossing}, which rests on \Cref{II:prop:crossing}(iii),(iv), there are numerical constants $C_{\mathrm{cr}}$ and $C_\Theta$ such that
\begin{equation}\label{II:ext:eq-cross}
 |\theta_e-\thd|\le C_{\mathrm{cr}}\,eL_e,\qquad |d_{\mathrm d}-2\phi_0\theta_e|\le C_\Theta\,e
\end{equation}
for all small $e$. We fix $e_{\rm st}\in(0,1)$ below the thresholds of \Cref{II:prop:crossing,II:thm:ordering,II:thm:T1} and of \eqref{II:ext:eq-cross}, and such that for $0<e<e_{\rm st}$ one has $d_{\mathrm d}\in[\frac12d_0,2d_0]$, $|\kd|\le e$ (by \Cref{II:lem:krs}(a) and \Cref{II:prop:crossing}(iii)) and $C_{\mathrm{cr}}eL_e\le\frac12\Delta_\Theta$; in particular $\theta_e\in\Theta$. Every threshold introduced below is at most $e_{\rm st}$. Quantities of an order parameter $\gamma$ at a margin $\kappa$ carry the subscripts $\gamma,\kappa$ when both vary, and we write $S_{\mathrm d},D_{\mathrm d},\cH_{\mathrm d},\lambda_{\mathrm d}$ for those of $\gamma_{\mathrm d}$ at $\kd$. Long proofs are in \Cref{II:app:local}.

\section{KKT points and the local curvature}\label{II:frsb:ss-kkt}

Recall from \Cref{II:prop:kkt}(c) that $\gamma\in\cU$ is a KKT point of $\cP_\kappa$ if $\supp\mu_\gamma\subset\argmin_{[0,r]}\cH_\gamma$ for some $r\in(Q,1)$, and that every global minimizer is a KKT point. The earlier forms of this obstacle condition are discussed after \Cref{II:prop:kkt}; unlike in those settings, here the condition is only necessary (see \Cref{II:sec:intro-problem}). For a KKT point, $0<q_0\le Q<1$, and every support point $t$ satisfies $D(t)=0$ and $S(t)\le1$. Since $\cH_\gamma$ is $C^2$ on $[0,r]$ with $\cH_\gamma'=-D/2$ and $\cH_\gamma''=(1-S)/(2\lambda^2)$, Taylor's formula with integral remainder gives, for all $p,t\in[0,r]$,
\begin{equation}\label{II:frsb:eq-anchor}
 \cH_\gamma(t)-\cH_\gamma(p)=-\frac{D(p)}2(t-p)+\cA_\gamma(p,t),\qquad
 \cA_\gamma(p,t)=\frac12\int_{[p,t]}|t-r'|\,\frac{1-S(r')}{\lambda(r')^2}\dd r',
\end{equation}
where $[p,t]$ denotes the closed interval between $p$ and $t$. We call $\cA_\gamma$ the \emph{anchored obstacle}. If $p$ and $t$ are support points of a KKT point, both minimize $\cH_\gamma$ on $[0,r]$ and $D(p)=0$, so
\begin{equation}\label{II:frsb:eq-anchor2}
 \cA_\gamma(p,t)=0 .
\end{equation}
This identity involves only $S$ and $\lambda$, and not $D$. This is what makes it usable below: the natural-scale estimates of \Cref{II:frsb:ss-nat} control $S$ and $\lambda$ with the required precision, while $D$, whose derivative is $(S-1)/\lambda^2$, changes by an amount of order $e^{-1}$ when $S-1$ changes by an amount of order $e$ over a window of width $e^2$.

The local structure of the support is governed by the functions $\cN(q)=\E v_x(q,X_q)^2$ and $\widetilde B(q)=\E[v^2(1-v)](q,X_q)$, the breakpoint ratio $\widetilde x=\lambda\cN/(2\widetilde B)$ of \eqref{II:fun:scalars}, and the quadratic form $\Sigma(q;K)$ of \eqref{II:fun:Sigma}. They are defined for every order parameter, without any stationarity assumption.

\begin{definition}\label{II:frsb:def-curv}
Let $\gamma\in\cU$, $\kappa\in\R$, and $q\in[0,1)$. The \emph{local curvature} is
\begin{align*}
 \widetilde\Sigma(q)&=\lambda(q)^2\,\Sigma\bigl(q;\widetilde x(q)/\lambda(q)\bigr)
 \\
 &=\E\Bigl[\lambda^2v_{xx}^2+4\widetilde x\,\lambda\,(3v-1)v_x^2+2\widetilde x^{\,2}v^2(1-v)(1-3v)\Bigr](q,X_q).
\end{align*}
The \emph{flat constants} are $A_V=\int_\R V'^2$, $B_V=\int_\R V^2(1-V)$, $\cI_2=\int_\R V''^2$, the \emph{flat breakpoint} $x_{\mathrm f}=A_V/(2B_V)$, and
\[
 \Sigma_{\rm flat}=\int_\R\bigl[V''^2+4x_{\mathrm f}(3V-1)V'^2+2x_{\mathrm f}^2V^2(1-V)(1-3V)\bigr]\dd z,\qquad \sigma_{\mathrm f}=\frac{\Sigma_{\rm flat}}{B_V}.
\]
\end{definition}

The flat breakpoint $x_{\mathrm f}$ and the ratio $\sigma_{\mathrm f}$ are the limits of $\widetilde x$ and $\widetilde\Sigma/\widetilde B$ in the crossing window (\Cref{II:frsb:lem-natcont}(b)). Their signs are elementary.

\begin{lemma}\label{II:frsb:lem-flatconst}
One has $x_{\mathrm f}=\frac12-c_0/(4B_V)\in(0,\frac14)$ and
\[
 \Sigma_{\rm flat}=\frac{1+(3x_{\mathrm f}-2)^2}5\,\cI_2+\frac34x_{\mathrm f}^2c_0>0 .
\]
\end{lemma}

The proof is in \Cref{II:appD:ss-const}. The breakpoint and the curvature enter through the derivatives of $S$. By \Cref{II:lem:generator}(c)(iv),(d), $S$ is Lipschitz on $[0,r]$ for every $r<1$, with one-sided derivatives
\begin{equation}\label{II:frsb:eq-Sprime}
 S'(q+)=\frac{2\alpha\widetilde B(q)}{\lambda(q)}\bigl(\widetilde x(q)-\gamma(q)\bigr),\qquad S'(q-)=\frac{2\alpha\widetilde B(q)}{\lambda(q)}\bigl(\widetilde x(q)-\gamma(q-)\bigr),
\end{equation}
and on an interval where $\gamma\equiv m$ is constant, $S''=\alpha\Sigma(q;m/\lambda)$. The functions $\cN$ and $\widetilde B$ are Lipschitz on $[0,r]$, and $\widetilde\Sigma$ is continuous there, by \Cref{II:fun:diffusion}(c); since $\widetilde B>0$ is continuous, $\widetilde x$ is Lipschitz on $[0,r]$. The next lemma restates the gap principle \Cref{II:lem:gap} in terms of $\widetilde\Sigma$ and adds the density formula on support intervals. The right and left derivatives in \eqref{II:frsb:eq-Sprime} differ only through $\gamma(q)$ and $\gamma(q-)$, as in the analogue of \cite[Proposition~3]{AuffingerChenProperties} noted after \Cref{II:lem:generator}; for spherical models the density on support intervals is given explicitly in \cite[Theorem~6(ii)]{AuffingerChenProperties}.

\begin{lemma}\label{II:frsb:lem-gapint}
Let $\gamma$ be a KKT point of $\cP_\kappa$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $p<p'$ are support points with $(p,p')\cap\supp\mu_\gamma=\emptyset$, then there is $x^*\in(p,p')$ with $\widetilde\Sigma(x^*)\le0$.
\item If $[p,p']\subset\supp\mu_\gamma$ with $p<p'$, then $D\equiv0$ and $S\equiv1$ on $[p,p']$, $\gamma=\widetilde x$ on $[p,p')$, $\gamma$ is continuously differentiable on $(p,p')$, and
\[
 \gamma'=\frac{\widetilde\Sigma}{2\lambda\widetilde B}\qquad\text{on }(p,p').
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By \Cref{II:lem:gap}(a), $\gamma\equiv m$ on $[p,p')$ for some $m\in(0,1)$, and there is $x^*\in(p,p')$ with $\widetilde x(x^*)=m$ and $\Sigma(x^*;m/\lambda(x^*))\le0$. Since $m=\widetilde x(x^*)$, this says $\widetilde\Sigma(x^*)=\lambda(x^*)^2\Sigma(x^*;\widetilde x(x^*)/\lambda(x^*))\le0$.

(b) By \Cref{II:lem:gap}(b), $D\equiv0$ and $S\equiv1$ on $[p,p']$, $\gamma=\widetilde x$ on $[p,p')$, and $\gamma$ is continuous on $(p,p')$. Put $K=\gamma/\lambda$. By \Cref{II:lem:generator}(c)(iv), $\cN$ and $\widetilde B$ have right and left derivatives at every $q$, given by
\[
 \cN'=\E\bigl[v_{xx}^2+2K(3v-1)v_x^2\bigr],\qquad \widetilde B'=\E\bigl[(1-3v)v_x^2-Kv^2(1-v)(2-3v)\bigr],
\]
with $K=\gamma(q)/\lambda(q)$ and $K=\gamma(q-)/\lambda(q)$, respectively. On $(p,p')$ the two coincide, and they are continuous there by \Cref{II:fun:diffusion}(c). Thus $\widetilde x$, and hence $\gamma$, is continuously differentiable on $(p,p')$. Differentiate the identity $\cN=2(\gamma/\lambda)\widetilde B$, which is $\gamma=\widetilde x$, and use $(\gamma/\lambda)'=\gamma'/\lambda+K^2$:
\[
 \E v_{xx}^2+2K\E\bigl[(3v-1)v_x^2\bigr]=2\Bigl(\frac{\gamma'}\lambda+K^2\Bigr)\widetilde B+2K\Bigl(\E\bigl[(1-3v)v_x^2\bigr]-K\E\bigl[v^2(1-v)(2-3v)\bigr]\Bigr).
\]
Collecting terms, this is $\Sigma(q;K)=2\gamma'\widetilde B/\lambda$. Since $K=\widetilde x/\lambda$, it is $\gamma'=\widetilde\Sigma/(2\lambda\widetilde B)$.
\end{proof}

\section{The replica-symmetric obstacle at the crossing}\label{II:frsb:ss-rs}

Put $G_{\mathrm d}(q)=\cH_{\mathrm d}(q)-\cH_{\mathrm d}(\qd)$. By \Cref{II:def:rs,II:prop:crossing} and \Cref{II:rs:lem-formulas}(b), $D_{\mathrm d}(\qd)=0$, because $\qd$ is RS-stationary at $\kd$, and $S_{\mathrm d}(\qd)=\alpha\rsH=1$, which is the crossing. The next proposition is the source of the cubic separation that confines the supports. It concerns the single order parameter $\gamma_{\mathrm d}$ at the single margin $\kd$.

\begin{proposition}\label{II:frsb:prop-rsobstacle}
There are $e_{\mathrm o},c_{\mathrm o},C_{\mathrm o}>0$ such that the following holds for $0<e<e_{\mathrm o}$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $S_{\mathrm d}$ is strictly increasing on $[0,\qd]$ and strictly decreasing on $[\qd,1)$; in particular $S_{\mathrm d}\le1$ on $[0,1)$. Hence $D_{\mathrm d}>0$ on $[0,\qd)$, $D_{\mathrm d}<0$ on $(\qd,1)$, and $\qd$ is the unique minimum point of $\cH_{\mathrm d}$ on $[0,1)$.
\item For every $q\in[0,1)$,
\[
 G_{\mathrm d}(q)\ge c_{\mathrm o}\,e\,\min\bigl\{|\hat s(q)-1|,\tfrac34\bigr\}^3 .
\]
\item If $|\hat s(q)-1|\le\frac34$, then
\begin{gather*}
 0\le1-S_{\mathrm d}(q)\le C_{\mathrm o}e|\hat s(q)-1|,\qquad G_{\mathrm d}(q)\le C_{\mathrm o}e|\hat s(q)-1|^3,\\
 |\delta_{\mathrm d}D_{\mathrm d}(q)|\le C_{\mathrm o}e|\hat s(q)-1|^2 .
\end{gather*}
\end{enumerate}
\end{proposition}

The proof, in \Cref{II:appD:ss-rs}, is explicit. Above $\qd$ the law of $(X_q-\kd)/\sqrt{1-q}$ evolves by the transition kernel of the diffusion \eqref{II:flat:eq-topdiff}, which is explicit and reversible for the weight $\Phi^2\e^{z^2/2}$ (\Cref{II:appD:lem-kernel}). Near $\alpha=2$ the initial density $\beta_{\mathrm d}\phi(k_{\mathrm d}+\beta_{\mathrm d}z)$, with $k_{\mathrm d}=\kd/\sqrt{\qd}$ and $\beta_{\mathrm d}=\sqrt{\delta_{\mathrm d}/\qd}$, is this weight times a strictly decreasing function, and a stochastic-order comparison shows that $S_{\mathrm d}=\alpha\E V^2$ decreases. The lower bounds in (b) come from exact positive formulas for $1-S_{\mathrm d}$ on both sides of $\qd$. They carry the factor $\beta_{\mathrm d}\asymp e$, and the potential is cubic because the replicon eigenvalue vanishes at the crossing.

We also need the replica-symmetric family near the crossing. For $q\in(0,1)$ and a margin $\kappa$ let $\gamma_q=\1_{[q,1]}$, $\delta_q=1-q$, and $Z^q=(\sqrt q\,G-\kappa)/\sqrt{\delta_q}$ be as in \Cref{II:def:rs}, let $D_{\RS}(q)=D_{\RS}(q;\kappa)$ and $S_{\RS}(q)=S_{\RS}(q;\kappa)$ be the values of $D$ and $S$ of $\gamma_q$ at its atom, given explicitly in \eqref{II:rs:eq-DRS}, and put
\[
 A_w(q)=\E V'(Z^q)^2 .
\]
The order parameter $\gamma_q$ is a KKT point only if $D_{\RS}(q)=0$. For $\kappa<\kRS$ let $q^*(\kappa)$ be the stationary point of \Cref{II:prop:crossing}(i), and put $\tau(\kappa)=1-S_{\RS}(q^*(\kappa))$, the rescaled replicon eigenvalue. By \Cref{II:rs:lem-formulas}(b) and \Cref{II:def:rs}, $\tau(\kappa)=4(1-q^*(\kappa))^2\Lambda_{\mathrm R}(\kappa)$, so \Cref{II:prop:crossing}(ii) gives
\begin{equation}\label{II:ext:eq-tausign}
 \tau(\kappa)>0\quad(\kRS-c_2\le\kappa<\kd),\qquad \tau(\kd)=0,\qquad \tau(\kappa)<0\quad(\kd<\kappa<\kRS).
\end{equation}

\begin{lemma}\label{II:frsb:lem-rsfamily}
There are $\eta_1\in(0,\frac14d_0]$, $\eta_1'\in(0,\eta_1]$, $e_{\mathrm r}>0$, and $c_{\mathrm r},C_{\mathrm r}>0$ such that the following holds for $0<e<e_{\mathrm r}$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $|\kappa-\kd|\le\eta_1e^2$, then $\partial_qD_{\RS}\le-c_{\mathrm r}/\delta_q^2$ on $\cW_{\eta_1}$. If $|\kappa-\kd|\le\eta_1'e^2$, then $\kappa\in[\kRS-c_2,\kRS)$, $q^*(\kappa)\in\cW_{\eta_1}$, and $|q^*(\kappa)-\qd|\le C_{\mathrm r}|\kappa-\kd|$.
\item If $|\kappa-\kd|\le\eta_1e^2$, then $|\partial_qS_{\RS}|\le C_{\mathrm r}/e$ and $|\partial_\kappa S_{\RS}|\le C_{\mathrm r}$ on $\cW_{\eta_1}$. Consequently $|\tau(\kappa)|\le C_{\mathrm r}|\kappa-\kd|/e$ when $|\kappa-\kd|\le\eta_1'e^2$.
\item If $|\kappa-\kd|\le\eta_1e^2$, then $c_{\mathrm r}e\le A_w(q)\le C_{\mathrm r}e$ on $\cW_{\eta_1}$.
\end{enumerate}
\end{lemma}

The proof is in \Cref{II:appD:ss-rs}; it uses explicit Gaussian formulas for the derivatives of $S_{\RS}$ and $D_{\RS}$.

\section{Natural-scale estimates in the crossing window}\label{II:frsb:ss-nat}

Near the crossing, $S-1$, $\widetilde\Sigma$, and the relevant differences of $\cH$ are all of order $e$, the height of the Gaussian bottom density on the scale $\sqrt{\delta_{\mathrm d}}\asymp e$. Estimates at a fixed $\alpha$ bound errors in absolute terms and lose this factor. The following lemma keeps it. Both parts come from one compactness argument in the rescaled variables of \Cref{II:def:rescaled}: after the dilation of \Cref{II:appC:lem-dilation}, the Parisi solution of every order parameter whose support has rescaled depth in a fixed compact interval is an instance of the finite-cutoff problem that depends neither on $e$ nor on the margin.

\begin{lemma}\label{II:frsb:lem-natcont}
\begin{enumerate}[label=\textup{(\alph*)}]
\item Fix $0<u_-<1<u_+$. For every $\omega>0$ there are $\varepsilon,e_{\mathrm c}>0$ such that for $0<e<e_{\mathrm c}$ and every $\gamma\in\cU$ with $\hat s(\supp\mu_\gamma)\subset[u_-,u_+]$ and $\|\gamma-\gamma_{\mathrm d}\|_{L^1}\le\varepsilon\,\delta_{\mathrm d}$,
\[
 \sup\bigl\{|S_{\gamma,\kd}(q)-S_{\mathrm d}(q)|:\hat s(q)\in[u_-,u_+]\bigr\}\le\omega e .
\]
\item As $\eta\to0$ and $e\to0$,
\[
 \widetilde x(q)\longrightarrow x_{\mathrm f},\qquad \frac{\widetilde\Sigma(q)}{\widetilde B(q)}\longrightarrow\sigma_{\mathrm f},
\]
uniformly over margins with $|\kappa-\kd|\le\eta e^2$, order parameters $\gamma\in\cU$ with $\supp\mu_\gamma\subset\cW_\eta$, and levels $q\in[\qd-\eta e^2,Q]$. Consequently there are $\eta_2,e_{\mathrm n}>0$ such that, in this setting with $\eta=\eta_2$ and $0<e<e_{\mathrm n}$,
\begin{equation}\label{II:frsb:eq-winconst}
 \frac{x_{\mathrm f}}2<\widetilde x(q)<\frac34,\qquad \frac{\sigma_{\mathrm f}}2\le\frac{\widetilde\Sigma(q)}{\widetilde B(q)}\le2\sigma_{\mathrm f}.
\end{equation}
\end{enumerate}
\end{lemma}

The proof is in \Cref{II:appD:ss-nsc}. The consequence \eqref{II:frsb:eq-winconst} follows from the first assertion of (b) because $x_{\mathrm f}\in(0,\frac14)$ and $\sigma_{\mathrm f}>0$ (\Cref{II:frsb:lem-flatconst}). Part (a) is used only at the margin $\kd$; the dependence on the margin is controlled separately by \Cref{II:ext:lem-margin} below.

The next lemma compares the bottom level of an order parameter supported in a window with the replica-symmetric order parameter of the same mean. For $\gamma\in\cU$ with bottom $q_0$ write
\[
 m=1-\lambda(q_0)=\int t\dd\mu_\gamma(t),\qquad \delta_m=1-m,\qquad \tilde\ell=\frac{Q-q_0}{e^2},
\]
and let $\gamma_m=\1_{[m,1]}$ be the replica-symmetric order parameter with the same mean; it has the same value $\lambda(q_0)$.

\begin{lemma}\label{II:frsb:lem-bottom}
There are $\eta_3,e_{\mathrm{bt}},C>0$ such that for $0<e<e_{\mathrm{bt}}$, $|\kappa-\kd|\le\eta_3e^2$, and every $\gamma\in\cU$ with $\supp\mu_\gamma\subset\cW_{\eta_3}$:
\begin{gather*}
 \Bigl|S_\gamma(q_0)-S_{\RS}(m)+\alpha(m-q_0)\frac{A_w(m)}{\delta_m}\Bigr|\le Ce\tilde\ell^2,\qquad
 \sup_{r\in[q_0,m]}\bigl|S_{\gamma_m}(r)-S_{\RS}(m)\bigr|\le Ce\tilde\ell,\\
 \bigl|D_\gamma(q_0)-D_{\gamma_m}(q_0)\bigr|\le\frac{C\tilde\ell^2}e,\qquad
 D_{\gamma_m}(q_0)=D_{\RS}(m)-\frac1{\delta_m^2}\int_{q_0}^m\bigl(S_{\gamma_m}(r)-1\bigr)\dd r .
\end{gather*}
\end{lemma}

Both comparisons are of second order in $\tilde\ell$. In the scaled Parisi equation we expand around the Gaussian reference solution with the current value of $\lambda$. The explicit first-order correction depends on the order parameter only through its mean, so it is the same for $\gamma$ and $\gamma_m$, and a weighted parabolic comparison controls the second-order remainder. The proof is in \Cref{II:appD:ss-bottom}.

\section{Support localization in a window of margins}\label{II:frsb:ss-loc}

We first show that every global minimizer at a margin within a small multiple of $e^2$ of $\kd$ is close to $\gamma_{\mathrm d}$ in $L^1$.

\begin{corollary}\label{II:ext:cor-flat}
For every $\varepsilon>0$ there are $\rho_1(\varepsilon)\in(0,\frac12\Delta_\Theta]$ and $e_1(\varepsilon)>0$ such that for $0<e<e_1$ and every $\kappa$ with $|\kappa-\kd|\le\rho_1e^2$, every global minimizer $\gamma$ of $\cP_\kappa$ satisfies $\|\gamma-\gamma_{\mathrm d}\|_{L^1}\le\varepsilon\,\delta_{\mathrm d}$.
\end{corollary}

\begin{proof}
Let $d_1,S_*,e_*$ be the constants of \Cref{II:thm:T1}, and put $\underline d=\min\{d_1,\frac12d_0\}$ and $\overline d=\max\{S_*,2d_0\}$. Then $0<\underline d<d_0<\overline d$ and $\cK(d_1,S_*)\subset\cK(\underline d,\overline d)$. Let $C_B,e_B$ be the constants $C,e_0$ of \Cref{II:flat:cor-nearmin} for $(m,M)=(\underline d,\overline d)$.

Let $|\kappa-\kd|\le\rho_1e^2$, with $\rho_1\le\frac12\Delta_\Theta=\frac14\thd$ to be chosen, and put $\theta=(\kRS-\kappa)/e^2$. Then $\kappa=\kappa_e(\theta)$ and $|\theta-\theta_e|=|\kappa-\kd|/e^2\le\rho_1$, so by \eqref{II:ext:eq-cross}
\[
 |\theta-\thd|\le\rho_1+C_{\mathrm{cr}}eL_e\le\Delta_\Theta=\tfrac12\thd
\]
for $e<e_{\rm st}$. Hence $\theta\in\Theta$ and $2\phi_0\theta\in[\frac12d_0,\frac32d_0]\subset[\underline d,\overline d]$.

Let $e<\min\{e_*,e_B\}$ and let $\gamma$ be a global minimizer of $\cP_\kappa$. By \Cref{II:thm:T1}, its rescaled profile $\zeta$ lies in $\cK(d_1,S_*)\subset\cK(\underline d,\overline d)$. Put $h=\ell_0-2\phi_0\theta$ and $x=\|\widetilde\zeta-\1_{[0,1]}\|_{L^1}$, where $\ell_0$ and $\widetilde\zeta$ are the mass and the normalized profile of $\gamma$. Since $\theta\in\Theta$ and $\underline d\le2\phi_0\theta\le\overline d$, \Cref{II:flat:cor-nearmin} with $\varepsilon=0$ gives $h^2+e\,x^3\le C_B(e^2L_e+e|\theta-\thd|)$, so
\begin{align*}
 x&\le C_B^{1/3}\bigl(\rho_1+(1+C_{\mathrm{cr}})eL_e\bigr)^{1/3},\\
 |h|&\le C_B^{1/2}\bigl(e\rho_1+(1+C_{\mathrm{cr}})e^2L_e\bigr)^{1/2}.
\end{align*}
The change of variables $q=1-e^2s$ gives $\|\gamma-\gamma_{\mathrm d}\|_{L^1}=e^2\|\zeta-\1_{[0,d_{\mathrm d}]}\|_{L^1}$, and the substitution $s=\ell_0s'$ gives $\|\zeta-\1_{[0,\ell_0]}\|_{L^1}=\ell_0x$. Since $\ell_0\le S_*\le\overline d$, \eqref{II:ext:eq-cross} gives
\begin{align*}
 \|\zeta-\1_{[0,d_{\mathrm d}]}\|_{L^1}&\le\ell_0x+|\ell_0-d_{\mathrm d}|\le\overline dx+|h|+2\phi_0|\theta-\theta_e|+|2\phi_0\theta_e-d_{\mathrm d}|\\
 &\le\overline dx+|h|+2\phi_0\rho_1+C_\Theta e .
\end{align*}
Since $\delta_{\mathrm d}=e^2d_{\mathrm d}$ and $d_{\mathrm d}\ge\frac12d_0$,
\[
 \frac{\|\gamma-\gamma_{\mathrm d}\|_{L^1}}{\delta_{\mathrm d}}\le\frac2{d_0}\Bigl[\overline dC_B^{1/3}\bigl(\rho_1+(1+C_{\mathrm{cr}})eL_e\bigr)^{1/3}+2\phi_0\rho_1+|h|+C_\Theta e\Bigr].
\]
Choose $\rho_1$ so that $\frac2{d_0}[\overline dC_B^{1/3}(2\rho_1)^{1/3}+2\phi_0\rho_1]\le\frac12\varepsilon$. Then choose $e_1\le\min\{e_*,e_B,e_{\rm st}\}$ so small that for $e<e_1$ one has $(1+C_{\mathrm{cr}})eL_e\le\rho_1$ and, by the bound on $|h|$, $\frac2{d_0}[|h|+C_\Theta e]\le\frac12\varepsilon$. This proves the corollary.
\end{proof}

The localization compares $S$ for a minimizer at the margin $\kappa$ with $S$ for the crossing order parameter at the margin $\kd$. \Cref{II:frsb:lem-natcont}(a) compares different order parameters at the same margin $\kd$. The next lemma shows that changing only the margin moves $S$ by $O(|\kappa-\kd|)$, which is $O(e^2)$ in the window and therefore negligible against the tolerance $\omega e$ of \Cref{II:frsb:lem-natcont}(a).

\begin{lemma}\label{II:ext:lem-margin}
Let $\alpha\le3$, let $\gamma\in\cU$ have bottom $q_0\ge\frac12$, and let $\kappa,\kappa'\in\R$. Then for every $q\in[\frac12,1)$,
\[
 |S_{\gamma,\kappa}(q)-S_{\gamma,\kappa'}(q)|\le\frac{\alpha|\kappa-\kappa'|}{\sqrt\pi}\le2|\kappa-\kappa'| .
\]
\end{lemma}

\begin{proof}
By \Cref{II:lem:regularity}(g), $u_{\gamma,\kappa}(q,x)=u_{\gamma,0}(q,x-\kappa)$, so $b_{\gamma,\kappa}(q,x)=b_{\gamma,0}(q,x-\kappa)$ and $v_{\gamma,\kappa}(q,x)=v_{\gamma,0}(q,x-\kappa)$. Hence $Y=X^{\gamma,\kappa}-\kappa$ solves $\dd Y_q=\gamma(q)b_{\gamma,0}(q,Y_q)\dd q+\dd B_q$ with $Y_0=-\kappa$, and
\[
 S_{\gamma,\kappa}(q)=\alpha\E g(Y_q),\qquad g=v_{\gamma,0}(q,\cdot)^2\in[0,1],
\]
by \Cref{II:lem:regularity}(c). The function $g$ does not depend on $\kappa$. Put $q'=\min\{q,q_0\}\ge\frac12$. Since $\gamma=0$ on $[0,q_0)$, the drift vanishes on $[0,q')$, and $Y_{q'}=-\kappa+B_{q'}$ has the law $N(-\kappa,q')$. By the Markov property of the diffusion, $\E g(Y_q)=\E\psi(Y_{q'})$, where $\psi(y)\in[0,1]$ is the expectation of $g$ at level $q$ for the diffusion of $(\gamma,0)$ started at level $q'$ from $y$; $\psi$ does not depend on $\kappa$. Therefore
\begin{align*}
 |S_{\gamma,\kappa}(q)-S_{\gamma,\kappa'}(q)|&=\alpha\bigl|\E\psi(-\kappa+\sqrt{q'}G)-\E\psi(-\kappa'+\sqrt{q'}G)\bigr|\\
 &\le\alpha\,d_{\mathrm{TV}}\bigl(N(-\kappa,q'),N(-\kappa',q')\bigr).
\end{align*}
For two Gaussian laws with the same variance $\sigma^2$ and means at distance $\Delta$, the total variation distance is $2\Phi(\Delta/(2\sigma))-1\le\Delta/(\sigma\sqrt{2\pi})$. With $\sigma^2=q'\ge\frac12$ this proves the lemma.
\end{proof}

The next proposition localizes the supports of all global minimizers at margins within a small multiple of $e^2$ of $\kd$. The anchored obstacles are always compared with that of the crossing order parameter $\gamma_{\mathrm d}$ at the margin $\kd$, so the obstacle estimate \Cref{II:frsb:prop-rsobstacle}, which concerns $\kd$ only, suffices.

\begin{proposition}\label{II:prop:localize}
For every $\eta\in(0,\frac34]$ there are $\rho_l(\eta)>0$ and $e_l(\eta)>0$ such that for $0<e<e_l$ and every $\kappa$ with $|\kappa-\kd|\le\rho_le^2$, every global minimizer $\gamma$ of $\cP_\kappa$ satisfies
\[
 \supp\mu_\gamma\subset\bigl\{q:|\hat s(q)-1|<\eta\bigr\}.
\]
\end{proposition}

\begin{proof}
We divide the proof into four steps.

\proofstep{1}{Choice of constants.} Fix $\eta\in(0,\frac34]$. Let $d_1,S_*,e_*$ be the constants of \Cref{II:thm:T1}, and put
\[
 u_-=\min\Bigl\{\frac{d_1}{2d_0},\frac12\Bigr\},\qquad u_+=\max\Bigl\{\frac{2S_*}{d_0},2\Bigr\}.
\]
Let $c_{\mathrm o},C_{\mathrm o},e_{\mathrm o}$ be the constants of \Cref{II:frsb:prop-rsobstacle}. Choose $\omega>0$ with
\begin{equation}\label{II:ext:eq-omega}
 \frac{8\omega(u_+-u_-)^2}{u_-^2}\le\frac{c_{\mathrm o}\eta^3}8 .
\end{equation}
Let $\varepsilon_0,e_{\mathrm c}$ be given by \Cref{II:frsb:lem-natcont}(a) for the interval $[u_-,u_+]$ and the tolerance $\frac12\omega$. Decrease $\varepsilon_0$ so that $\varepsilon_0\le\frac12u_-$, $(1+\varepsilon_0/u_-)^{-2}\ge\frac12$, and $C_{\mathrm o}(\varepsilon_0^3+(u_+-u_-)\varepsilon_0^2)\le\frac14c_{\mathrm o}\eta^3$. Let $\rho_1=\rho_1(\varepsilon_0)$ and $e_1=e_1(\varepsilon_0)$ be given by \Cref{II:ext:cor-flat}, and put $\rho_l=\min\{\rho_1,1\}$. Finally let $e_l\le\min\{e_*,e_{\mathrm o},e_{\mathrm c},e_1,\frac14\omega\}$ be so small that $u_+\delta_{\mathrm d}\le\frac12$ and $S_*e^2\le\frac12$ for $e<e_l$.

\proofstep{2}{The minimizer.} Let $0<e<e_l$, let $|\kappa-\kd|\le\rho_le^2$, and let $\gamma$ be a global minimizer of $\cP_\kappa$. As in the proof of \Cref{II:ext:cor-flat}, $\kappa=\kappa_e(\theta)$ with $\theta\in\Theta$. By \Cref{II:thm:T1}, every support point $q$ of $\mu_\gamma$ satisfies $(1-q)/e^2\in[d_1,S_*]$, hence
\[
 \hat s(q)=\frac{1-q}{e^2d_{\mathrm d}}\in\Bigl[\frac{d_1}{2d_0},\frac{2S_*}{d_0}\Bigr]\subset[u_-,u_+],
\]
and $q_0\ge1-S_*e^2\ge\frac12$. By \Cref{II:ext:cor-flat}, $\|\gamma-\gamma_{\mathrm d}\|_{L^1}\le\varepsilon_0\delta_{\mathrm d}$. Every level $q$ with $\hat s(q)\in[u_-,u_+]$ satisfies $q\ge1-u_+\delta_{\mathrm d}\ge\frac12$. Hence \Cref{II:frsb:lem-natcont}(a), applied at the margin $\kd$, and \Cref{II:ext:lem-margin} give
\begin{equation}\label{II:ext:eq-Scont}
 \sup_{\hat s(q)\in[u_-,u_+]}\bigl|S_{\gamma,\kappa}(q)-S_{\mathrm d}(q)\bigr|\le\tfrac12\omega e+2|\kappa-\kd|\le\tfrac12\omega e+2e^2\le\omega e ,
\end{equation}
because $\rho_l\le1$ and $e\le\frac14\omega$.

\proofstep{3}{An anchor.} Since $\gamma$ and $\gamma_{\mathrm d}=\1_{[\qd,1]}$ are distribution functions of probability measures on $[0,1]$, Fubini's theorem gives
\[
 \|\gamma-\gamma_{\mathrm d}\|_{L^1}=\int_0^{\qd}\gamma+\int_{\qd}^1(1-\gamma)=\int|t-\qd|\dd\mu_\gamma(t)\le\varepsilon_0\delta_{\mathrm d}.
\]
Hence there is a support point $p$ with $|\hat s(p)-1|\le\varepsilon_0$. Also $|\lambda_\gamma(q)-\lambda_{\mathrm d}(q)|\le\|\gamma-\gamma_{\mathrm d}\|_{L^1}$. In the normalized variable $\hat\lambda=\lambda/\delta_{\mathrm d}$ this reads $|\hat\lambda_\gamma-\hat\lambda_{\mathrm d}|\le\varepsilon_0$, where $\hat\lambda_{\mathrm d}(q)=\min\{\hat s(q),1\}\ge u_-$ when $\hat s(q)\in[u_-,u_+]$. Consequently, for such $q$,
\[
 \hat\lambda_\gamma^{-2}\le\frac4{u_-^2},\qquad \hat\lambda_\gamma^{-2}\ge\Bigl(1+\frac{\varepsilon_0}{u_-}\Bigr)^{-2}\hat\lambda_{\mathrm d}^{-2}\ge\frac12\hat\lambda_{\mathrm d}^{-2}.
\]

\proofstep{4}{Comparison of anchored obstacles.} Suppose that $t$ is a support point with $|\hat s(t)-1|\ge\eta$. Since $\gamma$ is a KKT point of $\cP_\kappa$ and $p,t$ are support points, \eqref{II:frsb:eq-anchor2} gives $\cA_\gamma(p,t)=0$, where $\cA_\gamma$ is computed at the margin $\kappa$. For the crossing order parameter at the margin $\kd$, \eqref{II:frsb:eq-anchor} gives
\[
 \cA_{\mathrm d}(p,t)=G_{\mathrm d}(t)-G_{\mathrm d}(p)+\frac{D_{\mathrm d}(p)}2(t-p).
\]
The linear term is present because $p$ is a stationary point of $\gamma$, not of $\gamma_{\mathrm d}$. By \Cref{II:frsb:prop-rsobstacle}(b),(c), since $|\hat s(p)-1|\le\varepsilon_0\le\frac34$ and $|t-p|\le\delta_{\mathrm d}(u_+-u_-)$,
\[
 \cA_{\mathrm d}(p,t)\ge c_{\mathrm o}e\eta^3-C_{\mathrm o}e\varepsilon_0^3-\tfrac12C_{\mathrm o}e\varepsilon_0^2(u_+-u_-)\ge\tfrac34c_{\mathrm o}e\eta^3 .
\]
Change variables $r'=1-\delta_{\mathrm d}\hat s'$ in both anchored obstacles. Each becomes
\[
 \cA(p,t)=\frac12\int|\hat s(t)-\hat s'|\,\bigl(1-S(\hat s')\bigr)\,\hat\lambda(\hat s')^{-2}\dd\hat s'
\]
over the interval between $\hat s(p)$ and $\hat s(t)$, which lies in $[u_-,u_+]$ by Step 2. On this interval $1-S_{\mathrm d}\ge0$ by \Cref{II:frsb:prop-rsobstacle}(a), and $1-S_{\gamma,\kappa}\ge1-S_{\mathrm d}-\omega e$ by \eqref{II:ext:eq-Scont}. With Step 3,
\[
 \bigl(1-S_{\gamma,\kappa}\bigr)\hat\lambda_\gamma^{-2}\ge\tfrac12\bigl(1-S_{\mathrm d}\bigr)\hat\lambda_{\mathrm d}^{-2}-\frac{4\omega e}{u_-^2}.
\]
Integrate against $\frac12|\hat s(t)-\hat s'|\dd\hat s'$ over an interval of length at most $u_+-u_-$. By \eqref{II:ext:eq-omega},
\[
 0=\cA_\gamma(p,t)\ge\tfrac12\cA_{\mathrm d}(p,t)-\frac{2\omega e}{u_-^2}(u_+-u_-)^2\ge\tfrac38c_{\mathrm o}e\eta^3-\tfrac1{32}c_{\mathrm o}e\eta^3>0 .
\]
This is a contradiction. Therefore every support point satisfies $|\hat s-1|<\eta$. This proves the proposition.
\end{proof}

The constants are chosen in the order $\eta$, $\omega$, $(\varepsilon_0,e_{\mathrm c})$, $(\rho_1,e_1)$, $(\rho_l,e_l)$. The margin enters only through the KKT identity $\cA_\gamma(p,t)=0$ at $\kappa$ and through the error term $2|\kappa-\kd|$ in \eqref{II:ext:eq-Scont}. In particular no estimate of the replica-symmetric obstacle at margins other than $\kd$ is needed.

\section{Window rigidity}\label{II:frsb:ss-window}

We now analyze KKT points whose support lies in a window $\cW_\eta$ of small rescaled width. Let $\eta_1,\eta_1'$, $\eta_2$, and $\eta_3$ be the window sizes of \Cref{II:frsb:lem-rsfamily,II:frsb:lem-natcont,II:frsb:lem-bottom}; recall that $\eta_1\le\frac14d_0$.

\begin{proposition}\label{II:prop:window}
There are $\eta_0\in(0,\min\{\eta_1',\eta_2,\eta_3,\frac14d_0,\frac12\}]$, $e_{\mathrm{win}}>0$, and $c',C'>0$ such that for $0<e<e_{\mathrm{win}}$ and $|\kappa-\kd|\le\eta_0e^2$ the following holds for every KKT point $\gamma$ of $\cP_\kappa$ with $\supp\mu_\gamma\subset\cW_{\eta_0}$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\supp\mu_\gamma=[q_0,Q]$ is an interval, possibly a single point.
\item If $q_0<Q$, then $D\equiv0$ and $S\equiv1$ on $[q_0,Q]$; $\gamma=\widetilde x$ on $[q_0,Q)$; $\gamma$ is continuously differentiable on $(q_0,Q)$ with $\gamma'=\widetilde\Sigma/(2\lambda\widetilde B)>0$; and $\mu_\gamma(\{q_0\})=\widetilde x(q_0)>\frac12x_{\mathrm f}$, $\mu_\gamma(\{Q\})=1-\widetilde x(Q)>\frac14$. Moreover, with $\tilde\ell=(Q-q_0)/e^2$ and $m$ the mean of $\mu_\gamma$,
\begin{equation}\label{II:frsb:eq-width}
 c'e\tilde\ell\le-\tau(\kappa),\qquad |m-q^*(\kappa)|\le C'e^3\tilde\ell .
\end{equation}
\item If $q_0=Q$, then $q_0=q^*(\kappa)$ and $\tau(\kappa)\ge0$.
\item If $\kappa\le\kd$, then $\gamma=\1_{[q^*(\kappa),1]}$. If $\kappa>\kd$, then $q_0<Q$.
\end{enumerate}
\end{proposition}

\begin{proof}
Let $c_{\mathrm r},C_{\mathrm r}$ be the constants of \Cref{II:frsb:lem-rsfamily} and $C_{\mathrm{bt}}$ the constant of \Cref{II:frsb:lem-bottom}. Take $\eta_0\le\min\{\eta_1',\eta_2,\eta_3,\frac14d_0,\frac12\}$, to be decreased once at the end of the proof of (b), and $e_{\mathrm{win}}\le\min\{e_{\mathrm r},e_{\mathrm n},e_{\mathrm{bt}}\}$. Let $|\kappa-\kd|\le\eta_0e^2$. By \Cref{II:frsb:lem-rsfamily}(a), $\kappa\in[\kRS-c_2,\kRS)$, and $q^*(\kappa)$ exists and lies in $\cW_{\eta_1}$.

(a) Let $p<p'$ be support points with $(p,p')\cap\supp\mu_\gamma=\emptyset$. By \Cref{II:frsb:lem-gapint}(a) there is $x^*\in(p,p')$ with $\widetilde\Sigma(x^*)\le0$. But $x^*\in[\qd-\eta_0e^2,Q]$, so \eqref{II:frsb:eq-winconst} gives $\widetilde\Sigma(x^*)\ge\frac12\sigma_{\mathrm f}\widetilde B(x^*)>0$. Hence the support has no gap. It is a closed set that contains every point between its minimum and its maximum, that is, $[q_0,Q]$.

(b) The structure statements are \Cref{II:frsb:lem-gapint}(b) with $p=q_0$ and $p'=Q$, together with $\widetilde\Sigma>0$ and $\frac12x_{\mathrm f}<\widetilde x<\frac34$ from \eqref{II:frsb:eq-winconst}. Since $\gamma=0$ on $[0,q_0)$, $\mu_\gamma(\{q_0\})=\gamma(q_0)=\widetilde x(q_0)$; since $\widetilde x$ is continuous, $\mu_\gamma(\{Q\})=1-\gamma(Q-)=1-\widetilde x(Q)$.

For the width estimate we record three bounds and then proceed in three steps. First, $m=1-\lambda(q_0)=q_0+\int_{q_0}^Q(1-\gamma)$ and $\gamma<\frac34$ on $[q_0,Q)$, so
\[
 \tfrac14e^2\tilde\ell\le m-q_0\le e^2\tilde\ell .
\]
Second, $m\in[q_0,Q]\subset\cW_{\eta_0}$ and $\eta_0\le\frac14d_0$, so $\delta_m\in[\frac14d_0e^2,3d_0e^2]$ and $m\in\cW_{\eta_1}$. Third, $\tilde\ell\le2\eta_0\le1$.

\proofstep{1}{The $S$-sector.} Since $q_0$ is a support point, $S_\gamma(q_0)=1$. By \Cref{II:frsb:lem-bottom}, $|S_{\RS}(m)-1-\alpha(m-q_0)A_w(m)/\delta_m|\le C_{\mathrm{bt}}e\tilde\ell^2$. By \Cref{II:frsb:lem-rsfamily}(c) and the three bounds, with $2\le\alpha\le3$,
\[
 \frac{c_{\mathrm r}}{6d_0}e\tilde\ell\le\alpha(m-q_0)\frac{A_w(m)}{\delta_m}\le\frac{12C_{\mathrm r}}{d_0}e\tilde\ell .
\]
Hence, with $c_1=c_{\mathrm r}/(6d_0)$ and $C_1=12C_{\mathrm r}/d_0+C_{\mathrm{bt}}$,
\begin{equation}\label{II:frsb:eq-Ssector}
 S_{\RS}(m)-1\ge e\bigl(c_1\tilde\ell-C_{\mathrm{bt}}\tilde\ell^2\bigr),\qquad |S_{\RS}(m)-1|\le C_1e\tilde\ell .
\end{equation}

\proofstep{2}{The mean.} Since $D_\gamma(q_0)=0$, \Cref{II:frsb:lem-bottom} gives $|D_{\gamma_m}(q_0)|\le C_{\mathrm{bt}}\tilde\ell^2/e$ and $\sup_{[q_0,m]}|S_{\gamma_m}-1|\le(C_{\mathrm{bt}}+C_1)e\tilde\ell$. By the formula for $D_{\gamma_m}(q_0)$ in that lemma,
\[
 |D_{\RS}(m)|\le\frac{C_{\mathrm{bt}}\tilde\ell^2}e+\frac{m-q_0}{\delta_m^2}(C_{\mathrm{bt}}+C_1)e\tilde\ell\le\frac{C_2\tilde\ell}e,\qquad C_2=C_{\mathrm{bt}}+\frac{16(C_{\mathrm{bt}}+C_1)}{d_0^2}.
\]
Both $m$ and $q^*(\kappa)$ lie in the interval $\cW_{\eta_1}$, on which $\partial_qD_{\RS}\le-c_{\mathrm r}/\delta_q^2\le-c_{\mathrm r}/(3d_0e^2)^2$, because $\delta_q\le\delta_{\mathrm d}+\eta_1e^2\le3d_0e^2$ there; and $D_{\RS}(q^*(\kappa))=0$. By the mean value theorem,
\[
 |m-q^*(\kappa)|\le\frac{9d_0^2e^4}{c_{\mathrm r}}|D_{\RS}(m)|\le C'e^3\tilde\ell,\qquad C'=\frac{9d_0^2C_2}{c_{\mathrm r}} .
\]

\proofstep{3}{Conclusion.} By \Cref{II:frsb:lem-rsfamily}(b), $|S_{\RS}(m)-S_{\RS}(q^*(\kappa))|\le(C_{\mathrm r}/e)|m-q^*(\kappa)|\le C_{\mathrm r}C'e^2\tilde\ell$. With \eqref{II:frsb:eq-Ssector},
\[
 -\tau(\kappa)=S_{\RS}(q^*(\kappa))-1\ge e\tilde\ell\bigl(c_1-C_{\mathrm{bt}}\tilde\ell-C_{\mathrm r}C'e\bigr).
\]
The constants $c_1,C_{\mathrm{bt}},C_{\mathrm r},C'$ do not depend on $\eta_0$. Now decrease $\eta_0$ so that $2C_{\mathrm{bt}}\eta_0\le\frac14c_1$, and $e_{\mathrm{win}}$ so that $C_{\mathrm r}C'e_{\mathrm{win}}\le\frac14c_1$. Since $\tilde\ell\le2\eta_0$, this gives \eqref{II:frsb:eq-width} with $c'=\frac12c_1$.

(c) If $\supp\mu_\gamma=\{q_0\}$, then $\gamma=\1_{[q_0,1]}$, and $D(q_0)=0$ says $D_{\RS}(q_0)=0$. Thus $q_0$ is RS-stationary at $\kappa\in[\kRS-c_2,\kRS)$, and \Cref{II:prop:crossing}(i) gives $q_0=q^*(\kappa)$. Finally $S(q_0)\le1$ says $\tau(\kappa)\ge0$.

(d) Let $\kappa\le\kd$. Then $\tau(\kappa)\ge0$ by \eqref{II:ext:eq-tausign}. If $q_0<Q$, then $\tilde\ell>0$ and \eqref{II:frsb:eq-width} gives $0<c'e\tilde\ell\le-\tau(\kappa)\le0$, a contradiction. Hence $q_0=Q$, and (c) gives $\gamma=\1_{[q^*(\kappa),1]}$. Let $\kappa>\kd$. Then $\tau(\kappa)<0$ by \eqref{II:ext:eq-tausign}, since $\kappa<\kRS$. If $q_0=Q$, then (c) gives $\tau(\kappa)\ge0$, a contradiction. Hence $q_0<Q$.
\end{proof}

The proof of (d) uses the exact bottom conditions $S(q_0)=1$ and $D(q_0)=0$, the stationarity equation of the replica-symmetric family, and the sign of the replicon eigenvalue. It does not use an expansion of the value of the functional. The window constants of \Cref{II:frsb:lem-natcont}(b) also fix the scale of the continuous part.

\begin{corollary}\label{II:frsb:cor-densityscale}
Let $e$, $\kappa$, and $\gamma$ be as in \Cref{II:prop:window}, with $q_0<Q$. Then
\[
 \frac{\sigma_{\mathrm f}}{9d_0}\,\frac1{e^2}\le\gamma'(q)\le\frac{4\sigma_{\mathrm f}}{d_0}\,\frac1{e^2}\qquad(q_0<q<Q),
\]
and consequently $\frac{\sigma_{\mathrm f}}{9d_0}\tilde\ell\le\mu_\gamma((q_0,Q))\le\frac{4\sigma_{\mathrm f}}{d_0}\tilde\ell$.
\end{corollary}

\begin{proof}
By \Cref{II:prop:window}(b), $\gamma'=\widetilde\Sigma/(2\lambda\widetilde B)$ on $(q_0,Q)$, and $\frac12\sigma_{\mathrm f}\le\widetilde\Sigma/\widetilde B\le2\sigma_{\mathrm f}$ there by \eqref{II:frsb:eq-winconst}. Since $d_{\mathrm d}\in[\frac12d_0,2d_0]$, $\eta_0\le\frac14d_0$, and $[q_0,Q]\subset\cW_{\eta_0}$,
\[
 \tfrac14d_0e^2\le1-Q\le\lambda(q)\le1-q_0\le\tfrac94d_0e^2\qquad(q\in[q_0,Q]).
\]
These bounds give the bounds on $\gamma'$. Integrating $\gamma'$ over compact subintervals of $(q_0,Q)$ and passing to the endpoints gives $\mu_\gamma((q_0,Q))=\gamma(Q-)-\gamma(q_0)=\int_{q_0}^Q\gamma'$, which proves the bounds on the mass.
\end{proof}

\section{A uniform window around the crossing}\label{II:frsb:ss-uniform}

We can now describe all global minimizers for margins within a fixed multiple of $e^2$ of $\kd$. Recall from \Cref{II:frsb:lem-flatconst} that $x_{\mathrm f}\in(0,\frac14)$.

\begin{theorem}\label{II:thm:uniform}
There are numerical constants $e_0,c>0$ and $C<\infty$ such that the following holds for $0<e<e_0$ and $\alpha=2+e$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For every $\kappa\in[\kd-ce^2,\kd]$, the replica-symmetric order parameter $\1_{[q^*(\kappa),1]}$ is the unique global minimizer of $\cP_\kappa$, and $|q^*(\kappa)-\qd|\le C(\kd-\kappa)$.
\item For every $\kappa\in(\kd,\kd+ce^2)$, global minimizers of $\cP_\kappa$ exist, and every global minimizer $\gamma$ satisfies the following. Its support is an interval $[q_0,Q]$ with $0<q_0<Q<1$; $D\equiv0$ and $S\equiv1$ on $[q_0,Q]$; $\gamma=\widetilde x$ on $[q_0,Q)$; $\gamma$ is continuously differentiable on $(q_0,Q)$ with
\begin{equation}\label{II:ext:eq-density}
 \gamma'=\frac{\widetilde\Sigma}{2\lambda\widetilde B},\qquad \frac c{e^2}\le\gamma'\le\frac C{e^2}\quad\text{on }(q_0,Q);
\end{equation}
and
\[
 \mu_\gamma=\widetilde x(q_0)\,\delta_{q_0}+\gamma'(q)\dd q\big|_{(q_0,Q)}+\bigl(1-\widetilde x(Q)\bigr)\delta_Q ,\qquad \widetilde x(q_0)>\tfrac12x_{\mathrm f},\quad 1-\widetilde x(Q)>\tfrac14 .
\]
Moreover,
\begin{equation}\label{II:ext:eq-rates}
 Q-q_0\le C(\kappa-\kd),\qquad \sup_{t\in\supp\mu_\gamma}|t-\qd|\le C(\kappa-\kd),\qquad \|\gamma-\gamma_{\mathrm d}\|_{L^1}\le C(\kappa-\kd).
\end{equation}
Finally, for every $\varepsilon>0$ there is $\rho_{\mathrm a}(\varepsilon)>0$ such that if also $e<\rho_{\mathrm a}(\varepsilon)$ and $\kappa-\kd<\rho_{\mathrm a}(\varepsilon)e^2$, then $|\mu_\gamma(\{q_0\})-x_{\mathrm f}|\le\varepsilon$ and $|\mu_\gamma(\{Q\})-(1-x_{\mathrm f})|\le\varepsilon$.
\end{enumerate}
\end{theorem}

\begin{proof}
We divide the proof into four steps.

\proofstep{1}{Choice of constants.} Let $\eta_0,e_{\mathrm{win}},c',C'$ be the constants of \Cref{II:prop:window}, and let $\eta_1',c_{\mathrm r},C_{\mathrm r}$ be those of \Cref{II:frsb:lem-rsfamily}. Put $\eta'=\eta_0/(2d_0)\in(0,\frac18]$, and let $\rho_l=\rho_l(\eta')$ and $e_l=e_l(\eta')$ be given by \Cref{II:prop:localize}. Put
\[
 c_W=\min\bigl\{\rho_l,\ \eta_0,\ \tfrac14\thd\bigr\},
\]
and let $e_0\le\min\{e_{\mathrm{win}},e_l,e_{\rm st}\}$. All these constants are numerical.

\proofstep{2}{Localization in the window.} Let $0<e<e_0$ and $|\kappa-\kd|\le c_We^2$. By \Cref{II:thm:ordering}(ii), $\kc-\kd\ge\frac12\thd e^2>c_We^2$, so $\kappa<\kc$ and $\cP_*(\kappa)>-\infty$ by \eqref{II:fun:kc}, and global minimizers of $\cP_\kappa$ exist by \Cref{II:fun:existence}. Let $\gamma$ be one. By \Cref{II:prop:localize} with $\eta'$, every support point $q$ satisfies $|\hat s(q)-1|<\eta'$, that is, $|q-\qd|<\eta'\delta_{\mathrm d}\le2d_0\eta'e^2=\eta_0e^2$. Hence
\begin{equation}\label{II:ext:eq-window}
 \supp\mu_\gamma\subset\cW_{\eta_0},\qquad |\kappa-\kd|\le\eta_0e^2 .
\end{equation}
By \Cref{II:prop:kkt}(c), $\gamma$ is a KKT point of $\cP_\kappa$. Thus \Cref{II:prop:window} applies to $\gamma$.

\proofstep{3}{Replica symmetry below the crossing.} Let $\kappa\in[\kd-c_We^2,\kd]$. By Step 2 and \Cref{II:prop:window}(d), every global minimizer equals $\1_{[q^*(\kappa),1]}$, and a global minimizer exists. Hence it is the unique global minimizer. Since $|\kappa-\kd|\le\eta_0e^2\le\eta_1'e^2$, \Cref{II:frsb:lem-rsfamily}(a) gives $|q^*(\kappa)-\qd|\le C_{\mathrm r}(\kd-\kappa)$. This proves (i).

\proofstep{4}{Full replica symmetry breaking above the crossing.} Let $\kappa\in(\kd,\kd+c_We^2)$ and let $\gamma$ be a global minimizer. By \Cref{II:prop:window}(d), $q_0<Q$, and by \Cref{II:prop:kkt}(c), $0<q_0$ and $Q<1$. By \eqref{II:ext:eq-window} and \Cref{II:prop:window}(a),(b), the support is $[q_0,Q]$, $D\equiv0$ and $S\equiv1$ on $[q_0,Q]$, $\gamma=\widetilde x$ on $[q_0,Q)$, $\gamma$ is continuously differentiable on $(q_0,Q)$ with $\gamma'=\widetilde\Sigma/(2\lambda\widetilde B)$, and
\[
 \mu_\gamma(\{q_0\})=\widetilde x(q_0)>\tfrac12x_{\mathrm f},\qquad \mu_\gamma(\{Q\})=1-\widetilde x(Q)>\tfrac14 .
\]
Since $\gamma$ is continuously differentiable on $(q_0,Q)$, the restriction of $\mu_\gamma$ to $(q_0,Q)$ has the density $\gamma'$, and $\mu_\gamma$ has no mass outside $[q_0,Q]$. This proves the decomposition of $\mu_\gamma$. The bounds on $\gamma'$ in \eqref{II:ext:eq-density} are \Cref{II:frsb:cor-densityscale}.

For the rates, \eqref{II:frsb:eq-width} and \Cref{II:frsb:lem-rsfamily}(b) give
\[
 c'e\tilde\ell\le-\tau(\kappa)\le\frac{C_{\mathrm r}(\kappa-\kd)}e,\qquad\text{hence}\qquad Q-q_0=e^2\tilde\ell\le\frac{C_{\mathrm r}}{c'}(\kappa-\kd).
\]
The mean $m$ of $\mu_\gamma$ lies in $[q_0,Q]$. For $t\in[q_0,Q]$, \eqref{II:frsb:eq-width} and \Cref{II:frsb:lem-rsfamily}(a) give, since $e^3\tilde\ell=e(Q-q_0)\le Q-q_0$,
\begin{align*}
 |t-\qd|&\le(Q-q_0)+|m-q^*(\kappa)|+|q^*(\kappa)-\qd|\\
 &\le\frac{(1+C')C_{\mathrm r}}{c'}(\kappa-\kd)+C_{\mathrm r}(\kappa-\kd)=:C_4(\kappa-\kd).
\end{align*}
Since $\|\gamma-\gamma_{\mathrm d}\|_{L^1}=\int|t-\qd|\dd\mu_\gamma(t)$ (Step 3 of the proof of \Cref{II:prop:localize}), this proves \eqref{II:ext:eq-rates} with $C\ge C_4$.

It remains to treat the atoms. By \eqref{II:ext:eq-rates}, $\supp\mu_\gamma\subset\cW_\eta$ with $\eta=C_4(\kappa-\kd)/e^2$. Let $\varepsilon>0$. By \Cref{II:frsb:lem-natcont}(b) there are $\eta(\varepsilon)\in(0,\eta_0]$ and $e(\varepsilon)>0$ such that $|\widetilde x(q)-x_{\mathrm f}|\le\varepsilon$ whenever $e<e(\varepsilon)$, the margin satisfies $|\kappa-\kd|\le\eta(\varepsilon)e^2$, the order parameter satisfies $\supp\mu_\gamma\subset\cW_{\eta(\varepsilon)}$, and $q\in[\qd-\eta(\varepsilon)e^2,Q]$. Put $\rho_{\mathrm a}(\varepsilon)=\min\{\eta(\varepsilon)/\max\{C_4,1\},e(\varepsilon)\}$. If $e<\rho_{\mathrm a}(\varepsilon)$ and $\kappa-\kd<\rho_{\mathrm a}(\varepsilon)e^2$, then $\eta\le\eta(\varepsilon)$ and $|\kappa-\kd|\le\eta(\varepsilon)e^2$, so these conditions hold, and $q_0,Q\in[\qd-\eta(\varepsilon)e^2,Q]$. Hence $|\mu_\gamma(\{q_0\})-x_{\mathrm f}|=|\widetilde x(q_0)-x_{\mathrm f}|\le\varepsilon$ and $|\mu_\gamma(\{Q\})-(1-x_{\mathrm f})|=|\widetilde x(Q)-x_{\mathrm f}|\le\varepsilon$. This proves (ii) with $c=\min\{c_W,\sigma_{\mathrm f}/(9d_0)\}$ and $C=\max\{C_{\mathrm r},C_4,4\sigma_{\mathrm f}/d_0\}$.
\end{proof}

The case $\kappa=\kd$ of part (i) is the uniqueness statement of \Cref{II:thm:main}(i) at the crossing itself. We record it separately.

\begin{corollary}\label{II:thm:uniqd}
Let $e_0$ be as in \Cref{II:thm:uniform}. For $0<e<e_0$, the crossing order parameter $\gamma_{\mathrm d}=\1_{[\qd,1]}$ is the unique global minimizer of $\cP_{\kd(2+e)}$.
\end{corollary}

\begin{proof}
Apply \Cref{II:thm:uniform}(i) with $\kappa=\kd$; here $q^*(\kd)=\qd$ by \Cref{II:prop:crossing}(ii).
\end{proof}

Part (i) of \Cref{II:thm:uniform} is the analogue of the replica symmetry of the Parisi measure on the replica-symmetric side of the de Almeida--Thouless line of the SK model, which was proved in various regions in the works cited in \Cref{II:sec:intro}. Those proofs use the strict convexity of the Parisi functional, through which the first-order conditions characterize the minimizer. Without convexity (see \Cref{II:sec:intro-problem}), part (i) rests instead on the localization of every global minimizer (\Cref{II:prop:localize}) and on \Cref{II:prop:window}(d).

As noted in \Cref{II:sec:intro-ideas}, the argument of this chapter follows the near-critical argument of Zhou for the SK model \cite{ZhouFRSB}. There the Parisi measure is close to $\delta_0$ for inverse temperatures slightly above the critical value, and this closeness makes an auxiliary function built from the self-consistency function positive at the right end of every gap that starts near the origin, which the optimality conditions forbid. In \cite{LopattoFRSB}, the first-order conditions at the endpoints of a hypothetical gap are combined with a sign condition inside the gap (\cite[Propositions~4.1 and~5.1]{LopattoFRSB} for a gap starting at the origin, and \cite[Propositions~9.1 and~9.2]{LopattoFRSB} for the other gaps). Here the sign condition concerns the local curvature $\widetilde\Sigma$ (\Cref{II:frsb:lem-gapint}(a)). The three differences from these works are listed in \Cref{II:sec:intro-ideas}, and all three concern this chapter. In the SK model at zero external field, to which the third refers, the support starts at $0$, which carries no mass, and the only atom is at the top of the support \cite{ZhouFRSB,LopattoFRSB}.

\chapter{Proofs of the main theorems}\label{II:sec:proofs}

We now assemble the results of \Cref{II:sec:functional,II:sec:rs,II:sec:apriori,II:sec:depth,II:sec:compact,II:sec:flat,II:sec:frsb}. In the proofs of \Cref{II:thm:compact,II:thm:flat}, $\Theta$ is an arbitrary compact interval as in \Cref{II:rs:rem-Theta}; by \Cref{II:thm:ordering}(iii) the margins $\kappa_e(\theta)$, $\theta\in\Theta$, lie below $\kc(2+e)$ by at least $\frac12e^2\min\Theta$ for all small $e$. The proof of \Cref{II:thm:main} uses the window $\Theta=[\thd/2,2\thd]$ fixed in \Cref{II:sec:frsb}. We first record the order in which the results are proved, to make clear that no step uses a later conclusion.

\section{The logical order}\label{II:proofs:ss-order}

The argument proceeds in the following order.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em]
\item \emph{Foundations} (\Cref{II:sec:functional}). The finite-cutoff Parisi equation and its regularity, the generator identities, the law of the diffusion, the first-order (obstacle) conditions and the gap principle, the existence of minimizers below $\kc$, and the zero-temperature functional. These hold for each fixed $\alpha$ and involve no asymptotics. (\Cref{II:fun:sec:value,II:fun:sec:thresholds} are proved in Part~I, \Cref{I:sec:hardwall}, which uses only \Cref{II:fun:sec:gauss,II:fun:sec:def,II:fun:sec:reg,II:fun:sec:gen,II:fun:sec:kkt} and \Cref{II:app:functional} of this part.)
\item \emph{Replica-symmetric analysis and thresholds} (\Cref{II:sec:rs}). The crossing asymptotics of \Cref{II:prop:crossing}, the dual certificate and the ordering of \Cref{II:thm:ordering}, and the cubic lower bound on $\kRS-\kc$ of \Cref{II:thm:cubic}. These concern replica-symmetric order parameters and explicit trial functions only.
\item \emph{A priori bounds} (\Cref{II:sec:apriori}). For exact global minimizers at $\kappa_e(\theta)$, $\theta\in\Theta$: the top-gap lower bound \Cref{II:thm:gapD} and the upper bounds \Cref{II:thm:upper}.
\item \emph{Bounded depth} (\Cref{II:sec:depth}). \Cref{II:thm:depth} uses (1) and (3).
\item \emph{Compactness} (\Cref{II:sec:compact}). \Cref{II:thm:T1} uses (1), (3), and (4). The top-jump bound \Cref{II:thm:topjump} is global; it does not presuppose that the minimizer is close to a replica-symmetric order parameter.
\item \emph{Flat limit} (\Cref{II:sec:flat}). The compact-class expansion \Cref{II:thm:compactexp} holds on $\cK(d_1,S)$ for fixed $d_1,S$, uniformly in $\theta\in\Theta$. Flat uniqueness, \Cref{II:thm:flatuniq}, is a statement about the limiting functional alone. The stability estimate \Cref{II:flat:cor-nearmin} combines the two, uniformly in $\theta$ near $\thd$.
\item \emph{Local analysis} (\Cref{II:sec:frsb}), with $\Theta=[\thd/2,2\thd]$. The obstacle of the crossing order parameter and the replica-symmetric family use (2). Natural-scale continuity uses the rescaled theory of (6). Localization (\Cref{II:prop:localize}) uses (5) and, through \Cref{II:ext:cor-flat}, (6). Window rigidity (\Cref{II:prop:window}) is a statement about KKT points in a small window. Together they give \Cref{II:thm:uniform}.
\end{enumerate}
Every depth, mass, and top-gap bound in (3)--(5) is proved for exact global minimizers. None is claimed for near-minimizers; see \Cref{II:rem:nearmin}.

\section{Proof of the threshold theorem}

\begin{proof}[Proof of \Cref{II:thm:thresholds}]
The expansion of $\kRS-\kd$ is \Cref{II:prop:crossing}(iii). The upper bound $\kRS-\kc\le Ce^3$ is \Cref{II:thm:ordering}(i), and the lower bound $\kRS-\kc\ge ce^3$ is \Cref{II:thm:cubic}. The expansion of $\kc-\kd$ is \Cref{II:thm:ordering}(iv). Taking $e_0$ to be the smallest of the three thresholds proves the theorem.
\end{proof}

\section{Proof of the uniform compactness theorem}

\begin{proof}[Proof of \Cref{II:thm:compact}]
Fix a compact interval $\Theta\subset(0,\infty)$. As recorded in \Cref{II:rs:rem-Theta}, the results of \Cref{II:sec:apriori,II:sec:depth,II:sec:compact} hold for every such interval, with constants depending on $\Theta$ only through $\theta_\pm$; the condition that $\thd$ lies in the interior of $\Theta$ is used only from \Cref{II:flat:ss-conv-cross} on. Let $e_0$ be the smallest of the thresholds in \Cref{II:thm:upper,II:thm:depth,II:thm:T1}, and let $\gamma$ be a global minimizer of $\cP_{\kappa_e(\theta)}$ with $\theta\in\Theta$ and $0<e<e_0$. \Cref{II:thm:upper} gives $d\le\Dtop$ and $\ell_0\le L$. \Cref{II:thm:depth} gives $s_0\le S_*$, and $s_0\le1/(4c_w^2)$ if $\gamma$ is not replica symmetric. \Cref{II:thm:T1} gives $\ell_0\ge\ellmin$, $\gamma(Q-)\le m_*$, and $d>d_1$. All constants depend only on $\Theta$.
\end{proof}

\section{Proof of the flat-limit theorem}

\begin{proof}[Proof of \Cref{II:thm:flat}]
The uniqueness statement and the cubic modulus are \Cref{II:thm:flatuniq}. They hold for every normalized profile with bounded support that equals one on a neighborhood of zero. The expansion is \Cref{II:thm:compactexp}, combined with the scaling identity \eqref{II:flat:eq-scaling}, which expresses the first-order correction $\cP^{(1)}(\zeta)$ as the flat functional of the normalized profile at the parameter $t=2\phi_0\sqrt{\ell_0}$, plus an explicit function of $\ell_0$. By \Cref{II:rs:rem-Theta}, \Cref{II:thm:compactexp} holds for every compact interval $\Theta\subset(0,\infty)$.
\end{proof}

\section{Proof of the full replica symmetry breaking theorem}

\begin{proof}[Proof of \Cref{II:thm:main}]
Let $e_0,c,C$ be the numerical constants of \Cref{II:thm:uniform}. Part (i) of \Cref{II:thm:main} is \Cref{II:thm:uniform}(i); at $\kappa=\kd$ it is \Cref{II:thm:uniqd}. For part (ii), let $\kappa\in(\kd,\kd+ce^2)$. By \Cref{II:thm:uniform}(ii), global minimizers of $\cP_\kappa$ exist, and every global minimizer $\gamma$ has support $[q_0,Q]$ with $0<q_0<Q<1$, which is (a). It is continuously differentiable on $(q_0,Q)$ with $ce^{-2}\le\gamma'\le Ce^{-2}$ by \eqref{II:ext:eq-density}, which is (b); consequently $\mu_\gamma((q_0,Q))$ is of order $(Q-q_0)/e^2$ (\Cref{II:frsb:cor-densityscale}). Its atoms are $\mu_\gamma(\{q_0\})=\widetilde x(q_0)>\frac12x_{\mathrm f}$ and $\mu_\gamma(\{Q\})=1-\widetilde x(Q)>\frac14$, and the last assertion of \Cref{II:thm:uniform}(ii) gives their convergence to $x_{\mathrm f}$ and $1-x_{\mathrm f}$ as $e\to0$ and $(\kappa-\kd)/e^2\to0$, uniformly over global minimizers. The formula $x_{\mathrm f}=\frac12-c_0/(4B_V)\in(0,\frac14)$ is \Cref{II:frsb:lem-flatconst}. This proves (c). Finally (d) is \eqref{II:ext:eq-rates}.
\end{proof}

The constants in \Cref{II:thm:main,II:thm:thresholds}, and the function $\rho_{\mathrm a}$ of \Cref{II:thm:uniform}, are numerical; those in \Cref{II:thm:compact} depend only on $\Theta$.

\appendix
\addtocontents{toc}{\protect\addvspace{10pt plus 2pt}\protect\noindent\protect\textsc{Appendices to Part~II}\protect\par}

\chapter{Regularity of the Parisi equation}\label{II:app:functional}

This appendix proves \Cref{II:lem:regularity,II:fun:diffusion,II:fun:control}, together with the coefficient-continuity identity of \Cref{II:appA:diff}, which is used in \Cref{II:fun:colehopf}, \Cref{II:prop:kkt} and \Cref{II:fun:quad}. The argument has three stages. First, for step coefficients, the solution is an explicit composition of Gaussian integrals (\Cref{II:appA:sec:rec,II:appA:sec:step}); this gives smoothness, the signs, and polynomial bounds whose constants do not depend on the number of steps. Second, a Feynman--Kac representation of the difference of two solutions gives Lipschitz dependence on the coefficient in $L^1$ for every spatial derivative. This defines the solution for general coefficients and transfers all properties to it (\Cref{II:appA:sec:cont,II:appA:sec:ito}); \Cref{II:appA:sec:control} proves the control representation. Third, the expansion at $-\infty$ is derived from the martingale $\psi$ (\Cref{II:appA:sec:asym}), using \Cref{II:lem:generator,II:lem:sandwich}, whose proofs do not use \Cref{II:lem:regularity}(e). Throughout, $C$ and $p$ denote constants that may change from line to line; their dependence is stated in each section.

For the Sherrington--Kirkpatrick datum $\log\cosh$, the construction through step coefficients and the Cole--Hopf transformation, and the passage to general coefficients by a limit in $L^1$, are standard \cite{Parisi1980Sequence,Guerra2003,Talagrand2006,TalagrandVolII,PanchenkoBook,JagannathTobasco2016,AuffingerChenProperties}. El Alaoui and Sellke carried them out for the present terminal datum $\log\Phi$, which is concave and decreases quadratically at $-\infty$; their results are recalled after \Cref{II:lem:regularity}. This appendix adds three things: the strict signs in \Cref{II:lem:regularity}(c), including $v_x<0$; the expansion (e) at $-\infty$; and the bound (f) for every derivative with a polynomial weight on the whole line, where \cite[Proposition~13]{ElAlaouiSellke2022} bounds the difference for $x$ in bounded sets. We therefore give the whole argument.

We use three standard facts (see \cite{KaratzasShreve1991}). The first is It\^o's formula for a function that is $C^{1,2}$ on $[s,t]\times\R$, applied to a continuous semimartingale. The second is the Feynman--Kac formula. Let $Y$ solve $\dd Y_q=\beta(q,Y_q)\dd q+\dd B_q$ on $[s,t]$ with $\beta$ Lipschitz in $y$ and of linear growth, so that $\E\sup_{[s,t]}|Y|^p<\infty$ for all $p$. Let $\varphi$ be continuous on $[s,t]\times\R$ and $C^{1,2}$ on each $[t_{i-1},t_i]\times\R$ for a finite partition of $[s,t]$, and suppose that $\varphi_q+\frac12\varphi_{yy}+\beta\varphi_y+\mathcal V\varphi=\mathcal F$ there, with $\mathcal V$ bounded and with $\varphi,\varphi_y,\mathcal F$ of polynomial growth. Then
\begin{equation}\label{II:appA:FK}
\varphi(s,y)=\E\Big[\varphi(t,Y_t)\e^{\int_s^t\mathcal V(q,Y_q)\dd q}-\int_s^t\e^{\int_s^q\mathcal V(q',Y_{q'})\dd q'}\mathcal F(q,Y_q)\dd q\Big],\qquad Y_s=y .
\end{equation}
This follows from It\^o's formula for $\e^{\int_s^q\mathcal V}\varphi(q,Y_q)$ on each $[t_{i-1},t_i]$, since the stochastic integral has an integrand of polynomial growth and is therefore a true martingale. The third fact is a Gronwall comparison of two diffusions. Let $Y$ and $Y'$ solve $\dd Y=\beta(q,Y)\dd q+\dd B$ and $\dd Y'=\beta'(q,Y')\dd q+\dd B$ on $[s,t]$ with $Y_s=Y'_s$, where $\beta'$ is Lipschitz in $y$ with constant $L$ and $|\beta'(q,y)-\beta(q,y)|\le\Delta(q)(1+|y|)$. Then $|Y'_q-Y_q|\le\int_s^qL|Y'-Y|+\int_s^q\Delta\,(1+|Y|)$, and Gronwall's inequality gives
\begin{equation}\label{II:appA:gronwall}
\sup_{[s,t]}|Y'-Y|\le\e^{L(t-s)}\Big(1+\sup_{[s,t]}|Y|\Big)\int_s^t\Delta(q)\dd q .
\end{equation}

\section{One Gaussian step}\label{II:appA:sec:rec}

\begin{lemma}\label{II:appA:rec}
Let $g\in C^1(\R)$ be concave and nondecreasing, with $g'$ Lipschitz with constant $K$, $g\le0$, and $g(x)\ge-C_g(1+x^2)$. Let $m\ge0$, $s>0$, $w=\cT_{m,s}g$ and $Y=x+\sqrt s\,G$.
\begin{enumerate}[label=(\roman*)]
\item $w\in C^\infty(\R)$, $\E g(Y)\le w(x)\le0$, and $w$ is concave and nondecreasing with $w'$ Lipschitz with constant $K$. If $g'>0$, then $w'>0$.
\item Let $\nu_x$ be the law with density proportional to $\e^{mg(y)}\phi_s(y-x)$, and write $\E_\nu$ and $\Var_\nu$. Then $w'(x)=\E_\nu[g'(Y)]$ and $-w''(x)=\E_\nu[-g''(Y)]-m\Var_\nu[g'(Y)]$, where $g''$ is the almost everywhere derivative of $g'$. Moreover $0\le w'(x)\le C_g(3+2s)+K|x|$.
\item If $g\in C^k$ and $|g^{(j)}(y)|\le L(1+|y|)^{p}$ for $1\le j\le k$, then $|w^{(j)}(x)|\le L'(1+|x|)^{p'}$ for $1\le j\le k$, where $L',p'$ depend only on $L,p,k,m,s,K,C_g$ and remain bounded for $m$ and $s$ in bounded sets. As $s\downarrow0$, $\partial_x^j\cT_{m,s}g\to g^{(j)}$ locally uniformly for $0\le j\le k$; for $j\le1$ this holds without the extra hypothesis.
\item The function $(s,x)\mapsto\cT_{m,s}g(x)$ is $C^\infty$ on $(0,\infty)\times\R$ and satisfies $\partial_s\cT_{m,s}g=\frac12\big(\partial_{xx}+m(\partial_x\cdot)^2\big)\cT_{m,s}g$.
\end{enumerate}
\end{lemma}

\begin{proof}
Take $m>0$; the case $m=0$ is the heat equation and is simpler. Since $0<\e^{mg}\le1$, the function $\e^{mw(x)}=\int \e^{mg(y)}\phi_s(y-x)\dd y$ is positive and $C^\infty$ in $(s,x)$ for $s>0$, and it solves the heat equation $\partial_s\e^{mw}=\frac12\partial_{xx}\e^{mw}$; this gives (iv) and smoothness. Jensen's inequality gives $w\ge\E g(Y)$, and $g\le0$ gives $w\le0$. Concavity of $w$ follows from Pr\'ekopa's theorem that the marginal of a log-concave function is log-concave \cite[Theorem~6]{Prekopa1973}, because $(x,y)\mapsto mg(y)+\log\phi_s(y-x)$ is jointly concave. Integrating by parts in $y$ (the function $\e^{mg}$ is $C^1$ with $\e^{mg}\le1$, and $mg'\e^{mg}$ has linear growth) gives $\partial_x\e^{mw}=\E[mg'(Y)\e^{mg(Y)}]$, which is the formula for $w'$. A second integration by parts, valid since $g'\e^{mg}$ is locally Lipschitz, gives the formula for $w''$. Then $w'\ge0$, $w'>0$ if $g'>0$, and $-w''\le\E_\nu[-g'']\le K$; also $-w''\ge0$ by concavity. By concavity and $w\le0$,
\[
w'(0)\le w(0)-w(-1)\le-\E g(-1+\sqrt s\,G)\le C_g(2+s),
\]
and $w'(x)\le w'(0)+K|x|$ for $x<0$, while $w'(x)\le w'(0)$ for $x\ge0$.

For (iii), the density of $\nu_x$ is $\e^{-U}$ with $U(y)=-mg(y)+(y-x)^2/(2s)+\mathrm{const}$, and $U'$ is Lipschitz with $s^{-1}\le U''\le s^{-1}+mK$ almost everywhere. Let $y^*$ be the minimizer of $U$. Then $y^*=x+smg'(y^*)$, so $x\le y^*\le x+smg'(x)$ by monotonicity of $g'$, and $|y^*|\le C(1+|x|)$, since $0\le g'(x)\le2C_g+K|x|$ by concavity of $g$, as in (ii). The bounds on $U''$ give $\e^{-U(y^*)}\sqrt{2\pi/(s^{-1}+mK)}\le1$ and $\e^{-U(y)}\le \e^{-U(y^*)}\e^{-(y-y^*)^2/(2s)}$, hence $\E_\nu|Y-y^*|^{p}\le C_{p}(1+mKs)^{1/2}s^{p/2}$ and $\E_\nu|Y|^{p}\le C(1+|x|)^{p}$. Differentiating $\E_\nu[F(Y)]=\E[F(Y)\e^{mg(Y)}]/\E[\e^{mg(Y)}]$ in $x$ gives
\[
\frac{\dd}{\dd x}\E_\nu[F(Y)]=\E_\nu[F'(Y)]+m\Cov_\nu\big(F(Y),g'(Y)\big).
\]
Starting from $w'=\E_\nu[g']$ and iterating, $w^{(j)}$ is a finite sum of products of $\nu_x$-expectations of monomials in $g'(Y),\dots,g^{(j)}(Y)$, with coefficients that are polynomials in $m$. The moment bound gives the claimed polynomial bound. As $s\downarrow0$, $\nu_x$ converges to the point mass at $x$ locally uniformly in $x$, by the bounds on $y^*$ and on $\E_\nu|Y-y^*|^2$, and dominated convergence in the same representations gives the convergence of derivatives; when $\nu_x$ is replaced by the point mass, the representation of $w^{(j)}$ becomes $g^{(j)}(x)$.
\end{proof}

\section{Step order parameters}\label{II:appA:sec:step}

Let $\gamma\in\cU_r$ be a step order parameter with grid $0=t_0<\dots<t_n=r$, and let $|\kappa|\le K_0$. In this section $C$ and $p$ depend only on $r$, $K_0$, and the order of differentiation, unless stated otherwise.

\emph{Smoothness and the equation.} The datum $f_r$ satisfies the hypotheses of \Cref{II:appA:rec} with $K=(1-r)^{-1}$. Indeed, with $z=(x-\kappa)/\sqrt{1-r}$, $f_r'=R(z)/\sqrt{1-r}>0$ and $-f_r''=V(z)/(1-r)\in(0,(1-r)^{-1})$ by \Cref{II:fun:gauss}(a), and $f_r(x)\ge-C(1+x^2)$ by \Cref{II:fun:gauss}(c). Moreover all derivatives of $f_r$ have polynomial growth, because $(\log\Phi)'=R$, $R'=-R(z+R)$, and $0<R(z)\le|z|+2$ by \Cref{II:fun:gauss}(b). Applying \Cref{II:appA:rec} block by block from $t_n=r$ backwards, $u(t_j,\cdot)$ satisfies the same hypotheses with the same $K$, and $u(q,\cdot)$ is $C^\infty$ with polynomially bounded derivatives, with constants that may depend on the grid. By \Cref{II:appA:rec}(iii),(iv), $u$ is $C^\infty$ on each $[t_{j-1},t_j)\times\R$, all its $x$-derivatives are continuous on $[0,r]\times\R$ (including across grid points), and \eqref{II:fun:pde} holds classically on each open block. Integrating in $q$ gives the integrated equation of \Cref{II:lem:regularity}(a).

\emph{Zeroth and first order bounds.} By \Cref{II:appA:rec}(i) and the semigroup property of the heat kernel, $\E f_r(x+\sqrt{r-q}\,G)\le u(q,x)\le0$ and $0\le c\le(1-r)^{-1}$. Since $\E f_r(x+\sqrt{r-q}\,G)\ge-C(1+x^2)$, the quadratic lower bound holds at every grid point with a constant independent of the grid, and \Cref{II:appA:rec}(ii) applied at each step gives $0<b(q,x)\le C(1+|x|)$. Hence the drift $\gamma b$ is Lipschitz in $x$ with constant $(1-r)^{-1}$ and of linear growth with a constant $C$, and the diffusion $X^{s,x}$ satisfies $\E\sup_{[s,r]}|X^{s,x}|^p\le C(1+|x|^p)$ by Gronwall's inequality.

\emph{Signs.} On each constant block the identities of \Cref{II:lem:generator}(a) hold classically; their derivation there uses only \eqref{II:fun:pde} and $\lambda'=-\gamma$. In particular
\[
\cL b=0,\qquad \cL c_x=3\gamma c\,c_x,\qquad \cL(1-v)-\frac\gamma\lambda\,v\,(1-v)=0,\qquad \cL v+\frac\gamma\lambda(1-v)\,v=0 .
\]
We apply \eqref{II:appA:FK} along $X^{q,x}$ on $[q,r]$ to these identities; the potentials are bounded because $0\le c\le(1-r)^{-1}$, $\lambda\ge1-r$, and hence $0\le v\le(1-r)^{-1}$. For $b$, $\cL b=0$ gives $b(q,x)=\E b(r,X^{q,x}_r)$. Put $Z^{q,x}=(X^{q,x}_r-\kappa)/\sqrt{1-r}$. Since $(1-v)(r,\cdot)=1-V(Z^{q,x})>0$, the identity for $1-v$ gives $1-v(q,x)=\E\big[(1-V(Z^{q,x}))\exp(-\int_q^r\frac\gamma\lambda v)\big]>0$. Consequently $0\le v<1$ on $[0,r]\times\R$, so that $\int_q^r\frac\gamma\lambda v\le\frac r{1-r}$ along every path, and the identity for $v$ has the nonnegative potential $\frac\gamma\lambda(1-v)$. Hence
\begin{equation}\label{II:appA:vbounds}
v(q,x)\ge\E\,V(Z^{q,x}),\qquad 1-v(q,x)\ge \e^{-r/(1-r)}\,\E\big[1-V(Z^{q,x})\big].
\end{equation}
For $c_x$, the identity $\cL c_x-3\gamma c\,c_x=0$ with the potential $-3\gamma c\in[-3(1-r)^{-1},0]$ and the terminal value $c_x(r,\cdot)=V'(z)(1-r)^{-3/2}<0$ give
\begin{equation}\label{II:appA:cxbound}
\E\,c_x(r,X^{q,x}_r)\le c_x(q,x)\le \e^{-3r/(1-r)}\,\E\,c_x(r,X^{q,x}_r)<0 .
\end{equation}

\emph{Uniform polynomial bounds.} Write $u^{(k)}=\partial_x^ku$. Differentiating \eqref{II:fun:pde} $k\ge3$ times gives
\[
\partial_qu^{(k)}+\tfrac12u^{(k+2)}+\gamma b\,u^{(k+1)}-k\,\gamma\,c\,u^{(k)}+\frac\gamma2\sum_{j=2}^{k-2}\binom kj u^{(j+1)}u^{(k-j+1)}=0 ,
\]
because in $\partial_x^k(u_x^2)=\sum_{j=0}^k\binom kju^{(j+1)}u^{(k-j+1)}$ the terms $j=0$ and $j=k$ equal $2bu^{(k+1)}$ together, and the terms $j=1$ and $j=k-1$ equal $-2kc\,u^{(k)}$ together. The potential $-k\gamma c$ lies in $[-k(1-r)^{-1},0]$, and the sum involves only the orders $3,\dots,k-1$. Since $u^{(2)}=-c$ is bounded, and $|u^{(3)}|=|c_x|\le\E|c_x(r,X_r)|\le C(1+|x|^p)$ by \eqref{II:appA:cxbound}, induction on $k$ with \eqref{II:appA:FK} and the moment bounds gives $|u^{(k)}(q,x)|\le C_k(1+|x|^{p_k})$ with $C_k,p_k$ independent of the grid. The growth bound of \Cref{II:lem:regularity}(b) for $u$ follows from $u\ge\E f_r(x+\sqrt{r-q}\,G)$ and $f_r(y)\ge-C(1+y^2)$.

\emph{Behavior at $+\infty$.} Let $t=x-\kappa\ge0$ and $Z=(t+\sqrt{r-q}\,G)/\sqrt{1-r}$. By \Cref{II:fun:gauss}(c), $\log\Phi(z)\ge-2\Phi(-z)-(z^2+2)\1_{\{z<0\}}$ for all $z$; for $z<0$ we also use $\log(1+|z|)\le\frac12(1+z^2)$ and $\Phi(-z)\ge\frac12$. Now $\E\Phi(-Z)=\Phi(-t/\sqrt{1-q})\le \e^{-t^2/(2(1-q))}$, and by the Cauchy--Schwarz inequality
\[
\E\big[(Z^2+2)\1_{\{Z<0\}}\big]\le C(1+t^2)\Prob(Z<0)^{1/2}\le C(1+t^2)\e^{-t^2/(4(1-q))},
\]
because $\Prob(Z<0)=\Phi(-t/\sqrt{r-q})\le \e^{-t^2/(2(1-q))}$. Since $(1+t^2)\e^{-t^2/8}$ is bounded and $1-q\le1$, we obtain $0\ge u(q,x)\ge\E f_r(x+\sqrt{r-q}\,G)\ge-C\e^{-t^2/(8(1-q))}$.

\emph{Translation.} The recursion \eqref{II:fun:recursion} commutes with translations in $x$, and $f_r$ depends on $x-\kappa$ only.

This proves \Cref{II:lem:regularity}(a)--(d) and (g) for step order parameters.

\section{Continuity in the order parameter and the general case}\label{II:appA:sec:cont}

The next identity is the basic tool: it expresses the difference of two solutions with the same terminal datum through the difference of the coefficients. We state it for the class $\mathfrak F$ of terminal data of \Cref{II:fun:control}. For models of Sherrington--Kirkpatrick type it appears in the proof of \cite[Lemma~14]{JagannathTobasco2016}, and for the present datum in the proof of \cite[Proposition~13]{ElAlaouiSellke2022}.

\begin{lemma}\label{II:appA:diff}
Let $f\in\mathfrak F$, let $\xi,\widetilde\xi\le M$ be nonnegative nondecreasing step functions on $[0,T)$, and put $U=\Upsilon_{\xi,f}$ and $\widetilde U=\Upsilon_{\widetilde\xi,f}$. Let $Y$ solve
\[
\dd Y_t=\beta(t,Y_t)\dd t+\dd B_t\quad(q\le t\le T),\qquad Y_q=x,\qquad \beta=\tfrac12\widetilde\xi\,(\widetilde U_x+U_x).
\]
Then
\begin{equation}\label{II:appA:diffid}
\begin{split}
\widetilde U(q,x)-U(q,x)
 &=\frac12\E\int_q^T(\widetilde\xi-\xi)(t)\,U_x(t,Y_t)^2\dd t,
\\
|\widetilde U(q,x)-U(q,x)|&\le C(1+x^2)\|\widetilde\xi-\xi\|_{L^1(0,T)},
\end{split}
\end{equation}
where $C$ depends only on $T$, $M$, $C_f$, and $\Lip(f')$. The identity also holds for $T=r$, $f=f_r$, and general $\xi=\gamma$, $\widetilde\xi=\widetilde\gamma$ in $\cU_r$, with $U=u_\gamma$ and $\widetilde U=u_{\widetilde\gamma}$ (see the end of this section). For the quadratic datum $f_k(x)=-\frac12(k-x)_+^2$, which belongs to $\mathfrak F$ with $\Lip(f_k')=1$ and $C_{f_k}\le1+k^2$, the bound shows that $\xi\mapsto\Upsilon_{\xi,f_k}(q,x)$ is Lipschitz for the $L^1$ distance on nondecreasing step functions bounded by $M$, uniformly for $k$ in bounded sets, and therefore extends uniquely and continuously to all nondecreasing $\xi:[0,T)\to[0,M]$.
\end{lemma}

\begin{proof}
The one-step bounds of \Cref{II:appA:rec} give $0\le-U_{xx},-\widetilde U_{xx}\le\Lip(f')$ for $q<T$ and $0\le U_x,\widetilde U_x\le C(1+|x|)$, uniformly in the grids. Indeed, both solutions lie between the heat evolution of $f$ and zero, so the quadratic lower bound, and with it the constant $C_g$ of \Cref{II:appA:rec}(ii), remains uniform through the recursion. Thus $\beta$ is Lipschitz in $y$ with constant $M\Lip(f')$, has linear growth, and $\E\sup_{q\le t\le T}|Y_t|^p\le C_p(1+|x|^p)$. On each open block of a common refinement of the two grids, subtracting the equations and using $\widetilde U_x^2-U_x^2=(\widetilde U_x+U_x)(\widetilde U_x-U_x)$ gives
\[
w_q+\tfrac12w_{xx}+\beta w_x
 =-\tfrac12(\widetilde\xi-\xi)U_x^2,\qquad w=\widetilde U-U,\quad w(T,\cdot)=0.
\]
Apply \eqref{II:appA:FK} with $\mathcal V=0$ on $[q,T-\varepsilon]$, and let $\varepsilon\downarrow0$. The common terminal datum, the continuity of $w$ up to $T$, and the quadratic bounds make the terminal term vanish by dominated convergence. This gives the identity, and the linear bound on $U_x$ together with the second-moment bound on $Y$ gives the estimate. For $f_k$, the bounds $\Lip(f_k')=1$ and $f_k(x)\ge-\frac12(|k|+|x|)^2\ge-(1+k^2)(1+x^2)$ are direct, and the extension follows from the density of nondecreasing step functions bounded by $M$ among nondecreasing functions bounded by $M$ (left-endpoint approximations over fine partitions).
\end{proof}

\emph{Proof of \Cref{II:lem:regularity}(f) for step order parameters.} Let $\gamma,\widetilde\gamma\in\cU_r$ be step order parameters and $\varepsilon=\|\widetilde\gamma-\gamma\|_{L^1}$. The case $k=0$ is \Cref{II:appA:diff} with $T=r$ and $f=f_r$. Keep its polarized drift $\beta=\frac12\widetilde\gamma(b_{\widetilde\gamma}+b_\gamma)$, and write $W_k=\partial_x^k(u_{\widetilde\gamma}-u_\gamma)$, $b=b_\gamma$, $c=c_\gamma$, and $\widetilde c=c_{\widetilde\gamma}$. Differentiating the equation for $W_0$ $k\ge1$ times with the Leibniz rule, the term $\beta\,\partial_xW_0$ produces $\beta W_{k+1}+k\beta_xW_k+\sum_{j=2}^k\binom kj(\partial_x^j\beta)W_{k-j+1}$. This gives the single induction formula
\begin{equation}\label{II:appA:Wk}
\big(\partial_q+\tfrac12\partial_{xx}+\beta\partial_x+k\beta_x\big)W_k
 =-\tfrac12(\widetilde\gamma-\gamma)\,\partial_x^k(b^2)
   -\sum_{j=2}^k\binom kj(\partial_x^j\beta)\,W_{k-j+1}.
\end{equation}
The sum is empty for $k=1$ and otherwise contains only $W_i$ with $i<k$. Moreover $\beta_x=-\frac12\widetilde\gamma(\widetilde c+c)\le0$. The uniform polynomial bounds of \Cref{II:appA:sec:step} therefore imply that the right-hand side of \eqref{II:appA:Wk} is bounded by
\[
C(1+|x|^p)\Big(|\widetilde\gamma-\gamma|(q)+\sum_{i<k}|W_i(q,x)|\Big).
\]
Since $W_k(r,\cdot)=0$, \eqref{II:appA:FK} along the diffusion with drift $\beta$ applies with the potential $k\beta_x\le0$, so the exponential weight is at most one. The moment bound and induction on $k$ give
\[
|W_k(q,x)|\le C_k\,\varepsilon\,(1+|x|^{p_k}).
\]
For $k=1$ the forcing is $-(\widetilde\gamma-\gamma)bb_x=(\widetilde\gamma-\gamma)bc$, which has linear growth because $c$ is bounded; thus $p_1=1$, while $p_0=2$ comes from \Cref{II:appA:diff}.

\emph{Diffusions.} For step order parameters $\gamma,\widetilde\gamma\in\cU_r$ and diffusions driven by the same Brownian motion, the drift $\widetilde\gamma b_{\widetilde\gamma}$ is Lipschitz in $y$ with constant $(1-r)^{-1}$, and
\[
|\widetilde\gamma b_{\widetilde\gamma}-\gamma b_\gamma|(t,y)\le|\widetilde\gamma-\gamma|(t)\,|b_{\widetilde\gamma}(t,y)|+|b_{\widetilde\gamma}-b_\gamma|(t,y)\le C\big(|\widetilde\gamma-\gamma|(t)+\varepsilon\big)(1+|y|)
\]
by the growth bound on $b_{\widetilde\gamma}$ and the case $k=1$ of (f). By \eqref{II:appA:gronwall}, $\sup_{[s,r]}|\widetilde X^{s,x}-X^{s,x}|\le C\varepsilon(1+\sup_{[s,r]}|X^{s,x}|)$, and \Cref{II:fun:diffusion}(b) follows for step order parameters.

\emph{General order parameters.} Step order parameters are dense in $\cU_r$ for the $L^1$ distance. For instance, if $0=t_0<\dots<t_N=1$ is a partition containing $r$ and $\gamma_n(q)=\gamma(t_j)$ on $[t_j,t_{j+1})$, then $\gamma_n\in\cU_r$ and $\|\gamma_n-\gamma\|_{L^1}\le\sum_j(t_{j+1}-t_j)(\gamma(t_{j+1})-\gamma(t_j))$, which is at most the mesh. By (f) for step order parameters, for every sequence of step order parameters $\gamma_n\to\gamma$ in $L^1$ the functions $\partial_x^ku_{\gamma_n}$ form a Cauchy sequence for the weighted norms $\sup_{[0,r]\times\R}|\cdot|/(1+|x|^{p_k})$, and two such sequences can be interleaved, so the limit does not depend on the sequence. This defines $u_\gamma(\cdot,\cdot\,;\kappa)$, shows that its $x$-derivatives are the limits of the $x$-derivatives and are continuous on $[0,r]\times\R$, and proves (f) for general order parameters. The pointwise bounds $0\le c\le(1-r)^{-1}$ and $0\le b\le C(1+|x|)$ pass to the limit, so the drift $\gamma b_\gamma$ is Lipschitz in $x$ with constant $(1-r)^{-1}$ and has linear growth. Together with (f) for $k\le1$, the argument given above for step order parameters therefore proves \Cref{II:fun:diffusion}(b) for all $\gamma,\widetilde\gamma\in\cU_r$; in particular the diffusions of step approximations converge to the diffusion of the limit. The estimates of (b), (d), and (g), the bounds \eqref{II:appA:vbounds}--\eqref{II:appA:cxbound} and the identity $b(q,x)=\E b(r,X^{q,x}_r)$ pass to the limit, because the right-hand sides are continuous under the convergence of the diffusions and the uniform moment bounds give uniform integrability. This proves (b)--(d), (g), and the strict signs in (c) for general $\gamma$: $b(q,x)=\E f_r'(X^{q,x}_r)>0$, $v>0$ and $1-v>0$ by \eqref{II:appA:vbounds}, and $c_x<0$ by \eqref{II:appA:cxbound}. The integrated equation in (a) passes to the limit since $\int_q^r|\gamma_n-\gamma|\,u_x^2\le C\|\gamma_n-\gamma\|_{L^1}(1+x^2)$. If $\gamma=m$ on $[s,t)$, choose the partitions to contain $s$ and $t$, so that $\gamma_n=m$ on $[s,t)$ and $u_{\gamma_n}(q,\cdot)=\cT_{m,t-q}u_{\gamma_n}(t,\cdot)$ for $q\in[s,t]$. Since $u_{\gamma_n}\to u$ locally uniformly, $0<\e^{mu_{\gamma_n}}\le1$, and $u_{\gamma_n}\ge-C(1+x^2)$ uniformly in $n$, dominated convergence gives $u(q,\cdot)=\cT_{m,t-q}u(t,\cdot)$ on $[s,t]$. This proves \Cref{II:fun:colehopf}(a) for general $\gamma$, and \Cref{II:appA:rec}(iii),(iv), applied to the function $u(t,\cdot)$, which is smooth with polynomially bounded derivatives, gives the smoothness statement of (a).

The identity \eqref{II:appA:diffid} extends to $\gamma,\widetilde\gamma\in\cU_r$ in the same way. Let $\gamma_n\to\gamma$ and $\widetilde\gamma_n\to\widetilde\gamma$ be step approximations in $\cU_r$, and let $Y^n$ be the diffusion of \Cref{II:appA:diff} for the pair $(\gamma_n,\widetilde\gamma_n)$. The left sides converge by (f). The drifts of $Y^n$ are Lipschitz with constant $(1-r)^{-1}$ and, by (b) and (f) with $k=1$, differ from $\beta=\frac12\widetilde\gamma(b_{\widetilde\gamma}+b_\gamma)$ by at most $C(|\widetilde\gamma_n-\widetilde\gamma|(t)+\varepsilon_n)(1+|y|)$, where $\varepsilon_n=\|\gamma_n-\gamma\|_{L^1}+\|\widetilde\gamma_n-\widetilde\gamma\|_{L^1}$. By \eqref{II:appA:gronwall}, $Y^n\to Y$ in every moment, uniformly on $[q,r]$. Since $|b_{\gamma_n}^2-b_\gamma^2|\le C\varepsilon_n(1+y^2)$ and $|\partial_y(b_\gamma^2)|\le C(1+|y|)$, the expectations $\E b_{\gamma_n}(t,Y^n_t)^2$ converge to $\E b_\gamma(t,Y_t)^2$ uniformly in $t$, and they are bounded uniformly in $n$ and $t$. Together with $\int_q^r|(\widetilde\gamma_n-\gamma_n)-(\widetilde\gamma-\gamma)|\le\varepsilon_n$, this shows that the right sides converge.

It remains to prove the Lipschitz bound on $\cP_\kappa$ and compactness. By \eqref{II:fun:entropy}, on $\cU_r$ the entropy term is $\frac12\int_0^r\lambda^{-1}+\frac12\log(1-r)$ with $\lambda\ge1-r$ and $|\lambda_{\widetilde\gamma}-\lambda_\gamma|\le\|\widetilde\gamma-\gamma\|_{L^1}$, so its variation is at most $\frac r{2(1-r)^2}\|\widetilde\gamma-\gamma\|_{L^1}$; the energy term is controlled by (f) with $k=0$ at $(0,0)$. Compactness of $\cU_r$ follows from Helly's selection theorem: a sequence in $\cU_r$ has a subsequence converging at every point to a nondecreasing function, which after right-continuous modification lies in $\cU_r$, and the convergence holds in $L^1$ by dominated convergence.

\section{It\^o's formula along the diffusion}\label{II:appA:sec:ito}

\emph{Proof of \Cref{II:fun:diffusion}.} Part (a) was shown in \Cref{II:appA:sec:step} for step order parameters, and the bounds pass to the limit; (b) was shown in \Cref{II:appA:sec:cont}. For (c), let first $\gamma$ be a step order parameter. Then every $g\in\mathscr D$ is $C^{1,2}$ on each closed block, where $\partial_qg$ is the formal expression with $\gamma$ equal to its value on the block, and $g$ is continuous across grid points. It\^o's formula on each block, the polynomial growth of $g_x$, and the moment bounds give the integrated identity. For general $\gamma\in\cU_r$ let $\gamma_n(q)=\gamma\big(\min\{(\lfloor nq\rfloor+1)/n,1\}\big)$ for $0\le q<1$, and $\gamma_n(1)=1$. Then $\gamma_n\ge\gamma$ is a step order parameter in $\cU_Q\subset\cU_r$, $\gamma_n(q)\to\gamma(q)$ for every $q$ by right-continuity, and $\|\gamma_n-\gamma\|_{L^1}\to0$. The identity holds for $\gamma_n$ and the corresponding $g_n\in\mathscr D$, given by the same formal expression with $u_{\gamma_n}$ and $\lambda_{\gamma_n}$ in place of $u_\gamma$ and $\lambda_\gamma$. By \Cref{II:lem:regularity}(b),(f), the bounds $|\lambda_{\gamma_n}-\lambda_\gamma|\le\|\gamma_n-\gamma\|_{L^1}$ and $\lambda_{\gamma_n}\ge1-r$, and \Cref{II:fun:diffusion}(b), we have $g_n(q,X^n_q)\to g(q,X_q)$ in probability with uniformly bounded moments of every order, and likewise for $\cL_0g_n$ and $\cL_1g_n$. Since $\gamma_n(q)\to\gamma(q)$ for every $q$ and the integrands are bounded uniformly in $n$ and $q$, dominated convergence gives the identity for $\gamma$. The functions $h\in\mathscr D$ are continuous on $[0,r]\times\R$ with polynomial growth, and $X$ has continuous paths, so $q\mapsto\E h(q,X_q)$ is continuous. Hence $e_g$ is Lipschitz, and the one-sided derivatives follow from the right-continuity of $\gamma$ and the existence of $\gamma(q-)$. If $\gamma=m$ on $[s',t')$, the integrand equals $e_{(\cL_0+m\cL_1)g}$ on $[s',t')$, which is continuous on $[s',t']$; iterating gives $e_g\in C^\infty([s',t'])$.

\section{The control representation}\label{II:appA:sec:control}

The control representation is credited after \Cref{II:fun:control}. The proof below is the verification argument of \cite[Lemma~18]{JagannathTobasco2016}.

\emph{Proof of \Cref{II:fun:control}.} The regularity statements and the bounds on $\Upsilon$, $\Upsilon_x$, and $\Upsilon_{xx}$ follow from \Cref{II:appA:rec}, applied block by block from $T$ backwards. Each $\Upsilon(t_j,\cdot)$ satisfies the hypotheses of that lemma with the Lipschitz constant $K=\Lip(f')$ and with $\Upsilon(t_j,x)\ge\E f(x+\sqrt{T-t_j}\,G)\ge-C(1+x^2)$. The bound $\Upsilon_x\le C(1+|x|)$ is \Cref{II:appA:rec}(ii), and the continuity of $\Upsilon$ and $\Upsilon_x$ up to $q=T$ is \Cref{II:appA:rec}(iii) with $k\le1$.

Let $\theta$ be a control and $X^\theta_q=x+B_q+\int_0^q\theta$. Since $\xi\le\|\xi\|_\infty$, $\E\int_0^T\theta^2\le\|\xi\|_\infty\E\int_0^T\theta^2/\xi<\infty$, so $\E\sup_{[0,T]}|X^\theta|^2<\infty$. On each closed block $[t_{j-1},t_j]$ with $t_j<T$, and on $[t_{n-1},T-\varepsilon]$, It\^o's formula gives
\[
\dd\Upsilon(q,X^\theta_q)=\big(\theta_q\Upsilon_x-\tfrac12\xi\Upsilon_x^2\big)\dd q+\Upsilon_x\dd B_q\le\frac{\theta_q^2}{2\xi(q)}\dd q+\Upsilon_x\dd B_q ,
\]
because $\theta\Upsilon_x-\frac12\xi\Upsilon_x^2=\frac{\theta^2}{2\xi}-\frac\xi2(\Upsilon_x-\theta/\xi)^2$ when $\xi>0$, and both sides vanish when $\xi=\theta=0$. The stochastic integral has a square-integrable integrand, since $\Upsilon_x$ has linear growth, and therefore has mean zero. Taking expectations, summing over blocks, and letting $\varepsilon\downarrow0$, using the continuity of $\Upsilon$ on $[0,T]\times\R$, its quadratic growth, and dominated convergence, gives \eqref{II:fun:controlineq}. For $\theta^*=\xi\Upsilon_x(q,X^*_q)$ the inequality is an equality at every step. The drift $\xi\Upsilon_x$ is Lipschitz in $x$ with constant $\|\xi\|_\infty\Lip(f')$ and has linear growth, so $X^*$ exists, is unique, and has moments of all orders, and $\theta^*$ is a control. Finally, differentiating the equation of $\Upsilon$ in $x$ on each block shows that $\Upsilon_x$ solves $\partial_q\Upsilon_x+\frac12\partial_{xx}\Upsilon_x+\xi\Upsilon_x\partial_x\Upsilon_x=0$, so by It\^o's formula $\dd\Upsilon_x(q,X^*_q)=\Upsilon_{xx}(q,X^*_q)\dd B_q$ on $[0,T)$. Since $|\Upsilon_{xx}|\le\Lip(f')$, this is a square-integrable martingale, and its limit as $q\uparrow T$ is $f'(X^*_T)$ by the continuity of $\Upsilon_x$ up to $T$.

\section{The expansion at \texorpdfstring{$-\infty$}{minus infinity}}\label{II:appA:sec:asym}

\emph{Proof of \Cref{II:lem:regularity}(e).} Constants depend only on $r$ and $K_0$. Write $y=\kappa-x>0$.

\proofstep{1}{$q\in[Q,r]$.} Here $u=\log\Phi(-t)$ and $\psi=\sqrt{1-q}\,\Rbar(-t)$ with $t=y/\sqrt{1-q}$, by \eqref{II:fun:top} and \Cref{II:lem:generator}(b). Since $\phi(t)=\e^{-t^2/2}/\sqrt{2\pi}$,
\[
\log\Phi(-t)=-\tfrac12t^2-\log t-\log\sqrt{2\pi}+\log\frac{t\Phi(-t)}{\phi(t)},
\]
and the last term lies in $(-t^{-2},0)$, because $\frac{t^2}{1+t^2}<\frac{t\Phi(-t)}{\phi(t)}<1$ by \Cref{II:fun:gauss}(b). Since $\lambda(q)=1-q$ and $\omega(q)=\frac12\log(1-q)-\frac12\log(2\pi)$ on $[Q,1)$, this is the first claim. By \Cref{II:fun:gauss}(b), $\frac{1-q}y-\frac{3(1-q)^2}{y^3}<\psi<\frac{1-q}y$ for $t\ge2$, which is the second claim, because $\lambda b-(\kappa-x)=\psi$.

\proofstep{2}{The estimate for $\psi$ when $q<Q$.} Let $\bar y=y/\lambda(q)\ge y$ and let $M_t=(X^{q,x}_t-\kappa)/\lambda(t)$ for $t\in[q,Q]$. By \eqref{II:fun:Mq}, $M_t=-\bar y+A_t+N_t$ with
\[
A_t=\int_q^t\frac{\gamma}{\lambda^2}\psi(s,X^{q,x}_s)\dd s\ge0,\qquad N_t=\int_q^t\frac{\dd B_s}{\lambda(s)},
\]
and $N$ is a Gaussian martingale with $\langle N\rangle_Q\le\delta^{-2}\le(1-r)^{-2}$. By \eqref{II:fun:psirep}, $\psi(q,x)=\E\,\sqrt\delta\,\Rbar(\sqrt\delta M_Q)$.

\emph{Lower bound.} By \eqref{II:fun:psirep} and \Cref{II:fun:gauss}(b), for $\sqrt\delta\,\bar y\ge2$,
\[
\psi(q,x)\ge\sqrt\delta\,\Rbar(-\sqrt\delta\,\bar y)\ge\frac1{\bar y}-\frac3{\delta\bar y^3}\ge\frac{\lambda(q)}y-\frac{C}{y^3}.
\]

\emph{Upper bound.} Let $E=\{\sup_{[q,Q]}|N|\le\bar y/4\}$; the reflection principle gives $\Prob(E^c)\le4\exp\{-(1-r)^2\bar y^2/32\}$. Let $T_\star=\inf\{t\ge q:M_t\ge-\bar y/2\}\wedge Q$. For $t\le T_\star$ we have $X_t\le\kappa-\lambda(t)\bar y/2<\kappa$, so \Cref{II:lem:sandwich}(b) gives $\psi(t,X_t)\le(1-t)/(\kappa-X_t)\le2/(\lambda(t)\bar y)$, and hence
\[
A_{T_\star}\le\frac2{\bar y}\int_0^Q\lambda^{-3}\le\frac{C_1}{\bar y},\qquad C_1=2(1-r)^{-3}.
\]
If $\bar y^2\ge8C_1$, then on $E$ we have $M_t\le-\bar y+\bar y/8+\bar y/4<-\bar y/2$ for $t\le T_\star$, so by continuity $T_\star=Q$, and $M_Q=-\bar y(1-\eta)$ with $\eta=(A_Q+N_Q)/\bar y\in[-\frac14,\frac38]$. Since $0<\Rbar(z)<1/|z|$ for $z<0$, on $E$
\[
\sqrt\delta\,\Rbar(\sqrt\delta M_Q)\le\frac1{|M_Q|}=\frac1{\bar y(1-\eta)}\le\frac1{\bar y}\big(1+\eta+2\eta^2\big).
\]
The event $E$ is invariant under $B\mapsto-B$, which maps $N$ to $-N$; hence $\E[N_Q\1_E]=0$. Using $A_Q\le C_1/\bar y$ on $E$ and $\E N_Q^2\le(1-r)^{-2}$, we get $\E[\eta\1_E]\le C_1\bar y^{-2}$ and $\E[\eta^2\1_E]\le C\bar y^{-2}$. On $E^c$ we use $\Rbar(z)\le|z|+1$, the Cauchy--Schwarz inequality, and the moment bound for $X_Q$:
\[
\E\big[\sqrt\delta\,\Rbar(\sqrt\delta M_Q)\1_{E^c}\big]\le\E\big[(|X_Q-\kappa|+1)\1_{E^c}\big]\le C(1+\bar y)\,\e^{-(1-r)^2\bar y^2/64}.
\]
Altogether $\psi(q,x)\le\bar y^{-1}+C\bar y^{-3}\le\lambda(q)/y+Cy^{-3}$ for $y$ large. This proves the second estimate of (e).

\proofstep{3}{The expansion of $u$.} Put $\Xi_q(x)=u(q,x)+\frac{y^2}{2\lambda(q)}+\log y$. Since $b=(\psi+y)/\lambda$, we have $\Xi_q'(x)=\big(\psi-\lambda/y\big)/\lambda$, so $|\Xi_q'(x)|\le C(1-r)^{-1}y^{-3}$ by Steps~1 and~2. Hence $\widetilde\omega(q)=\lim_{x\to-\infty}\Xi_q(x)$ exists and $|\Xi_q(x)-\widetilde\omega(q)|\le Cy^{-2}$. It remains to show $\widetilde\omega=\omega$. By Steps~1 and~2 and \Cref{II:lem:sandwich}(b), uniformly for $s\in[0,r]$ and all large $y$,
\[
u_x^2=\frac{(y+\psi)^2}{\lambda^2}=\frac{y^2}{\lambda^2}+\frac2\lambda+O(y^{-2}),\qquad u_{xx}=-\frac v\lambda=-\frac{1-\psi_x}{\lambda}=-\frac1\lambda+O(y^{-2}),
\]
because $y\psi=\lambda+O(y^{-2})$, $\psi^2=O(y^{-2})$, and $0<\psi_x=1-v\le4(1-s)/y^2$. For $0\le q<q'\le r$, the difference of the integrated equations of \Cref{II:lem:regularity}(a) at $q$ and $q'$, together with $\frac{\dd}{\dd s}\lambda^{-1}=\gamma/\lambda^2$, gives
\begin{align*}
u(q,x)-u(q',x)&=\frac12\int_q^{q'}\big(u_{xx}+\gamma u_x^2\big)(s,x)\dd s\\
&=\frac{y^2}2\Big(\frac1{\lambda(q')}-\frac1{\lambda(q)}\Big)+\int_q^{q'}\frac{\gamma(s)-\frac12}{\lambda(s)}\dd s+O(y^{-2}).
\end{align*}
Adding $\frac{y^2}{2\lambda(q)}+\log y$, subtracting $\frac{y^2}{2\lambda(q')}+\log y$, and letting $x\to-\infty$, we obtain
\[
\widetilde\omega(q)-\widetilde\omega(q')=\int_q^{q'}\frac{\gamma-\frac12}\lambda=\omega(q)-\omega(q'),
\]
since $\omega'=(1-2\gamma)/(2\lambda)$ almost everywhere by \eqref{II:fun:omega}. Taking $q'=r\ge Q$ and using Step~1, $\widetilde\omega=\omega$ on $[0,r]$. This proves (e).

\chapter{Estimates for the top-jump bound}\label{II:app:compact}

This appendix proves \Cref{II:cpt:prop-topcheb}, which bounds the breakpoint ratio $\widetilde x_\gamma$ on the last constant piece of an arbitrary order parameter; it is the input to the top-jump bound of \Cref{II:thm:topjump}. \Cref{II:appB:ssec-gauss} collects one-variable facts about $R$, $\Rbar$, and $V$ beyond those of \Cref{II:fun:gauss}: the monotonicity of $(V')^2/(V^2(1-V))$ (\Cref{II:appB:lem-mlr}) and the bound $x_\Phi<1$ (\Cref{II:appB:lem-xPhi}). \Cref{II:appB:ssec-scale} shows that on a last constant piece of mass $m$ the functions $v$ and $v_x$ depend only on a scale-free variable $z$ and on the ratio $\beta=\delta/\lambda\in(0,1]$. \Cref{II:appB:ssec-vunif} proves bounds on these functions that are uniform in $\beta\in[0,1]$ and $m\in[1/2,1]$, including their tails (\Cref{II:appB:prop-vunif}). \Cref{II:appB:ssec-topcheb} combines them with the tilted-density representation of \Cref{II:lem:tilted} and Chebyshev's association inequality (\Cref{II:appB:lem-mix}).

Throughout, $G$ denotes a standard Gaussian variable and $\phi_s$ the $N(0,s)$ density, as in \Cref{II:sec:functional}. Constants $c,C,C_j$ are numerical unless stated otherwise.

\section{Gaussian facts}\label{II:appB:ssec-gauss}

We use the following facts from \Cref{II:fun:gauss}: $R>0$, $\Rbar>0$, $0<V<1$, $R'=-V$, $\Rbar'=1-V$, the identities \eqref{II:fun:Vpp} for $V'<0$ and $V''$, and $\E T_z=\Rbar(z)$, $\Var T_z=1-V(z)$ for the variable $T_z$ with density proportional to $\e^{zw-w^2/2}$ on $[0,\infty)$ (part (a)); $t<R(-t)<t+1/t$ and $0<\Rbar(-t)<1/t$ for $t>0$, and $0<1-V(-t)<3t^{-2}$ for $t\ge2$ (part (b)); $\Phi(-t)\le\e^{-t^2/2}$ for $t\ge0$ (part (c)); and $R(z)\le2\phi(z)$ and $V(z)\le2(1+z)\phi(z)$ for $z\ge0$ (part (e)). Put
\[
 r(z):=\frac{V'(z)^2}{V(z)^2\bigl(1-V(z)\bigr)}\qquad(z\in\R).
\]

\begin{lemma}\label{II:appB:lem-gauss}
\begin{enumerate}[label=(\alph*)]
\item For $z\ge0$: $|V'(z)|\le2(2+z)^2\phi(z)$ and $r(z)\le C(1+z)^2$.
\item For $t\ge2$,
\[
 \bigl|1-V(-t)-t^{-2}\bigr|\le Ct^{-4},\qquad \bigl|V'(-t)+2t^{-3}\bigr|\le Ct^{-5}.
\]
Consequently, for $z\le0$: $c/(1+z^2)\le1-V(z)\le C/(1+z^2)$, $|V'(z)|\le C(1+|z|)^{-3}$, $|V''(z)|\le C(1+|z|)^{-2}$, and $r(z)\le C(1+z^4)^{-1}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $z\ge0$. Since $R\le R(0)<1$, $\Rbar=z+R\le1+z$. As $0<V<1$, $|V'|\le R(1+\Rbar^2)\le2\phi(z)(1+(1+z)^2)\le2(2+z)^2\phi(z)$. Moreover $|V'/V|=|1-V-\Rbar^2|/\Rbar\le1/\Rbar+\Rbar\le1/R(0)+1+z$, because $\Rbar$ is increasing and $\Rbar(0)=R(0)$; and $1-V\ge1-V(0)>0$ because $V$ is decreasing. Hence $r(z)\le C(1+z)^2$.

(b) Let $t\ge2$ and $I_k:=\int_0^\infty w^k\exp(-tw-w^2/2)\dd w$. Then $\E T_{-t}=I_1/I_0$ and $\E T_{-t}^2=I_2/I_0$, so that
\[
 1-V(-t)=\frac{I_2I_0-I_1^2}{I_0^2},\qquad V'(-t)=R(-t)\bigl(\Var T_{-t}-(\E T_{-t})^2\bigr)=R(-t)\,\frac{I_2I_0-2I_1^2}{I_0^2},
\]
by \eqref{II:fun:Vpp}. Since $1-w^2/2\le\exp(-w^2/2)\le1-w^2/2+w^4/8$ and $\int_0^\infty w^j\e^{-tw}\dd w=j!\,t^{-j-1}$,
\begin{align*}
 I_0&=\tfrac1t\bigl(1-t^{-2}+O(t^{-4})\bigr),\\
 I_1&=\tfrac1{t^2}\bigl(1-3t^{-2}+O(t^{-4})\bigr),\\
 I_2&=\tfrac2{t^3}\bigl(1-6t^{-2}+O(t^{-4})\bigr),
\end{align*}
where here and below $O(t^{-j})$ denotes a quantity bounded by a numerical constant times $t^{-j}$ for $t\ge2$. Hence
\begin{align*}
 I_2I_0&=\tfrac2{t^4}\bigl(1-7t^{-2}+O(t^{-4})\bigr),\\
 I_1^2&=\tfrac1{t^4}\bigl(1-6t^{-2}+O(t^{-4})\bigr),\\
 I_0^2&=\tfrac1{t^2}\bigl(1-2t^{-2}+O(t^{-4})\bigr),
\end{align*}
and $I_0^2\ge\frac9{16}t^{-2}$ because $I_0\ge t^{-1}(1-t^{-2})$. Therefore
\[
\begin{aligned}
 1-V(-t)&=\frac{1-8t^{-2}+O(t^{-4})}{t^2\bigl(1-2t^{-2}+O(t^{-4})\bigr)}=t^{-2}+O(t^{-4}),\\
 \frac{I_2I_0-2I_1^2}{I_0^2}&=\frac{-2t^{-2}+O(t^{-4})}{t^2\bigl(1+O(t^{-2})\bigr)}=-2t^{-4}+O(t^{-6}).
\end{aligned}
\]
With $R(-t)=t+O(t^{-1})$ this gives $V'(-t)=-2t^{-3}+O(t^{-5})$. For the consequences, let $t_0\ge2$ be a large numerical constant. For $z\le-t_0$ the bounds on $1-V$ and $V'$ follow from the expansions. On $[-t_0,0]$ the functions $1-V$ and $|V'|$ are continuous, and $1-V\ge1-V(-t_0)>0$. The bound on $V''$ follows from \eqref{II:fun:Vpp}, since $0<R(z)\le|z|+1/|z|$ for $z\le-1$ and $V(1-V)\le1-V$. For $r$, use in addition $V\ge V(0)>0$ on $(-\infty,0]$.
\end{proof}

The next lemma is the monotonicity that drives the Chebyshev argument of \Cref{II:appB:ssec-topcheb}.

\begin{lemma}\label{II:appB:lem-mlr}
The function $r=(V')^2/(V^2(1-V))$ is strictly increasing on $\R$.
\end{lemma}

\begin{proof}
Write $\mathsf a=1-V>0$ and $\mathsf b=V'/R=1-V-\Rbar^2$, so that $\Rbar^2=\mathsf a-\mathsf b$ and $\Rbar(R+\Rbar)=V+\Rbar^2=1-\mathsf b$.

\proofstep{1}{Reduction.}
Since $(\log r)'=2V''/V'-2V'/V+V'/(1-V)$, we have $(\log r)'\cdot V'V(1-V)=-\mathcal C$ with
\[
 \mathcal C:=(V')^2(2-3V)-2V''V(1-V) .
\]
As $V'V(1-V)<0$, the derivative $(\log r)'$ has the sign of $\mathcal C$. Inserting $V''=-(R+\Rbar)V'-2V(1-V)$ from \eqref{II:fun:Vpp}, $V'=R\mathsf b$, and $V=R\Rbar$,
\[
 \mathcal C=R^2\bigl[\mathsf b^2(3\mathsf a-1)+2(1-\mathsf b)\mathsf a\mathsf b+4\mathsf a^2(\mathsf a-\mathsf b)\bigr]=R^2(2\mathsf a-\mathsf b)(2\mathsf a^2-\mathsf a\mathsf b+\mathsf b),
\]
where the factorization is verified by expanding both sides to $4\mathsf a^3-4\mathsf a^2\mathsf b+\mathsf a\mathsf b^2+2\mathsf a\mathsf b-\mathsf b^2$. Since $2\mathsf a-\mathsf b=\mathsf a+\Rbar^2>0$, it suffices to show that
\[
 \mathcal Q:=2\mathsf a^2-\mathsf a\mathsf b+\mathsf b=(1-V)(2-V)-V\Rbar^2
\]
is positive on $\R$.

\proofstep{2}{An equation for $\mathcal Q$.}
We have $\mathcal Q'=-V'(3-2V+\Rbar^2)-2V\Rbar(1-V)$ and $V'=R\mathsf b=(V/\Rbar)(1-V-\Rbar^2)$. Eliminating $\Rbar^2=((1-V)(2-V)-\mathcal Q)/V$, so that $1-V-\Rbar^2=(\mathcal Q-2(1-V)^2)/V$ and $3-2V+\Rbar^2=(2-V^2-\mathcal Q)/V$, and expanding,
\begin{equation}\label{II:appB:eq-Qode}
 V\Rbar\,\mathcal Q'=4(1-V)^3-\mathcal Q\bigl(1+3(1-V)^2-\mathcal Q\bigr).
\end{equation}

\proofstep{3}{Barrier.}
The function $\mathfrak k:=(1+3(1-V)^2-\mathcal Q)/(V\Rbar)$ is continuous, since $V\Rbar>0$. Fix $z_*\in\R$ and put $\mathcal F(z):=\mathcal Q(z)\exp\int_{z_*}^z\mathfrak k$. By \eqref{II:appB:eq-Qode}, $\mathcal F'=4(1-V)^3(V\Rbar)^{-1}\exp\int_{z_*}^z\mathfrak k>0$, so $\mathcal F$ is strictly increasing. As $z=-t\to-\infty$ we have $\Rbar^2\le t^{-2}$ and $1-V\le3t^{-2}$; hence $|\mathcal Q|\le2(1-V)+\Rbar^2\to0$, and the numerator of $\mathfrak k$ tends to one. Choosing $z_*$ sufficiently negative, $\mathfrak k>0$ on $(-\infty,z_*]$, and then $|\mathcal F(z)|\le|\mathcal Q(z)|\to0$ as $z\to-\infty$. An increasing function with limit zero at $-\infty$ is positive, so $\mathcal Q>0$.
\end{proof}

\begin{lemma}\label{II:appB:lem-xPhi}
The constant $x_\Phi$ of \eqref{II:cpt:eq-xPhi} satisfies
\[
 x_\Phi=1-\frac{\int_\R\Phi V^2\dd z}{4\int_\R\Phi V^2(1-V)\dd z}<1 .
\]
\end{lemma}

\begin{proof}
Let $\mathcal G_{\mathrm{top}}f:=\frac12f''+(R+\frac z2)f'$. This is the generator of the diffusion \eqref{II:flat:eq-topdiff} of \Cref{II:sec:flat}, but only the formula is used here. By \eqref{II:fun:Vpp},
\[
 \mathcal G_{\mathrm{top}}(V^2)=(V')^2+VV''+(2R+z)VV'=(V')^2-2V^2(1-V).
\]
The formal adjoint is $\mathcal G_{\mathrm{top}}^*w=\frac12w''-((R+\frac z2)w)'$. With $\Phi'=R\Phi$, $\Phi''=-zR\Phi$, $(R+\frac z2)'=\frac12-V$, and $V=zR+R^2$,
\[
 \mathcal G_{\mathrm{top}}^*\Phi=-\tfrac12zR\Phi-\Phi\bigl(\tfrac12-V+R^2+\tfrac12zR\bigr)=-\tfrac12\Phi .
\]
For $N>0$,
\[
 \int_{-N}^N\bigl(\Phi\,\mathcal G_{\mathrm{top}}(V^2)-V^2\mathcal G_{\mathrm{top}}^*\Phi\bigr)\dd z=\Bigl[\tfrac12\bigl(\Phi(V^2)'-\Phi'V^2\bigr)+\bigl(R+\tfrac z2\bigr)\Phi V^2\Bigr]_{-N}^N .
\]
As $N\to\infty$ the boundary terms vanish: at $+N$ because $V$ and $V'$ are $O(N^2\phi(N))$ by \Cref{II:appB:lem-gauss}(a) while $\Phi$ and $R$ are bounded, and at $-N$ because $\Phi(-N)\le\phi(N)/N$, $|V|\le1$, $|V'|\le C$, and $R(-N)\le N+1$. All integrands are integrable. Hence $\int\Phi(V')^2-2\int\Phi V^2(1-V)=-\frac12\int\Phi V^2$, which is the formula, and $\int\Phi V^2>0$.
\end{proof}

\section{The last constant piece in scale-free form}\label{II:appB:ssec-scale}

For $m\in(0,1]$ let $M_m$ be a random variable with distribution function $\Phi^m$, independent of $G$. Its density is $f_M:=m\phi\Phi^{m-1}$. For $\beta\in[0,1]$ put $\sigma_\beta:=\sqrt{(1-\beta)/m}$ and
\[
 \mathsf Y:=\sqrt\beta\,M_m+\sigma_\beta G,\qquad F_m(z;\beta):=\Prob(\mathsf Y\le z),\qquad f:=\partial_zF_m ,
\]
\[
 R_m(z;\beta):=\partial_z\log F_m(z;\beta),\qquad v_m(z;\beta):=-\frac1m\,\partial_z^2\log F_m(z;\beta) .
\]
When $m$ and $\beta$ are fixed we write $F$, $v$, and so on.

\begin{lemma}\label{II:appB:lem-scalefree}
Let $\gamma\in\cU$ and $\kappa\in\R$, and suppose that $\gamma\equiv m\in(0,1]$ on $[p,Q)$ for some $p<Q$. For $q\in[p,Q]$ put $\lambda=\lambda(q)$, $\beta:=\delta/\lambda\in(0,1]$ and $z:=(x-\kappa)/\sqrt\lambda$. Then
\begin{align*}
 \e^{mu(q,x)}&=F_m(z;\beta),\qquad b(q,x)=\frac{R_m(z;\beta)}{m\sqrt\lambda},\\
 v(q,x)&=v_m(z;\beta),\qquad v_x(q,x)=\frac{\partial_zv_m(z;\beta)}{\sqrt\lambda}.
\end{align*}
\end{lemma}

\begin{proof}
On $[q,Q)$ the order parameter equals $m$, and $u(Q,x)=\log\Phi((x-\kappa)/\sqrt\delta)$. By \Cref{II:fun:colehopf}(a),
\[
 \e^{mu(q,x)}=\E\,\Phi\Bigl(\frac{x-\kappa+\sqrt{Q-q}\,G}{\sqrt\delta}\Bigr)^m=\Prob\bigl(\sqrt\delta M_m\le x-\kappa+\sqrt{Q-q}\,G\bigr),
\]
and by the symmetry of $G$ this is $\Prob(\sqrt\delta M_m+\sqrt{Q-q}\,G\le x-\kappa)$. Divide by $\sqrt\lambda$ and use $\lambda=\delta+m(Q-q)$, so that $(Q-q)/\lambda=(1-\beta)/m$; this gives $\e^{mu}=F_m(z;\beta)$. The other formulas follow from $b=u_x$, $v=-\lambda u_{xx}$, and $\partial_x=\lambda^{-1/2}\partial_z$.
\end{proof}

In particular $v_m(\cdot;1)=V$ (then $F_m=\Phi^m$), $v_m(\cdot;0)=V(\sqrt m\,\cdot)$ (then $\mathsf Y=G/\sqrt m$), and $v_1(\cdot;\beta)=V$ for every $\beta$ (then $\mathsf Y$ is standard Gaussian).

\emph{Realization.} Some estimates below use the Parisi diffusion of a two-level order parameter. Given $m\in(0,1)$ and $\beta\in(0,1)$, choose $\delta\in(0,\frac12)$ so small that $\delta(1/\beta-1)/m\le1-\delta$, and put $Q:=1-\delta$, $q_1:=Q-\delta(1/\beta-1)/m\in[0,Q)$, $\kappa:=0$ and
\begin{equation}\label{II:appB:eq-realize}
 \gamma^{m,\beta}:=m\1_{[q_1,Q)}+\1_{[Q,1]}\in\cU .
\end{equation}
Then $\lambda(q)=\delta+m(Q-q)$ on $[q_1,Q]$ and $\lambda(q_1)=\delta/\beta$. By \Cref{II:appB:lem-scalefree}, $v(q,x)=v_m(x/\sqrt{\lambda(q)};\beta_q)$ for $q\in[q_1,Q]$, with $\beta_q:=\delta/\lambda(q)\in[\beta,1]$.

\section{Uniform bounds on the scale-free functions}\label{II:appB:ssec-vunif}

Fix $m_0:=1/2$. All constants in this section are numerical; in particular they are uniform in $m\in[m_0,1]$ and $\beta\in[0,1]$.

\begin{proposition}\label{II:appB:prop-vunif}
For all $m\in[m_0,1]$ and $\beta\in[0,1]$:
\begin{enumerate}[label=(V\arabic*),start=0]
\item The maps $(m,\beta,z)\mapsto F_m(z;\beta),v_m(z;\beta),\partial_zv_m(z;\beta)$ are continuous on $[m_0,1]\times[0,1]\times\R$, and $0<v_m<1$.
\item $F_m(0;\beta)\ge1/4$, and $F_m(z;\beta)\le2\exp(-z^2/16)$ for $z\le0$.
\item For $z\ge0$, $v_m(z;\beta)+|\partial_zv_m(z;\beta)|\le C\exp(-cz^2)$.
\item For $z\le0$, $1-v_m(z;\beta)\le C/(1+z^2)$.
\item For $z\le0$, $1-v_m(z;\beta)\ge c/(1+z^2)$.
\item For $z\le0$, $|\partial_zv_m(z;\beta)|\le C(1+|z|)^{-3}$.
\end{enumerate}
Consequently $r_m:=(\partial_zv_m)^2/(v_m^2(1-v_m))$ satisfies $r_m(z;\beta)\le C(1+z^4)^{-1}$ for $z\le0$.
\end{proposition}

\begin{proof}
We prove (V0)--(V5) in five steps and deduce the bound on $r_m$ in a sixth.

\proofstep{1}{Proof of (V0).}
For $\beta\in[0,\frac12]$ we have $\sigma_\beta^2\in[\frac12,2]$ and $f^{(k)}(z)=\E\phi^{(k)}_{\sigma_\beta^2}(z-\sqrt\beta M_m)$ for $k\le2$. Realizing $M_m=\Phi^{-1}(\mathsf U^{1/m})$ with $\mathsf U$ uniform on $(0,1)$ couples these variables continuously in $m$, and $\phi_s^{(k)}$ is bounded and jointly continuous for $s\in[\frac12,2]$; dominated convergence gives joint continuity. For $\beta\in[\frac12,1]$ we use $f^{(k)}(z)=\E f_{\sqrt\beta M}^{(k)}(z-\sigma_\beta G)$ with $f_{\sqrt\beta M}^{(k)}(t)=\beta^{-(k+1)/2}f_M^{(k)}(t/\sqrt\beta)$. Here $f_M'=f_M\cdot(-t+(m-1)R)$ and $f_M''=f_M\cdot((-t+(m-1)R)^2-1-(m-1)V)$. For $t\le0$, $f_M=m\phi^mR^{1-m}\le C(1+|t|)\exp(-mt^2/2)$, while $f_M\le2\phi$ for $t\ge0$. Hence $f_M^{(k)}$ is bounded and jointly continuous in $(m,t)$, and dominated convergence again gives joint continuity, including at $\sigma_\beta=0$. Also $F_m$ is continuous: under the coupling above, $\sqrt\beta M_m+\sigma_\beta G$ varies continuously in $(m,\beta)$ almost surely, and its law has no atom, so bounded convergence applies to its distribution function. Its density is positive, hence $F_m>0$, and therefore
\[
 v_m=\frac1m\Bigl(\frac{f^2}{F^2}-\frac{f'}F\Bigr),\qquad
 \partial_zv_m=-\frac1m\Bigl(\frac{f''}F-\frac{3ff'}{F^2}+\frac{2f^3}{F^3}\Bigr)
\]
are continuous. For $m=1$ or $\beta\in\{0,1\}$, $v_m\in(0,1)$ because $0<V<1$. For $m\in[m_0,1)$ and $\beta\in(0,1)$, $v_m(z;\beta)$ is the value of $v$ at level $q_1$ of the order parameter \eqref{II:appB:eq-realize}, so $0<v_m<1$ by \Cref{II:lem:regularity}(c).

\proofstep{2}{Proof of (V1).}
Write $\mathsf Y=X_1+X_2$ with $X_1=\sqrt\beta M_m$ and $X_2=\sigma_\beta G$. Independence gives $F_m(0;\beta)\ge\Prob(X_1\le0)\Prob(X_2\le0)\ge2^{-m}/2\ge1/4$. For $z\le0$ and $0<\beta<1$, the union bound gives
\[
 F_m(z;\beta)\le\Prob(X_1\le z/2)+\Prob(X_2\le z/2)\le2\exp(-z^2/16) .
\]
Indeed, $\Prob(X_1\le z/2)=\Phi(z/(2\sqrt\beta))^m\le\Phi(z/2)^{1/2}\le\exp(-z^2/16)$ by \Cref{II:fun:gauss}(c), and $X_2$ is centered Gaussian with variance at most $2$. The cases $\beta\in\{0,1\}$ follow by continuity.

\proofstep{3}{A Gaussian factorization; proof of (V3) and (V5).}
Put $\bar m:=1-m\in[0,\frac12]$ and $\mathfrak g:=R^{\bar m}$. We first record the elementary estimates
\begin{equation}\label{II:appB:eq-millspower}
 c(1+|x|)^{\bar m}\le\mathfrak g(x)\le C(1+|x|)^{\bar m},\qquad
 |\mathfrak g^{(j)}(x)|\le C_j(1+|x|)^{\bar m-j}\qquad(x\le0,\ 1\le j\le3),
\end{equation}
with constants uniform in $\bar m$. Indeed, the Mills-ratio bounds of \Cref{II:fun:gauss}(b) and the monotonicity of $R$ give $c(1+|x|)\le R(x)\le C(1+|x|)$ on $(-\infty,0]$, while $R'=-V=O(1)$, $R''=-V'=O((1+|x|)^{-3})$, and $R'''=-V''=O((1+|x|)^{-2})$ there by \Cref{II:appB:lem-gauss}(b). Differentiating $R^{\bar m}$ three times proves \eqref{II:appB:eq-millspower}. On $[0,\infty)$ we have $\mathfrak g\le1$ and $(\log R)'=-z-R$, whose first two derivatives are $-1+V$ and $V'$; hence $|\mathfrak g^{(j)}(x)|\le C(1+x)^j$ for $x\ge0$ and $j\le3$. These observations include $\bar m=0$.

For $\mu\le0$ and $0\le\sigma\le\sqrt2$, Gaussian averaging preserves these estimates:
\begin{equation}\label{II:appB:eq-smoothedpower}
\begin{split}
 c(1+|\mu|)^{\bar m}&\le\E\mathfrak g(\mu+\sigma G)\le C(1+|\mu|)^{\bar m},
 \\
 |\E\mathfrak g^{(j)}(\mu+\sigma G)|&\le C_j(1+|\mu|)^{\bar m-j}
 \quad(1\le j\le3).
\end{split}
\end{equation}
For the lower bound, restrict to $\{G\le0\}$ and use that $\mathfrak g$ is nonincreasing. For the upper bound, use $\mathfrak g(x)\le C(1+x_-)^{\bar m}$ and Gaussian moments. For the derivative bounds with $|\mu|\ge1$, split at $\mu+\sigma G=\mu/2$. On the lower side $|\mu+\sigma G|\ge|\mu|/2$, and \eqref{II:appB:eq-millspower} applies; on the upper side use the polynomial bounds and the Gaussian tail $\Prob(\sigma G>|\mu|/2)\le\exp(-\mu^2/16)$. For $|\mu|\le1$ uniform Gaussian moments suffice. Thus all constants in \eqref{II:appB:eq-smoothedpower} are independent of $\bar m$, $\mu$, and $\sigma$.

Since $f_M=m\phi^mR^{\bar m}$ and $\phi^m=(2\pi)^{\bar m/2}m^{-1/2}\phi_{1/m}$, completing the square in the Gaussian convolution defining $f$ gives
\begin{equation}\label{II:appB:eq-gaussfactor}
 f(z)=C_m\phi_{1/m}(z)H(z),\qquad
 C_m:=\sqrt m(2\pi)^{\bar m/2},\qquad
 H(z):=\E\,\mathfrak g\bigl(\sqrt\beta z+\sigma_\beta G\bigr).
\end{equation}
For $0<\beta<1$ this follows by writing the density of $\sqrt\beta M_m$ as $C_m\phi_{\beta/m}(x)\mathfrak g(x/\sqrt\beta)$ and using $\phi_{\beta/m}(x)\phi_{(1-\beta)/m}(z-x)=\phi_{1/m}(z)\phi_{\beta(1-\beta)/m}(x-\beta z)$. The same identity holds at $\beta\in\{0,1\}$ by continuity. By \eqref{II:appB:eq-smoothedpower} with $\mu=\sqrt\beta z$ and $\sigma=\sigma_\beta\le\sqrt2$, and since $\sqrt\beta/(1+\sqrt\beta t)\le1/(1+t)$ for $t\ge0$, we have for $z\le0$ and $t,u\ge0$
\begin{equation}\label{II:appB:eq-Hbounds}
 |H^{(j)}(z)|\le \frac{C_jH(z)}{(1+|z|)^j}\quad(1\le j\le3),
 \qquad
 \frac{H(-t-u)}{H(-t)}\le C\Bigl(1+\frac{u}{1+t}\Bigr)^{\bar m} .
\end{equation}
Also $H$ is nonincreasing.

For $t\ge1$, integrate \eqref{II:appB:eq-gaussfactor} over $z\le-t$ and substitute $z=-t-\rho/(mt)$. Since $\frac m2(t+\frac\rho{mt})^2=\frac m2t^2+\rho+\frac{\rho^2}{2mt^2}$,
\begin{equation}\label{II:appB:eq-tailfactor}
\begin{split}
 F(-t)&=\frac{C_m\sqrt{m/(2\pi)}}{mt}\exp(-mt^2/2)\,\Xi(t),\\
 \Xi(t)&:=\int_0^\infty\exp\Bigl(-\rho-\frac{\rho^2}{2mt^2}\Bigr)
 H\Bigl(-t-\frac\rho{mt}\Bigr)\dd\rho.
\end{split}
\end{equation}
We claim that
\begin{equation}\label{II:appB:eq-Aderiv}
 cH(-t)\le\Xi(t)\le CH(-t),\qquad
 |\Xi^{(j)}(t)|\le C_jt^{-j}H(-t)\quad(1\le j\le3).
\end{equation}
For the lower bound, restrict the integral to $0\le\rho\le1$, where the exponential is at least $\e^{-2}$, and use $H(-t-\rho/(mt))\ge H(-t)$. For the upper bounds let $\xi(t)=-t-\rho/(mt)$. Then $|\xi'|\le1+2\rho$, $|\xi''|\le4\rho t^{-3}$, and $|\xi'''|\le12\rho t^{-4}$. Together with $|\xi|\ge t$ and \eqref{II:appB:eq-Hbounds}, the chain rule bounds the $j$th derivative of $H(\xi(t))$ by $C_jt^{-j}P_j(\rho)H(\xi(t))$, where $P_j$ is a fixed polynomial. The $j$th derivative of $\exp(-\rho^2/(2mt^2))$ has the same type of bound, with that exponential in place of $H(\xi(t))$. Finally \eqref{II:appB:eq-Hbounds} bounds $H(\xi(t))/H(-t)$ by $C(1+2\rho)^{\bar m}$. The integrable majorants $C\e^{-\rho}P(\rho)$ justify each differentiation and prove \eqref{II:appB:eq-Aderiv}. Consequently $|(\log\Xi)^{(j)}(t)|\le C_jt^{-j}$ for $j=1,2,3$. Taking logarithms in \eqref{II:appB:eq-tailfactor},
\[
 \log F(-t)=\text{constant}-\frac m2t^2-\log t+\log\Xi(t) .
\]
Its second derivative in $t$ differs from $-m$ by $O(t^{-2})$, and its third derivative is $O(t^{-3})$, uniformly in $m$ and $\beta$. Since $v_m=-m^{-1}(\log F)''$, this proves (V3) and (V5) for $z\le-1$. The compact interval $[-1,0]$ is covered by (V0).

\proofstep{4}{Proof of (V2).}
The bounds on $\mathfrak g,\mathfrak g',\mathfrak g''$ above give $|\mathfrak g^{(j)}(x)|\le C(1+|x|)^2$ for all $x$ and $j\le2$, hence $|H^{(j)}(z)|\le C(1+z)^2$ for $z\ge0$ and $j\le2$. Thus \eqref{II:appB:eq-gaussfactor} gives $|f^{(j)}(z)|\le C\exp(-cz^2)$ for $z\ge0$ and $j\le2$. Since $F\ge F(0)\ge1/4$ there by (V1), the formulas for $v_m$ and $\partial_zv_m$ in the proof of (V0) prove (V2).

\proofstep{5}{Proof of (V4).}
By (V0) and compactness, $1-v_m\ge c_1>0$ on $[-1,0]$, uniformly in $m$ and $\beta$. Let $z<-1$, and first let $m\in[m_0,1)$ and $\beta\in(0,1)$. We use the realization \eqref{II:appB:eq-realize} at level $q=q_1$, where $\beta_q=\beta$, and the point $x=\sqrt{\lambda(q)}\,z$. Choose $q'\in[q,Q]$ with
\[
 \bar\beta:=\lambda(q')/\lambda(q)=\max\{\beta,z^{-2}\} ,
\]
which is possible because $\lambda(\cdot)/\lambda(q)$ decreases continuously from $1$ to $\beta$ on $[q,Q]$. Let $X=X^{q,x}$ be the Parisi diffusion started at $(q,x)$. The generator identity $\cL(1-v)=(m/\lambda)v(1-v)$ (\Cref{II:lem:generator}(a)) and It\^o's formula on the constant block $[q,q']$ show that $(1-v(t,X_t))\exp(-\int_q^t(m/\lambda)v)$, $t\in[q,q']$, is a local martingale bounded by one, hence a martingale. Since $v<1$ and $\int_q^{q'}m/\lambda=\log(1/\bar\beta)$,
\[
 1-v(q,x)=\E\Bigl[\bigl(1-v(q',X_{q'})\bigr)\exp\Bigl(-\int_q^{q'}\frac m\lambda v\dd t\Bigr)\Bigr]\ge\bar\beta\,\E\bigl[1-v(q',X_{q'})\bigr].
\]
Moreover $\psi=\lambda b+x>0$ (\Cref{II:lem:generator}(b), with $\kappa=0$), and It\^o's formula with $\lambda'=-m$ gives
\[
 \dd\Bigl(\frac{X_t}{\lambda(t)}\Bigr)=\frac{m\psi(t,X_t)}{\lambda(t)^2}\dd t+\frac{\dd B_t}{\lambda(t)} ,
 \qquad\text{hence}\qquad
 Z':=\frac{X_{q'}}{\sqrt{\lambda(q')}}\ge\sqrt{\bar\beta}\,z+N ,
\]
where $N=\sqrt{\lambda(q')}\int_q^{q'}\dd B_t/\lambda(t)$ is centered Gaussian with variance $(1-\bar\beta)/m$. By \Cref{II:appB:lem-scalefree}, $v(q',\cdot)=v_m(\cdot/\sqrt{\lambda(q')};\beta/\bar\beta)$, and $v_m$ is decreasing in $z$ (\Cref{II:lem:regularity}(c)). On $\{N\ge0\}$, whose probability is at least $\frac12$,
\[
 1-v_m(Z';\beta/\bar\beta)\ge1-v_m(\sqrt{\bar\beta}\,z;\beta/\bar\beta) .
\]
If $\bar\beta=z^{-2}$, then $\sqrt{\bar\beta}\,z=-1$ and the right side is at least $c_1$, which gives $1-v_m(z;\beta)\ge c_1/(2z^2)$. Otherwise $\bar\beta=\beta>z^{-2}$ and $q'=Q$, so $v_m(\cdot;1)=V$ and \Cref{II:appB:lem-gauss}(b) gives
\[
 1-v_m(z;\beta)\ge\frac\beta2\bigl(1-V(\sqrt\beta z)\bigr)\ge\frac{c\beta}{2(1+\beta z^2)}\ge\frac c{4z^2},
\]
because $1+\beta z^2\le2\beta z^2$. In both cases $1-v_m(z;\beta)\ge c/(1+z^2)$. The cases $m=1$ or $\beta\in\{0,1\}$, where $v_m$ is $V$ or $V(\sqrt m\,\cdot)$, follow from \Cref{II:appB:lem-gauss}(b). This proves (V4).

\proofstep{6}{The bound on $r_m$.}
By (V3), (V0), and compactness, $v_m\ge c>0$ on $(-\infty,0]$. Together with (V4) and (V5), this gives $r_m\le C(1+|z|)^{-6}(1+z^2)\le C(1+z^4)^{-1}$ for $z\le0$, and completes the proof of \Cref{II:appB:prop-vunif}.
\end{proof}

\section{Proof of the breakpoint bound}\label{II:appB:ssec-topcheb}

We first record Chebyshev's association inequality in the form needed here: an average against a nonincreasing weight is bounded by the largest average over half-lines. For a nondecreasing integrand it reduces to the classical inequality (see \cite{BoucheronLugosiMassart2013}).

\begin{lemma}\label{II:appB:lem-mix}
Let $\nu$ be a finite measure on $\R$ with a positive density, let $\tilde g\ge0$ be nonincreasing with $0<\int\tilde g\dd\nu<\infty$, and let $h\ge0$ be measurable with $\int h\dd\nu<\infty$. For $\tau\in(-\infty,\infty]$ put $\mathcal R_h(\tau):=\nu((-\infty,\tau))^{-1}\int_{(-\infty,\tau)}h\dd\nu$. Then
\[
 \frac{\int h\,\tilde g\dd\nu}{\int\tilde g\dd\nu}\le\sup_{\tau\in(-\infty,\infty]}\mathcal R_h(\tau).
\]
If $h$ is nondecreasing, then $\mathcal R_h(\tau)\le\mathcal R_h(\infty)$ for all $\tau$, so the left side is at most $\int h\dd\nu/\nu(\R)$.
\end{lemma}

\begin{proof}
Changing $\tilde g$ on a countable set does not affect the integrals, so we may assume that $\tilde g$ is right-continuous. Then $\tilde g(z)=\tilde g(\infty)+\varsigma((z,\infty))$ for the measure $\varsigma\ge0$ with $\varsigma((z_1,z_2])=\tilde g(z_1)-\tilde g(z_2)$. By Tonelli's theorem, for every measurable $k\ge0$,
\[
 \int k\,\tilde g\dd\nu=\tilde g(\infty)\int k\dd\nu+\int\varsigma(\dd\tau)\int_{(-\infty,\tau)}k\dd\nu .
\]
Taking $k=h$ and $k=1$ shows that the ratio is a weighted average of the values $\mathcal R_h(\tau)$, $\tau\in\R$, with weights $\nu((-\infty,\tau))\,\varsigma(\dd\tau)$, and of $\mathcal R_h(\infty)$, with weight $\tilde g(\infty)\nu(\R)$. If $h$ is nondecreasing, then $h(z)\le h(\tau)$ for $z<\tau$ and $h(z)\ge h(\tau)$ for $z\ge\tau$, so
\[
 \nu\bigl([\tau,\infty)\bigr)\int_{(-\infty,\tau)}h\dd\nu\le\nu\bigl((-\infty,\tau)\bigr)\int_{[\tau,\infty)}h\dd\nu ,
\]
which is equivalent to $\mathcal R_h(\tau)\le\mathcal R_h(\infty)$.
\end{proof}

\begin{proof}[Proof of \Cref{II:cpt:prop-topcheb}]
We divide the proof into four steps.

\proofstep{1}{The law of the scale-free variable.}
Let $\eps>0$ be given; $\bar\eta\in(0,1/4]$ will be chosen at the end. Let $|\kappa|\le\bar\eta$ and $\gamma\in\cU$.

\emph{Case (b).} Suppose that $\gamma\equiv m$ on $[p,Q)$ with $1-\bar\eta\le m<1$ and $\lambda(p)\le\bar\eta$, and let $q\in[p,Q)$. Then $m\ge3/4\ge m_0$. Since $\gamma\ge m$ on $[p,1]$, we have $\lambda(p)\ge m(1-p)$, so $1-q\le1-p\le2\bar\eta\le\frac12$ and $q\ge\frac12$; also $\lambda:=\lambda(q)\le\bar\eta$. Put $\beta:=\delta/\lambda$. By \Cref{II:lem:tilted}, $X_q$ has density $\e^{mu(q,x)}\phi_q(x)g_q(x)$ with $g_q$ nonincreasing, and by \Cref{II:appB:lem-scalefree}, $\e^{mu(q,x)}=F_m(z;\beta)$ with $z=(x-\kappa)/\sqrt\lambda$. Hence $Z_q:=(X_q-\kappa)/\sqrt\lambda$ has density proportional to $F_m(z;\beta)\,\mathcal G(z)\,\tilde g(z)$, where
\[
 \mathcal G(z):=\frac{\phi_q(\kappa+\sqrt\lambda z)}{\phi_q(\kappa)}=\exp\Bigl(-\frac{2\kappa\sqrt\lambda z+\lambda z^2}{2q}\Bigr),\qquad \tilde g(z):=g_q(\kappa+\sqrt\lambda z),
\]
and $\tilde g$ is nonincreasing. Since $2|\kappa|\sqrt\lambda\le2\bar\eta^{3/2}\le1\le2q$ and $\lambda\le2q$, we have $\exp(-|z|-z^2)\le\mathcal G(z)\le\exp(|z|)$, and $\mathcal G\to1$ locally uniformly as $\bar\eta\to0$. By \Cref{II:appB:lem-scalefree} and \eqref{II:cpt:eq-xt},
\begin{align*}
 \widetilde x_\gamma(q)&=\frac{\E(\partial_zv_m)^2(Z_q;\beta)}{2\E\bigl[v_m^2(1-v_m)\bigr](Z_q;\beta)}=\frac12\,\frac{\int r_m\,\tilde g\dd\nu}{\int\tilde g\dd\nu},\\
 \nu(\dd z)&:=F_m(z;\beta)\,\mathcal G(z)\,\bigl(v_m^2(1-v_m)\bigr)(z;\beta)\dd z .
\end{align*}
The measure $\nu$ is finite and has a positive density: $F_m\le2\exp(-z^2/16)$ for $z\le0$ and $v_m\le C\exp(-cz^2)$ for $z\ge0$ by \Cref{II:appB:prop-vunif}, while $\mathcal G\le\exp(|z|)$. Also $0<\int\tilde g\dd\nu<\infty$, since $\int\tilde gF_m\mathcal G\dd z$ is a normalizing constant of the density of $Z_q$.

\emph{Case (a).} Suppose that $\delta\le\bar\eta$ and take $q=Q$. Then $Q\ge\frac12$, $\gamma(Q)=1$, $u(Q,x)=\log\Phi(z)$ with $z=(x-\kappa)/\sqrt\delta$, and $v(Q,x)=V(z)$. By \Cref{II:lem:tilted}, the same computation gives $\widetilde x_\gamma(Q)=\frac12\int r\,\tilde g\dd\nu_Q/\int\tilde g\dd\nu_Q$ with $\nu_Q(\dd z):=\Phi(z)\mathcal G(z)V^2(1-V)(z)\dd z$, where $\lambda=\delta$ in $\mathcal G$.

\proofstep{2}{The main term.}
Recall $r=r_1=(V')^2/(V^2(1-V))$. In case (b), $\widetilde x_\gamma(q)\le\frac12\mathcal M+\frac12\mathcal E$, where
\[
 \mathcal M:=\frac{\int r\,\tilde g\dd\nu}{\int\tilde g\dd\nu},\qquad \mathcal E:=\frac{\int|r_m-r|\,\tilde g\dd\nu}{\int\tilde g\dd\nu}.
\]
In case (a), $\widetilde x_\gamma(Q)=\frac12\mathcal M$ with $\nu_Q$ in place of $\nu$, and there is no error term. Since $r$ is nondecreasing (\Cref{II:appB:lem-mlr}) and $\tilde g$ is nonincreasing, \Cref{II:appB:lem-mix} gives $\mathcal M\le\int r\dd\nu/\nu(\R)$. We claim that
\[
 \frac{\int r\dd\nu}{\nu(\R)}\longrightarrow\frac{\int\Phi(V')^2}{\int\Phi V^2(1-V)}=2x_\Phi\qquad\text{as }\bar\eta\to0 ,
\]
uniformly over all admissible $(\kappa,\gamma,m,q)$, and likewise for $\nu_Q$. Otherwise there are $\eps_1>0$ and admissible sequences with $\bar\eta_n\to0$ that violate the claim by $\eps_1$. Along a subsequence $\beta_n\to\beta_\infty\in[0,1]$, while $m_n\to1$, $\kappa_n\to0$, $\lambda_n\to0$, and $q_n\in[\frac12,1]$. By (V0), $F_{m_n}(\cdot;\beta_n)\to F_1(\cdot;\beta_\infty)=\Phi$ and $v_{m_n}(\cdot;\beta_n)\to V$ pointwise, and $\mathcal G_n\to1$. The densities of $r\,\nu_n$ and $\nu_n$ are dominated by an integrable function independent of $n$: for $z\le0$ by $C\exp(|z|-z^2/16)$, using $r\le C$ there (\Cref{II:appB:lem-gauss}(b)); for $z\ge0$ by $C(1+z)^2\exp(|z|-cz^2)$, using $r\le C(1+z)^2$ (\Cref{II:appB:lem-gauss}(a)) and (V2). Dominated convergence gives the claim, since $\int\Phi V^2(1-V)>0$ and $\int\Phi rV^2(1-V)=\int\Phi(V')^2$. The case of $\nu_Q$ is the same with $m=1$.

\proofstep{3}{The error term.}
By \Cref{II:appB:lem-mix} with $h=|r_m-r|$, $\mathcal E\le\sup_\tau\mathcal R_{|r_m-r|}(\tau)$. Fix $T\ge1$ and $T'\ge1$.

\emph{Far left.} By \Cref{II:appB:prop-vunif} and \Cref{II:appB:lem-gauss}(b),
\[
 \mathfrak t_1(T):=\sup\bigl\{r_{m'}(z;\beta)+r(z):\ z\le-T,\ m'\in[m_0,1],\ \beta\in[0,1]\bigr\}\le CT^{-4} .
\]
For $\tau\le-T$, bounding the numerator of $\mathcal R_{|r_m-r|}(\tau)$ by $\mathfrak t_1(T)\,\nu((-\infty,\tau))$ gives $\mathcal R_{|r_m-r|}(\tau)\le\mathfrak t_1(T)$. For $\tau>-T$, the part of the numerator over $(-\infty,-T)$ is at most $\mathfrak t_1(T)\,\nu((-\infty,-T))\le\mathfrak t_1(T)\,\nu((-\infty,\tau))$, so after division its contribution is again at most $\mathfrak t_1(T)$. No reciprocal of a small Gaussian mass appears.

\emph{Bulk and right tail.} For $\tau>-T$ the denominator satisfies $\nu((-\infty,\tau))\ge\nu((-T-1,-T))\ge c_T>0$, uniformly: on $[-T-1,-T]$ the factors $F_m$ and $v_m^2(1-v_m)$ are bounded below by (V0) and compactness, and $\mathcal G\ge\exp(-|z|-z^2)$. The remaining part of the numerator is at most
\[
 \omega_{T,T'}(1-m)\,\nu(\R)+\int_{T'}^\infty(r_m+r)\dd\nu ,
\]
where
\[
 \omega_{T,T'}(\eps'):=\sup\bigl\{|r_{m'}(z;\beta)-r(z)|:\ 1-\eps'\le m'\le1,\ \beta\in[0,1],\ z\in[-T,T']\bigr\}.
\]
Here $\nu(\R)\le C$. By (V0), $r_{m'}$ is jointly continuous on the compact set $[m_0,1]\times[0,1]\times[-T,T']$, its denominator being positive there, and $r_1(\cdot;\beta)=r$ for every $\beta$; hence $\omega_{T,T'}(\eps')\to0$ as $\eps'\to0$.
The exact cancellation $r_m\,\dd\nu=F_m\mathcal G(\partial_zv_m)^2\dd z$
and (V2) give a uniform Gaussian majorant for the $r_m$ term, and
\Cref{II:appB:lem-gauss}(a) and (V2) give one for the $r$ term. Hence
\[
 \int_{T'}^\infty(r_m+r)\dd\nu\le C\int_{T'}^\infty(1+z)^2\exp(z-cz^2)\dd z=:\mathfrak t_2(T')\longrightarrow0\qquad(T'\to\infty).
\]
Consequently
\[
 \mathcal E\le\mathfrak t_1(T)+c_T^{-1}\bigl(C\,\omega_{T,T'}(\bar\eta)+\mathfrak t_2(T')\bigr).
\]

\proofstep{4}{Choice of $\bar\eta$.}
Given $\eps>0$, first choose $T$ with $\mathfrak t_1(T)\le\eps/2$, then $T'$ with $\mathfrak t_2(T')\le c_T\eps/4$, and then $\bar\eta\in(0,1/4]$ so small that $C\omega_{T,T'}(\bar\eta)\le c_T\eps/4$ and, by the claim above, $\int r\dd\nu/\nu(\R)\le2x_\Phi+\eps$ and $\int r\dd\nu_Q/\nu_Q(\R)\le2x_\Phi+\eps$ for all admissible data. Then $\mathcal E\le\eps$ and $\mathcal M\le2x_\Phi+\eps$. Hence $\widetilde x_\gamma(q)\le x_\Phi+\eps$ in case (b), and $\widetilde x_\gamma(Q)\le x_\Phi+\eps/2$ in case (a). This proves \Cref{II:cpt:prop-topcheb}.
\end{proof}

\chapter{Proofs for the flat limit}\label{II:app:flat}

This appendix proves the technical statements of \Cref{II:sec:flat}.
\Cref{II:appC:ss-gauss} records the decay of the derivatives of $V$, which \Cref{II:sec:flat,II:sec:frsb}
use in addition to \Cref{II:fun:gauss}. \Cref{II:appC:ss-tails} proves the
uniform tail estimates of \Cref{II:flat:lem-tails}: a dilation turns every profile
of a compact class into one fixed instance of the finite-cutoff problem of
\Cref{II:sec:functional}, whose asymptotics give parts (a) and (d), and a
transport estimate for the rescaled diffusion gives parts (b) and (c).
\Cref{II:appC:ss-exp} proves the compact-class expansion \Cref{II:thm:compactexp}, and
\Cref{II:appC:ss-zform} proves the differentiability of $I$ along ordered rays and
the second-variation identity of \Cref{II:flat:prop-zform}.

\section{Tails of \texorpdfstring{$V$}{V} and its derivatives}\label{II:appC:ss-gauss}

We use the facts of \Cref{II:fun:gauss}, in particular $R'=-V$, $\Rbar'=1-V$, $z_-<R(z)\le z_-+R(0)$, and the identity \eqref{II:fun:Vpp} for $V''$. We also need the decay of all derivatives of $V$.

\begin{lemma}\label{II:appC:lem-gauss}
\begin{enumerate}[label=\textup{(\alph*)}]
\item There is $C$ with $0<1-V(z)\le C(1+z^2)^{-1}$ for $z\le0$, and for every
  $k\ge1$ there is $C_k$ with $|V^{(k)}(z)|\le C_k(1+|z|)^{-2-k}$ for $z\le0$. For
  $z\ge0$ and $k\ge0$, $|V^{(k)}(z)|\le C_k(1+z)^{k+1}\phi(z)$.
\item The numbers $A_V=\int V'^2$, $B_V=\int V^2(1-V)$, and $\int V''^2$ are finite and
  positive.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Substituting $u=z-w$ in $\Phi(z)=\int_{-\infty}^z\phi(u)\dd u$ gives
$\Phi(z)=\phi(z)\int_0^\infty\e^{zw-w^2/2}\dd w$. Hence $\log\Phi=\log\phi+\Lambda$ with
$\Lambda(z)=\log\int_0^\infty\e^{zw-w^2/2}\dd w$. The function $u\mapsto\Lambda(z+u)-\Lambda(z)$
is the cumulant generating function of the variable $T_z$ of \Cref{II:fun:sec:gauss}, whose density is proportional to
$\e^{zw-w^2/2}$ on $[0,\infty)$, so $\Lambda^{(j)}(z)$ is the $j$-th cumulant
$\mathrm{cum}_j(T_z)$. Since $(\log\Phi)''=R'=-V$ and $(\log\phi)''=-1$,
\[
1-V=\mathrm{cum}_2(T_z),\qquad V^{(k)}=-\mathrm{cum}_{k+2}(T_z)\quad(k\ge1).
\]
For $z=-t\le-1$, $T_{-t}$ has the law of $S_t/t$, where $S_t$ has density
proportional to $\e^{-s-s^2/(2t^2)}$ on $[0,\infty)$. The moments of $S_t$ are
bounded uniformly in $t\ge1$: the numerator of $\E S_t^i$ is at most
$\int_0^\infty s^i\e^{-s}\dd s=i!$, and the normalizing integral is at least
$\int_0^1\e^{-s-1/2}\dd s\ge\e^{-1}$. Cumulants are polynomials in the moments,
and $\mathrm{cum}_j(T_{-t})=t^{-j}\mathrm{cum}_j(S_t)$; hence $|\mathrm{cum}_j(T_{-t})|\le C_jt^{-j}$ for
$t\ge1$. This gives the bounds for $z\le-1$; on $[-1,0]$ the functions are bounded,
and $1-V>0$. For $z\ge0$ we use $R\le2\phi$ and $R\le R(0)<1$ (\Cref{II:fun:gauss}(a),(e)).
By induction, using $R'=-zR-R^2$, $V^{(k)}=P_k(z,R)$ for a polynomial $P_k$ of
total degree at most $k+2$ each of whose monomials contains $R$: this holds for
$V=zR+R^2$, and $\frac{\dd}{\dd z}P(z,R)=\partial_zP-(zR+R^2)\partial_RP$. A monomial
$z^iR^j$ of $P_k$ has $j\ge1$ and $i\le k+1$, so $|z^iR^j|\le z^iR\le2(1+z)^{k+1}\phi(z)$.

(b) The three integrands are nonnegative and continuous, and integrable by (a):
on $(-\infty,0]$ they are bounded by $C(1+|z|)^{-6}$, $1-V$, and $C(1+|z|)^{-8}$, and
on $[0,\infty)$ they have Gaussian decay. They are not identically zero, because $0<V<1$, $V'<0$, and
$V'$ is not constant (it is negative and tends to zero at $\pm\infty$).
\end{proof}

\section{Dilation and uniform tails}\label{II:appC:ss-tails}

The rescaled equation \eqref{II:flat:eq-pde} does not involve $e$. The following
dilation identifies it with the finite-cutoff problem of
\Cref{II:lem:regularity} at margin zero, with a cutoff that depends only on the
class.

\begin{lemma}\label{II:appC:lem-dilation}
Let $0<s_{\rm lo}\le s_{\rm hi}$ and let $\zeta$ be a profile with $\zeta=1$ on
$[0,s_{\rm lo}]$. Put $r=1-s_{\rm lo}/s_{\rm hi}$ and let
$\widetilde\gamma(\widetilde q)=\zeta(s_{\rm hi}(1-\widetilde q))$ (right-continuous version). Then
$\widetilde\gamma\in\cU_r$, and $\|\widetilde\gamma-\widetilde\gamma'\|_{L^1(0,1)}=s_{\rm hi}^{-1}\|\zeta-\zeta'\|_{L^1(0,s_{\rm hi})}$
for two such profiles. If $\widetilde u$ is the solution of \Cref{II:lem:regularity}
for $\widetilde\gamma$ at margin $0$, then
\[
U(s,y)=\widetilde u\bigl(1-s/s_{\rm hi},\,y/\sqrt{s_{\rm hi}}\bigr)
\]
solves \eqref{II:flat:eq-pde} on $[s_{\rm lo},s_{\rm hi}]$, with
$U(s_{\rm lo},y)=\log\Phi(y/\sqrt{s_{\rm lo}})$. The Parisi diffusion $\widetilde X$ of
$\widetilde\gamma$ corresponds, through $Y=\sqrt{s_{\rm hi}}\,\widetilde X$, to the
\emph{rescaled diffusion}
\begin{equation}\label{II:appC:eq-Y}
\dd Y=\zeta(s)\,U_y(s,Y)\,\dd\varsigma+\dd B_\varsigma,\qquad \varsigma=s_{\rm hi}-s,
\end{equation}
run in the direction of decreasing $s$. Finally, if $\gamma\in\cU$, $e>0$, $\kappa\in\R$,
$e^2s_{\rm hi}<1$, and $\zeta_\gamma=\zeta$ on $[0,s_{\rm hi}]$, then
$U(s,y)=u_\gamma(1-e^2s,\kappa+ey)$ for $s\in[s_{\rm lo},s_{\rm hi}]$.
\end{lemma}

\begin{proof}
With $\widetilde q=1-s/s_{\rm hi}$ and $\widetilde x=y/\sqrt{s_{\rm hi}}$ we have
$\partial_{\widetilde q}\widetilde u=-s_{\rm hi}U_s$, $\widetilde u_{\widetilde x}=\sqrt{s_{\rm hi}}\,U_y$ and
$\widetilde u_{\widetilde x\widetilde x}=s_{\rm hi}U_{yy}$, so the Parisi equation
$\widetilde u_{\widetilde q}=-\frac12(\widetilde u_{\widetilde x\widetilde x}+\widetilde\gamma\,\widetilde u_{\widetilde x}^2)$ is
\eqref{II:flat:eq-pde}. The function $\widetilde\gamma$ is nondecreasing because $\zeta$ is
nonincreasing, and $\widetilde\gamma=1$ on $[r,1]$ because $\zeta=1$ on $[0,s_{\rm lo}]$.
At $\widetilde q=r$ the terminal datum of \Cref{II:lem:regularity} is
$\log\Phi(\widetilde x/\sqrt{1-r})=\log\Phi(y/\sqrt{s_{\rm lo}})$. The identity for the $L^1$
distance is the substitution $\widetilde q=1-s/s_{\rm hi}$, and the diffusion statement
is Brownian scaling. For the last statement, the affine map
$(\widetilde q,\widetilde x)\mapsto(1-e^2s_{\rm hi}(1-\widetilde q),\,\kappa+e\sqrt{s_{\rm hi}}\,\widetilde x)$
carries each Gaussian step of the Cole--Hopf recursion for $\widetilde\gamma$ at margin
$0$ into the corresponding step for $\gamma$ at margin $\kappa$ on
$[1-e^2s_{\rm hi},1)$, and at level $1-e^2s_{\rm lo}\ge Q_\gamma$ both solutions are
$\log\Phi$ of the normalized position, by \eqref{II:fun:top}. This proves the claim for
step profiles, and the general case follows by the $L^1$ limit that defines
the solution (\Cref{II:def:orderparam}(iii)).
\end{proof}

Consequently \Cref{II:lem:regularity,II:lem:generator,II:lem:sandwich} apply to
$U_\zeta$, with constants that depend only on $(s_{\rm lo},s_{\rm hi})$. We use them in
the following rescaled form, for $\zeta\in\cK(d_1,S)$ (so $s_{\rm lo}=d_1$ and
$s_{\rm hi}=S$), levels $s\in[d_1,S]$, and $Y$ the rescaled diffusion
\eqref{II:appC:eq-Y} started at $(s,y)$ and run down to level $d_1$. Expectations are
over $Y$. Under the dilation, $\widetilde\lambda=\ell/S$, $\widetilde b=\sqrt S\,U_y$,
$\widetilde v=v$, and $\widetilde\psi=\Psi/\sqrt S$, where $\widetilde\psi=\widetilde\lambda\widetilde b+\widetilde x$ is the
function of \eqref{II:fun:psi}.
\begin{enumerate}[label=\textup{(R\arabic*)}]
\item $U_y(s',Y_{s'})$ and $\Psi(s',Y_{s'})$ are martingales. At the wall,
  $U_y(d_1,y)=R(y/\sqrt{d_1})/\sqrt{d_1}$ and $\Psi(d_1,y)=\sqrt{d_1}\,\Rbar(y/\sqrt{d_1})$.
\item $\Psi>0$, $\Psi_y=1-v\in(0,1)$, $\Psi_{yy}=-v_y\ge0$, and $v\le U_y\Psi\le(s/\ell)v$.
\item $\widehat Y=Y/\ell$ satisfies $\dd\widehat Y=(\zeta\Psi/\ell^2)\dd\varsigma+\ell^{-1}\dd B_\varsigma$.
\item If $\zeta$ is a step profile, then
  \begin{align*}
  1-v(s,y)&=\E\Bigl[\bigl(1-V(Y_{d_1}/\sqrt{d_1})\bigr)\,\e^{-\int_{d_1}^s\frac\zeta\ell v}\Bigr],\qquad
  v(s,y)\le\frac{\ell(s)}{d_1}\,\E V(Y_{d_1}/\sqrt{d_1}),\\
  v_y(s,y)&=d_1^{-1/2}\,\E\Bigl[V'(Y_{d_1}/\sqrt{d_1})\,\e^{-\int_{d_1}^s\frac\zeta\ell(3v-1)}\Bigr],\\
  v_{yy}(s,y)&=d_1^{-1}\,\E\Bigl[V''(Y_{d_1}/\sqrt{d_1})\,\e^{-\int_{d_1}^s\frac\zeta\ell(4v-1)}\Bigr]\\
  &\quad-3\,\E\int_{d_1}^s\frac{\zeta(s')}{\ell(s')}\,v_y(s',Y_{s'})^2\,\e^{-\int_{s'}^s\frac\zeta\ell(4v-1)}\dd s' .
  \end{align*}
  Here each integral in an exponent is taken along the path, over the levels
  indicated. Since $\int_{d_1}^s\zeta/\ell=\log(\ell(s)/d_1)\le\log(S/d_1)$ and $0<v<1$,
  every weight lies in $[(d_1/S)^3,S/d_1]$.
\end{enumerate}
(R1) and (R2) are $\cL b=0$, $\cL\psi=0$, $\psi_x=1-v$, $\psi>0$, and $v_x<0$ from
\Cref{II:lem:generator}(a),(b) and \Cref{II:lem:regularity}(c), together with the
sandwich \eqref{II:fun:sandwich}, read through the dilation; the wall values come
from $U(d_1,y)=\log\Phi(y/\sqrt{d_1})$ and $\ell(d_1)=d_1$. (R3) is It\^o's formula,
since $\dd\ell/\dd\varsigma=-\zeta$. For (R4), write
$\mathcal G_s=\frac12\partial_{yy}+\zeta\,U_y\partial_y$. Differentiating \eqref{II:flat:eq-pde}
gives, on each block of a step profile,
\[
(\partial_s-\mathcal G_s)v=\frac\zeta\ell\,v(1-v),\qquad
(\partial_s-\mathcal G_s)(-U_{yy})=-\zeta\,U_{yy}^2\le0,
\]
and, using $\partial_y(\mathcal G_sf)=\mathcal G_sf_y-(\zeta v/\ell)f_y$,
\[
(\partial_s-\mathcal G_s)v_y=-\frac\zeta\ell(3v-1)v_y,\qquad
(\partial_s-\mathcal G_s)v_{yy}=-\frac\zeta\ell(4v-1)v_{yy}-3\,\frac\zeta\ell\,v_y^2 .
\]
These are the rescaled forms of \Cref{II:lem:generator}(a). On each block $U$ is
smooth with derivatives of polynomial growth, the drift $\zeta U_y$ is Lipschitz,
and $v$, $v_y$, $v_{yy}$ are continuous in $s$ at the breakpoints. It\^o's formula
on each block and the Markov property give the Feynman--Kac representations,
with the values $v(d_1,y)=V(y/\sqrt{d_1})$, $v_y(d_1,y)=V'(y/\sqrt{d_1})/\sqrt{d_1}$ and
$v_{yy}(d_1,y)=V''(y/\sqrt{d_1})/d_1$ at the wall, and with
$-U_{yy}(d_1,\cdot)=V(\cdot/\sqrt{d_1})/d_1$ for the upper bound on $v=-\ell U_{yy}$.
The analogous bounds for the Sherrington--Kirkpatrick model are cited before
\Cref{II:flat:lem-signs}.

The next lemma controls where the rescaled diffusion travels. Paths started far
to the left stay far to the left, and paths started to the right stay to the
right, with Gaussian probability.

\begin{lemma}\label{II:appC:lem-transport}
There is $C=C(d_1,S)$ such that for $\zeta\in\cK(d_1,S)$, $s\in[d_1,S]$ and $Y$
started at $(s,y)$ the following hold.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $y\le-C$, then with probability at least $1-2\e^{-y^2/C}$,
  $Y_{s'}\le y/C$ for all $s'\in[d_1,s]$.
\item If $y\ge0$, then with probability at least $1-\e^{-y^2/C}$,
  $Y_{s'}\ge y/2$ for all $s'\in[d_1,s]$.
\item $U_y(s',0)\le C$ for all $s'\in[d_1,S]$, and $0<\Psi(s',x)/\ell(s')\le C$ for
  $x\le0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(c) Start $Y$ at $(s',0)$. The drift $\zeta U_y$ is nonnegative, so $Y_{d_1}$ is at
least a centered Gaussian variable $N$ of variance $s'-d_1\le S$. By (R1), since
$R$ is decreasing and $R(z)\le R(0)+z_-$ (\Cref{II:fun:gauss}(a)),
\[
U_y(s',0)=\E\,\frac{R(Y_{d_1}/\sqrt{d_1})}{\sqrt{d_1}}
\le\frac{R(0)+\E N_-/\sqrt{d_1}}{\sqrt{d_1}}\le\frac{R(0)+\sqrt{S/d_1}}{\sqrt{d_1}}=:C_\Psi .
\]
Next, $\partial_x(\Psi/\ell)=(1-v)/\ell\ge0$ by (R2), and $\Psi(s',0)=\ell U_y(s',0)$; so
$0<\Psi(s',x)/\ell(s')\le U_y(s',0)\le C_\Psi$ for $x\le0$.

(a) By (R3) and (c), as long as $Y\le0$ the drift of $\widehat Y$ is
$(\zeta/\ell)(\Psi/\ell)\le C_\Psi\zeta/\ell$. Hence
$\widehat Y_{s'}\le y/\ell(s)+C_\Psi\int_{s'}^s\zeta/\ell+N_{s'}$ up to the first level at
which $Y$ reaches $0$, where $N_{s'}=\int\ell^{-1}\dd B$ is a continuous Gaussian
martingale with quadratic variation at most $\int_{d_1}^S\ell^{-2}\le S/d_1^2$, and
$\int\zeta/\ell\le\log(S/d_1)$. By the reflection principle, the event
$\{\sup|N|\le|y|/(4\ell(s))\}$ has probability at least
$1-2\exp(-y^2d_1^2/(32S^3))$, because $\ell(s)\le S$. On this event, and if
$|y|\ge4SC_\Psi\log(S/d_1)$, we get $\widehat Y\le y/(2\ell(s))<0$ up to that level; hence
$Y$ never reaches $0$, and $Y_{s'}=\ell(s')\widehat Y_{s'}\le d_1y/(2S)$ for all
$s'\in[d_1,s]$.

(b) The drift is nonnegative, so $Y_{s'}$ is at least $y$ plus a Brownian
increment over a time at most $S$. By the reflection principle, the running
minimum of that increment is below $-y/2$ with probability at most
$2\Phi(-y/(2\sqrt S))\le\e^{-y^2/(8S)}$.
\end{proof}

\begin{proof}[Proof of \Cref{II:flat:lem-tails}]
All constants depend only on $(d_1,S)$. Let $\zeta\in\cK(d_1,S)$ and let $\widetilde\gamma\in\cU_r$,
$r=1-d_1/S$, be its dilation (\Cref{II:appC:lem-dilation} with $s_{\rm lo}=d_1$,
$s_{\rm hi}=S$). Level $s\in[d_1,S]$ corresponds to $\widetilde q=1-s/S\in[0,r]$, and
$\widetilde x=y/\sqrt S$. Under the dilation $\widetilde\lambda(\widetilde q)=\ell(s)/S$, the top of
$\widetilde\gamma$ is $1-d/S$ with $d$ as in \Cref{II:flat:ss-def}, and the substitution
$t=1-u/S$ gives $\int_{\widetilde q}^{1-d/S}\widetilde\lambda^{-1}=\int_d^s\ell^{-1}$. Hence the
function $\omega$ of \Cref{II:lem:regularity}(e), computed for $\widetilde\gamma$, is
\[
\log\frac{\ell(s)}S-\frac12\log\frac dS-\frac12\int_d^s\frac{\dd u}{\ell(u)}-\log\sqrt{2\pi}
=\omega(s)-\frac12\log S ,
\]
with $\omega(s)$ from \eqref{II:flat:eq-Gamma}.

(a) By \Cref{II:lem:regularity}(e) for $\widetilde\gamma$ at margin $0$, there are $C,x_\infty$
such that $|\widetilde\lambda\widetilde b-(-\widetilde x)-\widetilde\lambda/(-\widetilde x)|\le C|\widetilde x|^{-3}$ for
$\widetilde x\le-x_\infty$. Here $\widetilde\lambda\widetilde b=\ell U_y/\sqrt S$ and $-\widetilde x=|y|/\sqrt S$, and
$\Psi=\ell U_y-|y|$ for $y<0$. The inequality becomes
$|\Psi(s,y)-\ell(s)/|y||\le CS^2|y|^{-3}$ for $y\le-\sqrt S\,x_\infty$.

(d) \emph{Left tail.} The first estimate of \Cref{II:lem:regularity}(e) at $\widetilde q=0$,
together with $\widetilde x^2/(2\widetilde\lambda(0))=y^2/(2\ell_0)$ and
$\log(-\widetilde x)=\log|y|-\frac12\log S$, gives
\[
\Bigl|U(S,y)+\frac{y^2}{2\ell_0}+\log|y|-\omega(S)\Bigr|\le\frac{CS}{y^2}\qquad(y\le-\sqrt S\,x_\infty).
\]
For $y\le-1$ the left side is $|W_\zeta(y)|$. \emph{Bounded range.} By
\Cref{II:lem:regularity}(b), $-C(1+y^2/S)\le U(S,y)\le0$, and $|\omega(S)|$ is bounded
by \eqref{II:flat:eq-ellbounds}; hence $W_\zeta$ is bounded on $[-\max\{1,\sqrt S\,x_\infty\},0]$.
\emph{Right tail.} For $y>0$, $W_\zeta(y)=U(S,y)$, and \Cref{II:lem:regularity}(d) at
$\widetilde q=0$ gives $0\ge U(S,y)\ge-C\e^{-y^2/(8S)}$. Together, $|W_\zeta(y)|\le C(1+y^2)^{-1}$.

(b) Let first $\zeta$ be a step profile, and let $C_{\rm T}$ be the constant of
\Cref{II:appC:lem-transport}. For $y\le-C_{\rm T}$, let $E$ be the event of
\Cref{II:appC:lem-transport}(a). On $E$, $Y_{d_1}/\sqrt{d_1}\le y/(C_{\rm T}\sqrt{d_1})$, and
since $1-V$ is increasing, \Cref{II:appC:lem-gauss}(a) gives
$1-V(Y_{d_1}/\sqrt{d_1})\le C(1+y^2)^{-1}$. The weight in (R4) is at most one, and
$\Prob(E^c)\le2\e^{-y^2/C_{\rm T}}$. Hence $1-v(s,y)\le C(1+y^2)^{-1}$ for $y\le-C_{\rm T}$, and
the same bound holds for $-C_{\rm T}\le y\le0$ because $1-v\le1$. For $y\ge0$, the second formula in (R4),
\Cref{II:appC:lem-transport}(b) and $V(z)\le2(1+z)\phi(z)\le C\e^{-z^2/4}$ for $z\ge0$ give
$v(s,y)\le C\e^{-y^2/C}$.

(c) The same argument applies to the representations of $v_y$ and $v_{yy}$ in
(R4), with the weights bounded by $S/d_1$, with $|V'(z)|+|V''(z)|\le C(1+|z|)^{-3}$ for
$z\le0$ and Gaussian decay for $z\ge0$ (\Cref{II:appC:lem-gauss}(a)), and, in the
source term of $v_{yy}$, with the bound on $v_y$ just obtained at every level
$s'$: on the event $E$ every $Y_{s'}$ lies below $y/C_{\rm T}$.

\emph{General profiles in (b) and (c).} Let $\zeta_n\in\cK(d_1,S)$ be the step
approximations \eqref{II:flat:eq-steps} of $\zeta$, so that $\zeta_n\to\zeta$ in $L^1$. By \Cref{II:appC:lem-dilation}
their dilations converge in $L^1(0,1)$, so by \Cref{II:lem:regularity}(f) the
derivatives $\partial_y^kU_{\zeta_n}(s,y)$, $k\le4$, converge pointwise; also
$\ell_n\to\ell$ uniformly. Hence $v$, $v_y$, $v_{yy}$ of $\zeta_n$ converge
pointwise to those of $\zeta$, and the bounds, whose constants do not depend on
$n$, pass to the limit.

\emph{Continuity.} Let $\zeta_n\to\zeta$ in $\cK(d_1,S)$. As in the previous paragraph,
$U_{\zeta_n}(S,y)\to U_\zeta(S,y)$ for every $y$, and $\omega_n(S)\to\omega(S)$ because
$\ell_n\to\ell$ uniformly and $\ell_n,\ell\ge d_1$ on $[d_1,S]$. Thus $W_{\zeta_n}\to W_\zeta$
pointwise, and the majorant $C(1+y^2)^{-1}$ of (d) gives convergence in $L^1(\R)$
by dominated convergence. Finally, $|\ell_n-\ell|\le\|\zeta_n-\zeta\|_{L^1}$, so
$|\widetilde A(\zeta_n)-\widetilde A(\zeta)|\le\frac18(2S+d_1)d_1^{-2}\|\zeta_n-\zeta\|_{L^1}$.
\end{proof}

\section{Proof of the compact-class expansion}\label{II:appC:ss-exp}

\begin{proof}[Proof of \Cref{II:thm:compactexp}]
Constants below depend only on $(d_1,S)$ and on $\theta_\pm$. Let $e$ be so small
that $e^2S\le\frac12$ and that \Cref{II:lem:level0} applies; in particular
$|\kappa|\le e/2$ by \Cref{II:lem:level0}(a). Let $\gamma\in\cU$ have rescaled profile
$\zeta\in\cK(d_1,S)$, and use the declared level $q_1=1-e^2S\ge\frac12$, with
$Y_1=(B_{q_1}-\kappa)/e$ and $k_1=\kappa/\sqrt{q_1}$. The level $q_1$ may lie below
$q_0=\min\supp\mu_\gamma$; since $\zeta=0$ on $(S,\infty)$, $\gamma=0$ on $[0,q_1)$. We divide the
proof into five steps.

\proofstep{1}{An exact decomposition.}
By \Cref{II:appC:lem-dilation}, $U_\zeta(S,y)=u_\gamma(q_1,\kappa+ey)$, so $U_\zeta(S,\cdot)$ is the
function $U(S,\cdot)$ of \Cref{II:def:rescaled}. Also $\Gamma(S)$ is the function $\Gamma$ of
\Cref{II:def:rescaled} at level $S$ (see after \eqref{II:flat:eq-Gamma}), so $\omega(S)$ is the
constant $\log\ell_0-\Gamma(S)-\log\sqrt{2\pi}$ of \Cref{II:prop:decomp} at that level.
Hence \Cref{II:prop:decomp}(a), applied at the declared level $q_1$ (as permitted by
the paragraph after \Cref{II:lem:valueformula}), holds with $W=W_\zeta$ and with $Y_1$
in place of $Y_0$. Put $\rho=\alpha\Phi(k_1)$; this is the number $\rho$ of
\Cref{II:prop:decomp} at the declared level. Since $\widetilde\Gamma=\Gamma(S)-\frac12\log\ell_0$ at the level $S$,
$\frac12(1+\rho)\log\ell_0+(1-\rho)\widetilde\Gamma=\rho\log\ell_0+(1-\rho)\Gamma(S)$, and
\Cref{II:prop:decomp}(a) reads
\begin{equation}\label{II:appC:eq-decomp}
\cP_\kappa(\gamma)=K_e(q_1)+\frac{c_e(q_1)}{\ell_0}+\rho\log\ell_0+(1-\rho)\Gamma(S)+\alpha\E W_\zeta(Y_1),
\end{equation}
where $c_e(q_1)=q_1(1-\alpha m(k_1))/(2e^2)$ and
$K_e(q_1)=\log e-\alpha\E[\log|Y_1|;Y_1\le-1]-\rho\log\sqrt{2\pi}$ are the coefficients of
\Cref{II:prop:decomp} at the level $q_1$.

\proofstep{2}{The coefficients.}
By \Cref{II:lem:level0}(b) at the level $q_1$, that is, with $s_0$ replaced by $S$:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $c_e(q_1)=2\phi_0\theta+e[(\phi_0-\frac1{8\phi_0})\theta+\frac S8]+O(e^2)$, and $\ell_0\ge d_1$;
\item $\rho=1+\frac e4+O(e^2)$; since $\ell_0\in[d_1,S]$ and
  $\Gamma(S)\in[\frac12\log d_1,\frac12\log d_1+S/(2d_1)]$,
  $\rho\log\ell_0=\log\ell_0+\frac e4\log\ell_0+O(e^2)$ and
  $(1-\rho)\Gamma(S)=-\frac e4\Gamma(S)+O(e^2)$;
\item $|K_e(q_1)-K_e|\le Ce^2L_e$.
\end{enumerate}

\proofstep{3}{The remainder.}
The density of $Y_1$ is $p_e(y)=(e/\sqrt{q_1})\,\phi((ey+\kappa)/\sqrt{q_1})$. Since
$q_1^{-1/2}\le1+e^2S$, $\phi_0-\phi(w)\le\phi_0\min\{1,w^2/2\}$ and
$(ey+\kappa)^2/q_1\le2e^2(1+|y|)^2$,
\begin{align*}
|\alpha p_e(y)-2e\phi_0|&\le2e\phi_0\bigl|(1+\tfrac e2)q_1^{-1/2}-1\bigr|
+\frac{(2+e)e\phi_0}{\sqrt{q_1}}\min\bigl\{1,e^2(1+|y|)^2\bigr\}
\\
&\le Ce\bigl[e+\min\{1,e(1+|y|)\}\bigr].
\end{align*}
By \Cref{II:flat:lem-tails}(d), splitting the integral at $|y|=1/e$,
\[
\Bigl|\alpha\E W_\zeta(Y_1)-2e\phi_0\int_\R W_\zeta\Bigr|
\le Ce\int_\R\frac{e+\min\{1,e(1+|y|)\}}{1+y^2}\dd y\le Ce^2L_e .
\]

\proofstep{4}{Summation.}
Summing Steps 2 and 3 in \eqref{II:appC:eq-decomp}, the terms of order one are
$K_e+2\phi_0\theta/\ell_0+\log\ell_0=K_e+\Psi_\theta(\ell_0)$, the other terms are $O(e^2L_e)$,
and the terms of order $e$ are
\begin{gather*}
g_\theta(\ell_0)+\frac S{8\ell_0}-\frac{\Gamma(S)}4+2\phi_0\int W_\zeta,\\
\frac S{8\ell_0}-\frac{\Gamma(S)}4=\frac18\Bigl[\int_{d_1}^S\Bigl(\frac1{\ell_0}-\frac1{\ell(s)}\Bigr)\dd s+\frac{d_1}{\ell_0}-\log d_1\Bigr]=\widetilde A(\zeta).
\end{gather*}
This proves \eqref{II:flat:eq-compactexp}. The continuity of $\cP^{(1)}$ is part of
\Cref{II:flat:lem-tails}.

\proofstep{5}{The scaling identity.}
Let $c=\ell_0$ and $\widetilde\zeta=\zeta(c\,\cdot)\in\cK^1(d_1/c,S/c)$. The equation
\eqref{II:flat:eq-pde}, including its initial condition, is invariant under
$s\mapsto cs$, $y\mapsto\sqrt c\,y$, $\zeta\mapsto\zeta(c\,\cdot)$, so
$U_\zeta(s,y)=U_{\widetilde\zeta}(s/c,y/\sqrt c)$. Also $\ell_\zeta(s)=c\,\ell_{\widetilde\zeta}(s/c)$, and the
substitution $s=cs'$ in \eqref{II:flat:eq-Gamma} gives
$\Gamma_\zeta(S)=\Gamma_{\widetilde\zeta}(S/c)+\frac12\log c$ and $\omega_\zeta(S)=\omega_{\widetilde\zeta}(S/c)+\frac12\log c$,
where the functions of $\widetilde\zeta$ are computed with the class parameters
$(d_1/c,S/c)$. Hence, with $y=\sqrt c\,y'$,
\[
W_\zeta(y)=W_{\widetilde\zeta}(y')+\tfrac12\log c\,\bigl[\1_{\{y'\le-c^{-1/2}\}}-\1_{\{y'\le0\}}\bigr]
+\log|y'|\,\bigl[\1_{\{y'\le-c^{-1/2}\}}-\1_{\{y'\le-1\}}\bigr].
\]
Put $b=c^{-1/2}$, so that $\frac12\log c=-\log b$. The first bracket equals
$-\1_{(-b,0]}$, and its term integrates to $b\log b$. If $b\ge1$, the second
bracket equals $-\1_{(-b,-1]}$, and its term integrates to
$-\int_1^b\log u\,\dd u=-(b\log b-b+1)$; if $b<1$, it equals $\1_{(-1,-b]}$, and its
term integrates to $\int_b^1\log u\,\dd u=-1-b\log b+b$. In both cases the two terms
integrate to $b-1$, so $\int W_\zeta=\sqrt c\int W_{\widetilde\zeta}+1-\sqrt c$. The substitution
$s=cs'$ also gives $\widetilde A(\zeta)=A(\widetilde\zeta)-\frac18\log c$. Therefore
$\cP^{(1)}(\zeta)=A(\widetilde\zeta)+2\phi_0\sqrt c\,(\int W_{\widetilde\zeta}-1)-\frac18\log c+2\phi_0$, which is
\eqref{II:flat:eq-scaling}.
\end{proof}

\section{Differentiability along ordered rays and the second variation}\label{II:appC:ss-zform}

We work in the setting of \Cref{II:flat:ss-conv}: $T_\vartheta=T_0+\vartheta K$, with $T_0,T_1$
the inverse profiles of normalized step profiles on a common grid and $K\ge0$.
For $\vartheta\in[0,1]$ all $\zeta_\vartheta$ lie in the fixed class
$\cK^1(l_0,\max\{T_0(1),T_1(1)\})$, so the constants of
\Cref{II:flat:lem-tails,II:appC:lem-transport} are uniform in $\vartheta$. In the variable $l$
we have $v=lc$, $v_y=lc_y$, and $v_{yy}=lc_{yy}$, and the diffusion of
\Cref{II:flat:def-density} is the rescaled diffusion \eqref{II:appC:eq-Y} after the change
of variable $s=T_\vartheta(l)$, because $\sigma_\vartheta\,\zeta_\vartheta(T_\vartheta(l))=1$.

\begin{lemma}\label{II:appC:lem-derivs}
For each $(l,y)$, $\vartheta\mapsto U^\vartheta(l,y)$ is of class $C^2$, and $\dot U,\ddot U$
solve \eqref{II:flat:eq-var}, with
\[
\dot U(l,y)=-\frac12\,\E\int_{l_0}^l\dot\sigma(\lambda)\,c(\lambda,Y_\lambda)\dd\lambda,\qquad
\ddot U(l,y)=\E\int_{l_0}^l\bigl(\dot U_y^2+\dot\sigma\,\dot U_{yy}\bigr)(\lambda,Y_\lambda)\dd\lambda,
\]
where $Y$ starts at $(l,y)$ and runs downward in $l$. Put
$\dot\Gamma(l)=\frac12\int_0^l\dot\sigma(\lambda)\lambda^{-1}\dd\lambda$. There is $C$, uniform in
$\vartheta\in[0,1]$ and $l\in[l_0,1]$, such that:
\begin{enumerate}[label=\textup{(\alph*)}]
\item $|\dot U(l,y)+\dot\Gamma(l)\1_{\{y\le0\}}|+|\ddot U(l,y)|\le C(1+y^2)^{-1}$;
\item $|c_y|+|c_{yy}|+|\dot U_y|+|\dot U_{yy}|+|\mathcal Z_y|+|\mathcal Z_{yy}|\le C(1+|y|)^{-3}$
  for $y\le0$, and $\le C\e^{-y^2/C}$ for $y\ge0$, where $\mathcal Z=\dot U+\frac K2c$.
\end{enumerate}
Consequently $I\in C^2([0,1])$, and
\begin{align*}
I'(\vartheta)&=\int_\R\bigl[\dot U(1,y)+\dot\Gamma(1)\1_{\{y\le0\}}\bigr]\dd y,\\
I''(\vartheta)&=\int_\R\ddot U(1,y)\dd y=\int_{l_0}^1\!\!\int_\R p_l\bigl(\dot U_y^2+\dot\sigma\,\dot U_{yy}\bigr)\dd y\,\dd l .
\end{align*}
\end{lemma}

\begin{proof}
\emph{Smoothness.} On each block, \eqref{II:flat:eq-colehopf} expresses $U^\vartheta$ as
$\sigma_j\log$ of a Gaussian integral of $\exp(U^\vartheta(l_{j-1},\cdot)/\sigma_j)$, where
$\sigma_j=\sigma_j(\vartheta)$ is affine in $\vartheta$ and at least one on $[0,1]$, hence positive
on a neighborhood of $[0,1]$. The integrand is at most one, and derivatives in
$\vartheta$ and $y$ produce polynomial factors. The Gaussian integral is at least
$\exp(-C(1+y^2))$, because $U^\vartheta(l_{j-1},x)\ge U^\vartheta(l_{j-1},0)+b(l_{j-1},0)x-x^2/(2l_{j-1})$
by concavity and $c\le1/l$ (\Cref{II:flat:lem-signs}, which holds for every positive
$\sigma$). To control derivatives of the logarithm, use the tilted Gaussian
moment argument of \Cref{II:appA:rec}(iii): the negative log density has
curvature between $\tau^{-1}$ and
$\tau^{-1}+(\sigma_j l_{j-1})^{-1}$, where
$\tau=\sigma_j(l-l_{j-1})$, and its mode has at most linear growth in $y$.
Its polynomial moments therefore have polynomial growth in $y$, uniformly
for block parameters in compact sets. Parameter derivatives of the Gaussian
variance can be taken as $\partial_\tau P_\tau f=\frac12P_\tau f_{yy}$, so
this argument remains valid as $\tau\downarrow0$. Induction over the finite
set of blocks now shows that $U^\vartheta$ is smooth in $(\vartheta,y)$ on
each block, with derivatives of polynomial growth in $y$, locally uniformly
in $\vartheta$, and continuous in $l$. Differentiating
\eqref{II:flat:eq-lpde} in $\vartheta$ gives \eqref{II:flat:eq-var}. The drift $b$ is Lipschitz in
$y$, and the equations for $\dot U,\ddot U$ are linear, without potential, with
sources of polynomial growth and zero data at $l_0$; It\^o's formula on each
block and the Markov property give the representations.

\emph{Tails.} The bounds (b) for $c_y,c_{yy}$ are \Cref{II:flat:lem-tails}(c), because
$l\ge l_0$. Differentiate the representation of $\dot U$ in $y$ along the flow.
Its Jacobian $J_\lambda=\partial_yY_\lambda=\exp(-\int_\lambda^lc(\lambda',Y_{\lambda'})\dd\lambda')$ lies in
$(0,1]$ and satisfies $\partial_yJ_\lambda=-J_\lambda\int_\lambda^lc_y(\lambda',Y_{\lambda'})J_{\lambda'}\dd\lambda'$.
Since $c_y$ and $c_{yy}$ are bounded, differentiation under the expectation is
legitimate, and
\[
|\dot U_y(l,y)|\le C\,\E\int_{l_0}^l|c_y(\lambda,Y_\lambda)|\dd\lambda,\qquad
|\dot U_{yy}(l,y)|\le C\,\E\int_{l_0}^l\Bigl(|c_{yy}|+|c_y|\int_\lambda^l|c_y|\Bigr)(\lambda,Y_\lambda)\dd\lambda .
\]
By \Cref{II:appC:lem-transport}(a),(b), read in the variable $l$, for $y\le-C$ the path
stays below $y/C$ with probability at least $1-2\e^{-y^2/C}$, and for $y\ge0$ it
stays above $y/2$ with probability at least $1-\e^{-y^2/C}$. Since $c_y$ and $c_{yy}$ are
bounded, this transfers their tails to $\dot U_y$ and $\dot U_{yy}$, and hence to
$\mathcal Z_y=\dot U_y+\frac K2c_y$ and $\mathcal Z_{yy}=\dot U_{yy}+\frac K2c_{yy}$. For (a), when
$y\le0$,
\[
\dot U(l,y)+\dot\Gamma(l)=\frac12\,\E\int_{l_0}^l\frac{\dot\sigma(\lambda)}\lambda\bigl(1-v(\lambda,Y_\lambda)\bigr)\dd\lambda ,
\]
and $1-v$ is bounded by one and by $C(1+Y_\lambda^2)^{-1}$ when $Y_\lambda\le0$
(\Cref{II:flat:lem-tails}(b)); bounding $|\dot\sigma|$ and using the transport
estimate gives $|\dot U+\dot\Gamma|\le C(1+y^2)^{-1}$. No sign of
$\dot\sigma=K'$ is required here: an ordered segment $K\ge0$ can have
$K'$ of both signs. When $y>0$,
$|\dot U|\le C\,\E\int c(\lambda,Y_\lambda)\dd\lambda$, and $c=v/\lambda$ has Gaussian decay on the
right. The bound on $\ddot U$ follows from its representation, (b), and the
transport estimate.

\emph{Derivatives of $I$.} In \eqref{II:flat:eq-Il}, the counterterms are affine in
$\sigma$, so the first and second $\vartheta$-derivatives of the integrand are
$\dot U(1,y)+\dot\Gamma(1)\1_{\{y\le0\}}$ and $\ddot U(1,y)$. They are continuous in $\vartheta$ and
dominated by $C(1+y^2)^{-1}$ uniformly in $\vartheta$, so we may differentiate under the
integral. Finally, the representation of $\ddot U$ and Fubini's theorem give
$\int\ddot U(1,y)\dd y=\int_{l_0}^1\int p_l\,(\dot U_y^2+\dot\sigma\dot U_{yy})$, because $p_l$ is the
density of the image of Lebesgue measure under the flow from level $1$ to level
$l$. The integrand is absolutely integrable by (b) and $p_l\le1/l_0$.
\end{proof}

The same argument gives a transport identity for the flat density. Let
$l_0\le l'<l\le1$, and let $g$ be $C^{1,2}$ on each block and continuous in the
level, such that $g$ and $f:=g_l-\mathcal Gg$ are bounded on $[l',l]\times\R$, $g(l,\cdot)$
and $g(l',\cdot)$ are integrable, and $\int_{l'}^l\int_\R|f|<\infty$. Integrating the
Feynman--Kac formula $g(l,y)=\E g(l',Y_{l'})+\E\int_{l'}^lf(\lambda,Y_\lambda)\dd\lambda$, for $Y$
started at $(l,y)$, against $p_l(y)\dd y$, and using that $Y_\lambda$ then has density
$p_\lambda$ for $\lambda\le l$, we obtain
\begin{equation}\label{II:appC:eq-ptransport}
\int_\R p_l\,g(l,\cdot)-\int_\R p_{l'}\,g(l',\cdot)=\int_{l'}^l\!\!\int_\R p_\lambda\,f(\lambda,\cdot)\dd\lambda .
\end{equation}

\begin{proof}[Proof of \Cref{II:flat:prop-zform}]
By \Cref{II:appC:lem-derivs}, $I\in C^2([0,1])$ and $I''=\iint p\,(\dot U_y^2+K'\dot U_{yy})$, since
$K'=\dot\sigma$. Write $\mathcal D=\partial_l-\mathcal G$. The commutator
$\partial_y(\mathcal Gf)=\mathcal Gf_y-cf_y$ gives $\mathcal D(f_y)=\partial_y(\mathcal Df)-cf_y$. With
$\mathcal Dc=-c^2$ and $\mathcal D\mathcal Z=-\frac12Kc^2$ from \eqref{II:flat:eq-Z}, this gives
\[
\mathcal Dc_{yy}=-3c_y^2-4cc_{yy},\qquad
\mathcal D\mathcal Z_{yy}=-K(c_y^2+cc_{yy})-c_y\mathcal Z_y-2c\mathcal Z_{yy}.
\]
Put $\Omega=K\mathcal Z_{yy}-\frac14K^2c_{yy}$. Since $K$ depends on $l$ only,
$\mathcal D(Kf)=K'f+K\mathcal Df$, and therefore
\[
\mathcal D\Omega=K'\mathcal Z_{yy}-Kc_y\mathcal Z_y-2Kc\mathcal Z_{yy}-\tfrac12KK'c_{yy}-\tfrac14K^2c_y^2 .
\]
Substituting $\dot U=\mathcal Z-\frac12Kc$, we obtain the pointwise identity
\[
\dot U_y^2+K'\dot U_{yy}
=\bigl(\mathcal Z_y-\tfrac12Kc_y\bigr)^2+K'\bigl(\mathcal Z_{yy}-\tfrac12Kc_{yy}\bigr)
=\mathcal Z_y^2+2Kc\mathcal Z_{yy}+\tfrac12K^2c_y^2+\mathcal D\Omega .
\]
Every term is integrable against $p\,\dd y\,\dd l$ on $[l_0,1]\times\R$, by
\Cref{II:appC:lem-derivs}(b), the boundedness of $c,c_y,K,K'$ and $p\le1/l_0$; the same
bounds verify the hypotheses of \eqref{II:appC:eq-ptransport} for $g=\Omega$. By
\eqref{II:appC:eq-ptransport} with $l'=l_0$ and $l=1$,
\[
\int_{l_0}^1\!\!\int_\R p\,\mathcal D\Omega=\int_\R p_1\Omega(1,\cdot)-\int_\R p_{l_0}\Omega(l_0,\cdot)=0 .
\]
Indeed, $K(l_0)=0$; and $p_1=1$, while
$\int\Omega(1,\cdot)=K(1)\int\mathcal Z_{yy}(1,\cdot)-\frac14K(1)^2\int c_{yy}(1,\cdot)=0$ because
$\mathcal Z_y(1,\cdot)$ and $c_y(1,\cdot)$ tend to zero at $\pm\infty$. Finally, integrating by parts
in $y$,
\[
\int_\R p_lc\,\mathcal Z_{yy}\dd y=-\int_\R(p_lc)_y\,\mathcal Z_y\dd y .
\]
The boundary terms vanish because $p_lc$ is bounded and $\mathcal Z_y$ tends to zero,
and the right side converges because $p_lc$ is bounded and monotone
(\Cref{II:flat:prop-mono}) and $\mathcal Z_y$ is bounded. This proves \eqref{II:flat:eq-zform}.
\end{proof}

\chapter{Proofs for the local analysis at the crossing}\label{II:app:local}

This appendix proves the lemmas of \Cref{II:sec:frsb}. \Cref{II:appD:ss-const} proves the signs of the flat constants (\Cref{II:frsb:lem-flatconst}). \Cref{II:appD:ss-rs} computes the transition kernel of the replica-symmetric top diffusion (\Cref{II:appD:lem-kernel}), uses it to prove \Cref{II:frsb:prop-rsobstacle}, and proves \Cref{II:frsb:lem-rsfamily}. \Cref{II:appD:ss-nsc} proves the natural-scale continuity \Cref{II:frsb:lem-natcont} by one compactness argument in rescaled variables. \Cref{II:appD:ss-bottom} proves the bottom comparison \Cref{II:frsb:lem-bottom} by a weighted parabolic comparison. Throughout we use the Gaussian facts of \Cref{II:fun:gauss,II:appC:lem-gauss}; in particular $R'=-V$, $\Rbar'=1-V$, and the identity \eqref{II:fun:Vpp} for $V''$.

\section{Flat constants}\label{II:appD:ss-const}

\begin{proof}[Proof of \Cref{II:frsb:lem-flatconst}]
Put $p_V=\int(1-2V)V'^2$. By \eqref{II:fun:Vpp} and $(2R+z)'=1-2V$, multiplying \eqref{II:fun:Vpp} by $V''$ and integrating by parts gives
\[
 \int(2R+z)V'V''=-\frac12\int(1-2V)V'^2,\qquad \int V(1-V)V''=-\int(1-2V)V'^2,
\]
where the boundary terms $(2R+z)V'^2$ and $V(1-V)V'$ vanish at $\pm\infty$ by \Cref{II:appC:lem-gauss}(a). Hence $\cI_2=\frac12p_V+2p_V=\frac52p_V$.

Next let $F\in C^2([0,1])$ with $F(0)=F(1)=0$. By \eqref{II:fun:Vpp}, the derivative of $F'(V)V'+(2R+z)F(V)$ is $F''(V)V'^2-2F'(V)V(1-V)+(1-2V)F(V)$. This function tends to zero at $\pm\infty$: at $+\infty$ by the Gaussian decay of $V$ and $V'$, and at $-\infty$ because $F(V)=O(1-V)=O(z^{-2})$, $2R+z=O(|z|)$, and $V'\to0$ (\Cref{II:appC:lem-gauss}(a)). Hence
\[
 \int F''(V)V'^2=\int\bigl[2F'(V)V(1-V)-(1-2V)F(V)\bigr].
\]
The choice $F(v)=(v^2-v)/2$ gives $A_V=\int V(1-V)(V-\frac12)=B_V-\frac12c_0$, and the choice $F(v)=v^2(1-v)/2$ gives $\int(1-3V)V'^2=\frac12\int V^2(1-V)(3-4V)$. Since $\int VV'^2=\frac12(A_V-p_V)$, these identities give
\[
 \int(3V-1)V'^2=\frac{A_V-3p_V}2,\qquad \int V^2(1-V)(1-3V)=\frac{9p_V-3A_V-5B_V}4 .
\]
With $p_V=\frac25\cI_2$ we obtain, for every $k\in\R$,
\begin{align*}
 \int\bigl[V''^2+4k(3V-1)V'^2+2k^2V^2(1-V)(1-3V)\bigr]&=\frac{1+(3k-2)^2}5\,\cI_2\\
 &\quad+\Bigl(2k-\frac32k^2\Bigr)A_V-\frac52k^2B_V .
\end{align*}
At $k=x_{\mathrm f}$ we have $A_V=2x_{\mathrm f}B_V$ and $B_V(1-2x_{\mathrm f})=B_V-A_V=\frac12c_0$, so the last two terms equal $\frac32x_{\mathrm f}^2(1-2x_{\mathrm f})B_V=\frac34x_{\mathrm f}^2c_0$. This is the formula for $\Sigma_{\rm flat}$, which is positive because $\cI_2>0$. Finally $x_{\mathrm f}=A_V/(2B_V)=\frac12-c_0/(4B_V)$ is positive because $A_V>0$, and $x_{\mathrm f}<\frac14$ because $c_0=\int V(1-V)>\int V^2(1-V)=B_V$, as $0<V<1$.
\end{proof}

\section{The replica-symmetric kernel, obstacle, and family}\label{II:appD:ss-rs}

For $0<\rho<1$ and $z_0,z\in\R$ put
\[
 \Pi_\rho(z_0,z)=\sqrt\rho\,\phi_{1-\rho}\bigl(\sqrt\rho\,z-z_0\bigr)\frac{\Phi(z)}{\Phi(z_0)},\qquad \nu(z)=\Phi(z)^2\e^{z^2/2},
\]
where $\phi_s$ is the $N(0,s)$ density. For $c\in\R$ let $g_c(z_0)=\Pi_\rho(z_0,(-\infty,c])-\1_{\{z_0\le c\}}$.

\begin{lemma}\label{II:appD:lem-kernel}
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\Pi_\rho(z_0,\cdot)$ is the law at time $\log(1/\rho)$ of the diffusion \eqref{II:flat:eq-topdiff} started at $z_0$; in particular $\Pi_\rho\Pi_{\rho'}=\Pi_{\rho\rho'}$. The detailed balance identity $\nu(z_0)\Pi_\rho(z_0,z)=\nu(z)\Pi_\rho(z,z_0)$ holds, $\nu$ is strictly increasing, $\int_{-\infty}^c\nu<\infty$ for every $c$, and $\Pi_\rho(z_0,\cdot)$ is strictly increasing in $z_0$ in the likelihood ratio order. Moreover $\Pi_\rho(z_0,\cdot)$ is the law of
\[
 \sqrt\rho\,z_0+\frac{1-\rho}{\sqrt\rho}\,\mathsf T+\sqrt{1-\rho}\,N,
\]
where $\mathsf T$ has the law of $N(z_0,1)$ conditioned on $[0,\infty)$ and $N\sim N(0,1)$ is independent of $\mathsf T$.
\item $\int\nu|g_c|\le2\int_{-\infty}^c\nu$ and $\int\nu g_c=0$ for every $c$.
\item Put $\varkappa_1=\min_{[-1,1]}(2R(z)+z)$ and $\varkappa_2=\phi(2)\Phi(-4)$. Then $\varkappa_1\ge\min\{2\phi(1),4\phi_0-1\}>0$, and $g_c(z_0)\ge\varkappa_2$ whenever $\rho\in[\frac14,1)$, $c\in[-1,0]$ and $z_0\in(c,c+\sqrt{1-\rho})$.
\item Let $p_0=\nu f_0$ be a probability density with $f_0$ nonincreasing, let $Z_0\sim p_0$, and let $Z_\rho$ have the law $\int p_0(z_0)\Pi_\rho(z_0,\cdot)\dd z_0$. Then $Z_\rho$ has the density $\nu f_\rho$ with $f_\rho(z)=\int\Pi_\rho(z,z_0)f_0(z_0)\dd z_0$ nonincreasing, and
\[
 \Prob(Z_\rho\le c)-\Prob(Z_0\le c)=\int\nu\bigl(f_0-f_0(c)\bigr)g_c\le0\qquad(c\in\R).
\]
If $f_0$ is strictly decreasing, then $f_\rho$ is strictly decreasing, the inequality is strict for every $c$, and $\E h(Z_\rho)<\E h(Z_0)$ for every bounded, strictly decreasing $h\in C^1(\R)$ with $h'$ integrable.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Consider the order parameter $\1_{[0,1]}$ at the margin $0$. By \eqref{II:fun:top}, $u(q,x)=\log H(q,x)$ with $H(q,x)=\Phi(x/\sqrt{1-q})$ on $[0,1)$, and $H_q+\frac12H_{xx}=0$. Hence the diffusion \eqref{II:fun:X} with drift $b=H_x/H$, started at $(0,z_0)$, is the Doob transform of Brownian motion by $H$, with transition densities $\phi_{q_2-q_1}(x_2-x_1)H(q_2,x_2)/H(q_1,x_1)$ by \eqref{II:fun:doob}. Put $Z_\varsigma=X_q/\sqrt{1-q}$ with $\varsigma=\log(1/(1-q))$. It\^o's formula gives $\dd Z=(R(Z)+\frac12Z)\dd\varsigma+(1-q)^{-1/2}\dd B_q$, and the martingale part is a Brownian motion in the time $\varsigma$; so $Z$ solves \eqref{II:flat:eq-topdiff}, whose drift has the bounded derivative $\frac12-V$, so that its solution is unique. In the variables $x_i=\sqrt{1-q_i}\,z_i$, with $\rho=(1-q_2)/(1-q_1)$, the transition density of $Z$ becomes $\sqrt{1-q_2}\,\phi_{q_2-q_1}(\sqrt{1-q_2}\,z_2-\sqrt{1-q_1}\,z_1)\Phi(z_2)/\Phi(z_1)=\Pi_\rho(z_1,z_2)$. This proves the first assertion; the semigroup property follows from the Markov property and time homogeneity.

For detailed balance, $\nu(z_0)\Pi_\rho(z_0,z)=\Phi(z_0)\Phi(z)\sqrt\rho\,(2\pi(1-\rho))^{-1/2}\e^{E}$ with $E=(2\sqrt\rho\,zz_0-\rho z^2-\rho z_0^2)/(2(1-\rho))$, which is symmetric in $(z_0,z)$. Next $(\log\nu)'=2R+z>0$, because $R(z)>z_-$ (\Cref{II:fun:gauss}(a)). For $z<-1$, $\Phi(z)\le\phi(z)/|z|$ (\Cref{II:fun:gauss}(b)) gives $\nu(z)\le\e^{-z^2/2}/(2\pi z^2)$, so $\int_{-\infty}^c\nu<\infty$. The mixed derivative $\partial_z\partial_{z_0}\log\Pi_\rho(z_0,z)=\sqrt\rho/(1-\rho)>0$ gives the strict likelihood ratio order. For the representation, let $Y'\sim N(z_0/\sqrt\rho,(1-\rho)/\rho)$ and $G'\sim N(0,1)$ be independent. The density of $Y'$ is $\sqrt\rho\,\phi_{1-\rho}(\sqrt\rho z-z_0)$, and $\Prob(G'\le Y')=\Phi(z_0)$, so $\Pi_\rho(z_0,\cdot)$ is the law of $Y'$ conditioned on $\{G'\le Y'\}$. Put $W=G'-Y'$, so that $\Var W=1/\rho$ and $\Cov(Y',W)=-(1-\rho)/\rho$. Gaussian regression gives $Y'=\sqrt\rho\,z_0-(1-\rho)W+\sqrt{1-\rho}\,N$ with $N\sim N(0,1)$ independent of $W$. Writing $-W=\mathsf T/\sqrt\rho$ with $\mathsf T\sim N(z_0,1)$, the event $\{G'\le Y'\}$ is $\{\mathsf T\ge0\}$, which proves the representation.

(b) Detailed balance and Tonelli's theorem give
\[
 \int\nu(z_0)\Pi_\rho\bigl(z_0,(-\infty,c]\bigr)\dd z_0=\int_{-\infty}^c\nu(z)\Bigl(\int\Pi_\rho(z,z_0)\dd z_0\Bigr)\dd z=\int_{-\infty}^c\nu<\infty .
\]
Subtracting $\int_{-\infty}^c\nu$ gives $\int\nu g_c=0$, and the sum of the two integrals bounds $\int\nu|g_c|$.

(c) On $[0,1]$, $2R+z\ge2R\ge2\phi(1)$. On $[-1,0]$, $R\ge R(0)=2\phi_0$, so $2R+z\ge4\phi_0-1>0$. Let $\rho\in[\frac14,1)$, $c\in[-1,0]$ and $z_0\in(c,c+\sqrt{1-\rho})\subset(-1,1)$. Then $g_c(z_0)=\Pi_\rho(z_0,(-\infty,c])$. On the event $\{\mathsf T\le1,\ N\le-4\}$ the variable of (a) is at most $\sqrt\rho z_0+2(1-\rho)-4\sqrt{1-\rho}$, because $(1-\rho)/\sqrt\rho\le2(1-\rho)$. Moreover $c-\sqrt\rho z_0\ge c(1-\sqrt\rho)-\sqrt\rho\sqrt{1-\rho}\ge-(1-\rho)-\sqrt{1-\rho}$, and $3(1-\rho)\le3\sqrt{1-\rho}$. Hence the variable is at most $c$ on this event. Since $\Prob(\mathsf T\le1)\ge\Phi(1-z_0)-\Phi(-z_0)\ge\phi(2)$ and $\mathsf T$, $N$ are independent, $g_c(z_0)\ge\varkappa_2$.

(d) By detailed balance, $\int\nu(z_0)f_0(z_0)\Pi_\rho(z_0,z)\dd z_0=\nu(z)f_\rho(z)$. By the likelihood ratio order (see \cite{ShakedShanthikumar2007}), $\Pi_\rho(z,\cdot)$ is stochastically increasing in $z$, strictly because it has a positive density; so $f_\rho$ is nonincreasing, and strictly decreasing if $f_0$ is. Next, $\Prob(Z_\rho\le c)-\Prob(Z_0\le c)=\int p_0g_c=\int\nu(f_0-f_0(c))g_c$, where we used $\int\nu g_c=0$ and the integrability of $\nu g_c$ from (b). The integrand is nonpositive: for $z_0\le c$, $g_c\le0$ and $f_0(z_0)\ge f_0(c)$; for $z_0>c$, $g_c\ge0$ and $f_0(z_0)\le f_0(c)$. If $f_0$ is strictly decreasing, the integrand is negative on $(-\infty,c)$, where $g_c=-\Pi_\rho(\cdot,(c,\infty))<0$. Finally, for $h$ as stated, $h(z)=h(+\infty)+\int_z^\infty|h'(c)|\dd c$, and Tonelli's theorem gives $\E h(Z_\rho)-\E h(Z_0)=\int|h'(c)|[\Prob(Z_\rho\le c)-\Prob(Z_0\le c)]\dd c<0$.
\end{proof}

We now describe the Parisi diffusion of $\gamma_{\mathrm d}$ at $\kd$. Write $\beta=\beta_{\mathrm d}=\sqrt{\delta_{\mathrm d}/\qd}$ and $k=\kd/\sqrt{\qd}$, and let $Z_{\mathrm d}=(X_{\qd}-\kd)/\sqrt{\delta_{\mathrm d}}$. Since $X_{\qd}=B_{\qd}$, $Z_{\mathrm d}$ has the density $w_{\mathrm d}(z)=\beta\phi(k+\beta z)$.

\emph{Above the atom.} On $[\qd,1)$, $\gamma_{\mathrm d}=1$ and $u(q,x)=\log\Phi((x-\kd)/\sqrt{1-q})$ by \eqref{II:fun:top}. The computation in the proof of \Cref{II:appD:lem-kernel}(a), with the margin $\kd$ and the initial level $\qd$, shows that $Z_\rho:=(X_q-\kd)/\sqrt{1-q}$, with $\rho=\hat s(q)\in(0,1]$, starts from $Z_1=Z_{\mathrm d}$ and has the transition kernels $\Pi$. By \eqref{II:fun:topderiv}, $v(q,X_q)=V(Z_\rho)$, so $S_{\mathrm d}(q)=\alpha\E V(Z_\rho)^2$.

\emph{Below the atom.} On $[0,\qd)$, $\gamma_{\mathrm d}=0$, $X=B$, and $\lambda_{\mathrm d}=\delta_{\mathrm d}$. By \Cref{II:lem:generator}(a), $\cL c=\gamma c^2=0$ there, so $c(q,\cdot)$ is the heat flow of $c(\qd,\cdot)$. With $Z'_q=(X_q-\kd)/\sqrt{\delta_{\mathrm d}}$ and $t=\hat s(q)-1=(\qd-q)/\delta_{\mathrm d}$, this gives $v(q,X_q)=\E[V(Z'_q+\sqrt tG)\mid Z'_q]$, where $G\sim N(0,1)$ is independent of $Z'_q$, and $Z'_q+\sqrt tG$ has the law of $Z_{\mathrm d}$.

We use the positive constants $\varkappa_1,\varkappa_2$ of \Cref{II:appD:lem-kernel}(c) and
\begin{align*}
 \varkappa_3&=(2\Phi(1)-1)\min_{[-2,2]}|V'|,\\
 \varkappa_4&=\frac{(V(-1)^2-V(0)^2)\,\nu(-1)\,\phi(1)\,\varkappa_1\varkappa_2}{4\nu(1)},\\
 \varkappa_5&=2\phi(1)\varkappa_3^2 ;
\end{align*}
they are positive because $V'<0$ (\Cref{II:fun:gauss}(a)).

\begin{proof}[Proof of \Cref{II:frsb:prop-rsobstacle}]
By \Cref{II:prop:crossing}(iii) and $|\kd|\le e$, we may choose $e_{\mathrm o}$ so small that for $0<e<e_{\mathrm o}$:
\begin{gather*}
 \beta^2\le\tfrac12,\quad \beta|k|\le\phi_0,\quad \beta+|k|\le\tfrac1{\sqrt3},\quad \beta|k|+\beta^2\le\tfrac12\varkappa_1,\\
 |\kd|+\sqrt{\delta_{\mathrm d}}\le\sqrt{\qd-\delta_{\mathrm d}},\quad c_\beta e\le\beta\le C_\beta e,
\end{gather*}
with numerical $c_\beta,C_\beta>0$.

(a) \emph{Below $\qd$.} By \eqref{II:frsb:eq-Sprime} with $\gamma_{\mathrm d}=0$, $S_{\mathrm d}'=\alpha\cN>0$ on $[0,\qd)$, since $v_x<0$; so $S_{\mathrm d}$ is strictly increasing on $[0,\qd]$.

\emph{Above $\qd$.} Let $f_0=w_{\mathrm d}/\nu$. Then $(\log f_0)'(z)=-\beta(k+\beta z)-(2R(z)+z)$. For $z\in[0,1]$, $2R(z)+z\ge2\phi(1)>\phi_0$; for $z>1$, $2R+z>1>\phi_0$; in both cases $-\beta(k+\beta z)\le\beta|k|$. For $z=-t<0$, $-\beta(k+\beta z)\le\beta|k|+\beta^2t\le\beta|k|+\frac12t$, and
\[
 2R(-t)-\tfrac32t>\max\bigl\{\tfrac12t,\ 4\phi_0-\tfrac32t\bigr\}\ge\phi_0,
\]
because $R(-t)>t$ (\Cref{II:fun:gauss}(b)) and $R(-t)>R(0)=2\phi_0$, as $R$ is decreasing. In all cases $(\log f_0)'<\beta|k|-\phi_0\le0$, so $f_0$ is strictly decreasing. Let $0<\rho'<\rho\le1$. By \Cref{II:appD:lem-kernel}(d) (with nothing to prove if $\rho=1$), $Z_\rho$ has a density $\nu f_\rho$ with $f_\rho$ strictly decreasing. By the semigroup property, $Z_{\rho'}$ is obtained from $Z_\rho$ by the kernel $\Pi_{\rho'/\rho}$. Applying \Cref{II:appD:lem-kernel}(d) again, with the initial density $\nu f_\rho$ and the strictly decreasing function $h=V^2$ (for which $|h'|=2V|V'|$ is integrable), gives $\E V(Z_{\rho'})^2<\E V(Z_\rho)^2$. Hence $S_{\mathrm d}$ is strictly decreasing on $[\qd,1)$.

Since $S_{\mathrm d}(\qd)=1$ and $D_{\mathrm d}(\qd)=0$, the function $D_{\mathrm d}(q)=\int_{\qd}^q(S_{\mathrm d}-1)\lambda_{\mathrm d}^{-2}$ is positive on $[0,\qd)$ and negative on $(\qd,1)$. As $\cH_{\mathrm d}'=-D_{\mathrm d}/2$, the point $\qd$ is the unique minimum point of $\cH_{\mathrm d}$ on $[0,1)$.

(b) \emph{Above $\qd$.} Let $\rho\in[\frac14,1)$ and let $q$ be the level with $\hat s(q)=\rho$. Put $h=V^2$. Since $h$ is decreasing with $h(+\infty)=0$, Tonelli's theorem gives $\E h(Z)=\int|h'(c)|\Prob(Z\le c)\dd c$ for every random variable $Z$. Since $1-S_{\mathrm d}(q)=\alpha(\E h(Z_1)-\E h(Z_\rho))$, and since the integrand in \Cref{II:appD:lem-kernel}(d) is nonpositive everywhere,
\begin{align*}
 1-S_{\mathrm d}(q)&=\alpha\int|h'(c)|\bigl[\Prob(Z_1\le c)-\Prob(Z_\rho\le c)\bigr]\dd c,\\
 \Prob(Z_1\le c)-\Prob(Z_\rho\le c)&=\int\nu\,|f_0-f_0(c)|\,|g_c| .
\end{align*}
Restrict to $c\in[-1,0]$ and $z_0\in(c,c+\sqrt{1-\rho})\subset(-1,1)$. There $g_c(z_0)\ge\varkappa_2$ by \Cref{II:appD:lem-kernel}(c), and $\nu(z_0)\ge\nu(-1)$. On $[-1,1]$ we have $w_{\mathrm d}\ge\beta\phi(1)$, because $|k+\beta z|\le1$, and $\nu\le\nu(1)$, so $f_0\ge\beta\phi(1)/\nu(1)$; also $|(\log f_0)'|\ge\varkappa_1-\beta|k|-\beta^2\ge\frac12\varkappa_1$. Hence $|f_0(z_0)-f_0(c)|\ge\beta\phi(1)\varkappa_1(z_0-c)/(2\nu(1))$, and integrating over $z_0$ and then over $c\in[-1,0]$, where $\int_{-1}^0|h'|=V(-1)^2-V(0)^2$,
\[
 1-S_{\mathrm d}(q)\ge\alpha \beta\,\varkappa_4\,(1-\rho)\qquad(\tfrac14\le\hat s(q)=\rho<1).
\]
Since $D_{\mathrm d}(\qd)=0$, \eqref{II:frsb:eq-anchor} for $\gamma_{\mathrm d}$ gives $G_{\mathrm d}(q)=\cA_{\mathrm d}(\qd,q)$. For $q\ge\qd$ we have $\lambda_{\mathrm d}(r')=1-r'=\delta_{\mathrm d}\hat s(r')$, and in the variable $\hat s'=\hat s(r')$,
\begin{align*}
 G_{\mathrm d}(q)&=\frac12\int_{\hat s(q)}^1\bigl(\hat s'-\hat s(q)\bigr)\bigl(1-S_{\mathrm d}\bigr)\hat s'^{-2}\dd\hat s'\\
 &\ge\frac{\alpha \beta\varkappa_4}2\int_{\hat s(q)}^1(\hat s'-\hat s(q))(1-\hat s')\dd\hat s'=\frac{\alpha \beta\varkappa_4}{12}\bigl(1-\hat s(q)\bigr)^3
\end{align*}
for $\frac14\le\hat s(q)\le1$.

\emph{Below $\qd$.} Let $q<\qd$ with $t=\hat s(q)-1\in(0,1]$. Since $\alpha\E V(Z_{\mathrm d})^2=S_{\mathrm d}(\qd)=1$, the description below the atom gives
\[
 1-S_{\mathrm d}(q)=\alpha\E\Var\bigl(V(Z'_q+\sqrt tG)\bigm|Z'_q\bigr).
\]
For a $C^1$ function $F$ with bounded derivative, the Cauchy--Schwarz inequality and Gaussian integration by parts give $\Var F(\sqrt tG)\ge(\E[F(\sqrt tG)G])^2=t(\E F'(\sqrt tG))^2$, which is the lower bound of \cite{Cacoullos1982}. For $|z|\le1$ and $t\le1$, $|\E V'(z+\sqrt tG)|\ge\E[|V'(z+\sqrt tG)|;|G|\le1]\ge\varkappa_3$, because $V'<0$. The density of $Z'_q$ at $z\in[-1,1]$ is $\sqrt{\delta_{\mathrm d}/q}\,\phi((\kd+\sqrt{\delta_{\mathrm d}}z)/\sqrt q)\ge\beta\phi(1)$, because $q\le\qd$ and $|\kd|+\sqrt{\delta_{\mathrm d}}\le\sqrt{\qd-\delta_{\mathrm d}}\le\sqrt q$. Hence $1-S_{\mathrm d}(q)\ge\alpha \beta\varkappa_5t$ for $t\in(0,1]$. Since $\lambda_{\mathrm d}=\delta_{\mathrm d}$ on $[0,\qd]$, in the variable $t'=\hat s(r')-1$,
\[
 G_{\mathrm d}(q)=\frac12\int_0^t(t-t')\bigl(1-S_{\mathrm d}\bigr)\dd t'\ge\frac{\alpha \beta\varkappa_5}{12}t^3 .
\]

\emph{Saturation.} By (a), $G_{\mathrm d}$ decreases in $\hat s$ on $(0,1]$ and increases on $[1,\infty)$. For $\hat s<\frac14$ and $\hat s>2$ we may therefore use the values at $\frac14$ and at $2$. With $\varkappa_{\mathrm o}=\min\{\varkappa_4,\varkappa_5\}$ this gives $G_{\mathrm d}\ge\frac1{12}\alpha \beta\varkappa_{\mathrm o}\min\{|\hat s-1|,\frac34\}^3$, and $\alpha \beta\ge2c_\beta e$.

(c) \emph{Above $\qd$.} Let $\rho=\hat s(q)\in[\frac14,1)$ and $\varsigma=\log(1/\rho)$. By \eqref{II:flat:eq-AV}, the generator of \eqref{II:flat:eq-topdiff} maps $V^2$ to $k_1=V'^2-2V^2(1-V)$, which is bounded and integrable. Dynkin's formula gives $S_{\mathrm d}(\qd)-S_{\mathrm d}(q)=-\alpha\int_0^{\varsigma}\E k_1(Z_{\e^{-r}})\dd r$. The drift of \eqref{II:flat:eq-topdiff} has derivative $\frac12-V\ge-\frac12$. Hence two solutions driven by the same Brownian motion and started at $z_0<z_1$ satisfy $Z^{z_1}_r-Z^{z_0}_r\ge\e^{-r/2}(z_1-z_0)$ by Gronwall's inequality, so the map $z_0\mapsto Z^{z_0}_r$ is increasing and the preimage of an interval of length $h$ is an interval of length at most $\e^{r/2}h$. Since $Z$ at time $0$ has the density $w_{\mathrm d}$ and is independent of the driving Brownian motion, the law of $Z$ at time $r$ has a density at most $\e^{r/2}\sup w_{\mathrm d}\le\e^{r/2}\beta\phi_0$. Therefore
\[
 0\le1-S_{\mathrm d}(q)\le\alpha \beta\phi_0\|k_1\|_{L^1}\int_0^\varsigma\e^{r/2}\dd r\le2\alpha \beta\phi_0\|k_1\|_{L^1}\log\frac1\rho\le8\alpha \beta\phi_0\|k_1\|_{L^1}(1-\rho),
\]
where the lower bound is (a), and we used $\varsigma\le\log4$ and $\log(1/\rho)\le(1-\rho)/\rho$.

\emph{Below $\qd$.} The Gaussian Poincar\'e inequality $\Var F(\sqrt tG)\le t\E F'(\sqrt tG)^2$ \cite{Chernoff1981} (see also \cite[Theorem~3.20]{BoucheronLugosiMassart2013}) gives $1-S_{\mathrm d}(q)\le\alpha t\E V'(Z_{\mathrm d})^2\le\alpha t\beta\phi_0A_V$.

In both cases $0\le1-S_{\mathrm d}\le C'_{\mathrm o}e|\hat s-1|$ for $|\hat s-1|\le\frac34$, with a constant $C'_{\mathrm o}$. Since $\hat\lambda_{\mathrm d}=\lambda_{\mathrm d}/\delta_{\mathrm d}=\min\{\hat s,1\}\ge\frac14$ there, integration gives $|\delta_{\mathrm d}D_{\mathrm d}(q)|=|\int_{[1,\hat s(q)]}(1-S_{\mathrm d})\hat\lambda_{\mathrm d}^{-2}\dd\hat s'|\le16C'_{\mathrm o}e|\hat s-1|^2$ and $G_{\mathrm d}(q)\le8C'_{\mathrm o}e|\hat s-1|^3$. With $C_{\mathrm o}=16C'_{\mathrm o}$ this proves (c).
\end{proof}

\begin{proof}[Proof of \Cref{II:frsb:lem-rsfamily}]
Throughout, $\eta\le\frac14d_0$, $q\in\cW_\eta$, and $|\kappa-\kd|\le\eta e^2$, so that $\delta_q\in[\frac14d_0e^2,3d_0e^2]$ and $q\ge\frac12$ for small $e$.

\emph{Derivative formulas.} By \eqref{II:rs:eq-DRSderiv},
\begin{equation}\label{II:appD:eq-DRS}
 \partial_qD_{\RS}=\frac{S_{\RS}-1}{\delta_q^2}-\frac{2\alpha}{\delta_q^2}\E\bigl[R^2(1-V)\bigr](Z^q)+\frac{2D_{\RS}}{\delta_q}.
\end{equation}
Next $S_{\RS}(q)=\alpha\E p(q,B_q)$ with $p(q,x)=V((x-\kappa)/\sqrt{\delta_q})^2$, and It\^o's formula, with $\partial_q\frac{x-\kappa}{\sqrt{\delta_q}}=\frac{x-\kappa}{2\delta_q^{3/2}}$ and \eqref{II:fun:Vpp}, gives
\[
 \partial_qS_{\RS}=\frac\alpha{\delta_q}\E\bigl[V'^2+V(V''+zV')\bigr](Z^q)=\frac\alpha{\delta_q}\E\bigl[V'^2-2RVV'-2V^2(1-V)\bigr](Z^q).
\]
Differentiation under the expectation, justified by the boundedness of $V,V'$ and $R(z)\le R(0)+z_-$, gives
\[
 \partial_\kappa S_{\RS}=-\frac{2\alpha}{\sqrt{\delta_q}}\E[VV'](Z^q),\qquad \partial_\kappa D_{\RS}=\frac{2\alpha}{\delta_q^{3/2}}\E[RV](Z^q).
\]

\emph{Bounds.} The density of $Z^q$ is $\sqrt{\delta_q/q}\,\phi((\kappa+\sqrt{\delta_q}z)/\sqrt q)$. It is at most $\sqrt{2\delta_q}\,\phi_0\le Ce$, and at least $\sqrt{\delta_q}\,\phi(1)\ge ce$ on $[-1,1]$ for small $e$. The functions $V'^2$, $RVV'$, $V^2(1-V)$, and $VV'$ are integrable by \Cref{II:appC:lem-gauss}(a), and $V'^2$ is bounded below on $[-1,1]$. Moreover $RV\le R\le R(0)+z_-$ and $\E|Z^q|\le(1+|\kappa|)/\sqrt{\delta_q}$. The function $R^2(1-V)$ is bounded, by \Cref{II:fun:gauss}(a),(b). For $z=-t\le-2$, \Cref{II:fun:gauss}(a),(b) give $R(z)>t$ and $1-V(z)\ge\frac13\Rbar(z)^2\ge\frac13(t^{-1}-3t^{-3})^2\ge\frac1{48}t^{-2}$, so $R^2(1-V)\ge\frac1{48}$ on $(-\infty,-2]$; and $\Prob(Z^q\le-2)=\Phi((\kappa-2\sqrt{\delta_q})/\sqrt q)\ge\frac14$ for small $e$. Hence
\begin{equation}\label{II:appD:eq-rsbounds}
\begin{gathered}
 |\partial_qS_{\RS}|\le\frac Ce,\qquad |\partial_\kappa S_{\RS}|\le C,\qquad |\partial_\kappa D_{\RS}|\le\frac C{e^4},\\
 ce\le A_w(q)\le Ce,\qquad \E\bigl[R^2(1-V)\bigr](Z^q)\ge\frac1{192} .
\end{gathered}
\end{equation}
This proves (c) and the first sentence of (b).

(a) At $(\qd,\kd)$ we have $S_{\RS}=1$ and $D_{\RS}=0$. By \eqref{II:appD:eq-rsbounds}, $|S_{\RS}-1|\le C\eta e$ on $\cW_\eta\times[\kd-\eta e^2,\kd+\eta e^2]$, and $|D_{\RS}(\qd;\kappa)|\le C\eta/e^2$. The identity \eqref{II:appD:eq-DRS} is a linear differential equation for $D_{\RS}$ in $q$, with coefficient $2/\delta_q\le8/(d_0e^2)$ and with the other terms bounded by $C/e^4$. Gronwall's inequality over a $q$-interval of length at most $\eta e^2$ gives $|D_{\RS}|\le C\eta/e^2$ on $\cW_\eta$. Inserting these bounds and $\alpha\ge2$ into \eqref{II:appD:eq-DRS}, and using $e^{-2}\le3d_0/\delta_q$,
\[
 \partial_qD_{\RS}\le\frac{C\eta e-\frac1{48}+C\eta}{\delta_q^2}\le-\frac1{96\,\delta_q^2}
\]
for $\eta=\eta_1$ small. Now let $|\kappa-\kd|\le\eta_1'e^2$. By \eqref{II:appD:eq-rsbounds}, $|D_{\RS}(\qd;\kappa)|\le C|\kappa-\kd|/e^4$, while $\partial_qD_{\RS}\le-1/(864d_0^2e^4)$ on $\cW_{\eta_1}$, because $\delta_q\le3d_0e^2$. Hence $D_{\RS}(\cdot;\kappa)$ changes sign within distance $C_1|\kappa-\kd|$ of $\qd$, with $C_1=864d_0^2C$, and has a zero there if $C_1\eta_1'<\eta_1$. This zero is RS-stationary at $\kappa$. Since $\kRS-\kd=\thd e^2+o(e^2)$ by \Cref{II:prop:crossing}(iii), after decreasing $\eta_1'$ (so that $\eta_1'<\frac12\thd$) and $e_{\mathrm r}$ we have $\kappa\in[\kRS-c_2,\kRS)$, and by the uniqueness in \Cref{II:prop:crossing}(i) the zero is $q^*(\kappa)$. This proves (a) with $c_{\mathrm r}\le\frac1{96}$ and $C_{\mathrm r}\ge C_1$.

(b) The segments from $(\qd,\kd)$ to $(\qd,\kappa)$ and from $(\qd,\kappa)$ to $(q^*(\kappa),\kappa)$ lie in $\cW_{\eta_1}\times[\kd-\eta_1e^2,\kd+\eta_1e^2]$. By \eqref{II:appD:eq-rsbounds} and (a),
\[
 |\tau(\kappa)|=\bigl|S_{\RS}(q^*(\kappa);\kappa)-S_{\RS}(\qd;\kd)\bigr|\le\frac Ce\,C_1|\kappa-\kd|+C|\kappa-\kd|\le\frac{C_{\mathrm r}|\kappa-\kd|}e
\]
after enlarging $C_{\mathrm r}$.
\end{proof}

\section{Natural-scale continuity}\label{II:appD:ss-nsc}

\begin{proof}[Proof of \Cref{II:frsb:lem-natcont}]
We divide the proof into four steps. The first two hold for a fixed interval $[u_-,u_+]$ with $0<u_-<1<u_+$; for part (b) we take $[u_-,u_+]=[\frac12,2]$.

\proofstep{1}{Rescaling.} Put $s_{\rm lo}=\frac14u_-d_0$ and $s_{\rm hi}=4u_+d_0$. Let $e<e_{\rm st}$ be so small that $e^2s_{\rm hi}\le\frac34$; then $d_{\mathrm d}\in[\frac12d_0,2d_0]$ and $q_{\rm hi}:=1-e^2s_{\rm hi}\ge\frac14$. Every $\gamma\in\cU$ with $\hat s(\supp\mu_\gamma)\subset[u_-,u_+]$ has its support in the levels $s=(1-q)/e^2\in[\frac12u_-d_0,2u_+d_0]\subset(s_{\rm lo},s_{\rm hi})$, so its rescaled profile $\zeta_\gamma$ (\Cref{II:def:rescaled}) equals one on $[0,s_{\rm lo}]$ and zero on $(s_{\rm hi},\infty)$; the same holds for $\zeta_{\mathrm d}=\1_{[0,d_{\mathrm d}]}$. Thus all these profiles lie in $\cK(s_{\rm lo},s_{\rm hi})$. For such $\zeta$ let $U_\zeta$ solve \eqref{II:flat:eq-pde}, and put $v_\zeta=-\ell_\zeta U_{\zeta,yy}\in(0,1)$. By \Cref{II:appC:lem-dilation}, $U_\zeta$ is an instance of the finite-cutoff problem at margin zero with cutoff $1-s_{\rm lo}/s_{\rm hi}$, independent of $e$ and $\kappa$, and $u_\gamma(q,\kappa+ey)=U_{\zeta_\gamma}(s,y)$ for $s=(1-q)/e^2\in[s_{\rm lo},s_{\rm hi}]$. Since $\lambda=e^2\ell$ and $\partial_x=e^{-1}\partial_y$,
\[
 \bigl(v,\ e\,v_x,\ e^2v_{xx}\bigr)(q,\kappa+ey)=\bigl(v_\zeta,\ \partial_yv_\zeta,\ \partial_y^2v_\zeta\bigr)(s,y).
\]
Since $\gamma=0$ below $q_{\rm hi}$, $X_{q_{\rm hi}}=B_{q_{\rm hi}}$, and $(X_{q_{\rm hi}}-\kappa)/e$ has the density $e\pi$ with
\[
 \pi(y)=\pi_{e,\kappa}(y)=\frac1{\sqrt{q_{\rm hi}}}\,\phi\Bigl(\frac{\kappa+ey}{\sqrt{q_{\rm hi}}}\Bigr),\qquad 0<\pi\le2\phi_0 ,
\]
and $\pi\to\phi_0$ locally uniformly as $(e,\kappa)\to(0,0)$. Let $Y^\zeta_s(y)$, $s\le s_{\rm hi}$, be the rescaled diffusion \eqref{II:appC:eq-Y} of $\zeta$ started at level $s_{\rm hi}$ from $y$. By the Markov property at the level $q_{\rm hi}$, for every polynomial $P$ in three variables with $P(0,0,0)=0$, and with
\[
 P_\zeta=P\bigl(v_\zeta,\partial_yv_\zeta,\partial_y^2v_\zeta\bigr),\qquad r_{P,\zeta}(s,z)=P_\zeta(s,z)-P(1,0,0)\1_{\{z<0\}},
\]
we obtain, for $s=(1-q)/e^2\in[s_{\rm lo},s_{\rm hi}]$,
\begin{equation}\label{II:appD:eq-resc}
\begin{split}
 \frac1e\,\E P\bigl(v,ev_x,e^2v_{xx}\bigr)(q,X_q)&=P(1,0,0)\int\pi(y)\,\Prob\bigl(Y^\zeta_s(y)<0\bigr)\dd y\\
 &\quad+\int\pi(y)\,\E\,r_{P,\zeta}\bigl(s,Y^\zeta_s(y)\bigr)\dd y ,
\end{split}
\end{equation}
with $\zeta=\zeta_\gamma$. Both integrals converge absolutely, by the majorants of Step 2 and $\int\pi=1/e$.

\proofstep{2}{Majorants.} All constants in this step depend only on $(s_{\rm lo},s_{\rm hi})$ and $P$; they are uniform over $\zeta\in\cK(s_{\rm lo},s_{\rm hi})$, $s\in[s_{\rm lo},s_{\rm hi}]$, $e$, and $\kappa$. By \Cref{II:appC:lem-transport}(a),(b) for the class $\cK(s_{\rm lo},s_{\rm hi})$, applied from the level $s_{\rm hi}$,
\[
 \bigl|\Prob\bigl(Y^\zeta_s(y)<0\bigr)-\1_{\{y<0\}}\bigr|\le C\e^{-y^2/C}.
\]
Indeed, for $y\le-C$ the diffusion stays below $y/C<0$ with probability at least $1-2\e^{-y^2/C}$; for $y>0$ it stays above $y/2>0$ with probability at least $1-\e^{-y^2/C}$; and bounded $|y|$ is absorbed in the constant. By \Cref{II:flat:lem-tails}(b),(c), the functions $v_\zeta$, $\partial_yv_\zeta$, and $\partial_y^2v_\zeta$ are bounded, and
\begin{align*}
 |1-v_\zeta|+|\partial_yv_\zeta|+|\partial_y^2v_\zeta|&\le C(1+z^2)^{-1}\quad(z<0),\\
 v_\zeta+|\partial_yv_\zeta|+|\partial_y^2v_\zeta|&\le C\e^{-z^2/C}\quad(z\ge0),
\end{align*}
at $(s,z)$. Since $P$ is Lipschitz on bounded sets and $P(0,0,0)=0$, $|r_{P,\zeta}(s,z)|$ obeys the same two bounds. With \Cref{II:appC:lem-transport}(a),(b) once more, $\E|r_{P,\zeta}(s,Y^\zeta_s(y))|\le C(1+y^2)^{-1}$.

\proofstep{3}{Convergence.} Let $e_n\to0$ and $\kappa_n\to0$, let $\zeta_n\in\cK(s_{\rm lo},s_{\rm hi})$ converge in $L^1$ to $\zeta^0=\1_{[0,d_0]}$, let $s_n\to s_\infty\in(s_{\rm lo},s_{\rm hi})$, and let $\pi_n=\pi_{e_n,\kappa_n}$. We claim that
\begin{equation}\label{II:appD:eq-lim}
\begin{aligned}
 \int\pi_n\,\E\,r_{P,\zeta_n}\bigl(s_n,Y^{\zeta_n}_{s_n}(y)\bigr)\dd y&\longrightarrow\phi_0\int\E\,r_{P,\zeta^0}\bigl(s_\infty,Y^{\zeta^0}_{s_\infty}(y)\bigr)\dd y,\\
 \int\pi_n\bigl[\Prob\bigl(Y^{\zeta_n}_{s_n}(y)<0\bigr)-\1_{\{y<0\}}\bigr]\dd y&\longrightarrow\phi_0\int\bigl[\Prob\bigl(Y^{\zeta^0}_{s_\infty}(y)<0\bigr)-\1_{\{y<0\}}\bigr]\dd y .
\end{aligned}
\end{equation}
By \Cref{II:appC:lem-dilation}, the dilated order parameters of $\zeta_n$ converge in $L^1$ to that of $\zeta^0$. Hence, by \Cref{II:lem:regularity}(f), $\partial_y^kU_{\zeta_n}\to\partial_y^kU_{\zeta^0}$ for $k\le4$, uniformly on $[s_{\rm lo},s_{\rm hi}]\times[-M,M]$ for every $M$; by \Cref{II:lem:regularity}(a) the limits are continuous; and $\ell_{\zeta_n}\to\ell_{\zeta^0}$ uniformly because $|\ell_{\zeta_n}-\ell_{\zeta^0}|\le\|\zeta_n-\zeta^0\|_{L^1}$. Since $\partial_y^jv_\zeta=-\ell_\zeta\partial_y^{j+2}U_\zeta$, it follows that $P_{\zeta_n}(s_n,z_n)\to P_{\zeta^0}(s_\infty,z)$ whenever $z_n\to z$.

Fix a Brownian path. The difference $Y^{\zeta_n}-Y^{\zeta^0}$ of two solutions of \eqref{II:appC:eq-Y} started from $y$ solves an ordinary differential equation in the time $\varsigma=s_{\rm hi}-s$, whose right side is $\zeta_n U_{\zeta_n,y}(Y^{\zeta_n})-\zeta^0U_{\zeta^0,y}(Y^{\zeta^0})$. The function $U_{\zeta_n,y}$ is Lipschitz in $y$ with constant $1/s_{\rm lo}$, because $|U_{\zeta,yy}|=v_\zeta/\ell_\zeta\le1/s_{\rm lo}$ on $[s_{\rm lo},s_{\rm hi}]$. The remaining terms $\zeta_n|U_{\zeta_n,y}-U_{\zeta^0,y}|(Y^{\zeta^0})$ and $|\zeta_n-\zeta^0|\,U_{\zeta^0,y}(Y^{\zeta^0})$ have integrals over $\varsigma\in[0,s_{\rm hi}-s_{\rm lo}]$ that tend to zero, because the path of $Y^{\zeta^0}$ is bounded and $\|\zeta_n-\zeta^0\|_{L^1}\to0$. Gronwall's inequality gives $\sup_s|Y^{\zeta_n}_s(y)-Y^{\zeta^0}_s(y)|\to0$, and continuity of the path gives $Y^{\zeta_n}_{s_n}(y)\to Y^{\zeta^0}_{s_\infty}(y)$.

The law of $Y^{\zeta^0}_{s_\infty}(y)$ has a density, because $s_\infty<s_{\rm hi}$: in the dilated variables of \Cref{II:appC:lem-dilation} it is the Parisi diffusion at a positive level, started from $y/\sqrt{s_{\rm hi}}$ at level zero, which by \Cref{II:lem:regularity}(g) is a translate of the diffusion started from zero at the margin $-y/\sqrt{s_{\rm hi}}$, and \Cref{II:lem:tilted} applies. In particular the law does not charge $0$, so $\1_{\{Y^{\zeta_n}_{s_n}(y)<0\}}\to\1_{\{Y^{\zeta^0}_{s_\infty}(y)<0\}}$ almost surely. Hence, for every $y$, $r_{P,\zeta_n}(s_n,Y^{\zeta_n}_{s_n}(y))\to r_{P,\zeta^0}(s_\infty,Y^{\zeta^0}_{s_\infty}(y))$ almost surely. These functions are bounded uniformly in $n$, so bounded convergence gives convergence of the inner expectations and probabilities for every $y$. Since $\pi_n\to\phi_0$ pointwise and $\pi_n\le2\phi_0$, the majorants of Step 2 and dominated convergence in $y$ give \eqref{II:appD:eq-lim}.

\proofstep{4}{Proof of (a) and (b).} (a) Suppose that the claim fails for some $\omega_0>0$. Then there are $e_n\to0$, order parameters $\gamma_n$ with $\hat s(\supp\mu_{\gamma_n})\subset[u_-,u_+]$ and $\|\gamma_n-\gamma_{\mathrm d}\|_{L^1}/\delta_{\mathrm d}\to0$, and levels $q_n$ with $\hat s(q_n)\in[u_-,u_+]$ and $|S_{\gamma_n,\kd}(q_n)-S_{\mathrm d}(q_n)|\ge\omega_0e_n$, where $\kd=\kd(2+e_n)$. Then $s_n=(1-q_n)/e_n^2=d_{\mathrm d}\hat s(q_n)\in[\frac12u_-d_0,2u_+d_0]$; pass to a subsequence with $s_n\to s_\infty\in(s_{\rm lo},s_{\rm hi})$. The change of variables $q=1-e_n^2s$ gives $\|\zeta_{\gamma_n}-\zeta_{\mathrm d}\|_{L^1}=e_n^{-2}\|\gamma_n-\gamma_{\mathrm d}\|_{L^1}\to0$, and $\zeta_{\mathrm d}=\1_{[0,d_{\mathrm d}]}\to\zeta^0$ because $d_{\mathrm d}\to d_0$. So both $\zeta_{\gamma_n}$ and $\zeta_{\mathrm d}$ converge to $\zeta^0$. Both profiles are evaluated at the margin $\kd\to0$, hence with the same $\pi_n$. Apply \eqref{II:appD:eq-resc} with $P(a_1,a_2,a_3)=a_1^2$, for which $\alpha e\cdot(\text{left side})=S$, to $\gamma_n$ and to $\gamma_{\mathrm d}$, writing $\Prob(Y<0)=\1_{\{y<0\}}+[\Prob(Y<0)-\1_{\{y<0\}}]$, and subtract. The terms $\int\pi_n\1_{\{y<0\}}$ cancel, and by \eqref{II:appD:eq-lim} for both sequences the remaining terms have the same limit. Hence $(S_{\gamma_n,\kd}(q_n)-S_{\mathrm d}(q_n))/(\alpha e_n)\to0$, a contradiction.

(b) Let $\eta\le\frac14d_0$ and $e<e_{\rm st}$, let $|\kappa-\kd|\le\eta e^2$, and let $\supp\mu_\gamma\subset\cW_\eta$. Then $\hat s(\supp\mu_\gamma)\subset[1-\eta/d_{\mathrm d},1+\eta/d_{\mathrm d}]\subset[\frac12,2]$, and $\|\zeta_\gamma-\zeta_{\mathrm d}\|_{L^1}=e^{-2}\int|t-\qd|\dd\mu_\gamma(t)\le\eta$. A level $q\in[\qd-\eta e^2,Q]$ has $s=(1-q)/e^2$ with $|s-d_{\mathrm d}|\le\eta$, because $1-Q\ge\delta_{\mathrm d}-\eta e^2$. Suppose that the convergence in (b) is not uniform. Then there are $\eta_n,e_n\to0$, margins $\kappa_n$ with $|\kappa_n-\kd(2+e_n)|\le\eta_ne_n^2$, so that $\kappa_n\to0$, order parameters $\gamma_n$ with $\supp\mu_{\gamma_n}\subset\cW_{\eta_n}$, and levels $q_n$ as above, along which $\widetilde x(q_n)$ stays away from $x_{\mathrm f}$ or $\widetilde\Sigma(q_n)/\widetilde B(q_n)$ stays away from $\sigma_{\mathrm f}$. Here $\zeta_{\gamma_n}\to\zeta^0$ in $L^1$ and $s_n=(1-q_n)/e_n^2\to d_0\in(s_{\rm lo},s_{\rm hi})$. Each of the polynomials
\[
 a_1^2(1-a_1),\qquad a_2^2,\qquad (3a_1-1)a_2^2,\qquad a_3^2,\qquad a_1^2(1-a_1)(1-3a_1),
\]
evaluated at $(a_1,a_2,a_3)=(v,ev_x,e^2v_{xx})$, vanishes at $(1,0,0)$ and at $(0,0,0)$. For such $P$, $r_{P,\zeta}=P_\zeta$, and \eqref{II:appD:eq-resc}, \eqref{II:appD:eq-lim} give
\[
 \frac1{e_n}\E P\bigl(v,e_nv_x,e_n^2v_{xx}\bigr)(q_n,X_{q_n})\longrightarrow\phi_0\int\E\,P_{\zeta^0}\bigl(d_0,Y^{\zeta^0}_{d_0}(y)\bigr)\dd y .
\]
On $(d_0,s_{\rm hi}]$, $\zeta^0=0$, so $Y^{\zeta^0}$ is a Brownian motion there and $Y^{\zeta^0}_{d_0}(y)=y+W_{s_{\rm hi}-d_0}$. On $(0,d_0]$, $\zeta^0=1$ and $U_{\zeta^0}(s,y)=\log\Phi(y/\sqrt s)$ solves \eqref{II:flat:eq-pde}; hence $\ell_{\zeta^0}(d_0)=d_0$ and $v_{\zeta^0}(d_0,y)=V(y/\sqrt{d_0})$. The integrand $P_{\zeta^0}(d_0,\cdot)$ is signed, but by Step 2 it is bounded in absolute value by an integrable function; by Tonelli's theorem $\int\E|P_{\zeta^0}(d_0,y+W_{s_{\rm hi}-d_0})|\dd y=\int|P_{\zeta^0}(d_0,z)|\dd z<\infty$. Fubini's theorem and the translation invariance of Lebesgue measure therefore give
\[
 \int\E\,P_{\zeta^0}\bigl(d_0,y+W_{s_{\rm hi}-d_0}\bigr)\dd y=\int P_{\zeta^0}(d_0,z)\dd z=\sqrt{d_0}\int P\Bigl(V(w),\frac{V'(w)}{\sqrt{d_0}},\frac{V''(w)}{d_0}\Bigr)\dd w .
\]
Moreover $\lambda(q_n)/e_n^2=\ell_{\zeta_{\gamma_n}}(s_n)\to d_0$. With $\ell=\lambda/e^2$,
\[
 \widetilde x=\frac{\ell\,\E(ev_x)^2}{2\E v^2(1-v)},\qquad
 \widetilde\Sigma=\E\Bigl[\ell^2(e^2v_{xx})^2+4\widetilde x\,\ell\,(3v-1)(ev_x)^2+2\widetilde x^{\,2}v^2(1-v)(1-3v)\Bigr].
\]
Hence $e_n^{-1}\widetilde B(q_n)\to\phi_0\sqrt{d_0}\,B_V>0$, $e_n^{-1}\E(e_nv_x)^2\to\phi_0\sqrt{d_0}\,A_V/d_0$, so $\widetilde x(q_n)\to x_{\mathrm f}$, and then $e_n^{-1}\widetilde\Sigma(q_n)\to\phi_0\sqrt{d_0}\,\Sigma_{\rm flat}$. Thus $\widetilde\Sigma(q_n)/\widetilde B(q_n)\to\sigma_{\mathrm f}$, a contradiction. The consequence \eqref{II:frsb:eq-winconst} follows because $x_{\mathrm f}\in(0,\frac14)$ and $\sigma_{\mathrm f}>0$ (\Cref{II:frsb:lem-flatconst}).
\end{proof}

\section{The bottom comparison}\label{II:appD:ss-bottom}

We first record a comparison principle for the linear parabolic equations that arise, with weights adapted to the Gaussian tails. Its first step is the maximum principle for parabolic equations on unbounded domains, for functions of polynomial growth (see \cite{Friedman1964}). For $k\ge0$ and $c>0$ put
\[
 \mathfrak d_{k,c}(y)=(1+|y|)^{-k}\quad(y\le0),\qquad \mathfrak d_{k,c}(y)=\e^{-cy^2}\quad(y>0).
\]
Then $\mathfrak d_{k,c}\le\mathfrak d_{k',c'}$ if $k\ge k'$ and $c\ge c'$, and $\mathfrak d_{k,c}\mathfrak d_{k',c'}\le\mathfrak d_{k+k',\min\{c,c'\}}$.

\begin{lemma}\label{II:appD:lem-parabolic}
Let $0<T\le1$, $k\ge0$, $c_H>0$, and $C_0,C_H\ge0$. Let $0=t_0<t_1<\dots<t_n=T$, and let $\beta_1,\beta_0$ be functions on $[0,T]\times\R$ whose restrictions to each $(t_{j-1},t_j)\times\R$ extend continuously to $[t_{j-1},t_j]\times\R$, with
\[
 0\le\beta_1(t,y)\le C_0(1+y_-),\qquad \beta_0\le0 .
\]
Put $\mathsf L=\frac12\partial_{yy}+\beta_1\partial_y+\beta_0$. Let $f$ be continuous on $[0,T]\times\R$, of polynomial growth in $y$ uniformly in $t$, of class $C^{1,2}$ on each $[t_{j-1},t_j]\times\R$ (with one-sided $t$-derivatives at the endpoints), with $f(0,\cdot)=0$ and $\partial_tf=\mathsf Lf+H$ on each block.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $|H|\le C_H$, then $|f(t,y)|\le C_Ht$.
\item If $|H(t,y)|\le C_Ht\mathfrak d_{k,c_H}(y)$, then $|f(t,y)|\le Ct^2\mathfrak d_{k,\hat c}(y)$ with $\hat c=c_H/(1+2c_H)$, where $C$ depends only on $k$, $c_H$, $C_0$, and $C_H$.
\end{enumerate}
\end{lemma}

\begin{proof}
We divide the proof into three steps.

\proofstep{1}{Maximum principle.} Let $w$ be continuous on $[0,T]\times\R$, of class $C^{1,2}$ on each block, with $|w|\le C_w(1+|y|)^{p_0}$, $w(0,\cdot)\le0$, and $(\partial_t-\mathsf L)w\le0$ on each block. We show that $w\le0$. Fix $p>p_0/2$ and put $\Psi(t,y)=\e^{Kt}(1+y^2)^p$. Then $|\partial_{yy}\Psi|\le C_p\Psi$, and $|\beta_1\partial_y\Psi|\le C_0(1+|y|)\,2p|y|(1+y^2)^{p-1}\e^{Kt}\le4pC_0\Psi$, because $(1+|y|)|y|\le2(1+y^2)$; also $-\beta_0\Psi\ge0$. Hence $(\partial_t-\mathsf L)\Psi\ge(K-\frac12C_p-4pC_0)\Psi\ge\Psi$ for $K=K(p,C_0)$ large. For $\varepsilon>0$ the function $w_\varepsilon=w-\varepsilon\Psi$ satisfies $(\partial_t-\mathsf L)w_\varepsilon\le-\varepsilon\Psi<0$ on each block, $w_\varepsilon(0,\cdot)<0$, and $w_\varepsilon\to-\infty$ as $|y|\to\infty$, uniformly in $t\in[0,T]$. Suppose that $\sup w_\varepsilon>0$. The supremum is then attained at some $(t^*,y^*)$ with $t^*>0$. Choose $j$ with $t^*\in(t_{j-1},t_j]$. At $(t^*,y^*)$ we have $\partial_yw_\varepsilon=0$ and $\partial_{yy}w_\varepsilon\le0$, and the left $t$-derivative on the block $[t_{j-1},t_j]$ is nonnegative. Since $w_\varepsilon(t^*,y^*)>0$ and $\beta_0\le0$,
\[
 (\partial_t-\mathsf L)w_\varepsilon(t^*,y^*)=\partial_tw_\varepsilon-\tfrac12\partial_{yy}w_\varepsilon-\beta_1\partial_yw_\varepsilon-\beta_0w_\varepsilon\ge0,
\]
a contradiction. Hence $w_\varepsilon\le0$, and letting $\varepsilon\to0$ gives $w\le0$.

\proofstep{2}{Bounded sources.} Since $(\partial_t-\mathsf L)(C_Ht)=C_H-\beta_0C_Ht\ge C_H$, the functions $w=\pm f-C_Ht$ satisfy $(\partial_t-\mathsf L)w\le\pm H-C_H\le0$ and $w(0,\cdot)=0$. Step 1 gives (i).

\proofstep{3}{Weighted sources.} Let $\chi\in C^\infty(\R)$ satisfy $0\le\chi\le1$, $\chi=1$ on $(-\infty,-1]$ and $\chi=0$ on $[1,\infty)$. Put $c(t)=c_H/(1+2c_Ht)$, so that $\dot c(t)=-2c(t)^2$ and $c(t)\ge\hat c$ for $t\le T$, and
\[
 \mathfrak w_0(t,y)=\chi(y)(1+y^2)^{-k/2}+\bigl(1-\chi(y)\bigr)\e^{-c(t)y^2}.
\]
For $y\ge1$, $\mathfrak w_0=\e^{-c(t)y^2}$ and
\[
 \bigl(\partial_t-\tfrac12\partial_{yy}\bigr)\mathfrak w_0=\bigl(-\dot c(t)y^2-2c(t)^2y^2+c(t)\bigr)\mathfrak w_0=c(t)\mathfrak w_0\ge0 ;
\]
moreover $-\beta_1\partial_y\mathfrak w_0=2c(t)y\beta_1\mathfrak w_0\ge0$ and $-\beta_0\mathfrak w_0\ge0$, so $(\partial_t-\mathsf L)\mathfrak w_0\ge0$. For $y\le-1$, $\mathfrak w_0=(1+y^2)^{-k/2}$ does not depend on $t$, $|\partial_y\mathfrak w_0|=k|y|(1+y^2)^{-1}\mathfrak w_0\le k|y|^{-1}\mathfrak w_0$, and $|\partial_{yy}\mathfrak w_0|\le C_k\mathfrak w_0$; since $\beta_1\le2C_0|y|$ there, $(\partial_t-\mathsf L)\mathfrak w_0\ge-(\frac12C_k+2kC_0)\mathfrak w_0$. On $[0,T]\times[-1,1]$, $\mathfrak w_0$ is smooth, bounded below by a positive constant, and its derivatives are bounded, with constants depending only on $k$ and $c_H$ (because $c(t)\in[\hat c,c_H]$); also $\beta_1\le2C_0$ there. Hence $(\partial_t-\mathsf L)\mathfrak w_0\ge-C_2\mathfrak w_0$ on $[0,T]\times\R$, with $C_2$ depending only on $k,c_H,C_0$. The barrier $\mathfrak w=\e^{(C_2+1)t}\mathfrak w_0$ therefore satisfies
\[
 (\partial_t-\mathsf L)\mathfrak w\ge\mathfrak w .
\]
Comparing the two pieces of $\mathfrak w_0$ with $\mathfrak d_{k,\cdot}$ on $y\le-1$, $y\ge1$, and $|y|\le1$, and using $(1+|y|)^2\le2(1+y^2)$, we find $C_3,C_4$, depending only on $k$, $c_H$, and $C_2$, such that
\[
 \mathfrak d_{k,c_H}\le C_3\mathfrak w,\qquad \mathfrak w\le C_4\mathfrak d_{k,\hat c}\qquad\text{on }[0,T]\times\R .
\]
Put $A=\frac12C_HC_3$. Then $(\partial_t-\mathsf L)(t^2\mathfrak w)=2t\mathfrak w+t^2(\partial_t-\mathsf L)\mathfrak w\ge2t\mathfrak w\ge2t\mathfrak d_{k,c_H}/C_3$, so $w=\pm f-At^2\mathfrak w$ satisfies $(\partial_t-\mathsf L)w\le C_Ht\mathfrak d_{k,c_H}-2At\mathfrak d_{k,c_H}/C_3=0$ and $w(0,\cdot)=0$. Step 1 gives $|f|\le At^2\mathfrak w\le AC_4t^2\mathfrak d_{k,\hat c}$. This proves (ii).
\end{proof}

We now expand the solution near the top of the support around the Gaussian reference with the current value of $\lambda$. Fix $Q\in[\frac12,1)$, put $\delta=1-Q$, and fix a margin $\kappa$. For $\gamma'\in\cU$ with $\gamma'=1$ on $[Q,1]$, $t\in[0,\frac18]$ and $y\in\R$ put
\begin{align*}
 \bar\gamma'(t)&=\gamma'(Q-\delta t),\quad l(t)=\frac{\lambda_{\gamma'}(Q-\delta t)}\delta,\\
 \hat b(t,y)&=\sqrt\delta\,b_{\gamma'}\bigl(Q-\delta t,\kappa+\sqrt\delta y\bigr),\quad \varepsilon(t)=t-l(t)+1 .
\end{align*}
Then $l(0)=1$ and $l'=\bar\gamma'\in[0,1]$, so $1\le l\le1+t\le\frac98$, $0\le\varepsilon\le t$, and $\varepsilon'=1-\bar\gamma'$. The Gaussian reference is
\[
 f(l,y)=l^{-1/2}R\bigl(y/\sqrt l\bigr)=\partial_y\log\Phi\bigl(y/\sqrt l\bigr),\qquad g=\tfrac12\partial_{yy}f .
\]

\begin{lemma}\label{II:appD:lem-vw}
There are numerical constants $C,c>0$ such that, in this setting, for $t\in[0,\frac18]$ and $y\in\R$,
\begin{equation}\label{II:appD:eq-cancellation}
\begin{split}
 \hat b(t,y)&=f\bigl(l(t),y\bigr)+\varepsilon(t)\,g\bigl(l(t),y\bigr)+\mathcal R(t,y),\\
 |\mathcal R(t,y)|&\le Ct^2\mathfrak d_{3,c}(y),\quad |\partial_y\mathcal R(t,y)|\le Ct^2\mathfrak d_{4,c}(y).
\end{split}
\end{equation}
\end{lemma}

\begin{proof}
We first let $\gamma'$ be a step profile, and write $\bar\gamma=\bar\gamma'$. We divide the proof into four steps.

\proofstep{1}{Equations and a priori bounds.} By \Cref{II:lem:generator}(a), $\cL b=0$, that is, $b_q=-\frac12b_{xx}-\gamma'bb_x$. Since $\partial_t=-\delta\partial_q$ and $\partial_y=\sqrt\delta\partial_x$, on each block of constancy of $\bar\gamma$
\[
 \hat b_t=\tfrac12\hat b_{yy}+\bar\gamma\,\hat b\,\hat b_y,\qquad \hat b(0,\cdot)=f(1,\cdot),
\]
the initial condition by \eqref{II:fun:topderiv}. By \Cref{II:lem:regularity}(a),(b), $\hat b$ is of class $C^{1,\infty}$ on each closed block, and it and its $y$-derivatives have polynomial growth. By \Cref{II:lem:regularity}(b),(c), $\hat b>0$ and $\hat b_y=-\delta c=-v/l\in[-1,0]$. By \Cref{II:lem:sandwich}(b), $\lambda b(q,\kappa)\le\sqrt{1-q}$, so $\hat b(t,0)\le\sqrt{1+t}/l\le2$. Hence
\[
 0<\hat b(t,y)\le2+y_- .
\]
Since $\Phi(y/\sqrt l)$ solves $\partial_l=\frac12\partial_{yy}$, the function $\log\Phi(y/\sqrt l)$ solves $\partial_l=\frac12(\partial_{yy}+(\partial_y\,\cdot)^2)$, and differentiation in $y$ gives
\[
 f_l=\tfrac12f_{yy}+ff_y,\qquad g_l=\tfrac12g_{yy}+fg_y+3f_yg,
\]
the second by differentiating the first twice and using $(ff_y)_{yy}=ff_{yyy}+3f_yf_{yy}$. Moreover $f_y=-l^{-1}V(y/\sqrt l)\in[-1,0]$ and $\partial_y^jf=-l^{-(j+1)/2}V^{(j-1)}(y/\sqrt l)$ for $j\ge1$. By \Cref{II:appC:lem-gauss}(a), $|V^{(i)}(z)|\le C_i(1+|z|)^{-2-i}$ for $z\le0$ and $|V^{(i)}(z)|\le C_i\e^{-z^2/4}$ for $z\ge0$, for $i\ge1$. Since $1\le l\le\frac98$, with $c_*=\frac29$,
\[
 |\partial_y^jf(l,y)|\le C\mathfrak d_{j+1,c_*}(y)\qquad(2\le j\le5).
\]
In particular $|g|\le C\mathfrak d_{3,c_*}$, $|g_y|\le C\mathfrak d_{4,c_*}$, $|g_{yy}|\le C\mathfrak d_{5,c_*}$ and $|g_{yyy}|\le C\mathfrak d_{6,c_*}$.

\proofstep{2}{First order.} Put $\Delta=\hat b-f(l(t),\cdot)$. Using $\frac{\dd}{\dd t}f(l(t),y)=\bar\gamma f_l$ and $\hat b\hat b_y-ff_y=\hat b\Delta_y+f_y\Delta$, on each block
\[
 \Delta_t=\mathsf L\Delta+(1-\bar\gamma)g,\qquad \mathsf L=\tfrac12\partial_{yy}+\bar\gamma\hat b\,\partial_y+\bar\gamma f_y,\qquad \Delta(0,\cdot)=0 .
\]
The drift $\beta_1=\bar\gamma\hat b$ satisfies $0\le\beta_1\le2+y_-$, and the reaction $\beta_0=\bar\gamma f_y$ is nonpositive. The source is bounded, so \Cref{II:appD:lem-parabolic}(i) gives $|\Delta|\le Ct$. Differentiating in $y$,
\[
 \partial_t\Delta_y=\mathsf L'\Delta_y+\bar\gamma f_{yy}\Delta+(1-\bar\gamma)g_y,\qquad \mathsf L'=\tfrac12\partial_{yy}+\bar\gamma\hat b\,\partial_y+\bar\gamma(\hat b_y+f_y),
\]
with the same drift, the nonpositive reaction $\bar\gamma(\hat b_y+f_y)$, and a bounded source. Hence also $|\Delta_y|\le Ct$.

\proofstep{3}{Second order.} Put $\mathcal R=\Delta-\varepsilon g(l(t),\cdot)$. Since $\varepsilon'=1-\bar\gamma$ and $\frac{\dd}{\dd t}g(l(t),y)=\bar\gamma g_l$, the equations of Steps 1 and 2 give exactly
\[
 \mathcal R_t=\mathsf L\mathcal R+h,\qquad h=\varepsilon\Bigl[\tfrac12(1-\bar\gamma)g_{yy}+\bar\gamma\Delta g_y-2\bar\gamma f_yg\Bigr],\qquad \mathcal R(0,\cdot)=0 .
\]
By Steps 1 and 2 and $0\le\varepsilon\le t$,
\[
 |h|\le Ct\mathfrak d_{3,c_*},\qquad |h_y|=\Bigl|\varepsilon\Bigl[\tfrac12(1-\bar\gamma)g_{yyy}+\bar\gamma\Delta_yg_y+\bar\gamma\Delta g_{yy}-2\bar\gamma f_{yy}g-2\bar\gamma f_yg_y\Bigr]\Bigr|\le Ct\mathfrak d_{4,c_*}.
\]
\Cref{II:appD:lem-parabolic}(ii) with $k=3$ gives $|\mathcal R|\le Ct^2\mathfrak d_{3,c_1}$ with $c_1=c_*/(1+2c_*)$.

\proofstep{4}{The derivative, and general profiles.} Differentiating the equation for $\mathcal R$ in $y$,
\[
 \partial_t\mathcal R_y=\mathsf L'\mathcal R_y+\bar\gamma f_{yy}\mathcal R+h_y .
\]
Here $|\bar\gamma f_{yy}\mathcal R|\le C\mathfrak d_{3,c_*}\,t^2\mathfrak d_{3,c_1}\le Ct\mathfrak d_{4,c_1}$ and $|h_y|\le Ct\mathfrak d_{4,c_1}$, so \Cref{II:appD:lem-parabolic}(ii) with $k=4$ gives $|\mathcal R_y|\le Ct^2\mathfrak d_{4,c}$ with $c=c_1/(1+2c_1)$. All constants are numerical. This proves \eqref{II:appD:eq-cancellation} for step profiles.

For a general $\gamma'$, choose step profiles $\gamma'_n\in\cU_Q$ with $\gamma'_n\to\gamma'$ in $L^1$. For instance, for partitions $0=r_0<\dots<r_N=Q$ of mesh at most $1/n$ put $\gamma'_n=\gamma'(r_i)$ on $[r_i,r_{i+1})$ and $\gamma'_n=1$ on $[Q,1]$; then $0\le\gamma'-\gamma'_n$ and $\|\gamma'_n-\gamma'\|_{L^1}\le1/n$. If $\gamma'$ has a positive bottom $q_0$, one may instead take the profiles of \Cref{II:lem:nonstep}, which moreover have the same $q_0$, the same top, and the same mean. By \Cref{II:lem:regularity}(f), $\hat b_n\to\hat b$ and $\partial_y\hat b_n\to\partial_y\hat b$ pointwise, and $l_n\to l$, $\varepsilon_n\to\varepsilon$ uniformly because $|\lambda_{\gamma'_n}-\lambda_{\gamma'}|\le\|\gamma'_n-\gamma'\|_{L^1}$. Since $f$, $g$, and their $y$-derivatives are continuous in $l$, $\mathcal R_n\to\mathcal R$ and $\partial_y\mathcal R_n\to\partial_y\mathcal R$ pointwise, and the bounds, whose constants do not depend on $n$, pass to the limit.
\end{proof}

\begin{proof}[Proof of \Cref{II:frsb:lem-bottom}]
Let $\eta_3\le\min\{\eta_1,\frac1{64}d_0\}$, let $e$ be small, $|\kappa-\kd|\le\eta_3e^2$, and let $\supp\mu_\gamma\subset\cW_{\eta_3}$. Then $\delta=1-Q$ and $\delta_m$ lie in $[\frac14d_0e^2,3d_0e^2]$, $q_0\ge\frac12$, and $t_0=(Q-q_0)/\delta=e^2\tilde\ell/\delta\le4\tilde\ell/d_0\le8\eta_3/d_0\le\frac18$. Also $m-q_0\le Q-q_0=e^2\tilde\ell$.

\emph{Comparison at the bottom.} Both $\gamma$ and $\gamma_m=\1_{[m,1]}$ equal one on $[Q,1]$ and vanish on $[0,q_0)$. At $t=t_0$, which corresponds to the level $q_0$, both have $l(t_0)=\lambda(q_0)/\delta=\delta_m/\delta$, and hence the same $\varepsilon(t_0)$. By \Cref{II:appD:lem-vw} applied to both profiles, the first two terms in \eqref{II:appD:eq-cancellation} cancel in the difference. Since $v=-l\hat b_y$ and $l(t_0)\le\frac98$, at $x=\kappa+\sqrt\delta y$,
\begin{equation}\label{II:appD:eq-bottom-pointwise}
 \sqrt\delta\,\bigl|b_\gamma-b_{\gamma_m}\bigr|(q_0,x)\le2Ct_0^2\mathfrak d_{3,c}(y),\qquad \bigl|v_\gamma-v_{\gamma_m}\bigr|(q_0,x)\le3Ct_0^2\mathfrak d_{4,c}(y).
\end{equation}
Under both profiles $X_{q_0}=B_{q_0}$, and $y=(B_{q_0}-\kappa)/\sqrt\delta$ has the density $\sqrt\delta\,\phi_{q_0}(\kappa+\sqrt\delta y)\le\sqrt\delta$, as $q_0\ge\frac12$. Since $0<v<1$, integrating \eqref{II:appD:eq-bottom-pointwise} gives
\[
 |S_\gamma(q_0)-S_{\gamma_m}(q_0)|\le2\alpha\,\E|v_\gamma-v_{\gamma_m}|(q_0,X_{q_0})\le Ct_0^2\sqrt\delta\le Ce\tilde\ell^2 .
\]
Both profiles have $\lambda=\delta_m$ on $[0,q_0]$, so the entropy parts of $D_\gamma(q_0)$ and $D_{\gamma_m}(q_0)$ agree. The bound $0<\hat b\le2+y_-$ of Step 1 of the proof of \Cref{II:appD:lem-vw} uses only \Cref{II:lem:regularity}(b),(c) and \Cref{II:lem:sandwich}(b), so it holds for every profile; hence $\sqrt\delta(b_\gamma+b_{\gamma_m})\le2(2+y_-)$, and $(2+y_-)\mathfrak d_{3,c}(y)$ is integrable. Hence
\[
 |D_\gamma(q_0)-D_{\gamma_m}(q_0)|\le\alpha\,\E\bigl|b_\gamma^2-b_{\gamma_m}^2\bigr|(q_0,X_{q_0})\le\frac{Ct_0^2}\delta\sqrt\delta\le\frac{C\tilde\ell^2}e .
\]

\emph{The replica-symmetric order parameter between $q_0$ and $m$.} On $[0,m)$, $\gamma_m=0$ and $\lambda_{\gamma_m}=\delta_m$. By \eqref{II:frsb:eq-Sprime}, $S_{\gamma_m}'=\alpha\cN^m$ there, where $\cN^m(r)=\E v_x(r,B_r)^2$ is computed for $\gamma_m$. At $r=m$, $v(m,x)=V((x-\kappa)/\sqrt{\delta_m})$ by \eqref{II:fun:topderiv}, so $\cN^m(m)=A_w(m)/\delta_m$ and $S_{\gamma_m}(m)=S_{\RS}(m)$. By \Cref{II:lem:generator}(c)(iv) with $\gamma_m=0$, $(\cN^m)'=\E v_{xx}^2\ge0$ on $[0,m)$. Also $v_{xx}$ solves the backward heat equation there, because $\cL v_{xx}=0$ where the order parameter vanishes (\Cref{II:lem:generator}(a)); by Jensen's inequality and the density bound $\sqrt{\delta_m}$ for $(B_m-\kappa)/\sqrt{\delta_m}$,
\[
 (\cN^m)'(r)\le\E v_{xx}(m,B_m)^2=\delta_m^{-2}\E V''\Bigl(\frac{B_m-\kappa}{\sqrt{\delta_m}}\Bigr)^2\le\cI_2\,\delta_m^{-3/2}.
\]
Hence $0\le\cN^m(m)-\cN^m(r)\le\cI_2\delta_m^{-3/2}(m-r)$ for $r\in[q_0,m]$, and
\begin{align*}
 \Bigl|S_{\RS}(m)-S_{\gamma_m}(q_0)-\alpha(m-q_0)\frac{A_w(m)}{\delta_m}\Bigr|&=\alpha\int_{q_0}^m\bigl(\cN^m(m)-\cN^m(r)\bigr)\dd r\\
 &\le\frac{\alpha\cI_2(m-q_0)^2}{2\delta_m^{3/2}}\le Ce\tilde\ell^2 .
\end{align*}
Together with the bound on $|S_\gamma(q_0)-S_{\gamma_m}(q_0)|$ this proves the first estimate. Since $0\le\cN^m\le\cN^m(m)$ on $[q_0,m]$, \Cref{II:frsb:lem-rsfamily}(c) gives
\[
 \sup_{r\in[q_0,m]}|S_{\gamma_m}(r)-S_{\RS}(m)|\le\alpha(m-q_0)\frac{A_w(m)}{\delta_m}\le Ce\tilde\ell ,
\]
because $m\in\cW_{\eta_1}$. Finally, integrating $D_{\gamma_m}'=(S_{\gamma_m}-1)/\delta_m^2$ (\Cref{II:lem:generator}(c)(i)) from $q_0$ to $m$ and using $D_{\gamma_m}(m)=D_{\RS}(m)$ gives the formula for $D_{\gamma_m}(q_0)$.
\end{proof}

\backmatter
\renewcommand{\bibfont}{\small\raggedright}
\setlength{\bibsep}{3pt plus 1pt minus 1pt}

\end{document}